\documentclass[10pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\IfFileExists{baskervald.sty}{\usepackage{baskervald}}{}
\usepackage[hmargin=3.3cm,vmargin=3.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,mathtools,euscript}
\usepackage[shortlabels]{enumitem}
\usepackage{array,booktabs,xcolor,multicol}
\usepackage{tikz}
\IfFileExists{needspace.sty}{\usepackage{needspace}}{\newcommand{\Needspace}[1]{}}
\usepackage{etoolbox}
\newcommand{\keepstatement}[1]{\BeforeBeginEnvironment{#1}{\par\Needspace{5\baselineskip}}}
\forcsvlist{\keepstatement}{thm,lem,prop,cor,rem,defn,para,examplex}
\usepackage[pdfusetitle]{hyperref}
\usepackage{accsupp}
\usepackage[noabbrev,capitalize]{cleveref}
\hypersetup{
  pdftitle={Weil's Pairing, Arithmetic Tensors, and the Riemann Hypothesis for Quadratic Dirichlet L-Functions},
  pdfauthor={Adrian Diaconu},
	colorlinks,
	linkcolor={blue!35!black},
	citecolor={blue!50!black},
	urlcolor={blue!48!black},
	bookmarksnumbered=true
}
\newcommand{\dd}{\,d}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\swapnumbers
\theoremstyle{plain}
\makeatletter
\appto\th@plain{\spaceskip=.32em plus .17em minus .05em\relax}
\def\thm@space@setup{%
  \thm@preskip=.38\baselineskip\@plus.07\baselineskip\@minus.04\baselineskip
  \thm@postskip=\thm@preskip}
\patchcmd{\proof}{\topsep6\p@\@plus6\p@\relax}
  {\topsep=.38\baselineskip\@plus.07\baselineskip\@minus.04\baselineskip\relax}{}{}

\def\swappedhead#1#2#3{%
	\thmnumber{\@upn{\the\thm@headfont#2\@ifnotempty{#1}{.~}}}%
	\thmname{#1}%
	\thmnote{ {\the\thm@notefont(#3)}}}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{examplex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\newtheorem{defn}[thm]{Definition}
\newtheorem{para}[thm]{}
\crefname{thm}{Theorem}{Theorems}
\crefname{lem}{Lemma}{Lemmas}
\crefname{prop}{Proposition}{Propositions}
\crefname{cor}{Corollary}{Corollaries}
\crefname{defn}{Definition}{Definitions}
\crefname{rem}{Remark}{Remarks}
\crefname{examplex}{Example}{Examples}
\crefname{section}{Section}{Sections}
\crefname{subsection}{Section}{Sections}
\crefformat{para}{Paragraph~#2#1#3}
\Crefformat{para}{Paragraph~#2#1#3}
\crefmultiformat{para}{Paragraphs~#2#1#3}{ and~#2#1#3}{, #2#1#3}{ and~#2#1#3}
\Crefmultiformat{para}{Paragraphs~#2#1#3}{ and~#2#1#3}{, #2#1#3}{ and~#2#1#3}
\makeatletter
\newcommand{\geomstep}[2]{\par\medskip\Needspace{5\baselineskip}%
  \phantomsection\label{#1}\noindent\emph{#2\@addpunct{.}}\enspace}
\makeatother
\numberwithin{equation}{section}
\DeclareMathOperator{\Tr}{Tr}

\newcommand{\F}{\mathbf F}
\newcommand{\Q}{\mathbf Q}
\newcommand{\C}{\mathbf C}
\newcommand{\R}{\mathbf R}

\newcommand{\Z}{\mathbf Z}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\one}{\mathbf{1}}
\renewcommand{\mathcal}{\EuScript}
\title[Weil's pairing and quadratic \texorpdfstring{$L$}{L}-functions]{Weil's Pairing, Arithmetic Tensors, and the\texorpdfstring{\\}{ }
Riemann Hypothesis for Quadratic Dirichlet \texorpdfstring{$L$}{L}-Functions}
\author{Adrian Diaconu}
\address{School of Mathematics, University of Minnesota \\
127 Vincent Hall, 206 Church St.\ SE \\ Minneapolis, MN 55455 \\ USA}
\email{cad@umn.edu}
\date{December 17, 2026}
\newcommand{\proofidea}[1]{\textit{Idea of the proof.}\enspace #1\par}
\newcommand{\proofstep}[2]{\par\addvspace{.48\baselineskip}\Needspace{3\baselineskip}\noindent\emph{Step #1. #2.}\enspace}
\newcommand{\division}[2]{\clearpage\section*{Part #1. #2}}
\newcommand{\shortcap}[1]{\par\nobreak\smallskip{\small\noindent #1\par}\medskip}
\newcommand{\readingtable}{\small\renewcommand{\arraystretch}{1.16}\setlength{\tabcolsep}{3pt}}
\begin{document}
\begin{abstract}
We give an intersection formula for Weil's pairing for the
Riemann zeta function and for quadratic Dirichlet $L$-functions.
On successive blowups of the projective line over $\Z$ we
intersect one class with the image of a second under inversion.
The involution exchanges two chains of exceptional curves over
a single prime. Each prime power acts by pullback followed by
projection.

The negative indices of the resulting finite matrices increase
to the number of distinct zeros to the right of the critical
line. We express the growth exponents of the negative eigenvalues
after normalization in terms of the distances of these zeros
from the line. We recover the same exponents from the singular
values of the pairing between two positive definite subspaces.
These formulas require no assumption on the location of the zeros.

We compare this construction with Weil's proof for curves over
finite fields. Using the comparison at the finite places in
OpenAI's work on arithmetic tensors, we prove an index theorem
for classes of such tensors.
We then use OpenAI's results on the geometry of the asymptotic
spectrum of tensors to carry out the reflection argument over a
finite field. Specializing the argument for Dedekind zeta functions
to quadratic fields, we deduce the positivity of Weil's pairing
and the Riemann hypothesis for the functions considered here.
\end{abstract}
\maketitle
\clearpage
\tableofcontents

\bigskip
\begin{center}\textsc{Two ways to read the paper}\end{center}
\noindent
For the interpretation by intersections, read
\cref{bg:weil,bg:hodge,bg:vertical,sec:two}, and then the comparison
on the full test space over a finite field in
\cref{prop:curvefull,prop:wholeintersection}.

For the arithmetic argument, begin with
\cref{bg:examples,bg:productformula,ex:congruence}. They explain
how the rank of a matrix and a congruence between its rows enter
the comparison. Then turn to
\cref{lem:esbands,bg:A1,bg:esgeom,lem:qwadelic}.
After the definitions in \cref{sec:esdata}, read the deduction
on p.~\pageref{early:proof}. A table on
p.~\pageref{map:erh} locates the corresponding arguments in \cite{ERH}.

\medskip
\noindent
The diagram on p.~\pageref{diagram:proof} shows how the two estimates
enter the proof. For the comparison with curves, the table on
p.~\pageref{guide:curves} gives the pages of the individual
arguments. The \hyperref[guide:glossary]{glossary} groups the
notation by section.
\clearpage
\section{Introduction}\label{sec:start}

Why does the Hodge index theorem give the Riemann hypothesis
for a curve over a finite field? What remains of this argument
for the Riemann zeta function and for a quadratic Dirichlet
$L$-function? We express Weil's pairing by intersections on an
arithmetic surface and determine its negative index without
any assumption on the zeros. Our intersection formula involves
an involution. The Hodge index theorem controls the square of a
divisor, whereas here we must intersect it with its image under
the involution. To prove that the negative index is zero we use
two results on tensors, stated in \cref{bg:A1,bg:esgeom}.

The two constructions of the paper are closely related. We show
that the two families of exceptional curves which enter our
intersection formula for Weil's pairing admit a realization in
terms of arithmetic tensors. In fact, we need only a diagonal
$2\times2$ matrix over a quadratic field and its conjugate.
As the distance between the two indices varies, the classes of
these matrices generate, after completion, the two exceptional
spaces. Conjugation in the quadratic field interchanges the two
spaces (\cref{prop:splitclasses}). In this way the involution in
the intersection formula acquires an arithmetic interpretation.

\subsection{The pairing and the zeros}

We have chosen the much studied family of quadratic Dirichlet
$L$-functions because we intend, in subsequent work, to pass from
the study of its individual members to that of their zeros and
values as the character varies, guided by the geometry of the
analogous family over function fields parametrized by the moduli
spaces of hyperelliptic curves.

For example, let $q$ be odd and let $d$ run through the monic
square-free polynomials of degree $2g+1$ over $\F_q$, with
$g\ge2$. The numerator of the zeta function of the smooth
projective curve $C$ with affine equation $y^2=d(x)$ is the
$L$-polynomial of the quadratic character $\chi_d$, where
$\chi_d(\mathfrak p)$ is the quadratic residue symbol
$\bigl(\frac{d}{\mathfrak p}\bigr)$ at a finite prime $\mathfrak p$.

Indeed, write $T$ for the variable of the zeta function. A closed
point of degree $r$ contributes the factor $(1-T^r)^{-1}$. Let
$\mathfrak p$ be a finite prime of degree $r$ on $\mathbb P^1$.
We divide the product of the factors at the points of $C$ above
$\mathfrak p$ by the factor at $\mathfrak p$. If $d$ is a nonzero
square modulo $\mathfrak p$, the prime splits. There are two points
of degree $r$ and the quotient is $(1-T^r)^{-1}$. If $d$ is a
nonsquare, the prime is inert. There is one point of degree $2r$
and the quotient is $(1-T^r)/(1-T^{2r})=(1+T^r)^{-1}$. If
$\mathfrak p$ divides $d$, it ramifies. There is one point of
degree $r$ and the quotient is $1$. Thus in all three cases we
obtain $(1-\chi_d(\mathfrak p)T^r)^{-1}$, since the respective
values of $\chi_d(\mathfrak p)$ are $1,-1,0$. The point at
infinity is ramified since $\deg d$ is odd. As the zeta function
of $\mathbb P^1$ is $1/((1-T)(1-qT))$, this proves the assertion.
See \cite[\S\S11.1.9--11.1.10]{BDPW} and the discussion of
moments in that paper.

\begin{para}\label{intro:weilform}
Let $\chi$ be a primitive quadratic Dirichlet character of conductor
$D_\chi>1$ and let $\kappa\in\{0,1\}$ be given by
$\chi(-1)=(-1)^\kappa$. We use the entire functions
\[
\begin{aligned}
 \xi(s,\chi)&=\left(\frac{D_\chi}{\pi}\right)^{(s+\kappa)/2}
       \Gamma\left(\frac{s+\kappa}{2}\right)L(s,\chi),\\
 \xi(s)&=\tfrac12 s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s).
\end{aligned}
\]
See \cite[Chapter~9]{Davenport} for the functional equation and
\cite[Eq.~25.4.4]{DLMF} for the normalization in the second line.
Once the function has been fixed we write $\xi$ for either completion.
It is real on the real axis and satisfies $\xi(1-s)=\pm\xi(s)$.
Its zeros are precisely the zeros of the corresponding $L$-function
in the critical strip $0<\Re(s)<1$.

Throughout the paper a zero is written
$\rho=\tfrac12+i\gamma$, with multiplicity $m_\rho$.
Thus $\gamma$ is allowed to be complex. The zero lies on the
\emph{critical line} $\Re(s)=1/2$ exactly when $\gamma$ is real.
For a zero off the critical line, reflection across the line
takes $\rho$ to $1-\overline\rho=\tfrac12+i\overline\gamma$.
The Riemann hypothesis for this function asserts that
every zero of its completion lies on the critical line.
For smooth compactly supported complex functions $f,g$ on $\R$,
we put
\begin{equation*}
 \mathcal W_\xi(f,g)=\sum_{\rho=1/2+i\gamma}m_\rho\,
            \widehat f(\gamma)\overline{\widehat g(\overline\gamma)},
       \qquad
 \widehat f(z)=\int_\R f(x)e^{izx}\,dx .
\end{equation*}
Here each distinct zero occurs once. The sum converges absolutely by \cref{bg:weil} and defines a Hermitian form
$\mathcal W_\xi$ on $C_c^\infty(\R)$, which is Weil's pairing for $\xi$.
By the explicit formula of Weil, $\mathcal W_\xi(f,g)$ is also equal
to a sum over the prime powers, together with terms from the
conductor and the gamma factor and, for $\zeta$, the pole terms
(\cref{prop:primeweil}). If every $\gamma$ is real, then
$\mathcal W_\xi(f,f)=\sum_\rho m_\rho|\widehat f(\gamma)|^2\ge0$.
\end{para}

\begin{thm}[The index of Weil's pairing]\label{intro:index}
Let $\xi$ be as in \cref{intro:weilform}. The negative index of\/
$\mathcal W_\xi$, that is, the supremum of the dimensions of
complex subspaces of\/ $C_c^\infty(\R)$ on which the form is
negative definite, equals the number of distinct zeros $\rho$
of\/ $\xi$ with $\Re(\rho)>1/2$. Both numbers may be infinite.
\end{thm}
\begin{para}
To see why distinct zeros occur in the answer, consider a
nonreal ordinate $\gamma$. The functional equation and complex
conjugation pair it with $\overline\gamma$, with the same
multiplicity $m_\rho$. Their contribution to
$\mathcal W_\xi(f,f)$ is
\[
 \frac{m_\rho}2
 \left(\big|\widehat f(\gamma)+\widehat f(\overline\gamma)\big|^2
       -\big|\widehat f(\gamma)-\widehat f(\overline\gamma)\big|^2\right).
\]
There is one negative square, regardless of the multiplicity.
This gives the upper bound on the index by setting the differences
equal to zero when there are only finitely many pairs. For the
reverse inequality one must choose test functions which keep
the negative squares in the presence of \emph{all} the other
zeros. We do this in \cref{cor:fullindex}. Each pair contains
exactly one zero to the right of the critical line. In particular,
index zero is equivalent to the Riemann hypothesis.
\end{para}
\subsection{The surface and its finite subdivisions}

\begin{para}\label{intro:surface}
Fix a prime $p$ and a coordinate $X$ on $\mathbb P^1_\Z$.
Blow up the point where the section $X=0$ meets the fiber over
$p$. Next blow up the point where the strict transform of this
section meets the exceptional curve, and continue until we have
made $N$ blowups. Repeat the construction at $X=\infty$. The
surface $S_N$ thus obtained has two chains of exceptional curves.
The involution $\iota\colon X\mapsto X^{-1}$ exchanges them.
The prime $p$ is arbitrary. All the primes of the Euler product
will act on classes over this same fiber.

We weight the intersection multiplicity at a closed point by the
logarithm of the size of its residue field. The negative of
intersection is positive definite on the real span of the
exceptional curves (\cref{bg:vertical}). In order to describe
pullbacks we also allow blowups at the intersections of adjacent
components. We identify a class with its total transform on each
finer model, and complete the union of the resulting spaces in
the norm given by negative intersection.

Here is the reason for allowing the additional blowups. On the
branch over $0$ mark a component by the ratio $u$ of the orders
of vanishing of $X$ and $p$ along it. On the branch over $\infty$
use $X^{-1}$ in place of $X$. The successive section blowups
give the positive integers. The additional blowups give all
positive rational numbers. A divisor on one branch is described,
with the normalization of \eqref{eq:rvmodel}, by a piecewise
linear function $A$ of $u$ vanishing at zero and constant near
infinity. The negative intersection of two such classes is
$\int_0^\infty A'(u)\overline{B'(u)}\,du$, with conjugation on
the second class. Thus each completion is a copy of
$L^2(\R_{>0},du)$. Under this identification pullback by the
power map $\pi_n\colon X\mapsto X^n$, divided by $\sqrt n$, acts
by $y(u)\mapsto\sqrt n\,y(nu)$ (\cref{prop:rvmodel}).
\end{para}
\begin{para}\label{intro:classes}
Write $\mathscr E^0$ and $\mathscr E^\infty$ for the two
identifications of $L^2(\R_{>0},du)$ with the completed spaces of
exceptional classes over $X=0$ and over $X=\infty$. Let
$\mathcal J\colon L^2(\R,dx)\to L^2(\R_{>0},du)$ be the unitary map
$\mathcal Jy(u)=u^{-1/2}y(-\log u)$. To a test function $f$ we
attach the two functions
\[
           A_f(x)=e^xf(x),\qquad B_f=C(e^{-x}f),
\]
where $C$ is defined by
$\widehat{Ch}(y)=(\xi'/\xi)(3/2-iy)\widehat h(y)$ on the functions
in question. We put
\[
 Z(f)=\mathscr E^0\mathcal JA_f+\mathscr E^\infty\mathcal JB_f .
\]
The component of $Z(f)$ over $X=0$ depends only on $f$. Its
component over $X=\infty$ involves $\xi$ through the logarithmic
derivative on the line $\Re(s)=3/2$, where the Euler product converges
absolutely. Thus $Z(f)$ can be constructed from the primes, the conductor,
the gamma factor and, for $\zeta$, the two factors $s(s-1)$.
The change of variables in $\mathcal J$ turns translation by
$\log n$ into the dilation just described.
\end{para}

\begin{thm}[Weil's pairing as an intersection number]\label{intro:branch}
Without any assumption on the zeros of\/ $\xi$, for all
$f,g\in C_c^\infty(\R)$ one has
\[
     \mathcal W_\xi(f,g)=-Z(f)\cdot\iota^*\overline{Z(g)} .
\]
Moreover, let $T_tf(x)=f(x-t)$. For every integer $n\ge1$ the class
$Z(T_{\log n}f)$ is obtained from the normalized pullback
$n^{-1/2}\pi_n^*Z(f)$ by multiplying its component over $X=0$ by
$n$ and its component over $X=\infty$ by $n^{-1}$.
\end{thm}

The proof of \cref{thm:branch} uses the explicit formula on
$\Re(s)=3/2$. The two summands of
$\langle B_f,A_g\rangle+\langle A_f,B_g\rangle$ are the two
mixed intersections with their signs reversed. If $E$ is a
nonzero real exceptional class on one branch, put $D'=E-\iota^*E$.
The two branches are orthogonal and $\iota^*D'=-D'$. Hence
$-D'\cdot D'=-2E\cdot E>0$, whereas
$-D'\cdot\iota^*D'=2E\cdot E<0$. Thus the index theorem
alone leaves open the sign on the classes that come from tests.

\begin{para}\label{intro:finite}
Which test functions give the exceptional curves themselves?
For each integer $j\ge1$ put
\[
          \phi_j(x)=e^{-3x/2}\one_{[j,j+1)}(e^{-x}) .
\]
These functions are not smooth, but both descriptions of Weil's
pairing extend to compactly supported functions of bounded variation
(\cref{lem:steps}). On $S_N$ with $N>j$, the component of
$Z(\phi_j)$ over $X=0$ is the total transform, divided by
$\sqrt{\log p}$, of the exceptional curve created at the
$(j+1)$-st blowup. Indeed
$\mathcal J A_{\phi_j}(u)=u^{-1/2}u^{-1}u^{3/2}\one_{[j,j+1)}(u)$
is the indicator function of the corresponding unit interval.
For $N\ge2$ consider the real symmetric matrix
\[
   H_N=\big(\mathcal W_\xi(\phi_i,\phi_j)\big)_{1\le i,j<N} ,
\]
and its normalization
$\Delta_N^{-1/2}H_N\Delta_N^{-1/2}$, where $\Delta_N$ is the
diagonal matrix with entries
\[
 d_j=\|\phi_j\|_2^2=\int_j^{j+1}u^2\,du
       =\frac{(j+1)^3-j^3}{3}.
\] For a Hermitian matrix $B$ we
write $n_-(B)$ for the number of its strictly negative eigenvalues,
counted with multiplicity. For $k\ge1$ let $\lambda_{k,N}\ge0$ be
the positive part of the $k$-th largest eigenvalue of
$-\Delta_N^{-1/2}H_N\Delta_N^{-1/2}$, with $\lambda_{k,N}=0$ for
$k\ge N$, and put
\[
 \beta_k=\sup\bigl(\{0\}\cup
       \{b>0:\#\{\rho:\xi(\rho)=0,\ \Re(\rho)\ge 1/2+b\}\ge k\}\bigr),
\]
where the zeros are distinct.
\end{para}

\begin{thm}[The finite surfaces]\label{intro:cells}
Without any assumption on the zeros of\/ $\xi$, the following hold.
\begin{enumerate}[(i)]
\item One has $H_N=L_N+L_N^{\rm t}$, where $L_N$ is the real upper
triangular matrix given by the explicit formula \eqref{eq:cellmap}.
The primes enter this formula only through the numbers
$\chi(n)\Lambda(n)$ for $n<N$, where $\Lambda$ is the von Mangoldt
function and $\chi(n)=1$ in the case of\/ $\zeta$. More precisely, $\Lambda(n)$ is $\log p$ if\/ $n$ is a
positive power of a prime $p$, and zero otherwise. The contribution
of\/ $n$ to $L_N$ is
\[
 -\frac{\chi(n)\Lambda(n)}{n^2} B_N(n)\Delta_N,\qquad
 (B_N(n))_{ij}=\one_{\{ni\le j<n(i+1)\}} .
\]
The matrix $B_N(n)$ represents pullback by $\pi_n$ on the branch
over $0$, followed by orthogonal projection onto the span of the
normalized exceptional classes with indices $1\le i<N$.
\item The numbers $n_-(H_N)$ are nondecreasing in $N$, and
\[
 \lim_{N\to\infty}n_-(H_N)=\#\{\rho:\xi(\rho)=0,\ \Re(\rho)>1/2\},
\]
where the zeros are distinct and the limit may be infinite. The
matrices $H_N$ are all positive semidefinite if and only if they
are all positive definite, and if and only if every zero of\/ $\xi$
lies on the critical line.
\item For each fixed $k\ge1$,
\[
 \lim_{N\to\infty}\frac{\log(1+\lambda_{k,N})}{\log N}=\beta_k .
\]
\end{enumerate}
\end{thm}

\begin{para}
For the proofs see \cref{thm:cellmap,thm:cellindex,thm:edge}.
The $j$-th column of $B_N(n)$ has a single $1$ in row
$\lfloor j/n\rfloor$ if $j\ge n$, and is zero otherwise.
One can even recover the growth exponents using only two
subdivisions of one interval.

Fix an integer $r\ge1$ for which $[r,r+1)$ is
sufficiently short in the logarithmic coordinate. Multiplying
this interval by $a$ gives $a$ unit intervals. On their
span impose one equation,
\[
 \mathcal K_{r,a}=\left\{\sum_{ar\le j<a(r+1)}c_j\phi_j:
                       \sum_{ar\le j<a(r+1)}d_j c_j=0\right\}.
\]
Weil's pairing is positive definite on this space.
The interval has no overlap of positive length with any
translate by the logarithm of a prime power. The gamma
factor then gives a lower bound which, for $r$ sufficiently
large, dominates even the pole terms for $\zeta$
(\cref{lem:shortblock}). For the character
$\chi_8(n)=\bigl(\tfrac{8}{n}\bigr)$ of conductor eight we may take
$r=1$. The simpler comparison of the line $\C\phi_r$ with
$\mathcal K_{r,a}$ already detects a zero off the critical
line for all sufficiently large $a$, if such a zero exists.
We work out the case $r=1$, $a=2$ for $\chi_8$ on $S_4$ after
\cref{thm:oneblock}.

Take a second subdivision with $aN$ intervals. Choose
orthonormal bases for the two restricted pairings, and let
$s_k(a,N)$ be the $k$-th largest singular value of the matrix
of pairings between the bases, with zeros appended. In
\cref{thm:twokernels} we prove
\[
  n_-\big(\mathcal W_\xi\big|_{\mathcal K_{r,a}+\mathcal K_{r,aN}}\big)
       =\#\{k:s_k(a,N)>1\},\qquad
  \lim_{a,N\to\infty}\frac{\log(1+s_k(a,N))}{\log N}=\beta_k .
\]
Here $a,N\ge2$ are integers and may tend to infinity
independently. For example, taking $a=N=m^j$ with $m\ge2$
fixed amounts to iterating the subdivision for $m$ first
$j$ times and then $j$ times more. This uses the inverse
of normalized pullback on the completed spaces, with the
two factors specified in \cref{intro:branch}. It requires
no inverse of a finite matrix $B_N(m)$. The mixed pairings
between the two positive definite spaces suffice to recover
the full negative index of \cref{intro:index} in the limit.
\end{para}
\begin{para}
Let $\phi_a=\sum_{1\le j<N}a_j\phi_j$. Project $Z(\phi_a)$ on
each branch onto the classes with indices $1\le j<N$. Its two
columns in the resulting orthonormal bases are $a$ and $L_Na$.
Since the first component already belongs to this span, projection
preserves the mixed intersection exactly. Writing $Z_N(a)$ for
the projected class, we obtain from \eqref{eq:cellpolar}
\[
\begin{aligned}
 -Z_N(a)\cdot\overline{Z_N(a)}
   &=\|a\|^2+\|L_Na\|^2,\\
 \mathcal W_\xi(\phi_a,\phi_a)
   &=\tfrac12\big(\|a+L_Na\|^2-\|a-L_Na\|^2\big).
\end{aligned}
\]
The index theorem on the fiber accounts for the sign of the
first expression. The question about the second is precisely
whether $\|(I-L_N)a\|\le\|(I+L_N)a\|$ for every $a$ and $N$.
\end{para}

\begin{para}
There is another way to represent the pairing by intersections.
In \cref{thm:verticalmodel} we index the exceptional curves by the
distinct ordinates $\gamma$. Conjugation of the ordinates is
realized by the involution $z\mapsto-z$ on a projective line,
using the sections $0,1,-1$ over an odd prime. The resulting
classes $D_f$ have dense image in the completed space, and
\[
        \mathcal W_\xi(f,g)=-D_f\cdot\iota^*\overline{D_g}.
\]
In this construction the negative index is the dimension of the
$(-1)$-eigenspace of $\iota^*$. Thus the Riemann hypothesis says
exactly that $\iota^*$ acts trivially on this space. In the
construction from the primes, inversion always exchanges the two
branches. There the question concerns the sign on the particular
classes $Z(f)$.
\end{para}

\subsection{The arithmetic assertion}

\begin{thm}[The quadratic case, cf.\ {\cite[Theorem~1.1]{ERH}}]\label{thm:main}
Every zero of the Riemann zeta function or of a quadratic
Dirichlet $L$-function in the strip $0<\Re(s)<1$ has real
part $1/2$.
\end{thm}

\begin{para}\label{intro:hypotheses}
We use two results of OpenAI. The first is a product inequality
at the finite places (\cref{bg:A1}). It suffices to compare one
integral tensor at a time, at finitely many places and with
parameter one. We give the deduction both from the finite
product formula in \cite{LeanPF} and from
\cite[Theorem~A.1(1)--(3)]{AdelicHodge}. In \cref{lem:qwadelic}
we use restriction and compactness to obtain a single functional
$H$. Thus adjoining a root of $\pi^{p-1}=-p$ leaves unchanged
the value of every tensor defined over the original field.

The second result, \cref{bg:esgeom}, collects the four assertions
of \cite[Lemma~2.2, Proposition~3.3, Corollary~3.4 and
Theorem~4.3]{esGeom} used in the proof of reflection over
$\F_q$ in \cref{sec:erfmirror}. We explain how they follow
also from the spectral comparison and the metric inequalities
in \cite{LeanSG}. In particular, we show how convexity along
segments gives the required inequality for dependent choices of
the endpoints.

The Lean sources \cite{LeanPF,LeanSG} accompany \cite{ERH}.
They give an alternative source for the tensor results just
cited. The proofs in this paper use neither the conclusion of
\cite[Theorem~1.1]{ERH} nor its intermediate arithmetic estimates
as premises. The deduction of \cref{thm:main} is complete before
Appendices~\ref{app:height} and~\ref{ds:curve}.
The latter uses the additional result
\cite[Theorem~1.1]{esGeom} over the algebraic closure of the
constant field.
\end{para}

\begin{para}\label{intro:scope}
For a fundamental discriminant $d_\chi\ne1$, put
$K=\Q(\sqrt{d_\chi})$ and $\chi(n)=\bigl(\tfrac{d_\chi}{n}\bigr)$.
The Euler factors at split, inert and ramified primes give
\begin{equation}\label{eq:factor}
                    \zeta_K(s)=\zeta(s)L(s,\chi).
\end{equation}
In fact, with $x=p^{-s}$, the respective factors on both sides
are $(1-x)^{-2},(1-x^2)^{-1},(1-x)^{-1}$. The identity continues
from $\Re(s)>1$. Thus the conclusion of \cref{thm:main} for
primitive characters also follows from OpenAI's theorem for
Dedekind zeta functions \cite[Theorem~1.1]{ERH}.

Degree two has a further advantage for our purpose.
At every unramified prime $p$ the two numbers
$(1+\chi(p))/2$ and $(1-\chi(p))/2$ are the indicators of
the split and the inert primes, respectively. We can therefore read the
prime sums needed for the arithmetic argument directly from
the sum and difference of two Weil pairings, after separating
the higher prime powers (\cref{prop:mixed}).

Starting from \cref{bg:A1,bg:esgeom}, we give the arithmetic
argument in detail. The use of multiplicity at the finite places, the reflection
argument and the construction of independent digits follow
\cite{ERH}. The intermediate estimates are proved below.
Our purpose is to identify the arithmetic question left by the
intersection formula, to express it in terms of the primes in
the explicit formula, and to trace the consequence of the
arithmetic comparison for the two geometric realizations.
\end{para}
\begin{thm}[Positivity]\label{intro:positivity}
Let $\xi$ be as in \cref{intro:weilform}. Then the following hold.
\begin{enumerate}[(i)]
\item One has $\mathcal W_\xi(f,f)>0$ for every nonzero
$f\in C_c^\infty(\R)$.
\item In the realization of \cref{thm:verticalmodel} the involution
$\iota^*$ acts trivially on the completed space of exceptional
classes, and
$\mathcal W_\xi(f,g)=-D_f\cdot\overline{D_g}$ for all
$f,g\in C_c^\infty(\R)$.
\item On the surfaces $S_N$ one has
$\|(I-L_N)a\|<\|(I+L_N)a\|$ for every $N$ and every nonzero $a$.
\end{enumerate}
\end{thm}

\begin{para}
The first assertion follows from \cref{thm:strict}. For (ii),
\cref{intro:index,thm:verticalmodel} show that the $(-1)$-eigenspace
is zero, so that the involution can be omitted in the intersection
formula (\cref{cor:weilspace}). For (iii) use the positive
definiteness of $H_N$ in \cref{intro:cells}(ii) and the difference
of squares above. This argument also explains why the involution
can be omitted in (ii) even though the two branches in (iii)
remain distinct.
\end{para}

\begin{para}\label{intro:secondindex}
There is a second index theorem, for the tensors themselves.
Using \cref{bg:A1}, we associate to each nonzero
tensor $T$ a class $E_T$, additive under tensor products, and
realize its mixed intersections by a single family of measures
(\cref{hilaw,hisurface}). If $q$ splits into two principal prime
ideals, that is, prime ideals each generated by one element,
write them as $(\alpha)$ and $(\sigma\alpha)$, where $\sigma$ is
the nonidentity automorphism of $K$. The classes of
$\operatorname{diag}(1,\alpha)$ and
$\operatorname{diag}(1,\sigma\alpha)$, as the distance between
their two indices varies, give the two branches of the
intersection formula (\cref{prop:splitclasses}). Here again
the involution exchanges the branches. The index theorem
controls the ordinary self-intersection. The mixed
intersection still requires the arithmetic argument.
\end{para}

\subsection{Weil's argument and the proof of positivity}\label{intro:outline}
\begin{para}\label{intro:curve}
Let us recall the geometric situation that we imitate. Let $C$ be a
smooth projective geometrically connected curve of genus $g$ over a
finite field $\F_q$. On the surface $C\times C$, over an algebraic
closure of $\F_q$, let $V$ and $H_0$ be a vertical and a horizontal
fiber, and let $\Gamma_i$ be the graph of the $q^i$-power Frobenius
morphism. The classes
\[
          Z_i=q^{-i/2}(\Gamma_i-H_0-q^iV)\qquad(i\ge0)
\]
are orthogonal to both fibers, hence to the ample class $H_0+V$.
By the Hodge index theorem the negative of the intersection pairing
is positive definite, modulo numerical equivalence, on such
classes. On the other hand
\[
 -Z_i\cdot Z_j=q^{-k/2}\big(1+q^k-\#C(\F_{q^k})\big)
 \qquad(k=|i-j|>0),
\]
and $-Z_i\cdot Z_i=2g$. Apply the Cauchy--Schwarz inequality to $Z_0$
and $Z_k$. Since each has squared norm $2g$, the absolute value of
their inner product is at most $2g$. Multiplying by $q^{k/2}$ gives
\[
  \big|\#C(\F_{q^k})-1-q^k\big|\le 2gq^{k/2}.
\]
This formulation of Weil's argument is recalled in
\cref{sec:two}. See \cite{Weil48,MT,Grot58}.
\end{para}

In his letter of 1940 to his sister Simone, Weil \cite{WeilLetter}
described the analogy between number fields and function fields.
In the present example the first question is how to advance a
correspondence by one step. On a curve we compose with Frobenius.
For the pairing over $\Q$ we translate the test by $\log n$.
The two reciprocal factors in \cref{intro:branch} cancel in a
mixed intersection when both tests are translated.

\begin{center}\readingtable
\begin{tabular}{@{}p{.45\linewidth}@{\hspace{.04\linewidth}}p{.51\linewidth}@{}}
\toprule
On the square of a curve & On the arithmetic side\\
\midrule
Graph of a Frobenius power & Pullback by $X\mapsto X^n$ for a prime power $n$\\
Subtract the two fiber classes & Separate the two components of $Z(f)$\\
Intersection of graphs & Mixed entry of the explicit formula\\
Restriction to successive jets & Conditions on coefficients modulo powers of a prime\\
Degree of the zero divisor & Sum of local contributions bounded by a height\\
Sign from the Hodge index theorem & Sign after the comparison on a common tensor\\
\bottomrule
\end{tabular}
\end{center}

Suppose one of the pairings has a negative direction. By
\cref{intro:index,prop:mixed,lem:esbands} there is an excess of
split or inert primes in certain intervals, simultaneously for
many dilations. The argument of Stepanov \cite{Stepanov} and
Bombieri \cite{BombieriCurve} suggests counting each point with
a high multiplicity. Here the multiplicity $m$ turns an excess
of $m^{-1+\delta_1}$ into $m^{\delta_1}$, where $\delta_1>0$ is
fixed. The main term on each side is $\tfrac12m\log q$.
Comparison at all places then gives an upper bound $o(1)$
per output for the increase remaining after one has accounted
for the input residues. On the other hand, independent choices
of digits beyond the first $m$ give an increase of order at
least $\sqrt{\log m}$. We give the precise deduction immediately
after the definition of the common tensor in \cref{sec:esdata}.

\begin{para}\label{intro:related}
Three earlier approaches to Weil's pairing are particularly
relevant here. First, Bombieri \cite[Theorem~3]{BombieriW} studied
Weil's quadratic functional for $\zeta$ on functions supported
in a fixed finite union of bounded closed intervals in $(0,\infty)$. He proved that its infimum
on the $L^2$ unit sphere is attained. For a finite multiset of
ordinates invariant under conjugation and change of sign, his Theorems~8 and~9 count
the negative eigenvalues of a matrix and of an integral operator
by the distinct nonreal conjugate pairs. In \cref{intro:index}
we keep the full sum over zeros and allow the support of the
test functions to vary. In \cref{intro:cells} we recover this
same index by increasing the number of blowups, and determine
the growth exponents of the individual negative eigenvalues.

Second, under the Riemann hypothesis for $\zeta$, Suzuki
\cite[Theorem~1.1]{SuzukiZ} identifies the completion for Weil's
pairing with a de Branges space, a Hilbert space of entire
functions. See also \cite[\S8]{SuzukiS} for his treatment of the
quadratic form by means of a continuous kernel. Over a finite
field Suzuki \cite[\S\S8--9]{SuzukiC} expresses the pairing using
the Rosati trace pairing on endomorphisms of the Jacobian and
identifies translation by $\log q$ with normalized Frobenius.
Here the Jacobian parametrizes divisor classes of degree zero
on the curve. The Rosati involution is the adjoint defined by
its principal polarization. Our formula \eqref{eq:curveintersection}
keeps the correspondences on $C\times C$.
Finally, Connes, Consani and Marcolli
\cite[\S\S2.3--2.4, 6--7]{CCM} compare correspondences on a curve
with the geometry of the ad\`ele class space. In their approach
the explicit formula is a trace formula and the sign question
concerns a trace pairing. The question we pursue here is how to
read the individual terms of the explicit formula on an ordinary
arithmetic surface. In particular, the formula for $B_N(n)$
in \cref{intro:cells} specifies the contribution of each prime
power to each mixed intersection.
\end{para}

\subsection{Notation and organization}\label{intro:notation}
We use natural logarithms and Hermitian forms linear in the first
entry. Our Fourier transform is that of \cref{intro:weilform}.
We put $g^*(x)=\overline{g(-x)}$, $T_tf(x)=f(x-t)$ and
$x_+=\max(x,0)$. The function $\one$ denotes an indicator.
Integration on the circle uses $d\theta/2$, so that the width of
a segment is its length. We call a tensor \emph{placed} if
each of its indices has been assigned to a point of the plane. We put $H(0)=J(0)=-\infty$.
\begin{center}\readingtable
\begin{tabular}{@{}p{.272\linewidth}@{\hspace{.025\linewidth}}p{.70\linewidth}@{}}
\toprule
Notation & Meaning\\
\midrule
$\xi,\rho=\tfrac12+i\gamma$ & Completion and a zero. The ordinate $\gamma$ may be complex.\\
$\mathcal W_\xi$, $H_N$ & Weil's pairing and its matrix on $\phi_1,\ldots,\phi_{N-1}$.\\
$K,\chi$ & Quadratic field and associated primitive character.\\
$q,(\alpha)$ & In the arithmetic argument, a split auxiliary prime and a principal prime above it. On curves $q$ is the cardinality of the field.\\
$O,D$ & $(0,0),(1,0)$ in the plane of positions.\\
$h_U,W(U)$ & Support function and half the perimeter of the convex hull of $U$.\\
$H,\mathfrak p,J$ & Functionals in characteristic zero, at a finite place and over its residue field.\\
$\ell,c_*$ & $\log q$ and $\tfrac12\log q$.\\
$\delta,\delta_1,m$ & $0<\delta<10^{-3}$, $\delta_1=\delta/1000$ and a power of $q$ of order $X^{1/2-\delta}$.\\
$N$ & Surface parameter in \cref{sec:two}, then $\lfloor m^{1+2\delta_1}\rfloor$ in the digit construction.\\
\bottomrule
\end{tabular}
\end{center}
For the conventions local to a section see the
\hyperref[guide:glossary]{glossary} and the \hyperref[guide:index]{subject index}.

Part I gives the two intersection formulas and the implication from
a negative direction to a surplus of primes. Part II constructs
the tensor classes and defines the two quantities to be compared.
Part III first deduces the arithmetic assertion from the two
estimates and then proves them. The analytic facts used in Part I
are in Appendix~\ref{app:analytic}. The comparison over a curve
in \cref{prop:curvefull,prop:wholeintersection} can be read directly after \cref{sec:two}.

\clearpage
\subsection*{How the proof is organized}
\phantomsection\label{diagram:proof}
The arrows in the diagram indicate the main implications.
The left column bounds an increase for every admissible family.
The right column constructs a family on which the same increase
is too large. The middle column supplies the surplus of primes
needed on the left.

\begin{center}
\begin{tikzpicture}[x=.309\linewidth,y=1cm,
 every node/.style={align=center,font=\small,inner sep=2pt,text width=.29\linewidth},
 flow/.style={->,>=stealth,line width=.5pt}]
\node (a) at (0,0) {\textbf{Adelic comparison}\\\cref{bg:A1}};
\node (b) at (1,0) {\textbf{Explicit formula}\\\cref{prop:primeweil}};
\node (c) at (2,0) {\textbf{Spectral geometry}\\\cref{bg:esgeom}};
\node (d) at (0,-1.5) {One functional for all fields\\\cref{lem:qwadelic}};
\node (e) at (1,-1.5) {Negative direction and a zero\\\cref{cor:fullindex}};
\node (f) at (2,-1.5) {Observations and reflection\\\cref{sec:erfreads,sec:erfmirror}};
\node (g) at (0,-3.2) {Multiplicity and the sum over places\\\cref{thm:qwsector}};
\node (h) at (1,-3.2) {Surplus for the same dilations\\\cref{lem:esbands}};
\node (i) at (2,-3.2) {Independent digits\\\cref{thm:edgdigit}};
\node (j) at (.21,-5.04) {\textbf{Upper bound}\\\cref{prop:esupper}};
\node (k) at (1.79,-5.04) {\textbf{Lower bound}\\\cref{prop:esassembly}};
\node (l) at (1,-6.57) {\textbf{Positivity}\\\cref{thm:finalsign}};
\node (m) at (1,-7.89) {\textbf{Quadratic case}\\\cref{thm:main}};
\foreach \from/\dest in {a/d,b/e,c/f,d/g,e/h,f/i,g/j,h/j,i/k,j/l,k/l,l/m}
  \draw[flow] (\from.south)--(\dest.north);
\end{tikzpicture}
\end{center}

The middle column is read under the assumption that the form has a
negative direction. The bands constructed there satisfy both a
regularity condition and an inequality for primes. The construction
on the right uses only regularity. Thus the contradiction proves
the sign without having to produce primes with the prescribed
excess independently.

\subsection*{Acknowledgments}
The author thanks \mbox{%
\BeginAccSupp{method=pdfstringdef,unicode,ActualText={George-Cătălin Țurcaș}}%
George-C\u{a}t\u{a}lin~\textcommabelow{T}urca\textcommabelow{s}%
\EndAccSupp{}}
for coordinating a review of the main arguments by several AI
agents and for his helpful comments and suggestions.

\subsection*{Disclosure}
The author conceived the project, formulated its principal
mathematical questions and directed the investigation.
ChatGPT (OpenAI) played a substantial role in developing the
mathematical arguments, working out the proofs and drafting the
manuscript. Claude (Anthropic) helped reorganize the exposition
and check the references. The author edited the manuscript and
takes responsibility for its contents.

\division{I}{Weil's pairing and intersections}
A pair of distinct zeros interchanged by reflection across the
critical line contributes one negative square.
It is less evident that a test function can detect that square
in the presence of all the other zeros. We first prove this
assertion on the full test space. We then exhibit finite
spaces on which the pairing can be computed from the prime
powers and show how the negative directions appear on these
spaces. Finally, we ask what the existence of one such direction
would imply about the prime ideals of a quadratic field.

The arguments in Part I do not use the tensor comparison.
We include the definitions and the two tensor results at the end of
\cref{sec:background} for later use. A reader may postpone
them until Part II. The analytic preliminaries are collected
in Appendix~\ref{app:analytic}.

\section{Background}\label{sec:background}

We collect the conventions needed in the three parts of the paper.
For Weil's pairing the choice of the Fourier transform and the
normalization of intersections are particularly important.
For tensors we start with matrices and explain in turn how one
records several functions, how one measures the effect of
recording a function at a new point, and how congruences enter
this measurement.
\subsection{Quadratic characters and quadratic fields}\label{bg:characters}

\begin{para}
A \emph{Dirichlet character} modulo an integer $M\ge1$ is a
homomorphism from $(\Z/M\Z)^\times$ to $\C^\times$, extended to a
function $\chi$ on $\Z$ by $\chi(n)=0$ when
$\gcd(n,M)>1$. It is \emph{induced} by a character $\chi^*$ modulo
a divisor $M^*$ of $M$ if $\chi(n)=\chi^*(n)$ for all $n$ prime to
$M$. It is \emph{primitive}, of \emph{conductor} $M$, if it is
induced by no character modulo a proper divisor of $M$. It is
\emph{quadratic} if it takes real values and is not identically
one on the integers prime to $M$. Its
$L$-function is
\[
 L(s,\chi)=\sum_{n\ge1}\chi(n)n^{-s}
          =\prod_p\big(1-\chi(p)p^{-s}\big)^{-1}\qquad(\Re(s)>1).
\]
A \emph{fundamental discriminant} is the discriminant of a quadratic
field. The primitive quadratic characters correspond bijectively to
the discriminants of quadratic fields. To a character $\chi$ of conductor
$D_\chi$ corresponds the discriminant $d_\chi$ with
$|d_\chi|=D_\chi$ whose sign is $\chi(-1)$. Let
$K=\Q(\sqrt{d_\chi})$. A prime $p$ splits in $K$, remains prime, or
ramifies according as $\chi(p)$ is $1$, $-1$ or $0$. Indeed the three cases give, respectively,
two primes of norm $p$, one prime of norm $p^2$, and one prime of
norm $p$. Here the norm of a prime ideal is the cardinality of
its residue field. Comparing Euler factors gives
\eqref{eq:factor}. The field $K$ is real if $\chi(-1)=1$ and
imaginary if $\chi(-1)=-1$. For these facts see
\cite[Chapters~5 and~6]{Davenport}. The proofs of what we use are
given in \cref{app:analytic}.
\end{para}

\begin{para}
The completion $\xi$ of \cref{intro:weilform} is entire, real on
the real axis, and satisfies $\xi(1-s)=\eta\xi(s)$ for a sign
$\eta$. It has infinitely many zeros, all in $0<\Re(s)<1$, and
\[
           \sum_\rho m_\rho(1+|\rho|^2)^{-1}<\infty ,
\]
where $\rho$ runs over the distinct zeros and $m_\rho$ is the
multiplicity. See \cite[Chapters~8--9 and~12--16]{Davenport}, and
\cref{app:continuation,app:pairing} for the proofs.
\end{para}

\begin{para}\label{bg:places}
Let $F$ be a number field. We call $F$ \emph{totally imaginary} if it has
no real embedding. Its ring of integers consists of the elements
satisfying a monic polynomial over $\Z$.
A \emph{place} $v$ of $F$ is an
equivalence class of nontrivial absolute values on $F$. The finite
places correspond to the nonzero prime ideals of the ring of
integers, and the infinite places to the embeddings of $F$ in $\C$
up to complex conjugation. Let $v_0$ be the place of $\Q$ below
$v$, and let $F_v$ and $\Q_{v_0}$ be the completions. We always use
the absolute value $\lvert\cdot\rvert_v$ on $F_v$ which extends the usual
absolute value of $\Q_{v_0}$, so that $|p|_v=1/p$ if $v$ lies above
a prime $p$, and we put
\[
            n_v=\frac{[F_v:\Q_{v_0}]}{[F:\Q]} .
\]
The sum of the $n_v$ over the places above a given $v_0$ is one.
The \emph{product formula} is the identity
\[
   \sum_v n_v\log|c|_v=0\qquad(c\in F,\ c\ne0),
\]
where the sum is over all places of $F$ and only finitely many
terms are nonzero \cite[Chapter~III, Proposition~1.3]{Neukirch}. An element $c$ of $F$ is \emph{integral at} a finite place $v$ if $|c|_v\le1$.
These elements form a discrete valuation ring. Its maximal ideal
consists of the elements with $|c|_v<1$. A generator of this ideal
is a \emph{uniformizer}, and the quotient by the ideal is the
\emph{residue field}. The order of a nonzero element is the
exponent of a uniformizer in its factorization as a power of
the uniformizer times a unit.

Suppose that $F$ is a Galois extension of $\Q$ and that $v$ is a
finite place of $F$ above a prime $p$ which is unramified in $F$.
The \emph{Frobenius element} of $v$ is the unique element
$\operatorname{Frob}_v$ of the Galois group such that
$\operatorname{Frob}_v(x)\equiv x^p$ modulo the prime ideal of $v$,
for every integer $x$ of $F$. For the quadratic field $K$ it is
the identity if $p$ splits and the nontrivial automorphism if $p$
remains prime.
\end{para}

\subsection{Hermitian forms and Weil's pairing}\label{bg:weil}

\begin{defn}
Let $B$ be a Hermitian form on a complex vector space $V$, linear in
the first entry. A subspace $N$ of $V$ is \emph{negative definite}
for $B$ if $B(x,x)<0$ for every nonzero $x\in N$. The
\emph{negative index} of $B$ is the supremum of the dimensions of
the negative definite subspaces. It is a nonnegative integer or
infinity. The \emph{positive index} is the negative index of $-B$.
The \emph{radical} is the space of $x$ for which $B(x,y)=0$
for every $y$. The form $B$ is \emph{positive semidefinite} if
$B(x,x)\ge0$ for all $x$, that is, if its negative index is zero.
\end{defn}

\begin{lem}\label{bg:index}
Let $B$ be a Hermitian form on a complex vector space $V$.
\begin{enumerate}[(i)]
\item If\/ $V_0$ is a subspace of finite codimension $c$ in $V$ and $B$
is positive semidefinite on $V_0$, then the negative index of\/ $B$ is
at most $c$.
\item If\/ $V=\C^n$ and $B$ is given by a Hermitian matrix, the
negative index of\/ $B$ is the number $n_-(B)$ of strictly negative
eigenvalues of this matrix, counted with multiplicity.
\item The negative index of the restriction of\/ $B$ to a subspace is
at most the negative index of\/ $B$.
\end{enumerate}
\end{lem}

\begin{proof}
For (i), let $N$ be a negative definite subspace. If $\dim N>c$,
the intersection $N\cap V_0$ contains a nonzero vector $x$, since
$V_0$ has codimension $c$. Then $B(x,x)<0$ because $x\in N$ and
$B(x,x)\ge0$ because $x\in V_0$, a contradiction. Hence
$\dim N\le c$.

For (ii), choose an orthonormal basis of eigenvectors of the
matrix. The span of the eigenvectors with negative eigenvalues is
negative definite and has dimension $n_-(B)$, so the negative index
is at least $n_-(B)$. The
span of the remaining eigenvectors has codimension $n_-(B)$, and $B$
is positive semidefinite on it. By (i) the negative index is at
most $n_-(B)$. Assertion (iii) is
immediate from the definition.
\end{proof}

\begin{para}
We write $C_c^\infty(\R)$ for the space of smooth compactly
supported complex functions on the real line. The convolution of
two such functions is $(f*g)(x)=\int_\R f(y)g(x-y)\,dy$. With the
Fourier transform $\widehat f(z)=\int_\R f(x)e^{izx}\,dx$, defined
for all complex $z$, and with $g^*(x)=\overline{g(-x)}$, the
transform of $f*g^*$ at $z$ is
$\widehat f(z)\overline{\widehat g(\overline z)}$. Thus Weil's
pairing $\mathcal W_\xi(f,g)$ of \cref{intro:weilform} depends only on
$f*g^*$, and is the sum of the values of the transform of $f*g^*$
at the numbers $\gamma$, with multiplicities.

For clarity, two integrations by parts give
$|\widehat f(z)|\ll_f (1+|z|)^{-2}$ for $|\Im(z)|\le1/2$.
Indeed the boundary terms vanish, and $|e^{izx}|\le e^{|x|/2}$
on this strip. Use the integral for $f$ when $|z|\le1$ and
that for $f''$ divided by $-z^2$ otherwise. The same estimate
holds for $g$. The summability assertion in \cref{bg:characters}
proves absolute convergence. Interchanging $f$ and $g$ and
replacing $\gamma$ by $\overline\gamma$ conjugates the sum, so
the pairing is Hermitian.

The \emph{explicit formula} expresses this sum in terms of prime
powers. The integrand in the residue calculation is
\[
           \frac{\xi'}{\xi}(s)\,\widehat{f*g^*}\big(-i(s-1/2)\big).
\]
At $s=\rho=1/2+i\gamma$ its residue is exactly the corresponding summand.
Integrating around a rectangle, using the functional equation on
the left and expanding the Euler product on the right gives the
formula. We state
and prove it in \cref{prop:primeweil}. The observation that the
Riemann hypothesis is equivalent to the positivity of the resulting
functional of $f*f^*$ is due to Weil \cite{Weil52}. For the
functions $\xi$ of this paper it is a special case of
\cref{cor:fullindex}. See also Bombieri \cite{BombieriW}.
\end{para}

\subsection{The Hodge index theorem}\label{bg:hodge}

\begin{para}
Let $S$ be a smooth projective surface over an algebraically closed
field. To two divisors $A$ and $B$ on $S$ is attached their
\emph{intersection number} $A\cdot B$, an integer. It is symmetric
and bilinear, it depends only on the linear equivalence classes of
the divisors, and for two distinct irreducible curves it is the
number of their common points counted with multiplicity. Two
divisors are \emph{numerically equivalent} if they have the same
intersection number with every divisor. The group
$\operatorname{Num}(S)$ of divisors modulo numerical equivalence is
free of finite rank. A divisor is \emph{ample} if a positive
multiple of it is a hyperplane section for some projective
embedding of $S$. See \cite[Chapter~V, \S1]{Hartshorne}.
\end{para}

\begin{thm}[Hodge index theorem {\cite[Chapter~V, Theorem~1.9]{Hartshorne}}]\label{bg:hodgeindex}
Let $H$ be an ample divisor on $S$, and let $A$ be a divisor with
$A\cdot H=0$ which is not numerically equivalent to zero. Then
$A\cdot A<0$.
\end{thm}

\begin{lem}\label{bg:gram}
Let $H$ be an ample divisor on $S$ and let $A_1,\ldots,A_n$ be
divisors with $A_i\cdot H=0$ for all $i$. Then the Hermitian form
\[
 (a,b)\longmapsto-\Big(\sum_ia_iA_i\Big)\cdot
                        \Big(\sum_j\overline{b_j}A_j\Big)
\]
on $\C^n$ is positive semidefinite. Its value at $(a,a)$ vanishes
only if the class of\/ $\sum_ia_iA_i$ in
$\operatorname{Num}(S)\otimes_\Z\C$ is zero.
\end{lem}

\begin{proof}
Let $M$ be the subgroup of $\operatorname{Num}(S)$ of the classes
orthogonal to $H$. It is free of finite rank, and by
\cref{bg:hodgeindex} the integral quadratic form $Q(A)=-A\cdot A$
is positive at every nonzero element of $M$. The same holds on
$M\otimes\Q$, by homogeneity. Extend $Q$ to the real vector space
$M\otimes\R$. There $Q$ is nonnegative, because $Q$ is continuous
and $M\otimes\Q$ is dense. Suppose that $Q(x)=0$ for some
$x\in M\otimes\R$. By the Cauchy--Schwarz inequality for the
nonnegative form $Q$, the vector $x$ is orthogonal to all of
$M\otimes\R$. Thus $x$ lies in the kernel of the Gram matrix of $Q$
in a basis of $M$. This matrix has rational entries, so its kernel
is spanned by vectors with rational coordinates. Such a vector $y$
satisfies $Q(y)=0$ and belongs to $M\otimes\Q$, hence $y=0$.
Therefore $x=0$, and $Q$ is positive definite on $M\otimes\R$. For
a complex combination write $\sum_ia_iA_i=x+iy$ with
$x,y\in M\otimes\R$. The value of the Hermitian form at $(a,a)$ is
$Q(x)+Q(y)$, which is nonnegative and vanishes only if $x=y=0$.
\end{proof}

\begin{para}
The lemma is used as follows. Let $C$ be a smooth projective
geometrically connected curve over a finite field $\F_q$, and take
for $S$ the product of $C$ with itself, over an algebraic closure
of $\F_q$. The sum of a vertical and a horizontal fiber is ample.
The graph of the $q^i$-power Frobenius morphism, corrected by
suitable multiples of the two fibers, is orthogonal to this ample
class, and \cref{bg:gram} gives the positivity which implies the
Riemann hypothesis for $C$. This is the argument of
\cite{MT,Grot58}, and we carry it out in \cref{sec:two}. The
earlier proof of Weil \cite{Weil48} used his theory of
correspondences. The argument of Stepanov \cite{Stepanov} and
Bombieri \cite{BombieriCurve} uses a dimension estimate for
functions with prescribed poles and the high orders of vanishing
obtained from Frobenius. We give the local calculation in
\cref{sec:two}. It is the model for the multiplicities in the
arithmetic argument.
\end{para}

\subsection{Vertical divisors on an arithmetic surface}\label{bg:vertical}

\begin{para}
By an \emph{arithmetic surface} we mean a regular integral scheme
of dimension two with a flat projective morphism to
$\operatorname{Spec}\Z$. For Weil's pairing we use the projective line
$\mathbb P^1_\Z$ and its blowups at closed points. For the tensor
comparison in \cref{hisurface} we also allow the ring of integers
of a number field as base. Fix a prime $p$ and an arithmetic
surface $\mathcal X$. The \emph{fiber} of $\mathcal X$ over $p$ is
the divisor of the function $p$. It is a sum $\sum_ib_iC_i$ of
irreducible curves $C_i$, the components of the fiber, with positive
multiplicities $b_i$. A divisor is \emph{vertical} over $p$ if it is
a combination of the $C_i$.

Let $C$ and $C'$ be two distinct components. At a point $x$ of
their intersection let $f$ and $f'$ be local equations, and let
$i_x(C,C')$ be the length of the quotient of the local ring at $x$
by the ideal $(f,f')$. We put
\[
     C\cdot C'=\sum_{x\in C\cap C'}i_x(C,C')\,\log\#k(x),
\]
where $k(x)$ is the residue field at $x$. Thus a transversal
intersection at a point rational over $\F_p$ contributes $\log p$.
The self-intersection numbers are defined by the requirement that
the whole fiber have intersection number zero with each $C_j$:
\[
     b_j\,C_j\cdot C_j=-\sum_{i\ne j}b_i\,C_i\cdot C_j .
\]
This requirement expresses the fact that the fiber is the divisor
of a function. The resulting symmetric bilinear form on the
vertical divisors over $p$, extended to real or complex
coefficients, is the \emph{intersection pairing}. For complex coefficients the associated Hermitian form is
$A\cdot\overline B$. For the intersection theory of arithmetic
surfaces see \cite[\S\S9.1--9.2]{Liu}. We include the factor
$\log p$ in the intersection number over $p$.
\end{para}

\begin{lem}
For a vertical divisor $A=\sum_i a_i C_i$ with complex coefficients,
\[
 -A\cdot\overline A
   =\sum_{i<j}b_i b_j(C_i\cdot C_j)
            \left|\frac{a_i}{b_i}-\frac{a_j}{b_j}\right|^2 .
\]
In particular, if the fiber is connected, equality to zero holds
precisely for multiples of the whole fiber.
\end{lem}

\begin{proof}
For a fixed $i$, the coefficient of $|a_i|^2$ on the right is
$\sum_{j\ne i}(b_j/b_i)(C_i\cdot C_j)=-C_i\cdot C_i$ by the
relation defining self-intersection. The two cross terms for
$i<j$ are $-(a_i\overline{a_j}+a_j\overline{a_i})(C_i\cdot C_j)$.
This gives the identity. Each summand is nonnegative, and
$C_i\cdot C_j>0$ precisely when the distinct components meet.
Thus equality forces the ratios $a_i/b_i$ to agree on intersecting
components. In a connected fiber any two components are joined by
a chain of such intersections, so all ratios agree. Conversely
equal ratios make every summand zero.
\end{proof}
\begin{para}\label{bg:blowup}
Let $x$ be a closed point of $\mathcal X$ in the fiber over $p$,
with residue field $\F_p$, and let
$\pi\colon\mathcal X'\to\mathcal X$ be the blowup of $x$. Then
$\mathcal X'$ is again an arithmetic surface. The inverse image of
$x$ is a curve $E$, isomorphic to the projective line over $\F_p$,
called the \emph{exceptional curve}. If $C$ is a component of the
fiber, its \emph{strict transform} is the closure in $\mathcal X'$
of the inverse image of $C\setminus\{x\}$, and its \emph{total
transform} $\pi^*C$ is its inverse image as a divisor. For a
component $C$ which passes through $x$ and is regular there, the
total transform is the sum of the strict transform and of $E$. One
has
\[
    E\cdot E=-\log p,\qquad \pi^*A\cdot E=0,\qquad
    \pi^*A\cdot\pi^*B=A\cdot B
\]
for all vertical divisors $A,B$ on $\mathcal X$. For the first equality, the exceptional curve is the
projective line of tangent directions at $x$, with normal bundle
$\mathcal O(-1)$. In local parameters the two affine charts of the
blowup have coordinates given by one parameter and the ratio of
the other to it. The two local equations of $E$ thus differ by
this ratio, giving the conormal bundle $\mathcal O(1)$.
The degree of the normal bundle, multiplied by $\log p$, is
$-\log p$. For the other two equalities the projection formula
gives $\pi^*A\cdot E=A\cdot\pi_*E=0$, since $E$ maps to a point,
and $\pi^*A\cdot\pi^*B=A\cdot\pi_*\pi^*B=A\cdot B$, since each
strict transform maps birationally onto its component and the
other terms are exceptional.

The surfaces in \cref{sec:surface} are obtained from
$\mathbb P^1_\Z$ by repeatedly blowing
up a point in which two components of the fiber meet, or in which a
component meets one of the sections $X=0$ and $X=\infty$. On these
surfaces the components of the fiber over $p$, other than the
strict transform of the original fiber, span a space on which the
intersection pairing is negative definite, because the whole fiber
is not in this span. All that we need about these surfaces is
verified directly in \cref{sec:surface}.
\end{para}

\subsection{Tensors with indices at points of the plane}\label{bg:tensors}

\begin{para}
Consider two functions on a finite set. If we know the values
of both, we can form their sum. If we can act on the two values
only separately, this operation need no longer be available. We
keep track of this distinction by assigning a point of the plane
to each index of a tensor. Indices at the same point may be used
together in a linear map. Those at different points must be
treated separately.

The underlying notion of restriction goes back to Strassen
\cite{Strassen}. We use the geometry of tensors with prescribed
positions developed in \cite{esGeom} and its arithmetic form in
\cite{ATG,AdelicHodge}. For an introduction by way of examples
see \cite[\S\S2.4--2.5]{ERH}.
\end{para}

\begin{defn}\label{bg:tensor}
Let $R$ be a commutative ring. Fix finite nonempty sets
$I_1,\ldots,I_a$, called \emph{alphabets}, and points
$x_1,\ldots,x_a$ of the real plane $\R^2$. In the chosen bases a \emph{tensor} over $R$ with these
alphabets and positions is specified by its \emph{coefficient
array} $A=(A_{\mathbf i})$ of elements of $R$,
indexed by the tuples $\mathbf i=(i_1,\ldots,i_a)$ with
$i_j\in I_j$. We say that the $j$-th index is \emph{at} the point
$x_j$. The elements $A_{\mathbf i}$ are the \emph{entries}.
\phantomsection\label{guide:support}In these bases the \emph{support}
of the tensor is the set of tuples $\mathbf i$ with
$A_{\mathbf i}\ne0$ \cite[Definition~2.1]{CVZ}. All the
alphabets at one point are grouped into a single alphabet, their
Cartesian product. An index whose alphabet has one element may be
inserted at any point or removed. The \emph{unit} is the tensor
without indices and with entry $1$.
\end{defn}

\begin{para}
Equivalently, a tensor is a polynomial
$\sum_{\mathbf i}A_{\mathbf i}\prod_jZ_{j,i_j}$ which is linear in
each of the blocks of variables $(Z_{j,i})_{i\in I_j}$. This is the
form \eqref{eq:qzpoly} in which tensors enter the paper. A tensor
with all its indices at one point is a vector. A tensor with
indices at two points is a matrix, with rows indexed by the
alphabet at the first point and columns by the alphabet at the
second. The positions specify the allowed operations on this tensor.
\end{para}

\begin{defn}\label{bg:operations}
Let $T$ be a tensor over $R$ as in \cref{bg:tensor}.
\begin{enumerate}[(i)]
\item Let $x$ be a point, $I$ the alphabet of $T$ at $x$, let $I'$
be another finite nonempty set, and let $M=(M_{i',i})$ be a matrix
over $R$ with rows indexed by $I'$ and columns by $I$. The
\emph{local map} defined by $M$ replaces $T$ by the tensor with
alphabet $I'$ at $x$ whose entry at $i'$ is the sum over $i\in I$
of $M_{i',i}$ times the entry of $T$ at $i$, the other indices
being fixed. A tensor obtained from $T$ by finitely many local
maps, at any points, is a \emph{restriction} of $T$.
\item The \emph{product} $T\otimes T'$ of two tensors has the
alphabets and positions of both, and its entries are the products
of an entry of $T$ and an entry of $T'$.
\item Let $U$ be a finite nonempty set of points containing the
positions of tensors $T_1,\ldots,T_n$. Give each $T_i$ an index
with a one-element alphabet at every point of $U$ at which it has
none. The \emph{direct sum on $U$} of the $T_i$ is the tensor whose
alphabet at each point of $U$ is the disjoint union of the
alphabets of the $T_i$ at this point. Its entry is the entry of
$T_i$ when all the indices belong to the alphabets of the same
$T_i$, and zero otherwise.
\item For $t\ge0$ the tensor $T[t]$ has the entries of $T$ and the
positions $tx_1,\ldots,tx_a$.
\end{enumerate}
\end{defn}

\begin{examplex}\label{bg:examples}
(1) For a matrix with its two indices at two distinct points, the
local maps are the multiplications by matrices on the left and on
the right. Over a field, a matrix of rank $r\ge1$ and the identity
matrix of size $r$ are restrictions of one another. Indeed,
invertible row and column operations reduce the matrix to a
block equal to the identity and zeros elsewhere. We may project
away the zero rows and columns. Conversely, adjoining zero rows
and columns and undoing the invertible operations recovers the
matrix.

(2) Let $U$ be a finite nonempty set of points and $d\ge1$ an
integer. The direct sum on $U$ of $d$ copies of the unit is the
tensor $\Delta_U(d)$ with alphabet $\{1,\ldots,d\}$ at every point
of $U$, with entry $1$ when all its indices are equal and $0$
otherwise. We call it a \emph{shared index} of size $d$ on $U$.
For two points it is the identity matrix. A tensor with positions
in $U$ is a restriction of $\Delta_U(d)$ if and only if it is a sum
of $d$ products of vectors, one vector at each point.
Indeed a local map sends the $i$-th basis vector to the $i$-th
column of its matrix. The common index $i$ gives the product of
these columns, and summing over $i$ gives the asserted expression.
Conversely the vectors in such an expression can be taken as the
columns of the local maps. For a nonzero tensor the least such
$d$ is its \emph{rank}. The zero tensor has rank zero.

(3) Let $E$ be a finite nonempty set and let $f_1,\ldots,f_a$ be
functions on $E$ with values in finite sets. Fix points
$x_1,\ldots,x_a$. The tensor with alphabet $E$ at the origin $O$,
with the set of values of $f_j$ as alphabet at $x_j$, and with
entry $1$ at $(e,f_1(e),\ldots,f_a(e))$ for each $e\in E$ and $0$
elsewhere, records the functions $f_j$ at the points $x_j$. To
record a further function $y$ at a point $V$ is to append the
index $y(e)$ at $V$. All the tensors of \cref{sec:esdata} are of
this form. For one function $y$, recorded at a point $V\ne O$, the
tensor is a matrix whose rank is the number of values of $y$.
Its columns are the indicator functions of the nonempty fibers
of $y$. They are independent over every field since their supports
are disjoint.

(4) Take $E=\{0,1\}^2$ and keep the assignment $(a,b)$ at $O$.
Suppose that we wish to append the integer $a+b$ at $x$, keeping
all the old indices. If both $a$ and $b$ are at $x$, the map
\[
       \mathbf e_{(a,b)}\longmapsto \mathbf e_{(a,b,a+b)}
\]
does this, where $\mathbf e_i$ denotes the basis vector indexed
by $i$. It extends linearly over every field.

Suppose instead that $a$ is at $x$ and $b$ at $y$, with $O,x,y$
distinct. Form a matrix with the index at $x$ as row index and
all the other indices together as column index. Every local map
acts on one side of this matrix, so its rank cannot increase.
Initially the two rows have disjoint nonempty supports. After
appending $a+b$ the four pairs $(a,a+b)$ are distinct and their
rows again have disjoint nonempty supports. The required increase
of rank from two to four is therefore impossible by local maps.
\end{examplex}

\begin{para}\label{bg:spectralpoint}
Over a field $k$, and for a fixed finite set $U$ of at least two
points, Strassen \cite{Strassen} studied the functions $F$ from
tensors with positions in $U$ to the nonnegative real numbers which
take the values $0$ and $1$ at the zero tensor and at the unit, do
not increase under restriction, are multiplicative for products
and are additive for direct sums on $U$. Such a function is called
a \emph{spectral point}. The set of these functions is the
\emph{asymptotic spectrum} for $k$ and $U$.
The rank of the matrix obtained from a
tensor by dividing $U$ into two nonempty parts and grouping the
indices in each part is an example. For every spectral point $F$
and every nonzero tensor $T$ one has $1\le F(T)\le\operatorname{rank}(T)$.
Indeed a nonzero entry gives a restriction to a nonzero
scalar, and the reverse bound follows by restriction from the
shared index of size $\operatorname{rank}(T)$, whose value under
$F$ is its size by additivity. Strassen showed that the spectral points detect when a large power
of one tensor is, up to a factor of subexponential size, a
restriction of the same power of another. The form of this result
which we use is recalled in \cref{bg:esgeom}(a).
\end{para}

\begin{defn}\label{bg:width}
Let $U$ be a finite nonempty subset of the plane. Its
\emph{support function} (see \cite[\S1.7]{Schneider}) and the
quantity we call its \emph{width} are
\[
 h_U(P)=\max_{x\in U}x\cdot P,\qquad
 W(U)=\int_{\mathbb S^1}h_U(P)\,\tfrac{d\theta}{2},
\]
where $P=(\cos\theta,\sin\theta)$ and $d\theta$ denotes arc length
on the unit circle. In an integral over directions, the full circle
is understood unless the domain is specified. The factor $1/2$
makes the width of a segment equal to its length.
\end{defn}

\begin{lem}\label{bg:widthlemma}
Let $U$ be a finite nonempty subset of the plane.
\begin{enumerate}[(i)]
\item The width $W(U)$ is one half of the perimeter of the convex
hull of\/ $U$. Here the perimeter of a segment is twice its length,
and the perimeter of a point is zero.
\item The width is unchanged by translations of\/ $U$, it is
multiplied by $t$ under dilation by $t\ge0$, and
$W(U)\le W(U')$ if\/ $U\subseteq U'$.
\item If\/ $g$ is a standard Gaussian vector in the plane, then
$W(U)=\sqrt{2\pi}\,\mathbb E\max_{x\in U}\,x\cdot g$.
\end{enumerate}
\end{lem}

\begin{proof}
The maximum of a linear function on the convex hull of $U$ is
attained at a point of $U$, so we may replace $U$ by the set of
vertices of its convex hull. For a single point $x$ the integral of
$x\cdot P$ over the circle vanishes. Suppose that the hull is a
polygon, possibly a segment traversed in both directions, with
edge vectors $e_1,\ldots,e_n$ in cyclic order. For a unit vector
$P$, the projection of the polygon on the line spanned by $P$ is a
segment of length $h_U(P)+h_U(-P)$, and the projection of the
boundary covers it twice. Hence
$2(h_U(P)+h_U(-P))=\sum_k|e_k\cdot P|$. The integral of
$|e_k\cdot P|$ against $\tfrac{d\theta}{2}$ is $2|e_k|$, since
$\tfrac12\int_0^{2\pi}|\cos\theta|\,d\theta=2$. The integrals
of $h_U(P)$ and of $h_U(-P)$ are equal. This gives
$4W(U)=2\sum_k|e_k|$, which is (i).

In (ii), invariance under translation by $y$ follows from
$h_{U+y}(P)=h_U(P)+y\cdot P$ and the vanishing of the integral of
$y\cdot P$. The other two assertions follow from
$h_{tU}=th_U$ and from $h_U\le h_{U'}$.

For (iii), write $g=|g|P$, where the length $|g|$ and the direction
$P$ are independent, and $P$ is uniformly distributed on the
circle. The expectation of $|g|$ is $\sqrt{\pi/2}$. Since
$\max_{x\in U}x\cdot g=|g|\,h_U(P)$, we get
\[
 \sqrt{2\pi}\,\mathbb E\max_{x\in U}x\cdot g
 =\sqrt{2\pi}\sqrt{\frac\pi2}\cdot\frac1{2\pi}
          \int_0^{2\pi}h_U\,d\theta
 =\frac12\int_0^{2\pi}h_U\,d\theta=W(U).\qedhere
\]
\end{proof}

\begin{defn}\label{bg:functional}
Let $k$ be a field. A \emph{geometric tensor functional} over $k$ is a
function $H$ on the tensors over $k$, with value $-\infty$ at the
zero tensors and real values elsewhere, with the following
properties. We use $\exp(-\infty)=0$ and $\log 0=-\infty$ in
the direct sum rule.
\begin{enumerate}[(i)]
\item It is additive on products, so $H(T\otimes T')=H(T)+H(T')$.
\item For a direct sum on $U$, with $w=W(U)$,
\[
  H\Big(\bigoplus_{U,i}T_i\Big)=
 \begin{cases}
 w\log\sum_i\exp(H(T_i)/w)&\text{if }w>0,\\
 \max_iH(T_i)&\text{if }w=0 .
 \end{cases}
\]
\item It does not increase under local maps, so $H(T')\le H(T)$ if
$T'$ is a restriction of $T$.
\item It is homogeneous of degree one in dilations, so $H(T[t])=tH(T)$
for $t>0$.
\item It is unchanged by multiplication of $T$ by a nonzero
element of $k$.
\end{enumerate}
\end{defn}

\begin{lem}\label{bg:first}
Let $H$ be a geometric tensor functional over a field $k$.
\begin{enumerate}[(i)]
\item The unit has value zero, and the shared index $\Delta_U(d)$
has value $W(U)\log d$.
\item Every nonzero tensor has nonnegative value. A nonzero tensor
with all its indices at one point has value zero.
\item A matrix of rank $r\ge1$ whose two indices are at points a
distance $a$ apart has value $a\log r$.
\item Let $T$ be a nonzero tensor with an index at a point $x$
whose alphabet has $d$ elements, and let $T'$ be the tensor with
the same entries in which this index is at a point $y$. Then
$|H(T')-H(T)|\le|x-y|\log d$.
\end{enumerate}
\end{lem}

\begin{proof}
The unit is its own square, so its value is zero by additivity. The
tensor $\Delta_U(d)$ is the direct sum on $U$ of $d$ units, and
the rule for direct sums gives the value $W(U)\log d$. This also
holds when $W(U)=0$.

Let $T$ be a nonzero tensor, and choose a nonzero entry. The local
maps which, at each point, keep only the corresponding element of
the alphabet turn $T$ into the unit multiplied by this entry. Since
$H$ does not increase under local maps and is unchanged by
scalars, $H(T)\ge0$. If all the indices of $T$ are at one point,
$T$ is a nonzero vector, and it is the image of the unit under the
local map at this point given by the vector. Hence $H(T)\le0$,
which proves (ii).

If $a=0$, both sides of (iii) vanish by (ii). For $a>0$ a
matrix of rank $r$ and the identity matrix of size $r$ are
restrictions of each other, as in \cref{bg:examples}(1). The
identity matrix is the shared index of size $r$ on the two points,
whose width is their distance by \cref{bg:widthlemma}(i). Thus
(iii) follows from (i).

For (iv) there is nothing to prove when $x=y$.
Otherwise form the product of $T$ with the shared index
$\Delta_{\{x,y\}}(d)$. At the point $x$ this product has the given index of $T$ and one
index of the shared index. The local map at $x$ which sends the
pair $(i,j)$ of these two indices to $1$ if $i=j$ and to $0$
otherwise, and which does not affect any other index at $x$,
produces $T'$. Hence $H(T')\le H(T)+|x-y|\log d$. Exchanging the roles of
$x$ and $y$ gives the reverse inequality.
\end{proof}

\begin{examplex}[Coefficients and basis indices]\label{guide:coeff}
Take $E=\{0,q\}$, with $q$ prime, and record $y(e)=e$ at
$D=(1,0)$, keeping the assignment at $O=(0,0)$. Order the rows and columns as $0,q$. First reduce the entries of the matrix modulo
$q$. Next replace the value of $y$ by its residue. These are
different operations,
\[
 \begin{pmatrix}1&0\\0&1\end{pmatrix}_{\!\Z}
 \ \longmapsto\
 \begin{pmatrix}1&0\\0&1\end{pmatrix}_{\!\F_q}
 \ \longmapsto\
 \begin{pmatrix}1\\1\end{pmatrix}_{\!\F_q}.
\]
The middle matrix still has two columns, since $0$ and $q$ name
distinct basis vectors. The second arrow is the linear map at
$D$ sending these two basis vectors to the same vector. The
geometric values of the last two matrices are $\log 2$ and $0$
by \cref{bg:first}. In \cref{sec:esdata} this distinction is what
allows us to keep the exact value of an output in a tensor over
the residue field.
\end{examplex}

\begin{examplex}[Recording an additional copy]
Let $K_i$ be a nonempty polytope in the plane and $V_i$ a
point of the plane. Consider the diagonal tensor of size $d$ on
the vertices of $K_i$. Recording the same index also at $V_i$
changes the value by
\[
 \big(W(K_i\cup\{V_i\})-W(K_i)\big)\log d
   =\log d\int_{\mathbb S^1}
                  (V_i\cdot P-h_{K_i}(P))_+\,\tfrac{d\theta}{2}.
\]
Here and below we compute the width of a polygon using its
vertices. The identity follows by taking the maximum of the old
support function and $V_i\cdot P$. In particular the increase
vanishes for $V_i\in K_i$. For independent indices the tensor is
a product, so these increases add. With $d=q$ their sum is the
upper bound $B_{\rm in}$ in \cref{sec:esdata}. For dependent indices
the same expression gives an upper bound, proved in
\cref{lem:erfreveal}.
\end{examplex}

\begin{para}\label{bg:exist}
The existence of a geometric tensor functional over every field is proved
in \cite[Theorem~1.1]{esGeom}. In the proof of
\cref{thm:main} the geometric tensor functionals come from the adelic
comparison, which we recall next. If $H$ is a geometric tensor functional
over $k$ and $U$ is a finite set of positive width, then
$T\mapsto\exp(H(T)/W(U))$, with the value $0$ at the zero tensor,
is a spectral point for the tensors with positions in $U$. This
follows at once from properties (i), (ii) and (iii). The
conventions for the functionals used in the proofs are fixed in
\cref{sec:qwlocal}.
\end{para}

\subsection{The comparison at the finite places}\label{bg:adelic}

\begin{para}
Let $F$ be a number field, and let $T$ be a nonzero tensor over
$F$. At a finite place $v$ we write $\|T\|_{v,\max}$ for the
maximum of the absolute values $\lvert\cdot\rvert_v$ of the entries of $T$. At
an infinite place we write $\|T\|_{2,v}$ for the Euclidean norm of
the entries, for one embedding at a complex place. We put
\[
        h_\infty(T)=\sum_{v\mid\infty}n_v\log\|T\|_{2,v},
\]
with $n_v$ as in \cref{bg:places}. A tensor, or a matrix, is
\emph{integral at} a finite place $v$ if all its entries are.
\end{para}

\begin{defn}\label{bg:local}
Let $v$ be a finite place of $F$ and let $\lambda>0$. A \emph{local
functional at $v$ of parameter $\lambda$} is a function
$\mathfrak p$ on the tensors over $F$, with value $-\infty$ at the
zero tensors and real values elsewhere, which satisfies (i) and
(ii) of \cref{bg:functional}, which does not increase under local
maps given by matrices integral at $v$, and for which
\[
   \mathfrak p(cT)=\mathfrak p(T)+\lambda\log|c|_v
   \qquad(c\in F,\ c\ne0).
\]
\end{defn}

\begin{para}\label{guide:arithmetic}
For our purposes an
\emph{arithmetic tensor} consists of a tensor over
a number field, the positions of its indices and the chosen bases
in which we take these local norms. A single change of coordinates
over the number field acts at all its places. At a finite place an
integral change of basis with integral inverse preserves every
local value, by applying monotonicity in both directions.

For a nonzero algebraic integer $c$, the product formula gives
\[
   \sum_{v\in S}n_v\big(-\log|c|_v\big)\le h_\infty(c)
\]
for every finite set $S$ of finite places. Indeed, every omitted
finite place contributes a nonnegative term. In the tensor
analog we compare two values of the same tensor. The first cannot
increase under any local map over the field. For the second,
this is required only for maps integral at $v$. The difference of the
two values takes the place of $-\log|c|_v$.
\end{para}

\begin{thm}[Comparison at the finite places, OpenAI {\cite{LeanPF}}]\label{bg:A1}
Let $E\subset\C$ be a number field containing $i=\sqrt{-1}$.
There exists a geometric tensor functional $H_E$ over $E$
with the following property. Given a nonzero tensor $T$ over $E$
whose entries are algebraic integers and a finite set $S$ of
finite places of\/ $E$, one can choose at each $v\in S$ a local
functional $P_v$ of parameter one over $E$ such that
\[
 \begin{aligned}
     P_v(R)&\le H_E(R)
       &&\text{for every tensor $R$ integral at $v$},\\
     \sum_{v\in S}n_v\bigl(H_E(T)-P_v(T)\bigr)&\le h_\infty(T).
 \end{aligned}
\]
The choice of\/ $H_E$ precedes that of\/ $T$ and $S$. The choice of
the $P_v$ may depend on both.
\end{thm}

\begin{proof}[Deduction from the finite product formula]
We use \texttt{Price.localProductFormula} in \cite{LeanPF}.
It supplies $H_E$ for the indicated $E$. In
\texttt{ProductFormulaAt} take the identity embedding of $E$
and the parameter $t=1$. We explain how to read the assertion
for the tensors of \cref{bg:tensor}.

Group the indices at each point into one index. Take as the
finite set of entries the Cartesian product of the resulting
alphabets. Two elements of this product are equivalent at a
point if they have the same index there. At every other point
the relation is universal. These equivalence relations constitute
a \emph{layout} in the terminology of \cite{LeanPF}. They separate
the elements of the product, and any prescribed choice of one
coordinate at each point is realized by a tuple. These are the
two requirements on the relations in a layout, in addition to
being equivalence relations. For a tensor product the relations
are imposed in both factors, and for a positive dilation they are
transported to the dilated points. Thus the product and dilation
rules in the source give exactly those of \cref{bg:functional}.

For example, if the matrices acting at the points $a$ are
$M_a$, the coefficient taking an entry indexed by $x$ to one
indexed by $y$ is
\[
                   \prod_a M_a(y_a,x_a).
\]
This is a product of functions, each depending only on the two
indices at one point, as required in the local map rule of
\cite{LeanPF}. Use the identity matrix at an unchanged point.
For the trivial absolute value every such coefficient has
absolute value at most one. At $v$ the same holds for integral
matrices. This gives the two required monotonicity assertions.
In particular, regrouping the indices preserves the value, since
the coordinate bijections in both directions are given by such
maps. For a direct sum on $U$, extend each summand by zero to
the disjoint union of the alphabets at each point. Inclusion and
projection preserve its value by the same argument. Two nonzero
entries belonging to different summands have different indices
at every point of $U$. This is the block condition in the source,
so the direct sum rule applies, including the maximum when the
width is zero.

To check the width, let $g$ be a standard Gaussian vector in the
plane. Its direction is uniform and independent of its radius.
Since
$\mathbb E|g|=\int_0^\infty r^2e^{-r^2/2}\,dr=\sqrt{\pi/2}$,
the width used there is
\[
 \sqrt{2\pi}\,\mathbb E h_U(g)
 =\frac{\sqrt{2\pi}\sqrt{\pi/2}}{2\pi}
     \int_0^{2\pi} h_U((\cos\theta,\sin\theta))\,d\theta
 =W(U).
\]
The value at zero is $-\infty$. The rule for multiplication
by a nonzero scalar adds zero for $H_E$, which uses the trivial
absolute value, and adds $\log|c|_v$ for $P_v$, since the chosen
absolute value on $E$ is $\lvert\cdot\rvert_v$ at parameter one. This verifies
the remaining rules of \cref{bg:functional,bg:local}.

At $v\mid p$ the absolute value extends $|p|_p=p^{-1}$ and
the weight is the product of the ramification index and residue
degree divided by $[E:\Q]$. At infinity the numerator is one or
two according as the place is real or complex. Thus the weights
are $n_v$ of \cref{bg:places}. The term at infinity in the
source is the weighted sum of the logarithms of the Euclidean
norms of the entries, hence is $h_\infty(T)$.
The condition called \texttt{upper} applies to every $R$ integral
at the given place. In the sum below the real values in the
source agree with the functional values because $T\ne0$. The product inequality itself is
\[
 0\le h_\infty(T)+\sum_{v\in S} n_v\bigl(P_v(T)-H_E(T)\bigr).
\]
This proves the assertion.
\end{proof}

\begin{para}[Deduction from the adelic comparison]\label{bg:fromACH}
There is also a direct way to obtain \cref{bg:A1} from
\cite[Theorem~A.1(1)--(3)]{AdelicHodge}. The field $E$ is
totally imaginary, since any real embedding would send $i$ to a
real square root of $-1$. Use the geometric functional of part~(1)
and take $\lambda=1$ in parts~(2) and~(3). At a finite place,
restrict the functionals on the completion to tensors over $E$.
A matrix is a contraction for the maximum norm precisely when
all its entries are integral. One implication follows by testing
the basis vectors and the other by the ultrametric inequality.
Part~(2) therefore gives the required local rules. Part~(3)
bounds the local value on any nonzero $R$ by
$H_E(R)+\log\|R\|_{v,\max}$.

Write $\mathbb E P_v(T)$ for the expected local value in that
theorem. For our integral $T$ the difference
$\mathbb E P_v(T)-H_E(T)$ is nonpositive at every finite place
outside $S$. At an infinite place it is at most
$\log\|T\|_{2,v}$. Hence the product inequality of part~(3) gives
\[
 \sum_{v\in S} n_v\bigl(H_E(T)-\mathbb E P_v(T)\bigr)
 \le \sum_{v\mid\infty} n_v\bigl(\mathbb E P_v(T)-H_E(T)\bigr)
 \le h_\infty(T).
\]
At each of the finitely many places in $S$ choose a functional
whose value on $T$ is at least the expectation. Such a choice
exists since a real random variable cannot be strictly below
its finite expectation almost surely. Here the individual rules of parts~(2) and~(3) hold
simultaneously on the support of the distribution. This proves
\cref{bg:A1}. In particular, the two citations provide alternative
proofs of the same input.
\end{para}

\begin{para}\label{bg:use}
We use \cref{bg:A1} through \cref{lem:qwadelic}, which
extends the comparison to an arbitrary number field $F$.
Fix a geometric tensor functional $H$. A local
functional $\mathfrak p$ at $v$ of parameter $\lambda$ is called
\emph{admissible} if
$\mathfrak p(T)\le H(T)+\lambda\log\|T\|_{v,\max}$ for all nonzero
$T$, and $B_{v,\lambda}(T)$ denotes the supremum of the values
$\mathfrak p(T)$ over the admissible $\mathfrak p$. In
\cref{lem:qwadelic} we deduce from \cref{bg:A1} that there is one
geometric tensor functional $H$, defined over an algebraic closure of
$\Q$, such that for every number field
$F$, every $\lambda>0$, every nonzero tensor $T$ over $F$ and every
finite set $S$ of finite places outside of which $T$ is integral,
\[
      \sum_{v\in S}n_v\big(H(T)-B_{v,\lambda}(T)\big)
                        \le\lambda\,h_\infty(T).
\]
Every term on the left is nonnegative when $T$ is integral at $v$.
The passage from \cref{bg:A1} to this inequality has three
steps. We clear denominators by the ordinary product formula,
make a compatible choice of $H$ over all number fields, and
obtain the parameter $\lambda$ by dilating the positions.
The local choices may vary with $T$. The common
measures used for mixed intersections are constructed separately
in \cref{hilaw}.

At the chosen prime $(\alpha)$ of $K$ above $q$, fix a single admissible
$\mathfrak p$ of parameter one. If $T$ is integral there and has
nonzero reduction $\overline T$, then
\[
           J(\overline T)=
           \left.\frac{d}{dr}\right|_{r=0+}\mathfrak p(T[r]).
\]
Here all positions coincide at $r=0$. The existence of this
derivative, its independence of the integral lift of
$\overline T$, and the geometric tensor functional rules over $\F_q$
are established in \cref{lem:qwadelic}. The choice of
$\mathfrak p$ is made before the family of tensors is constructed.
\end{para}

\begin{examplex}\label{bg:productformula}
Let $c$ be a nonzero element of $F$, regarded as a tensor without
indices. Then $H(c)=0$ for every geometric tensor functional $H$, by
\cref{bg:first}(i) and invariance under scalars, and
$\mathfrak p(c)=\lambda\log|c|_v$ for every local functional of
parameter $\lambda$ at $v$, since $\mathfrak p$ vanishes at the
unit by additivity. Hence $B_{v,\lambda}(c)=\lambda\log|c|_v$. Take
for $S$ the set of the finite places at which $|c|_v\ne1$. The
inequality of \cref{bg:use} becomes
\[
 -\sum_{v\nmid\infty}n_v\log|c|_v\le\sum_{v\mid\infty}n_v\log|c|_v .
\]
Applied to $c$ and to $c^{-1}$, it is the product formula of
\cref{bg:places}. Thus the adelic comparison extends the product
formula from numbers to tensors, as an inequality. If $c$ is a
nonzero rational integer, the term at a prime $p$ on the left is
$\log p$ times the exponent of $p$ in $c$. For a tensor with
several positions, the term at $v$ can be positive even when
$\|T\|_{v,\max}=1$, that is, when no power of the prime divides all
the entries. \Cref{prop:geomatrix} computes it for matrices, and
the example which follows that proposition treats the diagonal
matrix with entries $1$ and $p^j$.
\end{examplex}

\begin{examplex}[A congruence between rows]\label{ex:congruence}
The following calculation from \cite[\S2.5]{ERH} explains why
the adelic comparison detects more than a common divisor.
Consider the matrix
\[
 \begin{pmatrix}1&1\\1&1+p\end{pmatrix}
 \ \longmapsto\
 \begin{pmatrix}1&1\\0&p\end{pmatrix}
 \ \longmapsto\
 \begin{pmatrix}1&0\\0&p\end{pmatrix}
\]
with the two indices one unit apart. We subtract the first row
from the second and then the first column from the second.
Each operation and its inverse are integral at $p$. The geometric
value is $\log 2$ throughout, since the rank over $\Q$ is two.
The last matrix is a direct sum of the scalars $1$ and $p$.
Its local value at $p$ for parameter $\lambda$ is therefore
$\log(1+p^{-\lambda})$. The difference
$\log 2-\log(1+p^{-\lambda})$ is strictly positive, although all
entries of the original matrix are units at $p$. Replacing $p$
in the matrix by $p^j$ replaces $\lambda$ by $j\lambda$ in
this expression. Dividing the difference by $\lambda$ and
letting $\lambda$ decrease to zero gives $(j/2)\log p$.
Thus we recover the order of the congruence between the rows.

We can also compute the derivative in \cref{bg:use} on the diagonal
matrix. Keep the parameter equal to one and move the two
indices to distance $r>0$ by dilation. For
$T=\operatorname{diag}(1,p^j)$ the direct sum rule now gives
\[
 \mathfrak p(T[r])=r\log(1+p^{-j/r}).
\]
At $r=0$ the maximum rule gives zero. On dividing by $r$ and
letting $r$ decrease to zero we obtain zero for every $j\ge1$,
since the reduction has rank one and its geometric value is $\log 1=0$. Thus varying the
distance gives the geometric value of the reduction. Varying the parameter at distance one detects the order $j$.
The general formula for matrices is \cref{prop:geomatrix}.
\end{examplex}

\subsection{Spectral spaces and nonpositive curvature}\label{bg:spectral}

\begin{para}
Let $(Y,d)$ be a metric space. A \emph{geodesic segment} joining two
points $x,y$ of $Y$ is the image of an interval of length $d(x,y)$
under a map to $Y$ which preserves distances and sends the
endpoints to $x$ and $y$. The space is \emph{geodesic} if any two
points are joined by a geodesic segment, and \emph{uniquely
geodesic} if this segment is unique. A geodesic space is a
\emph{$\mathrm{CAT}(0)$ space} if its geodesic triangles are not
thicker than Euclidean triangles with the same side lengths. Equivalently, for points $p,x,y$ and a point $z$ on a
geodesic segment joining $x$ to $y$, at distance $\tau d(x,y)$ from
$x$, where $0\le\tau\le1$, one has
\[
 d(p,z)^2
 \le(1-\tau)d(p,x)^2+\tau d(p,y)^2-\tau(1-\tau)d(x,y)^2 .
\]
The right side is the squared distance between the corresponding
points of a Euclidean triangle. For example, if $z$ is a midpoint,
the last term subtracts $d(x,y)^2/4$ from the average of the two
squared distances. This term is needed when we compare the two
sides of a reflected strip in \cref{sec:erfmirror}. We refer to
\cite[Chapter~II.1]{BridsonHaefliger} for the theory of these
spaces. We also use limits along an \emph{ultrafilter}, a family
of subsets of an index set which contains the whole set, omits
the empty set, is closed under finite intersections and passage
to supersets, and contains exactly one of each set and its
complement. A family of points tends to a limit along the
ultrafilter if the indices for which it belongs to any given
neighborhood of the limit form a member of the ultrafilter.
In a compact Hausdorff space such a limit exists and is unique.
Indeed the closures of the images of the members have the finite
intersection property. A point in their intersection has the
required property, since otherwise the complement of a
neighborhood would give a member whose image has closure missing
that point. Disjoint neighborhoods exclude two distinct limits.
For the corresponding construction with pointed metric spaces
see \cref{sec:erfmirror} and \cite[Chapter~I.5]{BridsonHaefliger}.
\end{para}

\begin{defn}\label{bg:spectralspace}
Let $k$ be a field. A \emph{spectral space} over $k$ is a metric
space $(Y,d)$ together with a real number, the \emph{value}, for
every nonzero tensor over $k$ whose indices are attached to finitely
many points of $Y$ instead of points of the plane, such that the
following conditions hold. The value is unchanged when an index
with a one-element alphabet is inserted or removed. For every
finite subset $B$ of $Y$ of positive diameter there are a number
$W(B)>0$ and a spectral point $F_B$ for the tensors with positions
in $B$, such that the value of each such tensor $T$ is
$W(B)\log F_B(T)$. The value of the shared index $\Delta_{\{x,y\}}(2)$
is $d(x,y)\log2$. A nonzero scalar, or a nonzero tensor with
all its indices at one point, has value zero.
\end{defn}

\begin{para}
The number $W(B)$ is called the width of $B$ in the spectral space.
The value of the shared index $\Delta_B(d)$ is then $W(B)\log d$,
and the width of a pair of points is their distance. The plane with
a geometric tensor functional over $k$ is a spectral space, in which
$W(B)$ is the width of \cref{bg:width}. This follows from
\cref{bg:exist} and \cref{bg:first}. In \cite{esGeom} the value is
called a price, and it is normalized with logarithms in base two.
We collect the four assertions needed in \cref{sec:erfmirror}.
\end{para}

\begin{thm}[OpenAI {\cite[Lemma~2.2, Proposition~3.3, Corollary~3.4 and Theorem~4.3]{esGeom}}]\label{bg:esgeom}
Let $k$ be a field.
\begin{enumerate}[(a)]
\item \emph{(Strict spectral comparison.)} Let $B$ be a finite set
of at least two points, and let $X,Y$ be nonzero tensors over $k$
with positions in $B$. If\/ $F(X)<F(Y)$ for every spectral point $F$
on $B$, there is an integer $C\ge1$ such that, for every $m\ge1$,
the power $X^{\otimes m}$ is a restriction of the direct sum on $B$
of\/ $C$ copies of\/ $Y^{\otimes m}$.
\item \emph{(Joint convexity.)} In a spectral space over $k$, let
$T$ be a nonzero tensor, some of whose indices are marked. For
each marked index let $a_i,b_i$ be two points, let $0\le t_i\le1$,
and let $z_i$ be a point at distances $t_id(a_i,b_i)$ from $a_i$
and $(1-t_i)d(a_i,b_i)$ from $b_i$. Choose the position of each
marked index at random, at $b_i$ with probability $t_i$ and at
$a_i$ otherwise, with an arbitrary joint distribution. Then the
value of\/ $T$ with the marked indices at the points $z_i$ is at
most the expectation of the value of\/ $T$ with the marked indices at
the chosen points. The unmarked indices keep their positions.
\item \emph{(Geodesic extension.)} Every spectral space over $k$
has a distance preserving embedding, under which the values of all
tensors are unchanged, into a complete uniquely geodesic spectral
space. In the latter, the value of a tensor is a convex function of
the parameter when all its indices move along geodesic segments
with constant speeds.
\item \emph{(Curvature.)} Every complete geodesic spectral space
over $k$ is a $\mathrm{CAT}(0)$ space.
\end{enumerate}
\end{thm}

\begin{proof}[Derivation from the spectral results in \cite{LeanSG}]
We give the details of the passage to the statements above.
There are two points to check. The integer in (a) must work
for all powers. In (b) the choices of the endpoints need not
be independent. We shall obtain (b) from an inequality in which
all the indices move through the same fraction of their respective
segments.

\smallskip
\noindent\emph{Arrays and spectral points.}
Recall the description of a coefficient array in the proof of
\cref{bg:A1}. Conversely, given a layout on a nonempty finite set
of entries, take for the alphabet at each point the set of
equivalence classes at that point. Sending an entry to its classes
gives a bijection onto the product of the alphabets. Injectivity
is the separation property. For surjectivity, choose an entry in
each prescribed class and apply the defining property of a layout
that these choices can be realized simultaneously. Only finitely
many alphabets have more than one element. Indeed, $r$ such
alphabets give at least $2^r$ entries. We can omit the others.
An empty set of entries represents a zero tensor.

In these coordinates the coefficient of a restriction in
\cite{LeanSG} is a scalar times a product of functions of the
input and output letters at individual points. Each function
is the matrix of a local map. At a point omitted from the
product take the matrix all of whose entries are one. On a
nonempty set of points absorb the scalar into one matrix.
Conversely, multiplying the matrix entries of local maps gives
such a coefficient. Thus the two descriptions of restriction
agree. Independent permutations of the alphabets and their
inverses are local maps, so they preserve all values.

The direct sum condition in \cite{LeanSG} says that at each
point the letter of a nonzero entry determines the summand.
This holds for the direct sum of \cref{bg:operations}. Conversely,
discard zero summands and at each point keep for each summand
just the letters occurring in its nonzero entries. The resulting
alphabets are pairwise disjoint at every point. The given sum
is therefore a direct sum, up to insertion or deletion of zero
coordinates. The coordinate inclusions and projections preserve
the value of a spectral point since they give restrictions in
both directions. If every summand is zero the assertion follows
from the value at zero. This proves the equivalence of the direct
sum rules. The product is the ordinary tensor product in both
descriptions. Hence the spectral points on $B$ are precisely
the functions denoted by \texttt{Point} in \cite{LeanSG}.

\smallskip
\noindent\emph{Strict comparison.}
Apply \texttt{strict\_comparison} of \cite{LeanSG} to $X,Y$.
It gives an integer $C>0$ such that for every $m\ge0$ there
is a restriction over $k$ from
\[
                  \Delta_B(C)\otimes Y^{\otimes m}
                   \quad\hbox{to}\quad X^{\otimes m}.
\]
The additional index at each point has the same letter in
$\{1,\ldots,C\}$ in every nonzero entry. Fixing this letter
leaves a copy of $Y^{\otimes m}$. Thus the source is the direct
sum in (a), with $C$ chosen before $m$.

\smallskip
\noindent\emph{The normalization of the metric.}
Divide the value of every nonzero tensor by $\log 2$. In the
notation of \cite{LeanSG} the resulting function is a system
of values called \texttt{Rates}. Indeed, on every finite set $B$
of positive diameter it has the form $W(B)\log_2 F_B$, and on
a set of at most one point it is zero, including for scalars.
The convention in this
definition assigns the value zero to the zero tensor, which is
excluded from the logarithmic formulas here. The value of the
binary diagonal on $x,y$ is now $d(x,y)$. Conversely, if such a
system induces the metric $d$, its restriction to a set $B$
of positive diameter cannot vanish identically, by evaluating
a binary diagonal on two distinct points. Its positive coefficient
of $\log_2 F_B$ is the value of $\Delta_B(2)$. Multiplication by
$\log 2$ therefore recovers precisely \cref{bg:spectralspace}.
In particular the change of logarithm leaves distances unchanged.

\smallskip
\noindent\emph{A complete extension.}
We specify how to apply the extension result of \cite{LeanSG}
without imposing any further condition on the spectral points.
By \texttt{Rates.back}, there are an embedding $k\hookrightarrow E$
of fields and a functional of the class called \texttt{Price}
over $E$ on the same set of points such that evaluating a tensor
over $k$ after extending its coefficients to $E$ gives its
original value in the preceding normalization. We use two facts
about this class from \cite{LeanSG}. First, by
\texttt{priceHull}, the set of points maps into a complete
metric space carrying a functional of the same class over $E$.
The new functional induces the metric, preserves every old
value and the space satisfies the segment comparison below.
Second, restricting such a functional to tensors with coefficients
in $k$ gives a system of the form just described
(\texttt{Full.rates} and \texttt{back}).

To see that this gives the required embedding, take the binary
diagonal at any two original points. Its coefficients are zero
and one, so extending the field and then restricting it leaves
them unchanged. Preservation of its value gives preservation of
distances. For any array over $k$, placing its indices at the images
of the points commutes with extending its coefficients. Hence its
value after restriction is its original value. This is also the
content of \texttt{back\_d} and \texttt{back\_place} in
\cite{LeanSG}. In particular, the
argument requires only the extension of the functional
over $E$ and its restriction to $k$.

\smallskip
\noindent\emph{Segments and curvature.}
The comparison in the complete extension says that for $a,b$
and $0\le t\le1$ there is a point $c_t$ such that for every $z$
\[
 d(z,c_t)^2\le (1-t)d(z,a)^2+t d(z,b)^2-t(1-t)d(a,b)^2.
\]
Taking $z=a,b$ gives $d(a,c_t)\le t d(a,b)$ and
$d(b,c_t)\le(1-t)d(a,b)$. Both are equalities by the triangle
inequality. Substitution of $z=c_s$ now gives
\[
 d(c_s,c_t)^2
 \le \big((1-t)s^2+t(1-s)^2-t(1-t)\big)d(a,b)^2
 =(s-t)^2d(a,b)^2 .
\]
The reverse inequality follows by comparing the distances to $a$.
Thus $t\mapsto c_t$ is a constant speed segment. Any other point
at the two prescribed distances agrees with $c_t$, by taking
that point for $z$ in the comparison. This proves uniqueness,
also when $a=b$.

For (d), the assertion \texttt{spatialCAT} of \cite{LeanSG}
gives the same squared distance inequality in the original space
whenever $c_t$ has the prescribed distances from $a,b$. In a
geodesic space such a point exists for every $t$, so the
characterization of $\mathrm{CAT}(0)$ recalled above applies.

\smallskip
\noindent\emph{Convexity and the endpoint choices.}
The result \texttt{jointConvexity} of \cite{LeanSG}, with its
hypothesis supplied by \texttt{priceHull}, compares two placements
of the same nonzero tensor. If every index moves a fraction $s$
of the distance from its first position to its second along a
segment, the intermediate value is at most $1-s$ times the first
value plus $s$ times the second. One takes a separate point for
each index before placing the indices, so coincidences of their
positions are allowed. The inequality is unchanged on multiplying
the values by $\log 2$. Applying it on every subinterval gives
the convexity assertion of (c).

To prove (b), work in the extension just constructed. For each
marked index let $\gamma_i$ be the constant speed segment from
$a_i$ to $b_i$, parametrized on $[0,1]$. By uniqueness,
$z_i=\gamma_i(t_i)$, where we identify each original point with
its image. Let $G(u)$ be the value with these indices at
$\gamma_i(u_i)$ and the others fixed. For any two points $u,v$
of the cube and $0\le s\le1$, the point
$\gamma_i((1-s)u_i+sv_i)$ lies a fraction $s$ of the way from
$\gamma_i(u_i)$ to $\gamma_i(v_i)$. The preceding inequality
therefore gives
\[
            G((1-s)u+sv)\le (1-s)G(u)+sG(v).
\]
Write $p_\epsilon$ for the probability of the vertex $\epsilon$
of the cube, with $1$ in coordinate $i$ denoting the choice of
$b_i$. The marginal conditions say exactly that
$\sum_\epsilon p_\epsilon\epsilon=(t_i)_i$. Finite convexity gives
\[
           G((t_i)_i)\le\sum_\epsilon p_\epsilon G(\epsilon).
\]
Indeed, separate one vertex of positive mass, normalize the
remaining masses to have sum one and apply the preceding
two-point inequality and induction. For a distribution supported on a single
vertex there is equality. All the placements in this last display belong to the
original space and their values were preserved. This proves (b).
\end{proof}

\begin{para}
These results are used in \cref{sec:erfmirror}, over the finite
field $\F_q$, to prove the reflection theorem
(\cref{thm:erfmirror}). The idea is to construct, by means of (a), a spectral space
containing two copies of the plane in which the points of a finite
set are identified, to embed it by (c) and (d) in a
$\mathrm{CAT}(0)$ spectral space, and to show that there two
half-strips, one in each copy, fit together by reflection to a flat
Euclidean strip. In a flat region the widths are computed as in
\cref{bg:widthlemma}.

We develop two other tools where we need them. For the local
estimate at a prime $p$ we use Dwork's splitting function
$\theta_p(Z)=\exp(\pi(Z-Z^p))$, where $\pi$ now denotes a root of
$\pi^{p-1}=-p$ in a finite extension of $\Q_p$.
For this series and the valuation bound see
\cite[p.~135]{HaessigSperber}. We prove the estimate and compute
the exact valuation in degrees $p^2r$ in \cref{lem:qwsharp}.
This accounts for the factor $(p-1)/p^2$ in the prime sum. For successive reductions modulo powers of
$(\alpha)$ we use polynomials describing addition in residue
coordinates. We give the required calculation with Witt vectors in
\cref{lem:erfmarginal}.
\end{para}

\section{The two restrictions and their kernels}\label{sec:two}

We begin by asking when the next Frobenius graph is a linear
combination of its predecessors, modulo numerical equivalence.
For the number field problem we restrict pairs of polynomials at zero
and at infinity. In both calculations the kernel of the two
restrictions describes the relations among the rows of a matrix.
We shall first compute these matrices and their negative indices.
We then construct the two intersection formulas and explain how
to recover the index using only the prime side of the explicit
formula.

\subsection{Normalized Frobenius graphs}
Let $C$ be a smooth projective geometrically connected curve of genus $g$ over $\F_q$. Work on the geometric surface $C\times C$. Write $V,H_0$ for a vertical and a horizontal fiber, and $\Gamma_i$ for the graph of the $q^i$-power Frobenius morphism, $\Gamma_0$ being the diagonal. Consider
\[
          Z_i=q^{-i/2}(\Gamma_i-H_0-q^iV).
\]
The intersections of $\Gamma_i$ with $V,H_0$ are $1,q^i$, respectively. As $H_0^2=V^2=0$ and $H_0\cdot V=1$, each $Z_i$ is perpendicular to both fibers. The index theorem applied to the ample class $H_0+V$ gives the positive semidefinite matrix $(-Z_i\cdot Z_j)_{i,j}$. Here is the numerical calculation behind this use of the inequality for correspondences \cite{Weil48}. For the numerical
form on the complement of the fibers see \cite[Corollaries~1.3--1.4,
Theorem~1.5 and Corollary~1.6]{MilneRH}. For the graph normalization
compare \cite[\S1, Theorem~1, Definition~2 and Lemma~3]{HP}.
We keep the diagonal term explicit because its square changes
when the two fiber components are removed.

For $j>i$ the graph intersection is the pullback, by the $i$-th Frobenius on the source, of the fixed point divisor for the $(j-i)$-th Frobenius. This divisor is reduced since the differential of a positive power of Frobenius vanishes. Pullback multiplies its degree by $q^i$. For $i=j$ the normal bundle of the graph is the pullback of the tangent bundle by the same morphism, of degree $q^i(2-2g)$. Hence
\[
 -Z_i\cdot Z_j=
 \begin{cases}2g&i=j,\\
 q^{-k/2}(1+q^k-\#C(\F_{q^k}))&k=|i-j|>0 .
 \end{cases}
\]
Two rows already bound the absolute value of each normalized trace
by $2g$. For the determinant we shall need to know what happens to
a relation between several rows. We give a proof which keeps the
operator taking one graph to the next in view.

\geomstep{geom:shift}{The operation of adjoining the next graph}
Write $\phi$ for the $q$-power endomorphism defined over $\F_q$,
and use the same letter after extension of the ground field. Thus
we base change the morphism, leaving the new constants fixed. Put
$\Phi=\phi\times 1$ on the geometric square. On the complex span
$\mathscr Z$ of the $Z_j$ modulo numerical equivalence take the form
$(A,B)_C=-A\cdot\overline B$, linear in the first entry. It is positive
definite by the index theorem. The projection formula for the finite
map $\Phi$ of degree $q$ gives \cite[Tag 0B2X]{Stacks}
\[
 (\Phi^*A)\cdot(\Phi^*B)=A\cdot\Phi_*\Phi^* B=q(A\cdot B).
\]
The inverse image of $\Gamma_j$ has equation $y=\phi^j(\phi(x))$,
so it is exactly $\Gamma_{j+1}$ as a scheme. There is no extra
multiplicity here. The pullbacks of $H_0,V$ are numerically
$H_0,qV$, respectively. Thus
\[
 U_C=q^{-1/2}\Phi^*,\qquad U_C Z_j=Z_{j+1},\qquad
                   (U_C A,U_C B)_C=(A,B)_C .
\]
The degree factor in the projection formula explains the square
root in the normalization.

Here are the relations in this space without first assuming the
absolute values of the reciprocal roots. Write $\alpha_\nu$ for the
reciprocal roots of the numerator of the curve zeta function,
$\omega_\nu=\alpha_\nu/\sqrt q$, and $m_\omega$ for the multiplicity
of a distinct value. Rationality and the functional equation
\cite[p.~2]{MilneRH} give $2g$ nonzero roots with multiplicity and invariance of the normalized
multiset under inversion. Logarithmic differentiation of the numerator
gives the trace above for positive $k$. Inversion supplies negative
$k$ and counting multiplicities gives $k=0$. Consequently
\[
              (Z_i,Z_j)_C=\sum_{\omega}m_\omega\,\omega^{i-j}.
\]
Only inversion is used for the negative exponent.
Let $d$ be the number of distinct values. The
display factors every finite matrix through $d$ columns. Its first
$d$ rows and columns give the product of the Vandermonde matrix
$(\omega^i)_{0\le i<d,\omega}$, the diagonal $(m_\omega)$, and the
transpose of the Vandermonde matrix on the inverses. All three are
invertible. By definiteness the rank of a Gram matrix is the dimension
of the span. Hence $\dim\mathscr Z=d$, and $U_C$ is unitary since
an isometry of this finite-dimensional space into itself is
surjective.

For a polynomial $P$, pairing $P(U_C)Z_0$ with the first $d$ graphs
gives $\sum_\omega m_\omega P(\omega)\omega^{-j}$, $0\le j<d$.
The same invertibility shows that this class vanishes exactly when
all $P(\omega)$ vanish. Since $Z_0$ is cyclic, the minimal polynomial
of $U_C$ is $\prod_\omega(X-\omega)$. Each eigenvalue of a unitary
operator has absolute value one. This proves
$|\alpha_\nu|=\sqrt q$. In genus zero the space is zero and the
assertion is empty. In particular the geometric sign used to prove
purity preceded any orthogonal decomposition by zeros.
This argument develops the graph calculation of \cite[\S1, Lemma~3]{HP}
in the form needed for the successive kernels.

Stepanov and Bombieri obtain the point estimate by controlling the zeros and poles of an auxiliary restriction. See Stepanov \cite{Stepanov} and
Bombieri \cite[\S\S I--II, pp.~234--239, especially Theorem~1 and its lemma]{BombieriCurve}.
We illustrate the order and degree calculations on a graph below. Here we shall first find the analog of the matrix of intersections. We shall then control the zeros by a separate argument with multiplicities.

\begin{para}[The quadratic character of a curve]
We spell out the example that will guide the whole comparison. Take $q$ odd and $C$ the smooth completion of $y^2=d(x)$ with $d$ monic, square-free, of degree $2g+1$ and $g\ge1$. The coordinate $x$ gives a \emph{double cover}
$C\to\mathbb P^1$, that is, a finite morphism of degree two
(see \cite{PoonenSchaefer}). Indeed $d(x)$ has a simple zero
over $\overline{\F}_q$ and hence is not a square in
$\overline{\F}_q(x)$. The quadratic equation is separable since
$q$ is odd. At a point above infinity the pole order of $d(x)$
is $2g+1$ times the ramification index. Since $d(x)=y^2$, this
order is even. Thus the index is two and there is just one
point above infinity, rational over $\F_q$. Each of the $2g+1$
simple roots gives one more point of ramification index two.
Elsewhere the cover is unramified, since $2y\ne0$ on the remaining
affine part. All ramification is tame, so Riemann--Hurwitz gives
$2g(C)-2=-4+(2g+2)$ and $g(C)=g$. At a finite point $x$
over $\F_{q^r}$ there are $1+\chi_r(d(x))$ points in the fiber,
where $\chi_r$ is the quadratic character of $\F_{q^r}^\times$
extended by zero. Consequently
\begin{equation}\label{eq:quadgraph}
       -Z_0\cdot Z_r=-q^{-r/2}\sum_{x\in\F_{q^r}}\chi_r(d(x)).
\end{equation}
For a monic irreducible polynomial $\mathfrak p$ of degree $e$
put $\chi_d(\mathfrak p)=\chi_e(d(x))$ at any root $x$ of
$\mathfrak p$ in $\F_{q^e}$. The roots are conjugate under
Frobenius, so the value is independent of $x$. The $e$ roots
occur in the sum precisely for $e\mid r$. At each of them the
character is then $\chi_d(\mathfrak p)^{r/e}$, since
$(q^r-1)/(q^e-1)\equiv r/e\bmod 2$. Thus the sum is
\[
             \sum_{e\mid r}e\sum_{\deg\mathfrak p=e}
                                \chi_d(\mathfrak p)^{r/e}.
\]
This gives a second way of obtaining the Euler product in the
introduction. Multiply the last expression by $T^r/r$ and sum
over $r\ge1$. On writing $r=ek$ we obtain
\[
 \sum_{r\ge1}\big(\#C(\F_{q^r})-q^r-1\big)\frac{T^r}{r}
 =\sum_{\mathfrak p}\sum_{k\ge1}
       \frac{\chi_d(\mathfrak p)^k T^{k\deg\mathfrak p}}{k}.
\]
The left side is the formal logarithm of the quotient of the
zeta functions of $C$ and $\mathbb P^1$. Thus on exponentiating
we recover the quadratic $L$-polynomial
$\prod_{\mathfrak p}(1-\chi_d(\mathfrak p)T^{\deg\mathfrak p})^{-1}$.
We shall use the same separation of the two factors in
\eqref{eq:factor}.
\end{para}

\begin{para}[Where the sign enters]
For a divisor $D_0$ write
\[
 D_0^\circ=D_0-(D_0\cdot V)H_0-(D_0\cdot H_0)V.
\]
Both intersections of $D_0^\circ$ with the fibers vanish, so its class is perpendicular to the ample class $H_0+V$. On divisor classes modulo numerical equivalence, the negative of intersection is positive definite there. This is where the sign enters in the surface formulation of Weil's
argument. For the historical distinction between Weil's theory of
correspondences \cite{Weil48} and the subsequent explanations by
Mattuck and Tate \cite{MT} and Grothendieck \cite{Grot58}, see
\cite[pp.~12--13]{MilneRH}. For instance, for two such classes $A_1,A_2$ the inequality follows by applying the index theorem to $A_1+t A_2$ for all real $t$ and examining the discriminant. Applying it after subtracting a projection on any earlier span gives the same inequality on the remaining classes. We shall use this last observation on two residual vectors.

There is also an elementary calculation underlying the method of Stepanov and Bombieri. In this paragraph the functions are defined over $\F_q$. Let $P_\infty$ be a rational point, $L(D)=H^0(C,\mathcal O(D))$ and let $\operatorname{Fr}$ denote the $q$-power map. A sum of products of functions from $L(aP_\infty)$ and $L(bP_\infty)$ on the two factors restricts to
\[
                \sum_i f_i\,g_i^q\in L((a+qb)P_\infty)
\]
on the graph of $\operatorname{Fr}$. At a rational point different from $P_\infty$, in a uniformizer $t$ defined over $\F_q$, $g_i(t)^q\equiv g_i(0)\bmod t^q$. Requiring the first $m\le q$ coefficients of the restriction to vanish gives the equations
$\sum_i [t^\nu]f_i\,g_i(0)=0$ for $0\le\nu<m$. At each point the next order imposes one further coefficient
on the preceding kernel. At $\nu=q$ this coefficient may also
involve $([t]g_i)^q$, since the next term in $g_i(t)^q$ is
$([t]g_i)^q t^q$. If the restriction is nonzero, $m(\#C(\F_q)-1)\le a+qb$ by the degree of its divisor. The nonzero requirement is on the graph. A nonzero section on the square might vanish identically there.

Here is one way to see how that requirement can be met. Suppose the $f_i$ are nonzero, their pole orders at $P_\infty$
are distinct modulo $q$, and at least one $g_i$ is nonzero. For the nonzero $g_i$, the orders of the products at $P_\infty$ are distinct. The most singular term cannot cancel. One can take a pole-ordered basis in $L(aP_\infty)$ for $a<q$ since successive dimensions increase by at most one and Riemann's inequality gives $\dim L(aP_\infty)\ge a+1-g$. This computation illustrates the two operations in \cite{Stepanov,BombieriCurve}. It does not by itself optimize the number of conditions imposed. In the arithmetic argument the upper estimate counts common orders. Independence after all earlier observations have been made is proved separately.
\end{para}

\begin{para}[The cohomological meaning]
For an auxiliary prime $\ell_0\nmid q$, the Grothendieck--Lefschetz trace formula on
the smooth projective curve \cite[Theorem~25.1]{MilneEt},
\cite[(1.4)--(1.5.4)]{Del74} gives
\[
       1-\#C(\F_{q^r})+q^r
         =\Tr(\operatorname{Fr}^r\mid
                H^1_{\mathrm{\acute et}}(C_{\overline{\F}_q},\Q_{\ell_0})).
\]
Here the operator is geometric Frobenius on cohomology in the trace formula convention. Pullback by the base change of the
$q$-power map corresponds to the inverse of the $q$-power Galois
substitution, as in \cite[(1.15.1)]{Del74}. The terms from degrees zero and two account for the two fiber corrections. In the quadratic example the invariants of the involution in degree one come from $\mathbb P^1$ and hence vanish. To see this, let $\pi:C\to\mathbb P^1$ be the cover and
$\epsilon$ its nontrivial deck transformation. Proper base change
\cite[Theorem~17.10]{MilneEt}, applied first to finite coefficients,
computes the stalks of the higher direct images on the geometric
fibers. A finite geometric fiber has no higher cohomology with
constant coefficients. Its functions fixed by $\epsilon$ are the
constants, since the two points above an unramified point are
interchanged and a branch point has only one geometric preimage.
After passage to $\Q_{\ell_0}$ the projector $(1+\epsilon)/2$
is defined even if $\ell_0=2$. It exhibits the constant sheaf
on $\mathbb P^1$ as the invariant summand of the direct image.
Taking cohomology identifies the invariant part of $H^1(C)$ with
$H^1(\mathbb P^1)=0$ over the algebraic closure. Thus it is the anti-invariant part which is measured by \eqref{eq:quadgraph}. To see the contribution of duality, let $A$ be the Frobenius
matrix on $H^1$ and $J_0$ the matrix of cup product after a choice
of basis in $H^2$. The action on $H^2$ is multiplication by $q$.
Compatibility with cup product gives
$A^{\rm t}J_0 A=qJ_0$. Poincar\'e duality makes $J_0$ invertible,
so $A$ is conjugate to $q(A^{\rm t})^{-1}$. This pairs the reciprocal
roots with $q$ divided by them, including multiplicities, without a
diagonalizability hypothesis. Purity of weight one is the further assertion that every complex absolute value is $\sqrt q$. For curves we just obtained it by the index theorem. For the pairing into the Tate twist see \cite[Theorem~24.1]{MilneEt}
and \cite[(2.3)--(2.5)]{Del74}. For purity in all degrees see
\cite[Theorem~(1.6)]{Del74}. An alternating cup product over an $\ell_0$-adic field is not itself the positive real form in the intersection calculation.
\end{para}

\geomstep{geom:eval}{The determinant on the square of the curve}
We return to the double cover in \eqref{eq:quadgraph}. The point
$O$ at infinity is fixed by both $\phi$ and $\epsilon$. We work
over $\overline{\F}_q$. When several graphs pass through the same
point of a fiber, how many conditions does restriction to their
sum impose? This question gives another way to compute the
intersection form, including its mixed entries.

Let $c_0,\ldots,c_N$ be integers, not all zero. For each nonzero
$c_i$ take the graph of $\phi^i$ if $c_i>0$ and that of
$\epsilon\phi^i$ if $c_i<0$. Let $D$ be the sum of these graphs
with multiplicities $|c_i|$, and put $b=\sum_i|c_i|$. Then
\[
             D^\circ\equiv\sum_i c_i q^{i/2} Z_i
\]
modulo numerical equivalence. Indeed, the sum of the two graphs
for a given $i$ is the pullback of the diagonal of
$\mathbb P^1\times\mathbb P^1$ by
$(x,y)\mapsto(\pi\phi^i(x),\pi(y))$. The two components occur
with multiplicity one since the cover is generically separable.
There are no further components, since the fibers over $x$ are
finite. The diagonal has class $(1,1)$, so this pullback is a
sum of fiber classes numerically. Its projection perpendicular
to the two fibers is zero.

Write $\operatorname{pr}_1,\operatorname{pr}_2$ for the projections of the square and $D_x$ for
the divisor cut out by $D$ on $\{x\}\times C$. Its degree is $b$.
At a point of multiplicity $r$ on $D_x$ the restriction specifies the
first $r$ coefficients of a section in a local parameter and a
local trivialization. In particular $D_O=bO$.

\begin{prop}[Simultaneous restriction to Frobenius graphs]\label{prop:graphdet}
Choose a line bundle $L$ of degree $g-1+b$ on $C$ such that
$H^0(C,L(-bO))=0$. Such a choice always exists. The restriction
\[
 e_D:H^0(C,L)\otimes\mathcal O_C
              \longrightarrow (\operatorname{pr}_1)_*\big((\operatorname{pr}_2^*L)|_D\big)
\]
is a map of vector bundles of rank $b$ and is an isomorphism at
$O$. The zero divisor of its determinant has degree
\[
  \deg\operatorname{div}(\det e_D)
     =-\tfrac12(D^\circ)^2
     =\tfrac12\sum_{i,j}c_ic_j q^{(i+j)/2}(-Z_i\cdot Z_j).
\]
At each closed point $x$ the multiplicity in this divisor is the sum of the
lengths of the cokernels obtained by imposing the successive
restrictions on the preceding kernels over the local ring at $x$.
\end{prop}

\begin{proof}
Start with a line bundle of degree $2g-1$. By Riemann--Roch
it has $g$ independent sections. While a section remains, choose
a point where some section is nonzero and impose vanishing there.
This reduces the dimension by one. After $g$ steps the resulting
bundle has degree $g-1$ and no sections, hence also vanishing
$H^1$. Twisting it by $bO$ gives $L$. The exact sequence for
restriction to $bO$ now identifies $H^0(C,L)$ with
$H^0(bO,L|_{bO})$, of dimension $b$.

Add the graphs one copy at a time, keeping $L$ fixed. If $D'$ is
the sum already taken and $G$ is the next graph, we have
\[
 0\longrightarrow (\operatorname{pr}_2^*L)(-D')|_G
 \longrightarrow (\operatorname{pr}_2^*L)|_{D'+G}
 \longrightarrow (\operatorname{pr}_2^*L)|_{D'}\longrightarrow0 .
\]
Locally the kernel before tensoring is $(a)/(ac)$, where $a,c$
are equations of $D',G$. Multiplication by $a$ identifies it
with the quotient by $(c)$ in that trivialization, even if $G$
already occurs in $D'$. The projection to the first curve is
finite on each sum, being proper with finite fibers. Its direct
image is exact and commutes with passage to a fiber, as one
sees on affine opens. Since $\operatorname{pr}_1$ maps $G$ isomorphically onto
$C$, the first term gives a line bundle on $C$. Induction proves
local freeness and the rank assertion. The calculation at $bO$
shows that $\det e_D$ is nonzero at $O$.

If the morphism defining $G$ has degree $d$, the line bundle
added at this step has degree
\[
                 d(g-1+b)-D'\cdot G .
\]
Sum over the $b$ copies of graphs. We have
$\sum d=D\cdot H_0$ and
$D^2=\sum G^2+2\sum D'\cdot G$, where
$G^2=(2-2g)d$ by the normal bundle calculation above.
The source of $e_D$ is trivial. Thus its determinant vanishes
in degree
\[
 (g-1+b)\sum d-\tfrac12\big(D^2-(2-2g)\sum d\big)
     =b(D\cdot H_0)-\tfrac12D^2=-\tfrac12(D^\circ)^2,
\]
since $D\cdot V=b$. This proves both equalities.

Finally work over the discrete valuation ring at a closed point $x$. At each
stage evaluation is generically onto, by restriction from $D$.
Its cokernel is therefore of finite length. The cokernel for
$D'+G$ maps onto the cokernel for $D'$. The kernel of this
surjection is the new line in the exact sequence above modulo
the values supplied by sections in $\ker e_{D'}$. Indeed one
first subtracts a section giving the prescribed values on $D'$,
and the ambiguity is exactly that kernel. Taking lengths gives
the asserted sum, starting with cokernel zero for the empty
divisor. At the last step the length is the order of $\det e_D$,
as follows by diagonalizing over the discrete valuation ring.
\end{proof}

For a single graph $\Gamma_i$ the degree is $gq^i$. Subtracting
the two individual degrees from the degree for
$\Gamma_i+\Gamma_j$ gives $q^{(i+j)/2}(-Z_i\cdot Z_j)$.
Thus the determinant measures even the character sum in
\eqref{eq:quadgraph}. More generally, its degree is zero exactly
when $\sum_i c_i\alpha_\nu^i=0$ for every $\nu$, by the
calculation of the relations above. Since the zero divisor is
effective, this means that restriction is an isomorphism on
\emph{every} fiber. For example the coefficients of
$\prod_\nu(X-\alpha_\nu)$ have this property. Indeed this monic polynomial
is obtained by reversing the integral zeta numerator. The conditions at a common point
of the graphs include the higher coefficients specified by $D_x$.
Repeating the value at that point would give a different matrix.

\subsection{The two germs}\label{guide:germs}
Fix one of the completions $\xi$ of \cref{intro:weilform}. We use
the functional equation $\xi(1-s)=\eta \xi(s)$, where $\eta=\pm1$.
In particular $\xi'/\xi$ changes sign under $s\mapsto1-s$.
Its poles are the zeros $\rho=1/2+i\gamma$ of $\xi$.
They are simple poles of residue $m_\rho$, even at a multiple
zero. There are infinitely many distinct zeros and
$\sum_\rho m_\rho/(1+|\rho|^2)<\infty$ by
\S\S\ref{app:continuation} and \ref{app:pairing}.

Fix $b>1/2$. Let
\begin{gather*}
 \beta_b(z)=b\frac{1+z}{1-z},\qquad
 A(z)=\xi\big(\tfrac12+\beta_b(z)\big),\qquad
 B(z)=\xi'\big(\tfrac12+\beta_b(z)\big),\\
 H_b(z)=B(z)/A(z)=\sum_{j\ge0}h_jz^j .
\end{gather*}
The derivative in $B$ is with respect to $s$. Here $A(0)\ne0$. At infinity, with $w=1/z$, after removing the common unit $\eta$ the germs become $A(w),-B(w)$ since $\beta_b(1/w)=-\beta_b(w)$. For $n=N+1\ge1$ write $p^\vee(w)=w^Np(1/w)$ for $\deg p\le N$. The observations on $\mathcal O_{\mathbb P^1}(N)^{\oplus2}$ are
\begin{equation}\label{eq:twomap}
 (p,q)\longmapsto
 \left(A(w)p^\vee(w)-B(w)q^\vee(w)\bmod w^n,\
       A(z)p(z)+B(z)q(z)\bmod z^n\right).
\end{equation}
Throughout this section $q$ in a pair of polynomials is a polynomial. Only finite jets enter the maps of sheaves, even though the two germs may have a singularity at $z=1$.

\begin{prop}[The remaining map]\label{prop:two}
For a germ $U$ let $U_N$ be multiplication by $U$ modulo $z^n$ in increasing powers of\/ $z$. Write $K_N=(H_b)_N+(H_b)_N^*$. On global sections the determinant of\/ \eqref{eq:twomap}, reversing the order of the first $n$ outputs, is
\[
                       |A(0)|^{2n}\det K_N .
\]
If\/ $k=\dim\ker K_N$ then the kernel bundle $\mathcal E_n$ in \eqref{eq:twomap} is $\mathcal O(k-1)\oplus\mathcal O(-k-1)$.
\end{prop}
\begin{proof}
Reversal on both sides of a lower triangular Toeplitz matrix gives its transpose, here also its adjoint. More explicitly, if $R$ reverses the coefficient order then $R A_N R=A_N^{\rm t}$ and $R B_N R=B_N^{\rm t}$. Since $B_N=A_N(H_b)_N$ and these triangular multiplication operators commute, the reversed first block is $A_N^{\rm t}(p-(H_b)_N^*q)$. The first $n$ equations therefore set $p=(H_b)_N^*q$. The remaining equations on that kernel give $A_NK_Nq$. Block elimination proves the formula. Dividing the rows by their units gives the normalized determinant $\det K_N$.
This also explains the effect of the constant in the completion of
$\zeta$. Replacing $\xi$ by $c\xi$ for real $c\ne0$ multiplies
each of the $2n$ rows by $c$. The factor $|A(0)|^{2n}$ changes by
$|c|^{2n}$, while $H_b$, $K_N$ and both kernels are unchanged.

At each point, an invertible change of local frame takes the relevant equation to truncation of the first coordinate. The kernel is locally free, with that coordinate divisible by the required power of the parameter. Each successive condition decreases its degree by one. In particular $\deg\mathcal E_n=2N-2n=-2$ and $h^0(\mathcal E_n)=k$. One can see the splitting directly. Choose the largest $a$ such that $\mathcal E_n(-a)$ has a nonzero section. We have $a\le N$ from the inclusion in the original bundle and $a\ge-1$ since twisting by one gives $2n+2$ free coefficients subject to $2n$ conditions. Such a section has no zero by maximality, so $\mathcal O(a)$ is a subbundle with quotient $\mathcal O(-2-a)$. The extension splits since $H^1(\mathbb P^1,\mathcal O(2a+2))=0$. Counting sections gives $a=k-1$.
\end{proof}

\begin{para}[The two lines]
Start with $\mathcal E_0=\mathcal O(-1)^{\oplus2}$. Whenever $\mathcal E_n$ has this splitting, impose the old orders on the new source $\mathcal O(n)^{\oplus2}$. The resulting bundle is $\mathcal E_n(1)$, which is trivial of rank two. The two next coefficient maps on its global sections are nonzero. In the local frame each is evaluation of the divided coordinate, and a trivial bundle is generated by its global sections. Their kernels are lines. If they differ, the two equations leave no section and $\mathcal E_{n+1}$ is again balanced by \cref{prop:two}. If they agree, precisely one section survives and the splitting becomes $\mathcal O\oplus\mathcal O(-2)$.
\end{para}

\subsection{A quantitative test before any zero estimate}
For $b>1/2$ define
\[
 \lambda_\rho=\frac{i\gamma+b}{i\gamma-b},\quad
 w_\rho=\frac{2b m_\rho}{b^2+\gamma^2},\quad
 R_b=\sup_\rho|\lambda_\rho|,\quad c_0=2h_0,\quad c_j=h_j\ (j\ge1).
\]
The $w_\rho$ are absolutely summable. We have $R_b\ge1$ by symmetry and $R_b<\infty$ by the strip bound. Pairing the zeros $\rho$ and $1-\rho$ in the Hadamard product gives
\begin{equation}\label{eq:moment}
          c_j=\sum_\rho w_\rho\lambda_\rho^j\quad (j\ge0),
           \qquad (K_N)_{ij}=c_{|i-j|}.
\end{equation}
Indeed, the poles belonging to $\rho$ and $1-\rho$ contribute
$2m_\rho(s-1/2)/((s-1/2)^2+\gamma^2)$ together if $\gamma\ne0$.
A zero at $1/2$ contributes just $m_{1/2}/(s-1/2)$.
The cancellation of the exponential factors in the product is
proved in \S\ref{app:pairing}. For the individual pole use
\[
 \frac{1}{\beta_b(z)-i\gamma}
     =\frac{1-z}{(b-i\gamma)(1-\lambda_\rho z)}.
\]
For $j\ge1$ the coefficient of $z^j$ on the right is
$(\lambda_\rho^j-\lambda_\rho^{j-1})/(b-i\gamma)
 =2b\lambda_\rho^j/(b^2+\gamma^2)$.
For $j=0$ we double the constant term. Pairing $\gamma$ with
$-\gamma$ gives $2/(b-i\gamma)+2/(b+i\gamma)=4b/(b^2+\gamma^2)$,
and at $\gamma=0$ the doubled term is $2/b$.
Normal convergence of the paired series near $z=0$ justifies the
coefficient extraction.

\begin{thm}[A fixed point and a block of two-row tests]\label{thm:rate}
Suppose that $\xi$ has a zero off the critical line. Then $R_b>1$. Let $r$ be the number of distinct zeros $\rho$ for which $|\lambda_\rho|=R_b$. For every sufficiently large $N$,
\begin{equation}\label{eq:rate}
 \max_{N-r<j\le N}|h_j|\asymp_{\xi,b} R_b^N,\qquad
 -\lambda_{\min}(K_N)\asymp_{\xi,b}R_b^N.
\end{equation}
In all cases, including $R_b=1$, the limit of\/ $(1+(-\lambda_{\min}(K_N))_+)^{1/N}$ exists and equals $R_b$.
\end{thm}
\begin{proof}
First suppose that there is a zero off the critical line. The identity $|i\gamma+b|^2-|i\gamma-b|^2=4b(\Re(\rho)-1/2)$ gives $R_b>1$ by symmetry. Since $|\lambda_\rho|\to1$ as $|\rho|\to\infty$, the maximum is attained at finitely many points and all remaining moduli are at most some $R'<R_b$, with $R'\ge1$. Write the maximizing values as $\lambda_1,\ldots,\lambda_r$. For $0\le i<r$,
\[
   R_b^{-N}h_{N-i}
      =\sum_{\nu=1}^r\lambda_\nu^{-i}w_\nu(\lambda_\nu/R_b)^N
                      +O((R'/R_b)^N).
\]
The fixed matrix $(\lambda_\nu^{-i})_{i,\nu}$ is invertible by the Vandermonde formula. The vector on which it acts has maximum norm $\max_\nu|w_\nu|>0$ for every $N$. Applying the inverse bounds the maximum on the left away from zero. This is why one block suffices even in the presence of oscillations. The reverse bound follows from absolute summability.

The principal submatrix on coordinates $0,j$ has least eigenvalue $c_0-|h_j|$. Extending its unit eigenvector by zeros bounds $\lambda_{\min}(K_N)$ from above. Conversely the operator norm is bounded by the maximal absolute row sum, at most $|c_0|+2\sum_{j=1}^N|h_j|=O_{\xi,b}(R_b^N)$ since $R_b>1$. If $R_b=1$, every zero lies on the critical line. Then $w_\rho>0$ and $|\lambda_\rho|=1$. Formula \eqref{eq:moment} is the Gram matrix of the monomials in the measure $\sum_\rho w_\rho\delta_{\lambda_\rho}$ on the unit circle. Its support is infinite, so it is positive definite in every finite degree. This proves the final assertion.
\end{proof}

\begin{cor}\label{cor:criterion}
The following conditions are equivalent before applying \cref{thm:main}.
\begin{enumerate}[(i)]
\item All the zeros of\/ $\xi$ lie on the critical line.
\item For one fixed $b>1/2$ one has $|h_j|\le2h_0$ for every $j\ge1$.
\item For one fixed $b>1/2$, $K_N$ is positive semidefinite along an unbounded sequence of sizes.
\item For every $b\ge2$ the two lines remain distinct at every step,
starting with $\mathcal E_0$. Equivalently,
$\det K_N(b)\ne0$ for every $N\ge0$ and every $b\ge2$.
\end{enumerate}
\end{cor}
\begin{proof}
The Gram representation gives all the assertions under (i), using \cref{prop:two} for (iv). Either (ii) or (iii) excludes \eqref{eq:rate}. For (iv) the determinants never vanish. For each fixed $N$, Stirling's formula and absolute convergence of $L'/L$ on $\Re(s)>1$ give
$K_N=(\log b)I+O_{\xi,N}(1)$ as $b\to\infty$. Indeed on $|z|\le1/3$ we have $\Re(\beta_b(z))\ge b/2$ and $H_b(z)-\tfrac12\log b$ stays bounded, so use Cauchy's coefficient estimates. The extra logarithmic derivatives of $s(s-1)$ for $\zeta$ are $O(1/b)$ there. By continuity no eigenvalue can change sign as $b$ decreases to $2$. We obtain (iii).
\end{proof}

\subsection{How many negative directions can the restrictions detect?}
The same calculation gives more than the first negative direction. Write $n_-(B)$ for the number of strictly negative eigenvalues of a Hermitian matrix, counted with their multiplicities. In the following statement zeros are counted \emph{without} multiplicity.

\begin{thm}\label{thm:inertia}
Order the values $|\lambda_\rho|$ for the distinct $\rho$ with $\Re(\rho)>1/2$ in decreasing order, with equal values repeated. Write them $R_1,R_2,\ldots$ for as long as the list continues. Write $\mu_1(N)\le\cdots\le\mu_{N+1}(N)$ for the eigenvalues of\/ $K_N$. For each fixed $k$ in the list,
\[
  -\mu_k(N)\asymp_{\xi,b,k} R_k^N,\qquad
   \mu_{N+2-k}(N)\asymp_{\xi,b,k} R_k^N .
\]
In particular
\begin{equation}\label{eq:inertia}
           \lim_{N\to\infty} n_-(K_N)
              =\#\{\rho:\xi(\rho)=0,\ \Re(\rho)>1/2\}
\end{equation}
with infinity allowed.
\end{thm}
\begin{proof}
Fix $R=R_k$ and take all $a$ points with $|\lambda_\rho|\ge R$, including the entire group of equal moduli at $R$. They are a finite set stable by conjugation. Denote their values and weights by $\lambda_\nu,w_\nu$. The contribution of one such point $\rho$ \emph{and the zero $1-\rho$} to the $(i,j)$ entry is
\[
               w_\nu(\lambda_\nu^{i-j}+\lambda_\nu^{j-i}).
\]
For $0\le i\le N$ let $U_{i\nu}=\lambda_\nu^{-i}$ and $V_{i\nu}=\lambda_\nu^{-(N-i)}$. If $P$ is the permutation matrix of conjugation and $D_N=\operatorname{diag}(w_\nu\lambda_\nu^N)$, then $U^{\rm t}=PU^*$ and $V^{\rm t}=PV^*$. Thus the sum of the selected contributions is
\[
     X_N B_N X_N^*,\quad X_N=(U\ \ V),\qquad
     B_N=\begin{pmatrix}0&D_NP\\D_NP&0\end{pmatrix}.
\]
Indeed $D_NP$ is Hermitian since $P D_N^*P=D_N$. Its singular values are $|w_\nu||\lambda_\nu|^N$. The change of variables $(x,y)\mapsto (x+y,x-y)/\sqrt2$ diagonalizes the two blocks into $D_NP$ and $-D_NP$. Hence the positive eigenvalues of $B_N$ are those singular values, and its negative eigenvalues are their negatives.

There are constants $0<c<C$ independent of large $N$ such that
$cI\le X_N^*X_N\le CI$. Indeed each diagonal block of the Gram matrix is bounded above by summing geometric series, and below by keeping the fixed invertible first $a$ rows of $U$ or last $a$ rows of $V$. Every cross entry has modulus at most $(N+1)R^{-N}$. On the range of $X_N$, the Rayleigh quotient of $X_N B_N X_N^*$ in the variable $y=X_N^*x$ is
\[
             \frac{y^*B_N y}{y^*(X_N^*X_N)^{-1}y}.
\]
This is an invertible change of variables on that range. On each subspace where the numerator is positive the quotient lies between $c$ and $C$ times the ordinary Rayleigh quotient of $B_N$. Apply the maximum of the minimum over $k$-dimensional subspaces, then do the same for $-B_N$. The orthogonal complement contributes zeros. The $k$-th extreme values on either side consequently have magnitudes comparable to $R_k^N$.

All omitted points have modulus at most $R'<R$ for some $R'\ge1$. By \eqref{eq:moment} their matrix has norm $O((N+1)(R')^N)=o(R^N)$. The variational principle bounds every eigenvalue displacement by this norm. This proves both estimates. If there are infinitely many points on the right, we may take $k$ arbitrarily large. If there are exactly $a>0$, take all of them. What remains is positive semidefinite by the unit-circle calculation. It cannot increase the negative index beyond $a$, and the estimate for $k=a$ gives equality for all sufficiently large $N$. The case $a=0$ follows directly from that same Gram calculation.
\end{proof}

\subsection{Weil's form on the whole test space}
Return to a zero $\rho=1/2+i\gamma$ of $\xi$. We make the following identification before any use of the arithmetic comparison. In logarithmic coordinates for the positive real numbers, the zero side of Weil's form \cite[pp.~252--265]{Weil52} is the sesquilinear expression
\begin{equation}\label{eq:weilform}
 \mathcal W_\xi(f,g)=\sum_{\rho=1/2+i\gamma}m_\rho
            \widehat f(\gamma)\overline{\widehat g(\overline\gamma)},
       \qquad
 \widehat f(z)=\int_\R f(x)e^{izx}\,dx ,
\end{equation}
initially for smooth compactly supported complex functions. Indeed if $g^*(x)=\overline{g(-x)}$, the transform of $f*g^*$ is the product occurring here. The conjugation inside the second transform is essential when the ordinates are complex. The sum is Hermitian by $\rho\mapsto1-\overline\rho$, and absolutely convergent by integration by parts in the closed strip $|\Im(z)|\le1/2$ and the zero count. Thus $\mathcal W_\xi(f,g)$ is recovered from the quadratic form $Q(f)=\mathcal W_\xi(f,f)$ by
\[
                  \mathcal W_\xi(f,g)=\frac14\sum_{k=0}^3 i^k Q(f+i^k g).
\]

\begin{prop}[Weil's pairing in prime coordinates]\label{prop:primeweil}
Put $k=f*g^*$ for
$f,g\in C_c^\infty(\R)$. Use the conductor $D$ and parity $\kappa$
of the primitive character, and put $e=0$ in the nonprincipal case.
For $\zeta$ put $D=1$, $\kappa=0$, $e=1$ and $\chi(n)=1$.
With $\psi=\Gamma'/\Gamma$ one has
\begin{equation}\label{eq:primeweil}
\begin{aligned}
 \mathcal W_\xi(f,g)
 ={}&e\big(\widehat k(-i/2)+\widehat k(i/2)\big)\\
 &+\frac1{2\pi}\int_\R\widehat k(t)
 \left(\log\frac D\pi+\Re\left(\psi\left(\frac{1/2+\kappa+it}{2}\right)\right)\right)\,dt\\
 &-\sum_{p,\nu\ge1}\frac{\chi(p)^\nu\log p}{p^{\nu/2}}
       \big(k(\nu\log p)+k(-\nu\log p)\big).
\end{aligned}
\end{equation}
\end{prop}
\begin{proof}
The transform of the convolution gives
$\widehat k(\gamma)=\widehat f(\gamma)\overline{\widehat g(\bar\gamma)}$.
Integrate $(\xi'/\xi)(s)\widehat k(-i(s-1/2))$ counterclockwise
around the rectangle with vertical sides $\Re(s)=-1/2,3/2$ and
horizontal sides at the heights of \S\ref{app:pairing}, and
divide by $2\pi i$. Repeated integration by parts and the
polynomial bounds of that appendix show that the horizontal
integrals tend to zero. The residue at $\rho$ is
$m_\rho\widehat k(\gamma)$. On the left side replace $s$ by $1-s$.
The sign from $ds$ cancels the sign in
$(\xi'/\xi)(1-s)=-(\xi'/\xi)(s)$. We obtain
\[
 \mathcal W_\xi(f,g)=\frac{1}{2\pi i}\int_{\Re(s)=3/2}
 \frac{\xi'}{\xi}(s)
 \big(\widehat k(-i(s-1/2))+\widehat k(i(s-1/2))\big)\,ds ,
\]
where the line is traversed upward. On this line
\[
\frac{\xi'}{\xi}(s)=e\left(\frac1s+\frac1{s-1}\right)
      +\frac12\log\frac D\pi+\frac12\psi\left(\frac{s+\kappa}{2}\right)
      -\sum_{p,\nu\ge1}\frac{\chi(p)^\nu\log p}{p^{\nu s}} .
\]
The series converges absolutely. To see the normalization at a
prime power $n$, set $s=3/2+it$ and apply Fourier inversion to
$e^xk(x)$. We obtain
\[
 \frac1{2\pi}\int_\R \widehat k(t-i)n^{-3/2-it}\,dt
              =n^{-1/2}k(\log n).
\]
For the other transform replace $t$ by $-t$ and apply inversion
to $e^{-x}k(x)$ at $-\log n$. This gives $n^{-1/2}k(-\log n)$.
Only finitely many terms remain since $k$ has compact support.
For the constant and gamma terms shift the line to $\Re(s)=1/2$.
There are no poles between the two lines and Stirling's formula
justifies the shift. On writing $s=1/2+it$ the two transforms are
$\widehat k(t)$ and $\widehat k(-t)$. Change $t$ to $-t$ in the
second integral. The two values of $\psi$ are conjugates, giving
the real part in \eqref{eq:primeweil}.

For the two rational terms use, for $a=0,1$ on $\Re(s)=3/2$,
\[
       \frac1{s-a}=\int_0^\infty e^{-(s-a)y}\,dy .
\]
The bound $e^{-(3/2-a)y}$ and rapid decay in $t$ justify
interchanging the integrals. As above, inversion gives
$\int_0^\infty (k(y)+k(-y))e^{(a-1/2)y}\,dy$.
Summing over $a$ gives $\widehat k(-i/2)+\widehat k(i/2)$.
No assumption on the location of the zeros within the strip enters
the argument.
\end{proof}

\begin{lem}[Tests with jumps]\label{lem:steps}
Both \eqref{eq:weilform} and \eqref{eq:primeweil} hold for compactly
supported functions of bounded variation. They are continuous under
$L^1$ approximation with a common compact support and uniformly bounded
variations and $L^\infty$ norms, in both entries simultaneously.
\end{lem}
\begin{proof}
Integration by parts against the finite derivative measure gives
$|\widehat f(z)|\le C/(1+|z|)$ uniformly in $|\Im(z)|\le1/2$.
Pointwise convergence there follows from the support condition.
Products are thus dominated in the zero sum, and on the real axis
even after multiplication by the logarithmically growing gamma
term. Convolutions converge uniformly, by bounding each difference
by the $L^1$ error times the other $L^\infty$ bound. The possible
prime powers belong to a fixed finite set. The two pole evaluations
converge by compact support. Convolution with smooth approximate
identities of compact support meets all the requirements, proving
the formulas. Values at single endpoints are immaterial.
\end{proof}

\begin{prop}\label{prop:return}
For fixed $b>1/2$ let
\[
 u_j(x)=\one_{x\ge0}[z^j]\frac{\exp(-\beta_b(z)x)}{1-z}
       =\one_{x\ge0}e^{-bx}\sum_{a=0}^j\binom ja\frac{(-2bx)^a}{a!}.
\]
With the same expression \eqref{eq:weilform} we have
\[
              2b\,\mathcal W_\xi(u_i,u_j)=(K_N)_{ij}
                          \qquad(0\le i,j\le N).
\]
Nonnegativity on all smooth compactly supported tests, nonnegativity on the span of these functions for one $b$, and the zero assertion for $\xi$ are equivalent.
\end{prop}
\begin{proof}
Expand $\exp(-2bxz/(1-z))$ in powers and then expand $(1-z)^{-a-1}$ to obtain the formula for $u_j$. For $|z|$ small we have $\Re(\beta_b(z))>1/2$. Normal convergence permits integration and coefficient extraction in either order. For $\rho=1/2+i\gamma$,
\[
 \widehat u_j(\gamma)
 =[z^j]\frac{1}{b-i\gamma+(b+i\gamma)z}
 =\frac{\lambda_\rho^j}{b-i\gamma}.
\]
The conjugate of the corresponding transform at $\overline\gamma$ has $-i\gamma$ in place of $i\gamma$. Since $\lambda_{1-\rho}=\lambda_\rho^{-1}$, \eqref{eq:moment} and pairing $\rho$ with $1-\rho$ give the assertion. The sum converges absolutely for fixed indices.

For precision about the test space, multiply $u_j$ by a smooth cutoff equal to one up to $T$, zero from $T+1$ on and with bounded derivative. Convolve with $\epsilon^{-1}\psi(x/\epsilon)$ for a nonnegative smooth $\psi$ of mass one supported in $[-1,1]$, $0<\epsilon<1$. As $T\to\infty$ and $\epsilon\downarrow0$ the transforms converge pointwise throughout the closed strip. Uniformly in these parameters the integral of the absolute value against $e^{|x|/2}$ is bounded, and so is the weighted total variation. Before convolution this follows from $b>1/2$ and the fixed polynomial, including the jump at zero. Convolution multiplies the two bounds by at most $e^{1/2}$ by the triangle inequality. Integration by parts therefore bounds every transform by $C_{j,b}/(1+|\gamma|)$ on the strip. Dominated convergence for the zero sum applies to every finite linear combination. Nonnegativity on smooth functions implies nonnegativity on the indicated span. By \cref{cor:criterion} this forces the zero assertion. Conversely, with real $\gamma$ the summands in $Q(f)$ are $m_\rho|\widehat f(\gamma)|^2$.
\end{proof}

\begin{cor}[The index on the full test space]\label{cor:fullindex}
Before applying the arithmetic theorem, the supremum of the dimensions of the complex subspaces of\/ $C_c^\infty(\R)$ on which $\mathcal W_\xi$ is negative definite equals the right side of\/ \eqref{eq:inertia}.
\end{cor}
\begin{proof}
For each negative definite subspace of a finite matrix take the corresponding combinations of the $u_j$ and approximate a basis by the preceding smooth functions. Each entry of the Gram matrix converges, so negative definiteness persists, by compactness of the unit sphere in that finite dimension. This proves the lower bound and suffices for an infinite right side. If there are $a$ distinct zeros with $\Re(\rho)>1/2$, impose the $a$ linear conditions $\widehat f(\gamma)=0$ at those points. Each term from the right vanishes. Each term from the left vanishes as well, since the other factor corresponds to $1-\overline\rho$. The remaining sum is nonnegative. A subspace of dimension greater than $a$ has a nonzero vector satisfying those conditions, proving the upper bound.
\end{proof}
\subsection{The intersection determined by the spectrum}\label{sec:verticalmodel}

The conjugation of the ordinate in \eqref{eq:weilform} has a
geometric description even before one has proved the sign.
We give it now because it distinguishes two possible uses of an
index theorem. Write $\Gamma_\xi$ for the set of distinct numbers
$\gamma$ with $\xi(1/2+i\gamma)=0$. The multiplicity of this
zero is $m_{1/2+i\gamma}$. Thus
$|\Im(\gamma)|\le1/2$. The functional equation and conjugation imply
$m_{1/2+i\bar\gamma}=m_{1/2+i\gamma}$. Here $\Gamma_\xi$ is a locally
finite subset of $\C$.

\begin{thm}[The intersection with an involution]\label{thm:verticalmodel}
Fix any odd rational prime $q$. There is a sequence of blowups
of\/ $\mathbb P^1_\Z$ over $q$, with compatible involutions
$\iota$, and a map $f\mapsto D_f$ from $C_c^\infty(\R)$ to the
completion of the complex span of their exceptional divisors
for the negative intersection norm, such that
\begin{equation}\label{eq:twistedvertical}
 \mathcal W_\xi(f,g)=-D_f\cdot\iota^*\overline{D_g}.
\end{equation}
Its image is dense. The negative index of this pairing is the
dimension of the $(-1)$-eigenspace of\/ $\iota^*$ on the completed
exceptional space, counting an unbounded index as infinity.
The following conditions are equivalent.
\begin{enumerate}[(i)]
\item $\mathcal W_\xi(f,f)\ge0$ for every $f$.
\item $\iota^*$ acts trivially on the exceptional space.
\item Every $\gamma\in\Gamma_\xi$ is real.
\end{enumerate}
\end{thm}

\begin{proof}
On the affine chart with coordinate $z$ use the involution
$z\mapsto-z$. The three sections $z=0,1,-1$ have distinct points
in the fiber over $q$. Enumerate the orbits of
$\gamma\mapsto\bar\gamma$ in order of increasing modulus, resolving
ties once for all. For a singleton blow up the point above $q$ of
the strict transform of the section $0$. For an orbit of size two
blow up the two points of the sections $1,-1$ at the same stage.
Assign the point on $1$ to the member of positive imaginary part.
The center is invariant, so the involution lifts. Indeed it
preserves the powers of the ideal of the center and hence acts on
the projective spectrum of their graded algebra.

At the first center on a section $z=a$ the regular parameters
are $q,z-a$. On the chart $z-a=qz_1$ the strict transform of the
section is $z_1=0$ and the new component is $q=0$. Their intersection
is a rational smooth point on the component, away from the preceding
one. Replacing $z_1$ by $qz_2$ gives the next chart on that branch.
This justifies the procedure indefinitely. The exceptional line
of a blowup has normal bundle $\mathcal O(-1)$, as is also seen
from the two charts in which the generators of the center divide
one another. Its vertical arithmetic self-intersection is therefore
$-\log q$. We use the intersection number weighted by the logarithm
of the residue cardinality, with zero Green functions for the
vertical divisors.

Write $E_\gamma$ for the exceptional line at its creation and
use its \emph{total pullback} at every subsequent stage. An old
pullback has degree zero on a new line, since the line maps to one
point. Pullback preserves the intersections of old divisors by the
projection formula. Explicitly, blowing up a smooth point of an
old component lowers the square of its strict transform by $\log q$.
Adding the new line to that transform adds
$2\log q-\log q=\log q$ to its square and makes it orthogonal to
the new line. Lines created simultaneously are disjoint. Induction
therefore gives, at every stage containing the indicated orbits,
\[
 E_\gamma\cdot E_\eta=-(\log q)\,\mathbf 1_{\gamma=\eta},
 \qquad \iota^* E_\gamma=E_{\bar\gamma}.
\]
The choice of total pullback is essential here.

Put $e_\gamma=E_\gamma/\sqrt{\log q}$ and complete the increasing
union for the scalar product $(A,B)_-=-A\cdot\overline B$.
The $e_\gamma$ are an orthonormal basis and
$S=\iota^*$ is a self-adjoint isometry with $S^2=1$. Extend
intersection complex bilinearly and continuously. Set
\[
 D_f=\sum_{\gamma\in\Gamma_\xi}
      \sqrt{m_{1/2+i\gamma}}\,\widehat f(\gamma)e_\gamma .
\]
The sum of squared coefficients converges by integration by parts
in the closed strip and the zero count of Appendix~\ref{app:analytic}.
Each finite truncation by orbits is a vertical divisor with complex
coefficients on a regular arithmetic surface. Thus the following identity holds
first for truncated sums and then by Cauchy--Schwarz in the limit,
\[
 (D_f,SD_g)_-
   =\sum_{\gamma\in\Gamma_\xi}m_{1/2+i\gamma}
        \widehat f(\gamma)\overline{\widehat g(\bar\gamma)}
   =\mathcal W_\xi(f,g).
\]

To prove density without assuming real ordinates, take
$u=\sum u_\gamma e_\gamma$ orthogonal to every $D_f$. For fixed
$f$, put $c_\gamma=\sqrt{m_{1/2+i\gamma}}\widehat f(\gamma)
\overline{u_\gamma}$. Then $\sum|c_\gamma|<\infty$.
Translating $f$ to $f(x-a)$ shows that
\[
  \sum_\gamma c_\gamma e^{ia\gamma}=0 \qquad(a\in\R).
\]
For $\Re(z)>1/2$ multiply by $e^{-az}$ and integrate from zero
to infinity. Absolute convergence follows from the bound
$e^{-a(\Re(z)-1/2)}\sum|c_\gamma|$. Hence
\[
               \sum_\gamma\frac{c_\gamma}{z-i\gamma}=0 .
\]
The left side is meromorphic on $\C$. On a compact set disjoint
from the poles the denominators are bounded away from zero, and
near one pole this is true after deleting its summand. The
identity theorem and residues give $c_\gamma=0$ separately for
every $\gamma$. For any prescribed $\gamma_0$, take
$f(x)=e^{-i\gamma_0x}\psi(x)$ where $\psi$ is smooth of compact
support with integral one. Then $\widehat f(\gamma_0)=1$, so
$u_{\gamma_0}=0$. This proves density.

A singleton contributes a positive square. For a pair the
orthonormal vectors
$(e_\gamma+e_{\bar\gamma})/\sqrt2$ and
$(e_\gamma-e_{\bar\gamma})/\sqrt2$ give a positive and a negative
square respectively. A negative subspace projects injectively to
the negative eigenspace. Conversely any finite orthonormal list in
that eigenspace is approximated by a list of $D_f$'s with negative
definite Gram matrix for $(\,\cdot\,,S\,\cdot\,)_-$, since the
limiting Gram matrix is minus the identity. This proves the index
assertion and all three equivalences. Each pair contains exactly
one member with $\Re(i\gamma)>0$, in agreement with
\cref{cor:fullindex}.
\end{proof}

\begin{para}[The information used to construct these divisors]
The centers were chosen using the orbits of the zeros. The
construction realizes the form before knowing its signature, but
its input includes the spectrum. The ordinary negative intersection
is positive on every branch, even on a difference of two branches
interchanged by $\iota$. It is the inserted $\iota^*$ that can
reverse this sign. The index calculation alone thus leaves the
whole question of excluding paired branches. The arithmetic
estimates below address precisely this question. The prime $q$
can be the split prime used in those estimates. Sharing a prime
does not identify the exceptional divisors here with the divisors
of local losses constructed in \S\ref{hicommon}.
\end{para}

\geomstep{geom:twist}{What advances a row before the sign is known}
Use the orthonormal basis and the involution $S=\iota^*$ of
\cref{thm:verticalmodel}. For $b>1/2$ put
\[
 L_b e_\gamma=\lambda_{1/2+i\gamma}e_\gamma,\qquad
 v_b=\sum_{\gamma\in\Gamma_\xi}
          \frac{\sqrt{2b m_{1/2+i\gamma}}}{b-i\gamma}\,e_\gamma .
\]
The vector belongs to the completion by the zero count. Both $L_b$
and its inverse are bounded, since the multipliers have moduli between
$R_b^{-1}$ and $R_b$ by symmetry. The identities
\[
 \lambda_{1/2+i\gamma}\overline{\lambda_{1/2+i\bar\gamma}}=1,\qquad
 L_b^* S L_b=S,\qquad
       (L_b^i v_b,S L_b^j v_b)_-=(K_N)_{ij}\quad(0\le i,j\le N)
\]
hold without a zero estimate. Indeed the first identity follows
from $\lambda_{1-\rho}=\lambda_\rho^{-1}$ and conjugation. Evaluate
the second on each $e_\gamma$. For the third, the term in the scalar
product at $\rho=1/2+i\gamma$ is
$2b m_\rho\lambda_\rho^{i-j}/(b^2+\gamma^2)$, and \eqref{eq:moment}
applies. Equivalently the vectors are the images of $\sqrt{2b}\,u_j$
by the approximation in \cref{prop:return}.

The distinction between the two isometries can be seen on two
coordinates. For $\gamma\ne\bar\gamma$ their coordinate lines have
square zero for $(A,SB)_-$ and pair to one with one another. Their
basis vectors have difference of square $-2$. One multiplier expands
in the ordinary norm and the other contracts, since
$|b+i\gamma|^2-|b-i\gamma|^2=4b(\Re(\rho)-1/2)$. In fact
$\|L_b^k\|=R_b^k$ for $k\ge1$ by testing the individual basis vectors
and taking the supremum. Thus invariance of the form alone permits
exactly the growth tested in \cref{thm:inertia}. For $U_C$ the index
theorem excluded this possibility at the outset.

\subsection{The same restrictions on a curve}\label{sec:curvejets}
Put $\omega_\nu=\alpha_\nu/\sqrt q$ and $P_C(z)=\prod_\nu(1-\omega_\nu z)$. We use the variable $z=\sqrt q\,T$ of the normalized numerator. By the functional equation $P_C(z)=z^{2g}P_C(1/z)$. Put
\[
 A_C=P_C,\qquad B_C=gP_C-zP_C',\qquad
 H_C=\frac{B_C}{A_C}=g+\sum_{j\ge1}p_jz^j,\qquad
 p_j=\sum_\nu\omega_\nu^j .
\]
Then $z^{2g}B_C(1/z)=-B_C(z)$. Indeed differentiating the reciprocal relation gives $zP'_C(z)=2gP_C(z)-z^{2g-1}P'_C(1/z)$. Thus after changing frames at infinity we obtain exactly \eqref{eq:twomap}, with $A_C,B_C$ in place of $A,B$. The two-point sheaves here are on the complex projective line of the variable $z$, distinct from the curve over $\F_q$. The common target of the section $A_Cp+B_Cq$ before restricting is now $\mathcal O(N+2g)$. The normalized matrix has diagonal $2g$, entries $p_{|i-j|}$ off the diagonal, and is precisely $(-Z_i\cdot Z_j)$.

\begin{prop}[The relations in the two coordinates]\label{prop:curvejets}
Let $d$ count the distinct $\omega_\nu$ and let $m_\omega$ be the multiplicities. In the degree coordinate the kernel in polynomials of degree $<n$ consists precisely of the multiples of\/
$P_{\min}(X)=\prod_{\omega}(X-\omega)$. Its dimension is $(n-d)_+$. After the change to a logarithmic coordinate
\[
 \xi_C(s)=q^{g(s-1/2)}P_C(q^{1/2-s}),\qquad
 h_C(u)=\xi_C'(1/2+u)/\xi_C(1/2+u),
\]
the two-point jet matrices of\/ $h_C(\beta_b(z))$ are strictly positive in \emph{every} finite size for $g>0$ and $b>0$.
\end{prop}
\begin{proof}
The index theorem and functional equation give $|\omega|=1$. Thus a polynomial $\sum_j q_jX^j$ has squared norm
$\sum_\omega m_\omega|\sum_j q_j\omega^j|^2$. This proves the kernel assertion and, by \cref{prop:two}, determines both summands of the kernel bundle. A relation persists on adjoining all later rows because the polynomial still vanishes at each frequency.

In particular $P_{\min}$ is the minimal polynomial of $U_C$ on
the span of the $Z_j$. Indeed a polynomial annihilates $Z_0$ if
and only if it vanishes at every distinct $\omega$. Since
$Z_j=U_C^j Z_0$, such a polynomial annihilates every $Z_j$.
The monic polynomial of smallest degree with these roots is
$\prod_\omega(X-\omega)$.

Let $\ell=\log q$. We have $h_C(u)=\ell H_C(e^{-\ell u})$. The disk kernel is
\[
 \mathcal P_C(z,w)=\frac{H_C(z)+\overline{H_C(w)}}{1-z\bar w}
    =\sum_\omega\frac{m_\omega}
            {(1-\omega z)(1-\bar\omega\bar w)} .
\]
To check the last identity, write
$H_C(z)=\tfrac12\sum_\omega m_\omega(1+\omega z)/(1-\omega z)$
and put the two fractions for each $\omega$ over a common denominator. Hence for $\Re(u),\Re(v)>0$,
\begin{equation}\label{eq:period}
 \frac{h_C(u)+\overline{h_C(v)}}{u+\bar v}
   =\ell\int_0^\ell e^{-(u+\bar v)t}\,dt\,
               \mathcal P_C(e^{-\ell u},e^{-\ell v}).
\end{equation}
In the Hilbert space $\bigoplus_\omega L^2(0,\ell)$ this is the Gram kernel of the vectors whose components are
\[
              \sqrt{\ell m_\omega}\,
                   \frac{e^{-ut}}{1-\omega e^{-\ell u}} .
\]
In each component the $j$-th derivative in $u$ is $e^{-ut}$ times a polynomial in $t$ of degree $j$, with leading coefficient
$(-1)^j\sqrt{\ell m_\omega}/(1-\omega e^{-\ell u})$. One component suffices to prove independence of any initial list of derivatives. Under $u=\beta_b(z)$ and $v=\beta_b(w)$ multiply \eqref{eq:period} by $2b/((1-z)(1-\bar w))$. The left side becomes
\[
 \frac{h_C(\beta_b(z))+\overline{h_C(\beta_b(w))}}{1-z\bar w}.
\]
Taking its first $n$ coefficients in both variables gives the desired Toeplitz matrix. Substitution and multiplication on the vector-valued series give a triangular change of coordinates with nonzero diagonal, preserving independence.
\end{proof}

\begin{para}
The logarithm has unfolded one period. In the degree variable the relations are polynomial relations among finitely many normalized Frobenius traces. After the logarithm even one frequency contributes a whole interval to the Gram representation. It is this last matrix which should be put beside the matrix over $\Q$ when comparing strict positivity. The distinction persists even for an elliptic curve.
\end{para}

\begin{para}[An example]
On $y^2=x^3-x-1$ over $\F_3$ there is only the point at infinity. The polynomial is separable since its derivative is $-1$. Hence $p_1=\sqrt3$, $P_C(z)=1-\sqrt3 z+z^2$ and $p_2=1$. The first two normalized graphs give the positive matrix with diagonal $2$ and off-diagonal $\sqrt3$, of determinant one. The third gives the vector $(1,-\sqrt3,1)$ in the kernel. Each later kernel contains every translate of this vector which fits. Formula \eqref{eq:period} explains why the logarithmic matrix of the same curve has no such singular size.
\end{para}

\geomstep{geom:residual}{The intersection measured by a determinant quotient}
Write $G_N=((Z_i,Z_j)_C)_{0\le i,j\le N}$. Suppose $N\ge1$ and
$G_{N-1}$ is nonsingular. Let $b_N$ be the column with entries
$(Z_i,Z_N)_C$, $i<N$. These entries are real. The class
\[
 R_N=Z_N-\sum_{i<N}(G_{N-1}^{-1}b_N)_i Z_i
\]
is perpendicular to all the preceding classes. Subtract the indicated
combination of earlier rows from the last row and do the same with
the columns. Neither operation changes the determinant. We obtain
\[
 \frac{\det G_N}{\det G_{N-1}}
   =2g-b_N^{\rm t}G_{N-1}^{-1}b_N=-R_N^2\ge0 .
\]
Equality means numerical vanishing, by the index theorem on the
complement of the fibers. Thus a zero quotient gives a relation
against \emph{all} subsequent rows and applying $U_C$ gives its
translates. For $g>0$ the first such relation occurs at $N=d$.
Its monic polynomial is $P_{\min}$, so the two lines of the
restriction calculation first coincide in passing from
$\mathcal E_d$ to $\mathcal E_{d+1}$ in the degree coordinate.

For the double cover of \eqref{eq:quadgraph} this quotient itself
has an interpretation by restriction. Project $\Gamma_N^\circ$
off the span of the earlier $\Gamma_i^\circ$. The result is
$q^{N/2}R_N$. In the basis of the earlier unnormalized classes
$\Gamma_i^\circ$ the projection coefficients are rational, since
the system determining them has an invertible integral
intersection matrix and integral right-hand side. Clear the
denominators by a positive integer $l$ and apply
\cref{prop:graphdet} to the resulting integral combination.
Then $D^\circ\equiv lq^{N/2}R_N$ and
\[
 \frac{\det G_N}{\det G_{N-1}}
      =\frac{2}{l^2q^N}\deg\operatorname{div}(\det e_D).
\]
On the right the nonnegativity follows simply by counting zeros
with their orders. The equality case says that all the prescribed
coefficients can be assigned independently on every fiber.

The identical elimination for $K_{N-1}$ invertible gives
\[
 a=K_{N-1}^{-1}(c_{N-i})_{i<N},\qquad
 r_N=u_N-\sum_{i<N}a_i u_i,\qquad
 \frac{\det K_N}{\det K_{N-1}}=2b\,\mathcal W_\xi(r_N,r_N)
\]
by \cref{prop:return}. The elimination cannot supply the sign.
For instance, the abstract real Toeplitz data $c_0=c_1=1$, $c_2=0$
give the relation $(1,-1)$ in the first two rows. Padded by a zero
it pairs to $-1$ with the next row. This example concerns arbitrary
Toeplitz data. It explains why the passage from a relation in one
finite matrix to a relation in the whole space requires justification.

\subsection{From prime powers to exceptional curves}\label{sec:surface}

We return to \cref{prop:primeweil}. The first model in
\cref{thm:verticalmodel} gives the action of the involution on
individual zero coordinates. We now specify the surface, the
involution and the classes from the two terms on the line
$\Re(s)=3/2$, before separating any zero. All notation for the
following construction is local to these subsections. We use
$T_t f(x)=f(x-t)$.

Fix a rational prime $p$ and put $\ell_p=\log p$. In a vertical
intersection we weight local lengths by the logarithm of the residue
field size and extend bilinearly to complex coefficients. We set the
coefficient of the strict transform of the original fiber equal to
zero. This fixes the ambiguity from adding a multiple of the whole
fiber.

\begin{para}[The two ends of one fiber]

We give an intersection construction in which refinement means
pullback. Start on $\mathbb P^1_{\Z}$ with coordinate $X$ near
zero. Mark the fiber at $p$ by $(1,0)$ and the section $X=0$
by $(0,1)$. A marking $(b,a)$ records the orders of $p,X$.
Blow up a meeting of neighboring components, inserting their
sum between their two markings. All centers are rational over
$\F_p$. At a meeting with marks $(b,a),(d,c)$ in this order
there are local equations $y,z$ with
\[
           p=y^b z^d,\qquad X=y^a z^c,\qquad bc-ad=1 .
\]
Initially these are $p,X$. Substitution of $y,yz'$ or
$y'z,z$ in the two blowup charts proves the formulas and
the rule for the new mark. The surfaces remain regular, by
the local calculation for a regular point of a surface
(\href{https://stacks.math.columbia.edu/tag/0AGP}
{Stacks Project, Lemmas~54.3.1--2}).
For $b>0$ the slope of the mark is $u=a/b$.
Any finite set of positive rational slopes can be inserted.
In a neighboring basis a missing primitive vector has positive
coprime coordinates $(l,m)$. After inserting the sum, its
coordinates on the appropriate side are $(l-m,m)$ or
$(l,m-l)$, or it is the sum itself. The decreasing sum of
the coordinates proves termination. Two such sequences admit
a common refinement by taking the union of the required
insertions with their predecessors.
\end{para}

\begin{prop}[The vertical intersection and normalized pullback]\label{prop:rvmodel}
Let $A$ be continuous and piecewise affine on $[0,\infty)$, with
$A(0)=0$, finitely many breaks, all rational, and constant near
infinity. On a model containing the breaks put
\begin{equation}\label{eq:rvmodel}
 E_p(A)=\ell_p^{-1/2}\sum_{b>0} b A(a/b)\,C_{b,a},
\end{equation}
where $C_{b,a}$ is the strict transform of the component of the indicated mark and
the horizontal section has coefficient zero. The classes
are compatible under pullback to finer models. With the finite
intersection normalized as above one has
\begin{equation}\label{eq:rvdir}
 -E_p(A)\cdot\overline{E_p(B)}
       =\int_0^\infty A'(u)\overline{B'(u)}\,du .
\end{equation}
Write $\mathscr E_p y$ for the class of the primitive of\/ $y$
vanishing at zero, by completion in this norm. For $n\ge1$
normalized pullback by $\pi_n:X\mapsto X^n$ acts on $y$ by
\[
          U_{\log n} y(u)=\sqrt n\,y(nu).
\]
Its unitary extension to real parameters is
$U_t y(u)=e^{t/2}y(e^t u)$.
\end{prop}

\begin{proof}
On a linear interval the coefficient at the inserted mark,
before dividing by $\sqrt{\ell_p}$, is the sum of the old
coefficients. This holds also on the last interval, because
the function is constant there and the horizontal coefficient
is zero. This is exactly the total transform rule at a
transverse intersection.

Order the vertical components by slope $u_i=a_i/b_i$ starting
at $u_0=0$. Successive vertical neighbors meet with intersection
$\ell_p$, and no other distinct vertical components meet. The
whole fiber $\sum_i b_i C_i$ is the divisor of $p$, hence
its intersection with each vertical component is zero.
These equations determine the diagonal entries, including
at the two ends. Expanding the intersection and using the
equations yields
\[
 -E_p(A)\cdot\overline{E_p(B)}
  =\sum_i b_i b_{i+1}
       (A(u_{i+1})-A(u_i))\overline{(B(u_{i+1})-B(u_i))}.
\]
Only pairs of vertical neighbors are summed. Now
$u_{i+1}-u_i=1/(b_i b_{i+1})$. The last half-line has zero
derivative, proving \eqref{eq:rvdir}. The only constant function
with $A(0)=0$ is zero. The derivatives of the allowed functions contain
all compactly supported step functions with rational endpoints,
which are dense in $L^2(du)$. This proves the asserted identification
of the completion. The coefficient at any fixed
mark is continuous in this norm, by
$|A(u)|\le\sqrt u\,\|A'\|_2$.

For a given target choose a source containing the preimages
of all target breaks and all target rays under
$(b,a)\mapsto(b,na)$, and subdivide to determinant one as
above. Every consecutive pair then maps inside one target
cone. The target local equations in that cone are Laurent
monomials in $p,X$ by the determinant-one identity. Replacing
$X$ by $X^n$ gives monomials in the source equations with
nonnegative exponents, because both image vectors are in
the target cone. They define the morphism in these charts
and agree on overlaps by equality where $p$ and $X$ are both invertible. Outside
the inverse image of the original center the usual power map
already suffices. The pullback coefficient at a source ray
is obtained by evaluating the linear interpolation of the
target coefficients at $(b,na)$. Thus
\[
           n^{-1/2}\pi_n^* E_p(A)=E_p(n^{-1/2}A(n\,\cdot\,)).
\]
Differentiating gives the stated formula. Substitution in
\eqref{eq:rvdir} proves unitarity, including surjectivity by
inverse dilation in the completion. Integer pullbacks and
their inverses give positive rational dilations. Their logs
are dense in $\R$, and continuity on compactly supported
continuous vectors, followed by density, proves the extension.
\end{proof}

Repeat the construction with $X^{-1}$ at infinity, using the same
sequence of subdivisions. The strict transform of the original fiber is the only common
component. Exceptional curves on opposite branches are disjoint.
Inversion $\iota$ exchanges the two marked charts, hence lifts at
every step by functoriality of the blowup of the union of the two
centers. In particular its action on the two copies of the vertical
space is induced by a morphism of the surface. It commutes with the
power maps on symmetric refinements, as is seen on the generic fiber
and then by separatedness.

We write $\mathscr E^0,\mathscr E^\infty$ for the two slope
isometries of \cref{prop:rvmodel}. Their common norm is the one
given by negative intersection. Each exceptional class is perpendicular
to the full fiber and to every line bundle pulled back from the
original model, by the projection formula. This is the vertical
counterpart of removing the two degrees on the square. More explicitly,
with zero Green functions on vertical divisors let $V$ be the whole
fiber divided by $\ell_p$ and $\overline H$ the pullback of a smoothly
metrized $\mathcal O(1)$. Then $V^2=0$, $\overline H\cdot V=1$
by the degree on the original fiber, and
$U=\overline H-\tfrac12\overline H^2 V$ satisfies
$U^2=0$, $U\cdot V=1$. The self-intersection of $\overline H$ is an arithmetic
intersection number. Its value cancels in computing $U^2$.
Only the finite vertical formula \eqref{eq:rvdir} is needed for
the pairings among the exceptional classes.

In particular consider the models $S_N$ obtained by always blowing
up the meeting with the horizontal section, $N$ times at either end.
The successive new marks are $(1,1),\ldots,(1,N)$ on each branch.

\begin{center}
\begin{tikzpicture}[x=1.18cm,y=1cm,font=\small]
 \draw[thick] (-3,0)--(3,0);
 \draw[densely dashed] (-3.8,0)--(-3,0) (3,0)--(3.8,0);
 \node[left] at (-3.8,0) {$X=0$};
 \node[right] at (3.8,0) {$X=\infty$};
 \foreach \j in {1,2,3}{
  \filldraw[fill=white,line width=.65pt] (-\j,0) circle[radius=2.5pt];
  \filldraw[fill=white,line width=.65pt] (\j,0) circle[radius=2.5pt];
  \node[below=3pt] at (-\j,0) {$C^0_{1,\j}$};
  \node[below=3pt] at (\j,0) {$C^\infty_{1,\j}$};
 }
 \fill (0,0) circle[radius=2.5pt];
 \node[below=3pt] at (0,0) {$C_{1,0}$};
 \draw[<->,>=stealth] (-2,.15) to[bend left=17] node[above] {$\iota^*$} (2,.15);
\end{tikzpicture}

{\small Dual graph on $S_3$. The filled vertex is the original fiber's
strict transform.\\ Inversion reflects the diagram about this vertex.}
\end{center}

For $I_j=[j,j+1)$ the primitive of $\one_{I_j}$ is
$\min(1,(u-j)_+)$. Thus on $S_N$ the classes
\begin{equation}\label{eq:cellbasis}
 E_j^\delta=\mathscr E^\delta\one_{I_j}
   =\ell_p^{-1/2}\sum_{k=j+1}^N C_{1,k}^{\delta},
 \qquad 0\le j<N,\quad \delta\in\{0,\infty\},
\end{equation}
form an orthonormal basis for negative intersection on the exceptional
span. Each is the normalized total transform of the exceptional
curve created at its own step. Inversion exchanges $E_j^0$ and
$E_j^\infty$. We will omit the interval $I_0$ so that the tests in
the logarithmic coordinate have compact support.

\medskip
To see how the power maps act, compare classes on a common refinement.
For $i,j\ge1$ one has, on either branch,
\begin{equation}\label{eq:incidence}
 -\pi_n^* E_j^\delta\cdot E_i^\delta
 =\int_{I_i} n\one_{I_j}(nu)\,du
 =\one_{\{ni\le j<n(i+1)\}} .
\end{equation}
Indeed the small interval $I_j/n$ is contained in a single integral
cell up to endpoints. In particular the effect of pullback followed
by projection is given by integer division. The index $0$ is lost
when $n>j$. This accounts for the cutoff in the prime formula below.

\subsection{The mixed intersection from the Euler product}\label{sec:mixsurface}
The map $\mathcal J:L^2(\R,dx)\to L^2(\R_{>0},du)$,
$\mathcal J y(u)=u^{-1/2}y(-\log u)$, is unitary by substitution.
Put $\mathcal L^\delta=\mathscr E^\delta\mathcal J$. Then
\[
 \mathcal J T_t=U_t\mathcal J,\qquad
 \mathcal L^\delta T_{\log n}=n^{-1/2}\pi_n^*\mathcal L^\delta .
\]
The square root has the same origin as in the graph calculation.
The remaining factors will come from the two sides of the explicit
formula.

Let $C$ now denote the Fourier multiplier
with symbol $m$ below.
We use $\Lambda(n)$ for the von Mangoldt function and the conventions
on $D,\kappa,e,\chi$ in \cref{prop:primeweil}. With
$\nu=\tfrac12+\kappa$ put
\begin{equation}\label{eq:rvsymbol}
\begin{aligned}
 m(y)=\frac{\xi'}\xi(3/2-iy)
  ={}&\frac12\log\frac D\pi+
       \frac12\psi\left(\frac{1+\nu-iy}{2}\right)
       +e\left(\frac1{1/2-iy}+\frac1{3/2-iy}\right)\\
     &-\sum_{n\ge2}\frac{\chi(n)\Lambda(n)}{n^{3/2}}e^{iy\log n}.
\end{aligned}
\end{equation}
The Dirichlet series is absolutely convergent on this line. The
symbol is $O_\xi(\log(2+|y|))$ by Stirling's formula. Consequently
the vectors below are defined in $L^2$ even for the tests of
\cref{lem:steps}.
\[
 A_f=e^x f,\qquad h_f=e^{-x}f,\qquad B_f=Ch_f,\qquad
 Z(f)=\mathcal L^0 A_f+\mathcal L^\infty B_f.
\]
For general tests the last expression is understood in the completion
for negative intersection.

\begin{thm}[The two branches]\label{thm:branch}
For compactly supported functions $f,g$ of bounded variation,
without any assumption on the position of the zeros,
\begin{equation}\label{eq:rvmixed}
 \mathcal W_\xi(f,g)=
    \langle B_f,A_g\rangle+\langle A_f,B_g\rangle
       =-Z(f)\cdot\iota^*\overline{Z(g)}.
\end{equation}
For a translation by $\log n$ one has, in the order $0,\infty$,
\begin{equation}\label{eq:rvcov}
 Z(T_{\log n}f)=
   \begin{pmatrix}n&0\\0&n^{-1}\end{pmatrix}
                     n^{-1/2}\pi_n^* Z(f).
\end{equation}
\end{thm}
\begin{proof}
For smooth compact tests put $k=f*g^*$. In the proof of
\cref{prop:primeweil} keep the integral on $\Re(s)=3/2$.
In the term containing $\widehat k(-i(s-1/2))$ use $s=3/2+iy$.
Then
\[
  \widehat k(y-i)=\widehat f(y-i)\overline{\widehat g(y+i)}
                 =\widehat{A_f}(y)\overline{\widehat h_g(y)} .
\]
In the other term use $s=3/2-iy$ and reverse the integration
limits. Now $\widehat k(y+i)=\widehat h_f(y)\overline{\widehat{A_g}(y)}$.
Since $(\xi'/\xi)(3/2+iy)=\overline{m(y)}$, the sum is
\[
\frac1{2\pi}\int_\R
 \left(\widehat{A_f}(y)\overline{m(y)\widehat h_g(y)}
      +m(y)\widehat h_f(y)\overline{\widehat{A_g}(y)}\right)\,dy .
\]
Apply Plancherel. The smooth approximations in \cref{lem:steps} give
$L^2$ convergence also of $B_f$. Indeed the approximants to $h_f$ have uniformly bounded variation on a common compact set after multiplication of the approximants to $f$ by $e^{-x}$, and
$\log^2(2+|y|)/(1+|y|)^2$ is integrable. The two slope spaces
are orthogonal and $\iota^*$ exchanges them, giving the second
equality. Finally $C$ commutes with translations, so
$A_{T_t f}=e^t T_t A_f$ and $B_{T_t f}=e^{-t}T_t B_f$. This proves
\eqref{eq:rvcov}.
\end{proof}

The reciprocal factors in \eqref{eq:rvcov} cancel in the mixed
intersection. They do not cancel in the ordinary norm. For example,
the two terms in the ordinary squared norm after this translation are
$n^2\|A_f\|^2$ and $n^{-2}\|B_f\|^2$. This is a difference
from the action of normalized Frobenius on the graph space.

\subsection{An exact intersection on each finite surface}\label{sec:celltheorem}

We now choose the first component of $Z(f)$ on a finite model.
Let $V_N$ be the span of $\one_{I_j}$ for $1\le j<N$ and $P_N$
the orthogonal projection onto $V_N$ in $L^2(du)$. We identify
a column $a=(a_j)_{1\le j<N}$ with $\sum_j a_j\one_{I_j}$.
Set
\begin{equation}\label{eq:chosenweight}
 \phi_j(x)=e^{-3x/2}\one_{I_j}(e^{-x}),\qquad
 \phi_a=\sum_j a_j\phi_j,\qquad
 \mathcal J A_{\phi_a}=a,\quad \mathcal J h_{\phi_a}=u^2a .
\end{equation}
The first of the last two identities explains the exponent $3/2$.
The second explains the weight in the prime sum. Define
\[
 L_Na=P_N\mathcal J B_{\phi_a},\qquad
 Z_N(a)=\sum_{j=1}^{N-1}\big(a_jE_j^0+(L_Na)_jE_j^\infty\big).
\]
Since both first components lie in $V_N$, projection of the second
components preserves the mixed products exactly. Thus
\begin{equation}\label{eq:cellpolar}
 \mathcal W_\xi(\phi_a,\phi_b)=-Z_N(a)\cdot\iota^*\overline{Z_N(b)}
           =\langle (L_N+L_N^*)a,b\rangle .
\end{equation}
In contrast, projecting both components of an arbitrary pair of
vectors would generally change its inner product.

\begin{thm}[Prime powers as projected pullbacks]\label{thm:cellmap}
Let $d_j=((j+1)^3-j^3)/3$, $\Delta_N=\operatorname{diag}(d_j)$ and
\[
 (R_N(t))_{ij}=e^{5t/2}\int_{I_i}u^2\one_{I_j}(e^t u)\,du,\quad
 c_\xi=\tfrac12\log(D/\pi)+\tfrac12\psi((1+\nu)/2).
\]
Then $L_N$ is real upper triangular. Its entries are given by
\begin{align}
 L_N={}&c_\xi\Delta_N+
   \int_0^\infty\frac{e^{-(1+\nu)t}}{1-e^{-2t}}\,
                    (\Delta_N-R_N(t))\,dt \notag\\
 &+e\int_0^\infty (e^{-t/2}+e^{-3t/2})R_N(t)\,dt
       -\sum_{2\le n<N}\frac{\chi(n)\Lambda(n)}{n^2}
                    B_N(n)\Delta_N ,\label{eq:cellmap}\\
 (B_N(n))_{ij}={}&-\pi_n^* E_j^0\cdot E_i^0
                        =\one_{\{ni\le j<n(i+1)\}} .\notag
\end{align}
All integrals converge absolutely entrywise. In particular the
divisors for a fixed column are compatible under total transform as
$N$ increases.
\end{thm}
\begin{proof}
The multiplier $e^{ity}$ is $T_t$. Its effect on $h_{\phi_j}$
after applying $\mathcal J$ and projecting is the $j$-th column of
$R_N(t)$, since $U_t(u^2\one_{I_j})=e^{5t/2}u^2\one_{I_j}(e^tu)$.
In particular $R_N(0)=\Delta_N$ and
\[
 R_N(t)_{ij}=\frac{e^{-t/2}}3
  \left[\min(j+1,e^t(i+1))^3-\max(j,e^t i)^3\right]_+,
 \qquad [x]_+=\max(x,0).
\]
Thus $R_N(t)$ is upper triangular for $t\ge0$, equals
$\Delta_N+O_N(t)$ at zero and vanishes for $t\ge\log N$.

For clarity, the digamma difference
$\psi(z)-\psi(z_0)=\sum_{k\ge0}((k+z_0)^{-1}-(k+z)^{-1})$
for positive real parts, with $z_0=(1+\nu)/2$ and $z=z_0-iy/2$,
gives
\[
 \tfrac12(\psi(z)-\psi(z_0))
   =\int_0^\infty\frac{e^{-(1+\nu)t}}{1-e^{-2t}}
                           (1-e^{iy t})\,dt.
\]
Insert the exponential integrals for the fractions and change
variables by a factor of two. Summation is justified by
$|1-e^{iy t}|\le\min(2,|y|t)$. The same bound, integrated
against the kernel, is $O(1+\log(2+|y|))$, so the truncated
multipliers converge on $h_{\phi_j}$ in $L^2$. Equivalently,
the $L^2$ translation difference of this piecewise smooth compact
function is $O_j(\sqrt t)$ at zero. The two pole fractions are
ordinary Laplace integrals. This proves the first three terms
of \eqref{eq:cellmap}.

At $t=\log n$, substitution $v=nu$ in the cell integral gives
\[
 R_N(\log n)_{ij}
   = n^{-1/2}\int_{nI_i\cap I_j}v^2\,dv
   = n^{-1/2}d_j(B_N(n))_{ij}
\]
by \eqref{eq:incidence}. Multiplication by $n^{-3/2}$ gives
exactly $n^{-2}$ in \eqref{eq:cellmap}. This also shows why the
prime power term has no diagonal. Every entry is independent of
the cutoff once its indices occur. Upper triangularity makes the
added coordinates of $L_{N+1}(a,0)$ zero, so \eqref{eq:cellbasis}
proves the total transform assertion.
\end{proof}

\begin{para}[An inert prime and a split prime for $\chi_8$]
For $\chi_8(n)=\bigl(\tfrac{8}{n}\bigr)$ in Kronecker notation, $D=8$,
$\kappa=e=0$ and $\chi_8(2)=0$. On $S_4$ the only nonzero
prime contribution to $L_4$ comes from $3$. The pullback of
$E_3^0$ has slope $3\one_{[1,4/3)}$, so its projection has
coefficient one at $E_1^0$. Since $\chi_8(3)=-1$, the contribution
to the $(1,3)$ entry is $d_3\log(3)/9=37\log(3)/27$.
It occurs with the same sign in the reflected entry of $L_4+L_4^*$.
For comparison, the first power of the split prime $7$ contributes
$-d_7\log(7)/49$ at $(1,7)$ on $S_8$. The auxiliary fiber $p$
has no role in the splitting law. The map for a prime power $n$
acts on this same fiber for every $n$. Its coefficient
$\chi(n)\Lambda(n)$ comes from the Euler product. The construction
does not identify the individual primes with geometric points of
that fiber.
\end{para}

\subsection{Recovery of the coefficients from distant prime powers}\label{sec:jump}

Write $H_N=L_N+L_N^*$ and denote the consistent infinite table of
entries by $(H_{ij})_{i,j\ge1}$. No boundedness of this infinite
matrix is assumed. We use only its entries and finite combinations.

\begin{thm}[Recovery from two columns]\label{thm:jumprecovery}
Extend a finite column $v$ by zeros, including $v_0=0$. Set
$w_j=d_j^{-1}\sum_i v_i H_{ij}$. For every fixed integer $r\ge1$
and all sufficiently large primes $\ell\nmid D$,
\begin{equation}\label{eq:jump}
 w_{\ell r}-w_{\ell r-1}=
 -\frac{\chi(\ell)\log\ell}{\ell^2}(v_r-v_{r-1})
             +O_{\xi,v,r}(\ell^{-2}).
\end{equation}
In particular $v$ is determined by the tail of\/ $(w_j)$.
\end{thm}
\begin{proof}
Fix $i$ and let $j>2(i+1)$. Only $(L_N)_{ij}$ contributes to
$H_{ij}$. The prime part of $w_j$ is exactly
\[
 -\sum_{n\ge2}\frac{\chi(n)\Lambda(n)}{n^2}v_{\lfloor j/n\rfloor}
\]
when $j$ exceeds the support of $v$. In subtracting the formula
at $j-1$, the floors differ precisely for $n\mid j$. At $j=\ell r$
and $\ell>r$ a prime power divisor either divides $r$ or equals
$\ell$. In the first case both indices exceed the support for large
$\ell$. In the second case they are $r$ and $r-1$.

It remains to justify that the other terms cannot obscure this jump.
Put
\[
 b_\xi(t)=-\frac{e^{-(1+\nu)t}}{1-e^{-2t}}
             +e(e^{-t/2}+e^{-3t/2}).
\]
For $t\ge1$, $|b_\xi(t)|+|b_\xi'(t)|\ll_\xi e^{-t/2}$.
In the off-diagonal integral first set $y=e^tu$ with $u\in I_i$,
then integrate in $y\in I_j$. Dividing by $d_j$ gives
\[
 \frac1{d_j}\int_j^{j+1} y^2\,b_i(y)\,dy,\qquad
 b_i(y)=\int_i^{i+1}u^{-1/2}y^{-1/2}
                                b_\xi(\log(y/u))\,du .
\]
For $y\ge \exp(1)(i+1)$, differentiation under this last integral
gives $b_i(y)=O_{\xi,i}(y^{-1})$ and $b_i'(y)=O_{\xi,i}(y^{-2})$.
The difference of the two normalized integrals is bounded by the
oscillation of $b_i$ on $[j-1,j+1]$, hence is $O_{\xi,i}(j^{-2})$.
For $e=0$ the stronger decay $e^{-(3/2+\kappa)t}$ gives
$O_{\xi,i}(j^{-3-\kappa})$ for this difference. Summing over the fixed
support proves \eqref{eq:jump}. Multiplication by
$-\ell^2/(\chi(\ell)\log\ell)$ and passage to the limit recover
$v_r-v_{r-1}$. Start with $v_0=0$ and sum the jumps.
\end{proof}

Thus a relation in one finite matrix can be tested against two
later columns. If $v\ne0$ at least one of the two pairings must be
nonzero for every sufficiently large prime at a suitable boundary
$r$. This assertion uses only the prime formula.

\subsection{Exhaustion of the negative index}\label{sec:exhaust}

\begin{thm}[The index of the finite surfaces]\label{thm:cellindex}
Counting distinct zeros, one has
\begin{equation}\label{eq:cellindex}
 \lim_{N\to\infty}n_-(H_N)
  =\operatorname{ind}_-(\mathcal W_\xi|_{C_c^\infty(\R)})
  =\#\{\rho:\xi(\rho)=0,\ \Re(\rho)>1/2\}.
\end{equation}
The indices are nondecreasing and their limit may be infinite.
All the $H_N$ are positive semidefinite if and only if all are
positive definite, and these conditions are equivalent to every
zero of\/ $\xi$ lying on the critical line.
\end{thm}
\begin{proof}
For a Hermitian form the negative index is the supremum of the
dimensions of its negative definite subspaces. The second equality was proved in
\cref{cor:fullindex}. We prove that the finite surfaces recover
this same index.

For the first equality the upper bound follows by smoothing the
finite tests as in \cref{lem:steps}. The lower bound requires some
care. The mesh of the cells $I_j$ stays equal to one. Given finitely
many smooth tests $f$, put $a_f(u)=u^{-3/2}f(-\log u)$ on $u>0$.
They have common compact support away from zero. For an integer
$M\to\infty$ replace each $a_f$ by its left endpoint values on
$[j/M,(j+1)/M)$. Call the resulting function $a_{f,M}$. These functions converge
uniformly to $a_f$ and have uniformly bounded total variation,
since the sum of the absolute values of successive differences
is at most $\int_0^\infty |a_f'(u)|\,du$. Consequently
\[
 g_{f,M}(x)=e^{-3x/2}a_{f,M}(e^{-x})
\]
converges to $f$ under the hypotheses of \cref{lem:steps}.
Now use the \emph{same} translation on all these tests. Directly,
\[
 T_{-\log M}g_{f,M}(x)
   =M^{-3/2}e^{-3x/2} a_{f,M}(e^{-x}/M)
   =M^{-3/2}\sum_{j\ge1} a_f(j/M)\phi_j(x)
\]
for all sufficiently large $M$. The term at zero vanishes. A common
translation preserves the convolution with the reflected test,
hence the full pairing. Every finite negative definite Gram matrix
on smooth tests therefore occurs to arbitrary precision on one
$S_N$. Negative definiteness persists in a sufficiently small
neighborhood. The $H_N$ are leading principal submatrices of one
another, proving monotonicity and equality.

Finally suppose all $H_N$ are semidefinite. A null vector on one
level, extended by zeros, has square zero on every later level.
Cauchy--Schwarz for a positive semidefinite form forces all its
later pairings to vanish. By \cref{thm:jumprecovery} it was zero.
The functional equation gives symmetry across the critical line,
so \eqref{eq:cellindex} proves the asserted equivalences.
\end{proof}

\subsection{The sign of the next intersection}\label{sec:nextcell}
In the symmetric and antisymmetric bases
$(E_j^0\pm E_j^\infty)/\sqrt2$ the coordinates of $Z_N(a)$ are
$(a+L_Na)/\sqrt2$ and $(a-L_Na)/\sqrt2$. Write $\|\cdot\|_-$ for
the norm from negative intersection. Thus
\begin{equation}\label{eq:actualdefect}
 \|Z_N(a)\|_-^2=\|a\|^2+\|L_Na\|^2,\qquad
 \mathcal W_\xi(\phi_a,\phi_a)
   =\tfrac12\big(\|a+L_Na\|^2-\|a-L_Na\|^2\big).
\end{equation}
The vertical index theorem controls the first expression.
The inequality required of the second is
$\|(I-L_N)a\|\le\|(I+L_N)a\|$ for all $a$. If it holds,
$I+L_N$ is injective since $(I+L_N)a=0$ would force
$(I-L_N)a=0$ as well. Equivalently $I+L_N$ is invertible and
$(I-L_N)(I+L_N)^{-1}$ is a contraction. This gives a comparison
between two lengths in ordinary negative intersection.

Suppose $H_N$ is positive definite. Write $b=(H_{iN})_{1\le i<N}$
and $c=H_{NN}$. Let $z_j=Z_{N+1}(\mathbf e_j)$ for the coordinate
vectors $\mathbf e_j$. Then
\[
 R=z_N-\sum_{i<N}(H_N^{-1}b)_i z_i,\qquad
 -R\cdot\iota^*\overline R
     =c-b^*H_N^{-1}b=\frac{\det H_{N+1}}{\det H_N}.
\]
Indeed $R$ pairs to zero against the old span for the twisted form.
Subtracting the indicated combination in the last column and its
conjugate in the last row proves the determinant identity. Its sign
is precisely the new condition. Ordinary negative intersection
bounds $-R\cdot\overline R$. For the curve these two roles were
played by the same form.

\subsection{The growth exponents on the finite surfaces}\label{sec:edgerate}
A change of variable $u=e^{-x}$ gives
$\|\phi_a\|_2^2=\sum_j d_j|a_j|^2$. In this metric translates of a
fixed test have equal size, just as the normalized graphs have equal
length. Write $G_N^{\rm ar}=\Delta_N^{-1/2}H_N\Delta_N^{-1/2}$.
Let $\lambda_{k,N}$ be the $k$-th largest eigenvalue of its negative
part, padded by zeros. Equivalently, it is the positive part of
the $k$-th largest eigenvalue of $-G_N^{\rm ar}$ for $k<N$. Put
\[
 \beta_k=\sup\bigl(\{0\}\cup
       \{b>0:\#\{\rho:\xi(\rho)=0,\ \Re(\rho)\ge1/2+b\}\ge k\}\bigr),
 \qquad \sigma_\xi=\beta_1.
\]
Zeros inside the braces are distinct. We do not assume that the supremum defining $\beta_k$ is attained.

\begin{thm}[Growth of the individual negative eigenvalues]\label{thm:edge}
For each fixed integer $k\ge1$,
\begin{equation}\label{eq:edge}
 \lim_{N\to\infty}\frac{\log(1+\lambda_{k,N})}{\log N}
                  =\beta_k.
\end{equation}
In particular $1+\lambda_{1,N}=N^{o(1)}$ even along one unbounded
sequence forces $H_N$ to be positive definite for every $N$.
\end{thm}
\begin{proof}
\emph{The upper bound.}
There are at most $k-1$ zeros with $\Re(\rho)>1/2+\beta_k$. Otherwise
the smallest distance to the critical line of $k$ such zeros contradicts the
definition. Impose one linear condition $\widehat{\phi_a}(-i(\rho-1/2))=0$
at each of them.
Both terms from each reflected pair then vanish in the quadratic form of Weil,
and only $|\Re(\rho)-1/2|\le\beta_k$ remains. The conditions persist
under translation since it multiplies each evaluation by a nonzero
exponential.

Take $\|\phi_a\|_2=1$ subject to these conditions. Translate this test to a function $f$
supported on $[-L,L]$ with $L=\tfrac12\log N$. Translation leaves
the value of the quadratic form unchanged. For
$|\Re(z)|\le\beta_k$ we have the crude bound
\begin{equation}\label{eq:edgevar}
 |\widehat f(-iz)|\ll \frac{N e^{\beta_k L}}{1+|\Im(z)|}.
\end{equation}
In fact on the $j$-th cell the maximum absolute value before
translation is at most $(j+1)^{3/2}|a_j|$ and the variation,
including both endpoint jumps, is at most twice this. The sum
of these maxima is $O(N)$ by Cauchy--Schwarz and
$\sum_{j<N}(j+1)^3/d_j=O(N^2)$. The translated function has the
same variation. Multiplication by $e^{x\Re(z)}$ introduces a factor of at most
$O(e^{\beta_k L})$ in this bound by monotonicity of the weight.
Integration by parts gives the estimate at large frequency, and
$\|f\|_1\le\sqrt{2L}$ suffices for the rest.

Set $T=N^4$. The classical bound $O_\xi(\log(2+|t|))$ for the
number of zeros, with multiplicity, with $\Im(\rho)$ in a unit interval
proved in \S\ref{app:pairing} gives
\[
 \sum_{\substack{|\Im(\rho)|>T\\ |\Re(\rho)-1/2|\le\beta_k}}m_\rho |\widehat f(-i(\rho-1/2))|^2
           \ll_\xi N^{2+\beta_k}\frac{\log(2T)}{T}.
\]
For the lower frequencies take disks of radius
$\delta=(2+2L)^{-1}$ about the points $\rho-1/2$ for the remaining zeros up to height $T$. The mean value inequality
for $|\widehat f(-iz)|^2$ bounds each value by its disk integral divided by
$\pi\delta^2$. The multiplicity of overlap is $O_\xi(\log(2T))$.
By Plancherel on each vertical line,
\[
 \int_\R |\widehat f(t-is)|^2\,dt
       =2\pi\int |f(x)|^2 e^{2sx}\,dx
       \le 2\pi e^{2(\beta_k+\delta)L}
             \quad (|s|\le\beta_k+\delta).
\]
Integrating over this bounded range of $s$ and using $\delta L<1$
bounds the lower frequency sum by $O_\xi(N^{\beta_k}\log^3(2N))$.
Cauchy--Schwarz in \eqref{eq:weilform} and symmetry under
$\rho\mapsto1-\bar\rho$ give the same bound for the absolute value
of the quadratic form of Weil. The variational principle on a subspace of codimension at most $k-1$
now gives $\lambda_{k,N}\ll_\xi N^{\beta_k}\log^3(2N)$. This proves
the theorem if $\beta_k=0$.

\medskip
\noindent\emph{Dilates of one cell.}
Take $\phi=\phi_1$ and consider
\begin{equation}\label{eq:edgeB}
\begin{gathered}
 B(t)=\mathcal W_\xi(T_t\phi,\phi)=\sum_\rho c_\rho e^{(\rho-1/2)t},\\
 c_\rho=m_\rho\,\widehat\phi(-\gamma)\widehat\phi(\gamma),\qquad
 \widehat\phi(-iz)=\frac{2^{3/2-z}-1}{3/2-z}.
\end{gathered}
\end{equation}
Indeed $\widehat\phi(-iz)=\int_1^2 u^{1/2-z}\,du$. No $c_\rho$ vanishes since
$|\Re(\rho)-1/2|\le1/2$. Also $\sum_\rho |c_\rho|<\infty$ and $B$ is
real and even. For every integer $m\ge1$,
\[
 T_{-\log m}\phi=m^{-3/2}\sum_{j=m}^{2m-1}\phi_j .
\]
Consequently $v(t)=T_{-t}\phi$, for $t=\log m$, belongs to
the test space on $S_N$ whenever $1\le m\le N/2$. Common translation and evenness give
$\mathcal W_\xi(v(t),v(s))=B(t-s)$.
We need values between the logarithms of integers. From
$|c_\rho|\ll m_\rho/(1+|\rho|^2)$ and the unit interval bound,
for $t\ge0$, $0<h\le1/2$,
\[
 |B(t+h)-B(t)|\ll_\xi e^{\sigma_\xi t} h\log^2(2/h).
\]
Indeed bound $|e^{(\rho-1/2)h}-1|$ by a constant times
$\min(1,h|\rho-1/2|)$ and split at $|\Im(\rho)|=1/h$. Up to this point
the sum is bounded by a constant times
$h\sum_{k\le1/h}\log(2+k)/(1+k)$, with the tail
$O_\xi(h\log(2/h))$. Taking $m=\lfloor e^t\rfloor$ shows that
for each fixed $s$,
\begin{equation}\label{eq:roundcell}
 B(\log\lfloor e^t\rfloor-s)
 =B(t-s)+O_{\xi,s}((1+t)^2e^{(\sigma_\xi-1)t})\qquad(t\to\infty).
\end{equation}

\medskip
\noindent\emph{Separating $k$ prescribed zeros.}
Choose distinct $\rho_1,\ldots,\rho_k$ with
$\beta=\min_i(\Re(\rho_i)-1/2)>0$. Take $\epsilon>0$ so small that
$\epsilon<1/2$ and $\epsilon\sigma_\xi<(1-\epsilon)\beta$.
Set $T=\log(N/2)$, $l=\lfloor\epsilon T\rfloor$, $a=T-l$.
In what follows $N$ is large enough that $l\ge1$.
For each $i$ we construct a complex density $\mu_i$ on $[0,l]$ of
uniformly bounded $L^1$ norm, with
\begin{equation}\label{eq:select}
 \int_0^l e^{(\rho-\rho_i)u}\mu_i(u)\,du
  =\begin{cases}
       1&\rho=\rho_i,\\
       O_{\xi,\rho_i,\epsilon}(\exp(-2(l-1)/\epsilon))&\rho\ne\rho_i .
    \end{cases}
\end{equation}
The bound is uniform in all other zeros. Take a nonnegative
$\eta\in C_c^\infty(0,1)$ of integral one and set
$\widehat\eta(-iz)=\int\eta(u)e^{zu}\,du$. Repeated integration by parts
gives rapid decay as $|\Im(z)|\to\infty$, uniformly for $|\Re(z)|\le1$.
Choose $R$ so that $|\widehat\eta(-iz)|\le\exp(-2/\epsilon)$ there when
$|\Im(z)|>R$. Let $P_i$ be the product of the factors
$1-z/(\rho-\rho_i)$ over the finitely many distinct other zeros
with $|\Im(\rho-\rho_i)|\le R$. Put
\[
 \mu_i=(P_i(-d/du)\eta)*\eta^{*(l-1)}
\]
with the zeroth convolution power the unit mass at zero. Its norm
is at most $\|P_i(-d/du)\eta\|_1$, independently of $l$.
Integration by parts gives the transform $P_i(z)\widehat\eta(-iz)^l$.
At the selected zero it equals one. The polynomial annihilates the
other zeros in the bounded interval. Outside it, $P_i(z)\widehat\eta(-iz)$ is bounded
on the strip and the remaining $l-1$ factors prove \eqref{eq:select}.

\medskip
\noindent\emph{Two groups of translates.}
Choose a prime $b$ for which $b^{1/2-\rho_i}$ are distinct. Each pair
of equal real parts rules out at most one prime since the logarithms
of two distinct primes have irrational ratio. Take the fixed vectors
$g_j=v(j\log b)$ for $0\le j<k$ and the varying vectors
\[
 f_i=\int_0^l e^{(1/2-\rho_i)u}\mu_i(u)
                 v(\log\lfloor e^{a+u}\rfloor)\,du,\qquad 1\le i\le k.
\]
Each integral is a finite linear combination on $S_N$. All $2k$
norms are bounded independently of $N$ by translation invariance
of the $L^2$ norm, $\Re(\rho_i)>1/2$ and the uniform $L^1$ bounds.

For fixed $s=j\log b$, \eqref{eq:roundcell} allows us to remove
the integer part in the mixed entry with an error $o(1)$, uniformly
since $a\to\infty$. Insert \eqref{eq:edgeB} under the integral,
which is legitimate by absolute convergence for each $N$. Then
\[
 \mathcal W_\xi(f_i,g_j)
   =\sum_\rho c_\rho e^{(\rho-1/2)(a-s)}
                   \int_0^l e^{(\rho-\rho_i)u}\mu_i(u)\,du+o(1)
   =c_{\rho_i} e^{(\rho_i-1/2)a} b^{j(1/2-\rho_i)}+o(1).
\]
Indeed $0\le a-s\le T$ for large $N$. By \eqref{eq:select} the
sum over all other zeros, including those of arbitrarily large
height, is bounded in absolute value by a constant times
\[
    e^{\sigma_\xi T-2(l-1)/\epsilon}\sum_\rho|c_\rho|
    \ll_{\xi,\epsilon} e^{-3T/2},
\]
since $l\ge\epsilon T-1$ and $\sigma_\xi\le1/2$.
All constants here may depend on the chosen zeros and $\epsilon$.
The Vandermonde matrix $(b^{j(1/2-\rho_i)})_{i,j}$ is fixed and invertible.
The least singular value of the mixed block is therefore
$\gg e^{\beta a}$. The block on the $g_j$ is fixed. The block on
the $f_i$ has norm $O(e^{\sigma_\xi l})$ since any two times in their
definition differ by at most $l+1$ and
$|B(t)|\le e^{\sigma_\xi|t|}\sum_\rho |c_\rho|$.

We use the coefficient matrix acting on the first variable, so
the mixed block is the transpose of the table of mixed pairings.
Transposition preserves singular values.
The Hermitian matrix with only the two off-diagonal blocks has
$k$ negative eigenvalues equal to the negatives of the singular
values of the mixed block, by singular value decomposition. Restoring
the two diagonal blocks changes every eigenvalue by
$O(1+e^{\sigma_\xi l})=o(e^{\beta a})$. Hence on a $k$-dimensional
coefficient subspace the quadratic form of Weil is at most $-c e^{\beta a}$
times the squared Euclidean norm of the coefficients, for some
$c>0$. The map to tests is injective there by strict negativity.
The squared $L^2$ norm of a combination is at most a constant times
the same squared coefficient norm, by Cauchy--Schwarz and boundedness
of the $2k$ norms. The variational principle gives
$\lambda_{k,N}\gg e^{\beta a}$.

It follows that the lower limit in \eqref{eq:edge} is at least
$(1-\epsilon)\beta$. First let $\epsilon$ decrease to zero for the
chosen zeros, then take the supremum over all such choices. This
gives $\beta_k$. The last assertion follows by taking $k=1$ and
using \cref{thm:cellindex}.
\end{proof}

\begin{para}[What the two exponents measure]
The rates in \cref{thm:inertia} use a Cayley coordinate with a
fixed parameter $b$. A zero is measured there by the modulus of
$(i\gamma+b)/(i\gamma-b)$. The rates in \cref{thm:edge} use the full
length $\log N$ of the support, so a zero to the right of the line is measured by $\Re(\rho)-1/2$. The same prime formula gives both pairings.
\end{para}

\begin{para}[One interval and its subdivisions]\label{geom:block}
Can the sign be tested on a part of the surface on which we
already know the signs of both diagonal terms? Fix an integer
$r\ge1$. The image of $[r,r+1)$ under multiplication by $N$
is the union of the $N$ intervals with indices $rN\le j<(r+1)N$.
In the space of tests we have
\[
 T_{-\log N}\phi_r=N^{-3/2}\sum_{rN\le j<(r+1)N}\phi_j .
\]
The orthogonal complement of this vector in the span of these $N$ tests, for the ordinary $L^2$ inner product, is
\[
 \mathcal K_{r,N}=\left\{f=\sum_{rN\le j<(r+1)N} a_j\phi_j:
                  \sum_{rN\le j<(r+1)N} d_j a_j=0\right\}.
\]
Thus it is the kernel of the adjoint of the map from the
one original interval to its subdivisions. The weights $d_j$ come from the norms of the tests. In the basis of exceptional curves the equation
is $B_{(r+1)N}(N)\Delta_{(r+1)N}a=0$ on these columns,
by \cref{thm:cellmap}. Indeed on these columns only row $r$
is nonzero, and the entries of that row are all one before
multiplication by the diagonal matrix.

The direction of the map in the subdivision formula also
matters. On the completed branches $T_{\log N}$ corresponds
to normalized pullback with the two factors in
\eqref{eq:rvcov}. We used its inverse on the test functions
to obtain whole intervals on a finite surface. The projected matrix itself
has no inverse for $N>1$, since its first column vanishes. When $N=m^k$ the operation
in the subdivision formula is the $k$-fold iteration of the
one for $m$. In fact $T_{-\log m}$ carries
$\mathcal K_{r,N}$ into $\mathcal K_{r,mN}$ isometrically
for $L^2$. It subdivides each of the $N$ intervals again
and takes their mean vector to the next mean vector.
For the mixed entry we may equally use forward pullback,
since by common translation
$\mathcal W_\xi(\phi_r,f)=
\mathcal W_\xi(T_{\log N}\phi_r,T_{\log N}f)$.
\end{para}

For $\zeta$, Yoshida proved positivity for tests of sufficiently
small support. For a quantitative estimate see Bombieri
\cite[\S12, Theorem~12]{BombieriW}. We give an estimate that
also specifies an interval for $\chi_8$.

\begin{lem}[Positivity on a short interval]\label{lem:shortblock}
For each $\xi$ and every sufficiently large integer $r$, there is a
$c>0$ such that
$\mathcal W_\xi(f,f)\ge c\|f\|_2^2$ for every compactly
supported test of bounded variation on an interval of length
at most $\log(1+1/r)$. For $\chi_8$ one can take $r=1$.
\end{lem}
\begin{proof}
Let $0<l\le\log2$ be the length. The prime terms of
\eqref{eq:primeweil} vanish, since even an overlap at
one endpoint has measure zero. The pole term is at most
$2e^{l/2}\|f\|_1^2\le 2le^{l/2}\|f\|_2^2$ in absolute
value. Indeed each of the two exponentials in the transform
is at most $e^{l/2}$ on the support of $f*f^*$, whose
$L^1$ norm is at most $\|f\|_1^2$.
Write $\nu=1/2+\kappa$. The conductor and gamma terms are
\[
 \left(\log(D/\pi)+\psi(\nu/2)\right)\|f\|_2^2+
 \frac12\int_0^\infty w(t)\|f(\cdot+t)-f\|_2^2\,dt,
 \qquad w(t)=\frac{2e^{-\nu t}}{1-e^{-2t}} .
\]
Indeed expand the denominator geometrically and integrate
$w(t)(1-\cos(yt))$. The resulting series is the real part
of the digamma difference used in \cref{thm:cellmap}, now
at $\nu/2+iy/2$ and $\nu/2$. Plancherel gives the formula
by nonnegative integration. Finiteness follows from
\cref{lem:steps}.

Translate the interval to $[0,l]$. Keep only those terms
of the squared difference for which exactly one argument
is in this interval. With $W(s)=\int_s^\infty w(t)\,dt$
the resulting lower bound for the integral including its
factor $1/2$ is
\[
 \frac12\int_0^l |f(x)|^2\big(W(x)+W(l-x)\big)\,dx
                         \ge W(l/2)\|f\|_2^2.
\]
Here $W$ is convex since $w$ decreases. Also $W(l/2)$
tends to infinity as $l$ decreases to zero, proving the
first assertion.

For $\chi_8$ there is no pole term. The reflection and
duplication formulas for the gamma function give
$\psi(1/4)=-\gamma_{\rm E}-\pi/2-3\log2$, where
$\gamma_{\rm E}$ is Euler's constant. Indeed
$\psi(3/4)-\psi(1/4)=\pi$ and their sum is
$2\psi(1/2)-2\log2$, with $\psi(1/2)=-\gamma_{\rm E}-2\log2$.
For $l=\log2$ the first two terms of the geometric series give
\[
 W(l/2)\ge4\,2^{-1/4}+\tfrac45\,2^{-5/4}
     >11/3>\gamma_{\rm E}+\pi/2+\log\pi .
\]
For the last inequalities one can use $2^{-1/4}>5/6$,
$\gamma_{\rm E}<3/2-\log2<5/6$, $\pi<22/7$ and
$\log\pi<6/5$. Thus the negative constant term is more
than compensated by the integral.
\end{proof}

\begin{thm}[The mixed intersection on one kernel]\label{thm:oneblock}
Fix $r$ as in \cref{lem:shortblock}. For $N\ge2$ put
\[
 C_r(N)=\max_{0\ne f\in\mathcal K_{r,N}}
      \frac{|\mathcal W_\xi(\phi_r,f)|}
      {\mathcal W_\xi(\phi_r,\phi_r)^{1/2}
       \mathcal W_\xi(f,f)^{1/2}} .
\]
Both factors in the denominator are positive without a hypothesis on
the zeros. On $\C\phi_r+\mathcal K_{r,N}$ the negative
index is zero if\/ $C_r(N)\le1$, and one otherwise. Moreover
\[
       \lim_{N\to\infty}\frac{\log(1+C_r(N))}{\log N}
                    =\sigma_\xi .
\]
In particular one may take $N=m^k$ for any one fixed
integer $m\ge2$. The Riemann hypothesis for $\xi$ is
equivalent to $C_r(m^k)\le1$ for infinitely many $k$.
\end{thm}

\begin{proof}
By \cref{lem:shortblock}, the unit sphere for the restricted
pairing is compact, so the maximum exists. Completing
the square gives
\[
 \min_{f\in\mathcal K_{r,N}}\mathcal W_\xi(\phi_r+f,\phi_r+f)
     =\mathcal W_\xi(\phi_r,\phi_r)(1-C_r(N)^2).
\]
Indeed for each unit vector $f$ in this pairing the minimum
over its complex multiples is obtained by subtracting
$\mathcal W_\xi(\phi_r,f)f$. Positivity on a subspace of
codimension one now proves the index assertion.

\medskip\noindent
\emph{Upper bound.}
Write $f(x)=g(-x-\log N)$, where $g$ is supported on
$[\log r,\log(r+1)]$. In \eqref{eq:weilform} this gives
\[
 \mathcal W_\xi(\phi_r,f)=
    \sum_{\rho=1/2+i\gamma}m_\rho\,\widehat\phi_r(\gamma)
          N^{\rho-1/2}\int\overline{g(y)}e^{(\rho-1/2)y}\,dy .
\]
The sum of the absolute values is
$O_{\xi,r}(N^{\sigma_\xi}\|g\|_2)$. To see this, denote
the integral with $\rho-1/2$ replaced by $z$ by $G(z)$.
For each integer $j$ take its supremum in modulus on
$|\Re(z)|\le1/2$, $j\le\Im(z)\le j+1$. The sum of the
squares of these suprema is $\ll_r\|g\|_2^2$.
Indeed apply the submean inequality on disks of radius
$1/2$ centered at maximizing points. The enlarged rectangles
have bounded overlap and Plancherel gives
$\int_\R|G(s+it)|^2\,dt=2\pi\int_\R|g(y)|^2e^{2sy}\,dy$
for $-1\le s\le1$. The sum of
$m_\rho|\widehat\phi_r(\gamma)|$ on the $j$-th rectangle
is $O_{\xi,r}(\log(2+|j|)/(1+|j|))$ by the unit interval
count in \S\ref{app:pairing} and
\[
 \widehat\phi_r(\gamma)=
    \frac{(r+1)^{3/2-i\gamma}-r^{3/2-i\gamma}}{3/2-i\gamma}.
\]
Cauchy--Schwarz in $j$ proves the bound. Thus
$C_r(N)\ll_{\xi,r} N^{\sigma_\xi}$. If no zero has
$\Re(\rho)=1/2+\sigma_\xi$, then
$C_r(N)=o(N^{\sigma_\xi})$, by first making the tail
of the square-summable majorant small and then treating
the finitely many remaining zeros.

\medskip\noindent
\emph{Selecting one zero on the prescribed interval.}
Fix a zero $\rho_0$ with $\Re(\rho_0)>1/2$ and take
$0<b<\Re(\rho_0)-1/2$. We use
\[
       \sum_{\Re(\rho)>1/2+b}\frac{m_\rho}{1+|\Im(\rho)|}<\infty ,
\]
proved in \cref{lem:blocksparse} below.
We construct a smooth $g$ compactly supported in
$(\log r,\log(r+1))$ such that
\[
 G(3/2)=0,\qquad G(\rho_0-1/2)=1,\qquad
 G(\rho-1/2)=0\quad
     (\Re(\rho)>1/2+b,\ \rho\ne\rho_0).
\]
The two-point measures used below also occur in the proofs
of \cite[Lemma~1]{Barritz} and \cite[Corollary~12.4]{LiuIntervals}. We use them only for zeros of large
ordinate. For the remaining finite set, differentiation will
allow us to prescribe the value at $\rho_0-1/2$ and the extra
condition at $3/2$.

For each distinct $\rho$ in this half-plane with
$\Im(\rho)>H>|\Im(\rho_0)|$ use the probability measure
\[
     \frac{e^{(\Re(\rho)-1/2)h}\delta_0+\delta_h}
          {1+e^{(\Re(\rho)-1/2)h}},\qquad h=\frac{\pi}{\Im(\rho)}.
\]
Its transform with kernel $e^{zy}$ vanishes at
$\rho-1/2$ and $\bar\rho-1/2$. Choose $H$ so large
that the sum of these lengths is less than one third of
the given interval length. The convolution exists, for
it is the law of a sum of independent variables whose
absolute values have summable bounds. Its transform at
$\rho_0-1/2$ is nonzero, since each factor differs from
one by $O_{\rho_0}(h)$ and the sum of these errors can
be made less than $1/2$. Convolve with a smooth nonnegative
function of integral one supported sufficiently near a point
in the left third of the interval that its transform there
is also nonzero. This is possible by continuity of the
exponential at that point. To remove the remaining finitely
many unwanted values $z$, including $3/2$, apply the
operators $-d/dy-z$ to the smooth convolution. Each
multiplies the transform at $w$ by $w-z$. Divide by the
value at $\rho_0-1/2$ and take the result as $\bar g$.

\medskip\noindent
\emph{Returning to the finite surface.}
The function $f(x)=g(-x-\log N)$ is orthogonal in $L^2$
to $T_{-\log N}\phi_r$, since $G(3/2)=0$.
Its $L^2$ projection $f_N$ onto the $N$ intervals therefore
belongs to $\mathcal K_{r,N}$. In the variable
$u=e^{-x}/N$ this projection replaces
$u^{-3/2}g(\log u)$ by its means with weight $u^2du$ on
the intervals of length $1/N$ in $[r,r+1]$, then multiplies
back by $u^{3/2}$. The function being averaged has bounded
derivative, so $\|f-f_N\|_2=O_g(1/N)$ and successive means
differ by $O_g(1/N)$. Thus, after translating back to the
fixed interval, the total variations are bounded, including
the end jumps. Consequently $\mathcal W_\xi(f_N,f_N)=O_{\xi,g}(1)$
by common translation and the uniform Fourier bound
$O_g((1+|\gamma|)^{-1})$ of \cref{lem:steps}.
By the upper estimate for the zero sum the error in
the mixed entry is $O_{\xi,g}(N^{\sigma_\xi-1})$. Hence
\[
 \mathcal W_\xi(\phi_r,f_N)=
   m_{\rho_0}\widehat\phi_r(-i(\rho_0-1/2))N^{\rho_0-1/2}
                        +O_{\xi,g}(N^b+N^{\sigma_\xi-1}).
\]
The displayed transform is nonzero since $3/2-i\gamma$
has positive real part. We get
$C_r(N)\gg_{\xi,r,\rho_0}N^{\Re(\rho_0)-1/2}$ for every
sufficiently large $N$. Taking the supremum of these
exponents proves the limit formula when $\sigma_\xi>0$.
For $\sigma_\xi=0$ the upper bound suffices, and every
term of the quadratic zero sum is nonnegative, so
$C_r(N)\le1$. This proves the equivalence.
\end{proof}

\geomstep{ex:eight}{The first nontrivial subdivision for $\chi_8$}
We can verify $C_1(2)<1$ directly on $S_4$. Since
$d_2=19/3$ and $d_3=37/3$, the kernel $\mathcal K_{1,2}$
is spanned by $h=37\phi_2-19\phi_3$. In the basis $\phi_1,h$ of $\C\phi_1+\mathcal K_{1,2}$ the two diagonal entries involve only
the conductor and the gamma factor. The mixed entry also
contains the term for $3$. Indeed $\chi_8(2)=0$,
$\chi_8(3)=-1$ and the sum in \eqref{eq:cellmap} stops at $n<4$.

Put $l=\log2$. In the proof of \cref{lem:shortblock} the
first three terms give
\[
 W(l/2)\ge 2^{-1/4}\big(4+2/5+1/9\big).
\]
In fact the term of index $k\ge0$ is
$2^{-1/4-k}\,4/(4k+1)$. Using $2^{-1/4}>0.84$, $\gamma_{\rm E}\le
\sum_{j=1}^{10}1/j-\log10<0.63$, $\pi<22/7$ and
$\log(22/7)<1.15$, we obtain a lower bound of
$0.43\|f\|_2^2$ for each diagonal entry with $f=\phi_1,h$.
Indeed the coefficient of $\|f\|_2^2$ is at least
$W(l/2)-\gamma_{\rm E}-\pi/2-\log\pi$.

For $h$ we can also keep the pairs of points both lying in
$I=[-\log4,-\log2]$. Since $w$ decreases, their additional
contribution is at least
\[
 \frac{w(l)}4\int_{I\times I}|h(x)-h(y)|^2\,dx\,dy
   =\frac{w(l)}2\left(l\|h\|_2^2-\left|\int_I h\right|^2\right).
\]
Here the condition defining the kernel is useful. The functions
$h$ and $\phi_2+\phi_3$ are orthogonal in $L^2(I)$. Applying
Bessel's inequality to the constant function one gives
\[
 l-\frac{\bigl|\int_I h\bigr|^2}{\|h\|_2^2}
 \ge\frac{\bigl|\int_I(\phi_2+\phi_3)\bigr|^2}{d_2+d_3}
 =\frac{(8-2\sqrt2)^2}{42}.
\]
Since $\sqrt2<10/7$ and $w(l)=4\sqrt2/3>9/5$, it follows
that $\mathcal W_\xi(h,h)>0.99\|h\|_2^2$.

For $j=2,3$ the two supports of $\phi_1,\phi_j$ have
disjoint interiors. Polarizing the squared difference in
\cref{lem:shortblock} and putting $u=e^{-x}$, $v=e^{-y}$
shows that the gamma term in their pairing is $-a_j$, where
\[
 a_j=\int_j^{j+1}\int_1^2\frac{uv^2}{v^2-u^2}\,du\,dv
     =\frac12\int_j^{j+1}v^2\log\frac{v^2-1}{v^2-4}\,dv .
\]
Indeed $x>y$ in the interiors and the weight is
$\tfrac12 w(x-y)\sqrt{uv}=uv^2/(v^2-u^2)$.
The singularity after the first integration is logarithmic.
The integrand of the double integral decreases in $v$,
so $a_2>a_3>0$. Direct evaluation gives
\[
 \begin{aligned}
 a_2&=1+19\log2-\tfrac32\log3-\tfrac{35}6\log5<3.14,\\
 a_3&=1-35\log2-\tfrac32\log3+\tfrac{50}3\log5>1.91 .
 \end{aligned}
\]
For these evaluations a primitive of $\tfrac12v^2\log(v^2-b^2)$
for $v>b>0$ is
\[
 \frac{(v^3-b^3)\log(v-b)+(v^3+b^3)\log(v+b)}6
       -\frac{v^3}9-\frac{b^2v}3 ,
\]
with the value at $b$ taken by continuity. For the numerical bounds
on the logarithms use, for $t=(x-1)/(x+1)$ and $x>1$,
\[
 0<\log x-2\sum_{j=0}^{19}\frac{t^{2j+1}}{2j+1}
       \le\frac{2t^{41}}{41(1-t^2)}
\]
at $x=2,3,5,22/7$. This follows by integrating the geometric
series for $2/(1-t^2)$. For the bound on $\gamma_{\rm E}$ use
$\log10=\log2+\log5$ and the fact that the differences
$\sum_{j=1}^n1/j-\log n$ decrease to $\gamma_{\rm E}$.

The contribution of $3$ to the pairing of $\phi_1,\phi_3$
is $37\log(3)/27$ by \eqref{eq:cellmap}. Hence
\[
 |\mathcal W_\xi(\phi_1,h)|
       =37a_2-19a_3+\frac{19\cdot37}{27}\log3
       <0.63\|\phi_1\|_2\|h\|_2 ,
\]
since $\log3<1.1$ and
$\|\phi_1\|_2\|h\|_2=\sqrt{7\cdot19\cdot37\cdot56}/3>174$.
Since the kernel is one-dimensional, we have proved
\[
 C_1(2)^2=\frac{|\mathcal W_\xi(\phi_1,h)|^2}
 {\mathcal W_\xi(\phi_1,\phi_1)\mathcal W_\xi(h,h)}
 <\frac{63^2}{43\cdot99}=\frac{441}{473}<1.
\]
This proves positivity on $\C\phi_1+\mathcal K_{1,2}$
using only the terms of the explicit formula on $S_4$.

\begin{thm}[Two subdivisions of the same interval]\label{thm:twokernels}
Fix $r$ as in \cref{lem:shortblock}. For integers $a,N\ge2$
equip $\mathcal K_{r,a}$ and $\mathcal K_{r,aN}$ with the scalar products given by the
restrictions of\/ $\mathcal W_\xi$. Write $s_k(a,N)$ for the $k$-th
largest singular value of the matrix of mixed pairings in
orthonormal bases, with zeros appended. Then for each $k\ge1$
\[
        \lim_{a,N\to\infty}\frac{\log(1+s_k(a,N))}{\log N}
                     =\beta_k .
\]
The two integers may tend to infinity independently.
The negative index on $\mathcal K_{r,a}+\mathcal K_{r,aN}$
is the number of these singular values greater than one.
It tends to the number of distinct zeros to the right of
the critical line, allowing infinity.
\end{thm}

\begin{proof}
The two supports have disjoint interiors since
$(r+1)a\le raN$. The matrix on the sum has identity
diagonal blocks, with the mixed matrix and its adjoint
off the diagonal. By singular value decomposition it
splits into matrices with diagonal entries one and
off-diagonal entries $s_j(a,N)$, and an identity on
the unused coordinates. The two eigenvalues in each
pair are $1\pm s_j(a,N)$, proving the index formula.

\medskip\noindent
\emph{The mixed entries.}
Write $z=\rho-1/2$. For functions $f,g$ supported in
$[\log r,\log(r+1)]$ put
\[
 f^{[L]}(x)=f(-x-\log L),\qquad
                  H_f(w)=\int f(y)e^{wy}\,dy .
\]
We use functions of bounded variation, including the
piecewise smooth functions giving the two kernels.
The zero sum gives
\[
 \mathcal W_\xi(f^{[a]},g^{[aN]})
       =\sum_\rho m_\rho N^z H_f(-z) H_{\bar g}(z).
\]
Indeed the two powers before multiplication are $a^{-z}$
and $(aN)^z$. The norm on either separate interval is
independent of the translation. For the rest of the
proof write $\|f\|_*^2=\mathcal W_\xi(f^{[1]},f^{[1]})$.
By the prime formula on this interval,
\[
 \|f\|_*^2\asymp_{\xi,r}
           \int_\R\log(2+|t|)\,|\widehat f(t)|^2\,dt .
\]
In fact there is no prime contribution. The multiplier
in the archimedean integral is $\log(2+|t|)+O_\xi(1)$
by Stirling's formula, and the pole term is $O_r(\|f\|_2^2)$.
Reflection changes $t$ to $-t$ in this integral. Plancherel
and $\|f\|_2^2\ll_{\xi,r}\|f\|_*^2$ from
\cref{lem:shortblock} give both inequalities.

We claim
\[
          \sum_\rho m_\rho |H_f(-z)|^2\ll_{\xi,r}\|f\|_*^2 .
\]
Apply the disk mean inequality with radius $1/2$ to
$H_f$ at $-z$. The overlap at $s+it$, with the indicated
multiplicities, is $O_\xi(\log(2+|t|))$. It suffices to
bound the preceding weighted Fourier integral for
$e^{sy}f(y)$ uniformly for $|s|\le1$. Multiply $e^{sy}$ by
a fixed smooth function of compact support equal to one
on the given interval. The Fourier transform of the product
is $O_r((1+|t|)^{-3})$ uniformly, by three integrations by
parts. For the convolution use
\[
 \sqrt{\log(2+|t|)}
 \le 2\sqrt{\log(2+|t-v|)}\sqrt{\log(2+|v|)} .
\]
This follows by taking logarithms in
$2+|t|\le(2+|t-v|)(2+|v|)$ and using $\log 2>1/2$.
The triangle inequality in $L^2$ under the integral over
$v$ gives the claim, since the weighted multiplier transform
is integrable. The same argument works for $H_{\bar g}(z)$.

Remove from the mixed sum the terms with $\Re(z)>\beta_k$.
There are at most $k-1$ distinct such zeros by the definition
of $\beta_k$, and each contributes rank at most one, whatever
its multiplicity. By Cauchy--Schwarz the remaining form has
norm $O_{\xi,r}(N^{\beta_k})$ in the indicated norms.
Restricting to the kernel of the removed matrix, of
codimension at most $k-1$, gives $s_k(a,N)\ll_{\xi,r}N^{\beta_k}$
by the variational characterization of singular values.

\medskip\noindent
\emph{Recovering $k$ distinct zeros.}
Suppose $\beta_k>0$ and fix $0<b<b'<\beta_k$.
Choose $k$ distinct zeros with $z_j=\rho_j-1/2$ and
$\Re(z_j)>b'$. For each $j$ take the smooth function $g_j$
constructed in the proof of \cref{thm:oneblock} with threshold
$b$ and selected zero $\rho_j$. Thus $H_{\bar g_j}(3/2)=0$
and on the zeros with $\Re(z)>b$ its transform $H_{\bar g_j}(z)$
is one at $z_j$ and zero at the others. Choose smooth
$f_i$ compactly supported in the same open interval with
\[
       H_{f_i}(3/2)=0,\qquad H_{f_i}(-z_j)=\delta_{ij}.
\]
These $k+1$ linear functionals are independent. Otherwise
a nontrivial linear combination of exponentials with the
distinct exponents $3/2,-z_1,\ldots,-z_k$ would vanish
on the interval. Differentiating through order $k$ at an
interior point gives an invertible Vandermonde system.
Independence gives surjectivity onto $\C^{k+1}$.

Project the first list onto the $a$ intervals and the
second onto the $aN$ intervals as in \cref{thm:oneblock}.
Write $f_{i,a},g_{j,aN}$ for the projections translated
and reflected back onto $[\log r,\log(r+1)]$. The vanishing
at $3/2$ puts the corresponding tests in the required
kernels. For a subdivision into $L$ intervals the error
on this fixed interval has $L^2$ norm $O(1/L)$ and bounded
variation uniformly in $L$. Hence its $\|\cdot\|_*$ norm is
$O(\sqrt{\log(2L)}/L)$. Indeed use Plancherel up to
$|t|=L^2$ in the weighted integral and the bound $O(1/|t|)$
for the transform above that height. Constants here may
depend on the chosen tests.

First keep $g_j$ unchanged and project only the $f_i$.
By the choice of $g_j$ the matrix of mixed pairings is
\[
     \big(H_{f_{i,a}}(-z_j)\big)_{i,j}
               \operatorname{diag}(m_{\rho_j}N^{z_j})_{j}
                            +O(N^b)
\]
in operator norm, by the estimate for the remaining sum.
The first factor tends to the identity by $L^2$ convergence
on the fixed interval. Its smallest singular value is at
least $1/2$ as soon as $a$ exceeds a constant depending
only on the chosen tests. Projecting also the $g_j$ changes
the matrix by
\[
       O\left(N^{\beta_1}\frac{\sqrt{\log(2aN)}}{aN}\right)
                   =o(1)
\]
uniformly in $a$, by the full mixed bound with $k=1$.
Keeping the first factor in the product avoids multiplying
the error on the shorter subdivision by $N^{\beta_1}$.

Put $\lambda=\min_j\Re(z_j)>b'$. Since $m_{\rho_j}\ge1$,
the smallest singular value of the resulting $k$ by $k$
matrix is at least $N^\lambda/3$ for large $N$. The maps from
$\C^k$ to the two kernels taking the coordinate vectors to
the projected lists have bounded norms, by the estimate
just proved and the fact that the lists are fixed.
Composition with these maps and their adjoints increases
the $k$-th singular value by at most a constant factor.
Indeed approximate the middle matrix by its first $k-1$
singular terms. The resulting composition has rank at most
$k-1$, and the error is bounded by the product of the two
norms times $s_k(a,N)$. The error norm must be at least the smallest
singular value of the composed matrix, by testing on a unit
vector killed by the approximation. Thus $s_k(a,N)\gg N^\lambda$.
For each fixed $b'<\beta_k$ with $b'>0$ the lower limit is
therefore at least $b'$. The thresholds for $a$ and $N$ can
depend on the chosen zeros. Let $b'$ increase to $\beta_k$ after
taking this lower limit. When $\beta_k=0$ the upper bound already
gives the limit.

Each $k$ for which there are at least $k$ distinct zeros to the right of the line
now contributes a singular value greater than one for all
large $a,N$. If there are only $h$ such distinct zeros, impose on a test
in the sum of the kernels the $h$ conditions that its
transform vanish at those zeros. By reflection each term
off the line then vanishes in the quadratic zero sum,
and those on the line are nonnegative. The negative index
is at most $h$. This proves the assertion in all cases.
\end{proof}

\begin{cor}\label{cor:fixedfirst}
Suppose $\rho_1,\ldots,\rho_k$ are distinct zeros with
$\lambda=\min_j(\Re(\rho_j)-1/2)>0$. Then
$\lambda_{k,M}\gg_{\xi,\rho_1,\ldots,\rho_k} M^\lambda$
for every sufficiently large $M$. In particular one can
take the exact exponent $\beta_k$ when it is positive
and attained by $k$ zeros in the defining half-plane.
\end{cor}
\begin{proof}
Fix $r$ as in \cref{lem:shortblock}. In the proof of
\cref{thm:twokernels} fix $a$ large enough for the chosen
zeros and take $N=\lfloor M/((r+1)a)\rfloor$. Both kernels
are then represented on $S_M$. The proof of \cref{thm:twokernels} gives
$s_k(a,N)\gg N^\lambda\gg M^\lambda$ even with this
fixed first subdivision. On the $k$ negative directions
from the largest $k$ singular values the quadratic form
on $f+g$ is at most
\[
 -(s_k(a,N)-1)
       \big(\mathcal W_\xi(f,f)+\mathcal W_\xi(g,g)\big)
                  \le -c(s_k(a,N)-1)\|f+g\|_2^2
\]
for large $M$, where $f,g$ belong to the respective kernels.
The inequality uses \cref{lem:shortblock} and the disjoint
interiors of the supports. The variational principle in
the $L^2$ metric proves the claim. This gives a second proof
of the lower bound in \cref{thm:edge}. The argument there
uses translates of a single interval and requires no density
estimate. Here the density estimate lets us work on two
intervals of fixed logarithmic length and keep the full
exponent of each chosen set of zeros.
\end{proof}

\begin{para}[Comparison with the graphs]\label{geom:oneblock}
On the geometric square take any two subspaces spanned by
linear combinations of the normalized graphs $Z_i$ of
\cref{intro:curve}, modulo numerical equivalence. Choose
orthonormal bases on the two spaces for negative intersection.
The matrix of mixed intersections, with the minus sign,
has all its singular values at most one. Indeed, up to the
convention on transposition, this is the matrix of orthogonal
projection from the first space to the second. The Hodge
index theorem supplies the scalar product on their sum,
and the projection formula preserves it under simultaneous
normalized pullback. This argument works for any two
sets of iterates of Frobenius.

On the arithmetic surface ordinary negative intersection
has the same projection property. The entries needed here
are $-Z(f)\cdot\iota^*\overline{Z(g)}$. We have proved
positivity for this pairing separately on each kernel.
A bound by one for the largest mixed singular value would
give positivity on their sum. Taking $a=N=m^j$ for any
fixed $m\ge2$ in \cref{thm:twokernels} shows that if a
zero lies off the line, this bound fails for every large
$j$. Thus it is the sign of the pairing between different
iterates that ordinary negative intersection leaves undecided.
\end{para}

\subsection{Adjoining coefficient rows}
We now pass from the intervals on the two branches to
restrictions on the coefficients of the arithmetic tensors.

Fix finite nonempty alphabets $I_1,\ldots,I_a$, each at a specified point of the real plane. We group all alphabets at a common point into one by taking their Cartesian product. For a coefficient array $A$ over a commutative ring $R$, in fresh indeterminates put
\begin{equation}\label{eq:qzpoly}
 D_A(\mathbf Z)=\sum_{\mathbf i}A_{\mathbf i}
                         \prod_{j=1}^a Z_{j,i_j}.
\end{equation}
Here and below $A$ for a tensor is distinct from the germ above. Starting with one scalar $v_0$, introduce coordinates $v_{j,i_1,\ldots,i_j}$ for all prefixes. In order of increasing $j$ impose the equations
\begin{equation}\label{eq:qzrows}
 v_{j,i_1,\ldots,i_j}-Z_{j,i_j}v_{j-1,i_1,\ldots,i_{j-1}}=0
                   \qquad (1\le j\le a).
\end{equation}
After the $j$-th restriction the free variables are $v_0$ and all coordinates of length greater than $j$. Each next restriction is onto. In the end $v_{a,\mathbf i}=(\prod_jZ_{j,i_j})v_0$. On the remaining line the row $\sum A_{\mathbf i}v_{a,\mathbf i}$ has kernel $\operatorname{Ann}(D_A)$ and cokernel $R[\mathbf Z]/(D_A)$. The same computation works after specialization into any commutative ring.

\begin{prop}\label{prop:qzborder}
For this determinant identity take the coefficients in a commutative
$\R$-algebra, with $K_N$ mapped into that algebra. In the normalized
map of \cref{prop:two} set $v_0=q_N$, the last coefficient of\/ $q$. Adjoin \eqref{eq:qzrows}, ordering the new rows and columns first, and add $\lambda\sum_{\mathbf i} A_{\mathbf i}v_{a,\mathbf i}$ to the last old row. With $\det K_{-1}=1$ the resulting determinant is
\[
      \mathfrak D_A(\lambda)=\det K_N+\lambda\det K_{N-1}\,D_A .
\]
Consequently whenever the real cofactor $\det K_{N-1}$ is nonzero it is invertible in this algebra and we recover
\begin{equation}\label{eq:qvnormal}
       \frac{\mathfrak D_A(1)-\mathfrak D_A(0)}{\det K_{N-1}}=D_A .
\end{equation}
\end{prop}
\begin{proof}
The prefix block is triangular with diagonal one. Eliminating it and then $p$ leaves $K_N+\lambda D_Aee^{\rm t}$ with $e$ the last basis vector. Expansion gives the formula, even if the cofactor vanishes. For an invertible preceding block write $u$ for the first $N$ entries of $K_Ne$. The penultimate kernel is parametrized by $q=\left(\begin{smallmatrix}-K_{N-1}^{-1}u\\1\end{smallmatrix}\right)v_0$. Substitution leaves the multiplier $\det K_N/\det K_{N-1}+\lambda D_A$. Thus at a first singular size the constant term disappears. In general we subtract it. We could always take $N=0$ in \eqref{eq:qvnormal}.
\end{proof}

\begin{para}
This is an enlargement by specified arithmetic data. Neither the tensor nor its positions can be inferred from the bare determinant. In particular the cofactor, a real number, will never be reduced modulo a prime. We use the polynomial on the right side of \eqref{eq:qvnormal} with its specified ring of coefficients. Write $O=(0,0)$ for the point at which we keep the complete input.
\end{para}
\begin{prop}[The coefficient space throughout the argument]\label{prop:esfunctor}
All finite systems below, including simultaneous restrictions with the same input, can be realized on the polynomial rows \eqref{eq:qzrows} with terminal coefficient $D_A$. Over an $\R$-algebra these are the normalized last rows of\/ \eqref{eq:qvnormal} whenever its cofactor is invertible. Formation of a coefficient row, local linear substitution, tensor product, direct sum on a specified finite set, and change of coefficient ring commute with this realization. The blocks and their positions are part of the data.
\end{prop}
\begin{proof}
Over a ring $R$ the multidegree $(1,\ldots,1)$ component is free on the monomials of \eqref{eq:qzpoly}. Extracting these coefficients is inverse to adjoining the rows \eqref{eq:qzrows} and taking the last map on the free line. In \eqref{eq:qvnormal} apply the inverse only after subtraction and division over the common $\R$-algebra. Over a general ring start with \eqref{eq:qzrows} directly. A grouped index at $x$ is the tuple $I_x$ of all the indices there. Matrices $M_x$ replace the coefficient at $(J_x)_x$ by
\[
             \sum_{(I_x)}\left(\prod_x(M_x)_{J_x,I_x}\right) A_{(I_x)} .
\]
This formula commutes with change of ring. For a product use independent variables and concatenate the tuples. For a sum add missing unit blocks and give the summands disjoint alphabets at every specified point, keeping only monomials with a common summand index. Projection and the map adding the corresponding components
of the summands are integral. We call the latter map the
\emph{fold map}. These constructions apply to each finite truncation of \eqref{eq:qzsector}. Limits below concern real numbers attached to those truncations. We need no assertion of flatness for a kernel after reduction.

In particular, for a finite index set $E$ we have
\[
       T(\mathbf Z)=\sum_{e\in E} Z_{O,e}\prod_a Z_{a,f_a(e)} .
\]
With the full index $e$ at $O$, appending a copy of $x(e)$ at $V$ multiplies the $e$-term by $Z_{V,x(e)}$ in a fresh block. Holding $x$ on $U$ means it can be recovered from the tuple of indices at each vertex of $U$. A map of index sets induces the linear map sending each basis vector to the basis vector at its image. Its matrix has a single $1$ and zeros elsewhere in each column. Its kernel is generated by differences in each fiber, as one sees by choosing one representative per fiber. Coefficient reduction alone makes none of these identifications. An evaluation of a formal variable is handled by the graph restriction described in \S\ref{sec:qzsector}. This also treats several observations of the same input.
\end{proof}

\begin{para}[What the enlargement remembers]
If a polynomial in the slots vanishes after two indices are identified, we can read its disappearance as a linear relation on the corresponding fibers. On affine charts the ideal of the graph of $\varphi$ is generated by the differences $1\otimes g-\varphi^*(g)\otimes1$. Indeed, for $\varphi^*\colon B\to A$ restriction sends $a\otimes g$ to $a\varphi^*(g)$ in $A$. Modulo those differences every tensor equals its restriction tensored with $1$, which proves the assertion about the kernel. A general element of the ideal need not be a single difference. In \eqref{eq:qzrows} the variables are kept up to the last row, so we know which operations on it are local. The number $\det K_N$ alone contains none of this information. In particular, two unrelated germs with nonzero preceding minor give the \emph{same} normalized difference \eqref{eq:qvnormal} for the same inserted tensor. This observation will matter when we ask whether the geometry proves the sign by itself.
\end{para}

\section{A common prime surplus in a quadratic field}\label{sec:esprime}

What would a zero off the critical line imply about the primes
of a quadratic field? We show that there would be a surplus of
split primes or of inert primes in a union of intervals. For the application
in \cref{sec:esupper} we need the surplus to persist as we
dilate all the intervals by the same factor. We determine a
set of such factors in \cref{lem:esbands}.

\begin{para}[From a zero to a surplus of primes]
Suppose that $\zeta_K$ has a zero in the strip off the critical
line. By \cref{intro:index} the pairing of one of the two factors
in \eqref{eq:factor} has a negative direction. To see what this
means for the primes, choose a real even function $v$ of compact
support with four continuous derivatives and put $f(x)=e^{-x/2}v(x)$ and $g(x)=f(-x)$. We evaluate
the two pairings on $T_t f$ and $g$, where $t=\log(X/s)$ and $s$
now denotes a positive dilation. The choice of the two opposite
exponentials makes the weight in the explicit formula particularly simple.
After multiplication by $e^{-t/2}$ the term at a prime power $n$
contains $(v*v)(\log n-t)/n$ when $t$ exceeds the radius of the
support of $v*v$ (see \eqref{eq:exactmixed}). Taking
half the sum or half the difference of the two formulas gives
at an unramified prime $p$ the coefficients
\[
             \frac{1+\chi(p)}2,\qquad \frac{1-\chi(p)}2 .
\]
They select the split primes and the inert primes, respectively.
For a nonreal zero the sum keeps the contributions of both
factors, even at a common zero. At a real zero the zeta function
does not vanish and the difference gives the required sign.

The convolution powers used in \cref{lem:esbands} isolate either
a real zero or a conjugate pair in the weighted formula.
For one and the same pairing the determinant on the two
tests is then negative throughout the selected intervals of
dilations. This remains true if we smooth $v$ with a single
mollifier chosen independently of the dilation and of $X$
(\cref{cor:twotest}). Choose $\delta>0$ sufficiently
small as in \cref{lem:esbands}, put $\delta_1=\delta/1000$ and fix a sufficiently
large rational prime $q$ such that $q\mathcal O_K=(\alpha)(\bar\alpha)$
is a product of two distinct principal prime ideals of
$\mathcal O_K$. Here $\bar\alpha$ denotes the other conjugate of
$\alpha$ in $K$.
We explain the existence of such primes in Appendix~\ref{app:analytic}.
For all large $X$ put $m=q^{\lfloor(1/2-\delta)\log X/\log q\rfloor}$.
There are finite unions of intervals $\mathcal L^\circ\subset \mathcal L$ and
$H_{\rm band}$ in $\R_{>0}$ with the following property. Every
$s\in H_{\rm band}$ gives a dilation $x\mapsto sx$. We count
the primes in the chosen class for which this dilation sends
$p/X$ into $\mathcal L^\circ$. Uniformly over these dilations we have
\[
 \inf_{s\in H_{\rm band}}
   \sum_{\substack{sp/X\in \mathcal L^\circ\\p\ \text{in the chosen class}}}
              \frac{p-1}{p^2}\log p
        \ \ge\ \frac{\log q}{2}+m^{-1+\delta_1}.
\]
Up to endpoints $\mathcal L$ meets each orbit of multiplication by $q$
exactly once, so $\int_{\mathcal L} dx/x=\log q$. Each of the two classes
has density one half. We call the excess over $(\log q)/2$ the
\emph{surplus}. Its importance is that multiplication by $m$
makes the surplus at least $m^{\delta_1}$.
\end{para}

\subsection{The two quadratic Euler factors}
We follow \cite[Definition~3.2 and Lemmas~3.3 and~3.5]{ERH}.
For a quadratic extension the two Frobenius classes can be
separated by adding and subtracting two explicit formulas.
We first identify the prime sum that results from this
operation as a mixed entry of Weil's pairing.

We shall need a surplus of at least $X^{-1/2+\epsilon}$, uniformly for many dilations of one union of intervals chosen for each $X$. The primes counted may vary with the dilation. The argument below uses compact convolution powers and the two explicit quadratic Euler factors. In the prime sum $s>0$ denotes a dilation factor. Put $d=[K:\Q]=2$ and let $h$ be an automorphism of $K$, with sign $\sigma=1$ for the identity and $\sigma=-1$ for the other automorphism. Write $C=\{h^{-1}\}$. For $p$ unramified put
\[
 \omega_p(h)=\sum_{\substack{v\mid p\\{\rm Frob}_v=h^{-1}}}
               \frac{[K_v:\Q_p]}d=\frac{1+\sigma\chi(p)}2 ,
 \qquad d_p=\frac{p-1}{p^2}.
\]
Set $\omega_p(h)=0$ at ramified primes. Both primes above a split prime have degree one. The one prime above an inert prime has degree two and gives the full weight one when $\sigma=-1$. For example, for $d_\chi=8$ the split primes are $p\equiv1,7\bmod 8$ and the inert ones are $p\equiv3,5\bmod 8$, by the supplementary law for $(2/p)$. We use arithmetic Frobenius. At each indicated place $v$,
$h$ acts on the residue field by inverse Frobenius, so
$h(x)^p\equiv x\pmod v$ for $x$ integral at $v$. Write $|U|_{\log}=\int_U dx/x$ for $U\subset\R_{>0}$.

\begin{examplex}\label{ex:splitseven}
For $\chi_8$ we have $K=\Q(\sqrt2)$ and $\mathcal O_K=\Z[\sqrt2]$.
The prime $7$ splits since $(3+\sqrt2)(3-\sqrt2)=7$. Modulo
$(3+\sqrt2)$ the residue of $\sqrt2$ is $4$, and modulo
$(3-\sqrt2)$ it is $3$. In contrast, $X^2-2$ has no root
modulo $3$. In the residue field above $3$ we have
$(\sqrt2)^3=-\sqrt2$, so Frobenius induces the nontrivial
automorphism. Thus $\omega_7(h)$ and $\omega_3(h)$ select
opposite classes. We use $7$ only to illustrate the definitions.
The construction of independent digits requires a sufficiently
large prime.
\end{examplex}

\begin{prop}[The prime sum as an entry of Weil's pairing]\label{prop:mixed}
Let $\mathcal W_0$ and $\mathcal W_\chi$ denote \eqref{eq:weilform}
for the completions of\/ $\zeta$ and of the primitive
nonprincipal quadratic $L(s,\chi)$ in \eqref{eq:factor}. Write $T_t f(x)=f(x-t)$.
Let $v$ be real, even and compactly supported with four continuous
derivatives. Put
\[
 W=v*v,\qquad f(x)=e^{-x/2}v(x),\qquad g(x)=e^{x/2}v(x)=f(-x).
\]
With the convention in \eqref{eq:weilform},
$\widehat v(-iz)=\int_\R v(x)e^{zx}\,dx$. For a zero $\rho$
in the critical strip put
$r_\sigma(\rho)=-(m_\zeta(\rho)+\sigma m_\chi(\rho))/2$.
Before assuming any sign for either form we have
\begin{equation}\label{eq:mixedprime}
 \sum_{\rho}r_\sigma(\rho)\widehat W(i(1-\rho))e^{t(\rho-1)}
 =-\frac{e^{-t/2}}2
       \big(\mathcal W_0+\sigma\mathcal W_\chi\big)(T_t f,g).
\end{equation}
\end{prop}
\begin{proof}
Write $i\gamma=\rho-1/2$. Since $v$ is real and even,
\[
 \widehat {T_t f}(\gamma)
       = e^{t(\rho-1/2)}\widehat v(i(1-\rho)),\qquad
 \overline{\widehat g(\overline\gamma)}
       =\widehat v(i(\rho-1))=\widehat v(i(1-\rho)).
\]
Their product involves the square, with no complex conjugation of
$\widehat v(i(1-\rho))$ left. That square is $\widehat W(i(1-\rho))$.
Multiplying by $e^{-t/2}$ gives $e^{t(\rho-1)}$. Sum
with the two multiplicities. Integration by parts gives absolute
convergence. The extension to these tests follows from \cref{lem:steps}.
\end{proof}

\geomstep{geom:exactprime}{The mixed intersection in prime coordinates}
Write $\mathcal M_\sigma(t)$ for the common value in
\eqref{eq:mixedprime}. Let $\kappa$ be the parity of $\chi$, put
$\lambda_C(p^\nu)=(1+\sigma\chi(p)^\nu)/2$, and suppose that
$\operatorname{supp}W\subset[-R,R]$. For $t>R$ we have
\begin{equation}\label{eq:exactmixed}
\begin{aligned}
 \sum_{p,\,\nu\ge1}
   \lambda_C(p^\nu)\frac{\log p}{p^\nu}W(\nu\log p-t)
 &=\frac{\widehat W(0)}2+\mathcal M_\sigma(t)\\
 &\quad-\frac12\int_0^\infty W(x-t)
     \frac{e^{-3x}+\sigma e^{-(1+\kappa)x}}{1-e^{-2x}}\,dx .
\end{aligned}
\end{equation}
Here $p$ ranges over primes. In particular one sees directly the
reciprocal norm which will occur on the double cover of a curve.

\begin{proof}
In \eqref{eq:primeweil} include the factor $e^{-t/2}$ in the
convolution. Since $g^*=f$, the kernel and its transform are
\[
 h_t(x)=e^{-t/2}((T_t f)*g^*)(x)=e^{-x/2}W(x-t),\qquad
 \widehat h_t(-iu)=\int_{\R}h_t(x)e^{ux}\,dx .
\]
The kernel is supported in $(0,\infty)$. Thus the constant terms
in the integral vanish by inversion at zero, and at each prime power
only $p^{-\nu/2}h_t(\nu\log p)=p^{-\nu}W(\nu\log p-t)$ remains.
For the zeta factor the two pole terms are
$\widehat h_t(-i/2)=\widehat W(0)$ and
$\widehat h_t(i/2)=e^{-t}\widehat W(i)$.

For either parity $j\in\{0,\kappa\}$ put $a_j=1/2+j$. In the real part of
\eqref{eq:appdigamma} at $(a_j+iy)/2$ the nonconstant terms
are the negatives of
\[
 \frac1{2n+a_j+iy}+\frac1{2n+a_j-iy},\qquad n\ge0 .
\]
For $b>0$ insert $(b\pm iy)^{-1}=\int_0^\infty e^{-bx}e^{\mp iyx}\,dx$.
Integration against $\widehat h_t(y)\,dy/(2\pi)$ gives respectively
the integrals of $e^{-bx}h_t(x)$ and $e^{-bx}h_t(-x)$ on $x>0$.
To pass to the series, first take partial sums of the complete
digamma expansion, including its constants. They are
$O(1+|y|)$ uniformly in the cutoff, since
$|1/n-1/(n+z)|\le |z|/n^2$ for $n\ge1$ and $\Re(z)>0$,
and $\Re(z)\ge1/4$ here. Four integrations by parts give
$\widehat h_t(y)=O_{t,W}((1+|y|)^{-4})$. On the other side the
geometric series converges uniformly on $[t-R,t+R]$.
The gamma contribution is consequently
\[
             -\int_0^\infty W(x-t)
                         \frac{e^{-(1+j)x}}{1-e^{-2x}}\,dx .
\]
For $j=0$ in the zeta formula the second pole term is
$\int_0^\infty W(x-t)e^{-x}\,dx$. Adding it replaces the
numerator $e^{-x}$ in this last negative integral by $e^{-3x}$.
Add the zeta formula to $\sigma$ times the character formula.
The left side is $-2\mathcal M_\sigma(t)$, and the prime term
is minus twice the sum in \eqref{eq:exactmixed}. This proves the
identity. As a check, when $\kappa=0$ and $\sigma=-1$ the
correction to the main and mixed terms is
$+e^{-t}\widehat W(i)/2$.
\end{proof}

For comparison, on finitely supported functions on $\Z$ put
\[
 \mathcal W_C(a,b)=
 \sum_\omega m_\omega
   \Big(\sum_j a_j\omega^j\Big)
             \overline{\Big(\sum_k b_k\omega^k\Big)} .
\]
For nonnegative indices set $D_a=\sum_j a_j Z_j$ and likewise for
$b$. Extend intersection complex bilinearly and conjugate the
coefficients of the second divisor. Then
\begin{equation}\label{eq:graphsesqui}
             \mathcal W_C(a,b)=-D_a\cdot\overline{D_b}.
\end{equation}
Indeed the normalized trace at $i-j$ equals the one at $j-i$
since the eigenvalues occur with their conjugates. Thus each
coefficient $a_i\overline{b_j}$ has just the indicated intersection
as its multiplier. For arbitrary integral indices translate both
supports by one common integer until they are nonnegative. The
result is independent of that integer since $|\omega|=1$.
Translation of just the first entry by $r$ multiplies the term
at $\omega$ by $\omega^r$. With $b_j=a_{-j}$ and $a$ real one
obtains $\sum_\omega m_\omega\omega^r(\sum_j a_j\omega^j)^2$.
The multiplier in \eqref{eq:mixedprime} is $e^{it\gamma}$ before
the outside normalization, and reflection produces the same square.
The tilt $e^{-x/2}$ converts the central normalization into the
reciprocal norm in the prime sum. At unramified first powers the sum selects split primes and
the difference selects inert primes. At ramified primes the
coefficient $\lambda_C(p^\nu)$ in \eqref{eq:exactmixed} is $1/2$
for either sign and every $\nu\ge1$. We require no positivity
of the difference.

\geomstep{geom:tilt}{The same mixed entry on the double cover}
Let $v_i$ be a finitely supported real sequence, put
$a_i=q^{-i/2}v_i$, $b_i=a_{-i}$, and take $r$ so large that
$r+i+j>0$ for all $i,j$ in the support. Write
$(T_r a)_j=a_{j-r}$, $(v*v)_k=\sum_{i+j=k}v_iv_j$ and
\[
 P_n=\sum_{e\mid n}e\sum_{\deg\mathfrak p=e}
                         \chi_d(\mathfrak p)^{n/e}.
\]
The Gram entry at indices $r+i,-j$ is
$-q^{-(r+i+j)/2}P_{r+i+j}$ by \eqref{eq:quadgraph}.
Multiplying by $a_i b_{-j}$ and then by $q^{-r/2}$ gives
\[
 q^{-r/2}\mathcal W_C(T_r a,b)
       =-\sum_k (v*v)_k q^{-(r+k)}P_{r+k}.
\]
This accounts for the convolution, the sign and the full reciprocal
norm at once. Reflection preserves the norm because the Gram entries
depend on the absolute difference of the indices. Translation is
the isometry $U_C$ after a common shift. Thus Hodge index and
Cauchy--Schwarz give
\[
 \left|\sum_k(v*v)_k q^{-(r+k)}P_{r+k}\right|
 \le q^{-r/2}\mathcal W_C(a,a)
 \le 2g q^{-r/2}\left(\sum_i |a_i|\right)^2 .
\]
The last inequality uses $\|Z_j\|_C=\sqrt{2g}$. Here $r\log q$
plays the role of $t$. Over $\Q$, \cref{cor:twotest} will detect
precisely a violation of the two-vector inequality for one of the
two forms. The selection of the Frobenius class and the test of
positivity are separate operations.

\subsection{A simultaneous estimate for split or inert primes}

Here are the parameters of the prime estimate. The choice of the
class and of $\delta$ precedes the choice of $q$.
\begin{center}\readingtable
\begin{tabular}{@{}p{.155\linewidth}p{.325\linewidth}p{.47\linewidth}@{}}
\toprule
Symbol & Value & Role in \cref{lem:esbands}\\
\midrule
$h$ & An automorphism of $K$ & Selects the Frobenius class.\\
$d_p$ & $(p-1)/p^2$ & Weight before multiplication by $\log p$.\\
$\delta,a$ & $0<\delta<10^{-3}$, $a=1/2-\delta$ & Determine the size of the multiplicity.\\
$\delta_1$ & $\delta/1000$ & Determines the required surplus.\\
$b_0$ & $\log q$ & Period in the logarithmic variable.\\
$m$ & $q^{\lfloor a\log X/\log q\rfloor}$ & Multiplicity as $X$ tends to infinity.\\
\bottomrule
\end{tabular}
\end{center}

In the next lemma a \emph{band} is a finite union of intervals
of positive real numbers. In logarithmic coordinates multiplication
by $q$ is translation by $\log q$. The set $\mathcal L$ will contain one
representative of each orbit up to endpoints, and $\mathcal L^\circ$ will
omit a small part near the endpoints. We need the same excess of
primes for every dilation in $H_{\rm band}$.

\begin{lem}[A common prime surplus for all the chosen dilations]\label{lem:esbands}
Suppose that $\zeta_K$ has a zero in the critical strip off the critical line. One can fix $0<\delta<10^{-3}$ and $h$ and then choose an arbitrarily large fixed prime $q$ split completely with a principal prime ideal $(\alpha)$ above it. Put
\[
 a=\tfrac12-\delta,\qquad \delta_1=\delta/1000,\qquad
 m=q^u\asymp X^a,\qquad b_0=\log q .
\]
For example, one may take $u=\lfloor a\log X/\log q\rfloor$.
For all sufficiently large $X$ there are bands $\mathcal L^\circ\subset \mathcal L$ and $H_{\rm band}$ in $[m^{-\delta_1},m^{\delta_1}]$ such that
\begin{equation}\label{eq:esbands}
  \inf_{s\in H_{\rm band}}\ \sum_{sp/X\in \mathcal L^\circ}
            \omega_p(h)d_p\log p\ \ge\ b_0/d+m^{-1+\delta_1}.
\end{equation}
Here $\mathcal L$ is a closed fundamental domain for $q^\Z$ up to endpoints, $|\mathcal L\setminus \mathcal L^\circ|_{\log}\le m^{-3}$, and $H_{\rm band}$ has $\asymp\log m$ components of logarithmic lengths and intervening logarithmic gaps $\asymp1$. The numbers of closed intervals are polynomially bounded in $m$ and the lengths, positive gaps and distance of the core from the complement of\/ $\mathcal L$ are bounded below by a fixed negative power of\/ $m$.
\end{lem}

\begin{proof}

\proofidea{We smooth the prime sum by repeated convolution. A single real zero or a single conjugate pair then dominates on suitable intervals. We choose the class of primes to obtain the required sign, and replace the smooth weights by a choice of representatives modulo multiplication by $q$.}
\proofstep{1}{The prime powers and the zeros}
For $\Re(w)>1$ we have
\[
 D_C(w)=-\frac12\left(\frac{\zeta'}\zeta(w)+
                       \sigma\frac{L'}{L}(w,\chi)\right)
       =\sum_p\sum_{\nu\ge1}
             \frac{\lambda_C(p^\nu)\log p}{p^{\nu w}},
 \qquad \lambda_C(p^\nu)=\frac{1+\sigma\chi(p)^\nu}2.
\]
At the first powers of unramified primes the coefficient is $\omega_p(h)$. At $1$ the residue is $1/d$. If $m_\zeta(\rho)$ and $m_\chi(\rho)$ are the two multiplicities at a strip zero of $\zeta_K$, with sum $m_K(\rho)$, the residue is
\[
         r_C(\rho)=-\frac{m_\zeta(\rho)+\sigma m_\chi(\rho)}2 .
\]
Thus $|r_C|\le m_K/2$. At every nonreal zero the split class has nonzero residue, even at a common zero. At a real zero the alternating series for $(1-2^{1-w})\zeta(w)$ is strictly positive by pairing its terms. In particular $m_\zeta=0$ and the inert class has strictly positive residue. This sign is needed because there is no oscillation with which to change it.

For $\widehat W(-iz)=\int W(v)e^{zv}\,dv$ invert $D_C(1+z)\widehat W(-iz)e^{tz}$ on $\Re(z)=1$ and move to $\Re(z)=-3/2$. For smooth compactly supported $W$ or the compact convolution with sufficiently many factors used below this gives
\[
 \sum_{p,\nu\ge1}\frac{\lambda_C(p^\nu)\log p}{p^\nu}W(\nu\log p-t)
 =\frac{\widehat W(0)}{d}+\sum_{\rho} r_C(\rho)\widehat W(i(1-\rho))e^{t(\rho-1)}
   +R_W(t),
\]
where the sum is over distinct strip zeros and
\[
 |R_W(t)|\ll_K e^{-t}|\widehat W(i)|
     +e^{-3t/2}\int_{\R}(1+|v|)^B|\widehat W(v+3i/2)|\,dv .
\]
The only additional possible pole crossed is $w=0$. Indeed
nonvanishing on the line $\Re(w)=1$ and the functional equations
leave only poles of gamma factors to consider in
$-1/2\le\Re(w)\le0$. The bounds on the vertical and horizontal
lines and the zero count are proved in \S\ref{app:pairing}.
Fourier inversion on the initial line is justified by absolute
convergence of the Euler series and integrability of the transform.
Polynomial decay of sufficiently high order then gives absolute
convergence on the new line and makes the horizontal integrals tend
to zero.

\proofstep{2}{Choose the convolution kernel}
Choose a zero $\rho_*$ with $\Re(\rho_*)>1/2+10\delta$ by symmetry, decreasing $\delta$ first. Write $T=\log X$, $t=T-\log s$, $w=t/T$. We use successive compact averages. For $0<d_0<1$ put
\[
 k(v)=\frac{\one_{[-d_0,d_0]}(v)}{2d_0},\quad
 \widehat k(-iz)=\frac{\sinh(d_0 z)}{d_0 z}.
\]
For $\Re(z)<0$ this transform never vanishes. Choose $d_0$ so that $|\widehat k(i(1-\rho))|$ differs for any two nonconjugate distinct zeros of equal real part. Indeed the coefficient of $d_0^2$ in its squared modulus is $\Re((\rho-1)^2)/3$, distinguishing such zeros. Each excluded set is discrete by real analyticity and there are countably many pairs.

Take $c>0$ with $cd_0<\delta_1 a/4$, put $n=2\lfloor cT/2\rfloor$, and set
\[
 v=b_0^{-1/2}\one_{[-b_0/2,b_0/2]}*k^{*(n/2)},\qquad
 W=v*v,\qquad
 \widehat W(-iz)=b_0\left(\frac{\sinh(b_0z/2)}{b_0z/2}\right)^2\widehat k(-iz)^n .
\]
Here $b_0$ can be any fixed positive length. The weight is the
convolution of $(1-|x|/b_0)_+$ with $k^{*n}$. It lies in $[0,1]$,
has Lipschitz constant at most $1/b_0$ and has support in
$[-b_0-nd_0,b_0+nd_0]$. The translates of the triangular function by
$b_0\Z$ sum to one, as is seen on $[0,b_0]$ by adding the two
nonzero linear pieces. This identity persists under probability
convolution and $\widehat W(0)=b_0$. Convolution with $k$ replaces
a continuous function by a differentiable one with derivative a
difference of translates divided by $2d_0$, so $v$ has four
continuous derivatives for all large $X$. In particular the zero
term being estimated is exactly \eqref{eq:mixedprime}. One can now read the required error directly from
\eqref{eq:exactmixed}. For $R=b_0+nd_0$ and $t>R$ the integral
with its factor $1/2$ has absolute value at most
\[
        \frac{b_0 e^{-(t-R)}}{1-e^{-2(t-R)}} ,
\]
since $W\ge0$ and $\int W=b_0$. This is
$O_{q,d_0}(e^{-0.9T})$ throughout $|w-1|\le 1/100$ for large $T$.
The more general contour formula above will also apply to the
majorants and minorants in \cref{cor:late}.

\proofstep{3}{Separate the largest contribution}
For each strip zero form $f_\rho(w)=(\Re(\rho)-1)w+c\log|\widehat k(i(1-\rho))|$. Choose $c$ small enough that $f_{\rho_*}(1)>-1/2+9\delta$, avoiding the countably many ties at $1$ between nonconjugate distinct zeros. This is possible by the choice of $d_0$, since different intercepts also permit at most one tie. For $|\Im(\rho)|>Y$ with $Y$ sufficiently large we have $|\widehat k(i(1-\rho))|\le e^{-4/c}$. For $n\ge4$ put aside four factors, use $|e^{t(\rho-1)}|\le1$, and bound these terms in sum by
\[
 O_{b_0,d_0}\left(e^{-4(n-4)/c}
       \sum_\rho m_K(\rho)(1+|\Im(\rho)|)^{-4}\right)=O(e^{-3T}).
\]
In the remaining finite list the maximum at $1$ is a single real zero or a conjugate pair. For some $0<\epsilon<1/100$ it remains the same, with a uniform positive gap and value greater than $-1/2+8\delta$, for $|w-1|\le\epsilon$. Rounding $cT$ down to an even integer changes moduli for this list by bounded factors bounded away from zero. The factor $\sinh(b_0z/2)/(b_0z/2)$ is nonzero at $z=\rho-1$ since $\Re(\rho)<1$.

For a real maximum take the inert class. Its residue is positive and
both real transform factors are positive. In the coordinate
$\log s$ take all intervals $[2j,2j+1]$, $j\in\Z$, contained in
$|\log s|\le\min(\delta_1\log m,\epsilon T)$.
For a pair take the split class. The sum of the two terms is twice
the modulus of one times $\cos(\theta_T-\Im(\rho^\dagger)\log s)$, where
we choose $\rho^\dagger$ with $\Im(\rho^\dagger)>0$.
Take $\theta_T$ to be the argument of
$r_C(\rho^\dagger)\widehat W(i(1-\rho^\dagger))e^{T(\rho^\dagger-1)}$.
This includes the sign of the residue, the interval factor and
the argument of $\widehat k(i(1-\rho^\dagger))^n$. Take the complete components on which this cosine is
at least $1/2$ in the same window. Exponentiation gives $H_{\rm band}$
with the required component and gap bounds. The maximizing orbit and hence the class are independent of $b_0$.

\proofstep{4}{Pass to a logarithmic period}
Choose $q$ as large as required by \S\ref{app:principal} and set
$b_0=\log q$ before selecting the intervals defined by the cosine inequality.

For large $X$ the support of $W$ lies in
$[-(\delta_1/2)\log m,(\delta_1/2)\log m]$. Only norms between
$Xm^{-2\delta_1}$ and $Xm^{2\delta_1}$ remain. In a dyadic interval $[Y,2Y]$
the number of powers with exponent at least two is
$O(\sqrt Y\log Y)$ by summing the possible bases. Summation of the
resulting geometric majorant gives $O(X^{-1/2}m^{\delta_1}\log^2 X)$.
For large $X$ every first power in the support is unramified.
The estimate for higher powers includes the ramified primes.
Passing from $1/p$ to $d_p$
contributes $O(X^{-1}m^{2\delta_1}\log X)$. Thus uniformly on $H_{\rm band}$,
\[
 \sum_p\omega_p(h)d_p\log p\,W(\log(sp/X))
 \ge b_0/d+ E_X,\qquad E_X=X^{-1/2+7\delta}.
\]

\proofstep{5}{Choose the intervals simultaneously for all the dilations}
On $\R/b_0\Z$ displace each cut of a mesh of step $\lambda=b_0/\lceil b_0m^8\rceil$ independently and uniformly by at most $\lambda/10$. Assign an independent uniform random variable on $[0,1]$ to
each cell, independently also of the cuts. Conditional on the cuts,
use it to select a lift with probabilities given by $W$ at the
lifted midpoints. These probabilities sum to one by periodization.
Take the union of the closed lifts for $\log \mathcal L$. For $\log \mathcal L^\circ$
trim $m^{-12}$ at each end of each lift before taking the union. Positive gaps before trimming contain a mesh cell, and after trimming the new gaps are at least $2m^{-12}$. Exponentiation loses at most $m^{\delta_1}$ in lower bounds. The deleted length is $O_{b_0}(m^{-4})$. Indeed there are $\lceil b_0m^8\rceil$ cells and each loses $2m^{-12}$ in the logarithmic variable. Only lifts with midpoint in the support of $W$ have positive selection probability. The lifted intervals therefore stay in $[-\delta_1\log m,\delta_1\log m]$.

In all estimates for rounding restrict the prime sums, including
$\sum w_p$ and $\sum w_p^2$, to $Xm^{-2\delta_1}\le p\le Xm^{2\delta_1}$.
For fixed $s$ count first with double trimming. A projected point has probability $O(m^{-12}/\lambda)$ of lying too close to a cut. Otherwise the selected probability differs from the desired value by $O(\lambda)$ by the midpoint rule. Thus the expectation differs by $O(m^{-4}\log^2 m)$ since the weights $w_p=\omega_p d_p\log p$ have sum $O(\log^2m)$. Partition the log prime range into $M=O_{b_0}(\log m)$ intervals of lengths at most $b_0/2$. Within each interval projected points are separated by at least $(Xm^{2\delta_1})^{-1}\gg\lambda$ with ratio tending to infinity. Before the cuts are displaced, a projected point belongs to
one mesh cell, with a fixed convention at endpoints. After displacement
it can belong only to that cell or one of its two neighbors. Its
decision with double trimming therefore uses at most the four
bounding cuts and three lift variables of these cells, with indices
taken cyclically. These sets of random variables are disjoint for
different points of this group.
We use independence within a group only. Omit groups of zero
total weight. With $D_0=m^{-1+\delta_1}$, we use the following elementary bound. If $Z$ lies in an interval of length $b$, the second derivative of $\log\mathbb E e^{tZ}$ is a variance under the tilted law. Subtracting the midpoint bounds it by $b^2/4$. Integrating twice gives $\mathbb E e^{t(Z-\mathbb EZ)}\le e^{t^2b^2/8}$. Multiply these bounds over independent variables and apply Markov's inequality with the negative exponential at parameter $4u/\sum b_i^2$ to bound a downward deviation $u$ by $\exp(-2u^2/\sum b_i^2)$. In our grouping a failure requires a deviation of at least $D_0/M$ in one group. Taking $b_i=w_p$ there gives failure probability at most
\[
 M\exp\left(-\frac{2D_0^2}{M^2\sum w_p^2}\right)
 \le M\exp\left(-\frac{c_1 X}{m^2\log^5m}\right)
\]
for a downward deviation greater than $D_0$, using $\max w_p\ll m^{2\delta_1}\log m/X$. Since $X/m^2\asymp X^{2\delta}$ this tends to zero even after summing over a polynomial size $m^{-13}$-net of $\log H_{\rm band}$. Fix a successful realization. We have $D_0/E_X\asymp X^{-6\delta+a\delta_1}\to0$. For each dilation take a net point at log distance at most $m^{-13}$. If a prime was counted there with double trimming, then $\log(sp/X)$ stays in its selected lift with single trimming at the required dilation. The total loss at the net point is at most $D_0+O(m^{-4}\log^2m)$,
leaving at least $D_0$ of excess. This proves \eqref{eq:esbands}
simultaneously for all dilations. For fixed $q$ and large $m$
the mesh step lies between $m^{-8}/2$ and $m^{-8}$, there
are at most $m^9$ cells and the shortest displaced cell has
length at least $4\lambda/5$. Even after the loss of $m^{\delta_1}$
under exponentiation, the lengths, positive gaps and core
distances are all at least $m^{-14}$.
\end{proof}

\begin{cor}[One form throughout the selected bands]\label{cor:twotest}
Suppose one of the forms of \cref{prop:mixed} has a negative
direction. Use the choices of \cref{lem:esbands}, with $q$ fixed,
and the specific bands and averages constructed in its proof.
There is a $j\in\{0,\chi\}$, independent of\/ $X$ and $s$, for
which the Gram determinant of\/ $\mathcal W_j$ on $T_t f,g$ is
strictly negative for all sufficiently large $X$ and every
$s\in H_{\rm band}$, where $t=\log(X/s)$. We may smooth $v$
before forming the two tests, using a single mollifier throughout.

For the unsmoothed averages, let $\rho^\dagger$ be the maximizing
real zero or one member of the maximizing pair. Write $m_0=m_\zeta$ and take
the multiplicity to be zero for an absent zero. For both factors,
uniformly on these bands, there is an $\eta>0$ such that
\begin{equation}\label{eq:fixedratio}
 \frac{e^{-t/2}\mathcal W_j(T_t f,g)}{\mathcal M_\sigma(t)}
 =
 -\frac{2m_j(\rho^\dagger)}
       {m_0(\rho^\dagger)+\sigma m_\chi(\rho^\dagger)}
       +O(X^{-\eta}).
\end{equation}
\end{cor}
\begin{proof}
By \cref{cor:fullindex} one of the factors has a zero to the
right of the critical line, and so does the product. The maximizing
orbit in the proof of \cref{lem:esbands} is fixed before $X$ varies.
Put
\[
 U_\rho=\widehat W(i(1-\rho))e^{t(\rho-1)},\qquad
 P=\exp\!\big(T f_{\rho^\dagger}(w)\big).
\]
By \cref{prop:mixed} and its proof the numerator is
$\sum_\rho m_j(\rho)U_\rho$ and the denominator is
$\sum_\rho r_C(\rho)U_\rho$. The sums are over the same distinct
zeros of the product. On the maximizing orbit the coefficients
are proportional with exactly the ratio in \eqref{eq:fixedratio}.
Indeed a real maximum has $m_0=0$ and $\sigma=-1$. For a pair
$\sigma=1$ and the two multiplicities of each factor agree under
conjugation. In either case the denominator coefficient is nonzero.

On that orbit $|U_{\rho^\dagger}|\asymp P$ since the fixed interval
transform is nonzero and $|n-cT|<2$. The contribution to the
denominator is positive and $\gg P$, by the real sign or the
cosine bound $1/2$. On the rest of the finite list the uniform
gap in the exponents gives $O(Pe^{-\eta_0 T})$ for some
$\eta_0>0$. The tail is $O(e^{-3T})$ in every sum by the
four-factor estimate in \cref{lem:esbands}, since $m_j\le m_K$.
As $P\ge X^{-1/2+8\delta}$, division proves \eqref{eq:fixedratio}
with some $0<\eta\le\eta_0$.

Choose once and for all any factor with $m_j(\rho^\dagger)>0$.
It need not be the factor that supplied the initial negative
direction. Its mixed entry has absolute value
\[
 \gg e^{t/2}P\ge X^{8\delta}m^{-\delta_1/2}\gg X^{6\delta}.
\]
Translation in both arguments preserves the first diagonal entry,
since $e^{it\gamma}\overline{e^{it\bar\gamma}}=1$ even for complex
ordinates. For $|\Re(z)|\le1$ the interval factor in $\widehat v(-iz)$
is $O_{b_0}((1+|\Im(z)|)^{-1})$ and the remaining factors together
are at most $e^{nd_0/2}$. Applying these estimates at $\rho-1$
and $\rho$ and their negatives, the zero count bounds each
diagonal entry in absolute value by $O_{K,q}(e^{nd_0})$.
Their product is $O(e^{2nd_0})=o(X^{12\delta})$, since
$nd_0\le cd_0T<\delta_1 aT/4$. Subtracting the squared modulus of the
mixed entry proves the assertion.

For the last assertion about the tests, choose a real even smooth
probability density $\psi$ supported in $[-1,1]$. Put
$\psi_\epsilon(x)=\epsilon^{-1}\psi(x/\epsilon)$ and replace $v$
by $v*\psi_\epsilon$. This multiplies $U_\rho$ by
$\widehat\psi(i\epsilon(1-\rho))^2$. Fix $0<\epsilon<1$ so small
that this multiplier differs from one by less than $1/4$ at
$\rho^\dagger$. The conjugate multiplier occurs at the conjugate
zero. Thus on the same intervals the real part of the
rotated term, divided by the original modulus, is at least
$1/2-1/4$. At a real zero the multiplier is positive. Everywhere
in $|\Re(z)|\le1$ we have $|\widehat\psi(-i\epsilon z)|\le e$,
so the tail, gap and diagonal estimates remain valid. This proves
the strict inequality for smooth tests with the same fixed
$\epsilon$ for all large $X$ and all selected dilations.
The ratio \eqref{eq:fixedratio} holds as well if we use the
smoothed tests in both numerator and denominator, replacing $W$
by $(v*\psi_\epsilon)*(v*\psi_\epsilon)$ in $\mathcal M_\sigma$.
The bands themselves are unchanged.
\end{proof}

The determinant here corresponds to a two-graph intersection
determinant. Its failure and the common surplus \eqref{eq:esbands}
are two consequences of the same leading term. Passing to first
powers, changing the weights and rounding the lifts keep the
surplus needed for \cref{prop:esupper}. The rounded inequality
alone need not recover the original mixed entry.

\begin{cor}[Fixed intervals at later stages]\label{cor:late}
For either class and $0<A<B$ fixed,
\[
       \lim_{s\downarrow0}\sum_{A\le ps\le B}
                   \omega_p(h)d_p\log p=\frac12\log(B/A).
\]
The same conclusion holds with either endpoint deleted.
\end{cor}
\begin{proof}
In the inversion for $D_C$ take a fixed smooth compactly supported
test $W$ and $t=-\log s$. The sum over zeros tends to zero by dominated
convergence. Indeed each exponent has negative real part by
\S\ref{app:continuation}, and four integrations by parts, uniformly
on the closed strip of zeros, give a summable majorant by
\S\ref{app:pairing}. The remainder tends to zero. The higher powers,
ramified primes and the change to $d_p$ give $o(1)$ by the dyadic
bounds above, now with fixed support. The limiting integral is
$\frac12\int W$. Take nonnegative smooth minorants and majorants
of the interval $[\log A,\log B]$, shrinking and enlarging the ends
by $2\eta$ before convolution with a smooth probability density
supported on $[-\eta,\eta]$. Their integrals differ by $8\eta$.
The prime weights are nonnegative, so letting $\eta\downarrow0$ gives
both versions of the assertion. This includes existence of a split
prime in $[x,2x]$ for all sufficiently large $x$.
\end{proof}

\begin{para}[The two trace calculations]
The logarithmic coordinate of a closed point of degree $e$ on the base is $e\log q$. Its extensions enter \eqref{eq:quadgraph} at all multiples $\nu e$ with coefficient $e\,\chi_d(\mathfrak p)^\nu$. Over $\Q$ the coordinates are $\nu\log p$, with coefficient $(\log p)\chi(p)^\nu$. Division by the norm in the explicit formula for $D_C(1+z)$ accounts for $p^{-\nu}$. The coefficient $\lambda_C(p^\nu)$ keeps the class of the \emph{power} at unramified primes. In particular, at an inert prime the even powers of Frobenius are the identity. They could not simply be discarded before estimating their total contribution.

On a curve one can select a single degree. In \cref{lem:esbands} compact averaging separates a leading zero and the final selection replaces a weighted average by a common set for many dilations. A basic difference is that, for a curve over $\F_q$, the number $\log q$ generates a discrete group, whereas $\log 2/\log 3$ is irrational by unique factorization. Hence the subgroup generated by $\log 2,\log 3$ contains arbitrarily small positive elements, by taking differences of fractional parts, and is dense. Over $\Q$ the choice of $\log q$ as period in the construction is made only after fixing the field and the class. It comes from the prime which will supply the digits.
\end{para}

\begin{para}[The digit prime and representatives of residues]\label{guide:logwidth}
Fix $q$ as in the lemma. We may require $q$ to exceed a sufficiently large fixed constant before taking $X$ large. We call $H_0\ge0$ a logarithmic width for a list of algebraic integers if every entry $x$ satisfies $|\sigma x|\le e^{H_0}$ under every embedding $\sigma$. Write $\mathcal O=\mathcal O_K$, $\ell=\log q$ and $c_*=\ell/2$. Choose a generator $\alpha$ of the indicated prime. For each $j\ge0$ the principal ideal $(\alpha)^j$ has a generator $\beta_j$ with $\log|\sigma\beta_j|=c_*j+O_K(1)$ for both embeddings.
We give the construction in \S\ref{sec:qzdigit}. Passing between conjugates and coordinates in a fixed integral basis changes logarithmic width by at most $O_K(1)$, by equivalence of norms.
\end{para}

\division{II}{Arithmetic tensors and the index theorem}
The product formula bounds the sum of the orders of a nonzero
integer at all primes in terms of its absolute value. For a tensor,
the corresponding quantity at a prime depends both on divisibility
and on the positions of the indices. The adelic comparison
\cref{bg:A1} gives an upper bound in terms of the height.
We first make one choice of geometric tensor functional which
works over all the number fields needed in the proof. Then we
study the mixed terms of the comparison.

\begin{para}\label{tensor:secondindex}
We also obtain an intersection form on tensors. In fixed bases a
tensor is given by a finite coefficient array, with each index assigned
to a point of the plane. The positions matter. For example, the
geometric tensor functional $H$ takes the value $w\log r$ on a matrix
of rank $r>0$ whose row and column indices are a distance $w$
apart. At a prime one can also measure the divisibility of the
minors of the matrix. As we separate the positions, we compare
the geometric value with the value at the prime. For an integral
matrix the limiting difference, with the normalization in
\cref{prop:geomatrix}, measures the order of the ideal generated by
the minors of size $r$, divided by $r$ and multiplied by the
logarithm of the reciprocal absolute value of a uniformizer.

To pass from individual tensors to their mixed intersections
we have to make the local comparisons simultaneously.
For the existence of common measures see also
\cite[Theorem~1.3]{Simultaneous}. Our purpose is to calculate
mixed intersections from the derivatives of the local differences.
In \cref{hilaw,hisurface} we deduce the following
from \cref{bg:A1}. For a fixed $H$ furnished by
\cref{lem:qwadelic}, there is a single real Hilbert space and an
assignment $T\mapsto\mathbf d(T)$ for nonzero tensors over $K$
such that
\[
 \mathbf d(T\otimes T')=\mathbf d(T)+\mathbf d(T'),
 \qquad \|\mathbf d(T)\|^2\le H(T)h(T),
\]
where $h(T)$ is the height defined in \cref{hicommon}.
Here is the meaning of the tensor class $E_T$ in \cref{hilaw}.
Take the real vector space on symbols $[T]$ for nonzero tensors
with specified positions and impose the relations
$[T\otimes R]=[T]+[R]$ and $[cT]=[T]$ for nonzero scalars $c$.
Denote the image of $[T]$ by $E_T$. The pairing on these classes is
\[
                  E_T\cdot E_R=-\langle\mathbf d(T),\mathbf d(R)\rangle .
\]
It is well defined because the derivative vector is additive under
tensor products and is unchanged by scalar multiplication.
To obtain the coordinates we dilate the positions by a real
factor $u$, subtract the local value from the geometric value
after normalizing the entries at the place, and differentiate
with respect to $u$. We integrate the products of these
derivatives using the same measures for every $T$. The negative of the scalar
product of these vectors, together with an orthogonal plane
having intersection matrix
$\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$,
gives a form of positive index one. On the orthogonal complement
of the sum of the two basis vectors of this plane it is negative
definite modulo its kernel. For any finite list of tensors we
realize the resulting matrix as a limit of intersection matrices
of arithmetic divisors on regular models of $\mathbb P^1_K$.
The common choice of measures is essential here. Minimizing a
local difference separately for each tensor would give no
prescription for the mixed entries.
\end{para}

\begin{para}
The analogy with the two fibers on $C\times C$ is particularly
simple in this description. Let $U,V$ be the two classes of square
zero in the displayed plane, with $U\cdot V=1$, and let $E_T$
be the class orthogonal to them corresponding to $\mathbf d(T)$.
For $M_T=H(T)U+\tfrac12h(T)V+E_T$ we have
\[
 \begin{aligned}
 M_T-(M_T\cdot V)U-(M_T\cdot U)V&=E_T,\\
 0\le M_T^2=H(T)h(T)-\|\mathbf d(T)\|^2&\le H(T)h(T).
 \end{aligned}
\]
Indeed, pairing with $V$ and $U$ gives $H(T)$ and $h(T)/2$,
respectively. On squaring, the cross term of the two fiber
components is $H(T)h(T)$ and $E_T^2=-\|\mathbf d(T)\|^2$.
The two inequalities have different sources. The lower bound
uses the adelic estimate. The upper bound follows from the
index form on the orthogonal complement of the fibers. This
distinction is important in comparing the proof with Weil's.
\end{para}
\begin{para}
How does this form on tensor classes enter the intersection
formula for Weil's pairing? Let a rational prime split into two
principal prime ideals in $K$. Choose a generator $\alpha$ of the
first and denote the nontrivial automorphism by $\sigma$. We use the two matrices
\[
       \operatorname{diag}(1,\alpha),\qquad
       \operatorname{diag}(1,\sigma\alpha).
\]
Let the distance between the two indices run through the positive
rationals. In \cref{prop:splitclasses} we identify the completed
span of these classes, modulo the kernel, with the two branches
in \cref{intro:branch}. The automorphism $\sigma$ of $K$ exchanges
the two primes and acts on these classes by inversion on the
surface. On each finite surface the projected matrix classes
already span the exceptional space (\cref{cor:splitfinite}).
Alternatively one can fix both positions and use all positive
integral powers of the two matrices (\cref{cor:splitpowers}).
Write $E(f)$ for the class corresponding to $Z(f)$.
Then
\[
             \mathcal W_\xi(f,g)=-E(f)\cdot\sigma\overline{E(g)} .
\]
Here $\sigma$ acts on matrix entries and the bar conjugates the
coefficients of the linear combination. The index theorem gives
the sign of $-E(f)\cdot\overline{E(f)}$. The action of $\sigma$
is what remains to be taken into account. There is a distinction
between the two projections here. On a finite surface we
can preserve the mixed intersection exactly. Projection
onto the span of finitely many original matrix classes
can reverse its sign, even for a test supported on an
arbitrarily short interval (\cref{prop:splitprojection}).
\end{para}

\section{Measuring the last row at all places}\label{sec:qwlocal}

How does the value of a tensor change when we reduce its
coefficients at a prime? To compare the contributions of
several primes we need a single geometric functional. In
\cref{lem:qwadelic} we construct one and prove the inequality
used in the proof of positivity. We then give an intersection
form for the local losses and prove the corresponding index
theorem (\cref{hilaw}).

\subsection{Geometric and local functionals}

For the local rules and the common functionals we follow
\cite[Definition~4.1, Theorem~4.2 and Lemmas~4.3--4.4]{ERH}.
The proof of convexity in the index positions adapts \cite[Lemma~3.2 and Proposition~3.3]{esGeom}.
We derive the simultaneous intersection form in \S\ref{hicommon}
from these comparisons.

\begin{para}[Positions and their width]
We apply the definitions of \cref{bg:tensor,bg:operations} to the
coefficient array of \eqref{eq:qzpoly}. The indices at the same
point form a single block. A local map applies a matrix to one
block, leaving the other blocks unchanged (\cref{prop:esfunctor}).
In a tensor product we group the indices anew at each point.
A missing index can always be supplied with dimension one. In a
direct sum on a finite nonempty set $U$ containing the positions,
each block has an extra index specifying the summand. The
coefficient is zero unless these indices agree at all points of
$U$, in which case it is the corresponding coefficient of that
summand. In $T[t]$ we multiply all positions by $t\ge0$ and leave
the coefficients unchanged. In particular, in $T[0]$ all indices
are at the origin $O$.

Recall the support function and width of \cref{bg:width}.
With $D=(1,0)$ and $P=(s,r)$ write
\[
 h_U(P)=\max_{x\in U} x\cdot P,\qquad
 W(U)=\int_{\mathbb S^1} h_U(P)\,\tfrac{d\theta}{2} .
\]
The width $W$ is translation invariant. In fact $h_{U+y}(P)=h_U(P)+y\cdot P$ and $\int P\,\tfrac{d\theta}{2}=0$. For a segment of length $a$ the integral is $a$, by integrating $a(\cos\theta)_+$. We also use $h_U$ and $W(U)$ for a polytope by taking its vertices.
\end{para}

\begin{defn}[Functionals on coefficient arrays]
A functional $\mathfrak p$ assigns a real number to each nonzero
tensor over the given field and $-\infty$ to the zero tensor of
each format. Here the format specifies the index sets and their
grouping. Both kinds of functional in \cref{bg:functional,bg:local}
satisfy $\mathfrak p(T\otimes R)=\mathfrak p(T)+\mathfrak p(R)$.
On a direct sum on $U$ put $w=W(U)$. The rule is
\[
  \mathfrak p\left(\bigoplus_{U,i} T_i\right)=
 \begin{cases}
 w\log \sum_i\exp(\mathfrak p(T_i)/w)&w>0,\\
 \max_i\mathfrak p(T_i)&w=0 .
 \end{cases}
\]
A \emph{geometric tensor functional} $H$ does not increase under any local
map over the field. It satisfies $H(T[t])=tH(T)$ for $t>0$.
For $c\ne0$ we have $H(cT)=H(T)$ by applying monotonicity to
multiplication by $c$ and by $c^{-1}$.

At a finite place $v$ of a number field $F$ above $p$, use
$|p|_v=1/p$. A \emph{local functional at $v$ of parameter $\lambda>0$}
satisfies the monotonicity requirement for matrices integral at
$v$ and the scalar rule
\[
 \mathfrak p(cT)=\mathfrak p(T)+\lambda\log|c|_v\qquad(c\in F^\times).
\]
No homogeneity in the positions is required in this case.
\end{defn}

\begin{para}[Changing the positions of the indices]
Write $\mathfrak p$ for either functional. The unit has value zero
by additivity. A shared index $\Delta_U(a)$ of size $a$ on $U$ is
a direct sum of $a$ units there, hence has value $W(U)\log a$.
Suppose we change the position of one index of size $a$ from $x$
to $y\ne x$. Take the product with the shared index on $\{x,y\}$.
At $x$ apply the linear map $e_i\otimes e_j\mapsto\one_{i=j}$ to
the old index and the new one. In the sum over $j$ only $j=i$
remains, so the index at $y$ now has the old value $i$.
This map has integral entries. The increase is at most
$\|x-y\|\log a$, and reversing the roles of $x,y$ bounds the
decrease. Changing indices one at a time gives, for a fixed
nonzero tensor with index sizes $a_i$ and positions $x_i$ or $y_i$,
\[
 \big|\mathfrak p(T_{(x_i)})-\mathfrak p(T_{(y_i)})\big|
       \le\sum_i \|x_i-y_i\|\log a_i .
\]
This bound also applies when some positions coincide.

When all indices are at one point, project onto a nonzero entry
$c$ of maximal absolute value at $v$. The column of all entries
divided by $c$ is integral at $v$ and recovers the original tensor
from $c$. Thus the local value is $\lambda\log\|T\|_{v,\max}$.
For a geometric tensor functional over any field the same argument with
any nonzero entry gives value zero. At arbitrary positions we
can still project onto such an entry by separate coordinate
projections. Thus every geometric tensor functional is nonnegative on
nonzero tensors.
\end{para}

\begin{lem}[Joint convexity in the positions]\label{lem:eprconvex}
The rules just stated imply
joint convexity of the value of a fixed nonzero coefficient array in
the positions of all its blocks. This holds also for the local
functional with arbitrary positive parameter.
\end{lem}

\begin{proof}
For either functional $\mathfrak p$, consider tensors $T_\alpha$
of the same format and positions. At each point of a finite set
$E$ containing these positions, send the basis vector with
summand index $\alpha$ and block index $i$ to $e_i$. We call this
operation \emph{folding} the direct sum. Its matrices are integral
and its result is the ordinary sum. The direct sum rule gives
\[
  \mathfrak p\Big(\sum_{\alpha=1}^M T_\alpha\Big)
  \le \max_\alpha\mathfrak p(T_\alpha)+W(E)\log M .
\]
By the preceding bound on changes of position the function to be
studied is continuous. It suffices to prove the midpoint inequality,
since iteration then gives the convexity inequality at all dyadic
parameters.

First move only one block of dimension $r>1$ between $x_0,x_1$
at distance $d>0$. Let $p_i$ denote the two values. On taking
$N$ tensor factors the corresponding block has dimension $Q=r^N$.
Write this tensor power as $\sum_{j=1}^Q U_j\otimes e_j$, so that
$U_j$ is obtained by fixing the block index to $j$. To estimate
the value at the midpoint we will write a tensor containing these
same slices as a sum of two tensors, one obtained from each endpoint.

On the exterior algebra of the space with basis $e_1,\ldots,e_Q$
let $L_i(w)=e_i\wedge w$ and let $D_j$ be contraction by $e_j^*$.
On an ordered exterior monomial $D_j$ deletes $e_j$ in position $a$
with sign $(-1)^{a-1}$, and gives zero if $e_j$ is absent.
In $D_j(e_i\wedge w)$ deleting the first factor gives
$\one_{i=j}w$, and deleting a factor of $w$ gives $-e_i\wedge D_jw$.
This proves $D_jL_i+L_iD_j=\one_{i=j}I$, also in characteristic two.
Choose $0<l<Q$ and write
$R=\binom Ql$, $R_\pm=\binom Q{l\pm1}$.
With a shared index of size $R$ from $x_0$ to $x_1$ the new $i$-th
slice decomposes as
\[
 U_i\otimes I_R=A_i+B_i,\qquad
 A_i=\sum_j U_j\otimes D_jL_i|_{\wedge^l},\quad
 B_i=\sum_j U_j\otimes L_iD_j|_{\wedge^l}.
\]
Let $A=\sum_i A_i\otimes e_i$ and $B=\sum_i B_i\otimes e_i$,
with the index $i$ placed at $z=(x_0+x_1)/2$. The two matrix
indices of $I_R$ are at $x_0,x_1$, in the order of input and
output of the displayed operators. To obtain $A$, put the
original block at $x_1$. Use a shared index of size $R$ on
$\{x_0,z\}$ and one of size $R_+$ on $\{z,x_1\}$. At $z$ apply
the matrix entries of $L_i$ to the two incident indices, leaving
$i$ as the new index. At $x_1$ apply $D_j$ with the original
index $j$. Summation over the common degree-$(l+1)$ basis gives
the matrix product $D_jL_i$. For $B$, put the original block
at $x_0$, use $D_j$ there and $L_i$ at $z$, with shared indices
of sizes $R_-,R$ on the two successive segments. All local
matrices have entries $0,\pm1$. By the shared index rule,
\[
 \mathfrak p(A)\le Np_1+\tfrac d2\log(RR_+),\qquad
 \mathfrak p(B)\le Np_0+\tfrac d2\log(R_-R).
\]
For $|c|\le d\log r$ take $l=\lfloor Q^{1-c/(d\log r)}\rfloor$
if $c>0$, use the complementary degree for $-c$ if $c<0$,
and take a middle degree for $c=0$. Since the adjacent ratios
are $(Q-l)/(l+1)$ and $l/(Q-l+1)$, we have
$(d/N)\log(R_\pm/R)=\pm c+o(1)$.
The sum $A+B$ is the tensor power at $z$ times the original
shared index of size $R$ between $x_0$ and $x_1$. Its value
is therefore $Np_{\rm mid}+d\log R$. Apply the folding bound,
subtract $d\log R$ and divide by $N$. The set of positions is
independent of $N$, so the error $W(E)\log(2)/N$ tends to zero.
We obtain
\[
 p_{\rm mid}\le\max(p_1+c/2,p_0-c/2).
\]
The bound on changing one position gives $|p_0-p_1|\le d\log r$,
so $c=p_0-p_1$ is allowed and gives $(p_0+p_1)/2$.

We now induct on the number of blocks whose positions change.
A block of dimension one does not affect the bound and a block
with coincident endpoints can be treated as fixed. Let $p_{ij}$ denote the
value with the first varying block at endpoint $i$ and all the others
at their respective endpoints $j$. Apply the one-block result
with the others at their midpoints, then the induction hypothesis
to those other blocks for each endpoint of the first one. This
bounds $p_{\rm mid}$ by the mean of the four $p_{ij}$, or equivalently
\[
 p_{\rm mid}\le\tfrac12(p_{00}+p_{11})+u\Gamma,\qquad
 \Gamma=p_{01}+p_{10}-p_{00}-p_{11},\qquad u=\tfrac14.
\]
Suppose the bound is known universally for some $0<u\le1/4$.
We prove it with $u/2$. This follows immediately for $\Gamma\le0$.
Otherwise make the same exterior construction on the first block
with
$c=(p_{00}-p_{10}+p_{01}-p_{11})/2$.
Both differences $p_{0j}-p_{1j}$ have absolute value at most
$d\log r$, so their mean $c$ is allowed. The endpoints of the
auxiliary shared index stay fixed. For each nonzero
summand use the bound with $u$ on the new moving blocks. At
each of the four endpoints its value, after subtracting $d\log R$
and dividing by $N$, is at most $p_{ij}$, since both exterior
operators can be composed at that endpoint on the initial shared
index. More explicitly, when the original block and the new
index $i$ are both at $x_1$, apply the matrix entries of $D_jL_i$
or $L_iD_j$ to $j$ and the local end of the shared index. At
$x_0$ use the transposed matrix on that end instead. This gives
the same two tensors with $i$ at the prescribed endpoint.
For $A$ at $(0,1)$ one can also use the input at $(1,1)$ and
a shared index of size $R_+$ on $\{x_0,x_1\}$. The construction
of $A$ now has $z=x_0$, so only the segment from $z$ to $x_1$
has positive length. The normalized bound is
$p_{11}+(d/N)\log(R_+/R)$, which equals
$p_{11}+c+o(1)=p_{01}-\Gamma/2+o(1)$. For $B$ at $(1,0)$
the input at $(0,0)$ with a shared index of size $R_-$ on $\{x_0,x_1\}$ similarly gives
$p_{00}-c+o(1)=p_{10}-\Gamma/2+o(1)$. For clarity the four endpoint values after normalization are bounded entrywise, up to $o(1)$, by the matrices
\[
 \begin{pmatrix}p_{00}&p_{01}-\Gamma/2\\p_{10}&p_{11}\end{pmatrix}
    \quad\hbox{and}\quad
 \begin{pmatrix}p_{00}&p_{01}\\p_{10}-\Gamma/2&p_{11}\end{pmatrix}
\]
respectively. The coefficients in the asserted inequality are $1/2-u$ on each diagonal entry and $u$ on each crossed entry. They are nonnegative and sum to one, so the normalization commutes with forming this bound. Either summand thus gives at most $\tfrac12(p_{00}+p_{11})+u\Gamma/2+o(1)$. The normalized folding error is at most $W(E)\log(2)/N$ with $E$ a fixed finite set of positions. This proves the asserted halving. Letting $u$ decrease to zero proves joint midpoint
convexity, hence convexity.

For later use, both functionals are invariant under simultaneous
translation. Translate every $x_i$ to $x_i+ty$ with $t\in\R$.
Replacing these positions by $x_1+ty$ changes the value by at
most $\sum_i\|x_i-x_1\|\log a_i$, independently of $t$. The value
at coincident positions is also independent of $t$. The original
value is therefore a bounded convex function of $t$ on the whole
real line, hence constant.
\end{proof}

\subsection{One functional for every extension}
Fix the number fields inside $\overline{\Q}$. At a finite place $v$
of $F$ the tensors and maps over $F$ have coefficients in $F$ itself.
Integrality at $v$ means membership in the localization
$\mathcal O_{F,v}=\{a\in F:|a|_v\le1\}$. Its maximal ideal
$\{a\in F:|a|_v<1\}$ is generated by a uniformizer $\varpi_v$.
Write $k(v)=\mathcal O_{F,v}/(\varpi_v)$ for the residue field
and $\overline T$ for entrywise reduction of an integral tensor.
The positions and basis indices of $\overline T$ are those of $T$.
We use the completion to normalize the weights, without extending
a local functional to tensors over the completion.
For a place $v$ of $F$ above $v_0$ of $\Q$ put $n_v=[F_v:\Q_{v_0}]/[F:\Q]$. Use the maximum norm on entries at a finite place and the Euclidean norm at an infinite place, with one embedding for a complex place. Write
\[
              h_\infty(T)=\sum_{v\mid\infty}n_v\log\|T\|_{2,v}.
\]
Fix a geometric tensor functional $H$ on the tensors over $F$.
Call a local functional at $v$ of parameter $\lambda$
\emph{admissible relative to $H$} if
\begin{equation}\label{eq:localclass}
          \mathfrak p(T)\le H(T)+\lambda\log\|T\|_{v,\max}
                         \qquad(T\ne0).
\end{equation}
It suffices to check $\mathfrak p\le H$ on integral tensors. In
fact if $|c|_v=\|T\|_{v,\max}>0$ for an entry $c$ of $T$, then
$T/c$ is integral, $H(T/c)=H(T)$ and
$\mathfrak p(T/c)=\mathfrak p(T)-\lambda\log\|T\|_{v,\max}$.
For the indicated field $F$ put
\[
 B_{v,\lambda}(T)=\sup_{\mathfrak p}\mathfrak p(T),
\]
where each $\mathfrak p$ must satisfy all the local rules and
\eqref{eq:localclass} on the entire field. The functional attaining
the supremum may depend on the tensor being evaluated.

\begin{lem}[One geometric tensor functional for all number fields]\label{lem:qwadelic}
There is a single geometric tensor functional $H$ over $\overline{\Q}$
such that for every number field $F$, every finite place $v$
of\/ $F$ and every $\lambda>0$ the admissible class is nonempty
and the supremum defining $B_{v,\lambda}$ is attained at each
nonzero tensor. Let $T$ be any such tensor over $F$ and let $S$
be any finite set of finite places containing its denominators,
that is, containing all $v$ with $\|T\|_{v,\max}>1$. Then
\begin{equation}\label{eq:qwclass}
      \sum_{v\in S}n_v\big(H(T)-B_{v,\lambda}(T)\big)
                        \le\lambda h_\infty(T).
\end{equation}
At each finite $v$ any one admissible functional $\mathfrak p$ gives a geometric tensor functional $J_{\mathfrak p}$ over the residue field. For each integral $T$ it satisfies
\begin{equation}\label{eq:qwslope}
 J_{\mathfrak p}(\overline T)\le\mathfrak p(T)\le H(T),\qquad
 J_{\mathfrak p}(\overline T)=\lim_{r\downarrow0}
                          \frac{\mathfrak p(T[r])}{r}
                  \quad(\overline T\ne0).
\end{equation}
\end{lem}
\begin{proof}
Fix an embedding of $\overline{\Q}$ in $\C$. We first work over
a number field $E$ containing $i$. Choose $H_E$ by \cref{bg:A1}.
Every local functional supplied there is admissible, by the
division by a largest entry preceding the lemma. Taking the unit
tensor and a singleton set of places gives a nonempty class at
every finite place of $E$.

Let $T\ne0$ be an arbitrary tensor over $E$ and let $S$ contain
its denominators. Choose a positive integer $b$ such that $bT$
has algebraic integer entries. Enlarge $S$ to
$S'=S\cup\{w:w\mid b\}$, where $w$ runs over finite places.
Apply \cref{bg:A1} to $bT$ and $S'$. For the functionals so
obtained we have
\[
 H_E(bT)=H_E(T),\qquad P_w(bT)=P_w(T)+\log|b|_w,\qquad
 h_\infty(bT)=h_\infty(T)+\log b.
\]
The last equality uses $\sum_{w\mid\infty}n_w=1$. Thus
\[
 \begin{aligned}
 \sum_{w\in S'}n_w\bigl(H_E(T)-P_w(T)\bigr)
   &\le h_\infty(T)+\log b+\sum_{w\in S'}n_w\log|b|_w\\
   &= h_\infty(T).
 \end{aligned}
\]
Indeed $|b|_w=1$ at every finite place outside $S'$, so the
last equality is the product formula for $b$. At $w\in S'\setminus S$
the original $T$ is integral. Hence $H_E(T)-P_w(T)\ge0$ there,
and we may omit these places. Replacing each remaining $P_w(T)$
by the maximum over the admissible class can only decrease the
left side. The coordinate bounds below prove attainment for any
fixed $H_E$ as well as for the final $H$.

Alternatively, start over $E$ with the height condition
of \cref{ds:def}. By \cref{dsen:equiv} we obtain the same
comparison \eqref{dsen:concl}, with a maximum for each $T$.
The two derivations agree from this point on.

For $F\subset E$ take the places above $S$ and restrict the geometric
functional to $F$. At each $v\in S$ restrict to $F$ a maximizing
functional at a place $w\mid v$ with largest value on $T$ among these
places. This value is at least the weighted mean with weights
$n_w/n_v$. Indeed $\sum_{w\mid v} n_w=n_v$ by summing the dimensions
of the factors of $E\otimes_F F_v$. Absolute values restrict to the
given ones, so the local rules persist and the archimedean height is
unchanged. The comparison over $E$ gives \eqref{eq:qwclass} over
$F$ with these local functionals at parameter one. Indeed, writing
$P_v$ for the restriction just chosen, we have
\[
 n_v\big(H_E(T)-P_v(T)\big)
 \le\sum_{w\mid v}n_w\big(H_E(T)-B_{w,1}(T)\big)
\]
with the maxima on the right taken over $E$ relative to $H_E$.

We next make a single choice of $H$ for all fields. The
stronger assertion \texttt{ColdPrice.exists\_pf} of \cite{LeanPF}
already supplies such an $H$ over $\overline{\Q}$. We give
the argument to show why the assertion over individual fields in
\cref{bg:A1} suffices. For a nonzero tensor $R$ of index sizes
$a_i$ at positions $x_i$, put
$C_R=\sum_i\|x_i\|\log a_i$. By comparison with $R[0]$ we may
use the compact intervals
\[
 0\le H(R)\le C_R,\qquad
 \log\|R\|_{v,\max}-C_R\le P_v(R)
                     \le\log\|R\|_{v,\max}+C_R .
\]
We may number the elements of each finite alphabet consecutively,
since reordering the basis and undoing the reordering are integral
local maps. Use one coordinate $H(R)$ for each nonzero $R$ over
$\overline\Q$. For each $(F,T,S)$ and each $v\in S$ introduce
a separate functional $P_v$ with one coordinate for each nonzero
$R$ over $F$. Require the geometric and local rules,
\eqref{eq:localclass} at parameter one, and
\[
       \sum_{v\in S}n_v\big(H(T)-P_v(T)\big)\le h_\infty(T)
\]
for that tuple. Each instance is a closed condition on finitely
many coordinates. The values on zero tensors are prescribed
separately. In particular there is no supremum in these conditions.

Any finite list of conditions involves only finitely many number
fields and algebraic coefficients. Take the compositum of these
fields and the fields generated by these coefficients and adjoin
$\sqrt{-1}$. The preceding argument over this field, followed
by restriction, satisfies the list. Compactness
of the product of the intervals now gives one $H$ and all the
required local functionals. We can include any $v$ in $S$, so
each class is nonempty. With $H$ fixed each class is compact
for pointwise convergence by the same closed conditions and
bounds. Evaluation at $T$ is continuous, so the maximum exists,
and replacing $P_v(T)$ by the maximum preserves the inequality.

Finally the map
\[
 P_v\longmapsto\mathfrak p,\qquad
 \mathfrak p(T)=\lambda P_v(T[1/\lambda])
\]
takes the parameter-one class bijectively to the class at
$\lambda$. The direct sum rule has width $W(U)/\lambda$ before
multiplication by $\lambda$, and $H(T[1/\lambda])=H(T)/\lambda$.
The inverse sends $\mathfrak p$ to
$R\mapsto\mathfrak p(R[\lambda])/\lambda$. Apply the parameter-one
inequality to $T[1/\lambda]$ and multiply by $\lambda$, observing
that $h_\infty$ depends only on the entries.

It remains to construct $J_{\mathfrak p}$. For any nonzero
residue tensor choose an entrywise integral lift $T$.
Then $\|T\|_{v,\max}=1$, hence $\mathfrak p(T[0])=0$.
By \cref{lem:eprconvex} the secant slopes
$\mathfrak p(T[r])/r$ are nondecreasing in $r>0$ and have absolute
value at most $C_T$ by the bound on changes of position. Their
limit at zero is the right derivative. Define
$J_{\mathfrak p}(\overline T)$ by this limit and
$J_{\mathfrak p}(0)=-\infty$. Comparison with the secant at
$r=1$ and \eqref{eq:localclass} give both inequalities in
\eqref{eq:qwslope}.

To check independence of the lift, let $T,T'$ be distinct
lifts of the same nonzero residue tensor. Every entry of $T-T'$
lies in the maximal ideal, so
$\mathfrak p((T-T')[0])=\lambda\log\|T-T'\|_{v,\max}=-b<0$.
By continuity, for small $r>0$ the difference has value at most
$-3b/4$ and each lift has value at least $-b/4$. Obtain $T[r]$
by folding the direct sum of $T'[r]$ and $(T-T')[r]$. If the
original width is $w>0$, the direct sum rule with width $rw$
and the same argument with $T,T'$ interchanged give
\[
        |\mathfrak p(T[r])-\mathfrak p(T'[r])|\le rw\log(1+e^{-b/(2rw)})=o(r).
\]
At width zero the two lift values are equal, by the maximum rule applied in both directions. Products and direct sums may be lifted before taking this derivative. For direct sums of nonzero terms divide the rule of width $rw$ by $r$ before taking the limit. Zero terms can be removed by projection and inclusion. To prove monotonicity, lift the matrix of a local map over the residue field entry by entry. The resulting integral map takes a lift of the input to a lift of the output. If the output is nonzero modulo the prime, divide the local inequality by $r$ and let $r\downarrow0$. For zero output the inequality follows from $J_{\mathfrak p}(0)=-\infty$. A nonzero residue scalar lifts to a unit, so multiplication by it leaves the value unchanged. The bound on changes of position and convexity pass to the limit
after division by $r$, and replacing $r$ by $cr$ for $c>0$ gives homogeneity.

\end{proof}

\begin{para}[The two fixed geometric tensor functionals]
Fix $H$ over $\overline\Q$ as in \cref{lem:qwadelic} and use its
restriction for tensors over $K$. At the principal prime ideal
$(\alpha)$ of \cref{lem:esbands} choose one admissible local
functional $\mathfrak p$ over $K$ at parameter one and set
$J=J_{\mathfrak p}$. Since $q$ splits completely, the residue
field here is $\mathcal O_K/(\alpha)\simeq\F_q$. Thus we evaluate $H$ on tensors in characteristic zero and
$J$ on tensors over $\F_q$. Both satisfy the same geometric rules.
For a tensor $T$ integral at $(\alpha)$ we have
$J(\overline T)\le H(T)$ by \eqref{eq:qwslope}.
These choices precede $X$ and all subsequent optimizations.
At other places we also use \eqref{eq:qwslope} for the individual
admissible functionals there.

To see what remains to be proved, apply \eqref{eq:qwslope} to
the tensor $T^+$ of \cref{sec:esdata}, obtained from $T$ by
adjoining the input residues and the exact outputs.
Writing the reduction explicitly, we obtain
$J(\overline{T^+})\le H(T^+)$. Forgetting those indices is a
local operation, so $H(T)\le H(T^+)$. These two inequalities
give no upper bound for $J(\overline{T^+})-H(T)$ in terms of
the input residues alone. It is precisely this difference that
\cref{prop:esupper} bounds by $B_{\rm in}+o(l)$ under the
hypothesis on the primes.
\end{para}

\subsection{Two orders of restriction at a finite place}
\begin{para}[The height available for vanishing]
For comparison, if $s$ is a nonzero section of a line bundle $\mathcal L$ on a smooth projective geometrically connected curve $C/\F_q$, then
\[
 \sum_{x\in |C|}\deg(x)\operatorname{ord}_x s=\deg\mathcal L .
\]
Here $|C|$ is the set of closed points. Indeed $s$ identifies $\mathcal L$ with the line bundle of its zero divisor. At a closed point $x$ with maximal ideal $\mathfrak m_x$,
passing from order $j$ to order $j+1$ requires vanishing in
$\mathfrak m_x^j/\mathfrak m_x^{j+1}$ in a local frame. This
quotient has dimension one over $k(x)$, hence dimension
$\deg(x)$ over $\F_q$. On a chosen space of global sections the rank may increase by less. The left side summed over a subset of points gives a lower bound for the degree needed by a section with these orders.

For a nonzero tensor $T$ with entries in $\mathcal O_F$ define
the local difference at parameter $\lambda$ by
\[
  d_v(T;\lambda)=\frac{H(T)-B_{v,\lambda}(T)}{\lambda},
         \qquad v\nmid\infty .
\]
By \eqref{eq:localclass} it is nonnegative and at least $-\log\|T\|_{v,\max}$. At a single position equality follows by extraction. Thus for a scalar $a\ne0$ we get $d_v(a;\lambda)=-\log|a|_v$ and
$\sum_{v\nmid\infty} n_v d_v(a;\lambda)=h_\infty(a)$ by the product formula. We next see which part of the divisor calculation persists for several positions.
\end{para}

\begin{prop}[The loss along a ray]\label{prop:geoorder}
For any such tensor the following limits and minimum exist, and
\[
\begin{aligned}
 d_v(T)&=\lim_{\lambda\downarrow0}d_v(T;\lambda)\\
       &=\min_{\mathfrak p}\ \lim_{u\to\infty}
                      \big(uH(T)-\mathfrak p(T[u])\big),&
 \sum_{v\nmid\infty}n_v d_v(T)&\le h_\infty(T).
\end{aligned}
\]
Here $\mathfrak p$ runs over the admissible local functionals at $v$ of parameter one. For the minimum an individual limit may first be taken in $[0,+\infty]$.
\end{prop}
\begin{proof}
For each such functional the function $a_{\mathfrak p}(u)=uH(T)-\mathfrak p(T[u])$ is concave on $[0,\infty)$ and bounded below by $-\log\|T\|_{v,\max}\ge0$. A negative secant slope would force it to tend to $-\infty$, so it is nondecreasing. Scaling as in \cref{lem:qwadelic} gives
\[
             d_v(T;1/u)=\min_{\mathfrak p}a_{\mathfrak p}(u).
\]
The minima are therefore nondecreasing in $u$. Divide \eqref{eq:qwclass} by $\lambda$, put $\lambda=1/u$, and take the limit first over $u$ on a fixed finite set of places and then over the finite sets. Nonnegativity justifies the sum and bounds every single limit. For each integer $j\ge1$ the closed set $\{\mathfrak p:a_{\mathfrak p}(j)\le d_v(T)\}$ is nonempty. These sets decrease, so compactness of the admissible class gives a single
$\mathfrak p$ in their intersection. Since $a_{\mathfrak p}$
is nondecreasing, the bounds at all integers give
$\lim_{u\to\infty}a_{\mathfrak p}(u)\le d_v(T)$. For every
admissible functional the reverse inequality follows by
comparison with the minima at each $u$.
\end{proof}

\begin{para}
When $\overline T\ne0$ a minimizing functional gives a convex Lipschitz function $u\mapsto b(u)=\mathfrak p(T[u])$ with $b(0)=0$, $b'_+(0)=J_{\mathfrak p}(\overline T)$ and
\[
      d_v(T)=\int_0^\infty\big(H(T)-b'_+(u)\big)\,du .
\]
Indeed $H(T)-b'_+(u)$ is nonnegative by monotonicity of the preceding loss and integration on a finite interval gives that loss. The derivative at zero depends only on the reduction $\overline T$
once $\mathfrak p$ is fixed. The integral records how long the deficit in slope persists under separation of the positions. The proof of \cref{thm:qwsector} below uses the finite values $d_v(T;\lambda)$, so there is no need for a uniform passage to the limit in a varying tensor.
\end{para}

\begin{prop}[Two positions and the divisor of minors]\label{prop:geomatrix}
Suppose $T$ is a nonzero integral matrix of rank $a$ with its two indices placed a distance $w>0$ apart. Let $\mathfrak d_a(T)$ be the ideal generated by its $a$ by $a$ minors. If\/ $\varpi_v$ is a uniformizer, then
\[
 d_v(T)=\frac{\operatorname{ord}_v\mathfrak d_a(T)}a
                    \log|\varpi_v|_v^{-1},\qquad
 \sum_{v\nmid\infty}n_v d_v(T)
       =\frac{\log\mathrm N\mathfrak d_a(T)}{a[F:\Q]}
       \le h_\infty(T)-\tfrac12\log a .
\]
Here $\mathrm N$ denotes the absolute ideal norm.
\end{prop}
\begin{proof}
Over the discrete valuation ring at $v$, elementary row and column operations give a diagonal tensor with nonzero entries $\varpi_v^{e_1},\ldots,\varpi_v^{e_a}$. Indeed move an entry of smallest valuation to the first place, clear its row and column by integral multiples, and continue in the remaining rectangle. Units may be removed. The operations are reversible, and zero rows and columns can be dropped by projection and restored by inclusion. The ideal of maximal minors is unchanged, by expansion of minors of a product in both directions. Hence $\operatorname{ord}_v\mathfrak d_a=\sum_i e_i$. Every local functional at $v$ respects these changes of basis
at the two positions, because both the operations and their
inverses are integral. Since the diagonal is a direct sum of scalars,
\[
 H(T)=w\log a,\qquad
 B_{v,\lambda}(T)=w\log\sum_{i=1}^a
                    |\varpi_v|_v^{\lambda e_i/w}.
\]
The second expression at $\lambda=0$ equals $H(T)$. Its
right derivative there is
$a^{-1}\sum_i e_i\log|\varpi_v|_v$. Taking the negative gives
the formula for $d_v(T)$. If $v\mid p$ has ramification index
$e_v$ and residue degree $f_v$, then
$|\varpi_v|_v=p^{-1/e_v}$ and $n_v=e_vf_v/[F:\Q]$.
Consequently $n_v\log|\varpi_v|_v^{-1}=\log\#k(v)/[F:\Q]$.
Factoring the ideal into prime powers gives the norm identity. Finally choose any nonzero maximal minor $M$. Its ideal is contained in $\mathfrak d_a$. At each infinite place the product of the Euclidean row norms of that submatrix bounds $|M|_v$ by Hadamard's inequality and is at most $(\|T\|_{2,v}/\sqrt a)^a$ by the arithmetic--geometric mean inequality for their squares. By the product formula on $M$ and $\sum_{v\mid\infty}n_v=1$,
\[
 \frac{\log\mathrm N\mathfrak d_a(T)}{a[F:\Q]}
 \le\frac{\log\mathrm N((M))}{a[F:\Q]}
 =\frac1a\sum_{v\mid\infty}n_v\log|M|_v
 \le h_\infty(T)-\tfrac12\log a .
\]
\end{proof}

\begin{para}[A local example]
For the diagonal matrix with entries $1,p^j$ and $v\mid p$, $j\ge1$, the geometric values before and after reduction are $w\log 2$ and zero respectively. Yet $d_v=(j/2)\log p$ by \cref{prop:geomatrix}. Thus rank at the special fiber alone misses the order $j$. In the local ring of a smooth curve, the matrix $\operatorname{diag}(1,t^j)$ with uniformizer $t$ has the same single rank drop for all $j$, while its cokernel has length $j$.
\end{para}

\begin{para}[The same computation on a curve]
For a matrix of sections of $\mathcal L$ on $C$, of generic rank $a\ge1$, each maximal minor is a section of $\mathcal L^{\otimes a}$. Write $D_a$ for their common zero divisor, with coefficient at $x$ equal to the minimum order of these minors. In a local trivialization, diagonalize as above. If the orders are $e_i(x)$, the torsion in the cokernel of the local matrix is the direct sum of modules $\mathcal O_{C,x}/(\varpi_x^{e_i(x)})$. Its length is exactly $\sum_i e_i(x)$, the coefficient of $D_a$. Choosing one nonzero minor gives $\deg D_a/a\le\deg\mathcal L$. Thus in both settings the normalized local order counts the layers lost under successive restrictions. For example, at level $j\ge1$ the dimension of the $(j-1)$-st graded piece of the torsion module over the residue field is $\#\{i:e_i(x)\ge j\}$. Summing these dimensions gives its length. Reduction alone detects the first such dimension. In the several-position comparison we have a real loss satisfying the degree bound, with no assertion that it is the length of a module or that it is read off from one minor.
\end{para}

\subsection{A Hodge index theorem for the local losses}\label{hicommon}
For an arbitrary nonzero placed tensor $T$ over $K$, use the notation
\[
 F_v(T)=\|T\|_{v,\max}\quad(v\nmid\infty),\qquad
 h(T)=h_\infty(T)+\sum_{v\nmid\infty}n_v\log F_v(T).
\]
Here $F_v(T)$ is the largest $v$-adic absolute value of a
coefficient, and $h(T)$ is the logarithmic height of the list of
coefficients up to a common scalar. Indeed, outside finitely many
finite places every entry is integral and a fixed nonzero entry
is a unit, so $F_v(T)=1$ there. The product formula shows that
multiplication by a nonzero scalar preserves $h(T)$. Each norm
dominates the absolute value of any fixed nonzero entry, hence
$h(T)\ge0$. Both norms are multiplicative for tensor products
and $h(T\otimes R)=h(T)+h(R)$.

At each finite $v$ use the compact set of admissible local
functionals of parameter one over $K$, relative to the fixed $H$.
In this subsection $P$ denotes one of these functionals. Define
the \emph{normalized local difference} by
\[
 A_{v,P,T}(u)=uH(T)+\log F_v(T)-P(T[u]),\qquad u\ge0 .
\]
Divide the entries by one of maximal absolute value at $v$, obtaining
$U_v$. The scalar law gives $A_{v,P,T}(u)=uH(T)-P(U_v[u])$.
Thus $A(0)=0$ and, by admissibility and convexity, $A$ is concave,
nonnegative and nondecreasing. Indeed any negative secant would
eventually force negative values. Its initial right derivative is
$H(T)-J_P(\overline U_v)$ by \eqref{eq:qwslope}. Consequently
$0\le A'_+\le H(T)$, since the right derivative of a concave
function is nonincreasing and $J_P$ is nonnegative on nonzero
tensors. We write $A_{v,P,T}(\infty)=\lim_{u\to\infty} A_{v,P,T}(u)$,
allowing the value $+\infty$. For integral $T$ the difference
from the function $a_{\mathfrak p}$ of \cref{prop:geoorder} with
$\mathfrak p=P$ is the constant $\log F_v(T)$, which removes the
contribution common to all entries. In particular a nonzero scalar
has $A_{v,P,T}=0$ identically.

Fix $v$ and $0<u<\infty$. Write $m(T)=\min_P A_{v,P,T}(u)$
and let $\mathscr M(T)$ be the set of minimizers. By compactness
and continuity this set is nonempty and closed. Additivity for
each $P$ gives
\[
 m(T\otimes R)\ge m(T)+m(R),
 \qquad\text{with equality precisely if }\quad
 \mathscr M(T)\cap\mathscr M(R)\ne\varnothing .
\]
In case of equality a minimizer for the product must minimize
each summand. Conversely a common minimizer gives equality.
Thus additivity for all
pairs would be equivalent to a single minimizer working for all
tensors. In one direction take a minimizer for each finite product
and use compactness. The converse is immediate. The construction below requires no common minimizer.

For any finite $S$ of finite places the individual minima satisfy
\begin{equation}\label{hiadelic}
 \sum_{v\in S} n_v\min_P A_{v,P,T}(1)\le h(T).
\end{equation}
Indeed enlarge $S$ to include every finite place with $F_v(T)\ne1$.
Add the weighted logarithms of the finite norms to both sides of
\eqref{eq:qwclass} at $\lambda=1$ and discard any unwanted
nonnegative terms.

The minimum in \eqref{hiadelic} can be taken separately for
each $T$. A bilinear form on tensors needs a rule for pairing
two different tensors. We will integrate the product of the
derivatives of their local differences, using the same $P$ in
both factors. We therefore seek a common probability measure on
the functionals at each place.
The height bound for $(T[u])^{\otimes a}\otimes(R[w])^{\otimes b}$
constrains both losses at once. We use all positive integral
$u,w,a,b$ and then arbitrary finite lists. As for graphs on the
square of a curve, one form must pair every two members of the family.

The use of simultaneous local comparisons is also important
in \cite[Theorem~1.3]{Simultaneous}. There OpenAI constructs
a geometric tensor functional over $\overline\Q$ and, at each rational
prime, a probability measure on pairs consisting of a place
and a local functional, valid for all tensors and all positive
dilations. The calculation with the Smith factors of a matrix
in the introduction of that paper is closely related to
\cref{prop:geomatrix}. Here we give the argument over the
fixed field $K$ for the $H$ of \cref{lem:qwadelic}, starting
from \eqref{hiadelic}. We then pair the derivatives for two
tensors and realize the resulting mixed entries by vertical
intersections. The further comparison theorem of
\cite{Simultaneous} is not needed for this argument.

The numerical model for the intersection can already be seen at one
place. Start with a smooth irreducible fiber of multiplicity one
on a regular ruled surface over a discrete valuation ring.
Blow up a point of the fiber, then at each step a smooth point
on the last exceptional component away from its neighbor. Take the
centers rational over the same residue field. In local parameters
$\pi,z$ the two charts of the first blowup have coordinates
$\pi,z/\pi$ and $\pi/z,z$. Thus adjacent components meet transversely
and the fiber has multiplicity one on each. Continuing at smooth
points gives a chain $C_0,\ldots,C_N$. Here we take strict
transforms on the final surface, with $C_0$ the strict transform
of the original fiber. For a finite residue field $k$, normalize arithmetic intersections
by dividing by $\log\#k$.
Each adjacent intersection has weight one. The full fiber has
intersection zero with every component, since it is pulled back from
the base. Hence the diagonal entries are minus the numbers of
neighbors. Take $f(0)=g(0)=0$ and write $D_f=\sum_{j=1}^N f(j\eta)C_j$,
and likewise for $g$. To see the sign, put $f_j=f(j\eta)$,
$g_j=g(j\eta)$. The edge $C_{j-1},C_j$ contributes
$f_{j-1}g_j+f_jg_{j-1}$ off the diagonal and
$-f_{j-1}g_{j-1}-f_jg_j$ on the diagonal. The sum is
$-(f_j-f_{j-1})(g_j-g_{j-1})$. Thus
\begin{equation}\label{hichain}
 -\eta^{-1}D_f\cdot D_g
 =\sum_{j=1}^N\frac{(f(j\eta)-f((j-1)\eta))
                         (g(j\eta)-g((j-1)\eta))}{\eta}
 \longrightarrow\int_0^\infty f'(u)g'(u)\,du .
\end{equation}
Here $f,g$ are locally absolutely continuous with square-integrable
derivatives, $\eta\downarrow0$ and $N\eta\to\infty$. The sum pairs
the cell averages of the two derivatives, extended by zero outside
the mesh. These averages contract the $L^2$ norm by Cauchy--Schwarz.
They converge in $L^2$ first for continuous compactly supported
functions by uniform continuity and then for all $L^2$ functions
by density. For $f(u)=\min(u,a)$ and $g(u)=\min(u,b)$ this pairing
is $\min(a,b)$. Over a curve the identical calculation uses degree
in place of log norm. In either case successive differences compute
the intersection after removal of the complete fiber.

\begin{thm}[Simultaneous Hodge index form]\label{hilaw}
Fix $H$ of \cref{lem:qwadelic}. At each finite place there is a probability
measure $\rho_v$ on the compact space of admissible functionals of
parameter one, independent of the tensor and of its positions, such that
for every nonzero placed tensor $T$ over $K$
\begin{equation}\label{eq:commonbound}
 A_{v,P,T}(u)=uH(T)+\log F_v(T)-P(T[u]),\qquad
 \sum_{v\nmid\infty} n_v\int A_{v,P,T}(\infty)\dd\rho_v(P)\le h(T).
\end{equation}
The map
\begin{equation}\label{hivec}
 T\longmapsto \mathbf d(T)
   =\big(\partial_u A_{v,P,T}(u)\big)_v
 \ \in\ \bigoplus_{v\nmid\infty}
 L^2\big(n_v\dd\rho_v(P)\dd u\big)
\end{equation}
is additive for tensor products and invariant under nonzero scalars.
Its squared norm is at most $H(T)h(T)$. The Hilbert direct sum
in \eqref{hivec} consists of families of functions of\/ $(P,u)$,
one for each finite $v$, with summable squared $L^2$ norms.
The variable $u$ ranges over $[0,\infty)$ with Lebesgue measure.
All inner products use the same family of measures $\rho_v$.

To state the index assertion, let $\mathscr V$ be the real vector
space generated by symbols $[T]$ for nonzero placed tensors over
$K$, subject to
\[
   [T\otimes R]=[T]+[R],\qquad [cT]=[T]\quad(c\in K^\times).
\]
The \emph{tensor class} $E_T$ is the image of\/ $[T]$ in this
space. Extend the rule $E_T\mapsto\mathbf d(T)$ linearly to
$\mathscr V$. Define the intersection form by
\[
 \begin{aligned}
 E_T\cdot E_R
   &=-\ip{\mathbf d(T)}{\mathbf d(R)}\\
   &=-\sum_{v\nmid\infty}n_v\int
       \left(\int_0^\infty
          \partial_u A_{v,P,T}(u)\,\partial_u A_{v,P,R}(u)\dd u
       \right)\dd\rho_v(P).
 \end{aligned}
\]
Adjoin a plane with basis $U,V$ orthogonal to $\mathscr V$, with
$U^2=V^2=0$ and $U\cdot V=1$. The resulting form has positive
index one. On $(U+V)^\perp$ it is negative definite modulo its
radical, the subspace pairing to zero with every vector.
\end{thm}

\begin{proof}
For each triple consisting of a finite set $S$ of finite places, a
nonzero tensor $T$ and a positive integer $u$, impose
\[
      \sum_{v\in S}n_v\int A_{v,P,T}(u)\dd\rho_v(P)\le h(T).
\]
At each place give the Borel probability measures the weak star
topology, that is, convergence of integrals of continuous functions.
This is a compact convex set. Indeed the measures correspond to
positive linear functionals of norm one on the continuous functions
of the compact space of admissible $P$. Positivity and value one
on the constant function one are weak star closed conditions in
the compact dual unit ball. The product over all finite places is
therefore compact. The displayed inequalities are closed linear
conditions on this product, since their integrands at finite $u$
are continuous functions of $P$ for pointwise convergence.
The compact space of functionals is metrizable. Indeed $K$ is
countable, so the nonzero tensors with rational positions give
countably many evaluation coordinates. They separate functionals
by the bound on changes of index positions. Here we may number
each finite index set consecutively, since permutations of bases
and their inverses are integral. The resulting continuous injection into a
countable product of compact intervals is a homeomorphism onto
its image. For fixed $T$, the nonnegative integrand is continuous
in $P$ at each finite $u$ and Lipschitz in $u$ uniformly in $P$,
by the same bound and the definition of $A$. It is therefore jointly continuous.

Suppose a finite list of $l$ constraints is incompatible. The compact
convex set of their left sides minus their right sides in $\R^l$ misses
the closed negative orthant. Strict separation gives nonnegative weights
with strictly positive weighted sum on the whole compact set. Indeed a
negative weight would give an infinite supremum on the orthant. By the
strict gap and compactness, we may approximate by nonnegative rational
weights and clear denominators to obtain integers $m_i\ge0$.
Enlarge all sets in this list to their union $S$, which can only increase
the left sides. Form the single placed tensor
\[
                  R=\bigotimes_{i=1}^l (T_i[u_i])^{\otimes m_i}.
\]
The scalings have already been made on the individual factors. The
product norms multiply, including the Euclidean norms, so that
$h(R)=\sum_i m_i h(T_i)$. For any one $P$ at $v$ we have
$A_{v,P,R}(1)=\sum_i m_i A_{v,P,T_i}(u_i)$ by additivity.
At each $v\in S$ choose a maximizer of $P(R)$ and take its point mass. For the other places use any point masses.
The inequality \eqref{hiadelic} for $R$ at $\lambda=1$, discarding the
nonnegative terms outside $S$, contradicts strict separation.
Indeed for these point masses the weighted sum of the differences,
after enlargement to $S$, is
\[
 \sum_{v\in S} n_v\min_P A_{v,P,R}(1)-h(R)\le0 .
\]
Thus every finite list is compatible. The finite intersection
property on the compact product gives all the constraints at once.

For a fixed $P$, $A(u)$ is nonnegative, concave and nondecreasing by the preceding calculation, with $A(0)=0$ and initial slope
$H(T)-J_P(\overline{U_v})\le H(T)$. Increasing the integer $u$ and
then $S$ proves \eqref{eq:commonbound} by monotone convergence. For each $v$ the bound \eqref{eq:commonbound} implies
$A(\infty)<\infty$ for almost every $P$ with respect to $\rho_v$.
The function $A$ is Lipschitz on every finite interval.
Integrate $0\le (A')^2\le H(T) A'$ there and increase the
endpoint to obtain
\[
 \int_0^\infty(A')^2\dd u
 \le H(T)\int_0^\infty A'\dd u=H(T)A(\infty)
\]
whenever $A(\infty)$ is finite. The exceptional null set of $P$ may depend
on $T$. For a finite list take their union. The right derivative
is measurable as the limit of continuous difference quotients of
steps $1/n$. Integrating the squared derivative bound and applying
\eqref{eq:commonbound} gives $\|\mathbf d(T)\|^2\le H(T)h(T)$, as required.
The equalities for products and scalars hold already for $A(u)$ at
every $u$, by additivity and the scalar rules for $H$ and $P$.
They pass to the derivatives and show that the map on $\mathscr V$
is well defined. The formula for $E_T\cdot E_R$ converges
absolutely by Cauchy--Schwarz. In particular the Gram matrix
$\big(\ip{\mathbf d(T_i)}{\mathbf d(T_j)}\big)_{i,j}$ is positive
semidefinite and its negative is the average of the limiting
intersection forms in \eqref{hichain} with the indicated weights.

For the index assertion write $Z=aU+bV+\sum_i t_i E_{T_i}$.
By definition
\[
 Z^2=2ab-\Big\|\sum_i t_i\mathbf d(T_i)\Big\|^2,\qquad
 Z\cdot(U+V)=a+b .
\]
On $(U+V)^\perp$ we have $b=-a$, so the square is
$-2a^2-\|\sum_i t_i\mathbf d(T_i)\|^2$. It is zero precisely for
$a=b=0$ and $\sum_i t_i\mathbf d(T_i)=0$. These vectors pair to
zero with the full space, hence form the radical. Modulo the
radical $U+V$ has square two and its orthogonal complement is
negative definite. Thus the largest dimension of a positive
definite subspace is one.
\end{proof}

In this construction $E_T$ is initially an abstract class.
After quotienting by the radical one can identify it with the
vector $(0,0,\mathbf d(T))$ in the sum of the plane and the
span of the derivative vectors, with the negative scalar product
on the latter. In particular two tensors represent the same class
modulo the radical precisely when their derivative vectors agree.
The corollary below explains in what sense these classes are
vertical on arithmetic surfaces.

We make no uniqueness assertion for the measures in \eqref{eq:commonbound}.
There is an exact test for replacing a measure $\rho_v$ by the
mean functional $\overline P(T)=\int P(T)\dd\rho_v(P)$ on
nonzero tensors. This mean satisfies the direct sum rule if and
only if $\rho_v$ is a point mass. Indeed, if $\rho_v$ is not a
point mass then some rationally placed $T$ satisfies
$\operatorname{Var}_{\rho_v}(P(T))>0$. Otherwise
the countably many separating coordinates above would all be fixed
on a common set of full measure. The width $w$ of the positions
of this $T$ is positive since at coincidence the value is fixed.
Take the direct sum with the unit on those positions. Strict
convexity of $x\mapsto w\log(1+e^{x/w})$ gives
\[
   \overline P(T\oplus 1)
     =\int w\log(1+e^{P(T)/w})\dd\rho_v(P)
     > w\log(1+e^{\overline P(T)/w}).
\]
For a point mass the rule holds by definition. The proof of
\cref{hilaw} averages the integrals of products of derivatives and does
not use the measures to select the prescribed $J$.

\subsection*{Realizing the hyperbolic plane and all the mixed entries}
We can remove the formal nature of the two added directions at every
finite stage. The following observation is useful because an average of
intersection matrices need not come with a specified common surface.

\begin{cor}\label{hisurface}
For any finite list of nonzero tensors $T_1,\ldots,T_l$ over $K$ the matrix
\[
 \begin{pmatrix}0&1\\1&0\end{pmatrix}
 \ \oplus\
 \left(-\ip{\mathbf d(T_i)}{\mathbf d(T_j)}\right)_{1\le i,j\le l}
\]
is an entrywise limit of intersection matrices of real arithmetic
divisors on regular models of\/ $\mathbb P^1_K$ over $\mathcal O_K$.
At each stage the first two classes are common to all tensors.
The classes corresponding to the $E_{T_i}$ are vertical, that is,
represented by divisors supported on finite fibers. They have zero
Green functions, so their products have no archimedean contribution. Once the places,
mesh, finite quadrature and blowup centers are chosen, the normalized local
differences give their coefficients on the exceptional components
without factoring the matrix. For the first two classes we also
fix a full fiber and a metric as below.
\end{cor}

\begin{proof}
Use unnormalized arithmetic intersections, so a transverse intersection
at a closed point $x$ has weight $\log\#k(x)$. First keep finitely many
places. The discarded mixed integrals tend to zero by Cauchy--Schwarz
and \eqref{hivec}. At each of these places approximate the integrals of
derivative products by the sums of cell increments in \eqref{hichain}
on a finite mesh starting at zero. Convergence holds for almost every
$P$ simultaneously for our finite list. The absolute value of each
approximate mixed integral is bounded by half the sum of the two
squared $L^2$ norms of the derivatives, since averaging on each
interval decreases the $L^2$ norm. Thus
dominated convergence applies to the integral over $P$.

For a fixed mesh the entire list of cell products is a continuous
finite-dimensional function of $P$ on a compact space. Its average is
a convex combination of finitely many of its values. Indeed it belongs
to the closed convex hull by separation, and the convex hull of a
compact subset of finite-dimensional space is compact by
Carath\'eodory's theorem. Write the resulting choices at $v$ as
$P_{v,b}$ with masses $\omega_{v,b}$. The choices are simultaneous for
every pair $i,j$.

Start on $\mathbb P^1_{\mathcal O_K}$. For each $b$ choose a distinct
closed point $x_{v,b}$ on the original fiber at $v$. There are infinitely
many closed points, since the affine line over a finite field has
infinitely many monic irreducibles by the usual product-plus-one argument.
The residue degree $d_{v,b}=[k(x_{v,b}):k(v)]$ is allowed to vary.
Blow up at each of these points and continue along its own chain of
exceptional components. At every subsequent step use a smooth point
rational over $k(x_{v,b})$ on the last component away from its neighbor.
The branches are disjoint off the original component, and their first
intersection points with it are distinct. All neighbors in a branch
meet with weight $d_{v,b}\log\#k(v)$. The self-intersections follow
again from the full fiber. For a branch of length $N$ and step $\eta$
write its exceptional components as $C_{v,b,j}$, $1\le j\le N$. Put
\[
 D_i=\sum_{v,b}
 \left(\frac{n_v\omega_{v,b}}{\eta\,d_{v,b}\log\#k(v)}\right)^{1/2}
 \sum_{j=1}^N A_{v,P_{v,b},T_i}(j\eta)\,C_{v,b,j}.
\]
The original component has coefficient zero, exactly the common value
of the normalized local differences at zero. By \eqref{hichain} the product $D_i\cdot D_j$
is the negative of the approximating inner product, including all
weights. In fact the square of the prefactor on this branch
multiplied by $d_{v,b}\log\#k(v)$ is $n_v\omega_{v,b}/\eta$,
the coefficient of the product of increments in the finite sum.
Distinct branches are disjoint, so there are no cross terms.

Let $\overline H$ be the pullback of $\mathcal O(1)$ with a fixed smooth
conjugation-invariant metric at infinity. Its degree on each exceptional
component is zero, since that component maps to a point. Choose a finite place $v_0$ and take as $V$ the full fiber over
$v_0$, with zero Green function, divided by $\log\#k(v_0)$. Then $V^2=0$,
$\overline H\cdot V=1$ by degree one on the generic fiber, and
$V\cdot D_i=0$. The class
$U=\overline H-\tfrac12(\overline H^2)V$
satisfies $U^2=0$, $U\cdot V=1$, $U\cdot D_i=0$.
This proves the assertion by increasing the set of places, refining the
mesh and increasing its endpoint.
\end{proof}

The construction over the base curve of a function field is identical
with the degree of a closed point in place of its log norm. In both cases
the hyperbolic plane is present on each surface, and the negative part
comes from its exceptional curves. We have obtained a common surface
at each finite approximation. We have not attached a distinguished
algebraic correspondence to a tensor on a fixed square. In particular,
choosing new representatives for the probability measures for a larger
list leaves the limiting mixed entries unchanged but can change the
model used to calculate them.

\geomstep{geom:polar}{Subtracting the two fiber components of a tensor}
Recall that $E_T$ is the class of the symbol $[T]$ in
$\mathscr V$ of \cref{hilaw}. Thus $E_T\cdot U=E_T\cdot V=0$
and $E_T\cdot E_R=-\ip{\mathbf d(T)}{\mathbf d(R)}$.
For any finite list $T_i$, the divisors $D_i$ of \cref{hisurface}
realize these pairings in the limit. There is no choice of a
particular divisor implicit in the symbol $E_T$.
To give a class whose two degrees record the factors in the
height bound, define
\[
          M_T=H(T)U+\tfrac12 h(T)V+E_T .
\]
The equalities $M_T\cdot V=H(T)$ and $M_T\cdot U=h(T)/2$ give
\[
   M_T-(M_T\cdot V)U-(M_T\cdot U)V=E_T .
\]
This is exactly the projection which removed the two degrees of
$\Gamma_j$. The factor $1/2$ makes the square of the removed part
equal to $H(T)h(T)$. Thus the two inequalities in
\[
          0\le M_T^2=H(T)h(T)-\|\mathbf d(T)\|^2
                       \le H(T)h(T)
\]
have different origins. The first uses the height bound in
\cref{hilaw}. The second is the index inequality on the complement
of $U,V$. For two tensors the same calculation gives
\[
\begin{aligned}
 M_T\cdot M_R
 &=\tfrac12\big(H(T)h(R)+H(R)h(T)\big)
                      -\ip{\mathbf d(T)}{\mathbf d(R)}\\
 &\ge\tfrac12\big(\sqrt{H(T)h(R)}-\sqrt{H(R)h(T)}\big)^2 .
\end{aligned}
\]
Indeed Cauchy--Schwarz bounds the last scalar product by
$\sqrt{H(T)h(T)H(R)h(R)}$. The factors are nonnegative by the
geometric rule and \eqref{hiadelic}. No division by a possibly zero
norm occurs. The two degrees here were chosen to express the height
estimate. For a graph they were given by its two projections.
In particular this numerical calculation implies no effectivity
of $M_T$. To relate the two intersection forms we shall use
the local formula for diagonal matrices.

\subsection{The two primes above a split prime}\label{sec:splitclasses}

Can we obtain the classes in the prime formula for Weil's pairing
from the tensor classes just considered? The distinction between a
matrix and a linear combination of matrix classes matters here.
For any two individual tensors the functions in \eqref{hivec} are
nonnegative. Their scalar product is therefore nonnegative as
well. In Weil's pairing replacing $g$ by $-g$ reverses the sign
of every mixed value.
We shall use linear combinations, and keep track of the involution.

Take the auxiliary split prime $q$ with a principal factor, whose
existence is proved in \cref{app:principal}. For $\zeta$ we may
use any auxiliary quadratic field $K$. Write $p=q$ to agree with
the notation for the surface in \cref{prop:rvmodel}. Thus
\[
        p\mathcal O_K=(\alpha)(\sigma\alpha),
\]
where $\sigma$ is the nonidentity automorphism of $K$. In this
subsection $\sigma$ acts on matrix entries. It fixes the complex
coefficients of linear combinations of classes. Complex conjugation
of these coefficients will be denoted by a bar. This convention
also applies when $K$ is imaginary quadratic.

Place the two indices of
\[
             T=\operatorname{diag}(1,\alpha),\qquad
       \sigma T=\operatorname{diag}(1,\sigma\alpha)
\]
at $O=(0,0)$ and $(1,0)$. Recall that $T[r]$ has the same
entries with the two indices now a distance $r$ apart.
Take the span of the classes $E_{T[r]}$ and $E_{(\sigma T)[r]}$
for positive rational $r$. As in \cref{hilaw}, divide by the
kernel of the intersection form and complete for the norm
given by negative intersection. We extend the form by complex
bilinearity, so the squared norm of $E$ is $-E\cdot\overline E$.

\begin{prop}[Two matrices for the two branches]\label{prop:splitclasses}
The completed space just defined is isometric to the sum of the
two completed exceptional spaces over $p$ at $0$ and $\infty$
in \cref{prop:rvmodel}. Under this isometry $\sigma$ acts by
inversion $\iota^*$. For every integer $n\ge1$ the operation
\[
          E_{T[r]}\longmapsto n^{-1/2}E_{T[nr]}
\]
and the same operation on the conjugate matrices give normalized
pullback $n^{-1/2}\pi_n^*$.
\end{prop}

\begin{proof}
At $v=(\alpha)$ we have $|\alpha|_v=p^{-1}$ and $n_v=1/2$.
At every other finite place $\alpha$ is a unit. By the direct
sum computation of \cref{prop:geomatrix}, for every admissible
$P$ at $v$,
\[
      A_{v,P,T}(u)=u\log\frac{2}{1+p^{-1/u}}=:A(u)
                       \qquad(u>0).
\]
Indeed the width of the dilated positions is $u$, and the two
entries contribute $1$ and $p^{-1/u}$ to the sum in the local
value. Set $A(0)=0$. The difference vanishes at every other
finite place. For $\sigma T$ the same function occurs at
$(\sigma\alpha)$ alone. At distance $r$ the two values for $T[r]$
and $(\sigma T)[r]$ at their respective places are $A(ru)$.

Consequently the two components of the derivative vector are
independent of $P$. In the order $(\alpha),(\sigma\alpha)$
send a derivative vector $(y,z)$ to
\[
         2^{-1/2}\big(\mathscr E^0 y+\mathscr E^\infty z\big).
\]
The weights $n_v=1/2$ and \eqref{eq:rvdir} make this an isometry
after division by the kernel. Interchanging the two primes now
gives $\iota^*$. On the first component the derivative for
$T[r]$ is $rA'(ru)$, and
\[
       n^{-1/2}nrA'(nru)=U_{\log n}\big(rA'(r\,\cdot\,)\big)(u).
\]
This proves the pullback assertion on both components, including
its compatibility with all linear relations. For these matrices
the displayed local formula and the two weights define the
intersection directly. Neither the existence of the measures
in \cref{hilaw} nor their invariance under $\sigma$ is needed.

It remains to show that we obtain the whole of each branch.
It suffices to treat the first. Under $\mathcal J^{-1}$ the
function $A'$ corresponds to
\[
                 g(x)=e^{-x/2}A'(e^{-x}).
\]
The derivative for $T[r]$ divided by $\sqrt r$ corresponds to
$g(x-\log r)$. We verify that these translates span a dense
subspace of $L^2(\R)$. Write $t=(\log p)/u$. Differentiating gives
\[
 A'(u)=\log\frac{2}{1+e^{-t}}-\frac{t}{1+e^t}
       =\int_0^t\frac{s e^s}{(1+e^s)^2}\,ds .
\]
For the last equality differentiate in $t$ and use the value
at zero. Thus $A'$ tends to $\log2$ at $u=0$ and is
$O_p(u^{-2})$ at infinity. It follows that $g$ is nonzero,
is $O(e^{-x/2})$ as $x\to+\infty$ and is $O_p(e^{3x/2})$
as $x\to-\infty$. In particular $\widehat g$ is holomorphic
for $|\Im(z)|<1/2$ by uniform absolute convergence on smaller strips.
Since $\widehat g(0)>0$, its real zeros are isolated.

Suppose $h\in L^2(\R)$ is orthogonal to the indicated translates.
By density of $\log\Q_{>0}$ in $\R$ and continuity of translation
in $L^2$, it is orthogonal to every translate. The continuity
follows by approximation by continuous functions of compact
support. By Plancherel,
\[
      \int_\R \widehat h(y)\overline{\widehat g(y)}
                                      e^{-ity}\,dy=0
                         \qquad(t\in\R).
\]
The product is integrable by Cauchy--Schwarz, so uniqueness
of the Fourier transform gives
$\widehat h\,\overline{\widehat g}=0$ almost everywhere.
As $\widehat g$ has only isolated real zeros, $h=0$.
This proves the density assertion and completes the proof.
\end{proof}

\begin{cor}[An explicit basis on each finite surface]\label{cor:splitfinite}
Fix $N\ge1$. For every sufficiently large integer $m$, take the
$N$ distances
\[
                  \frac1m,\frac1{2m},\ldots,\frac1{Nm}.
\]
The orthogonal projections of the classes of\/ $T$ at these
distances form a basis of the first exceptional branch on
$S_N$. The conjugate matrices give a basis of the second.
\end{cor}

\begin{proof}
Projection in the basis \eqref{eq:cellbasis} takes integrals of
the derivative over $[j,j+1)$ for $0\le j<N$. For column $i$,
$1\le i\le N$, put $k=im$ and multiply the class of $T[1/k]$
by $\sqrt2\,k$. Its derivative on the first branch is now
$A'(u/k)$. For $1\le h\le N$ replace the $h$-th coordinate by
the average of the first $h$ original coordinates. This is an
invertible triangular change. The new entry is
\[
        \frac1h\int_0^h A'(u/k)\,du
          =\frac{k}{h}A(h/k)
          =\log2-\log(1+x_h^i),\qquad x_h=p^{-m/h}.
\]
Keep the last column and put it first. Follow it by the
differences of consecutive original columns, column $i$ minus
column $i+1$ for $1\le i<N$. This too is invertible.
As $m\to\infty$ the first entry in row $h$ is $\log2+o(1)$
and its remaining entries are $-x_h^i(1+o(1))$, $1\le i<N$.

In the determinant expansion each term is a nonzero constant
times $p^{-m\sum_h e_h/h}(1+o(1))$, where the $e_h$ permute
$0,\ldots,N-1$. The sum is uniquely smallest for $e_h=h-1$.
Indeed, if $h<l$ and $e_h>e_l$, interchanging the two exponents
decreases the sum by $(e_h-e_l)(1/h-1/l)$. Thus a single term
dominates and the determinant is nonzero for all sufficiently
large $m$. The second branch has the same matrix.

\end{proof}

\begin{cor}[Keeping the positions fixed]\label{cor:splitpowers}
One obtains the same completed space by keeping the two indices
a distance one apart and taking the matrices
$\operatorname{diag}(1,\alpha^k)$ and their conjugates for
$k=1,2,\ldots$. For the projected bases on $S_N$ one can take
$k=m,2m,\ldots,Nm$ as in \cref{cor:splitfinite}.
\end{cor}

\begin{proof}
The local difference for $\operatorname{diag}(1,\alpha^k)$ is
$u\log(2/(1+p^{-k/u}))=kA(u/k)$. Thus its class modulo the
kernel is $kE_{T[1/k]}$, proving the assertion on $S_N$.
For the completion there is a further point. The unit intervals
used on all the $S_N$ together only give functions constant on
each such interval. We have to prove density on the full branch.

Suppose $h\in L^2(0,\infty)$ is orthogonal to $A'(u/k)$ for
every positive integer $k$. Write $c=\log p$ and set
\[
 B(w)=\log2-\log(1+e^{-w})-\frac{w}{1+e^w},
 \qquad
 F(z)=\int_0^\infty \overline{h(u)}\,B(cz/u)\,du .
\]
Use the power series for $\log(1+e^{-w})$ in $\Re(w)>0$.
Then $F(k)=0$ by the formula for $A'$.
We claim that $F$ is holomorphic for $\Re(z)>0$ and
$F(z)=O_{p,h}((1+|z|)^{3/2})$ for $\Re(z)\ge1/2$.
Indeed $B$ extends across zero with $B(0)=B'(0)=0$, so
$|B(w)|\ll |w|^2$ for $|w|\le1/2$. In the right half-plane,
writing $x=\Re(w)$, we have
\[
  |\log(1+e^{-w})|\le-\log(1-e^{-x})\le 1/x,
       \qquad \left|\frac{w}{1+e^w}\right|\le |w|/x .
\]
Both bounds follow by comparison with the geometric series
$\sum_{j\ge1}e^{-jx}\le1/x$. On $0<u\le2c|z|$ these give
$|B(cz/u)|\ll1+|z|/\Re(z)$. On $u>2c|z|$ the bound is
$O_p(|z|^2/u^2)$. Squaring and integrating gives the claimed
growth by Cauchy--Schwarz. On compact subsets the two estimates
give a common square-integrable majorant, bounded near zero and
$O(u^{-2})$ at infinity. This also justifies holomorphy by
integration around triangles.

The function $F(z)/(1+z)^2$ is bounded for $\Re(z)>1/2$.
Put $z=1/(1-w)$ to obtain a bounded holomorphic function
on the unit disk with zeros $1-1/k$ for all $k\ge1$.
If it is nonzero, divide out its finite order at zero to obtain
a bounded function $G$ with $G(0)\ne0$. Divide $G$ in turn by
the factors $(w-a)/(1-aw)$ for $a=1-1/k$, $2\le k\le M$.
The quotient is holomorphic and bounded by $\|G\|_\infty$,
by the maximum principle on circles tending to the unit circle,
since each of these finitely many factors has modulus one there.
Evaluation at zero yields
\[
        |G(0)|\le\|G\|_\infty\prod_{k=2}^M(1-1/k)
                        =\|G\|_\infty/M ,
\]
a contradiction. Hence $F$ vanishes identically and $h$ is
orthogonal to $A'(u/t)$ for every real $t>0$. By
\cref{prop:splitclasses} this forces $h=0$. The calculation
at the other prime is identical.
\end{proof}

In particular for $N\ge2$ we can express both $Z_N(a)$ and
$Z_N(b)$ of \eqref{eq:cellpolar} in these projected bases.
The projection here includes $[0,1)$, whose coefficient is zero
in both classes. It commutes with interchange of the branches.
Hence \eqref{eq:cellpolar} gives the exact Weil pairing in these
coordinates on $S_N$. This assertion concerns the projected
classes. Projection need not preserve the intersection of the
original matrix classes.

For smooth compactly supported tests let $E(f)$ correspond to
$Z(f)$ by \cref{prop:splitclasses}.
Approximate $\mathcal JA_f$ and $\mathcal JB_f$ by finite linear
combinations of the derivatives above. The isometry shows that
the limit of the corresponding classes is independent of the
approximations. By \cref{thm:branch},
\[
          \mathcal W_\xi(f,g)=-E(f)\cdot\sigma\overline{E(g)} .
\]
Translation of the test function still requires the two factors
in \eqref{eq:rvcov}.

This describes which form the matrices give. Writing
$E^\pm=(E(f)\pm\sigma E(f))/2$, we have
\[
       \mathcal W_\xi(f,f)=\|E^+\|^2-\|E^-\|^2 .
\]
Indeed $\sigma$ is an isometric involution. Its eigenspaces
are orthogonal since a mixed scalar product equals its own
negative upon applying $\sigma$. The index theorem gives a norm
on each space. To prove positivity we must compare these two
norms for the particular classes $E(f)$.

In \cref{cor:splitfinite} we projected the matrix classes onto
the exceptional curves of a fixed surface. What happens if
we reverse the order and project the class of a test function
onto the span of finitely many of the original matrix classes?

\begin{prop}[Projection onto finitely many matrix classes]\label{prop:splitprojection}
Fix distinct positive rational numbers $r_1,\ldots,r_d$,
$d\ge1$. Let $P$ be the orthogonal projection, for negative
intersection, onto the complex span of
\[
             E_{T[r_j]},\quad E_{(\sigma T)[r_j]}
                       \qquad (1\le j\le d).
\]
For every nonempty open interval $I\subset\R$ the map
$f\mapsto PE(f)$ takes $C_c^\infty(I)$ onto this span.
In particular one can have $PE^+=0$ and
$PE^-\ne0$ even when $\mathcal W_\xi(f,f)>0$.
\end{prop}

\begin{proof}
Use the coordinates of \cref{prop:splitclasses}, applying
$\mathcal J^{-1}$ on each branch. Then $E(f)$ has coordinates
$(e^xf,C(e^{-x}f))$. The class of $T[r]$ has first coordinate
$g_r/\sqrt2$ and second coordinate zero, where, with $c=\log p$
and $B$ as in the proof of \cref{cor:splitpowers},
\[
 g_r(x)=r e^{-x/2}B(ce^x/r)=\sqrt r\,g(x-\log r).
\]
The conjugate class has the coordinates interchanged.

Let a vector in the range of $P$, with coordinates
$G_0=\sum_j a_jg_{r_j}$ and $G_\infty=\sum_j b_jg_{r_j}$,
be orthogonal to every $E(f)$ with $f\in C_c^\infty(I)$.
We claim that
\[
                    e^{2x}G_0+C^*G_\infty=0
                          \quad\text{on }\R .
\]
Indeed $g_r$ is holomorphic on $|\Im(x)|<\pi/2$, since
$ce^x/r$ has positive real part there. On each closed
smaller strip it is $O_r(e^{3\Re(x)/2})$ at the left end
and $O_r(e^{-\Re(x)/2})$ at the right end, with constants
depending also on the strip. These bounds follow from
$B(w)=O(w^2)$ near zero and $B(w)\to\log2$ at infinity
in closed sectors of $|\arg w|<\pi/2$. Moving the line
of integration to $\Im(x)=\pm\delta$ according to the sign
of $y$ gives $\widehat g_r(y)=O_{r,\delta}(e^{-\delta|y|})$
for $0<\delta<\pi/2$. Thus $G_\infty$ is in the domain of
$C^*$, whose multiplier $\overline{m(y)}$ has only logarithmic
growth by \eqref{eq:rvsymbol}. Fourier inversion shows that
$C^*G_\infty$ is holomorphic on the same strip. Orthogonality
gives $e^xG_0+e^{-x}C^*G_\infty=0$ on $I$, proving the
claim by analytic continuation.

In particular $e^{2x}G_0\in L^2(\R)$. Since
$B(t)=\log2+O((1+t)e^{-t})$ as $t\to+\infty$, we must
have $\sum_j a_jr_j=0$. Thus $G_0$ decreases faster than
every exponential as $x\to+\infty$.

Put $s=1/2+iy$. Substitution of $t=ce^x/r$ gives
\[
 \widehat g_r(y)=r^s M(s),\qquad
 M(s)=c^{1-s}\int_0^\infty t^{s-2}B(t)\,dt
     =\frac{c^{1-s}}{1-s}\int_0^\infty
                     t^s\frac{e^t}{(1+e^t)^2}\,dt .
\]
The integration by parts uses $B'(t)=t e^t/(1+e^t)^2$
and is valid for $-1<\Re(s)<1$. The last integral extends
holomorphically to $\Re(s)>-1$. By the decay just proved,
the transform of $G_0$ itself is holomorphic there, so it
equals $M(s)\sum_j a_jr_j^s$ by continuation.
Multiplication by $e^{2x}$ replaces $s$ by $s+2$. Since
$\overline{m(y)}=(\xi'/\xi)(s+1)$ for real $y$, taking
Fourier transforms in the claim gives
\[
 M(s+2)\sum_j a_jr_j^{s+2}
       +\frac{\xi'}{\xi}(s+1)M(s)\sum_j b_jr_j^s=0
\]
first on $\Re(s)=1/2$ and then meromorphically on $\Re(s)>0$.

As $s\to+\infty$ through real values,
\[
 \frac{M(s+2)}{M(s)}\sim\frac{s^2}{c^2},\qquad
       \frac{\xi'}{\xi}(s+1)=\tfrac12\log s+O_\xi(1).
\]
For the first estimate the last integral in $M(s)$ equals
$\Gamma(s+1)(1+O(2^{-s}))$, since replacing
$e^{-t}(1+e^{-t})^{-2}$ by $e^{-t}$ costs at most $2e^{-2t}$
before multiplication by $t^s$. The second follows from
Stirling's formula and the absolutely convergent Euler product.
If some coefficient is nonzero, take the largest $r_j$ with
$(a_j,b_j)\ne(0,0)$. Divide the identity by $M(s)r_j^s$.
All smaller bases give exponentially small terms. Dividing
further by $s^2$ gives $a_jr_j^2/c^2=0$ in the limit.
With $a_j=0$, division instead by $\log s$ gives $b_j/2=0$,
a contradiction. The orthogonal complement of the image in
the indicated finite-dimensional span is therefore zero.

Finally choose a subinterval of $I$ short enough for
\cref{lem:shortblock}. Prescribe the projection there to be
$E_{T[r_1]}-E_{(\sigma T)[r_1]}$. This vector is nonzero and
changes sign under $\sigma$. Since $P$ commutes with $\sigma$,
the required assertions follow. In \eqref{eq:cellpolar} the
first coordinate already belonged to the space onto which we
projected. It is this property that preserved the mixed
intersection on the finite surface.
\end{proof}

In the arithmetic argument below
the tensors encode the restrictions on the coefficient rows.
They serve a different purpose from the diagonal matrices used
to represent the pairing here.

\section{The two values to be compared}\label{sec:esdata}

Fix $H$ and $J$ as in \cref{lem:qwadelic}. A tensor over $K$
will record a list of inputs. At the prime $(\alpha)$ we shall
make two additions to the list, first the residues of the
inputs and then the exact outputs. The first addition has a
simple upper bound in terms of widths. The question is whether
the second can increase the value beyond that bound when we
also allow for the change of field. This question leads to the
quantity $e(T)$ below. The rest of the section specifies the
conditions at other primes under which we can bound $e(T)$.

\subsection{Inputs, outputs and the bound for copying residues}

\begin{para}[Assignments and functions on them]\label{guide:assignment}
Let $E$ be a finite nonempty set. An \emph{assignment} is an
element $e\in E$. In the constructions below it specifies one
simultaneous choice of all the variables used to form a term of
the tensor. When choices satisfy constraints, only the allowed
tuples belong to $E$. A function $f:E\to I$ specifies a value
$f(e)$ for every such choice. We use its values as basis indices.
Even if $I$ is infinite, only the finite set $f(E)$ is needed.

In the notation of \cref{bg:examples}(3) and
\cref{prop:esfunctor}, choose a list of functions $f_a$ and a
point $z_a$ for each. Write $\mathbf e_i$ for the basis vector
with index $i$. The tensor recording these functions is
\[
 T=\sum_{e\in E} T_e,\qquad
 T_e=\mathbf e_e\otimes\bigotimes_a\mathbf e_{f_a(e)} .
\]
The first index is the entire assignment $e$ at $O=(0,0)$.
The index of the factor $\mathbf e_{f_a(e)}$ is at $z_a$.
Thus the coefficient at $(e,i_1,\ldots,i_b)$ for a list of
length $b$ is one if $i_a=f_a(e)$ for every $a$, and zero
otherwise. The index at $O$ keeps distinct assignments separate
even if all the $f_a$ take the same values on them.

\phantomsection\label{guide:held}We say that $T$ \emph{holds} $f$ at $z$ if the tuple of indices
at $z$ determines $f(e)$. Equivalently, writing $I_z(e)$ for
that tuple, there is a function $\varphi_z$ with
$f(e)=\varphi_z(I_z(e))$. We may then record $f$ explicitly in
an extra index at $z$ by the local map
$\mathbf e_i\mapsto\mathbf e_i\otimes\mathbf e_{\varphi_z(i)}$,
extending $\varphi_z$ arbitrarily on unused tuples. The map
$\mathbf e_i\otimes\mathbf e_j\mapsto\mathbf e_i$ forgetting
the new index recovers the original tensor, so this
operation preserves the geometric value. A function is held on
a finite set if it is held at each point separately, and on a
polytope if it is held at each vertex. For support functions
we may replace a finite set of positions by its convex hull.

For example, take $E=\{0,1\}^2$ and $x(a,b)=a+b$ with values in
$\Z$. The assignments $(1,0)$ and $(0,1)$ give the same index
value $1$ at a point recording $x$, but have different indices
at $O$. Any point recording the pair $(a,b)$ also holds $x$.
\end{para}

\begin{para}[The two enlargements]\label{guide:inout}
Keep $H$ and $J$ fixed as in \cref{lem:qwadelic}, and put
$\mathcal O=\mathcal O_K$, $\ell=\log q$ and $c_*=\ell/2$.
The \emph{inputs} are a finite list of functions
$x_i:E\to\mathcal O$. For each $i$ the original tensor $T$
records $x_i$ on a compact polytope $K_i$ containing $O$,
possibly a point or a segment. Thus each vertex of $K_i$ has
the index $x_i(e)$ in the term for $e$, or determines it from
the indices there. The \emph{outputs} are a list of $l\ge1$
functions
\[
                    y_1,\ldots,y_l:E\longrightarrow\mathcal O .
\]
Here $l$ counts the output indices, even if two functions agree.
For any given $e$, the output is the tuple
$(y_1(e),\ldots,y_l(e))$.

There are two distinct uses of reduction. Reducing a tensor at
$(\alpha)$ reduces its coefficients. All the indices and the
basis vectors remain distinct. In particular, if $a\ne b$ in
$\mathcal O$ but $a\equiv b\bmod\alpha$, the vectors
$\mathbf e_a,\mathbf e_b$ are still different after coefficient
reduction. To replace an exact index by its residue requires the
additional map $\mathbf e_a\mapsto\mathbf e_{a\bmod\alpha}$.

Let $\bar x_i(e)=x_i(e)\bmod\alpha\in\F_q$ and choose
$V_i=v_iD$ with $D=(1,0)$ and $v_i>0$. To \emph{copy the residue}
to $V_i$ means to append the index $\bar x_i(e)$ there in each
term, keeping all old indices. This introduces no new choice in
$E$. To record the outputs we append the exact indices $y_j(e)$
at the common point $D/100$. In formulas the successive tensors
are
\[
 \begin{aligned}
 T_{\rm in}
   &=\sum_{e\in E}T_e\otimes\bigotimes_i\mathbf e_{\bar x_i(e)},\\
 T^+
   &=\sum_{e\in E}T_e\otimes\bigotimes_i\mathbf e_{\bar x_i(e)}
                 \otimes\bigotimes_{j=1}^l\mathbf e_{y_j(e)} .
 \end{aligned}
\]
All three tensors have coefficients zero or one. When we write
$J$ on an integral tensor we mean $J$ of its coefficient reduction
at $(\alpha)$.
\end{para}

\begin{examplex}\label{ex:inputseven}
Take $\alpha=3+\sqrt2$ as in \cref{ex:splitseven}. The four
assignments $(a,b)\in\{0,1\}^2$ give four different values
of $x(a,b)=a+7b$. Recording $x$ at a point gives four basis
vectors, with indices $0,1,7,8$. Reducing the coefficients of
the tensor modulo $(\alpha)$ leaves four basis vectors there.
Copying $x\bmod\alpha$ to another point gives only two indices
at the new point, since the residue is $a$. This is the
distinction between reducing coefficients and taking the
residue of an input.
\end{examplex}

\begin{para}[The increase due to the residues]
For each $i$ adjoining $V_i$ to the vertices of $K_i$ replaces
the support function by $\max(h_{K_i}(P),V_i\cdot P)$. Thus,
with $u_+=\max(u,0)$,
\[
 W(K_i\cup\{V_i\})-W(K_i)=\int(V_i\cdot P-h_{K_i}(P))_+\,\tfrac{d\theta}{2}.
\]
All such integrals are over $\mathbb S^1$, and the width of a
union means the width of its convex hull. If an independent
index taking all $q$ values occurs as a shared tensor factor
on the vertices of $K_i$, copying it to $V_i$ replaces this
factor by the shared index on the enlarged set. The increase
in either geometric tensor functional is exactly the displayed width
difference times $\ell$.

For an actual input the residue may take fewer than $q$ values or
depend on other indices. Each vertex of $K_i$ still determines
it, since the exact input is held there. By \cref{lem:erfreveal},
proved below independently of the present estimates, the same
expression times $\ell$ is an upper bound for the increase.
Apply this result one index at a time. The hypothesis at the
vertices continues to hold because the original indices are
kept. Forgetting the new indices gives the reverse restriction.
Hence
\[
 \begin{aligned}
  0\le J(T_{\rm in})-J(T)&\le B_{\rm in},\\
  B_{\rm in}&=\ell\sum_i\int(V_i\cdot P-h_{K_i}(P))_+\,\tfrac{d\theta}{2}.
 \end{aligned}
\]
For example, when $K_i=\{O\}$ this upper bound for one input is
$v_i\ell$. It is attained by an independent index with $q$
values, whereas a constant residue gives increase zero.

The quantity to be estimated is the difference per output
\[
                 e(T)=\frac{J(T^+)-H(T)-B_{\rm in}}{l}.
\]
In this notation the functions, positions and chosen list of
outputs are understood. Adding and subtracting $J(T_{\rm in})$
and $J(T)$ gives
\[
\begin{aligned}
 l e(T)={}&J(T^+)-J(T_{\rm in})-\big(H(T)-J(T)\big)\\
          &-\big(B_{\rm in}-J(T_{\rm in})+J(T)\big).
\end{aligned}
\]
The first difference on the right is the increase from recording
the outputs. The first parenthesis is nonnegative by
\eqref{eq:qwslope}. The second is the excess of the upper bound
for copying residues over the actual increase. A lower bound for
$e(T)$ must therefore take both subtractions into account.
\end{para}

\begin{para}[Logarithmic widths and sets of dilations]
For $f:E\to\mathcal O$, a logarithmic width $h_0\ge0$ is an upper
bound specified by
$|\sigma(f(e))|\le\exp(h_0)$ for every $e\in E$ and every
embedding $\sigma:K\hookrightarrow\C$. It bounds the size of
the values of $f$. The geometric width $W$ concerns the
positions of its indices. Require a uniform logarithmic width
$mc_*+o(\log m)$ for the $y_j$, and let $h_i\ge0$ be the given
logarithmic width for $x_i$.

As in \cref{lem:esbands}, use the bands $\mathcal L^\circ\subset \mathcal L$ and $H_{\rm band}$
of positive real numbers. The set $\mathcal L^\circ$ is the specified inner
band, whereas $\operatorname{int}$ denotes ordinary interior.
Each input $x_i$ is also given a compact band $S_i$ of
nondegenerate intervals satisfying
\[
 \min S_i\ge s_i>0,\qquad
 \bigcup_{n\in\Z} q^n S_i=\R_{>0},\qquad
 |S_i|_{\log}=\int_{S_i}\frac{du}{u}=\ell .
\]
Thus every positive real number has a representative in $S_i$
after multiplication by a power of $q$. In logarithmic
coordinates the translates of $\log S_i$ by multiples of $\ell$
cover the line. They overlap only on a null set, since their
total length counted with multiplicity in $[0,\ell)$ is $\ell$.
The band enters the level-one condition on $x_i$ in the
multiplicity test below.

The following quantities must be bounded by $\exp((\log m)^C)$
for one fixed $C$ (a quasi-polynomial bound, abbreviated QP).
They are the number of input functions divided by $l$, the
$h_i$, the radii $\max_{z\in K_i}\|z\|$ and vertex counts of
$K_i$, the maxima and interval counts of $S_i$, and $s_i,v_i$
and their reciprocals. In addition, with $P=(s,r)$ on the unit
circle, require
\begin{equation}\label{eq:escost}
 \sum_i\frac{1+h_i}{s_i}
       \int_{\{s>0,\ 2V_i\cdot P\ge h_{K_i}(P)\}}s\,\tfrac{d\theta}{2}
          \le l m^{2+50\delta_1}.
\end{equation}
There is no bound on $l$ itself. The quasi-polynomial bounds
and the error in the output logarithmic width are uniform over all
the indicated objects as $X\to\infty$. In \eqref{eq:escost} we
integrate over the directions with $s>0$ for which $2V_i$ lies
on or beyond the supporting line $z\cdot P=h_{K_i}(P)$.
Replacing $V_i$ by $2V_i$ includes the directions needed when
varying the point to estimate the degrees of powers.
\end{para}

\subsection{The multiplicity condition}

\begin{para}[The points at which the conditions are tested]
The multiplicity condition will require certain first-order
conditions on the inputs, together with conditions coming from
the original $T$, to imply $m$ successive conditions on every
output. We first describe the parameter space and the rules for
these conditions. The parameter $P=(s,r)$ now ranges over the
whole plane and a compactification of it.

To each $P\in\R^2$ associate the tuple $(z\cdot P)_{z\in\R^2}$
of all its real linear coordinates. Let $M$ be the closure of
the image in $\prod_{z\in\R^2}[-\infty,\infty]$ with the product
topology. This is compact. Continue to write $z\cdot P$ for
the corresponding coordinate of $P\in M$ and $s(P)=D\cdot P$
for its horizontal coordinate. This convention specifies even a
bounded difference of two unbounded coordinates. For instance,
along $(t,t+c)$ as $t\to\infty$ the two usual coordinates tend
to $+\infty$ while $(-1,1)\cdot(t,t+c)=c$.
For a finite set $U$ of positions, $h_U(P)$ is still the
maximum of the corresponding coordinates. For a polytope we
take the maximum over its vertices.

Interpret $P=P_1+P_2$ as membership of $(P_1,P_2,P)$ in the
closure in $M^3$ of the graph of addition on $\R^2$. This
relation need not specify a unique sum at the boundary. For
example $(t,0)$ and $(-t+c,0)$ have respective limits in $M$
independent of $c$ as $t\to\infty$, while their sum is $(c,0)$.
An affine line $z\cdot P=b$ with $z\ne0$ still defines two
closed sides $C_-=\{P:z\cdot P\le b\}$ and
$C_+=\{P:z\cdot P\ge b\}$ in $M$.
\end{para}

\begin{defn}[The algebra and the levels of the test]\label{def:levels}
Write $k^E$ for the algebra of functions $E\to k$ with addition
and multiplication evaluated at each assignment. A \emph{virtual
spectral algebra} consists of a commutative unital algebra
$\mathcal A$ over the residue field $k$, a unital $k$-algebra
homomorphism $\iota:k^E\to\mathcal A$, and the following data
and rules. The zero algebra is allowed.

For every $x\in\mathcal A$ there are nested closed subsets of $M$
\[
 \operatorname{spec}_1(x)\subseteq\cdots\subseteq
 \operatorname{spec}_m(x).
\]
We call these the spectra at the respective levels.
They specify where $x$ fails a test. We say that $x$
\emph{passes level $j$ at $P$} if
$P\notin\operatorname{spec}_j(x)$. Its multiplicity in the
test at $P$ is the highest level passed, with zero if none is
passed,
\[
 \operatorname{lev}(x,P)=\max\big(\{0\}\cup
   \{j:1\le j\le m,\ P\notin\operatorname{spec}_j(x)\}\big).
\]
Passing level $j$ is equivalent to $\operatorname{lev}(x,P)\ge j$ by nesting.

\begin{enumerate}[(i)]
\item The last spectrum is empty precisely for $x=0$.
For the unit, $\operatorname{spec}_m(1)\subseteq\{0\}$.
At every level $j$ and for $c\in k^\times$ we require
\[
 \operatorname{spec}_j(x+y)
   \subseteq\operatorname{spec}_j(x)\cup\operatorname{spec}_j(y),
 \qquad
 \operatorname{spec}_j(cx)=\operatorname{spec}_j(x).
\]
\item To test a product $xy$ at $P$, consider all splittings
$P=P_1+P_2$ in the closed relation with
$P_1\in\operatorname{spec}_m(x)$,
$P_2\in\operatorname{spec}_m(y)$. For each form the integer
\[
 d(P_1,P_2)=
 \begin{cases}
   \operatorname{lev}(x,P_1)+\operatorname{lev}(y,P_2), &(P_1,P_2)\ne(0,0),\\
   \max\{\operatorname{lev}(x,0),\operatorname{lev}(y,0)\}, &(P_1,P_2)=(0,0).
 \end{cases}
\]
Require $\operatorname{lev}(xy,P)$ to be at least the minimum of $m$ and all
these integers. If there is no such splitting, the lower bound
is $m$.
\item For the closed sides $C_\pm$ of each affine cut there
must be $k$-linear operators $\pi_\pm$ on $\mathcal A$ with
$\pi_-+\pi_+=1$ and, simultaneously for every $x$ and every $j$,
\[
  \operatorname{spec}_j(\pi_\pm x)
       \subseteq\operatorname{spec}_j(x)\cap C_\pm .
\]
\end{enumerate}
\end{defn}

\begin{para}[The universal implication]\label{guide:test}
For each unramified $p\ge X/m^{5\delta_1}$, each place $v\mid p$
of $K$ with $\operatorname{Frob}_v=h^{-1}$ and each
$\lambda_0\in \mathcal L^\circ$, put $k=k(v)$. In every virtual spectral
algebra as above, write $h(f)$ for the image in $\mathcal A$ of
an $\mathcal O$-valued function $f$ after applying the field
automorphism $h$ and reducing at $v$. Explicitly, this is
\[
            \iota\big(e\longmapsto h(f(e))\bmod v\big).
\]
This reduction of function values at $v$ is separate from the
reduction of tensor coefficients at $(\alpha)$ used in $J$.

Suppose that both of the following premises hold at all $P\in M$
with this one $\lambda_0$ fixed.
\begin{enumerate}[(a)]
\item For every nonempty finite set $U$ of positions and every
function $f:E\to k$ held on $U$ in the original tensor $T$,
\[
 h_U(P)>3/4\quad\Longrightarrow\quad
             \iota(f)\text{ passes level }m\text{ at }P.
\]
Only the indices in $T$ are used to determine $f$ in this premise.
\item For each input $x_i$, writing $s=s(P)$, we have
\[
 \lambda_0s\in\operatorname{int}S_i,\quad V_i\cdot P>3/4
   \quad\Longrightarrow\quad h(x_i)\text{ passes level }1
                              \text{ at }P .
\]
\end{enumerate}
The \emph{multiplicity condition} is that these premises imply
\[
      \operatorname{lev}(h(y_j),P)=m
         \qquad(1\le j\le l,\ P\in M,\ s(P)=1).
\]
This implication is required for every choice of $p,v,\lambda_0$
and algebra just specified. For any one such choice the same
$\lambda_0$ is used for all functions and all points, including
those away from $s=1$. We call the data \emph{admissible} if
they satisfy the size conditions above and this implication.
In the digit calculation we use a local letter for
$\lambda_0$. We distinguish the geometric tensor functional $H$ from
the set of dilations $H_{\rm band}$.
\end{para}

\begin{para}[The filtration and its levels]
For each $P$ put
\[
 F_P^0=\mathcal A,\qquad
 F_P^j=\{x\in\mathcal A:P\notin\operatorname{spec}_j(x)\}
                 \quad(1\le j\le m).
\]
Rule (i) of the algebra makes each $F_P^j$ a linear subspace. It contains zero
and is closed under addition and scalar multiplication. Nesting
gives $F_P^{j+1}\subseteq F_P^j$. Thus a condition of multiplicity
$m$ means membership in all $m$ spaces, which need not impose
$m$ independent scalar conditions.

On a smooth curve with local parameter $u$ at a closed point $x$,
the $j$-th vanishing condition means that the image in
$\mathcal O_x/(u^j)$ is zero. The linear conditions and their
nesting have the same form here. For a product of local expansions
the coefficient of $u^a$ is a sum over $a_1+a_2=a$, so orders of
vanishing add up to the chosen truncation. For the spectral test
we must examine every splitting of $P$. By the contrapositive of rule (ii),
if $P\in\operatorname{spec}_j(xy)$ there must be a splitting
with $d(P_1,P_2)<j$. Indeed failure at level $j$ means
$\operatorname{lev}(xy,P)<j\le m$, forcing the minimum in (ii) to be strictly
less than $j$.

The exception at the pair $(0,0)$ is significant. If this were
the only splitting for an idempotent $x=x^2$ at zero and the two
multiplicities always added there, a positive multiplicity would
double on squaring, up to $m$. Iteration would force multiplicity
$m$ for $x$ itself. Indicator functions in $k^E$ are idempotents.
The proof in \S\ref{sec:eprtransfer} gives the reason that only
the maximum is guaranteed at the exceptional pair. We make no
assumption that $F_P^j$ is a power of a maximal ideal.
\end{para}

\Needspace{28\baselineskip}
\begin{para}[The two estimates]
Use the parameters and band regularity of \cref{lem:esbands},
taking $m=q^{\lfloor a\log X/\log q\rfloor}$ in the application.
Under the additional prime surplus \eqref{eq:esbands},
\cref{prop:esupper} gives $e(T)\le o(1)$ for every admissible
family. Using regularity alone, \cref{prop:esassembly} constructs
an admissible family with $e(T)\to+\infty$. In the first estimate $X$ is fixed when the auxiliary dilation factor $t$ tends to infinity. All copy counts used to define asymptotic values go to infinity with the other data fixed. The error $o(1)$ in the assertion about $e(T)$ concerns $X\to\infty$ after those operations. It is useful to keep track of the precise source of the strict inequality. At a place above $p$, the calculation of valuations in
\cref{lem:qwsharp} gives the coefficient $d_p\log p$ for one
unit of multiplicity, where $d_p=(p-1)/p^2$. In the notation
of \cref{thm:qwsector}, the coefficient attached to the $i$-th
affine piece of an output measurement is
\[
           \Gamma_i=\sum_{v\ {\rm selected}}n_v n_i(v)d_p\log p.
\]
Here $n_i(v)$ is the multiplicity used for that piece at $v$.
For each active piece in the first group of measurements the
argument of \cref{prop:esupper} supplies multiplicity $m$ at
the places counted by \eqref{eq:esbands}. Summing the $n_v$
over those above the same $p$ gives $\omega_p(h)$, so
\[
                 \Gamma_i\ge m\big(\ell/2+m^{-1+\delta_1}\big)=mc_*+m^{\delta_1}.
\]
Its contribution to \eqref{eq:qwglobal} is $b_i\Gamma_i$, and
the weight $b_i$, a partial derivative of the limiting increase
with respect to the intercept of the piece, may be zero. The output logarithmic width bound
$mc_*+o(\log m)$ is a separate hypothesis of admissibility.
We compare the two coefficients on one common tensor in
\cref{thm:qwsector,prop:esupper}. In the opposite direction, multiplication by $\beta_j$ inserts the $j$-th digit. To count a new digit we must show that it remains independent after all earlier restrictions. This is why the order of the carries matters in \S\ref{sec:esassembly}.
\end{para}

\begin{para}[Comparison of normalizations]\label{par:matchupper}
For comparison with \cite[Theorem~5.5]{ERH}, consider first
the weights in the sum over primes.
In the quadratic case each conjugacy class is a singleton and
the sum of the local degrees above an unramified prime with
prescribed Frobenius is $2$ or $0$. Division by $[K:\Q]=2$
therefore gives $\omega_p(h)$. The main term in the band
inequality is $\ell/2$. Our $l$ and $\lambda_0$ are respectively the
number $n$ of outputs and the common dilation factor $l\in L^\circ$
of \cite[\S\S5.1--5.3]{ERH}.
As in \cref{ex:inputseven}, reducing coefficients leaves
distinct basis indices distinct. This convention is needed on
both sides of the comparison.
\end{para}

\division{III}{The proof of positivity}

\subsection*{Two estimates for the same tensor}
\phantomsection\label{early:proof}
We give the deduction now, so that the reader can see exactly
what remains to be proved. Fix a quadratic field $K$, a sufficiently
large split prime $q$ with a principal prime above it, and the
functionals $H$ and $J$ of \cref{sec:esdata}. Let $m$ be the power
of $q$ specified in \cref{lem:esbands}, let $\ell=\log q$ and let
$l$ be the number of outputs. In the following statements the tensor
and its number of outputs may depend on $X$. Both estimates concern
the quantity
\[
              e(T)=\frac{J(T^+)-H(T)-B_{\rm in}}{l}.
\]

\noindent\emph{Arithmetic upper bound (\cref{prop:esupper}).}
If the bands satisfy the regularity conditions of \cref{lem:esbands}
and the prime inequality \eqref{eq:esbands}, then every admissible
family satisfies $e(T)\le o(1)$ as $X\to\infty$.

\smallskip
\noindent\emph{Geometric lower bound (\cref{prop:esassembly}).}
For the same regularity conditions alone there is an admissible
family for which
\[
 e(T)\ge\frac{\Delta\ell}{100} A
           -O\big((1+\log\log m)^{C_0}\big),\qquad
 A=\lfloor\sqrt{\log m}\rfloor,\quad
 \Delta=\tfrac12(3/\sqrt{10}-2/\sqrt5)>0 .
\]
Here $C_0$ is fixed. This is the case $v=1/100$ of the lower bound.
The stronger two-sided estimate \eqref{eq:assharp} describes what
happens as the point of the last observation moves.

\begin{thm}[The sign of the Weil pairing]\label{thm:finalsign}
Weil's form is
positive semidefinite on $C_c^\infty(\R)$ for the completed zeta
function and the completion of each primitive nonprincipal
quadratic character.
\end{thm}
\begin{proof}
We argue by contradiction. We first choose the field and the
auxiliary prime, then apply both estimates to the same family.
\proofstep{1}{Choose the field and the primes}
Fix $d_\chi\ne1$ and consider the two completions for this field.
If either form has a negative direction, \cref{cor:fullindex}
gives a zero strictly to the right of the critical line for that
factor. The other factor has no pole in the open strip, so
\eqref{eq:factor} gives such a zero for the product. The compact
averages of \cref{prop:mixed} select a leading zero or pair in
the proof of \cref{lem:esbands}. The zero selected by this procedure may differ from the one
with which we started. The resulting two-dimensional failure of
the intersection inequality is given in \cref{cor:twotest}.

Fix $\delta,\delta_1,h$ by \cref{lem:esbands}. Fix $q$ in that lemma
sufficiently large for \cref{thm:edgdigit}. Choose $H$
once over $\overline\Q$, and take its associated $J$ at the
selected prime above $q$, as in \S\ref{sec:esdata}. Put
$a=1/2-\delta$ and take $m=q^{\lfloor a\log X/\log q\rfloor}$. All constants implicit
in the estimates may now depend on the fixed data. As $X$
increases use the bands of \cref{lem:esbands}.
\proofstep{2}{Check that the two estimates use the same data}
For the construction in \cref{prop:esassembly} put
$N=\lfloor m^{1+2\delta_1}\rfloor$. The original output positions form the triangle
$K_y$ with vertices $O,m^{10}(2,-1),m^{10}(-3,1)$.
For a direction $P=(s,r)$ with $s>0$, its support function
vanishes precisely when $2s\le r\le3s$. Write $\Omega$ for
this arc on the unit circle. Its contribution is
\[
 \int_\Omega s\,\tfrac{d\theta}{2}
   =\tfrac12\int_2^3(1+t^2)^{-3/2}\,dt=\Delta
   \qquad (t=r/s).
\]
Adjoining $vD$ increases the width of the triangle by
$L_v=\int(vs-h_{K_y})_+\,d\theta/2$. In \eqref{eq:assharp}
the corresponding main term is
$M_v=\ell(A L_v+m(L_v-L_1)_+)$.

For each sufficiently large $X$ take the family of
\cref{prop:esassembly} for these bands. We verify explicitly
which data are common to the two estimates. The construction uses
only the regularity of the bands. For $m\le j<N$ the tensors come
from \cref{thm:edgdigit}. Take a common multiple $l$ of their
respective numbers of outputs. In \eqref{eq:asinput} the errors are per output, and
the sum on the left of \eqref{eq:escost} is bounded by
\[
     lNm^{1+10\delta_1}\le l m^{2+12\delta_1}\le l m^{2+50\delta_1}.
\]
The output logarithmic width is at most
$mc_*+Ac_*+O(1)=mc_*+o(\log m)$ since $q$ is fixed. The identity
with the integral carry in \eqref{eq:asintcarry} gives the level
test after applying $h$ and reducing at each test prime. This
identity holds on the original assignment set. Forgetting a copy
of the carry to bound $J$ from below is a local operation in
that estimate and does not change the tensor submitted to the
arithmetic estimate.

Set $v=1/100$. In both estimates the residue copies have the same
positions $V_i$, the same supporting sets $K_i$ and the same
total upper bound $B_{\rm in}$. The output at $D/100$ is the exact
value $y$, even after reduction of coefficients. Thus
$T_{1/100}^+=T^+$ as placed tensors. Since $h_{K_y}=0$ on
$\Omega$, we have $L_{1/100}\ge\Delta/100$, and monotonicity
gives $L_{1/100}\le L_1$. Hence
$M_{1/100}=A\ell L_{1/100}\ge A\ell\Delta/100$. For clarity, the error in \eqref{eq:assharp} has two sources.
In \eqref{eq:assub} the digit errors, including the error from
the first $m$ positions, total $o(1)$ per output by the summation
in Step~9 of the proof of \cref{prop:esassembly}. The integral
carry $C$ can take values in a finite set $\mathcal C$, and the
same step bounds $\log|\mathcal C|$ by $O((1+\log\log m)^{C_0})$.
\proofstep{3}{Subtract the bounds before taking the limit}
The regular bands are those of \cref{lem:esbands}
at which the simultaneous surplus \eqref{eq:esbands} holds.
The family just constructed is admissible for those data.
Thus \cref{lem:eslow,prop:esupper} apply with no restriction
on $l$ beyond the bounds per output just checked. In the proof of the arithmetic bound
the tensor and all its outputs are fixed for the auxiliary
limits at a given $X$. The single sector in
\cref{thm:qwsector} is chosen before any local maximization.
There is no passage to a simultaneous limit in $X$ and the
auxiliary parameter. Dividing the two bounds by the same $l$ gives
\[
 \frac{\Delta\ell}{100}A-O\big((1+\log\log m)^{C_0}\big)
 \ \le\ \frac{J(T^+)-H(T)-B_{\rm in}}{l}\ \le\ o(1).
\]
Here $\Delta=\tfrac12(3/\sqrt {10}-2/\sqrt5)>0$ and $\ell=\log q>0$. For every fixed $C_0$, $(1+\log\log m)^{C_0}=o(\sqrt{\log m})$, while $A=\lfloor\sqrt{\log m}\rfloor$. This is a contradiction. The comparison uses the same tensor at every place, and the
auxiliary prime $q$ stays fixed as $X$ tends to infinity.

\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
By \cref{thm:finalsign,cor:fullindex} the index is zero. Equivalently, by \cref{thm:verticalmodel}, every exceptional class in the spectral model is fixed by $\iota^*$. Thus no
zero lies to the right of the critical line. Reflection across that
line excludes zeros to its left. This proves the assertion for primitive nonprincipal
quadratic characters and for $\zeta$, for which just $d_\chi=8$
suffices. If $\chi$ modulo $M$ is induced by $\chi^*$ of conductor $M^*$, then
\[
   L(s,\chi)=L(s,\chi^*)\prod_{\substack{p\mid M\\p\nmid M^*}}
                         (1-\chi^*(p)p^{-s}) .
\]
The extra factors have no zero in $\Re(s)>0$, as $|p^{-s}|<1$. This includes the case of the primitive character of conductor one by taking $L(s,\chi^*)=\zeta(s)$.
\end{proof}

\clearpage
\subsection*{Order of the choices and limits}
\phantomsection\label{order:limits}
The following table separates the choice of a family from the
limits used to prove an estimate on that family. The copy counts
in different sections are independent.
\begin{center}\readingtable
\begin{tabular}{@{}p{.20\linewidth}p{.475\linewidth}>{\raggedright\arraybackslash}p{.255\linewidth}@{}}
\toprule
Data & Choice and dependence & Reference\\
\midrule
$\chi,K$ & Fix the field and suppose a pairing has a negative direction. & \cref{cor:fullindex}\\
$\delta,\delta_1,h$ & Choose the dominant zero or pair, the Frobenius class and $\delta_1=\delta/1000$. & \cref{lem:esbands}\\
$q,(\alpha)$ & Fix a sufficiently large split prime with a generator at one prime above it. & \cref{app:principal,thm:edgdigit}\\
$H,J$ & Use one $H$ over $\overline{\Q}$ and the residue functional at $(\alpha)$. & \cref{lem:qwadelic}\\
$X,m$ & For each large $X$ choose $m$, the bands and the dilations. & \cref{lem:esbands}\\
$T,l$ & Construct the digit tensors and take a common multiple of their output counts. & \cref{prop:esassembly}\\
$p_*,B,N_c$ & Choose the interpolation prime, the number of copies and the number of interpolation nodes for this family. & \cref{prop:esupper}\\
Local limits & For fixed auxiliary data take the limits defining the asymptotic values first. Then let $t$ tend to infinity, decrease the approximation error, and finally let $c$ decrease to zero. & \cref{thm:qwsector}\\
$X\to\infty$ & Compare the two bounds per output with $q$ fixed. & \cref{thm:finalsign}\\
\bottomrule
\end{tabular}
\end{center}
The prime $p_*$ used to separate the points of the auxiliary box
is chosen after the tensor has been fixed. Its size may
depend on $m$. The prime $q$ at which the residues are taken
has to serve for every sufficiently large $m$. Confusing these
two primes would obscure which quantities may be held fixed
during the interpolation.

With $q$ fixed, we use ultrafilters in three places. In
\cref{thm:eprtransfer} we pass from the failure of every finite
list of certificates to an algebra violating the test. In
\S\ref{sec:esactivation} we take limits as $t$ tends to infinity
along a single nonprincipal ultrafilter on the positive integers.
Using the same ultrafilter for all intercepts allows us to
compare the degrees of a chosen sector with the change in value
when we vary the intercepts. Finally, in \cref{sec:erfmirror}
we use an ultralimit of metric spaces in the proof of reflection.

\clearpage
\subsection*{Comparison with the argument for Dedekind zeta functions}
\phantomsection\label{map:erh}
The middle column gives the corresponding passages in the
December~11 version of \cite{ERH}.
The last column describes the argument here. In particular, it
distinguishes the estimates we adapt from the interpretations
in terms of Weil's pairing and the index theorem. The two bounds
in the last row are proved below.

\begingroup
\small
\setlength{\tabcolsep}{0pt}
\renewcommand{\arraystretch}{1.11}
\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.192\linewidth}@{\hspace{.023\linewidth}}>{\raggedright\arraybackslash}p{.269\linewidth}@{\hspace{.023\linewidth}}>{\raggedright\arraybackslash}p{.493\linewidth}@{}}
\toprule
Here & In \cite{ERH} & Passage to the quadratic case \\
\midrule
\S\ref{sec:two} and \S\ref{sec:conclusion}
& \textemdash
& Inversion exchanges the exceptional curves in pairs. The mixed intersections determine the negative index.\\
\addlinespace[4pt]
\S\ref{sec:esprime}
& Definition~3.2 and Lemmas~3.3, 3.5
& The half-sum and half-difference of two explicit formulas separate the Frobenius classes. The prime sum comes from a mixed entry of Weil's pairing.\\
\addlinespace[4pt]
\S\ref{sec:qwlocal}
& Definition~4.1, Theorem~4.2 and Lemmas~4.3--4.4
& We choose one geometric tensor functional for all fields, then pass to the residue field at the chosen prime.\\
\addlinespace[4pt]
\S\ref{hicommon} and \S\ref{sec:splitclasses}
& \textemdash
& A common measure pairs the local derivatives for two tensors. We realize the mixed terms by vertical intersections.\\
\addlinespace[4pt]
\S\ref{sec:esdata}
& Definitions~5.1, 5.3 and Theorem~5.5
& The test uses the nontrivial automorphism at inert primes and the identity at split primes.\\
\addlinespace[4pt]
\S\ref{sec:qzsector}
& \S\S7.1--7.7
& Successive restrictions to kernels give the asymptotic value for linear forms.\\
\addlinespace[4pt]
\S\ref{sec:qwphase}
& Definition~9.1, Theorem~9.2, Lemma~9.3 and Corollary~9.4
& Frobenius gives a congruence modulo $p$. We also determine when the coefficient bound for the splitting function is sharp.\\
\addlinespace[4pt]
\S\ref{sec:qwsector}
& \S\S10--11
& Finite cuts give certificates for the multiplicity test. We then sum the local inequalities.\\
\addlinespace[4pt]
\S\ref{sec:esupper}
& Theorem~5.5 and \S12
& The density $1/2$ gives the main term $(\log q)/2$ at each level. Interpolation recovers the exact outputs.\\
\addlinespace[4pt]
\S\ref{sec:erfreads}
& \S\S6 and 8
& The increase in value measures the effect of observing a further residue.\\
\addlinespace[4pt]
\S\ref{sec:erfmirror}
& Theorem~16.1 and \S\S16.1--16.4
& Integration over the remaining arc gives the additional term in \eqref{eq:geomremainder}.\\
\addlinespace[4pt]
\S\ref{sec:qzdigit}
& \S\S13, 15, 17--18
& We apply the argument of Proposition~18.3 of \cite{ERH} to all coordinate forms and retain the full integral.\\
\addlinespace[4pt]
\S\ref{sec:edgwindow}
& \S\S19--20
& Distributing the correction among the inverse factors gives interpolation order $O_q(m\log m)$.\\
\addlinespace[4pt]
\S\ref{sec:esassembly}
& \S\S14.1--14.4
& We compute the index form in \S\S\ref{hiangle}--\ref{hidigit}. Varying the output position gives the two-sided estimate \eqref{eq:assharp}.\\
\addlinespace[4pt]
\cref{thm:finalsign}
& Theorems~5.5--5.6
& The bounds for the same tensor exclude a zero off the critical line and give positivity of Weil's pairing.\\
\bottomrule
\end{tabular}
\end{center}
\endgroup
\clearpage

\section{Powers of the coefficient rows}\label{sec:qzsector}

We want to use many powers of the same function of the assignment
in a single comparison. For this we prescribe the total degree
of each row and each evaluation in a tensor power. For linear
forms we compute the asymptotic value by means of the successive
kernels (\cref{thm:eprbose}). We then bound the increase on
adjoining a decomposition and show how to recover a single
residue from its powers (\cref{thm:eprmask,lem:eprfrobenius}).

\subsection{The coefficient of a prescribed degree}

The powers and the linear model follow
\cite[\S\S7.1--7.7]{ERH}. The four elementary steps in
\cref{lem:eprsector,lem:eprtap,lem:eprmodel,lem:eprmeasure}
correspond in order to Lemmas~7.2, 7.4, 7.6 and~7.7 there.
For the computation on the successive kernels and the recovery of
one index see \cite[Theorems~7.8 and~7.12, Remark~7.13 and
Lemma~7.14]{ERH}.

All local maps in this section act on the coefficient spaces
of \cref{prop:esfunctor}.

\begin{para}[The indices and the coefficients of fixed degree]
Let $E$ be a nonempty finite set of assignments. In one copy the
\emph{ordinary indices} record the assignment and the values of a
fixed, possibly empty, list of functions of it. Each index has a
specified position in the plane. We call a system \emph{independent}
when its assignment set is a singleton. To adjoin a separate factor
with its own assignment set $\mathcal Z$, as in the interpolation in
\cref{prop:esupper}, we use $E\times\mathcal Z$.

There are also \emph{degree indices}, with values in $\Z_{\ge0}$.
Each has a fixed position and a real weight per unit of degree.
A row index $d_i$ prescribes extraction of the coefficient of
$Y_i^{d_i}$. An evaluation index $n_j$ prescribes multiplication
by $u_j^{n_j}$, where $u_j$ is a polynomial in the row variables
whose coefficients can depend on the assignment. We use the term
\emph{evaluation} because the power is the restriction of $U_j^{n_j}$
to the graph $U_j=u_j$.

For $B$ copies, write $\lambda_a\in E$ for the assignment in copy $a$
and $Y_a=(Y_{ia})_i$ for its own tuple of row variables. We may also
use one auxiliary variable $S$, common to all copies. Let
$\Phi_{\lambda_a}$ be a formal power series in $Y_a,S$ with constant
coefficient one. In the operations below we also allow $S$ in the
polynomials $u_j$. For compatible ordinary indices the coefficient in
the terminal row appended to \eqref{eq:qzrows} is
\begin{equation}\label{eq:qzsector}
 [S^k]\prod_{a=1}^B
    \left([Y_a^{\mathbf d_a}]
        \Phi_{\lambda_a}(Y_a,S)
                \prod_j u_j(\lambda_a,Y_a,S)^{n_{ja}}\right).
\end{equation}
Here $[Y_a^{\mathbf d_a}]$ extracts the coefficient of
$\prod_i Y_{ia}^{d_{ia}}$, and a zeroth power is one.

An entry is
zero if any ordinary index disagrees with the value prescribed by
its assignment. Fix one total degree for each row and each evaluation
separately, as follows.
\[
 \mathbf D=((D_i^{\rm row})_i,(D_j^{\rm eval})_j),\qquad
 D_i^{\rm row}=\sum_{a=1}^B d_{ia},\qquad D_j^{\rm eval}=\sum_{a=1}^B n_{ja}.
\]
For a degree index of total $D$ the coordinates are indexed by the
weak compositions of $D$ into $B$ parts, that is, the lists of $B$
nonnegative integers with sum $D$.

We keep all these coordinates
separate. For each ordinary index we take the $B$-fold Cartesian
power of its original index set. After grouping the indices at
each position we obtain the tensor $A_{B,\mathbf D,k}$, which we
call the \emph{sector} of totals $\mathbf D$ and auxiliary degree $k$.
For example, with two copies and a row of total degree two, the
row has three coordinates $(2,0),(1,1),(0,2)$. There is only one
coefficient $[S^k]$ for each entry of the tensor. For example,
take both series equal to $1+SY$ in their respective variables
and set all evaluation degrees to zero. The three row coordinates
just listed give $0,S^2,0$ before extracting $[S^2]$ and
$0,1,0$ afterward. The middle entry comes from degree one
in each copy. This is why the coefficient in $S$ is taken
\emph{after} multiplication.
The sector is finite, since the prescribed degrees require only finitely
many terms of the series $\Phi_{\lambda_a}$. When $S$ is absent
we omit $k$ and the extraction $[S^k]$.
\end{para}

\begin{para}[Truncation, multiplication and the asymptotic value]\label{guide:rate}
For fixed upper bounds on the degrees, the coefficient calculation
takes place in a ring of functions on $E^B$ with values in truncated
series in the $Y_a$ and $S$. Truncating a variable at order $h$
means working modulo its $h$-th power, keeping degrees $0,\ldots,h-1$.
Adjoin the $U_{ja}$ as polynomial variables. After any initial set of
graph restrictions the kernel is generated by the corresponding
$U_{ja}-u_j(\lambda_a,Y_a,S)$. Indeed monic division successively in
these variables leaves as remainder exactly the restricted polynomial.
Finally multiply by the series $\Phi_{\lambda_a}$ and take the
specified coefficients. The kernel of this last linear operation
is the inverse image under multiplication of the span of the omitted
monomials. It need no longer be an ideal.

Increasing the bounds is compatible with restriction to the earlier
coefficient lists. For a translation $U\mapsto U-S^i x$, $i>0$,
the requested coefficient $[U^d S^k]$ can involve input degrees
$d+j$ with $0\le j\le k/i$, by the binomial theorem. We enlarge the
input truncation accordingly before translating.

There is a direct jet interpretation. If an auxiliary section on a curve is expressed locally in a parameter $S$ at a smooth point after passage to an algebraic closure, its first $k+1$ coefficients are the restrictions to the infinitesimal neighborhood defined by $S^{k+1}$. Multiplication of sections uses the same parameter in each factor after trivializing the bundles. More explicitly, for $B$ factors this is restriction along the diagonal $S_1=\cdots=S_B=S$, giving
\[
      [S^k]\prod_{a=1}^{B} g_a(S)
             =\sum_{j_1+\cdots+j_B=k}
                         \prod_{a=1}^{B}[S^{j_a}]g_a(S).
\]
The operation makes sense over the coefficient ring in either characteristic. It is the diagonal restriction used in \eqref{eq:qzsector}. The individual row and power indices remain separate coordinates.

In particular, extraction of $[S^k]$ must follow multiplication.
In characteristic two, for instance, $[S](1+S)^2=0$, although the
coefficient of $S$ in each factor is one.

Let $\mathbf b$ be the vector of weights per degree, in the same
order as the entries of $\mathbf D$, and let $c$ be the real weight
per unit of degree in $S$. Thus the \emph{total degree weight} of
a sector is $\mathbf b\cdot\mathbf D+c k$. These weights enter the
real-valued estimate only. The series $\Phi_{\lambda_a}$ enter the
coefficients themselves. For a functional $\mathfrak p$ we add the
total degree weight to the value of the coefficient array and divide
by $B$.

We call the result the \emph{weighted value per copy}.
The \emph{asymptotic value} is
\[
 \mathcal R_{\mathfrak p}=
    \sup\limsup_{B\to\infty}
     \frac{\mathfrak p(D_{A_{B,\mathbf D,k}})+
                      \mathbf b\cdot\mathbf D+c k}{B},
\]
where the entries of $A_{B,\mathbf D,k}$ are given by
\eqref{eq:qzsector}. When $S$ is absent we omit $ck$. For each
sequence of sectors with $B_\ell\to\infty$ such that
$k/B_\ell$ and all entries of $\mathbf D/B_\ell$ are bounded, take the upper limit of the weighted
values per copy. The supremum runs over these sequences. The bounds
on the ratios may depend on the sequence. A zero sector has weighted
value $-\infty$. The norm estimate at infinity will use the original
bases indexed by degree lists.
\end{para}

\begin{para}[The linear model as successive kernels]
For linear evaluations we shall compute the asymptotic value
by a second determinant. Over a field, consider the coordinate
forms of the rows and the linear forms being evaluated, all on
an $l$-dimensional vector space. Write their coefficients as the
columns of a matrix $U$ of rank $l$, and attach to each column an
affine weight $L_i(P)$ on the dual plane.

For independent
indeterminates $x_i$ and the submatrix $U_I$ on column set $I$,
Cauchy--Binet gives
\[
 \det\big(U\operatorname{diag}(x_i)U^{\rm t}\big)
       =\sum_{|I|=l}\det(U_I)^2\prod_{i\in I}x_i .
\]
The identity holds over any commutative ring. Over a field, in every characteristic, its nonzero monomials correspond exactly to bases. At fixed $P$, give $x_i$ weight $L_i(P)$ and order the forms
by nonincreasing weight, breaking ties arbitrarily. Let $V_0$ be
the original space and let $V_i$ be the common kernel of the first
$i$ forms. The largest weight of a monomial with nonzero coefficient is
\[
                w(P)=\sum_i L_i(P)(\dim V_{i-1}-\dim V_i).
\]
Indeed different subsets give different monomials.

If there are $d$ forms, with ordered weights $L_1\ge\cdots\ge L_d$, any basis with $a_i$ elements among the first $i$ has weight
\[
       lL_d+\sum_{i=1}^{d-1}(L_i-L_{i+1})a_i.
\]
The first $i$ forms have rank $l-\dim V_i$, so
$a_i\le l-\dim V_i$. Going through the ordered list, keep a form
exactly when it is independent of the forms already kept. After
each step the chosen forms span the initial segment, giving equality
in every bound on $a_i$. Since the differences $L_i-L_{i+1}$ are
nonnegative, this proves maximality even for negative weights.
In \cref{thm:eprbose} we shall use this maximum to compute the
asymptotic value for linear evaluations.

Here one can compare the common kernels exactly with a linear series on a curve. Suppose $C/\F_q$ has genus $g_C$, $x$ is a rational point and $D_0$ is a divisor. Let $V=H^0(C,\mathcal O(D_0))$ have dimension $a>0$. Choose a local frame at $x$ and a parameter $u$. If the $j$-th form is extraction of $[u^j]$ for $j=0,1,\dots$, then the common kernel of the first $j$ forms is
\[
 V_j=H^0(C,\mathcal O(D_0-jx)).
\]
This kernel is independent of the frame and parameter, since the changes on jets are triangular with nonzero diagonal.

We have
\[
 \dim V_j-\dim V_{j+1}\in\{0,1\},\qquad
 \sum_{j\ge0}(\dim V_j-\dim V_{j+1})=a
\]
by the one-dimensional jet quotient and vanishing when $j>\deg D_0$. Give these forms strictly decreasing real weights $b_j$. By the same determinant calculation the maximal basis weight is $\sum_j b_j(\dim V_j-\dim V_{j+1})$. Only $0\le j\le\deg D_0$ are needed. A drop occurs exactly when some section has order $j$. Riemann--Roch gives
\[
 \dim V_j-\dim V_{j+1}
 =1-\big(h^0(K_C-D_0+(j+1)x)-h^0(K_C-D_0+jx)\big),
\]
where $K_C$ is a canonical divisor.

In particular every order with $\deg D_0-j-1>2g_C-2$ gives a drop. On $\mathbb P^1$ for $\mathcal O(n)$, $n\ge0$, the drops occur at every $j=0,\ldots,n$. These statements describe the positions of basis elements in the jet filtration. In the determinant each monomial specifies the positions of the chosen forms. Over a residue field the nonvanishing of a squared minor detects independence. It gives no real positivity assertion for the original two-point matrix.
\end{para}
\subsection{Elementary comparisons}\label{sec:eprpressure}
\begin{para}[The order of the two coefficient operations]
Recall that $B$ is the number of copies, $\mathcal R$ the
asymptotic value and $\mathfrak p(D_A)$ the value on the grouped
tensor $A$.

Each ordinary or degree index has its own fixed position.
At a degree index we can project onto prescribed partial sums of
degrees in disjoint groups of copies. This is a local map, since
we have kept the entire list of $B$ degrees at that position.
In contrast, the coefficient $[S^k]$ in \eqref{eq:qzsector}
already sums over the degrees of $S$ in the separate factors.
Those partial sums are no longer available for projection.

Take a nonzero entry in one copy, with first nonzero coefficient
$\alpha$ in degree $h$ of $S$. Repetition gives the entry $\alpha^B$
in degree $Bh$, since all lower coefficients vanish. Its coordinate
projections have value zero for a geometric tensor functional and
$B\lambda\log|\alpha|_v$ for a local functional. The total degree
weight also multiplies by $B$, giving a finite lower bound for
$\mathcal R$.

When $S$ is absent, the weighted value per copy of \emph{every}
sector is at most $\mathcal R$. Indeed, for a sector of length
$B_0$ and totals $\mathbf D_0$, take $aB_0$ copies with totals
$a\mathbf D_0$ and project to totals $\mathbf D_0$ in each of the
$a$ successive groups. This recovers its $a$-th tensor power.
Appending fewer than $B_0$ copies of a fixed nonzero entry gives
the same lower bound up to $o(1)$ at every sufficiently large length.
Consequently $\mathcal R$ is the supremum of the weighted values
per copy of the finite sectors.

For two systems in separate variables and with separate indices,
the asymptotic values add if at most one system uses $S$. Each
sector of their product factors into a sector of each system,
and the total degree weights add. This proves the upper bound by
taking upper limits. For the lower bound, take any sequence on
the side using $S$ (either side if neither uses $S$). On the
other side use the preceding construction at the same lengths,
first for a fixed sector and then taking the supremum over those
sectors. Arbitrarily large finite lower bounds also give the
assertion for infinite asymptotic value.

In one useful special case the tensor before $[S^k]$ is just
$S^{k(\mathbf D)}$ times the tensor without $S$, with
$k(\mathbf D)$ a fixed linear function of the totals, and zero
sectors stay zero. We may then omit $S$ and add $c k(\mathbf D)$
to the total degree weight.

By \cref{lem:eprconvex} the weighted value per copy of each nonzero
sector is jointly convex in the positions and the degree weights,
including $c$. Vanishing is independent of these real parameters.
For data $X,Y$ consisting of positions and weights, $0<\theta<1$,
and any admissible sequence $\mathcal D$ of nonzero sectors,
convexity followed by the upper limit gives
\[
 \limsup_{\mathcal D} r(\theta X+(1-\theta)Y)
 \le \theta\mathcal R(X)+(1-\theta)\mathcal R(Y),
\]
where $r$ denotes the weighted value per copy. Taking the
supremum over $\mathcal D$ proves convexity of $\mathcal R$.
For geometric tensor functionals simultaneous dilation of the positions
and weights gives positive homogeneity, hence subadditivity.
\end{para}

\begin{lem}[Comparison of coefficient rows]\label{lem:eprsector}
For each sequence of target sectors with all totals including $k$
of order $O(B)$, suppose each sector is a sum of\/ $\exp(o(B))$
local images of source sectors at the same $B$. Suppose the
source totals are uniformly $O(B)$ and for each summand
\[
 \text{total degree weight of target}
 \le \text{total degree weight of source}+B\eta+o(B)
\]
with the error uniform over the summands. At a finite place
require integral maps. Then the target asymptotic value is at most
the source asymptotic value plus $\eta$.
\end{lem}

\begin{proof}
Let $U$ be the union of the two fixed sets of points. For a
nonzero target with $M_B$ summands, the folding inequality in
the proof of \cref{lem:eprconvex} bounds its value by the largest
value of the images plus $W(U)\log M_B=o(B)$. By monotonicity we
may replace this largest value by that of its source. Add the
degree weights for this same pair of sectors and divide by $B$.
The resulting error is at most $\eta+o(1)$ per copy. The chosen
sources have uniformly bounded degrees per copy, so their upper
limit is bounded by the source asymptotic value. Taking the
supremum on the target side proves the assertion.
\end{proof}

\begin{para}\label{guide:affine}
In the original coordinates a pair $A=(a,b)$ specifies a
position $a$ and an intercept $b$. Associate to it the affine
function $A(P)=a\cdot P+b$ on the dual plane. In
\eqref{eq:qzsector} the weight per degree at this pair is
$-b$ for extraction of a row coefficient and $b$ for evaluation
of a polynomial $x$. The two signs allow the weights to cancel
when an evaluation supplies an extra power of the row.

We call a finite nonempty list of evaluations of the same input
$x$ at pairs $A_j$ an \emph{observation by evaluations}. We associate to
this list the convex piecewise affine function
\[
             F(P)=\max_j A_j(P)=\max_j(a_j\cdot P+b_j).
\]
For a fixed direction $P$ this is the largest of the values
supplied by the list. For example, the two pairs $(O,0)$ and
$(D,-1)$ give $F(s,r)=\max(0,s-1)$. A pair $A$ lies
\emph{below} the observation if $A(P)\le F(P)$ for all $P$.
In \S\ref{sec:eprmask} we will also allow observations obtained
by decomposing the input, whose functions need not be convex.

In this section an input assigns to each element of $E$ a
polynomial in the row variables, possibly involving $S$ when
present. All polynomial identities hold for every assignment. At a finite
place we require integral coefficients and scalar operations unless
a separate bound is given. An evaluation is \emph{available} if
it is already present or can be adjoined without changing the
asymptotic value by finitely many applications of the following
rules. In using such a rule in a larger system we keep all inputs
on which its derivation depends.
\end{para}

\begin{lem}[Rules for powers]\label{lem:eprtap}
Adding an evaluation cannot decrease the asymptotic value. The following additions
leave it unchanged, also in the presence of other rows, evaluations and
a common series $\Phi$ in \eqref{eq:qzsector}.
\begin{enumerate}[(i)]
\item An evaluation at any pair below an observation by evaluations of that input.
\item An evaluation of a row at its own pair.
\item An evaluation of a linear combination at a pair common to the summands.
\item An evaluation of a product at a point common to the factors, with the sum of their intercepts.
\item An evaluation at intercept zero of a function of any ordinary index
held at the point, including a constant.
\end{enumerate}
\end{lem}

\begin{proof}
Taking degree zero at a new evaluation recovers the old
system, proving monotonicity. For (i), duplicate an evaluation
by applying in each copy the local
matrix $e_n\mapsto\sum_{i+j=n}e_i\otimes e_j$, with the
input total equal to the sum of the two desired totals and
projection on those totals afterward. The map has the required
effect because $x^{i+j}=x^ix^j$. Thus a duplicate adds nothing to
the asymptotic value. A pair dominated by
$\max A_j$ lies in the convex hull of the $A_j$ plus the
downward intercept ray. Otherwise a strictly separating normal
has nonnegative last coordinate, which can be made positive
by a small perturbation since only finitely many vertices enter.

Dividing by that coordinate gives $(P,1)$ and contradicts
domination at $P$. With all original evaluations fixed, the
asymptotic value is unchanged at every position and intercept
where the new evaluation duplicates one already present. By
joint convexity it is at most this same value throughout their
convex hull. Decreasing the intercept can only decrease the
weighted value per copy, since evaluation degrees are nonnegative.

For (ii) use $[Y^d]Y^n G=[Y^{d-n}]G$, with a negative index
interpreted as zero. More precisely, for totals $D$ on the row and $N$ on the new evaluation, if $D<N$ the sector vanishes. Otherwise at their common point send the row index $\mathbf h$ of total $D-N$ to the sum of $(\mathbf h+\mathbf n,\mathbf n)$ over the lists $\mathbf n$ of total $N$. This matrix has entries zero or one. If $b$ is the intercept, the weight $-b(D-N)$ agrees with $-bD+bN$.

For (iii), to evaluate $x+y$ at total $D$, use duplicate
evaluations at totals $a,D-a$ and the matrix with entries
\[
 \one_{\mathbf n=\mathbf i+\mathbf j}
                \prod_{\alpha=1}^{B}\binom{n_\alpha}{i_\alpha}.
\]
Summing over $0\le a\le D$ gives exactly the binomial theorem
and \cref{lem:eprsector} applies. Scalar multiples use diagonal
matrices.

For (iv), identify equal indices of duplicate evaluations of the factors. At total $D$ this means taking total $D$ on each duplicate and using the matrix $e_{\mathbf i}\otimes e_{\mathbf j}\mapsto\one_{\mathbf i=\mathbf j}e_{\mathbf i}$. The degree weight of the new list is the sum of the two old weights.

For (v), keep the ordinary index and attach the column of powers
of the value it determines. More explicitly, in the coordinate
$\mathbf n$ of total $N$ the multiplier is $\prod_a x_a^{n_a}$,
where $x_a$ is the value in copy $a$. The new weight is zero.

All these identities hold before extracting $[S^k]$. They
remain valid after adjoining other rows and evaluations and after
replacing $\Phi$. For a chain of rules first adjoin all intermediate
evaluations in order. Then forget them by taking degree zero,
keeping just the desired evaluation. The original and fully
enlarged systems have the same asymptotic value, and monotonicity
places the desired system between them.
\end{proof}

\begin{para}[Products of observations]\label{guide:infimal}
Let $F,G$ be the functions associated to the evaluations of $x,y$. For products
we use their \emph{infimal convolution}
\cite[\S5, Theorem~5.4]{Rockafellar}. Thus
\[
 (F\mathbin{\square}G)(P)=\inf_{P_1+P_2=P}\big(F(P_1)+G(P_2)\big).
\]
When finite, this is the function obtained by evaluating powers of $xy$. Indeed, let $\mathcal A,\mathcal B$ be the corresponding lists of pairs.
Minimize $a+b$ subject to $a\ge A(P_1)$, $b\ge B(P-P_1)$
for all $A\in\mathcal A,B\in\mathcal B$. The dual multipliers
sum to one in each list and their two barycenters of positions agree.

To see the signs, attach multipliers $\alpha_i,\gamma_j\ge0$ to the inequalities $A_i(P_1)-a\le0$, $B_j(P-P_1)-b\le0$. After addition to the objective the coefficients of $a,b$ are $1-\sum_i\alpha_i,1-\sum_j\gamma_j$, and the coefficient of $P_1$ is $\sum_i\alpha_i \nabla A_i-\sum_j\gamma_j\nabla B_j$. The infimum over the three free variables is finite only when all these coefficients vanish. The primal problem is feasible for every $P$. Linear programming duality
therefore gives
\[
 (F\mathbin{\square}G)(P)=\max\{u\cdot P+b_1+b_2:
   (u,b_1)\in\operatorname{conv}\mathcal A,\
   (u,b_2)\in\operatorname{conv}\mathcal B\}.
\]
The triples $(u,b_1,b_2)$ in this maximum form a compact
polytope independent of $P$, so its finitely many vertices suffice.
Each vertex gives available evaluations at $(u,b_1)$ and $(u,b_2)$
by \cref{lem:eprtap}(i), and their product gives an evaluation of
$xy$ at $(u,b_1+b_2)$ by \cref{lem:eprtap}(iv).

In particular a lower bound for
$F(P)+G(-P)$ for all $P$ supplies two evaluations with the required
intercept sum at a single point. Indeed, the common lower bound
is at most $(F\mathbin{\square}G)(0)$, and the maximum in the dual formula at
zero is attained.

A piecewise linear function is continuous and affine on a
finite polyhedral subdivision. Every such function is a finite
minimum of convex piecewise linear functions. Add sufficiently
large multiples of the absolute values of affine equations of
the hyperplanes of the subdivision. On a generic line each
negative slope jump is thereby compensated, since the gradients
on the two sides of a face differ by a multiple of its normal.
Continuity gives convexity on all lines. The sum added is a
maximum of affine functions. More explicitly, if the original
function is $f$ and the sum added is $Z=\max_i A_i$, then
$f=\min_i(f+Z-A_i)$ is the desired representation.

Here a convex piecewise linear function is the maximum of its
affine pieces on the full-dimensional cells. Indeed each such piece supports the function by convexity along every line through a point interior to the cell, and the closures of the cells cover the plane. Infimal convolution distributes over finite minima.
Finiteness at one point implies finiteness everywhere by the
Lipschitz bound, so the finite convolutions used below are again piecewise linear. Explicitly, replacing $P$ by $P+u$ changes $G(P-P_1)$ by at most $\operatorname{Lip}(G)|u|$ uniformly in $P_1$. This bounds the change of the infimum by the same quantity in either direction. Each pair of convex functions in the two minimum representations then has finite convolution, since a value $-\infty$ for any pair would force the original infimum to be $-\infty$.
\end{para}

\begin{lem}[Comparison with independent rows]\label{lem:eprmodel}
In a system $T$ let $z_i$ be inputs. Construct an independent
model $M$ with one assignment, $\Phi=1$, rows $Z_i$ at
pairs where $z_i$ can be evaluated, and evaluations of homogeneous linear
forms $L(Z)$ at pairs where $L(z)$ can be evaluated. To $M$ adjoin
fresh rows $U$ and evaluations of polynomials $Q_j(Z,U)$, obtaining
$M^+$. Make the corresponding addition with $Q_j(z,U)$ to $T$,
obtaining $T^+$. If the two model asymptotic values are finite then
\[
  \mathcal R(T^+)+\mathcal R(M)
              \le \mathcal R(T)+\mathcal R(M^+).
\]
The initial system $T$ may involve $S$.
\end{lem}

\begin{proof}
First adjoin a separate duplicate whenever a contraction uses
an available evaluation as an input. By \cref{lem:eprtap} this leaves the value and every original index unchanged, also when the
inputs are the old rows. On $T\otimes M^+$ translate the model
variables by the actual inputs. For one variable and one copy the operation is
\[
 [Z_i^n]G(Z_i+z_i)=
       \sum_{j\ge0}\binom{n+j}j z_i^j[Z_i^{n+j}]G(Z_i).
\]
Increase the input row total by the total $a$ of the extra
indices $j$ and evaluate $z_i$ at this same pair with total $a$.
The row and evaluation weights for the extra degree $a$ cancel.

The matrix joining these two blocks has
entries $\one_{\mathbf r=\mathbf n+\mathbf j}
\prod_\alpha\binom{r_\alpha}{j_\alpha}$.
If the old model evaluations have total degree $D$ and the new ones
have totals $D_j$, the sum of the extra degrees is bounded by
$D+\sum_jD_j\deg_Z Q_j$, ignoring zero polynomials. There are
only polynomially many tuples of totals since the number of
variables is fixed. By \cref{lem:eprsector} translation cannot increase the
asymptotic value. Indeed the extra evaluations of the $z_i$ are
available by hypothesis, and all the matrices act at existing
row positions. The identities hold before extracting $[S^k]$,
with the same auxiliary degree on both sides.

Restore the old model evaluations by forming
$L(Z+z)-L(z)$ and deleting $L(Z+z)$, using \cref{lem:eprtap}.
Restrict now to total $Z$-degree equal to the sum of the restored
old evaluation degrees. Homogeneity of the latter accounts for all this
degree. Each new factor in each copy must therefore contribute
its constant term in $Z$, namely the appropriate power of
$Q_j(z,U)$. These are exactly the sectors of $T^+\otimes M$
which can be nonzero, with the same degree weights. More explicitly, if $\widetilde T$ denotes the system just after restoration and deletion, the two comparisons give
\[
 \mathcal R(T^+\otimes M)\le\mathcal R(\widetilde T)
                    \le\mathcal R(T\otimes M^+).
\]
Neither independent model uses $S$, so additivity gives the inequality.
\end{proof}

\subsection{The asymptotic value of a system of linear forms}\label{sec:eprbose}

\begin{para}[A single independent row]
Take one assignment, $\Phi=1$ and no $S$. In $[Y^d]Y^n$
let the evaluation pair minus the row pair be
$A=(x,-a)$, $a>0$. In $B$ copies at common total $d$ the matrix
is the identity indexed by weak compositions of $d$, hence has
size $\binom{B+d-1}d$. For $x\ne0$ put $z=\exp(-a/|x|)$.
The asymptotic value is
\[
 F(A)=|x|\log\frac{1}{1-z}
     =\sup_{B,d}\frac{|x|}{B}\log\left(\binom{B+d-1}d z^d\right).
\]
Indeed the sum inside the logarithm over $d$ is $(1-z)^{-B}$.
After normalization the mean is $Bz/(1-z)$.

At least half the
mass lies among $O(B)$ terms by Markov's inequality, giving the
reverse bound in the limit. In fact at least half the mass has $d\le 2Bz/(1-z)$, so one of these $\lfloor2Bz/(1-z)\rfloor+1$ terms is at least $(1-z)^{-B}/(2+4Bz/(1-z))$. Its total is admissible and the logarithmic loss divided by $B$ tends to zero. For $x=0$ the identity is at a single point, hence has value zero, and the largest degree weight is zero at $d=0$. Thus $F(0,-a)=0$.
\end{para}

\begin{lem}[The measure for the degrees]\label{lem:eprmeasure}
There is a unique positive measure $\nu$ on $\R^2\setminus\{0\}$
for which
\[
     \int (x\cdot P-a)_+\,d\nu(P)=F(x,-a)\qquad(a>0).
\]
For a dilation factor $t>0$ a displayed function $f$ represents the function
$f(tP)/t$ in the original coordinates. Thus the
displayed affine function $a\cdot P+b$ corresponds to position $a$
and intercept $b/t$. The measure for integrating displayed
functions is
$\nu_t(E)=t^{-1}\nu(E/t)$. In polar coordinates $P=r(\cos\theta,\sin\theta)$, $r>0$,
put $d\Lambda=\frac{d\theta}{2}\frac{dr}{r^2}$. Then
\[
 0<\frac{d\nu_t}{d\Lambda}(P)\ \uparrow\ 1
    \quad(t\longrightarrow\infty,\ P\ne0).
\]
Off zero the image of\/ $\nu_t$ by $P\mapsto u\cdot P$ has density at most
$|u|/s^2$. For $|u|=1$ and $s_0>0$ its mass above $s_0$ is
$1/(t(e^{s_0/t}-1))\le1/s_0$.
\end{lem}

\begin{proof}
\proofidea{The one-dimensional projections determine the measure away from the origin. A Gaussian with a random variance gives the desired projections after summing over dilations. Its radial density also gives the comparison in the plane.}

\proofstep{1}{Construction from the projections}
For a unit $x$ take two distributional derivatives in $a>0$.
The second derivative of the positive part is a point mass.
Using also $-x$, the projection density off zero must be
\[
  \sum_{n\ge1}ne^{-n|s|}=\frac1{4\sinh^2(s/2)}.
\]
Conversely integrating $(s-a)_+$ term by term gives the required
logarithm. Nonunit vectors follow by scaling. Take independent
variables $E$ exponential of mean one and $G$ a standard
two-dimensional Gaussian. For $U=\sqrt{2E}\,G$ any unit
projection has characteristic function
$\mathbb E e^{-Ey^2}=(1+y^2)^{-1}$ and hence density
$e^{-|s|}/2$. Thus $\nu=2\sum_{n\ge1}\operatorname{Law}(U/n)$
works. Conditional on $E=w>0$, $U$ has planar density
$(4\pi w)^{-1}\exp(-|P|^2/(4w))$. Thus $\nu$ is absolutely
continuous. Its two coordinate projections give exponential tails,
since $|P|>r$ forces some coordinate to exceed $r/\sqrt2$ in
absolute value. The projections also imply $\int |P|^2\,d\nu<\infty$ for any candidate measure.

\proofstep{2}{Uniqueness away from the origin}
For every $y$ the integral
\[
    \int (e^{iy\cdot P}-1-iy\cdot P)\,d\nu(P)
\]
is then determined by the projections off zero. Its negative
Laplacian in $y$ is the Fourier transform of $|P|^2\nu$.
The bound $|e^{iu}-1|\le |u|$ and the second moment justify
both differentiations. Uniqueness for finite measures proves
uniqueness off the origin. Rescaling the projection gives
$1/(4t^2\sinh^2(s/(2t)))$ for a unit vector. Integration and
$\sinh y\ge y$ for $y\ge0$ give the two projection assertions.

\proofstep{3}{Comparison of densities}
For the pointwise comparison condition on $E$ to obtain the
planar density of $U$ at radius $v$,
\[
 \varphi(v)=\frac1{4\pi}\int_0^\infty
      e^{-w-v^2/(4w)}\,\frac{dw}w
        =\frac1{2\pi}\int_0^\infty e^{-v\cosh b}\,db ,
\]
by $w=(v/2)e^b$ and symmetry. The planar density of $\nu_t$ is $2t^{-3}\sum_{n\ge1}n^2\varphi(nr/t)$, whereas $d\Lambda/dP=1/(2r^3)$ for planar Lebesgue measure $dP$. Their ratio is $4h\sum_{n\ge1}(nh)^2\varphi(nh)$ with $h=r/t$. For each
$c=\cosh b$, differentiation of the geometric series twice gives
\[
 \frac{h\sum_{n\ge1}(nh)^2e^{-nhc}}
      {\int_0^\infty v^2 e^{-vc}\,dv}
     =\frac{y^3\cosh y}{\sinh^3 y},\qquad y=hc/2 .
\]
The logarithmic derivative on the right is nonpositive since
$y(3+2\sinh^2 y)-3\sinh y\cosh y$ vanishes at zero and has
derivative $4\sinh y(y\cosh y-\sinh y)\ge0$. The ratio therefore
increases to one as $h$ decreases to zero. Monotone convergence
in $b$ gives limit $4\int_0^\infty v^2\varphi(v)\,dv=1$, the last
equality following from
$\mathbb E[(U_1)_+]=2\int_0^\infty v^2\varphi(v)\,dv=1/2$.
\end{proof}

\begin{para}
In particular a fixed piecewise linear integrand vanishing near
zero and of at most linear growth has absolute integral
$O(\log(2+t))$ against $\nu_t$ for $t\ge1$. Integrate against
$\Lambda$ up to radius $t$ and use $P=tQ$ beyond $t$, where
the first moment of $\nu$ on $|Q|\ge1$ suffices.
\end{para}

\begin{thm}[Linear forms and their successive kernels]\label{thm:eprbose}
Let the $r$ rows have pairs $B_i$ and the evaluations be nonzero
homogeneous linear forms in the row variables over the base field, at pairs $A_j$. We work without the auxiliary variable $S$, with one assignment
and $\Phi=1$. Whenever the $j$-th form uses the $i$-th row require
$A_j(0)<B_i(0)$. Let $w(P)$ be the maximum basis weight among
the rows and the evaluated forms as in \S\ref{sec:qzsector}. Then
for every geometric tensor functional
\[
  \mathcal R=\int\left(w(P)-\sum_i B_i(P)\right)\,d\nu(P).
\]
This holds for the local functionals of\/ \S\ref{sec:qwlocal}
when the coefficients are integral and reduction preserves the
bases. For fixed linear forms the common value is continuous in
the positions and intercepts on the open set of strict gaps.
\end{thm}

\begin{proof}
\proofidea{The change in the maximum basis weight on adjoining a form is an integral of the change in rank. We first calculate the asymptotic value for one row. We then use a one-row comparison to bound the increase for an arbitrary insertion. Equality follows by completing the list with coordinate forms.}

\proofstep{1}{The rank formula and continuity}
At each $P$ order the forms by decreasing weight. Keep one
precisely when its restriction to the common kernel of its
predecessors is nonzero. The forms kept above any threshold
have rank equal to the codimension of the corresponding common
kernel. Integrating this rank above a floor below all weights,
then adding $r$ times the floor, proves the maximum basis
formula. Equivalently these are the independent columns giving
a nonzero squared minor in the determinant of
\S\ref{sec:qzsector}. Near zero an evaluation is spanned by rows of
strictly larger weight.

Thus the integrand vanishes there,
locally uniformly in the positions and intercepts for fixed forms.
The finite list of bases is fixed, so its maximum weight varies
continuously and grows at most linearly at infinity, locally
uniformly in these parameters. By \cref{lem:eprmeasure} this
gives continuity of the integral.

In a nonzero sector the total row and evaluation degrees agree, say
they are $d$. Each contributing monomial matches each evaluated
factor to a row it uses. A fixed strict gap $\eta>0$ therefore
bounds the total degree weight above by $-\eta d$. The dimension of each degree block is at most $\binom{B+d}{B}\le(e(1+d/B))^B$. Collapsing all blocks to $O$ and applying the bound for changes of position as we restore the original positions bounds the geometric value per copy by $C\log(2+d/B)$, with $C$ locally bounded in the positions. Thus for each sector the weighted value per copy is at most
\[
       C\log(2+d/B)-\eta d/B,
\]
and choosing all degrees zero gives value zero.

This proves finiteness and hence
continuity of the geometric asymptotic value on the open domain of strict
gaps, by convexity in the same parameters. A change of rank can
cause a jump. For example, take rows $Y_1,Y_2$ at $(O,0)$ and
evaluations $Y_1,Y_1+cY_2$ at $(D,-1)$ over $\Q$. The basis integrand
is $2(s-1)_+$ for $c\ne0$ and $(s-1)_+$ for $c=0$, where
$s=D\cdot P$. The difference of the integrals is $F(D,-1)>0$.

\proofstep{2}{Reduction of the local assertion to two geometric assertions}
We explain the local assertion for any functional $\mathfrak p$
of positive parameter $\lambda$ satisfying the local rules of
\S\ref{sec:qwlocal}. For an admissible functional the upper bound
below follows at once from \eqref{eq:localclass}. To cover all local
functionals, for $A\ne0$ define
\[
 H_{\mathfrak p}^{\infty}(A)
       =\lim_{u\to\infty}\frac{\mathfrak p(A[u])}{u},
       \qquad H_{\mathfrak p}^{\infty}(0)=-\infty .
\]
Indeed the secants from $u=0$ are nondecreasing by
\cref{lem:eprconvex}, and the movement estimate bounds their
absolute values. Their limit equals the displayed limit since
$\mathfrak p(A[0])=\lambda\log\|A\|_{v,\max}$ is finite.
This defines a geometric tensor functional on the original field.

Additivity passes to the limit. For a direct sum on $U$ the
width after dilation by $u$ is $uW(U)$, so division by $u$ gives precisely
the original rule on the divided values, including width zero.
Homogeneity follows by changing the dilation parameter. Contributions from scalars
vanish after division. Any fixed local matrix can be multiplied
by a nonzero scalar to make it integral. The result for an arbitrary
local map therefore follows from the integral rule and scalar
invariance of the limit.

At the other end of the ray the construction of
$J_{\mathfrak p}$ in the proof of \cref{lem:qwadelic} uses only
the local rules, convexity and the bound for changes of position. In particular the proof of
independence of integral lifts uses the strictly negative value at
coincidence of a nonzero difference of lifts, which holds for every
$\lambda>0$. For an integral sector $A$ we obtain
\[
 J_{\mathfrak p}(\overline A)\le \mathfrak p(A)
                              \le H_{\mathfrak p}^{\infty}(A).
\]
For the first bound the initial value is zero when $\overline A\ne0$,
and convexity bounds the right derivative by the secant to one.

The bound is automatic if $\overline A=0$. For the second bound
the initial value is nonpositive, so for dilation factor one the value is at
most the secant slope from zero, and hence at most its limit.
The zero sector is immediate. The degree weights agree on all
three sides, so the inequalities pass to asymptotic values. Once the
geometric formula has been proved on both fields, the two outside
integrals agree by preservation of the bases. This proves the local
assertion in its stated generality.

\proofstep{3}{Translating a complete list}
For a pair $A=(x,-a)$ with $a>0$, add evaluations of the entire
list including the row forms at their pairs translated by $A$.
We claim that this increases geometric asymptotic value by $rF(A)$.
For the upper bound split the enlarged configuration as the
sum of two configurations with the same forms. First let the
new pairs coincide with the original ones, which preserves the value by \cref{lem:eprtap}.

Next put the original pairs at zero and
all the new pairs at $A$. The coordinate forms supply all the other forms by linear combinations at each of the two pairs. In the second configuration we may therefore keep only the rows at zero and the translated coordinate evaluations at $A$. There remain $r$ independent copies of the single shared index. Subadditivity gives the upper bound $R_0+rF(A)$, where $R_0$ denotes the initial asymptotic value. The intermediate configurations with coincident pairs are allowed here, since their asymptotic values are evaluated by eliminating the redundant evaluations directly.

For $j=1,\dots,k$ add the lists translated by $jA$ successively
and denote the asymptotic values through these steps by $R_j$, with
$R_0$ the initial value. Apply \cref{lem:eprmodel} at step $j$
using the preceding translated list as independent model with
its translated coordinate forms as rows. The model and its
extension are common translates of the initial system and
its first extension. Translation of points preserves values
and a common change in intercepts cancels by degree balance.
More explicitly, put $z_i$ equal to the original rows as inputs. Their evaluations at the row positions translated by $(j-1)A$ are available in the preceding system, as are the old linear forms at their corresponding translates.

Use these pairs for the independent model and add the entire list at the $jA$ translates as new evaluations. The strict gaps in the model and its extension follow from $A(0)<0$, so both asymptotic values are finite. The two model asymptotic values are $R_0,R_1$ and \cref{lem:eprmodel} gives $R_j-R_{j-1}\le R_1-R_0$. Keeping just the last translated
coordinate evaluations gives $R_k\ge rF(kA)=krF(A)$. It follows that
$R_1-R_0\ge rF(A)-R_0/k$. Let $k$ tend to infinity. The
same operation increases the maximum weight pointwise by
$rA(P)_+$, since each basis element can be taken at the better
of its two pairs.

\proofstep{4}{One row and several powers}
Translate the row pair to zero. Nonzero scalar multiples can
be removed by invertible diagonal changes of coefficient bases.
Write $h$ for the maximum of zero and all the evaluation pairs. By
\cref{lem:eprtap} the asymptotic value $R(h)$ depends only on $h$ and
is monotone. It is sublinear. Indeed to form $h_1+h_2$ take all
pairwise sums of the affine pieces, including the zero piece
for each function.

In either summand separately this list merely
repeats available powers. Use subadditivity and homogeneity
in the pairs. This also covers the zero function by keeping only the row. A pair of intercept zero occurring as the zero piece is the row's own evaluation and can be dropped. For a sum $Z$ of functions $A_+$ with $A(0)<0$
the preceding calculation gives
\[
 R(h+Z)=R(h)+R(Z),\qquad R(Z)=\sum_{A_+\ {\rm in}\ Z}F(A),
\]
since adjoining a translated list replaces $h$ by
$\max(h,h+A)=h+A_+$. Positive multiples of $A_+$ are
again of this form, by scaling $A$.

To identify $R$ on all these functions, pass to the closed
upper unit hemisphere in $\R^3$ by replacing $x\cdot P+b$
by $x\cdot u+bv$, $v\ge0$. Remove the north pole. Every
function under consideration vanishes in a neighborhood of
that pole and belongs to the space $C_c$ of real continuous
compactly supported functions on the resulting space. Put
\[
    L(g)=\inf_{h-Z\ge g}\{R(h)-R(Z)\}.
\]
In this infimum $h$ ranges over the one-row functions just
described and $Z$ over the finite sums above, including the empty
sum.

We use their homogeneous extensions on the hemisphere.
The positive sets of the functions $A_+$ cover the punctured
hemisphere, since at every remaining point $u\ne0$ we can
choose $x$ parallel to $u$ with $x\cdot u>av$ for some $a>0$. Finite sums with suitable positive multiples
therefore majorize $|g|$ by compactness of its support.
If $p\ge-g$ is such a majorant then $h+p\ge Z$ for an
admissible pair, giving $R(h)-R(Z)\ge-R(p)$. Thus $L$ is
finite, monotone and sublinear by addition of admissible
pairs. It equals $R$ on functions $h_0$, since $h\ge h_0+Z$
gives $R(h)\ge R(h_0)+R(Z)$. Also $L(-Z)=-R(Z)$, since
$h-Z'\ge-Z$ implies $R(h)+R(Z)\ge R(Z')$ and $h=0,Z'=Z$
gives equality.

At a fixed $h_0$ take a linear functional dominated by $L$
and attaining $L(h_0)$ by Hahn--Banach. Indeed on the span of $h_0$ the linear prescription $ch_0\mapsto cL(h_0)$ is dominated by $L$ also for $c<0$, by $L(h_0)+L(-h_0)\ge0$. For a nonnegative $g$ the extension takes on $-g$ a value at most $L(-g)\le L(0)=0$. It is therefore positive, and agrees with $R$ on every $A_+$ by the two signed bounds.

For any fixed compact set in the punctured hemisphere a nonnegative compactly supported continuous function equal to one there bounds the absolute value of any function supported on the set and of sup norm at most one. Positivity therefore gives continuity on each such space. By the Riesz representation theorem its representing positive Radon
measure has no mass on the equator. Indeed the integral of
$(x\cdot u-av)_+$ tends to zero as $a\to\infty$ and its
equatorial contribution does not vary. Use both signs of both
coordinate vectors. Weight the measure by $v$ and push it
forward by $(u,v)\mapsto u/v$ on $v>0$. The result integrates
$(x\cdot P-a)_+$ to $F(x,-a)$, hence is $\nu$ by
\cref{lem:eprmeasure}. Since the functional was exact at
$h_0$, $R(h_0)=\int h_0\,d\nu$. This proves the formula for
one row.

\proofstep{5}{One further linear form}
Varying only the intercepts, we may by continuity first take them distinct. Write
$C_j$ for the old pairs including the rows and insert a form
$u$ at $A$. Put
\[
   g(P)=\max_{S\ {\rm spanning}\ u}\min_{j\in S} C_j(P).
\]
Here $S$ runs over the sets of old forms whose linear span contains $u$. At threshold $b$ the forms of weight at least $b$ span $u$ exactly when $b\le g(P)$. Thus their rank increases precisely for
$g(P)<b\le A(P)$, by restriction of $u$ to the old common
kernel. Thus the pointwise change in $w$ is $(A-g)_+$.

For every unordered pair of old elements take the difference
of the two affine functions in the order with negative
intercept and add its positive part to $Z$, initially zero.
Then $Z+\min_{j\in S}C_j$ is convex for every $S$. On a
generic line each downward jump at a change of minimum is
canceled by the positive part for the two functions exchanged,
and all remaining jumps from $Z$ are nonnegative. This
argument also applies to simultaneous ties by using the
two minimizing pieces on the adjacent intervals. Pass to all
lines by continuity.

Translate the lists before and after
insertion successively by these pairs. The same constants
have been added to the two asymptotic values. The observations by evaluations of the old forms now have
functions $Z+C_j$. Each affine piece of the convex
maximum representing $Z+\min_{j\in S}C_j$ lies below every
$Z+C_j$ with $j\in S$. At its pair a linear combination
therefore supplies $u$. Taking the union over $S$ gives
evaluations on $Z+g$.

Near zero the order of the old weights is fixed, so $Z+g$
is affine there and $g(0)>A(0)$ by the rows used by $u$.
Use the affine piece of $Z+g$ at zero for the row of a one-row
model, its other essential pieces (those occurring on open sets)
as old evaluations and the pieces of $Z+A$ as new evaluations.
Every other essential piece of $Z+g$ is strictly smaller at zero,
since $Z+g$ is affine near zero. The new pieces are bounded there
by $(Z+A)(0)<(Z+g)(0)$. Thus all strict gaps hold. By
\cref{lem:eprmodel} and the one-row formula the change of
asymptotic value is at most
\[
   \int\big(\max(Z+g,Z+A)-(Z+g)\big)\,d\nu
     =\int(A-g)_+\,d\nu .
\]
The resulting inequality for a single insertion holds also with tied intercepts.

Perturb all intercepts, including that of the inserted form, to be distinct while preserving every strict gap. The two asymptotic values are continuous there by the initial finiteness and convexity argument. The difference of the basis integrals converges by the common neighborhood of vanishing and the uniform linear bound. Passing to the limit proves the inequality even for repeated forms at the same pair.

\proofstep{6}{Equality at each insertion}
Thus the integral in the assertion minus the asymptotic value is nondecreasing under successive insertions, starting at zero with rows alone. After inserting the requested forms, continue
by inserting at each evaluation pair all the coordinates it uses.
Strictness persists. The original forms are now redundant
by linear combination and also in every threshold span. There
remain independent one-row systems, for which the difference
is zero. Hence it was zero at every intermediate stage.
\end{proof}

\subsection{Decompositions of an input and the increase of the asymptotic value}\label{sec:eprmask}

\begin{para}
We now allow the information about $z$ to come from evaluations
of summands. An \emph{observation of $z$ on $g$}, for a piecewise
linear function $g$, consists of finitely many identities and
observations by evaluations satisfying
\[
       z=\sum_j x_{ij}\quad\text{for every }i,\qquad
       g\le\max_i\min_j g_{ij},
\]
where $g_{ij}$ is the convex function of the available evaluations
of $x_{ij}$. Every list is nonempty. To justify a bound $g(P)$ with a single decomposition, we need
$g(P)\le g_{ij}(P)$ for every summand in that decomposition.
This gives the minimum over $j$.

If we have several decompositions
we may choose one for each $P$, giving the maximum over $i$.
This explains both extrema in the formula. For the general
representation of piecewise affine functions by maxima of minima
see \cite[Theorem~2.1]{Ovchinnikov}. In particular the sum of two
inputs observed on $g,g'$ is observed on $\min(g,g')$, by
concatenating the summands for every pair of decompositions.
Zero can be evaluated at every pair since all its positive
powers vanish.

To supply a further decomposition take convex piecewise linear
functions $f_0,\ldots,f_r$ with $f_0(0)<f_j(0)$ and $f_j$
affine near zero for $j>0$. Take new independent rows $z_j$
at the corresponding affine pairs at zero for $j>0$ and put
$z_0=z-\sum_{j>0}z_j$. For each $j$, take evaluations of $z_j$ on the
affine pieces of $f_j$ that occur on open sets. We can omit a
row's own pair by \cref{lem:eprtap}. We call these added rows and
evaluations an \emph{auxiliary decomposition}. Its function
$f=\min_j f_j$ is the function on which the identity
$z=\sum_{j=0}^r z_j$ now supplies an observation of $z$.

Every piecewise linear function can be approximated uniformly from
below by such functions. Write it as a finite minimum of convex
piecewise linear functions as above. In their representations as
maxima lower all affine intercepts by arbitrarily small generic
amounts to break ties at zero. Each maximum then has a unique
largest piece at zero, so it is affine near zero. Index the
function with smallest value there by $0$.

The independent system of these new rows and evaluations with
$z=0$ is the \emph{reference system}. Its forms are coordinates
and the negative of their sum, possibly repeated. Omit evaluations
of rows at their own pairs and evaluations of zero. Then all strict
gaps hold, and each basis determinant is $\pm1$, so every basis
persists over every field. For $r=0$ its only input is zero and
its asymptotic value is zero. The \emph{normalized increment}
on adjoining decompositions is the increase in asymptotic value
less the sum of the asymptotic values of their reference systems.
\end{para}

\begin{thm}[Bounding the increment by the change of kernels]\label{thm:eprmask}
Suppose $z$ has an observation on $g$ and $f(0)<g(0)$. For the
initial asymptotic value $R_0$, the enlarged asymptotic value $R_1$ and the
reference value $R_d$, one has
\begin{equation}\label{eq:qzmask}
 R_0+R_d\le R_1\le R_0+R_d+\int(f-g)_+\,d\nu .
\end{equation}
This holds for geometric and admissible
local functionals, whether or not the original system involves $S$. In the local case all observations and inputs must be integral.
For displayed functions with dilation factor $t$ replace $\nu$ by $\nu_t$.
\end{thm}

\begin{proof}
\proofidea{The part of full row degree gives the lower bound. To bound the remaining increase we realize the old and the new decompositions by paths with common endpoints. At each threshold the rank calculation then asks whether the endpoints are connected.}

\proofstep{1}{The term of full row degree}
In the new decomposition, require the sum of the row degrees to equal the sum of the evaluation degrees.
Indeed, in expanding powers of $z_0=z-\sum_{j>0}z_j$, each
choice of $z$ in place of a new row lowers the total degree in the
new rows by one. The required equality therefore selects precisely
the terms obtained by putting $z=0$. The resulting sectors are
products with sectors of the independent reference system. They include every nonzero sector of
that product. The reference system is independent of $S$, so additivity gives
the first inequality.

\proofstep{2}{The graph of the old observations}
For the second inequality draw one oriented path between
two terminals for each decomposition, with disjoint internal
vertices. Each summand has an edge, with parallel versions for
the affine pieces of $g_{ij}$. Assign a value to each vertex, up to addition of a common
constant. The edge forms are successive differences of these values. The
actual values satisfy these relations by taking partial sums
along each path, ending at the common value $z$. The kernel
for any sublist consists of functions on the vertices constant on each
connected component modulo the overall constant.

A tree
therefore supplies coordinates and all edge differences
are sums along tree paths with coefficients $0,\pm1$.
The bases are exactly spanning trees over every field. In detail, with $v_0$ vertices and $c_0$ connected components the common kernel has dimension $c_0-1$ and the rank is $v_0-c_0$. A full list of $v_0-1$ independent edges must therefore connect all vertices, and conversely every tree has this rank.

Lower the old intercepts by arbitrarily small amounts to
make them distinct. For each summand take the maximum over the
parallel edges, then the minimum over the summands of each path,
then the maximum over the paths. Denote this function by $g_*$. We
may keep $g_*(0)>f(0)$ because the unperturbed maximum dominates $g$. Use the edges of a spanning tree
of maximum total intercept as rows and the rest as evaluations.
A nontree edge has smaller intercept than every edge of the
tree path between its ends, by exchanging one edge. Thus all
strict gaps hold. Replacing the edges in a path attaining
$g_*(0)$ by their tree paths also shows that every edge
of the terminal tree path has intercept $>f(0)$.

\proofstep{3}{The added path}
Add a further path for $f_0,\ldots,f_r$, again using parallel
edges for the affine pieces of each function. Extend
the tree by the $r$ row edges. The missing edge represents
the old terminal difference minus the sum of the new rows.
Its intercepts are strictly below those of all rows it uses.
All parallel evaluations on the other new edges also have the
required strict gaps. We have exactly the extension of an
independent model in \cref{lem:eprmodel}, since each old
edge difference is available at its indicated pair. The
actual increase is at most the model increase.

\proofstep{4}{Comparison of the two systems}
Compare the extended model with the old one times the
independent reference system. Their row terms in \cref{thm:eprbose} agree.
For the reference system identify the endpoints of the new path and
take this cycle independently. At each $P$ and threshold $b$
keep only edges of weight at least $b$, counting parallel
versions once. A proper subset of the new path is a forest
with each component meeting at most one old terminal. It
adds the same rank on either side, also after identification
of the endpoints. A complete path adds one extra condition
precisely when the old terminals were disconnected.

This
includes a path with one edge, which becomes a loop in the
reference system. The old terminals are connected precisely when $b\le g_*(P)$,
and the new path is complete precisely when $b\le f(P)$. The
rank difference is therefore $\one_{g_*(P)<b\le f(P)}$. Integrating over $b$ gives
$(f-g_*)_+$ since the ranks agree below all the weights.
Now apply \cref{thm:eprbose} and let the perturbations tend to zero. The old and extended tree systems may vary with the perturbation, but their difference after subtracting the reference system is precisely the integral just computed. The actual system and its enlargement are fixed. The $g_*$ converge uniformly to a function dominating $g$,
the positive parts vanish in a common neighborhood of zero
and they have at most linear growth with a uniform constant.
Dominated convergence gives the result.
\end{proof}

\begin{cor}[The envelope of the observations]\label{cor:eprenvelope}
Start with a system of finite asymptotic value in which one input
has an observation on $g$.
Let two families of decompositions on this input have normalized
increments $C_i$ and let $E_i$ be the maximum of\/ $g$ and all
functions associated to family $i$. We call this maximum the \emph{envelope}
of the observations. Suppose every added function is strictly
below $g$ at zero. Then
\[
             C_1-C_2\le\int(E_1-E_2)_+\,d\nu .
\]
In particular equal envelopes give equal increments. For several
inputs sum the right sides over the inputs.
\end{cor}

\begin{proof}
Use disjoint new rows and adjoin both families. The lower
bound of \cref{thm:eprmask} gives a normalized increment at
least $C_1$. Starting instead with family two, use the current
envelope as the available observation after each addition. The upper
bounds telescope inside the integral to
$\max(E_1,E_2)-E_2$. The same argument keeps a separate
envelope for each input.
\end{proof}

\begin{lem}[From powers back to one basis index]\label{lem:eprfrobenius}
In this lemma only, let $\ell$ denote a prime in place of the logarithmic period. Let $z$ be an $\F_\ell$-valued function of the assignment,
in characteristic $\ell$. In a system of finite
geometric asymptotic value let $z$ have an evaluation at $(O,0)$ and an observation
on $F$ with dilation factor $t$. Put $s=D\cdot P$ and let $S$ be a compact
subset of\/ $(0,\infty)$ with $\bigcup_{j\in\Z}\ell^jS=(0,\infty)$.
Here $S$ denotes a set of real numbers, unrelated to the auxiliary
variable of\/ \eqref{eq:qzsector}.
If\/ $F(P)\ge vs$ for $s\in S$, $v>0$, adjoining an ordinary index at $vD$ whose basis vector records
the value of\/ $z$ increases the asymptotic value by at most $C(\ell-1)/t$ for any
$C>v\max S$.
\end{lem}

\begin{proof}
In characteristic $\ell$ a decomposition raises to its
$\ell$-th power termwise and $z^\ell=z$. At a given point
the product rule for powers multiplies the intercept by $\ell$.
Thus the new observation is $\ell F(P/\ell)$, and iteration gives
the positive dilates. They cover $s>\max S$ and finitely many
suffice up to any fixed cutoff, since $\min S>0$. The
affine function $vs-C$ lies below zero on $s\le\max S$.
Apply \cref{thm:eprmask} for this single evaluation with the maximum
of zero and the finitely many dilates as old observation. Only the
tail above the cutoff can contribute, by at most $vs$ there.
At fixed $t$ the tail integral tends to zero, so adding the
evaluation leaves the asymptotic value unchanged.

The columns $(1,z,\dots,z^{\ell-1})^{\rm t}$ for the possible
field elements are independent by the Vandermonde determinant.
A local linear map therefore recovers their basis vectors. Concretely, at the point $vD$ project to $0\le n_a<\ell$ in every copy, and apply the inverse of the matrix $(\gamma^n)_{0\le n<\ell,\ \gamma\in\F_\ell}$ in each copy. Although this inverse is applied to each prescribed total separately, the sum of the images over those totals is its action on the full power list.
In $B$ copies the powers used have at most $1+B(\ell-1)$
different totals. Keep all lists inside each total and sum
their images. At total $d$ the power indices have weight $-Cd/t$. Since
$d\le B(\ell-1)$, the difference between the target and source
degree weights is at most $BC(\ell-1)/t$,
so \cref{lem:eprsector} gives the bound. Forgetting the
basis index proves nonnegativity.
\end{proof}

\section{How Frobenius lowers the intercept for a power}\label{sec:qwphase}

\begin{para}[The model on a curve]
Why should we multiply the surplus by $m$? In the proof of
Stepanov \cite{Stepanov}, as simplified by Bombieri
\cite{BombieriCurve}, one constructs a nonzero rational function
which vanishes to high order at the points to be counted. If the
order is at least $m$ at each of these points, then $m$ times
their number is at most the degree of the divisor of poles. On
the affine line the polynomial $(X^q-X)^m$ illustrates both
requirements. At every element of $\F_q$ its order of vanishing
is $m$, since $X^q-X$ has derivative $-1$. Its only pole on the
projective line has order $qm$. On a general curve the difficulty
is to obtain high multiplicity with a small pole divisor while
keeping the function nonzero.

Over $\Q$ there is a first analog. If a nonzero integer is
divisible by $p^m$ at each of a finite set of primes, then
$m$ times the sum of their logarithms is bounded by the logarithm
of its absolute value. The construction of \cite{ERH} replaces
the integer by a tensor. It uses Frobenius at $p$ to impose
successive linear conditions and the adelic comparison to sum
their contributions over the primes. The analog of proving
nonvanishing is to show that the last restriction makes a strictly
positive contribution after all the preceding ones are accounted
for. This is the role of the lower bound in \cref{prop:esassembly}.
\end{para}

\subsection{Vanishing along a graph}

We follow the construction of the certificates and the local argument of
\cite[Definition~9.1, Theorem~9.2, Lemma~9.3 and Corollary~9.4]{ERH}.
For the lower bound on the coefficients see in particular
\cite[\S9.2, following (9.5)]{ERH}. We give the equality at the
degrees $p^2r$ and check below what happens on lifting the graph.

\begin{para}
In \eqref{eq:qzsector} the exponent of the auxiliary variable $S$
will count multiplicities on the last row of the determinant.
We shall estimate the contribution of each unit of multiplicity
at a finite place. To do so we determine the exact valuations
of a subsequence of the coefficients of Dwork's splitting function.

Fix a number field, a place $v$ above $p$, and $1\le m<p$. Write
$v_p(p)=1$, $|a|_v=p^{-v_p(a)}$ and let $R_v$ be the valuation
ring in the field. All polynomials and formal series $\Phi$ have integral
coefficients at this place, including the expressions used in
intermediate operations. A congruence modulo $p$ means membership of
the difference in $pR_v$ coefficient by coefficient. This condition
persists after extending the place. At a ramified place it can be
stronger than congruence in the residue field.

We use the dilation factor $t$ of \S\ref{sec:eprbose}. A displayed
function $L$ corresponds to $L(tP)/t$ in the original coordinates.
In particular the displayed pair $(a,b)$ for $P\mapsto a\cdot P+b$
specifies position $a$ and weight $b/t$ per evaluation degree
or $-b/t$ per row degree. Its \emph{dual pair} is $(a,-b)$.

Here an input is a polynomial in the row variables for each
assignment. We call an observation \emph{actual} if it is given
by identities as in \S\ref{sec:eprmask} using available evaluations,
including those supplied by indices held at the indicated positions
and by \cref{lem:eprtap}. In particular, an observation by evaluations
on $K$ means that the input itself can be evaluated at a finite
list of pairs whose maximum is $K$. Such a $K$ is convex. All these
observations remain available when the series $\Phi$ changes.
\end{para}

\begin{para}[The local equation of the graph]
To see where the Frobenius congruence enters, first take a smooth curve over $\F_q$ and an $\F_q$-rational point $x$. Choose a parameter defined over $\F_q$ and use it on both factors, writing $u,v'$ for the two parameters. On the completed local ring at $(x,x)$ the graph of the $q$-power Frobenius has restriction
\[
 \F_q[[u,v']]\longrightarrow\F_q[[u]],\qquad
       u\longmapsto u,\quad v'\longmapsto u^q .
\]
Substitute $w=v'-u^q$ as new second parameter. The kernel of restriction to the graph is $(w)$, and the kernel of restriction to order $j$ along the graph is $(w^j)$.

An ordinary monomial $u^a(v')^b$ has order $a+qb$ on the graph. For $0\le a<q$ these orders are distinct for distinct pairs $(a,b)$, by reduction modulo $q$. Thus even the elementary local calculation distinguishes the order normal to the graph from the order of a surviving section at a point of the graph.

In the number field application take $K/\Q$ Galois and an unramified place $v$ above $p$ with arithmetic Frobenius $h^{-1}$. For the integral assignment function $z$ put $x=h(z)$ value by value. Frobenius acts on the residue field by the $p$-th power, so $x^p\equiv h^{-1}(x)=z$ modulo the maximal ideal of $R_v$. Unramifiedness makes this ideal $pR_v$. This is the equation of a Frobenius graph in the special fiber. The additive relation between orders under multiplication is a separate matter. We need a rule for multiplying two expressions with such observations and measuring the resulting gain in characteristic zero. The next five rules specify finite constructions, and \cref{prop:qwlift} proves the numerical inequality they imply.
\end{para}

\begin{para}[Certificates of multiplicity]\label{par:qwcert}
In a system initially without the variable $S$, a \emph{certificate at level $n$}
for $x$ on $L$, $1\le n\le m$, is a finite derivation by the
following rules. We call $L$ the function certified at this level.
It is a continuous piecewise linear function with finitely many
pieces. Rule (i) starts with actual observations. The subsequent
rules can give a certified lower bound even when the corresponding
evaluations are unavailable. All displayed infimal convolutions
must be finite.
\begin{enumerate}[(i)]
\item An actual observation on $L$ certifies $L$ at every level.

If
$x\in pR_v$ coefficientwise, any $L$ is allowed at every level.
\item If $x^p\equiv z\bmod p$ and $z$ has an actual observation on $M$,
then $x$ has level one on $P\mapsto M(pP)/p$.
\item At a fixed level use the minimum for a sum of inputs.
For the same input one may take a maximum or decrease a function.
\item If $x$ has level $a$ on $L_x$ and $y$ has an observation by evaluations
on $K_y$, then $xy$ has level $a$ on $L_x\mathbin{\square}K_y$.
\item If in addition $y$ has level $b$ on $L_y$ and $x$ has an observation
by evaluations on $K_x$, and $a+b\le m$, then $xy$ has level $a+b$ on
\begin{equation}\label{eq:qwproduct}
  \min\big\{(L_x\mathbin{\square}K_y)(P),\ (K_x\mathbin{\square}L_y)(P),\ K_x(0)+K_y(P)\big\}.
\end{equation}
The rule may also be applied in the opposite order.
\end{enumerate}
The third term in \eqref{eq:qwproduct} will ensure the strict
inequality at zero needed for two auxiliary rows. This term is
responsible for the exception at the origin in the spectral test.

Every certified lower bound remains valid at a smaller positive level.
Induct on the derivation. In (v), if one factor suffices, use
(iv) at the requested level and decrease the resulting function.
Otherwise write the requested level as a sum of two positive
integers bounded by $a,b$, respectively, and use (v).
The other steps preserve the assertion directly. Multiplication
by an integral scalar preserves certificates by (iv), since the
scalar is available by evaluations on $C\|P\|_\infty$ and convolution
with this function fixes $L$ for $C$ at least its Lipschitz
constant in the sup norm.
\end{para}

\begin{para}
Before choosing the local functional, enlarge the number field
if necessary to contain $\pi$ with $\pi^{p-1}=-p$ and choose a
place above $v$. Take $c>0$ fixed and put
\[
 d_p=\frac{p-1}{p^2},\qquad
 \lambda=\frac ct,\qquad \beta=c\,d_p\log p,\qquad
 e(Z)=\exp(\pi Z),\qquad c_j=\frac{\pi^j}{j!}.
\]
The following bounds depend only on $p$ with this normalization. We may check valuations in the completion. The auxiliary series used to obtain valuation bounds need not be coefficients of local maps. Every matrix actually used over the number field will have entries in the chosen extension.

Here $\mathfrak p$ denotes any admissible local functional at the
extended place with parameter $\lambda$. Thus for every nonzero
coefficient array $T$ we have
$\mathfrak p(T)\le H(T)+\lambda\log\|T\|_{v,\max}$.
All exponentials below are formal series. Legendre's formula gives
\[
       v_p(c_j)=\frac{s_p(j)}{p-1},
\]
where $s_p(j)$ denotes the sum of the base-$p$ digits of $j$. Indeed there are $\lfloor j/p^a\rfloor$ multiples of $p^a$ among $1,\dots,j$. If $j=\sum_i j_ip^i$, summing these counts gives
\[
 v_p(j!)=\sum_{a\ge1}\lfloor j/p^a\rfloor
  =\sum_i j_i\frac{p^i-1}{p-1}
  =\frac{j-s_p(j)}{p-1}.
\]
Subtract this from $jv_p(\pi)=j/(p-1)$.
In particular $e(Z)$ is integral, but its coefficients at
$j=p^a$ have bounded valuation. The situation changes upon
subtracting the Frobenius power in its argument.
\end{para}

\subsection{The exponential series and its coefficients}

\begin{lem}[The exact slope for one exponential series]\label{lem:qwsharp}
For $\theta_p(Z)=e(Z-Z^p)$ one has
\begin{equation}\label{eq:qwsharp}
 \begin{aligned}
 v_p\big([Z^k]\theta_p(Z)\big)&\ge k d_p && (k\ge0),\\
 v_p\big([Z^{p^2r}]\theta_p(Z)\big)
             &= r(p-1)+\frac{s_p(r)}{p-1} && (r\ge0).
 \end{aligned}
\end{equation}
Consequently $d_p$ is the largest uniform linear lower bound per
degree for these valuations.
\end{lem}

\begin{proof}
\proofidea{The Artin--Hasse exponential separates the integral coefficients from those for which we need a valuation estimate. In degree $p^2r$ one choice of terms has strictly smaller valuation than all the others. This also determines the optimal slope.}

\proofstep{1}{The integral factor}
Write $\mu_{\rm ar}$ for the arithmetic M\"obius function.
The Artin--Hasse identity is
\[
 E_p(T)=\exp\left(\sum_{j\ge0}\frac{T^{p^j}}{p^j}\right)
       =\prod_{\substack{h\ge1\\p\nmid h}}
                     (1-T^h)^{-\mu_{\rm ar}(h)/h}.
\]
Indeed the coefficient at $T^n$ in the logarithm of the product
is $n^{-1}\sum_{h\mid n,\ p\nmid h}\mu_{\rm ar}(h)$, equal to
$1/n$ for a power of $p$ and zero otherwise. Each exponent in the
product is a $p$-adic integer. Its binomial coefficients are
$p$-adic integers by polynomial continuity and approximation by
nonnegative integers. The product is coefficientwise finite, so
$E_p(T)\in\Z_p[[T]]$.

\proofstep{2}{A lower bound in every degree}
Since $\pi^p/p=-\pi$, Dwork's splitting function has the expansion
\[
 \theta_p(Z)= E_p(\pi Z)
        \prod_{j\ge2}\exp\left(-\frac{(\pi Z)^{p^j}}{p^j}\right).
\]
From the first factor, degree $d$ has valuation at least
$d/(p-1)$. In factor $j\ge2$, degree $p^ju_j$ has valuation
exactly
\[
 u_j\left(\frac{p^j-1}{p-1}-j\right)
       +\frac{s_p(u_j)}{p-1}.
\]
The difference $D_j=(p^j-1)/(p-1)-j-p^j d_p$ satisfies $D_2=0$
and $D_{j+1}-D_j=(2p-1)p^{j-2}-1>0$ for $j\ge2$.
Adding the bounds proves the first inequality, since $1/(p-1)>d_p$ and the valuation of a finite sum is at least the least of the valuations of its summands. Each given degree uses only finitely many of the displayed factors.

\proofstep{3}{The unique term of least valuation}
In total degree $p^2 r$ the term selected from $E_p(\pi Z)$ must
have degree $p^2 b$. Thus
\[
      r=b+\sum_{j\ge2}p^{j-2}u_j,\qquad
      s_p(r)\le s_p(b)+\sum_{j\ge2}s_p(u_j)
\]
by the effect of carries on the digit sum. Above the linear
bound $p^2 r d_p$, the valuation of this product term is at least
\[
 \left(2+\frac1{p-1}\right)b
     +\sum_{j\ge2}\left(D_j u_j+\frac{s_p(u_j)}{p-1}\right).
\]
This strictly exceeds $s_p(r)/(p-1)$ if $b>0$ or if any
$u_j>0$ with $j\ge3$. Indeed $s_p(b)\le b$ and all $D_j$ with $j\ge3$ are positive. The unique remaining choice is $u_2=r$
with the other factors constant. Its valuation is exactly the
one asserted, so its contribution cannot cancel.

For $r=p^a$
the valuation divided by $p^2r$ is
$d_p+1/(p^2r(p-1))$, tending to $d_p$. This proves sharpness. This last
claim concerns the individual series, leaving open any improvement
from comparing several exponential series together. In particular, the orders at the multiples of $p^2$ explain why replacing $d_p$ by $1/p$ in a bound valid for every degree would fail. The arithmetic weight actually available in this comparison is
\[
 d_p\log p=\left(\frac1p-\frac1{p^2}\right)\log p .
\]
This is why the prime count in \eqref{eq:esbands} was made with $d_p$.
\end{proof}

\geomstep{geom:lift}{A lift of the equation of the graph}
There is a small point about using the graph in mixed characteristic.
The equation on the special fiber is exact, whereas its lift may
have a nonzero error. Let $x,z$ be integral, $v_p(x)=0$ and
$x^p-z\in pR_v$. We claim that the two statements of \eqref{eq:qwsharp}
hold with $\theta_p(Z)$ replaced by $e(xZ-zZ^p)$. Factor
\[
       e(xZ-zZ^p)=\theta_p(xZ)\,e\big((x^p-z)Z^p\big).
\]
The second factor in degree $pj$ has valuation at least
$j+s_p(j)/(p-1)$. This exceeds $pj d_p$ for $j>0$, so the
linear bound follows by multiplication.

For equality in degree
$p^2 r$, use the expansion of the preceding proof. If the degree
from $E_p(\pi x Z)$ is $a$, then
\[
 p^2r=a+pj+\sum_{i\ge2}p^i u_i .
\]
In particular $a=pb$ for an integer $b\ge0$. Dividing by $p$ and
using subadditivity of digit sums gives
\[
 s_p(r)=s_p(pr)\le s_p(b)+s_p(j)+\sum_{i\ge2}s_p(u_i).
\]
The excess of the valuation of this term over $p^2r d_p$ is at least
\[
 \frac{2p-1}{p(p-1)}b+\frac{j}{p}+\frac{s_p(j)}{p-1}
       +\sum_{i\ge2}\left(D_i u_i+\frac{s_p(u_i)}{p-1}\right).
\]
For $b>0$ the first term is strictly greater than $s_p(b)/(p-1)$.
The whole excess is therefore strictly greater than $s_p(r)/(p-1)$
unless $b=j=0$, $u_i=0$ for $i\ge3$.

The sole remaining term
has $u_2=r$ and the unit $x$ leaves its valuation unchanged.
This proves the claim. Vanishing of the graph equation modulo $p$
thus gives the same sharp slope for a single unit as the exact
equation. For general integral $x$ only the lower bound is needed
and follows from the factorization.

At a ramified place the graph equation in the residue field alone
can give too little vanishing. For example take $p=3$, $\pi^2=-3$,
$x=1$ and $z=1-\pi$. Then $x^3-z=\pi$ vanishes in the residue field
but has valuation $1/2$. We have
\[
    e\big(Z-(1-\pi)Z^3\big)=\theta_3(Z)\exp(-3Z^3).
\]
In degree $27$ the term from $(-3)^9/9!$ has valuation $9-4=5$.
For $0\le j<9$ the contribution from $(-3)^j/j!$ has valuation at least
\[
 (27-3j)\frac{2}{9}+j-\lfloor j/3\rfloor
       =6+j/3-\lfloor j/3\rfloor\ge6
\]
by \cref{lem:qwsharp}. Thus the valuation is $5<27d_3$.
This explains the condition $x^p-z\in pR_v$ in the certificate
calculation. We now pass from one exponential series to a joint estimate for
several coefficient rows.

\subsection{The local estimate for the coefficient rows}

\begin{prop}[Lowering the intercepts of coefficient rows]\label{prop:qwlift}
Start with a nonzero integral system of finite geometric
asymptotic value, initially without $S$. For each of finitely many inputs $x$ with an evaluation at
$(O,0)$ adjoin a decomposition
\[
 [Y^{\mathbf r}]\left(x-\sum_{i=1}^s Y_i\right)^d,\qquad
 F=\min_{0\le i\le s}A_i,\qquad
 A_0(0)<0,\quad A_0(0)<A_i(0)\quad(i>0).
\]
The $A_i$ are affine, $A_0$ gives the evaluation pair and $A_i$ for $i>0$
the pairs for the rows used only in this decomposition. Inputs may be repeated. For each decomposition
assume a certificate in the starting system for $x$ at level $n$ on
$L$ with $\inf_P(L(P)-F(P))>0$. Write $+$ for the enlarged system.
Form $-$ by lowering all intercepts of each new decomposition by its own
$n\beta$. Then
\begin{equation}\label{eq:qwlift}
       \mathcal R_{\mathfrak p}(+)
                \le\mathcal R_H(-)+O\left(\frac{\log(2+t)}t\right),
\end{equation}
uniformly in $\mathfrak p$ for fixed systems, certificates and $c$.
\end{prop}

\begin{proof}
\proofidea{A single variable $S$ keeps track of the change in degree when the intercepts are lowered. After interchanging coefficients and evaluations we can follow each certificate back to its initial observations. For the product rule two new rows separate the two multiplicities. The valuation of the coefficient of $S^k$ gives the required comparison of weights. The auxiliary pairs contribute the error in \eqref{eq:qwlift}.}

\proofstep{1}{Recording the degree in one variable}
In the lowered system replace $x$ in each new decomposition by $S^nx$.
Use the same auxiliary variable $S$ throughout. For a nonzero
sector of \eqref{eq:qzsector} the only possible degree in $S$ is
\[
       k=\sum_{\text{decompositions}}n\left(d-\sum_i r_i\right),
       \qquad d\ge\sum_i r_i\quad\hbox{in each decomposition},
\]
where we now use totals over the $B$ copies. Indeed each factor
of a private row can come only from that decomposition's evaluation and every
other factor contributes its level to $k$. The sector at this
degree has unchanged coefficients. Lowering subtracts $n\beta/t$
for each evaluation degree and adds $n\beta/t$ for each row degree.

The total change in degree weight is therefore $-k\beta/t$.
Giving $S$ weight $\beta/t$ per degree restores the original
total. Thus, on this one system with $S$, the local comparison
uses weight $\beta/t$ for $S$ and the geometric comparison uses
weight zero. In the reference system, where $x=0$,
the row and evaluation totals coincide and no lowering changes its
asymptotic value.

\proofstep{2}{Exchanging coefficients and powers}
Replace each evaluation in the decomposition by a row $U$ at its dual pair, and its rows
by evaluations of $-U$ at their dual pairs, using a private $U$ for each
decomposition. Multiply the series $\Phi$ by $e(S^nxU)$. With individual degrees,
the identity giving this exchange is
\begin{equation}\label{eq:qwexchange}
 [U^d]e(S^nxU)(-U)^{\sum_i r_i}
  =\frac{c_d}{\prod_i c_{r_i}}\,
        [Y^{\mathbf r}]\left(S^nx-\sum_iY_i\right)^d.
\end{equation}
Indeed both sides vanish for $j=d-\sum_i r_i<0$ and otherwise
equal $(-1)^{\sum_i r_i}c_j S^{nj}x^j$. In the nonnegative case the factorials cancel by
\[
 \frac{c_d}{\prod_i c_{r_i}}\cdot\frac{d!}{j!\prod_i r_i!}
      =\frac{\pi^{d-\sum_i r_i}}{j!}.
\]
The dual pairs preserve the degree weights. An evaluation at
intercept $b$ and a row at intercept $-b$ both have weight $b/t$
per degree. The multiplier separates into invertible
diagonal maps on the individual degree blocks, even after the
common coefficient extraction. Thus $H$ is unchanged.

For an index of total degree $D_i$ the valuation of any of its
diagonal multipliers or their inverses is bounded in absolute
value by $O_p(B\log(1+D_i/B))$, since $s_p(j)\ll_p\log(1+j)$
and the logarithm is concave. Factor an entry of largest absolute
value out of each diagonal map. The remaining map is integral.
Applying the scalar rule and monotonicity in both directions
bounds the change in local value per copy. To see this directly, let $M_i$ denote the diagonal map at one index with entries $\prod_a c_{d_a}$ or their inverses. With $L_i=\max_{\mathbf d}\log |(M_i)_{\mathbf d,\mathbf d}|_v$,
\[
 \mathfrak p\big((\otimes_i M_i)T\big)-\mathfrak p(T)
    \le\lambda\sum_i L_i,\qquad
 L_i\le\frac{\log p}{p-1}\max_{\sum_a d_a=D_i}\sum_a s_p(d_a).
\]
The same estimate with the inverses gives an absolute bound. As $s_p(d)\le C'_p\log(1+d)$ for all $d\ge0$, division by $B$ gives the bound
\begin{equation}\label{eq:qwdiag}
             C_p\lambda\sum_i\log(1+D_i/B).
\end{equation}

We need this bound only near the local optimum before the exchange.
The starting local asymptotic value is finite by integrality and the upper
bound by $H$ on integral sectors, with a finite lower bound from
a nonzero sector. In the system $+$ before introducing $S$, raise the intercepts
of all new evaluations by a fixed small $\epsilon>0$ preserving the strict
inequalities. By \cref{thm:eprmask} applied with the zero observation,
and by \cref{thm:eprbose} for the reference systems, the perturbed local
asymptotic value exceeds the starting local asymptotic value by at most
$C\log(2+t)$. Indeed all the integrands vanish on a fixed ball at
zero and have at most linear growth, so the estimate following
\cref{lem:eprmeasure} applies.

Taking degrees zero shows that the
original $+$ asymptotic value is at least the starting one. By repetition before introducing $S$, each sector's weighted
value per copy is bounded above by the corresponding asymptotic
value. A sector whose weighted value per copy is within $1$ of
$\mathcal R_{\mathfrak p}(+)$ gains exactly
$\epsilon\sum d/(tB)$ under the perturbation. Hence
\[
             \frac{\epsilon}{t B}\sum_{\text{decompositions}} d
                          \le 1+C\log(2+t).
\]
The new row totals are bounded by the corresponding evaluation
totals. Thus $D_i/B=O(t\log(2+t))$ for every index in
\eqref{eq:qwdiag}, and that error is $O(t^{-1}\log(2+t))$.

Fix $t$ and take a sector of $+$ whose weighted value per copy
is within $\eta\in(0,1)$ of the supremum. Repeat it before
introducing $S$. The resulting sectors satisfy the same lower
bound and have the same degrees per copy. The formula for $k$
above now gives an admissible sequence of auxiliary degrees.
Apply the diagonal estimates along this sequence, then let
$\eta$ decrease to zero. The original local asymptotic value is
at most the local asymptotic value after exchange plus
$O(t^{-1}\log(2+t))$. This argument uses repetition only in the
system before introducing $S$.

\proofstep{3}{The divisibility required of the final series}
After the exchange, $S$ occurs only in $\Phi$. We shall transform
this series until it satisfies
\begin{equation}\label{eq:qwjet}
       v_p\big(\text{each coefficient of }[S^k]\Phi\big)\ge k d_p
                      \qquad(k\ge0).
\end{equation}
For example, modulo $S^{K+1}$ this means that the coefficients
in the other variables belong to the filtered ring
\[
       \bigoplus_{k=0}^K\mathfrak p_v^{\lceil e_v k d_p\rceil} S^k
                 \ \subset\ R_v[S]/(S^{K+1}),
\]
where $\mathfrak p_v$ is the maximal ideal and $e_v$ the ramification
index. Orders add, so multiplication preserves the condition.
Integral evaluations independent of $S$, products over copies, summation
and extraction of rows preserve it as well.

A final sector $T$ at
degree $k$ therefore satisfies
\[
 \mathfrak p(T)+k\beta/t
     \le H(T)+\lambda\log\|T\|_{v,\max}+k\beta/t\le H(T).
\]
The coefficientwise divisibility here is for the transformed
system. We return to the original system by comparing asymptotic values.
The filtration has an elementary geometric description. Its coefficient of $S^k$ vanishes along the special fiber to order at least $\lceil e_v k d_p\rceil$. The inclusion under multiplication follows from
\[
   \lceil e_v k d_p\rceil+\lceil e_v j d_p\rceil
                            \ge \lceil e_v(k+j)d_p\rceil.
\]
This is the precise place where a formal degree becomes a lower bound for an order of vanishing. The comparison on the original system keeps the bound on its functional. It gives no such assertion about the valuation of each entry of the original system.

\proofstep{4}{Following the certificate backward}
The condition on an exponential factor $e(S^nx\eta)$ is that $x$ have a
level-$n$ certificate on $L$, and $\eta$ an observation by evaluations on $G$
with
\begin{equation}\label{eq:qwtestphase}
                  \inf_P\{L(P)+G(-P)\}>n\beta .
\end{equation}
Initially $\eta=U$ and $G(P)=-F(-P)+n\beta$ by the dual pairs,
including the row's own evaluation. The affine functions for
the lowered pairs are $A_i(P)-n\beta$, and those for their dual
pairs are $-A_i(-P)+n\beta$. The maximum of the latter is $-F(-P)+n\beta$. Thus the strict gap is exactly our hypothesis. Throughout the reductions, inputs in certificates
are independent of $S$. In translating rows we shall temporarily
use evaluations involving $S$ and then restore them.

For a sum of inputs, write the exponential as the product of the
exponentials for the summands. The minimum rule gives \eqref{eq:qwtestphase} for
each one. If a function was decreased we may return to the larger
function. For $L=\max_i L_i$ write the margin in
\eqref{eq:qwtestphase} as $\omega>0$ and choose
$0<\delta<\omega/2$. Express each function
$n\beta-L_i(-P)+\delta$ as a finite minimum of convex piecewise
linear functions as in \S\ref{sec:eprpressure}. Perturb the
affine intercepts in their maxima by less than $\delta/2$ to
make each convex function have a unique highest piece at zero
and make the smallest of all these functions there unique.

Write
$B_{ih}$ for the perturbed convex functions coming from $L_i$.
Their minimum is at most $G-\omega+3\delta/2$, while each
$B_{ih}(P)$ exceeds $n\beta-L_i(-P)$ by at least $\delta/2$.
The first bound follows from \eqref{eq:qwtestphase} with
$L=\max_i L_i$ by replacing $P$ by $-P$.

Adjoin the auxiliary decomposition of $\eta$ for these functions,
writing $\eta=\sum_{i,h}\eta_{ih}$ with evaluations of $\eta_{ih}$
on $B_{ih}$. Since the minimum lies strictly below $G$, the
decomposition adds just its reference value to each system by
\cref{thm:eprmask}, the same on both sides by \cref{thm:eprbose}.
We now have the separate tests
\[
 e(S^nx\eta)=\prod_{i,h}e(S^nx\eta_{ih}),\qquad
 L_i(P)+B_{ih}(-P)\ge n\beta+\delta/2.
\]
All factorizations are identities in formal power series by the binomial theorem. The auxiliary decomposition used here is independent of $S$.

\proofstep{5}{An observation by evaluations}
If $x$ has an actual observation by evaluations on $L$, the dual formula for
infimal convolution in \S\ref{sec:eprpressure}, at zero, gives
evaluations of $x,\eta$ at the same point with intercept sum $>n\beta$.
Adjoin the redundant product evaluation there by \cref{lem:eprtap}.
For either sign we can multiply $\Phi$ by $e(\pm S^nx\eta)$
without changing the asymptotic value. In fact for the target coefficient
$[S^k]$ use source degree $k-nj$ and total $j$ on this evaluation,
$0\le j\le\lfloor k/n\rfloor$. This is the coefficient formula for the product over all $B$ copies of the additional exponential factors, where $j$ is the sum of the individual exponential degrees.

The local contraction on the degree lists of total $j$ has entries
\[
           \prod_{h=1}^B\frac{(\pm\pi)^{r_h}}{r_h!},
             \qquad\sum_h r_h=j .
\]
These entries are integral. If the intercept of the product evaluation is $b_0>n\beta$, then for $S$ of weight $\gamma/t$ the source degree weight
minus the target degree weight is
\[
     \frac{jb_0+(k-nj)\gamma-k\gamma}{t}
                =j(b_0-n\gamma)/t\ge0,\qquad\gamma\in\{0,\beta\}.
\] There
are only $O(1+k)$ totals and the individual lists are coordinates
of one map for each total. Thus \cref{lem:eprsector} applies
in both directions by reversing the sign. The same reasoning
applies to a general actual observation by its representation as a
maximum of minima for decompositions into summands.

Use the
maximum step on the test, then the sum step, then the evaluation
argument. Any extra decomposition can be used on both sides, before and
after insertion, since the original observations are independent of $\Phi$.
Subtract its common reference value. This argument for an actual
observation works at every positive integer exponent $n$, including $p$.

\proofstep{6}{Divisibility and the Frobenius congruence}
A coefficientwise multiple $x$ of $p$ needs no further treatment. The coefficient of $S^{nj}$ is $c_jx^j\eta^j$, whose coefficients have valuation at least $j$ by integrality of $\eta$ and $c_j$. This suffices since $nd_p<1$ for $n\le m$.

For the Frobenius rule, $n=1$, $x^p\equiv z\bmod p$ and
$L(P)=M(pP)/p$ for an actual observation on $z$. Multiplying the test
by $p$ and replacing $P$ by $P/p$ gives
\[
               \inf_P\{M(P)+pG(-P/p)\}>p\beta .
\]
At each evaluation pair for $\eta$ one can take $p$ factors there.
The resulting observation by evaluations of $\eta^p$ has
function $pG(P/p)$. Insert the
factor $e(-S^pz\eta^p)$ by the argument for actual observations. With
$Z=Sx\eta$ the product becomes
\[
       e(Sx\eta)e(-S^pz\eta^p)=
       \theta_p(Z)\,e\big(S^p(x^p-z)\eta^p\big).
\]
The second factor satisfies \eqref{eq:qwjet} because $pd_p<1$.
For the first factor, the coefficient of $S^k$ is
$([Z^k]\theta_p(Z))(x\eta)^k$. Its valuation bound follows
from \cref{lem:qwsharp} and integrality of $x\eta$. This is the use of Frobenius that produces the
factor $d_p\log p$ in the degree weight.

\proofstep{7}{A product with one certified factor}
For a one-sided product certified on $L_x\mathbin{\square}K_y$ test $x$ against
$y\eta$. Indeed
\[
 \inf_P\big((L_x\mathbin{\square}K_y)(P)+G(-P)\big)
       =\inf_P\big(L_x(P)+(K_y\mathbin{\square}G)(-P)\big)
\]
by minimizing over three vectors with sum zero. Fixing the first
vector gives a finite lower bound for the inner convolution
at one point and hence everywhere by Lipschitz continuity.
The dual formula therefore supplies an observation by evaluations on $K_y\mathbin{\square}G$
for $y\eta$.

\proofstep{8}{The contribution of two additional rows}
For the two-sided product we need an auxiliary system of
independent rows $u,v'$ and series $\Phi=e(-uv')$. Let $A,B'$ be
convex piecewise linear functions, each with a unique highest
affine piece at zero, and $A(0)+B'(0)>0$. Put the rows at their
respective highest pairs and evaluate them on the remaining pieces.
We use $v'$ for the second row to distinguish it from the place.
For this system alone, which does not involve $S$, we claim
\begin{equation}\label{eq:qwpaircost}
        0\le\mathcal R_H-\mathcal R_{\mathfrak p}
                    \ll t^{-1}\log(2+t).
\end{equation}

Exchange each evaluation of $v'$ for a row $z_i$ and the $v'$ row for
an evaluation of $-u+\sum_i z_i$, all at dual pairs. Take $\Phi=1$ in
the resulting system. Indeed
\[
 [z^{\mathbf r}](-u+\textstyle\sum_i z_i)^d
     =\frac{\prod_i c_{r_i}}{c_d}
          [(v')^d]e(-uv')(v')^{\sum_i r_i},
\]
as follows by taking the remaining degree $d-\sum_i r_i$ in the
exponential. The intercept $-B'(0)$ is below $A(0)$ and all the
new row intercepts. The other evaluations are strictly below the row on
which they depend. The coefficient columns are coordinate
vectors, repetitions and one additional vector with entries
$\pm1$. Thus every nonzero basis determinant is a unit. By
\cref{thm:eprbose} the new system has the same finite asymptotic value
for the two functionals. Before the exchange the geometric
asymptotic value was unchanged and bounded the local one from above by
integrality.

For the reverse bound, increase all evaluation intercepts of the new
system slightly, preserving the strict gaps. Its asymptotic value remains
$O(\log(2+t))$ by the same integral estimate as before. Prior to
this increase the zero degrees gave value zero, and the total row
and evaluation degrees agree by homogeneity. Thus for a sector
whose weighted value per copy is within $1$ of the optimum before
the increase, the sum of degrees per copy is
$O(t\log(2+t))$. Pull these sectors back by the diagonal maps.
Equation \eqref{eq:qwdiag} gives \eqref{eq:qwpaircost}. The
paired system is independent and does not involve $S$, so its
asymptotic value adds to that of the system involving $S$ by the product calculation
in \S\ref{sec:eprpressure}.

\proofstep{9}{Adding the two multiplicities}
Suppose $xy$ is tested at level $a+b$ on the function
\eqref{eq:qwproduct}. All three entries satisfy the strict
inequality \eqref{eq:qwtestphase}. The third gives
\[
            K_x(0)+(K_y\mathbin{\square}G)(0)>(a+b)\beta .
\]
The first gives finiteness of $K_y\mathbin{\square}G$ as in the one-sided
argument. Choose $A,B'$ by lowering the affine intercepts of
$K_x-a\beta$ and $(K_y\mathbin{\square}G)-b\beta$ independently by amounts
in $(0,\delta)$, where $2\delta$ is smaller than all three
strict margins. Avoiding finitely many tie hyperplanes gives
a unique highest piece at zero for each function and preserves
$A(0)+B'(0)>0$. Adjoin the two fresh rows just considered.

Make the two substitutions indicated by the identity
\begin{equation}\label{eq:qwpair}
 -(u-S^ax)(v'-S^by\eta)+S^{a+b}xy\eta
                  =-uv'+S^axv'+S^by\eta u .
\end{equation}
We check that both asymptotic values are unchanged when we perform
these substitutions in $\Phi$ alone. At every row or evaluation
pair for $u$ of intercept $b_0$ we have an observation by evaluations of $x$
there at intercept at least $b_0+a\beta$. First substitute
$u\leftarrow u-S^ax$ in all occurrences including the evaluations.

For the target row degree $d$ the term with extra degree $j$
uses the source row degree $d+j$ and multiplier
$\binom{d+j}j(-x)^j S^{aj}$. Supply $x^j$ from the extra evaluation
at the row point. Before including the weight of the degree in $S$, the source
degree weight exceeds the target degree weight by at least
\[
               \frac{j(b_0+a\beta)-jb_0}{t}=\frac{ja\beta}{t}.
\]
The binomial coefficient with sign defines an integral local map.

Now restore each $u$-evaluation by adding $S^ax$ there. Use degrees
$d-j,j$ on the translated and extra evaluations. The same excess is at
least
\[
               \frac{(d-j)b_0+j(b_0+a\beta)-db_0}{t}
                   =\frac{ja\beta}{t}.
\]
For either operation at degree $k$ in $S$, group by the total
extra degree $J$ across copies. We use the source degree
$k-aJ\ge0$ in $S$, so $J\le k/a$. In particular only finitely
many higher row coefficients occur even for a formal series $\Phi$.

At fixed $J$ the local matrix for translation has entries
\[
 \one_{\mathbf r=\mathbf d+\mathbf j}
     \prod_{\alpha=1}^B(-1)^{j_\alpha}\binom{r_\alpha}{j_\alpha},
 \qquad \sum_\alpha j_\alpha=J.
\]
For restoration the corresponding entries are
$\one_{\mathbf d=\mathbf r+\mathbf j}\prod_\alpha\binom{d_\alpha}{j_\alpha}$.
Thus the full list of possible $\mathbf j$ is handled within the matrix. All totals are $O(B)$ on the allowed sequences and only polynomially many choices of totals occur. The excess $Ja\beta/t$ covers the decrease $aJ\gamma/t$
in the contribution from $S$ for both $\gamma=0$ and $\gamma=\beta$.

By \cref{lem:eprsector} these are valid
asymptotic value comparisons, and the opposite signs give their inverses. The evaluation occurrences here are just the coordinate evaluations of the fresh pair. In particular no older polynomial has to be translated. At $v'$ use $y\eta$, available with improved
intercept $b\beta$ by the construction of $B'$. The same
two matrices apply with $a,x$ replaced by $b,y\eta$.
Both shifts are independent of the two new rows. The variable $S$
again occurs only in $\Phi$.

By \eqref{eq:qwpair} the factor $e(-uv')$ remains, and the
exponential for $xy$ is replaced by the product of $e(S^axv')$
and $e(S^by\eta u)$. We now test $x$ against $v'$ and $y$ against
$\eta u$. For the first we have
\[
  \inf_P\big(L_x(P)+B'(-P)\big)
  \ge \inf_P\big((L_x\mathbin{\square}K_y)(P)+G(-P)\big)-b\beta-\delta
  >a\beta .
\]
For the second we have
\[
 \inf_P\big(L_y(P)+(G\mathbin{\square}A)(-P)\big)
 \ge \inf_P\big((K_x\mathbin{\square}L_y)(P)+G(-P)\big)-a\beta-\delta
 >b\beta .
\]
For example, the first right-hand infimum runs over triples $P_1+P_2+P_3=0$ with summands $L_x(P_1),K_y(P_2),G(P_3)$. Holding $P_1$ fixed gives $(K_y\mathbin{\square}G)(-P_1)$ from the last two terms, and the definition of $B'$ loses at most $b\beta+\delta$ there. The second inequality uses the same regrouping with $K_x,L_y,G$. The latter
also proves finiteness of $G\mathbin{\square}A$, so the observation by evaluations on $\eta u$
exists. The strict tests for the two smaller certificates are
now established.

\proofstep{10}{The final comparison}
Each operation either eliminates the exponential factor, proves
\eqref{eq:qwjet} for it, or reduces it to factors corresponding
to earlier steps in a finite derivation. Decomposing actual
observations also takes finitely many steps. Subsequent substitutions
use fresh rows and leave the factors previously treated
unchanged. At termination \eqref{eq:qwjet} holds for $\Phi$, since all
remaining factors independent of $S$ are integral. Let $A_{\mathfrak p}, A_H$ denote the sums of all
reference values and paired asymptotic values adjoined on the two sides. The
coefficientwise comparison at termination and the initial
exchange give
\[
   \mathcal R_{\mathfrak p}(+)+A_{\mathfrak p}
        \le\mathcal R_H(-)+A_H+O(t^{-1}\log(2+t)).
\]
All auxiliary functions were fixed before varying $t$.

The reference system
asymptotic values agree. By \eqref{eq:qwpaircost} the remaining difference $A_H-A_{\mathfrak p}$ is $O(t^{-1}\log(2+t))$, since the number of pairs is fixed by the finite certificates. The right-hand side is finite. Indeed the lowered decompositions still have negative functions at zero, so the zero observation and \cref{thm:eprmask} bound the geometric asymptotic value. All equalities involving auxiliary systems use finite additive constants, and there is no subtraction of two infinite asymptotic values.
This proves \eqref{eq:qwlift}.
\end{proof}

\begin{cor}[Comparison of two families of decompositions]\label{cor:qwenvelope}
Under the same starting assumptions consider two finite
families $+,-$ of general decompositions on inputs $z$ with evaluations at
$(O,0)$. Suppose all their associated functions are negative at zero. Write
$\widehat{\mathcal R}$ for the asymptotic value less the reference values
of the added decompositions. For each $z$ let $f_z^\pm$ be the maxima
of the corresponding functions associated to the decompositions, and $E_z^\pm=\max(0,f_z^\pm)$,
taken to be zero for an absent family. Let $L_{z,n}$ be a finite
list of certified lower bounds in the starting system, combining
equal levels for the same input by a maximum. Set
\[
     C_z=\max\left(E_z^-,\ \max_n
            \min\{L_{z,n},E_z^-+n\beta\}\right),
\]
omitting absent terms. Then for fixed data, uniformly over
$\mathfrak p$,
\begin{equation}\label{eq:qwenvelope}
 \widehat{\mathcal R}_{\mathfrak p}(+)-
 \widehat{\mathcal R}_H(-)
 \le \sum_z\int(E_z^+-C_z)_+\,d\nu_t+o(1).
\end{equation}
\end{cor}

\begin{proof}
For each $z$ occurring in the $+$ family form
\[
             Q_{z,n}=\min(f_z^+,L_{z,n},E_z^-+n\beta).
\]
It is negative at zero. Applying the piecewise linear
decomposition of \S\ref{sec:eprpressure} to its negative,
write it as a finite maximum of minima of affine functions.
In each minimum lower one piece attaining the minimum at zero
by $\epsilon$ and every other piece by $\epsilon/2$. The result
is a decomposition of the form in \cref{prop:qwlift}, with a unique
lowest piece at zero and certificate gap at least $\epsilon/2$.
Adjoin these decompositions to the minus system.

Before perturbation the positive difference of $E_z^+$ over
the augmented envelope is exactly $(E_z^+-C_z)_+$, by
distributing the minimum with $f_z^+$ over the certified
maxima and using $E_z^-\ge0$. The perturbation increases this
difference by at most $\epsilon\one_{\{E_z^+>0\}}$. The indicated
set stays away from zero and has uniformly bounded $\nu_t$-mass
by $\nu_t\le\Lambda$. Apply \cref{cor:eprenvelope} to compare
the plus and augmented families at $\mathfrak p$. Then apply
\cref{prop:qwlift} to the auxiliary decompositions with the minus family
already present. After lowering by $n\beta$ each of them is
bounded by $E_z^-$, hence adds zero normalized increment at $H$
by \cref{thm:eprmask}.

For each fixed decomposition its reference value
is the same at $\mathfrak p$ and $H$ by \cref{thm:eprbose}.
The plus and minus families are each normalized by their own
reference values. The upper limit of the difference of the left
side of \eqref{eq:qwenvelope} and its integral bound is therefore
$O(\epsilon)$, uniformly over the local functionals. Let
$\epsilon\downarrow0$ to conclude.
\end{proof}

\section{From the spectral condition to a saving at finite places}\label{sec:qwsector}

The argument of \cref{sec:qwphase} requires finitely many
congruences at a time. Our hypothesis is a test in every virtual
spectral algebra. We first show how to pass from this test to
a finite list of certificates at a given unramified place.
The certificates may vary with the place. To add the local
contributions we apply the product inequality to one and the
same tensor of prescribed degrees (\cref{thm:qwsector}).

\subsection{From the spectral test to a finite list of certificates}\label{sec:eprtransfer}

For the transfer and the finite cuts compare
\cite[Theorem~10.1, Lemma~10.2 and \S\S10.3--10.4]{ERH}.
The degree estimate in \cref{lem:esdegree} and the sum over places
in \cref{thm:qwsector} develop \cite[Lemma~11.1, Theorem~11.2 and
Corollary~11.3]{ERH}.

\begin{para}
The spectral test quantifies over every splitting of a point
into two summands. We argue by contraposition. If no finite
family of certificates suffices, we shall construct a virtual
spectral algebra in which the test fails.

Work at an unramified place $v$ above $p$, with valuation ring
$R_v$ in the number field and residue field $k$. We work before
adjoining the root $\pi$ of \S\ref{sec:qwphase}. Start with an
integral system without the auxiliary variable $S$, with the
assignment in $E$ held at $O$, and take $1\le m<p$.

Recall the compact space $M$ of \S\ref{sec:esdata}. It is the closure
of the dual plane in the product of copies of $[-\infty,\infty]$
indexed by all real linear forms, using the value of each form as
the corresponding coordinate. Addition on $M$ means the closed
relation obtained by taking the closure of the graph of addition
on the plane. Every piecewise linear function extends continuously
to $M$ by writing it as a finite minimum of maxima of affine
functions. Both maximum and minimum are continuous on the extended
real line, and density gives independence of the representation.

For an infimal convolution we first compute the finite function on
the plane and then extend it. In applying the certificate rules
of \S\ref{sec:qwphase} we shall specify whether the certificate
is required in the original system or in an enlargement.
\end{para}
\begin{thm}[Transfer of the spectral test]\label{thm:eprtransfer}
Fix an unramified place $v$ above $p$ with $1\le m<p$.
Take an integral system over $R_v$ without $S$, with the
assignment in $E$ held at $O$.

Let $D_0\subset M$ be compact, $g:D_0\to(0,\infty)$ continuous,
$z$ an integral assignment function and $1\le n\le m$.
For each $P\in D_0$ fix the single threshold $G=g(P)$. Impose
on the virtual spectral algebras of\/ \S\ref{sec:esdata} the following
constraints. For each certificate in the starting system at level
$j$ for an integral assignment function $x$ on $L$, require the
image of\/ $\bar x$ to pass level $j$ at every $Q\in M$ for which
$L(Q)>G$. In particular the threshold for $Q$ is $g(P)$ throughout.
Suppose these constraints force the image of\/ $\bar z$ to pass
level $n$ at $P$ in every such algebra, for each $P\in D_0$.

For each $\epsilon>0$ there is a finite sequence of decompositions, the
$i$-th on an input already evaluated on $g_i$, with functions associated to the decompositions $f_i$
satisfying $f_i(0)<g_i(0)$ and
\[
       \limsup_{t\to\infty}\sum_i\int(f_i-g_i)_+\,d\nu_t
                          \le\epsilon ,
\]
after which $z$ has a single level-$n$ certificate on $L_z$
with $L_z(P)>g(P)$ throughout $D_0$.
\end{thm}

\begin{para}[The quotient at one fixed gap]
Fix a system and $G>0$. The integral inputs obtainable by evaluations
at $(O,0)$ form an $R_v$-algebra by \cref{lem:eprtap}. For
each such input put
\[
 \Sigma_j(x)=\{Q\in M:\ L(Q)\le G
       \text{ for every }L\text{ on which }x\text{ has a level-}j\text{ certificate}\}.
\]
Thus $\Sigma_j(x)$ is the set of points where every level-$j$
certificate for $x$ fails to exceed $G$. These sets are closed as
intersections of closed sets. They increase with $j$ because a
certificate at one level holds at each lower level, and they satisfy
$\Sigma_j(x+y)\subset\Sigma_j(x)\cup\Sigma_j(y)$ by the
minimum rule.

Inputs with empty failure set at level $j$ form an ideal.
Indeed compactness and the maximum rule give one certificate
strictly above $G$ everywhere, which we may lower to a constant
$C>G$. Multiplying by any input in this algebra preserves the
constant by the one-sided product since $C\mathbin{\square}0=C$. Additive
inverses preserve all sets by the scalar rule.

Write $I_j$ for this ideal and take the quotient by $I_m$.
Since $I_m\subset I_j$ at every level, changing a representative
$u$ to $u+w$ with $w\in I_m$ gives
$\Sigma_j(u+w)\subset\Sigma_j(u)$, and the inverse change gives
equality. All failure sets therefore descend to the quotient.
The last one is empty precisely for the zero class.

Let $x$ be an input in this algebra, so that $x$ has an evaluation
at $(O,0)$. Suppose that for every assignment all the coefficients
of $x$ lie in $pR_v$. By rule (i) of \ref{par:qwcert} we may
certify any constant $C>G$ at level $m$. Thus $\Sigma_m(x)$
is empty and $x\in I_m$. We need the evaluation of $x$ at
$(O,0)$ to place $x$ in the algebra. No evaluation of $x/p$
at $(O,0)$ is needed.

In particular, multiplication by $p$ is zero on the quotient.
Since $v$ is unramified, $R_v/pR_v=k$, so the quotient is a
$k$-algebra. Every integral assignment function has an evaluation
at $(O,0)$. Two lifts to $R_v^E$ of the same element of $k^E$
differ by an assignment function with values in $pR_v$ and hence
have the same class. The unital homomorphism from $R_v^E$ to the
quotient therefore factors through $k^E$.

A nonzero scalar of $k$ has a unit lift.
Applying the scalar rule to this lift and its inverse shows that
all failure sets are unchanged by multiplication by that scalar.
Also $\Sigma_m(1)\subset\{0\}$ since
at every nonzero point of $M$ some linear coordinate with
suitable sign and multiplier exceeds $G$, and constants
can be evaluated at intercept zero anywhere. This gives the
first group of spectral axioms.
\end{para}

\geomstep{ex:cut}{A single cut} Consider the line $s=1$. We seek a decomposition
of $x$ into two summands with observations exceeding a given
$G_{\max}>0$, the first on $s\ge1$ and the second on $s\le1$.
Both inequalities must hold on the line itself. In the construction
of \cref{sec:eprmask} take $C>G_{\max}$ and $A>2C$, and use the two
functions
\[
          C+A(s-1),\qquad \max\{0,C-A(s-1)\}.
\]
The first has negative value at the origin and the second is
affine and positive there.

Since the input itself has an
evaluation at $(O,0)$, the central summand also has the
observation $\max\{0,C+A(s-1)\}$, as in the proof below.
On the respective closed half-planes the functions are
at least $C$. The positive part of their
minimum is $(C-A|s-1|)_+$. Its integral against $\nu_t$ is
at most $4C^2/A$, since the triangle has area $C^2/A$ and
on its support the density in $s$ is at most $1/s^2\le4$
by \cref{lem:eprmeasure}. Thus we can keep the same strict
inequality on the cut while making this integral arbitrarily
small. This also explains why the next lemma takes lines
that miss the origin.

\begin{lem}[Cutting by finitely many lines]\label{lem:eprcuts}
Let $L_i(P)=u_i\cdot P+b_i$, $1\le i\le d_0$, be a nonempty
finite list with $b_i\ne0$, and fix $G_{\max}>0$. An input $x$
with an evaluation at $(O,0)$ admits a single auxiliary decomposition
$x=\sum_\sigma x_\sigma$ indexed by all signs $\sigma_i=\pm1$.
Each $x_\sigma$ has an observation by evaluations with nonnegative
convex function exceeding $G_{\max}$ off the strict cell
\[
            C_\sigma=\{P\in M:\sigma_iL_i(P)>0\ \forall i\}.
\]
The integral of the positive part of the function associated to the decomposition can be
made arbitrarily small uniformly in $t>0$.
\end{lem}

\begin{proof}
Take $C>G_{\max}$, $C_{\sigma i}\in(G_{\max},C)$ and $A$
large. For each sign pattern, including those with empty cells, use
the convex function
\[
     f_\sigma=\max_i(C_{\sigma i}-A\sigma_i L_i),
\]
also taking the maximum with zero except in the central cell
containing the origin. For $A\ge2C/\min_i|b_i|$ the function for
the central cell is negative at zero and all the others are
positive there. Choose the constants generically so that each
noncentral maximum at zero is unique. These functions define an
auxiliary decomposition, taking the central function as $f_0$.
The central summand has an evaluation at $(O,0)$ by subtracting the
others from the input, so even there we have an observation with associated function
$\max(0,f_\sigma)$. Outside $C_\sigma$ at least one
$\sigma_iL_i$ is nonpositive, so the corresponding term in the
maximum is at least $C_{\sigma i}>G_{\max}$.

At a finite point use the sign pattern of its $L_i$, with
either sign for ties. For the observation of the input on the zero function and the decomposition with associated function $f=\min_\sigma f_\sigma$ we have
\[
       f_+\le\sum_i(C-A|L_i|)_+,\qquad
       \int f_+\,d\nu_t\le
          \frac{4C^2}{A}\sum_i\frac{|u_i|}{b_i^2}.
\]
Indeed the $i$-th triangle in the coordinate $u_i\cdot P$
has area $C^2/A$, and this coordinate has absolute value at
least $|b_i|/2$ on its support. Use \cref{lem:eprmeasure},
with zero contribution for $u_i=0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:eprtransfer}]
\proofidea{If no finite construction works, every finite list of expressions and cuts gives a point of failure. We take a limit of the corresponding quotients. For a failed product comparison we obtain one pair of points giving the levels and another giving the sum. A final common family of cuts forces the two pairs to have the same limits.}

\proofstep{1}{Linearity of the two parts of a cut}
For any gap $G\le G_{\max}$, also after further additions,
the split in \cref{lem:eprcuts} satisfies
\[
             \Sigma_j(x_\sigma)
                     \subset\Sigma_j(x)\cap C_\sigma .
\]
Indeed each summand can fail only in its own strict cell.
There it equals $x$ minus the other summands, all of which pass
every level there. At points on a cut all summands pass every
level, since all strict cells miss those points. These observations
and the identity for the sum persist under further adjunctions.

A split along one cut therefore respects linear relations in the
quotient among terms split along it. For a vanishing linear
combination, the two corresponding sums on the positive and
negative sides are negatives of one another. Their last failure
sets coincide by the scalar rule and are disjoint by the strict
cell inclusions. Both sets are empty, so both sums vanish.
Applying this to the difference of two representatives proves
independence of the resulting classes from the representative
used for the input.

\proofstep{2}{Finite families of cuts and the limiting algebra}
Suppose that the conclusion fails for some $\epsilon>0$.
The target is nonempty, since $z$ has an observation at $(O,0)$.
Put $G_{\max}=\max_{D_0}g$. Form formal expressions from
integral assignment functions by addition, multiplication and
the two side operations for every affine cut. Use as directed
indices $\iota=(\mathcal T,\mathcal C,l)$ a finite set of
expressions closed under subexpressions, a nonempty finite
set of cuts avoiding zero, and an integer $l\ge1$, ordered
by inclusion and increasing $l$. Realize the expressions in
order, using one split for the two sides of each input and
cut.

Although the cuts in $\mathcal C$ avoid zero, an expression
in $\mathcal T$ may involve a cut through zero. For each such
cut fix its oriented unit normal and displace its line by $1/l$
along that normal at every occurrence for this index. Finally split every realized expression once more
by all cuts of $\mathcal C$ in a common order. This last split is
used to examine products. Since each stage is finite, we can
take the slopes in \cref{lem:eprcuts} sufficiently large to
give a total integral at most $\epsilon$ uniformly in $t$.

To clarify the choice of the splits, realize the constants and functions first. For a sum or product take that operation on the representatives. For the two sides of a cut add one pair of summands of the previous representative, keeping the same pair whenever that expression and cut recur. Each summand still has an evaluation at the origin by \cref{lem:eprcuts}. Neither the cuts nor the new variables depend on a target point. An index may be enlarged to include any prescribed finite number of expressions and cuts. No requirement is made that lifts chosen at two different indices coincide.

At each index some $P_\iota\in D_0$ has no certificate for
$z$ at level $n$ exceeding $g(P_\iota)$. Otherwise the open
sets where individual certificates exceed $g$ would cover
$D_0$ and a finite subcover followed by the maximum rule
would suffice. Take the quotient above at $G_\iota=g(P_\iota)$. The quotient is nonzero because $\Sigma_n(z)$ contains $P_\iota$ and is contained in $\Sigma_m(z)$. The tails of the directed set have the finite intersection property, since one can take a common enlargement of any finite collection of indices. Extend their filter to an ultrafilter $\mathcal U$. Along it $P_\iota\to P_*\in D_0$ and
$G_\iota\to G_*=g(P_*)$.

Take the subalgebra of the
ultraproduct represented by the expressions. Every expression is realized on a tail and can be represented by zero elsewhere. Two expressions are identified when their quotient classes agree on a set in $\mathcal U$. The algebra operations on representatives are pointwise. Indeed on a common tail each sum or product expression was realized precisely as the sum or product of the two realizations. Scalars are supplied by constant assignment functions, with arbitrary integral lifts. The maps from $k^E$ are compatible with these operations at each index, so give a unital map into this subalgebra.

Define
\[
 P\in\operatorname{spec}_a(x)
 \ \Longleftrightarrow\
 \{\iota:\Sigma_a(x_\iota)\cap V\ne\varnothing\}\in\mathcal U
 \quad\text{for every neighborhood }V\text{ of }P .
\]
These sets are closed. For if $P$ is outside the indicated set, some open neighborhood $V$ misses the failure sets on a member of $\mathcal U$ and the same $V$ witnesses exclusion of every point in it. Inclusion and finite unions pass to the limit, as follows in the latter case by intersecting
neighborhoods missing the respective sets on members of the
ultrafilter. A nonzero element has nonempty last failure sets
on a member of $\mathcal U$.

Choosing one point in each and
taking the ultralimit in $M$ gives a point in its last
spectrum. The other assertions in the first group of axioms
follow from those on the quotients. To check the side maps, take any finitely many expressions satisfying a linear relation in the ultraproduct. On a member of the ultrafilter their representatives satisfy the relation in the corresponding quotients. Intersect this member with the tail containing the expressions for their side maps for the same fixed cut. The linear relation argument above then gives the same relation for each of the two side sums there.

This proves independence of representatives and linearity in the limiting algebra. The side maps sum to the identity by construction. Each side spectrum lies in the parent
spectrum and in the corresponding closed side, since the
displacements tend to zero. Every starting constraint holds
at gap $G_*$, because a strict inequality $L(Q)>G_*$ persists near $Q$ for all sufficiently close gaps. To see this also when $L(Q)=+\infty$, take a finite $C$ with $G_*<C<L(Q)$.

On the open set $L>C$ the original certificate persists in every enlargement. Its failure set at the stipulated level misses this neighborhood for all indices with $G_\iota<C$, a member of $\mathcal U$. Yet $P_*\in\operatorname{spec}_n(z)$, since every neighborhood of $P_*$ contains $P_\iota\in\Sigma_n(z)$ on a member of $\mathcal U$.

\proofstep{3}{A failed product and its two levels}
It remains to prove the product axiom. Fix
$P\in\operatorname{spec}_r(xy)$ with $1\le r\le m$.
Use pairs $(\iota,Q)$ with $Q\in\Sigma_r(x_\iota y_\iota)$.
The conditions $\iota\in U$ for $U\in\mathcal U$ and
$Q\in V$ for neighborhoods $V$ of $P$ have the finite
intersection property. Extend them to an ultrafilter on
the pairs, projecting to $\mathcal U$. Thus $Q\to P$
without any countability assumption. The projection of this ultrafilter contains $\mathcal U$ and therefore equals it by maximality.

We may restrict to the tail on which the expressions for $x,y$ and their product are all present. Decompose both factors
using the common list $\mathcal C$ at each index. Expanding the product gives a finite sum, even though the number of terms varies with the index. By subadditivity at that index there is a pair of summands $x_1,x_2$ with
$Q\in\Sigma_r(x_1x_2)$. Denote their strict cells by
$C_1,C_2$ and the nonnegative convex functions of their evaluations
by $K_1,K_2$.

Neither summand vanishes in the quotient. For $i=1,2$, let $a_i<m$ be the
largest level with $\Sigma_{a_i}(x_i)$ empty, or zero if there
is none. These integers are constant on a member of the
refined ultrafilter because their range is finite. If $a_i\ge r$
then $x_i\in I_r$, whence $x_1x_2\in I_r$ by the ideal property,
contrary to the choice of $Q$. Thus $\max(a_1,a_2)<r$.
If either cell is noncentral, we have in addition
$a_1+a_2<r$. Indeed otherwise choose positive levels at most
$a_i$ with sum $r$, possible since each $a_i<r$.
Both summands have constant certificates $L_i>G_\iota$
at these levels.

Put a noncentral summand first in the
two-sided product. Each of
\[
      L_1\mathbin{\square}K_2,\qquad K_1\mathbin{\square}L_2,\qquad K_1(0)+K_2
\]
is bounded below by a constant strictly larger than $G_\iota$,
the first two because each $K_i$ is nonnegative and the last because $K_1(0)>G_{\max}$. Both convolutions are finite, since $L_i$ are constants and each $K_i$ has finite infimum between zero and $K_i(0)$. The bounds extend from
the plane to $M$ and contradict the failure at $Q$.

The last entry of \eqref{eq:qwproduct} is indispensable here. When both cells are central the two quantities $K_i(0)$ can vanish, and the preceding reasoning gives only $\max(a_1,a_2)<r$.

\proofstep{4}{The addition relation and the two limits}
To locate the levels choose $R_i\in\Sigma_{a_i+1}(x_i)$ and
let $P_i$ be their respective ultralimits. The inclusion
for the split gives
\[
 P_1\in\operatorname{spec}_{a_1+1}(x),\qquad
 P_2\in\operatorname{spec}_{a_2+1}(y).
\]
To locate the sum we need another pair of points. Since the $K_i$ are nonnegative and finite on the plane, so is
$K_1\mathbin{\square}K_2$. It is the function associated to an observation by evaluations of
$x_1x_2$. Thus $(K_1\mathbin{\square}K_2)(Q)\le G_\iota$. Approximate
$Q$ by a net in the plane and at each finite point take
splittings approaching the infimum, with the errors tending
to zero. Compactness gives a subnet with limits $Q_i\in M$
satisfying $Q=Q_1+Q_2$ in the closed relation and
$K_i(Q_i)\le G_\iota$ by nonnegativity of the two terms.
In particular $Q_i\in C_i$.

Now $Q_i$ and $R_i$ have the same ultralimit. Otherwise
some linear coordinate separates the limits by a finite
nonzero threshold, and that cut belongs to $\mathcal C$
on a tail, contradicting membership in the same strict
cell. This proves $P=P_1+P_2$ by closedness. A nonzero
$P_i$ can similarly be separated from zero, making its
cell noncentral on a member of the ultrafilter. Consequently
the levels passed by the two factors at $P_1,P_2$ have sum
less than $r$ unless both points are zero, in which case
their maximum is less than $r$.

In detail, membership in $\operatorname{spec}_{a_i+1}$ gives $\operatorname{lev}(x,P_1)\le a_1$ and $\operatorname{lev}(y,P_2)\le a_2$. These are upper bounds on the passed levels, which is the direction needed for the contrapositive. Both points lie in the respective last spectra. This gives the required witness
for every failed product level and proves exactly the product
axiom, including its exception at the origin.

We have constructed a virtual spectral algebra satisfying every
starting constraint for threshold $g(P_*)$ in which $z$ fails to
pass the required level at $P_*$. The contradiction proves the theorem.
\end{proof}

\begin{para}
For finitely many targets divide $\epsilon$ among them and
concatenate the constructions. An earlier observation remains
available as the new variables are added. By \cref{thm:eprmask}
the total normalized increase has upper limit at most
$\epsilon$ at finite initial asymptotic value. All these choices are made before optimizing the local auxiliary systems.
The resulting bound for the common sector follows from the
comparison in \S\S\ref{sec:qwphase}--\ref{sec:qwsector}.
In particular the new variables serve only in estimating the
order of the old restriction. They do not enter the coefficient
norm at infinity of that restriction.
\end{para}

\subsection{How much of the degree can the last row use?}\label{sec:esactivation}

\begin{para}[The measurements and their degrees]
A prime may give a certificate on only part of a prescribed
interval in the horizontal coordinate $s=D\cdot P$. We shall
use one auxiliary row for the entire interval and vary the
intercepts of the individual affine functions separately. The
derivatives with respect to these intercepts will divide the
degree of the input among the affine functions.

Fix a system $T$ over a number field $K$ as in \S\ref{sec:esdata},
with a finite nonempty set $E$ of assignments recorded at $O$.
We allow further ordinary indices for functions of the assignment.
For an input $z:E\to\mathcal O_K$ choose $h_z\ge0$ such that
$|\sigma z(e)|\le\exp(h_z)$ for every assignment $e$ and every
embedding $\sigma$. The assignment at $O$ supplies an evaluation
of $z$ at $(O,0)$.

A \emph{measurement} of $z$ is the following particular auxiliary
decomposition of \S\ref{sec:eprmask}. Its function depends only on $s$
and has the form
\[
      W=f\wedge g=\min(f,g),\qquad
      f=\max_{i\in I_f} A_i,\quad g=\max_{i\in I_g} A_i,
      \quad A_i(s)=a_i s+u_i .
\]
The two lists are finite and nonempty, with $a_i>0$ on $I_f$
and $a_i<0$ on $I_g$. We call each listed affine function $A_i$
a \emph{facet} of the measurement, even if it never realizes the
maximum on an open interval. We call $f$ and $g$ its two branches.
Assume $f(0)<0<g(0)$, that a unique facet $g_0$ realizes the
maximum in $g$ at zero, and that the maximum of $W$ is positive.

Place a row $Y$, used only by this measurement, at the pair for
$g_0$. Evaluate $z+Y$ at all pairs on the $f$ branch and $Y$ at
all pairs on the $g$ branch except $g_0$. Indeed, in the notation
of \S\ref{sec:eprmask}, take $z_1=-Y$ and $z_0=z-z_1=z+Y$.
Negating a row or an evaluation acts diagonally on its degree
indices by signs, an invertible operation also over the valuation
ring. Redundant evaluations may be kept by \cref{lem:eprtap}.
The displayed slope and intercept correspond
to the pair $(a_iD,u_i/t)$. The reference system obtained by setting $z=0$
has asymptotic value
\[
     \int\big(\max(f,g)-g_0\big)\,d\nu_t
\]
by \cref{thm:eprbose}, since every one of the forms is the
same coordinate. This formula holds also at every finite place.

For a finite list of measurements write $\mathcal R$ for the
asymptotic value and $\widehat{\mathcal R}$ for this value minus
the sum of the reference values. Each normalized increment lies
between zero and $\int W_+\,d\nu_t$ by \cref{thm:eprmask}, using
the observation of $z$ on the zero function. The upper bound is
uniform in $t$. Indeed $f$ is strictly increasing from $-\infty$
to $+\infty$ and $g$ strictly decreasing from $+\infty$ to
$-\infty$. They meet at a unique $s_*>0$, where $W$ takes its
maximum. If $s_f,s_g$ are their respective zeros, then
$0<s_f<s_*<s_g$ and $W_+$ is supported on $[s_f,s_g]$ in the
horizontal coordinate. The corresponding strip has $\nu_t$-mass
at most $1/s_f$ by \cref{lem:eprmeasure}.

In particular the normalized geometric asymptotic values, with
$t$ running through the positive integers, are bounded. Fix a
nonprincipal ultrafilter $\mathcal U$ on these integers. Write
a bar for the limit along $\mathcal U$, using the same ultrafilter
for all choices of the measurements. This allows us to compare
the limits of bounded sequences without choosing a different
subsequence for each set of intercepts.

For each $t$ choose a nonzero sector $T_t$ of \eqref{eq:qzsector}
on $B_t$ copies whose weighted value per copy for $H$ is within
$o_t(1)$ of $\mathcal R_H$. Since $S$ is absent, the repetition
argument in \S\ref{sec:eprpressure} permits this choice. It is
independent of every finite place and local parameter. For a measurement let $d_f,d_g$ be its total
degrees on the two lists of evaluations and $d_Y$ its total row degree
in this sector. Define
\[
       k_z(t)=\frac{d_f+d_g-d_Y}{tB_t},\qquad
       D_f(t)=\frac{d_f}{tB_t}.
\]
The quantity $k_z(t)$ is the \emph{normalized degree of $z$} in
this measurement. Its subscript refers to one measurement at a time,
counting repeated inputs separately.

To see why the difference of
degrees occurs, consider one copy. We have
\begin{equation}\label{eq:esbinomial}
     [Y^j](z+Y)^a Y^b
        =\binom{a}{a+b-j}z^{a+b-j}\qquad(0\le a+b-j\le a),
\end{equation}
and the coefficient is zero otherwise. Thus
$0\le k_z(t)\le D_f(t)$. Indeed for any nonzero entry, in copy $\alpha$ let $a_\alpha,b_\alpha$ be the sums of all evaluation degrees in the two lists and $j_\alpha$ the row degree. Each power $a_\alpha+b_\alpha-j_\alpha$ lies between zero and $a_\alpha$, and summing these inequalities gives the asserted bounds. A common shift $u$ of the intercepts
of this measurement changes the weighted value per copy of $T_t$ by
$u k_z(t)$ and leaves its reference value unchanged.
\end{para}

\begin{lem}[Degree bounds in the presence of further measurements]\label{lem:esdegree}
All degrees divided by $tB_t$ are bounded for fixed data.
The limit $D_f=\lim_{\mathcal U} D_f(t)$ satisfies
$D_f\le1/s_0$ whenever $s_0>0$ and $f<0$, $f<g$ on $s\le s_0$.
For $\bar k_z=\lim_{\mathcal U}k_z(t)$ the sectors are integral
and satisfy
\begin{equation}\label{eq:esheight}
 \lim_{\mathcal U}\frac{h_\infty(T_t)}{tB_t}
 \le U_{\rm all}:=
 \sum_{\rm all\ measurements}
    \left(\bar k_z h_z+\bar k_z\log\frac{eD_f}{\bar k_z}\right),
\end{equation}
with zero summand at $\bar k_z=0$.
\end{lem}
\begin{proof}
Raise all intercepts of $f$ by the same small $\epsilon>0$.

In making this comparison regard every other measurement as part of the initial system. The input can still be evaluated at $(O,0)$, so it has an observation on the zero function. The increase of the normalized asymptotic value is at most the integral
of the increase of $W_+$ by \cref{cor:eprenvelope}, taking the
initial observation to be zero. Add back the change of the reference system.
The two integrands together increase by at most $\epsilon$,
since $\min(f,g)+\max(f,g)=f+g$ and truncation at zero can
only reduce the increase of the minimum. Neither changes on
$s\le s_0$ if $\epsilon$ is sufficiently small, by monotonicity
and the strict inequalities at $s_0$.

The chosen sector remains
feasible and gains exactly $\epsilon D_f(t)$ per copy. Thus
\cref{lem:eprmeasure} gives
\[
 \epsilon D_f(t)\le\epsilon\nu_t\{s>s_0\}+o_t(1)
      =\frac{\epsilon}{t(e^{s_0/t}-1)}+o_t(1)
      \le\frac{\epsilon}{s_0}+o_t(1).
\]
Such an $s_0$ always exists. Raise instead the non-row
intercepts of $g$ together. As $g_0$ remains highest near zero, this changes $g$ by a function between zero and $\epsilon$ which vanishes on $|s|<\delta$ for some fixed $\delta>0$. The same minimum and maximum identity gives an upper bound $\epsilon\nu_t\{|s|\ge\delta\}$ for the change in asymptotic value. The sector gains $\epsilon d_g/(tB_t)$ because the row intercept was left fixed. Thus $d_g/(tB_t)\le 2/\delta+o_t(1)$ by the two one-sided projection bounds.
By \eqref{eq:esbinomial}, $d_Y\le d_f+d_g$.

The central indices specify the entire assignment in all
$B_t$ copies. Thus each entry is integral, and for one
measurement the product of the binomial coefficients in it
is at most
\[
                  \binom{tB_tD_f(t)}{tB_t k_z(t)}
\]
by Vandermonde's identity. In fact, with $r_\alpha=a_\alpha+b_\alpha-j_\alpha$, the product $\prod_\alpha\binom{a_\alpha}{r_\alpha}$ occurs among the nonnegative summands of
\[
 [X^{\sum_\alpha r_\alpha}]\prod_\alpha(1+X)^{a_\alpha}
      =\binom{\sum_\alpha a_\alpha}{\sum_\alpha r_\alpha}.
\]
This estimate involves ordinary integers at infinity. The contribution of the powers of
$z$ is at most $\exp(tB_t k_z(t)h_z)$ at every embedding. A block
of total degree $d=O(tB_t)$ has at most
$\binom{d+B_t-1}{B_t-1}\le[e(1+d/B_t)]^{B_t}$ indices, by
counting weak compositions.

Including the fixed ordinary
alphabets, the logarithm of the number of entries is therefore
$O(B_t\log(2+t))$. This bounds the loss in passing to the
Euclidean norm from the largest absolute entry. Divide by
$tB_t$, use $\binom ad\le(ea/d)^d$ for $d>0$ and take limits.
The bound extends continuously to $k=0$ for $0\le k\le D$ with
$D$ bounded, since $0\le k\log(eD/k)\le k\log(eC/k)$ for
$D\le C$. The normalized logarithms of the norms are also
bounded below, by applying the product formula to a nonzero
integral entry and using the upper bounds at the other
embeddings. Taking the normalized sum at infinity proves
\eqref{eq:esheight}.
\end{proof}

\begin{para}[Dividing the normalized degree among the facets]
Keep the old measurements fixed and add a finite family of
new ones. Write
\[
    \mathcal B=\lim_{\mathcal U}
       \big(\widehat{\mathcal R}_H({\rm old}+{\rm new})
                 -\widehat{\mathcal R}_H({\rm old})\big).
\]
The function $\mathcal B$ of the new intercepts is nondecreasing
in each variable and locally Lipschitz. Indeed, take intercept
vectors $u,u'$ in a sufficiently small open neighborhood
preserving all strict inequalities at zero and positivity of
the maximum of each $W$. Each maximum and minimum varies by at most
$\|u-u'\|_\infty$. All positive parts are supported on
$s\ge\delta$ for some $\delta>0$ fixed in this neighborhood.

With $N$ new measurements, \cref{cor:eprenvelope} applied in both
directions and the projection bound for $\nu_t$ give the uniform
bound $N\|u-u'\|_\infty/\delta$ for the absolute change. If
$u'\ge u$ coordinatewise, every positive part can only increase,
so the reverse difference is at most zero. Both comparisons
pass to the limit along $\mathcal U$.

Fix a differentiability point, as we may almost everywhere by Rademacher's theorem. Write
$b_i=\partial_{u_i}\mathcal B\ge0$ for a new facet. Then
\begin{equation}\label{eq:esshares}
             \sum_{i\ {\rm on}\ W} b_i=\bar k_z
                  \qquad\text{for each new measurement}.
\end{equation}
Indeed let $\mathbf e_W$ be the vector equal to one on that
measurement and zero on the others. For the same sectors $T_t$,
changing $u$ to $u+h\mathbf e_W$ changes the weighted value
per copy by $hk_z(t)$ and leaves every reference subtraction
fixed. The supremum over sectors for the new data is at least
the value for this particular sector.

Since the error at $u$
is $o_t(1)$, taking the limit along $\mathcal U$ gives
\[
     \mathcal B(u+h\mathbf e_W)-\mathcal B(u)\ge h\bar k_z
\]
for all sufficiently small $h$ of either sign. Division by positive and negative $h$ gives opposite derivative bounds, hence \eqref{eq:esshares}. In particular the sum does not depend on which near-optimal sectors were selected.

A facet $i$ is \emph{active at $s$} if $A_i(s)$ attains the
maximum in its branch and that branch has value $W(s)\ge0$.
Its \emph{active set} consists of all such $s$. It is a closed
subset of $[s_f,s_g]$, hence compact. If empty, it remains empty under sufficiently
small perturbations by closedness in a common compact interval.
Changing only this intercept then leaves $W_+$ unchanged, since
a change requires activity at some intermediate parameter by
piecewise linearity. Thus $b_i=0$ in this case.

For each measured input $z$ choose an observation in the old
system with nonnegative function $G_z$, for instance the zero
function. Put
$P_W=\sup_P(W(s(P))-G_z(P))_+$. We have
\begin{equation}\label{eq:localgain}
              0\le\mathcal B\le\sum_{\rm new}\bar k_z P_W .
\end{equation}
Indeed, lower every intercept of each new measurement by its
own $P_W$. This is at most its peak, strictly smaller than
$g(0)$ by strict decrease of $g$. Thus the decompositions still satisfy
the strict conditions at zero even if a peak becomes zero.
The old observations dominate the lowered functions everywhere, so the
normalized increment is zero by \cref{thm:eprmask}.

For the same sectors the weighted value per copy decreases
by exactly $\sum_{\rm new}k_z(t)P_W$, with no change to the
reference values. The normalized asymptotic value after lowering
is that of the old system. Since it bounds the value from these
sectors after the same reference subtractions, we have
\[
  \widehat{\mathcal R}_H({\rm old})\ \ge\
  \widehat{\mathcal R}_H({\rm old}+{\rm new})
             -\sum_{\rm new} k_z(t)P_W-o_t(1).
\]
Passing to the chosen limit proves \eqref{eq:localgain}.
\end{para}

\begin{thm}[The contribution of the finite places]\label{thm:qwsector}
Choose finitely many places $v\mid p$ of\/ $K$ with $p>m$.
For each new facet $i$ choose $n_i(v)\in\{0,\ldots,m\}$.
A positive choice requires a nonempty active set and a
certificate at this level on the input $z$, strictly above $W$
on the inverse image in $M$ of a fixed closed neighborhood
in $s$ of that active set. Use the old system only, allowing
finite sequences of auxiliary decompositions as in
\cref{thm:eprtransfer} with arbitrarily small upper bound for the
sum of the integrals there.

Fix the neighborhood before specifying
this bound. Deducing such a sequence from the spectral test requires
an unramified place. At a ramified place the sequence and
certificates must be supplied, with all the required congruences modulo $pR_v$ in the original
field before adjoining $\pi$. Put
\[
     \Gamma_i=\sum_{v\ {\rm selected}} n_v n_i(v)d_p\log p,
      \qquad n_v=\frac{[K_v:\Q_p]}{[K:\Q]},\qquad
      d_p=\frac{p-1}{p^2}.
\]
At every differentiability point satisfying these conditions,
\begin{equation}\label{eq:qwglobal}
                  \sum_i b_i\Gamma_i\le U_{\rm all}.
\end{equation}
\end{thm}

\begin{proof}
\proofidea{We lower only those facets for which we have certificates. The local inequalities compare the change of the geometric value with the local loss on one common coefficient array. The product formula bounds the weighted sum of the losses by the height of that tensor. We can then differentiate the limiting geometric increment.}

\proofstep{1}{One extension for the finite set of places}
Adjoin the finitely many roots $\pi^{p-1}=-p$ used in
\cref{prop:qwlift}. Use all places over each selected place,
with the same levels, writing $v,n_v$ also for the extended
places and their normalized weights. Their weights sum to
the former weight. If transfer is needed it is done over the
original field. All integral operations and divisibilities
by $p$ persist after extension. The sectors $T_t$ and their geometric values are unchanged, since $H$ is a single functional over $\overline\Q$. Likewise $h_\infty(T_t)$ is unchanged. The norm of the same coefficient vector at an extended place equals its old norm and the weights of all extensions sum to the old weight, also at a real place that becomes complex.

Fix a small $c>0$, common to all places, and take
$\lambda=c/t$. At $v$ lower each new intercept by
$\sigma_i=n_i(v)\beta$ with $\beta=c\,d_p\log p$. Write
$+,-$ for the original and lowered systems, respectively, each including the old measurements. Since all lists are finite, $c$ can be restricted to a fixed positive interval on which all strict requirements on the functions at zero, as well as positivity of the peaks, are preserved. Write $\mathcal B_v(c)$
for the barred geometric increment of the lowered family over
the old system, so $\mathcal B_v(0)=\mathcal B$.

\proofstep{2}{The active sets after lowering}
For each input $z$ form $E_z^\pm$ from the new measurements
alone as in \cref{cor:qwenvelope}. Where $E_z^+>E_z^-$,
choose a measurement attaining $E_z^+$ and one of its two
branches attaining the minimum \emph{after} lowering. Choose
a facet $i$ maximizing in that branch \emph{before} lowering.
Its initial value is at least $W$, and its lowered value cannot
exceed the new value of that branch, hence cannot exceed $E_z^-$.
Thus
\[
                   0<E_z^+=W\le A_i\le E_z^-+\sigma_i .
\]
Consequently $n_i(v)>0$ and $A_i-W\le\max_j\sigma_j$.

For all sufficiently small $c$ this forces $s$ into the
prescribed neighborhood. Otherwise let $c$ tend to zero
along a contrary sequence and pass to fixed choices in the
finite lists and a limiting $s$ in the compact horizontal
support of $W_+$. At that limit $i$ attains the maximum in
its branch and the branch attains $W\ge0$, outside the interior of
the prescribed neighborhood. This is impossible. The upper
bound on $c$ obtained this way is independent of the
auxiliary decompositions.

\proofstep{3}{A local comparison for the new measurements}
Now fix such a $c$. Concatenate the finitely many sequences of
auxiliary decompositions at $v$, using new rows for each and
requiring the sum of their integral bounds to be at most $\epsilon>0$. For the resulting common starting
system the certified lower bound $L_{z,n_i(v)}$ exceeds $W$ at
the point in question. Hence
\[
                  E_z^+\le\min\{L_{z,n_i(v)},E_z^-+n_i(v)\beta\}
\]
where the envelope falls, with $i$ chosen there as above.
Elsewhere $E_z^+\le E_z^-$. Thus the discrepancy integral
in \eqref{eq:qwenvelope} is zero.

We explain how to remove the auxiliary decompositions used to
obtain the certificates. In \cref{cor:qwenvelope} the starting
system consists of the old measurements together with these
decompositions. The two families added to it are the new
measurements before and after lowering the intercepts. Thus
\eqref{eq:qwenvelope} already subtracts on each side the reference
values of the corresponding new measurements. Subtract also the
reference values of the old measurements and of the auxiliary
decompositions. These are the same on both sides by
\cref{thm:eprbose}. We have now compared the two normalized
asymptotic values with the auxiliary decompositions present.

We may equally well adjoin these decompositions, in the same
order, after all the measurements. Indeed, each observation used
to construct a certificate is still available at the step where
it was used, and the new measurements use none of the auxiliary
rows. The strict inequality $f_i(0)<g_i(0)$ at each step is
unchanged. By the lower bound in \eqref{eq:qzmask}, adjoining
the decompositions to the original family can only increase its
normalized local asymptotic value. By the upper bound in the same
formula, adjoining them to the lowered family increases its
normalized geometric asymptotic value by at most
\[
             \sum_i\int(f_i-g_i)_+\,d\nu_t
                    \le\epsilon+o_t(1).
\]
Here $f_i$ and $g_i$ are the functions of \cref{thm:eprtransfer}
for the successive auxiliary decompositions. Removing just these
decompositions leaves the row $Y$ of each old and new measurement
in place. Consequently
\[
 \begin{aligned}
 \mathcal R_{\mathfrak p}(+)-\mathcal R_H(+)
   &=\widehat{\mathcal R}_{\mathfrak p}(+)
         -\widehat{\mathcal R}_H(+)\\
   &\le \widehat{\mathcal R}_H(-)-\widehat{\mathcal R}_H(+)
                     +\epsilon+o_t(1)
 \end{aligned}
\]
uniformly over the admissible local functionals $\mathfrak p$ at $v$.

The equality on the first line uses the equality of the reference
values at $\mathfrak p$ and $H$ for the original family. The
reference values of the lowered family may differ from those of
the original family.

\proofstep{4}{The same sector at every place}
The original sector $T_t$ has the same degree weights for both
functionals. By repetition its local weighted value per copy is
at most $\mathcal R_{\mathfrak p}(+)$. Its geometric weighted
value per copy is within $o_t(1)$ of $\mathcal R_H(+)$. Thus
\[
 \frac{\mathfrak p(T_t)-H(T_t)}{B_t}
    \le\mathcal R_{\mathfrak p}(+)-\mathcal R_H(+)+o_t(1).
\]
Take the supremum on the left over $\mathfrak p$ at
$\lambda=c/t$, using the preceding uniform upper bound on the
right. By \eqref{eq:localclass} and integrality,
$H(T_t)-B_{v,c/t}(T_t)\ge0$. The product inequality of
\cref{lem:qwadelic}, namely \eqref{eq:qwclass}, applied to
this single sector gives
\[
   \sum_{v\ {\rm selected}}n_v
       \frac{H(T_t)-B_{v,c/t}(T_t)}{B_t}
            \le c\,\frac{h_\infty(T_t)}{tB_t}.
\]
Here one sees why the integral case at parameter one suffices.
By \cref{lem:esdegree}, $T_t$ is integral at every finite place.
Apply the parameter-one comparison of \cref{lem:qwadelic} to
$T_t[t/c]$. Its height is unchanged, its geometric value is
$(t/c)H(T_t)$, and the bijection in that lemma gives
\[
     B_{v,1}(T_t[t/c])=(t/c)B_{v,c/t}(T_t).
\]
Multiplication by $c/(tB_t)$ gives exactly the preceding upper
bound. At each place the local estimate was proved for every
admissible functional. We therefore need no compatibility between
maximizers for different sectors, or between a maximizer and the
functional used to define $J$.

For clarity, write $\Delta_t(v)=\widehat{\mathcal R}_H(+)-\widehat{\mathcal R}_H(-)$ at the chosen value of $c$. The preceding local comparison after taking the supremum gives the lower bound
\[
 \frac{H(T_t)-B_{v,c/t}(T_t)}{B_t}
       \ge\Delta_t(v)-\epsilon-o_t(1).
\]

\proofstep{5}{The order of limits and the derivative}
For fixed $c$ and $\epsilon$ the sum is finite, so the weighted sum of the $o_t(1)$ terms tends to zero. The remaining error $\epsilon\sum_{v\ {\rm selected}}n_v$ tends to zero in the subsequent limit $\epsilon\downarrow0$. For fixed $c$ the sectors are independent of the auxiliary choices. Since the old normalized asymptotic value cancels in $\Delta_t(v)$, its ultralimit is $\mathcal B-\mathcal B_v(c)$. Combining the inequalities, taking the limit along $\mathcal U$ and then letting $\epsilon\downarrow0$, we get
\[
       \sum_{v\ {\rm selected}}n_v(\mathcal B-\mathcal B_v(c))
                    \le c\, U_{\rm all}.
\]
The bound \eqref{eq:esheight} applies with the same sectors for every $c$.

Differentiability at the original intercepts gives
\[
   \mathcal B_v(c)=\mathcal B
         -c\sum_i b_i n_i(v)d_p\log p+o(c).
\]
This differentiates only the limiting geometric increment. Divide by $c$ and let $c\downarrow0$. Regrouping the weights above the original places proves \eqref{eq:qwglobal}.
\end{proof}

\geomstep{geom:degree}{The common determinant on a curve}
A calculation with the linear model of \S\ref{sec:qzsector} explains
why even a fractional weight in \eqref{eq:qwglobal} must be used at
all places at once. On a smooth projective curve let $s_i$ be global
sections generically spanning a vector bundle $\mathscr E$ of rank $r$.
Suppose $s_i$ vanishes at $x$ to order at least $a_i(x)\ge0$ at a
finite list of closed points, and put $c_i=\sum_x a_i(x)\deg x$.

For each generic basis $I$ the section $\bigwedge_{i\in I}s_i$
of $\det\mathscr E$ is nonzero. Factoring the local parameters from
its columns gives
\[
           \sum_{i\in I}c_i\le\deg\det\mathscr E .
\]
For weights $u_i$ set $\Psi(u)=\max_I\sum_{i\in I}u_i$. Testing
$\Psi(u-tc)$ on any basis attaining $\Psi(u)$ gives
$\Psi(u)-\Psi(u-tc)\le t\deg\det\mathscr E$ for $t\ge0$.
If the chosen basis is unique, the derivative in $u_i$ is its
indicator, since the strict inequalities persist on a neighborhood.
At a tie one may average the inequalities over the maximizing bases.
The resulting weights $\beta_i$ are their probabilities of including
$i$, and $\sum_i\beta_i c_i\le\deg\det\mathscr E$.

The distribution must be fixed before summing over $x$. On
$\mathbb P^1$ the two homogeneous coordinates are sections of
$\mathcal O(1)$. Choosing at each of their two zeros the section
which vanishes there would count two zeros against degree one.
This is why the sector $T_t$ in the proof of \cref{thm:qwsector}
is selected before the local changes of coordinates. The actual
$b_i$ are derivatives of the limiting increment. Only in the linear
model above have we expressed weights by a distribution on bases.

There is also an exact check on the units. If $\pi:C'\to C$ is
finite of degree $d$ between smooth projective curves over the
same finite field, then
\[
       \sum_{y\mid x} e(y/x)\deg y=d\deg x .
\]
Indeed over the discrete valuation ring at $x$ the finite algebra
is torsion free, hence free of rank $d$. The fiber at $y$ has
length $e(y/x)$ over its local ring, with each quotient of a
composition series of dimension $[k(y):k(x)]$ over $k(x)$.
Counting the dimension of the full fiber gives the formula, also
for inseparable $\pi$. Over number fields, for $v$ unramified over
$p$ and $L/K$ finite,
\[
 n_v d_p\log p=\frac{d_p\log\mathrm N v}{[K:\Q]},\qquad
 \sum_{w\mid v}\frac{e(w/v)\log\mathrm N w}{[L:\Q]}
                         =\frac{\log\mathrm N v}{[K:\Q]} .
\]
The same length argument gives $\sum e(w/v)[k(w):k(v)]=[L:K]$.
This accounts for the regrouping under extension. The additional
factor $d_p$ comes from \cref{lem:qwsharp}.

\begin{para}[The saving for a family of measurements]
Let $\Gamma_W$ be a lower bound for $\Gamma_i$ on the active
facets of $W$ and let $U$ bound the contribution of the old
measurements to $U_{\rm all}$. By \eqref{eq:esshares} and the
vanishing of the inactive derivatives,
$\sum_{\rm new}\bar k_z\Gamma_W\le\sum_i b_i\Gamma_i$.
For every real $R$,
\[
         k\log(eD_f/k)\le Rk+D_f e^{-R}\qquad(0\le k\le D_f),
\]
by maximizing the difference on $k>0$ at $D_f e^{-R}$ for
$D_f>0$, with the zero cases by continuity. Apply this in
\eqref{eq:qwglobal} with $R=\Gamma_W-h_z-a'$ for each new
measurement and any $a'>0$.

We obtain
\begin{equation}\label{eq:essaving}
       a'\sum_{\rm new}\bar k_z
          \le U+\sum_{\rm new}D_f\exp(h_z+a'-\Gamma_W).
\end{equation}
In particular a common surplus $\Gamma_W-h_z\ge r>0$ allows
$a'=r/2$. To bound $U$ before choosing the next family, we
may always take $\sum_{\rm old}\frac{1+h_z}{s_{0,z}}$ by using
$R=0$ and \cref{lem:esdegree}. Neither bound counts the
number of facets in a measurement.
\end{para}

\begin{para}[A comparison with zeros and poles]
Return to $C\times C$ and put $\Gamma=\Gamma_r$,
$d=q^r$, $r>0$. Use the letter $M$ both for a line bundle on the
square and its divisor class, with the bundle and section defined
over $\F_q$. Let $\sigma$ be a nonzero section of exact order $j$
along $\Gamma$. Dividing out that order gives a section of
$M(-j\Gamma)$ whose image $\sigma_j$ under restriction is nonzero.
Indeed the kernel in the sequence
\[
 0\longrightarrow M(-(j+1)\Gamma)\longrightarrow M(-j\Gamma)
   \longrightarrow M(-j\Gamma)|_\Gamma\longrightarrow0
\]
consists of sections vanishing one order further.

At a closed point $x$ of $C$ take a geometric point $\bar x$
above it. In a chart over $\F_q$ choose a local parameter $u$ at
$\bar x$ over $\overline{\F}_q$. Applying the $d$-th power
automorphism to its coefficients gives a parameter $v'$ at
$\phi^r\bar x$, where $\phi$ is the $q$-power Frobenius.
Since $(\phi^r)^*v'=u^d$, the completed local equation of
$\Gamma$ is $w=v'-u^d$ as in \S\ref{sec:qwphase}.

In a local
frame the section is $w^j(A_j(u)+wA_{j+1}(u)+\cdots)$.
Thus $j$ measures vanishing normal to the graph, while the order
of $A_j$ in $u$ measures vanishing on it. Indeed $\sigma_j$ is
a section of
\[
 M|_\Gamma\otimes(\mathcal I_\Gamma/\mathcal I_\Gamma^2)^{\otimes j}
      = M(-j\Gamma)|_\Gamma
\]
by the conormal identification \cite[Tag 0B3P]{Stacks}. A change
of normal parameter multiplies the local leading coefficient by a
unit. The orders agree at the $\deg x$ conjugate points, giving
the factor $\deg x$ below.

\geomstep{geom:survival}{Weil's intersection and the first surviving coefficient}
Put $a=M\cdot H_0$, $b=M\cdot V$ and remove the two fibers as in
\S\ref{sec:two}. If $m_x$ are lower bounds on the vanishing orders of
$\sigma_j$ at closed points of $\Gamma\simeq C$, the degree of its
divisor gives
\[
\begin{aligned}
 \sum_x m_x\deg x
 &\le \deg(M(-j\Gamma)|_\Gamma)=M\cdot\Gamma-j\Gamma^2\\
 &= a+db+\sqrt d\,M^\circ\cdot Z_r + jd(2g-2)\\
 &\le a+db+\sqrt{2gd}\sqrt{-(M^\circ)^2}+ jd(2g-2).
\end{aligned}
\]
Indeed $\Gamma=H_0+dV+\sqrt d\,Z_r$ and $\Gamma^2=d(2-2g)$.
The final inequality is Cauchy--Schwarz for minus intersection on
the complement of the fibers, since $-Z_r^2=2g$.

For an exterior product of bundles of degrees $a,b$ the residual
class is zero. When $j=0$ the available degree is exactly $a+db$,
as in the auxiliary restriction of Stepanov and Bombieri. Instead take
$M=\mathcal O(\Gamma_0)$ with its canonical section. Then $a=b=1$,
$j=0$, $M^\circ=Z_0$ and the zeros on $\Gamma$ are simple because
the endomorphism $1-\mathrm d(\phi^r)$ on each tangent space
at a fixed point is the identity. The degree equality is
\[
       \#C(\F_{q^r})=1+d+\sqrt d\,Z_0\cdot Z_r .
\]
Applying the index inequality to both signs of the mixed term gives
the two sides of Weil's estimate. This is the common calculation
on the surface. In one application we construct a section with
many prescribed zeros. In the other the diagonal supplies the
section and we bound its mixed intersection.

In the number field calculation we first choose a nonzero sector
$T_t$ in the original bases, before introducing any auxiliaries
that depend on a place. Equation \eqref{eq:esheight} bounds its
height divided by $tB_t$. The lower estimates at finite places
then apply simultaneously to this sector. For each measurement
of $z$, \eqref{eq:esshares} distributes its limiting normalized
degree $\bar k_z$ among the facets. Each facet has its own lower
estimate $\Gamma_i$ for the gain from finite places. Thus
\eqref{eq:qwglobal} compares a weighted sum of local orders
with the height bound. In these units each order carries the
factor $d_p\log p$, and the normalized degrees may be fractional.

Finally \eqref{eq:essaving} bounds these degrees. Together with
\eqref{eq:localgain} it controls the increase in normalized value.
The next section uses this upper bound, and the geometric construction
will give a lower bound for the same increase. The two bounds play
the roles of the estimate for the zeros on the graph and the
nonvanishing of the restricted section.
\end{para}

\section{Recovering the arithmetic indices from the prime sum}\label{sec:esupper}

We now prove the arithmetic upper bound of \cref{prop:esupper}.
The bound $B_{\rm in}$ allows for copying the input residues.
We must show that this same bound, up to an error $o(l)$,
suffices when we also record the exact outputs. We first
measure the inputs. We then use the common surplus of primes
in \eqref{eq:esbands} to estimate the contribution of three
successive groups of measurements of the outputs. Finally
we recover the outputs by interpolation.

\subsection{Measuring the input functions}

The recovery of the input residues and exact output values follows
the proof of
\cite[Theorem~5.5]{ERH} in \cite[Lemmas~12.1--12.2 and
\S\S12.2--12.3]{ERH}. The bound in \eqref{eq:escost}
suffices here.

\par\smallskip
\noindent\begin{minipage}{\linewidth}
\small\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.15}
\raggedright The measurements on the inputs require a fine subdivision. The measurements on the outputs use intervals of fixed logarithmic length.\par\smallskip
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.118\linewidth}%
>{\raggedright\arraybackslash}p{.284\linewidth}%
>{\raggedright\arraybackslash}p{.294\linewidth}%
>{\raggedright\arraybackslash}p{.226\linewidth}@{}}
\toprule
Symbol & Value & Role & Where used\\
\midrule
$\eta$ & $\exp(-(\log m)^{A_0})$ & size of the margin & input tests\\
$\rho$ & $\eta^3$ & mesh in $\log S_i$ & input tests\\
$r_0$ & $0<r_0<\log 2$ & bound on the radius in $\log s$ & output tests\\
$r_1$ & fixed, $0<r_1<r_0$ & radius of the core & output tests\\
$\kappa$ & $r_1/4$ & gain from each earlier core & successive groups\\
$p_*$ & split prime between $e^{m^2}$ and $2e^{m^2}$ & separates the values in the box $\mathcal Z$ & reduction\\
$M_0$ & number of values of $w$ & bounds the degree needed & interpolation\\
$B$ & $\lfloor p_*^{1/3}\rfloor$ & number of systems in a block & interpolation\\
$N_c$ & $BM_0+1$ & number of nodes & interpolation\\
\bottomrule
\end{tabular}
\end{minipage}\par\smallskip

\begin{para}[The degree on the two sides]
For a section on a curve each successive jet at a closed point contributes its residue degree in the divisor of imposed zeros, even if the
evaluation on global sections fails to be onto.
In \eqref{eq:qwglobal} each facet $i$ has a certified
multiplicity $n_i(v)$ at $v$. Its coefficient in the sum over
finite places is $b_i n_v d_p\log p$, where $b_i$ measures the
response to changing the intercept and $d_p$ comes from
\cref{lem:qwsharp}. The term $U_{\rm all}$ bounds the contribution
at infinity. The derivatives $b_i$ may be fractional, and we make
the comparison on a common nonzero coefficient array. The analogy
with the divisor of imposed zeros specifies which quantities to
add over places. The weight $d_p\log p$ comes from the local
valuation estimate.
\end{para}

\begin{lem}[Measurements of the input functions and their certificates]\label{lem:eslow}
For every family admissible in \S\ref{sec:esdata}, there are
measurements of the input functions with normalized increment at
most $B_{\rm in}+o(l)$. Their contribution to $U_{\rm all}$
satisfies $U\le lm^{2+60\delta_1}$ even in the presence of further
measurements. For each sufficiently large $X$ there is a
$\rho=\rho(X)>0$ such that at every $v\mid p$ with $p$ unramified,
$p\ge X/m^{5\delta_1}$ and $\operatorname{Frob}_v=h^{-1}$, their
certificates give all $m$ levels for each $h(y)$ strictly above
$3s/4$ over any compact set of\/ $s>0$ with $ps$ within logarithmic
distance $\rho$ of\/ $\mathcal L^\circ$. We allow auxiliary decompositions
with arbitrarily small total integral bound as in \cref{thm:eprtransfer}.
\end{lem}
\begin{proof}
\proofidea{Place a finite set of centers on each input band and make the two affine branches meet at each center. The narrow intervals keep the increment close to the required copying bound. The remaining margin permits one dilation parameter to be used for all inputs in the spectral test.}

\proofstep{1}{A mesh on each input band}
Choose $A_0>1$ larger than all the exponents in
the quasi-polynomial bounds of \S\ref{sec:esdata}. Put
$\eta=\exp(-(\log m)^{A_0})$ and $\rho=\eta^3$. If $S_i$ consists
of $J_i$ intervals, choose $O(J_i+\rho^{-1}\ell)$ centers $a$ in
$S_i$ so that every point of $S_i$ has logarithmic distance at
most $\rho$ from a center. Indeed the total logarithmic length is $\ell$, and each interval can be covered separately
with mesh at most $\rho$.

For each center take a measurement of
$x_i$ with associated function
\[
 W_a(s)=(1+\eta)v_i s-(v_i/\eta)|s-a|.
\]
This is the minimum of the increasing and decreasing affine
branches obtained by expanding the absolute value. Within
logarithmic distance $\rho$ of $S_i$ there is a center $a$ with
$|1-a/s|\le e^{2\rho}-1<\eta^2$, so $\max_a W_a(s)\ge v_i s$. On the whole plane
$(W_a(s))_+\le(1+\eta)v_i s_+$, where $s_+=\max(s,0)$.
Indeed $W_a(s)\le0$ for $s\le0$, and positivity requires
$|1-a/s|<\eta(1+\eta)$ for $s>0$. Thus the positive part is
confined to logarithmic distance $O(\eta)$ from its center. Recording $x_i$ on $K_i$ gives evaluations at its vertices with
intercept zero, hence an observation on $h_{K_i}$. For a nonnegative homogeneous function $U_1$ of degree one vanishing on $s\le0$, polar coordinates give
\[
 \int_{s(P)\in S_i} U_1(P)\,d\Lambda(P)
       =\int U_1(\cos\theta,\sin\theta)\,\tfrac{d\theta}{2}\int_{S_i}\frac{ds}{s}.
\]

\proofstep{2}{The total increment and the height}
For a whole family on one input, \cref{cor:eprenvelope} bounds
the normalized increment by the integral of
$(\max_a W_a-h_{K_i})_+$ against $\nu_t$. Summing separate
integrals for the centers would count the same points many times.
By $\nu_t\le\Lambda$ this integral is at most the $i$-th summand
of $B_{\rm in}$ plus $O(\eta v_i(\ell+J_i))$.

Indeed on rays $P=u(\cos\theta,\sin\theta)$ with $\cos\theta>0$ we have
$s(P)=u\cos\theta$ and $du/u=ds/s$. Enlarging each interval by
$O(\eta)$ in logarithmic coordinates adds at most $O(J_i\eta)$
to the total logarithmic length even when the enlarged intervals
overlap. On this enlarged set the excess from using $(1+\eta)v_i s$
in place of $v_i s$ is at most $\eta v_i s$ pointwise. Use
$\int s_+\,\tfrac{d\theta}{2}=1$ in the radial formula above. The errors sum
to $o(l)$ by the choice of $A_0$ and the quasi-polynomial bounds.

To bound the height raise all intercepts for one $i$ by the
same sufficiently small $\epsilon>0$. This leaves the reference
terms unchanged since their row and evaluation degrees agree.
In the original near-optimal sector the weighted value per copy
increases by exactly $\epsilon\sum_{a\ {\rm on}\ i}k_a(t)$ by
\eqref{eq:esbinomial}, summing over measurements of $x_i$ only.
This gives a lower bound for the change, up to $o_t(1)$.

For an upper bound apply \cref{cor:eprenvelope} with the
observation on $h_{K_i}$, keeping all other measurements fixed.
The maximum over $a$ rises by $\epsilon$. It can increase the
envelope only where $s\ge s_i/2$ and $2v_is\ge h_{K_i}$. Indeed
the increasing branch of each $W_a$ is strictly negative at
$s_i/2$ for small $\eta$, so it stays negative to the left
after a sufficiently small shift. To the right we may require
$\epsilon\le(1-\eta)v_i s_i/2$, giving
$(1+\eta)v_i s+\epsilon\le 2v_i s$. Comparing the bounds,
dividing by $\epsilon$ and taking the limit along $\mathcal U$
gives, by radial integration,
\[
 \sum_{a\ {\rm on}\ i}\bar k_a\le
 \int_{\{s\ge s_i/2,\ 2v_i s\ge h_{K_i}\}}d\Lambda
 =\frac2{s_i}\int_{\{s>0,\ 2v_i s\ge h_{K_i}\}}s\,\tfrac{d\theta}{2} .
\]
Multiplying by $1+h_i$, summing and applying \eqref{eq:escost} gives
$\sum_{i,a}(1+h_i)\bar k_a\le 2lm^{2+50\delta_1}$,
with $a$ running over the centers for $i$.

For a measurement with midpoint $a\ge s_i$ the increasing branch
is negative and strictly below its decreasing branch on $s\le s_i/2$
for small $\eta$. Hence \cref{lem:esdegree} at $s_i/2$ gives
$D_{f,a}\le 2/s_i$ and
\[
 \sum_{i,a}D_{f,a}\ll\sum_i\frac{J_i+\ell/\rho}{s_i}.
\]
This is at most $l$ times a quasi-polynomial bound. Take $R$ a
sufficiently large power of $\log m$ in the binomial inequality
preceding \eqref{eq:essaving}. The exponential remainder
$e^{-R}\sum_{i,a}D_{f,a}$ is $o(l)$, and $2(1+R)$ is absorbed
by $m^{10\delta_1}$.

These bounds for the increment and the degrees use only the
size conditions.

\proofstep{3}{The common dilation in the spectral test}
For the certificates we now use the universal implication of
\S\ref{sec:esdata}. Fix a target horizontal coordinate $\sigma$ and choose $\lambda_0\in \mathcal L^\circ$ with $|\log(p\sigma/\lambda_0)|\le\rho$. Divide all vectors by $\sigma$. This extends to a homeomorphism of $M$ preserving cuts and the closed addition relation. A residue function held on a polytope $U$ lifts by choosing
one representative of each value, the same at every vertex.
It is evaluated at the vertices with intercept zero, giving all
levels on the support function $h_U$.

At our unramified place $h(x_i)^p\equiv x_i\bmod p$. Thus the available first-level function is $\max_a W_a(ps)/p$. If $\lambda_0s/\sigma\in S_i$, then
\[
              ps=(p\sigma/\lambda_0)(\lambda_0s/\sigma)
\]
lies in the required neighborhood and this function reaches $v_i s$. The same $\lambda_0$ works simultaneously for every input and every point of the test. At threshold $3\sigma/4$ both premises therefore hold in the
rescaled algebra. Indeed $h_U(P)=\sigma h_U(P/\sigma)$, and
$v_i s=\sigma V_i\cdot(P/\sigma)$. Thus the strict inequalities
at threshold $3/4$ give the required strict inequalities before
rescaling. The target has rescaled horizontal coordinate one,
so admissibility gives the conclusion there. Apply \cref{thm:eprtransfer} to the compact inverse image, with continuous gap $3s/4$, to obtain the simultaneous strict certificates.
\end{proof}

The estimate for the normalized increment is one-sided. For example let $E$ be a
singleton, take one output index, a single input function $x_1=0$ and output
$y=0$, and set $K_1=\{O\}$, $s_1=v_1=1$, $h_1=0$, $S_1=[1,q]$.
The spectral conclusion holds because zero has empty last spectrum.
The left side of \eqref{eq:escost} is one. The bound for an independent residue
is $\ell\int s_+\,\tfrac{d\theta}{2}=\ell$, whereas every decomposition on this input is
its own reference system. The normalized increment is therefore zero. The upper
bound alone suffices in what follows.

\subsection{The arithmetic upper bound}

Why do we need three groups of measurements? To recover
an auxiliary index by \cref{lem:eprfrobenius} at a split
prime $p_*$ we want
intervals which, in logarithmic coordinates, cover the
line under translation by multiples of $\log p_*$.
We shall take $\log p_*$ of order $m^2$ so that reduction
is injective on a sufficiently large set of auxiliary values.
For each component of $H_{\rm band}$ in \cref{lem:esbands}
the first group gives an interval of bounded logarithmic
length. There are $\asymp\log m$ such components.
Each such interval supplies a further condition of order one
at split primes for the next group.

In \eqref{eq:essaving}
the sum of the corresponding weights enters the exponent
with a minus sign. We choose the number of intervals in
the second group to be a sufficiently large constant times
$\log m$. This makes the errors small enough to sum over
the $O(m^2)$ intervals of the third group.

\begin{prop}[Arithmetic estimate]\label{prop:esupper}
Fix $0<\delta<10^{-3}$, $\delta_1=\delta/1000$ and $h\in\operatorname{Gal}(K/\Q)$.
Fix a sufficiently large split prime $q$ with a principal prime ideal
$(\alpha)$ above it. Let $X\to\infty$ with
$m=q^u\asymp X^{1/2-\delta}$. Assume that
$\mathcal L^\circ\subset \mathcal L$ and $H_{\rm band}$ satisfy the size, separation and
fundamental domain conditions of \cref{lem:esbands}, in particular
$|\mathcal L\setminus \mathcal L^\circ|_{\log}\le m^{-3}$ and $\asymp\log m$
components of\/ $\log H_{\rm band}$ of lengths and intervening gaps
$\asymp1$. Suppose the simultaneous surplus \eqref{eq:esbands}
holds. Then every family admissible in \S\ref{sec:esdata}
for these data satisfies
\[
                    J(T^+)\le H(T)+B_{\rm in}+o(l).
\]
\end{prop}
\begin{proof}
\proofidea{The prime surplus first gives a saving on a collection of intervals. We use each of these intervals to obtain a new contribution at split primes. The third group of intervals covers a full logarithmic period for an auxiliary prime. Interpolation then recovers the exact outputs.}
We make three groups of measurements of $w=h(y)$. The distinction between $w$ and $y$ matters if the class in \eqref{eq:esbands} is inert.

\proofstep{1}{Choice of the facets}
The regularity of the bands gives a positive lower bound,
independent of $X$, for the component lengths of $\log H_{\rm band}$.
Fix $0<r_0<\log 2$ less than one quarter of this bound. For each $S>0$ take one measurement per output. In the three
successive groups use $a=1/2,1/5,1/16$, respectively. Start
with the function $as-C|s-S|$, with $C>2$ a sufficiently large
constant. Its nonnegative set lies strictly inside
$|\log(s/S)|<r_0$. On a smaller interval
$|\log(s/S)|\le r_1$, \phantomsection\label{guide:core}called the \emph{core}, the function
exceeds $0.8as$, and on all $s>0$ it is less than $1.1as$.
We need these same inequalities with each facet active only
on a short interval.

Write $x=s/S$ and divide the two branches by $S$, obtaining
$(a+C)x-C$ and $(a-C)x+C$. Add a sufficiently small positive
multiple of $(x-1)^2$ to each and replace each resulting convex
function by the maximum of its tangents on a fine mesh of
$[1/2,2]$. The error of a tangent is the coefficient of the
quadratic times the squared distance to its point of contact.
Thus an affine function realizing the maximum has its point
of contact within one mesh step of $x$. Two points where the
same tangent realizes the maximum are at most two mesh steps
apart, and the derivative of $\log x$ is at most two here.
Consequently the logarithmic diameter of every active set
can be made arbitrarily small.

The slopes keep their signs and are uniformly bounded. The
strict inequalities at $x=1/2$ and $x=2$ persist for a sufficiently
small quadratic coefficient and fine mesh. By monotonicity we
have $f<0$ and $f<g$ for $s\le S/2$, and $g<0$ for $s\ge2S$.
Thus there are no further active points. On $[1/2,2]$ the strict
bounds on the core, the positive part and its support persist
by uniform approximation.

Rescale and perturb the finitely many intercepts independently.
The strict bounds, including the diameter bound, persist in an
open neighborhood. Indeed, otherwise a sequence of perturbations
tending to zero would give two limiting active points for the
same original facet violating the strict diameter bound, by
compactness. The ties at zero lie on finitely many hyperplanes
and the joint increment is differentiable almost everywhere.
We can therefore arrange both a unique highest facet of $g$ at
zero and joint differentiability for the whole new group at once.
For $r_1$ take the minimum of the three core radii.
This is a positive constant independent of $X$. Only the fineness
of the mesh and the size of the perturbations must accommodate
the small diameter required for the active sets. On the support of $W_+$ we have $W(s)<1.1as$ and $s<2S$,
so $P_W\le\sup W_+\ll S$. Taking $s_0=S/2$ in \cref{lem:esdegree}
gives $D_f\le2/S$.

\proofstep{2}{The prime surplus for the first group}
For each component of $X^{-1}H_{\rm band}$ choose the geometric
mean of its endpoints as the parameter $S$ and adjoin the measurements at these values of $S$ simultaneously. Require every active set to have
logarithmic diameter $<\rho/2$. For any active facet choose
$s$ in its active set. Since $|\log(s/S)|<r_0$ and the logarithmic
radius of the component exceeds $r_0$, we have $Xs\in H_{\rm band}$.
Apply \eqref{eq:esbands} at $Xs$. Each contributing prime has
$ps\in \mathcal L^\circ$ and $p\ge X/m^{2\delta_1}>m$.

For all $s'$ in a
closed neighborhood of the active set we can ensure
$|\log(s'/s)|<\rho$. Thus the same prime gives the certificates
of \cref{lem:eslow} on the whole neighborhood. They are strictly
above $W$ since $1.1a<3/4$. At such primes the normalized local
weights sum to $\omega_p(h)$ over the places of the indicated
Frobenius class. Taking $m$ levels at each of these places gives
$\Gamma_i\ge mc_*+m^{\delta_1}$ for each active
facet $i$, per unit of normalized degree. Its term
in \eqref{eq:qwglobal} is $b_i\Gamma_i$, possibly zero.
The separate width hypothesis gives $h_w\le mc_*+o(\log m)$,
since $h$ permutes the embeddings.

For the entire group take the union of the finite lists of places, assigning multiplicity zero to an unused facet at a place. At a given place a common auxiliary construction for all the requested certificates exists by the finite concatenation after \cref{thm:eprtransfer}. The sum of the auxiliary integral bounds can be made arbitrarily
small since the list has been fixed. We may therefore apply \eqref{eq:essaving} with $a'=r/2$ and $r=m^{\delta_1}/2$. There are $O(l\log m)$ measurements and $m^{-\delta_1}/X\le S\le m^{\delta_1}/X$. Hence $\sum_{\rm new}D_f\ll l X m^{\delta_1}\log m$. To pass from the normalized degrees to the increment we use $\max P_W\ll m^{\delta_1}/X$ in \eqref{eq:localgain}. The total increase is at most a constant times
\[
 \frac{m^{\delta_1}}{Xr}\left(lm^{2+60\delta_1}
           +e^{-r/2}lXm^{\delta_1}\log m\right)=o(l).
\]
Here $X\asymp m^{1/(1/2-\delta)}$ and $1/(1/2-\delta)>2+60\delta_1$.

\proofstep{3}{The two later groups}
Suppose the preceding group supplies $B_0$ disjoint cores of
logarithmic radius $r_1$ with $B_0\gg\log m$ and centers at most
$m^{\delta_1}/X$. \phantomsection\label{guide:batch}Add one measurement per output for sufficiently small $S$, calling these measurements a batch. At a point $s$ of
an active set use two lists of places.
\begin{itemize}
\item At places with Frobenius $h^{-1}$ and $ps\in \mathcal L^\circ$,
use $m$ levels as above.
\item At completely split primes with $ps$ in an old core of
half radius, use \emph{all} places over the prime. Here
$w^p\equiv w\bmod p$, so the previous observation supplies level
one on $W_{\rm old}(ps)/p$.

The latter exceeds $W$ since
$0.8a_{\rm old}>1.1a$.
\end{itemize}
The lists are disjoint because the old cores lie below $\mathcal L^\circ$
for large $X$. A logarithmic diameter $<\min(\rho,r_1)/2$
ensures the required closed neighborhoods for both lists, and
all lower cutoffs on $p$ hold for sufficiently small $S$.

For fixed old data \cref{cor:late} gives limiting weight
$\log(B/A)/2$ on $A\le ps\le B$ for either rule before multiplication
by its level. At each $X$ we fix the finite list of intervals
before decreasing $s$. In the first rule the sum of the absolute
errors can therefore be made smaller than $1/(2m)$ before
multiplication by $m$. In the second rule each half-radius core
has logarithmic length $r_1$. Using at least half its limiting
weight $r_1/2$ gives a contribution of at least $r_1/4$ per core. These choices hold simultaneously for all $0<s<s_0$ for some $s_0>0$, and all active $s$ lie below $2S$.

Thus, uniformly for the new batch once $S$ is small, the gain is at least
\[
             mc_*-1+\kappa B_0,\qquad \kappa=r_1/4 .
\]
Indeed the logarithmic length removed in passing from $\mathcal L$ to
$\mathcal L^\circ$ is at most $m^{-3}$, so after multiplication by $m$
the limiting weight decreases by at most $m^{-2}/2$. Take $r=\kappa B_0/2$ to absorb the unit loss and the uniform $o(\log m)$. The bound for $U$ after \eqref{eq:essaving} uses only earlier measurements. We can therefore take $S\le le^{-r/2}/(1+U)$. With $P_W\le C'S$, \eqref{eq:essaving} bounds this batch by
\[
                 O\left(\frac{C'}r(SU+le^{-r/2})\right)
                       =O(C'le^{-r/2}/r).
\]
Choose $\lceil C_0\log m\rceil$ disjoint second cores at successive such values of $S$.

Their total contribution is $o(l)$ for any fixed $C_0$. Taking $C_0>12/\kappa$ makes $e^{-r/2}\le m^{-3}$ in the third group. Apply \cref{cor:late} with $s=e^{-m^2}$ and the fixed interval $[1,2]$ for the split class. Its positive limiting weight supplies a split prime $p_*\in[e^{m^2},2e^{m^2}]$, so $m^2\le\log p_*\le2m^2$ for large $m$. Choose a finite set of points on $\R/(\log p_*)\Z$ so that
every point is within $r_1$ of a chosen one. Equally spaced
points give such a set of size $O(m^2)$. Each center can be translated left by as many periods as necessary, after the preceding values of $S$ have been fixed. These $O(m^2)$ third batches have total normalized increment
$O(lm^2m^{-3}/r)=o(l)$, and the union of their cores covers
$(0,\infty)$ under multiplication by $p_*^\Z$. The ratio of the endpoints used to find this prime is fixed.

\proofstep{4}{A box on which reduction is injective}
For each output we use two successive interpolation maps at
$V=D/100$. The first recovers powers of $w=h(y)$, and the second
recovers the basis vector indexed by $y$. We shall bound the
increase in value by a quantity exponentially small in $m^2$,
uniformly over the outputs. Their widths remain as before.

Fix an integral basis of $\mathcal O$ and let $\|z\|_{\rm co}$ be the largest absolute value of the integer coordinates. There is a constant $C_K\ge1$ such that
\[
 \|zw\|_{\rm co}\le C_K\|z\|_{\rm co}\|w\|_{\rm co},
   \qquad |N_{K/\Q}(z)|\le C_K\|z\|_{\rm co}^2 .
\]
Indeed the structure constants for multiplication are fixed integers and the norm is a fixed quadratic form. Choose $0<c_K<1/(2\sqrt{C_K})$ and put
\[
 L=\lfloor c_K\sqrt{p_*}\rfloor,\qquad
 \mathcal Z=\{z\in\mathcal O:\|z\|_{\rm co}\le L\}.
\]
Here $L$ denotes a box radius only within this interpolation.

For distinct $z_1,z_2\in\mathcal Z$ the absolute norm of the difference is an integer between one and $4C_KL^2<p_*$. Reduction at any place over $p_*$ is thus injective on $\mathcal Z$, since a nonzero difference in the corresponding ideal has norm divisible by $p_*$. Use a separate factor with assignment set $\mathcal Z$,
independent of the original assignments. Its index $z$ ranges
over the whole box and is held at $O$. Write $\mathcal C$ for
the asymptotic value for $H$ of this factor with the following decompositions and
$\mathcal C_{\rm ref}$ for the sum of its reference values.

For each measurement in the third group on this output alone,
take a decomposition of $z\in\mathcal Z$ for the three functions
$f,g,V\cdot P$. The increasing branch $f$ is uniquely lowest at
zero. On the cores the resulting observation reaches $V\cdot P$. The depth $a=1/16$ suffices, since $0.8a>1/100$. Over $K$ choose a parameter-one admissible $\mathfrak p_*$ at $v_*\mid p_*$ and use the residue functional $J_{\mathfrak p_*}$ over $\F_{p_*}$ of \cref{lem:qwadelic}, dominated on reductions by the same $H$. Apply \cref{lem:eprfrobenius} with $S$ the union of the third cores and $v=1/100$. The error $O_{p_*,S}(1/t)$ suffices since $t$ tends to infinity before $m$.

The resulting index at $V$ determines $z$ because reduction is
injective on the box. After adding this copy, deleting the
decompositions cannot increase the normalized asymptotic value
by \cref{thm:eprmask}. The remaining shared index has value $|V|\log|\mathcal Z|$. Comparison sector by sector with $H$ and equality of the reference values give
\[
          \mathcal C-\mathcal C_{\rm ref}
                   \ge |V|\log|\mathcal Z|-o_t(1)
\]
for this separate factor.

\proofstep{5}{Interpolation in a common parameter}%
\phantomsection\label{guide:interpolation}%
Write $\mathcal R,\mathcal R'$ for the asymptotic values for $H$ with all measurements, respectively before and after appending this one exact output at $V$. Let $M_0$ be the number of distinct values of $w$ for this output. Its coordinate radius $R_w=\max\{1,\max \|w\|_{\rm co}\}$ is at most $\exp(O_{K,q}(m))$ by the width hypothesis and equivalence of the two norms. Hence $M_0\le(2R_w+1)^2=\exp(O_{K,q}(m))$. Take
\[
                 B=\lfloor p_*^{1/3}\rfloor,\qquad N_c=BM_0+1
\]
copies per interpolation block and interpolation nodes,
respectively. The $B$ copies keep separate degree lists.

Fix $B$ before taking the asymptotic value limit. That limit uses
$N\to\infty$ copies of the entire block. In each block one
index $c$ is shared across its $B$ systems, and the $N$ indices
vary independently. The maps below act separately in each block
and preserve every degree total. Choose $N_c$ distinct nodes $c\in\mathcal O$ with $\|c\|_{\rm co}\le\lceil\sqrt{N_c}\rceil$, possible since the coefficient lattice has rank two. Their reductions need not be distinct. The interpolation at these nodes takes place over $K$.

Share the single index $c$ at $O,V$ and every point of the third measurements on this output index. The positions lie on a segment of bounded length by the slope bounds. If $U_c$ is this holding set, the increase per block is
$W(U_c)\log N_c=O(\log N_c)$, shared by all $B$ copies. In each copy also share between $O$ and $V$ an independent
index $z'$ ranging over the integer box $\mathcal Z'$ of
coordinate radius $L+E_*$, where
\[
             E_*=\left\lceil C_K R_w\lceil\sqrt{N_c}\rceil\right\rceil .
\]
By construction $z+cw\in\mathcal Z'$ for all our choices. Counting the two integer coordinates gives
\[
 \log\frac{|\mathcal Z'|}{|\mathcal Z|}
     =2\log\left(1+\frac{2E_*}{2L+1}\right)
     \ll_K \frac{R_w\sqrt{N_c}}{\sqrt{p_*}}
     \le p_*^{-1/3}\exp(O_{K,q}(m)).
\]
The choice $L\asymp\sqrt{p_*}$ makes this ratio of
cardinalities close to one while preserving injectivity on
$\mathcal Z$.

More explicitly, let $\mathcal N$ be the set of nodes. A single
block has assignment set $E^B\times(\mathcal Z')^B\times\mathcal N$,
whose full tuple is held at $O$. The $B$ systems have separate rows
and evaluations. In $N$ blocks each such index therefore has its own
total over $N$ copies. Before adjoining the decompositions below,
additivity gives the value per block
$B\big(\mathcal R+|V|\log|\mathcal Z'|\big)+W(U_c)\log N_c$.

The three summands of
\[
                  z'-cw=-c(w+Y)+cY+z'
\]
have observations on $f,g,V\cdot P$, respectively. Indeed, $c$
is available at every evaluation and at the row, and $z'$ is held
at $V$. Thus $z'-cw$ has an observation on $F=\min(f,g,V\cdot P)$.
It is also available at $O$, giving an observation on $\max(0,F)$.
Since $F(0)<0$, \cref{thm:eprmask} permits the corresponding
auxiliary decomposition at precisely its reference value.

At $O$ the assignment determines $w$, and both $c$ and $z'$ are
present. Project onto the coordinates with $z'-cw\in\mathcal Z$
and record $z=z'-cw$ in place of $z'$. For each $w,c$ this
keeps exactly one coordinate $z'=z+cw$ for each $z\in\mathcal Z$.
Sum out $c$ away from $V$. The new decompositions now have input
$z$, and only the indices at $V$ still depend on $c$.
For each tuple $e=(e_i)_{i=1}^B$ with $0\le e_i<M_0$
choose weights $a_c=a_c(e)$ by the Vandermonde equations
\[
 \sum_c a_c c^j=\one_{\{j=\sum e_i\}}\qquad(0\le j\le BM_0).
\]
Put $D_e=\sum_{i=1}^B e_i$.

If $\ell_c(Z)$ denotes the cardinal polynomial $\prod_{c'\ne c}\frac{Z-c'}{c-c'}$ on the nodes, take $a_c=[Z^{D_e}]\ell_c(Z)$. This compares restriction to the reduced divisor of the nodes
of $\mathbb P^1_K$ with extraction of the coefficient of $Z^{D_e}$,
which may vanish. Indeed evaluation of sections of $\mathcal O_{\mathbb P^1}(N_c-1)$ at these $N_c$ distinct affine points is bijective. Its kernel would consist of polynomials of degree $<N_c$ with $N_c$ roots, and the dimensions agree. The same interpolation works over a finite field when the nodes are rational and distinct, or after extension of constants.

For each fixed index of the remaining coefficient spaces the dependence to be extracted is
\[
       P_e(Z)=\prod_{i=1}^B(z_i+Z w_i)^{e_i},\qquad \deg P_e\le D_e<N_c .
\]
At $V$ use the matrix with row $e$, column
$(c,z'_1,\ldots,z'_B)$ and entry $a_c(e)\prod_i(z'_i)^{e_i}$,
acting as the identity on the other indices there. For each
surviving tuple of assignments and $z_i$ this gives
\[
 \sum_c a_c\prod_i(z'_i)^{e_i}
   =\sum_c a_c P_e(c)=[Z^{D_e}]P_e(Z)=\prod_i w_i^{e_i}.
\]
At infinity this is the constant term of $u^{D_e}P_e(1/u)$ at $u=0$, including when the degree is less than $D_e$. The equality is entrywise. The decompositions on $z$ and all other coefficients now kept
are independent of the common index. Varying $e$ gives the tensor product of the vectors $(1,w_i,\ldots,w_i^{M_0-1})$.

On the distinct possible $w$'s the determinant of the evaluation matrix is the product of the nonzero pairwise differences. The second Vandermonde inverse, taken separately in each copy, therefore recovers the basis vectors indexed by the exact values
of $w$. Applying the bijection $h^{-1}$ to these indices gives
the required values of $y$. No degree index has been altered. Both inversions occur over $K$. Additivity for the two separate factors gives
\[
 B(\mathcal R'+\mathcal C)
     \le B(\mathcal R+|V|\log|\mathcal Z'|+\mathcal C_{\rm ref})+O(\log N_c).
\]
Here the factor on $z$ survives on the left, with its own rows.

It separates because the projection at $O$ kept every $z$ for every original assignment and every $c$, and the new power vector has become independent of $z$. Subtract its asymptotic value, divide by $B$ and take the limit in $t$ along the prescribed ultrafilter. Forgetting the output gives the lower bound. We obtain
\begin{equation}\label{eq:geominterp}
 \begin{aligned}
 0\le\lim_{\mathcal U}(\mathcal R'-\mathcal R)
  &\le |V|\log\frac{|\mathcal Z'|}{|\mathcal Z|}+O\left(\frac{\log N_c}{B}\right)\\
  &\le \exp\big(-m^2/3+O_{K,q}(m)\big).
 \end{aligned}
\end{equation}
Indeed $\log N_c=O_{K,q}(m^2)$ and $\log p_*\ge m^2$. This bound is uniform in the output index, including after earlier output indices have been recovered. It concerns interpolation alone. The three groups of measurements
contribute their own normalized increments.

\proofstep{6}{Passing to the output residues}
Finally reduce the coefficients at $(\alpha)$, keeping distinct
basis vectors for distinct exact output values. Again the reference
values agree and the normalized asymptotic value cannot increase.
For each $i$ the observations of $x_i$ on the functions $W_a$
now give an observation of its residue on their maximum. This
maximum is at least $v_i s$ on $S_i$, whose $q$-power dilates
cover $(0,\infty)$. Apply \cref{lem:eprfrobenius} at $q$ with
$(S_i,v_i)$ to recover the input residue at $V_i$. There are
only finitely many inputs for fixed $X$, so the errors tending
to zero with $t$ still tend to zero in sum. Deleting all
measurements leaves $T^+$.

To make the order of estimates explicit, let $\widehat{\mathcal R}^{\,\rm all}_H$ be the asymptotic value after the measurements of the inputs and the three groups of measurements of the outputs, with the independent reference values subtracted, before any exact output is added. By the preceding reductions
\[
 J(T^+)\le\lim_{\mathcal U}\widehat{\mathcal R}^{\,\rm all}_H
                 +l\exp\big(-m^2/3+O_{K,q}(m)\big)
         \le H(T)+B_{\rm in}+o(l).
\]
In the first inequality the finitely many errors $O(1/t)$ disappear for fixed $X$. In the second, add the successive increments of the three groups to the bound of \cref{lem:eslow} before letting $X$ tend to infinity.
\end{proof}

\section{The increase in value on recording a function}\label{sec:erfreads}

We have proved the upper bound for every admissible family.
We now have to construct one for which the outputs make a
large contribution. To see what has to be measured, suppose
first that an index of size $q$ is shared between $O$ and $D$.
Its value is $\log q$. Adding a copy at the midpoint of
$[O,D]$ leaves this value unchanged. Adding one at $2D$ instead
increases it by $\log q$, since the length of the segment has
doubled. Both assertions follow from the formula for a shared
index in \cref{bg:first}(i). In the construction the new
index is usually a function of several old ones. We begin
by estimating how much its position can contribute.

\subsection{Recording a function at additional points}

We use the word \emph{observation} for what \cite{ERH} calls a
\emph{read}. For the increase on adding copies, and for the rules
for knowledge, see \cite[Lemma~6.1, Definition~6.2, Theorem~6.3, Corollary~6.4,
Lemma~6.5 and Theorem~6.6]{ERH}. For the later observations by powers
see \cite[Definition~8.1, Theorem~8.2 and Corollary~8.3]{ERH}.

\begin{para}
We now determine the increase in value on adjoining a finite observation to the coefficients of the enlarged determinant. We begin with copies of a single index. In \cref{prop:erfreads} we pass to observations of sums in a finite abelian group. We then give rules for proving that a further observation has zero normalized increment and use powers to estimate the increase for a new residue.

We work throughout with the normalized coefficient polynomial of \cref{prop:esfunctor}. A block of variables is a basis of a coefficient space. At any one point all the blocks there may be grouped into a single block indexed by tuples. In a product we use disjoint sets of variables and keep this grouping. All changes of coefficient spaces below can be performed before inserting the last row of the determinant. We compare values only for nonzero tensors unless a convention for zero is explicitly needed. Extension of scalars, interpolation and specialization take place on these coefficients.

We use the geometric tensor functional $p=H$ or $J$ with natural logarithms. Products, sums and diagonal tensors always refer to the grouping of coefficient spaces at each point. Write $\Delta_E(d)$ for the polynomial
$\sum_{a=1}^d\prod_{v\in E}Z_{v,a}$ on a nonempty finite set. Its value is $W(E)\log d$, where in the plane
\[
  h_E(P)=\max_{v\in E} v\cdot P,\qquad
  W(E)=\frac12\int_0^{2\pi} h_E(\cos\theta,\sin\theta)\,d\theta
\]
on the unit circle, with $d\theta$ arc length.

For an abstract finite set of at least two points we shall also use $p=w\log F$ on nonzero tensors, with $w\ge0$ and $F$ a spectral point. Thus $F$ is monotone for local linear images, multiplicative for products and additive for direct sums taken at every point, with $F(0)=0$ and $F(1)=1$. For such an abstract functional $W(E)=p(\Delta_E(2))/\log 2$. The diagonal formula $p(\Delta_E(d))=W(E)\log d$ holds for the restriction to each subset, using trivial factors elsewhere. Indeed, for $d\ge2$ and $m=\lfloor n\log d/\log2\rfloor$, the diagonal of size $d^n$ lies between those of sizes $2^m$ and $2^{m+1}$ in the restriction order.

Divide the resulting inequalities by $n$ and pass to the limit. A singleton has width zero, since a nonzero vector and the unit are local images of one another. On the full set the width equals $w$. The width cannot decrease when the set grows, since we may forget additional copies by sending all of their basis vectors to $1$.

Here is one useful consequence for a proper subset $E$. If $X\ne0$ is supported on $E$, we have $0\le p(X)\le W(E)\log D$, where $D$ is the length of any expression as a sum of simple tensors. Indeed one may extract a nonzero coefficient of $X$ or obtain $X$ from the diagonal of size $D$ by local maps. When $W(E)>0$ we have
\[
 p(X\oplus_E 1)=W(E)\log\big(1+\exp(p(X)/W(E))\big),
\]
where the direct sum separates the summands just at the points in $E$.

To see this, expand its $n$-th tensor power and group summands according to the number $j$ of copies of $X$. All positions in $E$ distinguish the same subset of the $n$ slots. Within the group with $j$ such slots they can put those slots first by a local permutation controlled by the subset. This gives a product of $X^{\otimes j}$ and a diagonal of size $\binom nj$ on $E$. Projection onto each group gives the lower bound
\[
 M_n=\max_{0\le j\le n}
       \left\{j p(X)+W(E)\log\binom nj\right\}
 \ \le\ n p(X\oplus_E 1).
\]
Conversely one obtains the expansion from a full direct sum of these $n+1$ groups by identifying the trivial factors outside $E$, so the upper bound is $M_n+w\log(n+1)$. By the binomial formula $\exp(M_n/W(E))$ is within a factor $n+1$ of $(1+\exp(p(X)/W(E)))^n$. This proves the claim, and the case of zero width already follows from the diagonal bound.

We say that a value is \emph{available} at a point with respect to a chosen expression for the tensor as a sum. In each summand certain factors are specified basis vectors. More precisely, $x$ is available at that point if it is a function of the tuple $a$ of these basis indices there, with the same function $x=\varphi(a)$ for all summands. Thus we can append $x$ by the local linear map $e_a\mapsto e_a\otimes e_{\varphi(a)}$. The map $e_a\otimes e_b\mapsto e_a$ reverses the operation on its image. A value is \emph{held} on a polytope if it is available at every vertex.

We keep the full assignment at $O$, so the other coefficients may depend arbitrarily on that assignment. In particular the proofs will apply after extracting coefficients in \eqref{eq:qzsector}. When we speak of independent indices, we mean that their possible values form a Cartesian product, with a separate summand for every choice.
\end{para}

\begin{para}[A restriction of a linear series]
There is a useful elementary calculation on the curve with which to compare the next lemma. For a line bundle $\mathscr L$ and an effective divisor $D$ on $C$ put $V_D=H^0(C,\mathscr L(-D))$. If $D'\ge D$ and $E$ is effective with support disjoint from $D'-D$, then
\[
 \dim V_{D'}-\dim V_{D'+E}
             \le \dim V_D-\dim V_{D+E}.
\]
Indeed the vanishing order required by both $D'$ and $D+E$ is their coefficientwise maximum. Under the disjointness hypothesis this maximum is $D'+E$. Thus $V_{D'+E}=V_{D'}\cap V_{D+E}$ and the inequality follows from the injection $V_{D'}/V_{D'+E}\hookrightarrow V_D/V_{D+E}$.

With overlap, use the union of jet conditions, namely the coefficientwise maximum of divisors, in place of their sum. For this convention the identity $V_{D'\vee E}=V_{D'}\cap V_E$ always gives the same injection. Thus the rank of the additional conditions can only decrease as the original restrictions increase.

For a coefficient array we compare the increases in $p$ on adjoining an index that is a function of an earlier one. The comparison uses interpolation in one parameter.
\end{para}

\begin{para}[Specialization of the interpolation parameter]
Here is the version of the closure and field assertions of \cite[Lemmas~2.1 and~2.3]{esGeom} sufficient for both interpolations. Let $A,B$ be nonzero tensors over a field $k$ on a fixed set $U$ of at least two points. Suppose local maps with entries in $K[z,z^{-1}]$, for a finite extension $K/k$, send $A$ to a tensor $B(z)$ polynomial in $z$ with $B(0)=B$. Then $p(B)\le p(A)$ for any $p=w\log F$ as above. We denote this kind of specialization by $A\rightsquigarrow B$ and call it a degeneration. In particular we may choose any finite grids of scalars in an algebraic closure, since their entries lie together in a finite extension.

Indeed, keep this construction fixed and take its $r$-th tensor power. At point $i$ the powered local map is a sum of terms $z^a M_{i,a,\beta}\beta$, in which $\beta$ runs through a fixed $k$-basis of $K$, the matrices have coefficients in $k$, and the range of the Laurent exponents has length $O(r)$, by the bounds on the original local map. Extract the constant coefficient of the tensor of the maps applied to $A^{\otimes r}$, and apply a $k$-linear functional $K\to k$ sending $1$ to $1$. The result is $B^{\otimes r}$ because the output before taking powers is polynomial.

In the expansion keep the tuples of exponents summing to zero. The scalar obtained by applying the functional to the product of the basis elements can be absorbed into one local map. Thus $B^{\otimes r}$ is an ordinary sum of $O((r+1)^{|U|})$ local images of $A^{\otimes r}$ over $k$. Folding the full direct sum of the images gives
\[
 r p(B)\le r p(A)+O\big(w\log(r+1)\big).
\]
Dividing by $r$ proves the assertion. All grid sizes in a single interpolation are fixed before taking this limit.
\end{para}

\begin{lem}[Adding copies]\label{lem:erfreveal}
If a basis index with $d$ possible values is available throughout $S$, where $\varnothing\ne S\subseteq E$, appending it throughout $E$ increases $p$ by a nonnegative amount at most
\[
                         (W(E)-W(S))\log d .
\]
This holds also for the abstract spectral functionals just described.
\end{lem}
\begin{proof}
Denote the old and new tensors by $A,A'$. Forgetting all appended indices gives the old tensor as a local restriction of the new one, which proves nonnegativity.

In $n$ copies write $D_0=d^n$ and $M=(1+|E|)D_0$. We claim that there is a specialization as just described from
$A^{\otimes n}\otimes\Delta_E(M)$ to
$(A')^{\otimes n}\otimes\Delta_S(D_0)$. On a finite full set $U$ with $W(U)>0$, $F(X)=\exp(p(X)/W(U))$ on nonzero tensors and $F(0)=0$ defines a spectral point by the direct sum and product rules. This applies to $H,J$. At a single point or for a functional of full width zero the assertion is immediate. We may also suppose $|E|\ge2$.

Choose distinct scalars for the $D_0$ possible sequences $x$, and another grid of $M$ scalars $y$. Use the first grid also for an independent index $u$. Put $v(z)=(1,z,\ldots,z^{D_0-1})$. Keep the old indices. For a parameter $\lambda\ne0$, replace the $y$ index at the points of $S\setminus\{o\}$, $o\in S$, by $v(y-\lambda x)$, and on $E\setminus S$ by $v(y/\lambda)$. At $o$ replace it by
$\sum_u \ell_y(u+\lambda x)e_u$, where $\ell_y$ is the cardinal Lagrange polynomial of the $M$-point grid. Only the points of $S$ have used $x$. The product of the other entries has degree at most $(|E|-1)(D_0-1)<M$ in $y$.

For a fixed input sequence and fixed exponents $j_z\in\{0,\ldots,D_0-1\}$ on $E\setminus\{o\}$, the identity on this coefficient is
\[
 \begin{aligned}
 &\sum_y\ell_y(u+\lambda x)
       \prod_{z\in S\setminus\{o\}}(y-\lambda x)^{j_z}
       \prod_{z\in E\setminus S}(y/\lambda)^{j_z}\\
 &\qquad=\prod_{z\in S\setminus\{o\}}u^{j_z}
       \prod_{z\in E\setminus S}(x+u/\lambda)^{j_z}.
 \end{aligned}
\]
The sum is taken over the interpolation grid of $M$ scalars. This is once again evaluation on the affine chart of $\mathbb P^1$, this time with two values to be separated by specializing the parameter at infinity.

We obtain $v(u)$ and $v(x+u/\lambda)$ on the respective sets. Thus after summation the entries are polynomials in $\lambda^{-1}$. We use $z=\lambda^{-1}$ as the specialization parameter and invert the two Vandermonde changes of basis by fixed local matrices. The inverses exist since the grid elements are distinct. In the resulting tensor $u$ is independent of the original assignment and is copied throughout $S$. The new copies of $x$ on $S$ are already available locally. The sequence $x$ specifies the $n$ new observations and $u$ indexes the independent diagonal on $S$. This proves the claim, and gives
\[
 n(p(A')-p(A))\le (W(E)-W(S))\log D_0+W(E)\log(1+|E|).
\]
Divide by $n$ and let $n$ increase.
\end{proof}

\begin{para}
For $B\ne\varnothing$ write $W(Z\mid B)=W(Z\cup B)-W(B)$. Applying \cref{lem:erfreveal} to the diagonal on $B$ gives
\[
 W(E\mid B)\le W(E)-W(S)\qquad(\varnothing\ne S\subseteq E\cap B).
\]
In particular $W(Z\mid B)$ decreases weakly under enlargement of $B$, by taking $E$ to be the smaller base together with $Z$. In the plane the width depends only on the convex hull. Thus we may copy an index from a set on which it is held to finitely many points of its convex hull without changing $p$. By a copy on a polytope we mean copies at its vertices and at any further points of the polytope needed for a local map. We keep the original indices until the last application of the local map.
\end{para}

\begin{prop}[The normalized increment for a finite observation]\label{prop:erfreads}
Take $p=H$ or $J$ on the plane. Let $x$ be a function of the full assignment at $O$ with values in a finite abelian group $G$. Fix a list $K_1,\dots,K_k$ of compact polytopes containing $O$. By a \emph{finite additive observation} of\/ $x$ on this list we mean the following construction. For each assignment adjoin at the center all tuples $(u_i)\in G^k$ with $\sum_i u_i=x$, and put a copy of\/ $u_i$ on $K_i$.

\phantomsection\label{guide:shares}We call the summands $u_i$ the \emph{shares} of\/ $x$. Here we use only addition in the group. For the polynomial construction in the theory of secret sharing see \cite{Shamir}. The first $k-1$ range independently over $G$ and the last is determined by the equation. More explicitly, replace the central basis vector for an assignment $c$ by the sum, over these choices, of the basis vectors $(c,u_1,\ldots,u_k)$, attaching the indicated copies of each $u_i$ in the corresponding summand. Every such summand has the original coefficient of the assignment.

Put $h_i=h_{K_i}$ and $f=\min_i h_i$. Thus $f(P)$ is the smallest of the support values in direction $P$
of the polytopes on which the summands are recorded. This is
the function associated to the finite observation. For example,
with two segments $[O,D]$ and $[O,(0,1)]$ the function is
$\min(s_+,r_+)$ at $P=(s,r)$. Its value can be positive only
when both support values are positive. It is nonnegative, positively homogeneous and piecewise linear. The \emph{baseline} is the value of the same observation with $x=0$ on the unit tensor. It equals
\[
 B(K_1,\ldots,K_k;G)=(\log|G|)\int\left(\sum_i h_i-f\right)\tfrac{d\theta}{2} .
\]
For an initial tensor $A$ and the resulting tensor $A'$ define the \emph{normalized increment} by
\[
 I_p(x;f)=p(A')-p(A)-B(K_1,\ldots,K_k;G).
\]
For a fixed $A$ and $x$ this increment is nonnegative, vanishes at $f=0$, and for a second list with associated function $g$ satisfies
\[
 I_p(x;g)-I_p(x;f)\le(\log|G|)\int (g-f)_+\,\tfrac{d\theta}{2} .
\]
In particular the list enters only through its function, and pointwise enlargement of the function cannot decrease the increment.

For several observations the choices of shares are independent over each fixed assignment. To normalize their joint increment we subtract the sum of their baselines. The joint increment is convex in the individual nonnegative multipliers of their functions. If\/ $x$ ranges independently over $G$ and is copied on $U\ni O$, so its factor is a diagonal of size $|G|$, then
\[
                  I_p(x;f)=(\log|G|)\int(f-h_U)_+\,\tfrac{d\theta}{2} .
\]
\end{prop}

\begin{proof}
\proofidea{We first represent each function by a finite list of polytopes and prove monotonicity without computing the baseline. Enlarging all the polytopes to their common convex hull gives one bound on the baseline. Separating one share at a time gives the other.}

\proofstep{1}{Representation by polytopes}
We first record the elementary polyhedral facts needed here and for the nonhomogeneous observations below. A projection of a polyhedron given by finitely many weak linear inequalities is again such a polyhedron. To eliminate a coordinate, keep inequalities not involving it and require every lower bound for it to be at most every upper bound. These conditions are also sufficient, including the cases where one list is empty. Iteration gives the assertion.

In particular the epigraph of the distance to a closed nonempty polyhedron in a polyhedral norm is a polyhedron. Indeed one imposes membership of a new point in the polyhedron and a bound on its distance to the argument, then projects. The infimum is attained by compactness of bounded closed sets. A finite convex function on the whole plane with polyhedral epigraph is a maximum of finitely many affine functions, by reading the lower bounds on its last coordinate. In the homogeneous case we may take just the linear parts by evaluating at $tP$, dividing by $t$ and letting $t$ tend to infinity.

Every continuous nonnegative homogeneous piecewise linear function with finitely many pieces is the minimum of finitely many support functions of polytopes containing $O$. This gives a finite observation with the prescribed function. On each closed polyhedral cone of linearity, extend the linear function to the plane and add a sufficiently large multiple of distance to the cone in a polyhedral norm. Indeed the difference between the original function and this linear extension vanishes on the cone and is globally Lipschitz, by subdividing a segment at the boundaries of the finitely many pieces and using the largest of the slopes.

Thus adding its Lipschitz constant times the distance suffices. The resulting majorant agrees on the cone. It is a maximum of linear functions, hence the support of the hull of their slopes. We may include $O$ in that hull since the majorant is nonnegative. Take the minimum of these majorants.

\proofstep{2}{Nonnegativity and monotonicity}
We first prove nonnegativity and monotonicity under inclusion of polytopes. We take the actual value of the observation of zero as baseline and postpone its calculation. All copies on the polytopes can be interpreted using finite lists throughout. Whenever extra copies inside a hull are required, adding them leaves $p$ unchanged and the reverse map simply forgets them. The following criterion for vanishing will be used repeatedly. If $x=\sum v_i$ with $v_i$ available on $K_i$, the transformations $u_i\mapsto u_i-v_i$ and their inverses at those points and at $O$ separate off the observation of zero as an independent factor. Thus the normalized increment is zero.

For fixed lists, joint convexity under scaling follows from convexity in the positions and homogeneity of each separate baseline. If $x$ is held on a polytope containing a neighborhood of $O$, the decomposition $x+0+\cdots+0$ works for all sufficiently small dilation factors. For each such factor first supply its required copies at the finitely many vertices inside that polytope without changing $p$. We may also add those copies after the observation with the same effect, since we keep all the original indices. Convexity of the increment then implies its nonnegativity for every positive dilation factor, since each secant slope to the right of a constant initial interval is nonnegative.

In this argument one scales a fixed presentation of the observation, keeping all blocks distinct even at coincident positions. In general first put copies on the vertices of a small square about $O$ and let the square contract. The movement bound applies before and after the observation. For a square of circumradius $\delta$ the error at each comparison is at most $4\delta\log|G|$, and coincident copies at $O$ change neither value. Nonnegativity follows.

Enlarging the polytopes one by one can only increase the normalized increment. Indeed adjoin both lists, in both orders. After the larger observation its shares give a decomposition on the smaller polytopes, so the smaller observation has normalized increment zero. In the reverse order the larger observation has nonnegative normalized increment. Given the initial assignment the two sets of shares range independently, so the final tensors coincide up to a permutation of basis vectors, and the two baseline subtractions have the same sum in either order.

\proofstep{3}{A lower bound for the baseline}
Call the proposed integral for the baseline $B_*$, including its factor $\log |G|$. To prove $B\ge B_*$ observe that adding the same polytope $Z\ni O$ by Minkowski addition to all the $K_i$ increases $B$ by at most $(k-1)W(Z)\log|G|$. Use copies at all sums of vertices. Subadditivity in simultaneous placements follows from convexity and homogeneity. For each $i$ index the copies by pairs of vertices $(v,z)$ of $K_i,Z$ and use $v+z$ as their positions. Applying convexity at the midpoint of the placements at $v$ and at $z$, then multiplying by two, bounds the value at $v+z$ by the sum of their values.

The two separate placements recover, respectively, the original copies with repetitions and a diagonal of size $|G|^{k-1}$ on $Z$. Indeed in the latter placement all the shares occur together and the first $k-1$ are arbitrary. The change in $B_*$ is exactly this upper bound. Hence the common addition can only decrease $B-B_*$.

For $k=1$ both baselines are zero. For $k>1$ we shall enlarge each $K_i$ in turn to the convex hull of the entire list. Before doing this make one common addition $Z$ such that, at each step, the minimum of every nonempty sublist of the supports is convex. To see the existence of $Z$, express each of the finitely many original minima as a difference of supports. Use $\min(a,b)=a+b-\max(a,b)$ and
\[
             \max(a-b,c-d)=\max(a+d,c+b)-b-d.
\]
The sum of the polytopes of the subtracted supports works, and these polytopes can all be taken to contain $O$.

Indeed adding a common support commutes with both the minimum and the maximum. For each original minimum this common addition cancels its subtracted support and leaves a sum of supports. In this new chain suppose $h$ increases to $h'$ and the minimum of the other supports is $g$. Since $g$ is a support it is the support of the intersection of the other polytopes, by their defining inequalities.

At the vertices of that intersection all the other shares are available, so their negative sum gives the remaining share. Its current support can therefore be taken to be $\max(h,g)$. By \cref{lem:erfreveal} the increase of $B$ is at most
\[
            (\log |G|)\int\big(\max(h',g)-\max(h,g)\big)\,\tfrac{d\theta}{2} .
\]
This is the increase of $B_*$ by $h-\min(h,g)=\max(h,g)-g$. At the end all $k$ polytopes coincide and the first $k-1$ shares determine the last. Hence the two expressions agree by the diagonal calculation. Working backward gives the desired inequality, including removal of $Z$.

\proofstep{4}{An upper bound by induction}
For the upper bound argue by induction, starting with $B=B_*=0$ for one share. Let $x$ range independently over $G$ on $K_k$ and observe it on the first $k-1$ polytopes. After changing $x$ to $-x$ this is the baseline tensor of length $k$. Enlarge each of the first polytopes to $K_i\vee K_k=\operatorname{conv}(K_i\cup K_k)$. The first $k-1$ shares now range independently, and at every vertex of $K_k$ their sum gives $x$.

We may therefore remove the old copies of $x$ by a reversible change on the indicated summands. The enlarged tensor has the value of the product of the independent diagonals. With $g=\min_{i<k}h_i$, monotonicity of the normalized increment, cancellation of the common starting value on $K_k$ and induction for both shorter lists give
\[
 B-(\log|G|)\int\left(\sum_{i<k}h_i-g\right)\tfrac{d\theta}{2}
       \le(\log|G|)\int\max(g,h_k)\,\tfrac{d\theta}{2} .
\]
Indeed the shorter enlarged baseline has integrand
$\sum_{i<k}\max(h_i,h_k)-\max(g,h_k)$,
apart from the factor $\log|G|$, while the enlarged product has integrand $\sum_{i<k}\max(h_i,h_k)$. Using $\max(g,h_k)-g=h_k-\min(g,h_k)$ proves $B\le B_*$.

Repeating an entry in a list amounts to splitting one share into two at identical positions. The sum and one new share give reversible coordinates there and at the center. The added independent diagonal cancels against the change in baseline. For lists $(K_i)$ and $(L_j)$ with associated functions $f,g$, repeat both to index them by $(i,j)$ and enlarge to $K_i\vee L_j$. The resulting function is $\max(f,g)$ since $\min_{i,j}\max(h_{K_i},h_{L_j})=\max(\min_i h_{K_i},\min_j h_{L_j})$ pointwise. Starting from the first list, apply \cref{lem:erfreveal} to each enlargement and subtract the difference of baselines. All changes in the individual supports cancel, leaving at most $(\log|G|)\int(\max(f,g)-f)\,\tfrac{d\theta}{2}$.

The enlarged increment dominates that for the second list. This gives the stated comparison, hence independence of the representation, also within a joint observation by putting all other observations first. The zero function is represented by $\{O\}$. For the independent diagonal append $-x$ on $U$ to the list of shares and apply the baseline formula to the longer list. Subtraction of the old diagonal and shorter baseline leaves the integrand $f-\min(f,h_U)$ as asserted.
\end{proof}

\geomstep{geom:jetread}{Both integrands from a single restriction at a point}
Take a smooth curve over $\F_q$ and a rational point with local
parameter $t$. Write $R_b=\F_q[t]/(t^b)$, $R_0=0$. This is the
local ring truncated to length $b$, by successive extraction of the
constant residues. Fix $0\le r_i,e\le b$ and put $r=\min_i r_i$.
Given $x\in R_b$, consider the image of
\[
  \{(u_1,\ldots,u_k)\in R_b^k:\textstyle\sum_i u_i=x\}
        \longrightarrow\bigoplus_i R_{r_i}.
\]
A tuple in the target lifts exactly when its sum in $R_r$ is
$x\bmod t^r$. Necessity follows by reduction.

For sufficiency,
choose any lifts. Their error belongs to $t^r R_b$ and can be
subtracted from a share with $r_i=r$ without changing any prescribed
jet. The sum map to $R_r$ is onto even from this share alone.
Thus for fixed $x$ the image is an affine space of dimension $\sum_i r_i-r$.
If $x$ is allowed to vary subject only to its given jet of length
$e$, the possible right sides in $R_r$ acquire $(r-e)_+$ free
coordinates. The fibers are translates of the same kernel. Hence
the logarithms of the baseline count and of the extra factor are
\[
             \left(\sum_i r_i-r\right)\log q,\qquad (r-e)_+\log q .
\]
For $P\in\mathbb S^1$ take $r_i=\lfloor M h_i(P)\rfloor$ and
$e=\lfloor M h_U(P)\rfloor$, with $b$ large enough for all $P$.

These lengths are nonnegative since the polytopes contain $O$.
After division by $M$ the errors are bounded by
$(k+2)(\log q)/M$, uniformly in $P$. Integrating and taking the
limit gives the two formulas in \cref{prop:erfreads} for an
independent index with $q$ possible values. The minimum of the supports has a
geometric meaning. It is the length, in the limit, to which the
sum of the shares is prescribed by all the visible jets together.
For a dependent input the possible right sides may be fewer.
The general assertion in \cref{prop:erfreads} required the preceding
argument with the functionals.

\subsection{Linear observations and residues}

\begin{para}[The two rings of jets]
At a rational point of a smooth curve over $\F_q$, a choice of uniformizer $u$ identifies the ring of jets of length $e$ with $\F_q[u]/(u^e)$. In fact lifting the residue from the constants, subtracting and dividing by $u$ determines one coefficient after another. Its additive group is killed by $q$. At the split place $(\alpha)$ the same successive quotients occur, but the ring of jets is $\Z/q^e\Z$ by the computation in \S\ref{sec:qzdigit}. Its additive group has exponent $q^e$. Thus the two filtrations have equal sizes in each grade and different extension laws for $e>1$.

For an explicit instance at length two, represent an integer modulo $q^2$ by $a+qb$ with $0\le a,b<q$. On adding $a'+qb'$ to it the second digit becomes $b+b'+\lfloor(a+a')/q\rfloor\bmod q$. For the curve the coefficient of $u$ in the sum is simply $b+b'$. We will interpolate functions of the full residue in the number field, so the additive law must be preserved, including its carry. The next proof uses Witt coordinates for this purpose.
\end{para}

\begin{lem}[The increase in value under new linear observations]\label{lem:erfmarginal}
Let $G=\Z/q^e\Z$, $e\ge1$, with $q$ prime. In a tensor $A_0$ over $\F_q$ a tuple $x\in G^a$ is available at $O$ and certain integral linear forms in $x$ are available at specified points. Let $A_1$ adjoin further such observations. Use $F_0,F_1$ for the corresponding tensors with an independent index $x$ ranging over all of\/ $G^a$ at $O$ and only the indicated observations, old and then old together with new. Then
\[
                     J(A_1)-J(A_0)\le J(F_1)-J(F_0).
\]
\end{lem}
\begin{proof}
\proofidea{We use Witt coordinates to represent several copies at once while preserving addition with carries. Interpolation on a larger grid gives a degeneration. The number of extra copies needed for interpolation is bounded independently of the original number of copies.}

\proofstep{1}{Coordinates over a finite extension}
To preserve the carries in the additive group $\Z/q^e\Z$, work in $n$ copies with a single module identification
\[
        G^n\simeq W_e(\F_{q^n})
\]
for every component, using $q$-typical Witt coordinates. For a field $k$ of characteristic $q$ the underlying set of $W_e(k)$ is $k^e$. We specify its addition below. Only this addition and a family of additive scalings are needed.

We prove the needed properties of the additive group so the calculation is valid in every characteristic, including $q=2$. For a tuple $Z=(Z_0,\dots,Z_{e-1})$ of indeterminates put
\[
 w_i(Z)=\sum_{j=0}^i q^j Z_j^{q^{i-j}}\qquad(0\le i<e).
\]
Work first in a polynomial ring over $\Z$, and let $\phi$ fix the integers and raise the indeterminates to their $q$-th powers. It is a ring endomorphism and $\phi(U)\equiv U^q\bmod q$. If $U\equiv V\bmod q^b$ with $b\ge1$, the binomial expansion gives $U^q\equiv V^q\bmod q^{b+1}$. The intermediate binomial coefficients are divisible by $q$ and $bq\ge b+1$.

A tuple $a_i$ of polynomials is of the form $w_i(Z)$ for a unique tuple of integral polynomials precisely when
\[
       a_i\equiv\phi(a_{i-1})\pmod {q^i}\qquad(1\le i<e).
\]
In fact the contributions with $j<i$ in $w_i$ have sum congruent to $\phi(w_{i-1})$ modulo $q^i$. This follows by iterating the binomial congruence $i-j-1$ times starting with $Z_j^q\equiv\phi(Z_j)\bmod q$ and multiplying by $q^j$. Conversely set $Z_0=a_0$ and successively subtract these contributions from $a_i$ and divide by $q^i$. This gives existence and uniqueness. Applying this criterion to $w_i(X)+w_i(Y)$ and $-w_i(X)$ defines addition and negation by integral polynomials. The group identities hold over the universal polynomial ring by uniqueness of the coordinates and therefore after specialization. The scaling denoted by $[\lambda]$ is
\[
        ([\lambda]Z)_i=\lambda^{q^i}Z_i.
\]
It multiplies $w_i$ by $\lambda^{q^i}$ and is therefore additive. These scalings compose by multiplying their parameters and commute with all integral linear forms.

For clarity, let $P$ be the integral tuple for the $q$-fold sum of $Z$ and let $Q=(0,Z_0^q,\ldots,Z_{e-2}^q)$, with $Q=(0)$ at length one. Then
\[
      w_i(P)-w_i(Q)=q^{i+1}Z_i .
\]
It follows successively that $P_i\equiv Q_i\bmod q$. Indeed the terms with $j<i$ in the difference are already divisible by $q^{i+1}$ by applying the binomial congruence $i-j$ times to $P_j,Q_j$. The remaining term is $q^i(P_i-Q_i)$. Thus in characteristic $q$ multiplication by $q$ sends $Z$ to $Q$. In particular $q^e$ kills the group. Now take $k=\F_{q^n}$. The first coordinate is an additive surjection onto $k$. Its kernel consists of the $q$-multiples, since Frobenius is surjective on $k$ and each prescribed entry in the last $e-1$ coordinates of $Q$ can therefore be obtained. Thus $W_e(k)/qW_e(k)$ identifies with $k$ by the first coordinate.

Lift a basis of $\F_{q^n}$ over $\F_q$ to the module. Every element is a linear combination of the lifts modulo $q$, with remainder $qz'$ for some $z'$. Repeating for $z'$ and using $q^e=0$ gives generation. Both modules have $q^{en}$ elements, which proves the identification. In particular one identification works for the entire list of integral observations regardless of relations between them. The finite field used here can be realized as the roots of $X^{q^n}-X$ in an algebraic closure of $\F_q$. The derivative is $-1$, so there are $q^n$ distinct roots, and the power identity shows that they form a subfield. Its dimension over $\F_q$ is $n$.

\proofstep{2}{Interpolation on an enlarged grid}
We show, for a fixed sufficiently large $c$ and all $n$, the degeneration
\[
 A_0^{\otimes n}\otimes F_1^{\otimes(n+c)}
       \ \rightsquigarrow\ A_1^{\otimes n}\otimes F_0^{\otimes n}.
\]
Use $x$ for the original tuple and $y$ for the independent tuple on the larger grid, placing both grids in the algebraic closure. Write $v_n(z)$ for all monomials in the $e$ coordinates with separate degrees $<q^n$. A copy of $L(y)$ is sent to
\[
 \begin{cases}
 v_n\big(L(y)-[\lambda]L(x)\big)&\text{for an old observation},\\
 v_n\big([\lambda^{-1}]L(y)\big)&\text{for a new observation}.
 \end{cases}
\]
We keep the original indices.

If an observation is at $O$ itself it can simply be copied from its central tuple in both models, so we may omit those observations. In the first line the point already holding $L(x)$ can apply the indicated map separately for each value of that local index. The second line needs no knowledge of $x$. For fixed $x$ each resulting product has degree at most $C(q^n-1)$ in each scalar coordinate of $y$, since the number of forms and the degrees of the operation polynomials are fixed.

Take $q^c>C$. At the center use product Lagrange weights on the larger grid, keeping a new index $u$ on the smaller grid, for substitution $y=u+[\lambda]x$ in Witt addition. In coordinates, if $\ell_\beta$ is the cardinal polynomial of $\beta$ in the scalar grid $\F_{q^{n+c}}$, the coefficient from the input $y$ to this output $u$ is
\[
   \prod_{j=1}^a\prod_{i=0}^{e-1}
       \ell_{y_{j,i}}\big((u_j+[\lambda]x_j)_i\big).
\]
The full assignment at $O$ determines $x$ and hence this map. Polynomial interpolation is valid at these arguments even if the smaller field does not embed in the larger one. Indeed a polynomial of separate degree below the grid size in each variable is determined by its evaluations on the product grid.

Apply the univariate identity successively to each scalar coordinate, over the algebraic closure throughout. The interpolation vector on the smaller grid is a tensor product of Vandermonde vectors. The resulting outputs follow from the identities in the additive group with its scalings
\[
 \begin{aligned}
  L(u+[\lambda]x)-[\lambda]L(x)&=L(u),\\
  [\lambda^{-1}]L(u+[\lambda]x)&=L(x)+[\lambda^{-1}]L(u).
 \end{aligned}
\]

\proofstep{3}{The limit and the normalized inequality}
After this evaluation the ordinary scalar coordinates of both expressions are polynomials in $\lambda^{-1}$, by the scaling formula above. The specialization at $\lambda^{-1}=0$ gives the old observations of $u$ and the new ones of $x$. Now invert the product Vandermonde transformations. The grid maps are invertible since a polynomial of the specified separate degrees vanishing on the whole product grid vanishes identically, and the number of monomials equals the grid size.

We can now use the fixed module identification in reverse for every output index. This gives the asserted degeneration. The specialization argument preceding \cref{lem:erfreveal} gives
\[
        nJ(A_1)+nJ(F_0)\le nJ(A_0)+(n+c)J(F_1).
\]
Division by $n$ leaves an extra $cJ(F_1)/n$ on the right of the desired inequality. The grid enlargement $c$ is independent of $n$, so taking $n\to\infty$ proves the assertion.
\end{proof}

\begin{para}[Infimal convolution of piecewise affine functions]
For finite nonempty lists $A,B$ of pairs $(v,b)$ representing the affine functions $P\mapsto v\cdot P+b$, write
$F(P)=\max_{(v,b)\in A}(v\cdot P+b)$ and define $G$ similarly. Assume both functions are bounded below. Their infimal convolution satisfies
\[
 \inf_{P_1+P_2=P}\big(F(P_1)+G(P_2)\big)
  =\max\{v\cdot P+b+c:(v,b)\in\operatorname{conv} A,\
                                    (v,c)\in\operatorname{conv} B\}.
\]
Indeed put $P_1=Y$, $P_2=P-Y$. The expression before minimizing is the maximum of affine forms in $Y$ indexed by $(v,b)\in A$, $(w,c)\in B$, with slopes $v-w$ and intercepts $w\cdot P+b+c$. Its epigraph projects to a closed half-line by the elimination argument in \cref{prop:erfreads}, so a finite minimum is attained.

At a minimizer the convex hull of the active slopes contains zero. Otherwise let $v_0$ be the point of that hull closest to zero. The derivative of squared length along segments from $v_0$ shows that each active slope $d$ satisfies $d\cdot v_0\ge\|v_0\|^2>0$. Moving a little in direction $-v_0$ decreases every active form, and by finiteness no inactive form reaches the old maximum.

Take nonnegative weights of sum one on the active pairs giving average slope zero. Their two marginals have the same average spatial component. Averaging the active forms thus gives the minimum as an expression on the right. Conversely the two convex combinations of affine forms on the right give lower bounds at $Y,P-Y$ whose sum is independent of $Y$. This proves the identity. The feasible triples form a compact polytope, so its vertices suffice for every $P$.

To check this directly, introduce the convex coefficients of the two marginals and project by the elimination argument. A nonempty bounded polyhedron has a maximizer of each linear form. Among these choose one with maximal rank of the active constraint normals. If they fail to span, move in either direction in their common kernel until a further constraint becomes active. For sufficiently small displacements both directions are allowed, so the linear form must remain constant. Boundedness ensures that a further constraint becomes active, with normal independent of the old ones, a contradiction.

Thus a maximizer may be chosen at a vertex, and there are only finitely many choices of spanning active normals. In particular for polytopes containing $O$ the infimum for $h_A,h_B$ is $h_{A\cap B}$, now writing $A,B$ for the spatial polytopes with intercepts zero. For finite minima of such functions the infimum commutes with the minimum over pairs, since both operations take the infimum over a Cartesian product.
\end{para}

\begin{prop}[Knowledge of a residue]\label{prop:erfknow}
Work over the coefficient field $\F_q$ with functions of the central assignment taking values in finite cyclic $q$-groups. We say that $x$ is \emph{known on} a nonnegative homogeneous piecewise linear function $f$ if the pair $(x,f)$ has a finite derivation by the following rules. We call such a derivation a \emph{certificate of knowledge}. Thus a witness to knowledge consists of the starting copies and identities and the successive applications of the rules, all fixed before choosing a direction $P$.

Copies of\/ $x$ on $K\ni O$ give $h_K$, and constants have every function. An additive map preserves the function. For two arguments known on $f$ and $g$, addition gives the pointwise minimum and a biadditive operation gives the infimal convolution
\[
              (f\mathbin{\square}g)(P)=\inf_{P_1+P_2=P}\big(f(P_1)+g(P_2)\big).
\]
One may decrease a bound pointwise or take the maximum of two bounds for the same residue.

For every finite list of such pairs $(x_i,f_i)$, observing the $x_i$ on their respective $f_i$ has joint normalized increment zero in $J$. The conclusion holds in any extension preserving the given copies and identities term by term.
\end{prop}
\begin{proof}
In any such extension first append the observations used in the previous steps. Suppose by induction that their joint normalized increment is zero. If we prove that the last observation also has normalized increment zero in their presence, we may permute the observations to put it first. The total remains zero and no individual normalized increment is negative by \cref{prop:erfreads}. Thus the normalized increment of the conclusion alone is zero. The same argument works after any extension preserving the copies and identities, so we can apply it successively to a finite list.

Copies and constants give the required decompositions directly, placing a constant in one share and zero in the others. For a homomorphism, first append the observation of the argument given by the induction hypothesis and apply the homomorphism to each share of that observation. For addition concatenate the lists of shares of the two arguments. The associated function is the minimum of their two functions.

In both cases the resulting shares need only furnish one available decomposition, since translation by this decomposition splits off the independent observation of zero in \cref{prop:erfreads}. Decrease follows from \cref{prop:erfreads}. For a biadditive map distribute over all pairs of shares. A pair on $A,B$ supplies its value on $A\cap B$, whose support is $h_A\mathbin{\square}h_B$ by the preceding calculation. Indeed we can make both shares available at every vertex of the intersection without changing $J$ by \cref{lem:erfreveal}. The intersection contains $O$ and is bounded. The infimum commutes with the finite minimum over pairs.

It remains to justify the maximum rule. A trivial target group gives only constants, so consider first an independent index $z\in G$, with $G=\Z/q^e\Z$, at $O$ and two observations with lists $(K_i),(L_j)$ with associated functions $f,g$. Their sums agree and determine $z$. Negating the second list gives the zero-sum tensor of the concatenation. By \cref{prop:erfreads} the baseline for the concatenated list has minimum $\min(f,g)$, while the two separate baselines use $f$ and $g$. The terms in the sums of support functions cancel. Thus the normalized increment after the two subtractions is
\[
             (\log|G|)\int(f+g-\min(f,g))\,\tfrac{d\theta}{2} .
\]
A third observation on the list $(K_i\vee L_j)_{i,j}$ has associated function $\max(f,g)$ and, taken alone, gives precisely this increment.

Its row and column sums supply decompositions for the first and the second lists, since all entries of row $i$ are available throughout $K_i$ and all entries of column $j$ throughout $L_j$. In the order third, first, second the joint normalized increment therefore equals that of the first two alone. Since the final tensor and the three baseline subtractions are independent of the order, the third has normalized increment zero after the first two.

For the general case take $z$ and all but one share in each list as variables. The first two lists are already present. Append the free variables of the last list at $O$ alone by tensoring with the sum of their basis vectors. Projection to a single coordinate reverses this, with no division in $\F_q$. All desired shares are now integral linear forms, since the omitted share of each list is $z$ minus the others. Include all the first and second list observations among the old forms, and all the third list observations among the new forms.

We keep the new independent indices at the center in both tensors. In the unrestricted tensor of \cref{lem:erfmarginal} the old variables range independently, so after ignoring the unused third-list slots the initial tensor is exactly the pair of observations of an independent $z$ computed above. Its final tensor is the triple observation, by the bijection between independent variables and tuples of shares with the prescribed sum.

In the original model the initial tensor includes all previous restrictions and the new slots at the center. Its final tensor is the desired new observation. Subtracting the same third baseline in both cases gives an upper bound zero. Nonnegativity gives equality.
\end{proof}

\begin{para}
For instance, if $z=\sum_{i=1}^k x_i$, $k\ge2$, is known on $h$ and $x_i$ on $f_i$, the identity $x_i=z-\sum_{j\ne i}x_j$ gives for $x_i$ the function
\[
              \max\{f_i,\min(h,\min_{j\ne i} f_j)\}.
\]
If at most one $f_i$ falls below $h$ in each direction, every $x_i$ is known on $h$. The same derivation applies in every direction, even if the exceptional $i$ varies with the direction. This illustrates why the maximum rule is needed. Knowledge on $h$ ensures that a further observation on $h$ has normalized increment zero. It need not supply the value as a basis index at a specified point.
\end{para}

\subsection{A finite observation from an annulus of powers}\label{sec:erfprobe}

\begin{para}
The function associated to a finite additive observation is positively homogeneous, so its values on the unit circle determine it everywhere. We now allow nonhomogeneous functions to describe the observations by powers of \S\ref{sec:eprmask}. Their values at different radii in the same direction can impose different requirements. Write $P=a\omega$, $a>0$, $\omega=(\cos\theta,\sin\theta)$, and
\[
                      d\Lambda(P)=\tfrac{d\theta}{2}\frac{da}{a^2}.
\]
We pass from the coefficient restrictions \eqref{eq:qzsector} to the finite observations of \cref{prop:erfreads}. Fix a nonzero tensor $T$ over $\F_q$ with the full assignment $e$ at $O$ as in \cref{guide:assignment}, allowing a scalar coefficient $a_e$ on each term. We may discard the assignments with $a_e=0$ and multiply the central basis vector for each remaining $e$ by $a_e^{-1}$. Projection and inclusion account for the discarded coordinates, and the diagonal rescaling is invertible on the retained ones. These maps work also after adjoining observations, since $e$ is retained. In each sector of \eqref{eq:qzsector} the rescaling acts separately on the assignments in all copies. Restricting the functions to the retained assignments preserves the identities and holding conditions. Thus we may use the ordinary indices of \S\ref{sec:qzsector} with coefficient one. By a \emph{genuine input} $x$ we mean an $\F_q$-valued function of $e$. This convention distinguishes functions on the assignment set from the formal polynomial variables introduced below.

An \emph{auxiliary observation} is a pair $(x,f)$.
It specifies the input $x$ whose powers we use and a bounded
nonnegative continuous piecewise affine function $f$ which vanishes
in a neighborhood of $O$. We realize the requested observation by approximating $f$ from below with associated functions of auxiliary decompositions as in \cref{thm:eprmask}. This gives a number measuring the normalized increase in the asymptotic value, defined in the proof below. We require finite polyhedral subdivisions throughout. A list $\mathcal L$ of auxiliary observations is finite and may contain repetitions.

\phantomsection\label{guide:depth}We say that an element has \emph{depth at least $g$ after $\mathcal L$} when $g$ is a lower bound on its associated function derived in finitely many steps by the following rules. A depth bound is a nonnegative continuous piecewise affine function. It may be unbounded or positive at $O$, even though the functions of the auxiliary observations have neither property.
\begin{enumerate}
\item If the value is held on a polytope $K\ni O$, it has bound $h_K$. An auxiliary observation in the list gives its function as a bound for its input.

Zero has every depth.
\item A bound can be decreased. Two bounds for the same element give their maximum. A linear combination over $\F_q$ has the minimum of the input bounds.
\item Multiplication uses $f\mathbin{\square}g$ as in \cref{prop:erfknow}. For $h=q^j$, $j\ge0$, the $h$-th power has bound $hf(P/h)$.
\item In a \emph{symbolic split}, given $x$ of depth at least $f$ and $\min(f_1,f_2)\le f$, adjoin a polynomial variable $u_1$ and put $u_2=x-u_1$. One may assign the bounds $f_i$ to $u_i$.
\end{enumerate}
The starting algebra is the ring of functions on the assignment set, with values in $\F_q$.

After each split we impose only polynomial identities in the enlarged ring. In particular $u_1^q=u_1$ is unavailable for a new indeterminate, whereas for genuine $x$ the equality $u_1^q+u_2^q=(u_1+u_2)^q=x^q=x$ holds. These are precisely the two different uses of Frobenius in the filtered product calculation.

The same distinction occurs on a curve. For $x\in\F_q$ we have $x^q=x$, whereas a uniformizer satisfies $\operatorname{ord}_P(u^q)=q$. Thus a Frobenius pullback through $j$ iterations multiplies an order by $q^j$, even at a point with residue field $\F_q$. For the function the corresponding dilation carries a value at $P$ to $q^j$ times that value at $q^jP$. \phantomsection\label{guide:annulus}In the theorem we call $\mathcal D$ an \emph{annulus}. The function $r_0$ determines the radial coordinate. Each orbit under $P\mapsto qP$ in the punctured plane meets $1\le r_0(P)<q$ exactly once. The two boundary curves of the closed annulus correspond under dilation. Recovery of a genuine input on successive annuli uses $x^q=x$ as well as the dilation rule.
\end{para}

\begin{thm}[Increments for auxiliary observations]\label{thm:erfprobe}
There is a finite number $C(\mathcal L)$, independent of the order of the auxiliary observations, zero on the empty list and jointly convex in positive multipliers of the individual functions. We call it the \emph{increment for the auxiliary observations}. If\/ $x$ is genuine of depth at least $g$ after $\mathcal L$, then
\[
 0\le C(\mathcal L,(x,f))-C(\mathcal L)
                 \le\int (f-g)_+\,d\Lambda .
\]
If for every auxiliary observation $(x_i,f_i)$ we choose a homogeneous function $F_i\ge f_i$ of a finite additive observation, then $C(\mathcal L)$ is bounded above by the joint normalized increment in $J$ of the finite additive observations of\/ $x_i$ on $F_i$.

Let $r_0$ be continuous, positively homogeneous and piecewise linear, positive away from $O$, and let $\mathcal D=\{P:1\le r_0(P)\le q\}$. If\/ $x_i$ are genuine with depths at least $g_i$ after $\mathcal L$ and $T'$ appends $x_i$ at $V_i$ for $1\le i\le l$, then
\[
      J(T')-J(T)\le C(\mathcal L)+
                   \sum_{i=1}^l\int_{\mathcal D}(V_i\cdot P-g_i(P))_+\,d\Lambda(P).
\]
\end{thm}

\begin{proof}
\proofidea{We approximate an observation by decompositions involving powers and show that the normalized increment is independent of the approximation. The rules for depth pass to these decompositions. For the original $\F_q$-valued functions the power rule propagates the bound from one annulus to its successive dilates by $q$.}
We use the sector, evaluation, measure and decomposition calculations of \cref{lem:eprsector,lem:eprtap,lem:eprmeasure,thm:eprmask}. For a dilation factor $t>0$ the displayed affine form $V\cdot P+b$ corresponds to $V\cdot P+b/t$ in the original coordinates. More generally $f$ corresponds to $f(tP)/t$. Write $\nu_t$ for the measure giving the decomposition increment in these coordinates. We use $\nu_t\le\Lambda$, convergence of the densities to one and exponential tails at each fixed $t$.

\proofstep{1}{Definition and independence of the approximation}
Write $f$ as a finite minimum of convex piecewise affine functions. As in the homogeneous case one can majorize from each closed cell by adding a large multiple of its polyhedral distance to the affine function there. In every maximum defining one of these convex functions decrease each intercept by a generic quantity in $(0,\epsilon)$. One convex function now attains the minimum uniquely at $O$ and each other function is affine near $O$. Indeed the perturbations can make all intercepts distinct, both within each maximum and between maxima.

There are only finitely many equalities to avoid among the perturbed intercepts. The resulting approximation satisfies
\[
                   f-\epsilon\le\widetilde f\le f,\qquad
                   \widetilde f(O)<0 .
\]
Use the convex function attaining the minimum at $O$ for the dependent summand in \S\ref{sec:eprmask} and independent row variables for the rest. Different auxiliary observations use disjoint rows. From the resulting asymptotic value subtract $J(T)$ and the sum of the asymptotic values of the separate decompositions of zero. Every genuine input is already read on the zero function at $O$. By \cref{thm:eprmask} the difference lies between zero and $\sum_i\int f_i\,d\nu_t$.

Compare two choices by adjoining both sets of decompositions. With the first present, $\max(0,\widetilde f_i)$ is available. Adding the second set increases the normalized asymptotic value by at most $\epsilon\sum_i\nu_t(\operatorname{supp} f_i)$, a finite bound since the supports avoid $O$. In the reverse order the error uses the accuracy of the second set. More precisely, let $D_t,D'_t$ be the normalized increases for accuracies $\epsilon,\epsilon'$, respectively. The simultaneous increase is at least their maximum by the lower bound of \cref{thm:eprmask} applied in both orders. Hence
\[
 -\epsilon'\sum_i\nu_t(\operatorname{supp}f_i)
 \ \le\ D'_t-D_t\ \le\
 \epsilon\sum_i\nu_t(\operatorname{supp}f_i).
\]
Thus at fixed $t$ the differences have a common limit $C_t(\mathcal L)$ as the errors tend to zero.

Put
\[
 C(\mathcal L)=\limsup_{t\to\infty}C_t(\mathcal L),\qquad
 0\le C(\mathcal L)\le\sum_i\int f_i\,d\Lambda<\infty .
\]
The reference value for each decomposition is finite by the strict gaps for the reference rows in \cref{thm:eprbose}, or by the zero reference calculation for a single convex function. The strict gap in \cref{thm:eprmask} against the old zero function therefore gives finite asymptotic value as we add one decomposition after another. The rows can be permuted with their observations, so the order is immaterial.

To multiply a function by $\lambda_i>0$, multiply each of its affine pairs $(v,b)$ by $\lambda_i$. This preserves the incidence of the coefficient restrictions and the strict inequalities at zero. The asymptotic value is convex in the positions and weights, while each isolated reference value scales linearly by homogeneity. Apply the joint convexity inequality to common approximations and pass first to their limits, then to the upper limit in $t$. This proves the convexity assertion.

\proofstep{2}{Realization of depth}
At fixed $t$ we show that every depth assertion in a finite derivation is realized by an observation by powers with associated function at least $g-\eta$, for any specified $\eta>0$, allowing auxiliary decompositions of zero normalized increment. Each polynomial variable introduced in a split will be sent to a polynomial in actual row variables with coefficients depending on $e$. A homomorphism suffices since we use only valid identities.

Initial observations come from the approximating decompositions or from evaluations at the holding points with intercept zero. The zero element is available everywhere. For a sum, combine all expressions for its summands and take the minimum of their bounds. Alternative expressions for the same element give the maximum. These steps do not magnify a common error. Suppose an observation of $x$ on a function at least $f-\epsilon$ is realized.

In a split represent $f_1,f_2$ separately by lists of convex piecewise affine functions and concatenate the lists. Decrease the intercepts by generic amounts in $(2\epsilon,3\epsilon)$. This gives a decomposition of $x$ bounded by
\[
                         \min(f_1,f_2)-2\epsilon\le f-2\epsilon .
\]
In particular the inequality at $O$ is strict even for positive depths there. The theorem on decompositions gives zero normalized increment. Sum its shares in the two lists separately. These are the images of $u_1,u_2$, with sum $x$ and observations with associated functions at least $f_i-3\epsilon$.

Using one list in this construction supplies a decomposition of each of two factors into shares on convex functions $F_i$ and $G_j$ with minima at least $f-3\epsilon$ and $g-3\epsilon$. Each constituent function is bounded below. If the affine pairs for $F_i,G_j$ form lists $A,B$, respectively, the infimum calculation before \cref{prop:erfknow} gives
\[
 (F_i\mathbin{\square}G_j)(P)=
 \max\{v\cdot P+b+c:(v,b)\in\operatorname{conv} A,\
                          (v,c)\in\operatorname{conv} B\}.
\]
Finiteness follows from the lower bounds.

At each vertex $(v,b,c)$ of the feasible polytope the pair $(v,b)$ is dominated by the convex observation for the first share and $(v,c)$ by that for the second. By \cref{lem:eprtap} both are available without changing the asymptotic value. The common position $v$ permits an evaluation for the product at $(v,b+c)$, with intercept $(b+c)/t$. The vertices thus give finitely many matching evaluations realizing this function. Distributing over the shares gives an observation on
\[
     \min_{i,j}(F_i\mathbin{\square}G_j)=(\min_i F_i)\mathbin{\square}(\min_j G_j)\ge f\mathbin{\square}g-6\epsilon .
\]
For $h=q^j$ the $h$-th power of the sum equals the sum of the $h$-th powers.

Repeated use of an evaluation at the same point replaces $V\cdot P+b$ by $V\cdot P+hb$. This gives $hf(P/h)-3h\epsilon$ as a lower bound. For example, order the derivation so that all antecedents precede their uses. Attach the factor $3$ to a split, $6$ to a product, $3h$ to an $h$-th power, and $1$ to the remaining operations. If $D$ is the product of this finite list of factors, starting with errors less than $\eta/D$ keeps every propagated error below $\eta$. This argument requires no identity involving the $q$-th power of an independent row other than identities of polynomials in that row.

Every auxiliary decomposition uses only already constructed rows. To remove it from a comparison, first consider the system before adding the new genuine auxiliary observations or evaluations, then that same system with the genuine auxiliary observations or evaluations already present. In each case add the auxiliary decompositions in the order of the derivation. The identities and observations used to justify each earlier step remain valid in the enlarged system. Each auxiliary decomposition has function everywhere at most that of an available observation, with strict inequality at zero, so it adds precisely its own reference value.

All redundant evaluations of \cref{lem:eprtap} used during this construction remain redundant in either order. The genuine additions involve no auxiliary variable, so the two orders give the same final coefficient arrays after a permutation of the blocks. Subtraction now removes the auxiliary contributions exactly. For a new auxiliary observation $(x,f)$ the available bound is at least $\max(0,g-\eta)$ since $x$ is genuine. The inequality for decompositions followed by the limits in the approximation errors gives, by domination by $f$,
\[
 C_t(\mathcal L)\le C_t(\mathcal L,(x,f))
       \le C_t(\mathcal L)+\int(f-g)_+\,d\nu_t .
\]
Here we first realize any fixed finite derivation to within $\eta$ by choosing the initial approximations sufficiently accurate, then pass to their common limit, and finally let $\eta\downarrow0$.

The excess everywhere is bounded by $f$, whose integral is finite since it vanishes near $O$ and is bounded at infinity. The integral tends to $\int(f-g)_+\,d\Lambda$. Taking upper limits in the inequalities proves the first estimate without interchanging an upper limit and a difference.

\proofstep{3}{Comparison with finite observations}
Adjoin both the finite observations on $F_i$ and the approximating decompositions. Subtract all finite baselines and all reference values. With the finite observations first, each finite share is a genuine input of the extended assignment, giving evaluations on its holding polytope. Their sum gives an observation on $F_i$. The perturbed decompositions are below it and strictly below at zero, so their normalized increment is zero.

In the opposite order fix a nonzero sector in $N$ copies with all decompositions. Although its degree totals couple the copies, its full sequence of assignments is still present at $O$. Its other coefficient blocks in \eqref{eq:qzsector} depend on this sequence. Each finite observation in one copy extends the assignment at $O$ and leaves the degree blocks unchanged. In fact, if the coefficient indexed by a sequence of assignments and a sequence of degrees is $c$, then every extension by admissible shares has the same coefficient $c$. The evaluations and extractions are independent of the new shares.

This is precisely the tensor in the finite observation comparison, including its central index. By \cref{prop:erfreads}, applied one copy at a time, the value of the sector increases by at least $N$ times the sum of the baselines, with the same degree weights. No cancellation can remove a nonzero sector on adjoining the finite shares, since the original sequence remains part of the central index and each admissible extension has the same original coefficient. Taking the supremum and upper limits in the asymptotic value therefore gives a jointly normalized increase at least that for the decompositions alone. Adding the finite observations first identifies this joint increase with their normalized increment alone. Passing to the two limits proves the upper bound for $C$.

\proofstep{4}{Recovery on an annulus}
First suppose $g_i(P)\ge V_i\cdot P$ everywhere on $\mathcal D$. The identities $x_i^{q^j}=x_i$ propagate the same bound to $q^j\le r_0(P)\le q^{j+1}$. Indeed, for $h=q^j$ we have $P/h\in\mathcal D$ there and the power rule gives $hg_i(P/h)\ge V_i\cdot P$. We may take the maximum of the resulting finite collection of depth bounds. For a fixed cutoff $M>1$ only finitely many steps are required up to $r_0=M$.

Choose one $A>0$ such that each $b_i(P)=V_i\cdot P-A$ is nonpositive for $r_0(P)\le1$, possible by compactness. Let $R_t$ be the asymptotic value of $T$ with just these evaluations at intercept $-A/t$. Adding the auxiliary observation decompositions to these evaluations has nonnegative normalized increment. In the other order the evaluations are decompositions with one summand with zero reference value. They have strict gap at zero and their excess over the available depths is supported beyond $M$ in the limit of perfect approximation. The preceding realization and the bound for decompositions therefore give
\[
                   R_t-J(T)\le C_t(\mathcal L)
                      +\sum_i\int_{r_0>M}(b_i)_+\,d\nu_t .
\]
Here the available observation for a genuine input includes zero, so $(b_i)_+$ dominates the excess.

It vanishes near zero and has finite integral at fixed $t$ by \cref{lem:eprmeasure}, applied to $V_i\cdot P-A$ in the displayed coordinates. The approximation errors can therefore be removed by dominated convergence and the tail tends to zero as $M\to\infty$. This order of limits is essential.

In the system of evaluations alone keep powers $0,\dots,q-1$ separately for each copy. The vectors $(1,x,\dots,x^{q-1})$ for $x\in\F_q$ form a basis. At $V_i$ the inverse Vandermonde map gives the basis vector indexed by $x_i$. In $N$ copies these powers have at most $((q-1)N+1)^l$ different vectors of totals and the loss in weight is at most $Nl(q-1)A/t$. More explicitly, for each vector of totals project its sector locally to the tuples of exponents in $\{0,\ldots,q-1\}$ at every evaluation. Summing these images restores the full product of the Vandermonde vectors, with one copy for each output index at each evaluation.

In this construction the sum is over totals, so the direct sum bound adds only $O(\log(N+1))$ for fixed destinations. The sector estimate of \cref{lem:eprsector} therefore yields
\[
               J(T')\le R_t+l(q-1)A/t\le J(T)+C_t(\mathcal L)+l(q-1)A/t .
\]
Let $t\to\infty$ to obtain the assertion in this case. In particular we used the decay of the tail for every fixed $t$ before allowing the loss $l(q-1)A/t$ to tend to zero.

Finally, with $0<\epsilon<1/2$ add the auxiliary observation for $x_i$ with associated function
\[
 p_{i,\epsilon}=\min\{(V_i\cdot P)_+,\
   L_\epsilon(r_0-1+\epsilon)_+,\ L_\epsilon(q+\epsilon-r_0)_+\}.
\]
Choose $L_\epsilon$ so large that this agrees with $(V_i\cdot P)_+$ throughout $\mathcal D$ for every $i$. The preceding case now applies. The increase of $C$ is at most $\sum_i\int(p_{i,\epsilon}-g_i)_+\,d\Lambda$. All supports lie in a fixed compact annulus away from $O$. Off $\mathcal D$ the cutoff eventually vanishes, and on $\mathcal D$ the integrand equals $(V_i\cdot P-g_i(P))_+$ since $g_i$ is nonnegative. Letting $\epsilon\downarrow0$ gives the stated deficit by dominated convergence.
\end{proof}

\begin{prop}[Several destinations]\label{prop:erfjoint}
Let $T'$ append the genuine input $x_i$ on a finite set $S_i$, write $H_i=h_{S_i\cup\{O\}}$, and take one auxiliary observation $(x_i,f_i)$ per input with $f_i\le H_i$. Then
\[
 0\le J(T')-J(T)-C(\mathcal L)
       \le \sum_i\int_{\mathcal D}(H_i-f_i)_+\,d\Lambda .
\]
\end{prop}
\begin{proof}
A single finite share on the hull of $S_i\cup\{O\}$ has baseline zero. The extra copies in the convex hull leave $J$ unchanged by \cref{lem:erfreveal}, giving the first inequality by \cref{thm:erfprobe}. In the last step of that proof replace $(V_i\cdot P)_+$ by $H_i$ in the extra auxiliary observation. This one addition removes the deficit at every destination of $x_i$. Apply the zero deficit case to all destinations and then let $\epsilon\downarrow0$ as before.
\end{proof}

\begin{para}
Let $x$ be an independent index ranging over $\F_q$, initially held only at $O$. For a single point $V$, an auxiliary observation bounded by $(V\cdot P)_+$ everywhere and equal to it on $\mathcal D$ thus has increment $\|V\|\log q$. Indeed
\[
 \int_{\mathcal D}(V\cdot P)_+\,d\Lambda
    =\int (V\cdot\omega)_+
       \int_{1/r_0(\omega)}^{q/r_0(\omega)}\frac{da}{a}\,\tfrac{d\theta}{2}
    =\|V\|\log q .
\]
The equality of the increment for the auxiliary observations with this quantity follows from \cref{prop:erfjoint} with zero deficit and the shared index of dimension $q$ from $O$ to $V$. This checks the normalization even when the inner radius varies with direction.
\end{para}

\section{The permuted blocks and reflection across the common interval}\label{sec:erfmirror}

A fixed permutation of a block of independent coefficients is a
change of basis. Here the permutation varies with the assignment
and is recorded only at certain points. How much does the value
increase when we record the permuted block at a further point?
To obtain a lower bound we compare two copies of the plane.
We shall see why, in a strip along their common interval, the
comparison reduces to reflection in a line
(\cref{prop:erfexact}).

\subsection{The reflection theorem and the geometry of the plane}

The reflection bound below corresponds to
\cite[Theorem~16.1]{ERH}. For the common strip and the simultaneous
placements see \cite[\S\S16.1--16.4]{ERH}. We include the further
contribution \eqref{eq:geomremainder} by integrating over the
remaining arc in the proof. We indicate separately where the
metric theorems of \cite{esGeom} are used.

\begin{para}
Throughout this section we work over $\F_q$. For $Y\in\F_q^n$
and $\pi\in\mathfrak S_n$ set $(\pi Y)_{\pi i}=Y_i$.

For nonempty finite sets $K_1,S$ and $V=(-1,1)$ the actual normalized polynomial under consideration is
\[
 \sum_{Y,\pi}
   \left(\prod_{x\in K_1} Z_{x,Y}\right)
   \left(\prod_{z\in S} U_{z,\pi}\right) B_{V,\pi Y}.
\]
The letters denote distinct variable blocks even at coincident points. If $X_n$ denotes the displayed polynomial, put
\[
 C_n=J(X_n)-W(K_1)n\log q-W(S)\log(n!).
\]
The two subtractions remove the value before supplying the $B$ block. Indeed on deleting that block the independent indices $Y,\pi$ give a product of the two diagonals of sizes $q^n$ and $n!$. Graphs compose according to composition of the maps, as for endomorphisms of a curve.

Here $Y\mapsto\pi Y$ is a bijection of $\F_q^n$. Its incidence matrix on the space with basis that set satisfies $M_\pi M_\sigma=M_{\pi\sigma}$ and, by bijectivity, $M_\pi^{\rm t}=M_{\pi^{-1}}$. Here the simultaneous sum over $\pi$ records the choice of graph only at $S$. Removing the permutation index there would change the problem, as would supplying it at every destination without measuring the increase. The proof compares two copies of the plane identified on $S$.

First we calculate widths on flat regions and establish a simultaneous comparison for finitely many tensors. We then use these facts to place the two copies in a common metric space and identify the strip where reflection is an isometry.
\end{para}

\begin{thm}[Reflection]\label{thm:erfmirror}
Let $T\ge1$, $O\in K_0\subseteq K_1$ and $O\in S$, with all sets finite. Suppose $K_0$ lies in the closed upper half-plane, $S$ in the closed lower half-plane, and the interval $I$ spanned by the points of\/ $S$ on the axis contains $[-T,T]$ and the horizontal projection of\/ $K_0$. With $P=(s,r)$ assume
\[
 \begin{aligned}
 h_{K_0}(P)&=0 &&(s>0,\ r\le -s),\\
 h_{K_1}(P)&=h_{K_0}(P) &&(s>0,\ r\ge -Ts).
 \end{aligned}
\]
Then the limit exists and
\[
 \lim_{n\to\infty}\frac{C_n}{n\log q}
 \ \ge\int_{s>0,\ s<r\le Ts}(r-s)\,\tfrac{d\theta}{2}
 \ =\frac12\left(\sqrt2-\frac{T+1}{\sqrt{T^2+1}}\right).
\]
The omitted part of the integral for $s>0$, $r>s$ is at most $1/(2T)$. More precisely the right-hand side in the lower bound can be increased by
\begin{equation}\label{eq:geomremainder}
    \mathcal E_T(K_1)
      =\frac12\int_T^\infty
         \frac{(T-1-h_{K_1}(1,-u))_+}{(1+u^2)^{3/2}}\,du .
\end{equation}
This additional term is strictly positive if\/ $T>1$.

As throughout the argument we may replace a polytope by any finite list containing its vertices and contained in it. In applying the theorem to nested polytopes include the vertices of the smaller in the list for the larger and keep $O$ in each list.
\end{thm}

\begin{para}[Geometric facts used in the proof]
For the definitions and conventions see
\cite[\S\S2.1--2.3]{esGeom}. The comparison, convexity, extension
and curvature results we use are the four assertions of
\cref{bg:esgeom}. In the normalization here the value on a nonzero tensor is the quantity called the price in \cite{esGeom} multiplied by $\log 2$, while a binary diagonal has value $W\log 2$, so distances and widths are unchanged. A spectral space has compatible spectral functionals on finite subsets.

On each set $B$ of positive diameter the functional has the form $W(B)\log F_B$ for a spectral point on $B$. Inserting a one-dimensional slot keeps every value fixed. To see that restriction of a single spectral point to subsets indeed has this form, in the binomial proof of the restricted direct sum formula in \S\ref{sec:erfreads} replace $1$ by a second nonzero tensor $Y$. Each $j$-th term then has the extra contribution $(n-j)p(Y)$, and hence
\[
 p(X\oplus_B Y)=W(B)\log\big(\exp(p(X)/W(B))+\exp(p(Y)/W(B))\big)
\]
for $W(B)>0$. Together with monotonicity and multiplicativity after exponentiation this gives the required spectral point.

With zero width every nonzero value is zero. A pair has width equal to its distance, as measured by a shared index on two points. Moving an index of size $d$ changes the value by at most the distance times $\log d$. Points at distance zero can thus be identified. The triangle inequality follows by contracting the middle ends of a pair of shared indices. Width is monotone and satisfies the decreasing increment property proved after \cref{lem:erfreveal}. It lies between the diameter and the length of any spanning tree. Indeed a diagonal gives a shared index on any pair, while the product of shared indices on the tree gives the diagonal by projecting at every vertex onto the tuples of equal indices and keeping one copy at each prescribed point.

The latter construction also permits auxiliary vertices. On a finite set $B$ the value of an ordinary sum of $m$ tensors is at most the largest summand value plus $W(B)\log m$, by restriction from their full direct sum. We always omit zero summands when taking the largest value.

Completion and pointed ultralimits, with common rescaling of distances and functional values, preserve spectral spaces. For the latter operation choose an ultrafilter on the indexing set containing all the prescribed tails. Such a filter exists whenever all finite intersections of tails are nonempty. The upward closure of finite intersections is then a proper filter, extendible to a maximal proper filter since the union of any chain of proper filters is proper. Maximality ensures that for each subset either it or its complement is in the filter, since otherwise adjoining that subset would still generate a proper filter.

A bounded real family has a unique limit along the filter. One may bisect a closed interval containing its range, keeping a half each time in which the family lies on a filter set. The intersection is the desired point, and two distinct limits would give two disjoint filter sets. Continuous operations on finitely many bounded real quantities pass to these limits by intersecting the corresponding filter sets. A point is represented by a family of points at uniformly bounded rescaled distance from the chosen base points.

If a representative is defined only on a tail, take the base point elsewhere. This does not change any limit along the filter. Take the ultralimit of distances and identify families whose distance has limit zero. The value of a fixed nonzero tensor is bounded along such a family of placements by the movement bound, by bringing all indices to the base point. The same bound makes its limit independent of representatives. Widths of finite limit sets of positive diameter are positive by the bound for a shared index, so dividing the limiting values by these widths and exponentiating preserves the spectral axioms. For a set collapsing to a point the movement bound gives zero. Completion uses the same argument with Cauchy sequences.

The two extension assertions used here are those of \cite[Corollary~3.4 and Theorem~4.3]{esGeom}. There is a complete uniquely geodesic spectral extension preserving the original values, with joint convexity of every value along simultaneous constant speed geodesics of the indices. Every such complete geodesic spectral space is $\mathrm{CAT}(0)$. In particular, for a fixed $p$ and a segment $z_\tau$ joining $x$ to $y$ at fraction $\tau$ we have
\[
 d(p,z_\tau)^2
 \le (1-\tau)d(p,x)^2+\tau d(p,y)^2-\tau(1-\tau)d(x,y)^2 .
\]
This is the Euclidean squared distance to the corresponding point of the comparison side as an upper bound. Equivalently $d(p,z(u))^2-u^2$ is convex for any unit-speed parameter $u$.

In particular a point on a segment joining two members of a set can be added without increasing the width, by moving a duplicate from one endpoint to the other. The plane of $J$ is such a spectral space. For clarity we derive the width formula also on a Euclidean region that may appear only after extension.
\end{para}

\begin{lem}[Width on a flat region]\label{lem:erfflat}
In an isometrically embedded convex planar region the width of a nonempty finite set is the semiperimeter of its convex hull, or equivalently the integral of its support against half arc length. A segment contributes its length.
\end{lem}
\begin{proof}
Geodesic convexity allows us to use the vertices of the hull. We spell out the triangle bound of \cite[\S5.1]{esGeom}. For integers $b\ge2$, let $N=(2b)^b$ and take $b$ base-$2b$ digits in $\{0,\ldots,b-1\}$. Among these $b^b$ vectors choose a class of common squared length having at least $b^b/(1+b(b-1)^2)$ members. Add one to the integers they represent to obtain $D\subset[1,N]$.

In a progression $x+z=2y$ in $D$ the added ones cancel, and there are no carries in any digit. Hence the middle digit vector is the midpoint of the others, forcing equality by the common squared length. Thus $D$ has no nonconstant progression and $\log|D|/\log N\to1$.

Put a shared index of dimension $3N$ on each of the three edges, writing the indices as $i,j,k$ in $\{1,\ldots,3N\}$. At the vertices keep only those pairs satisfying, respectively, $j-i\in D$, $k-j\in D$, $k-i\in 2D$, where $2D=\{2u:u\in D\}$. The consecutive differences must be equal to a common $u\in D$. Each local pair therefore determines the entire triple, so a local change of basis indices produces a diagonal. Its size is at least $N|D|$ by taking $i\le N$. Its value is bounded above by the perimeter times $\log(3N)$. Division by $\log(3N)$ and passage to the limit show that twice the triangle width is at most the perimeter.

 Add triangles of a triangulation in order along a fan from one vertex. When the new triangle and the preceding polygon contain a common diagonal $D$, the decreasing increment inequality gives
\[
 W(\text{union})\le W(\text{polygon})+W(\text{triangle})-W(D).
\]
The subtracted length cancels the two half-lengths of the interior diagonal, giving the upper bound. The integral expression is Cauchy's perimeter formula. In the polygonal case, twice the length of the projection in direction $\theta$ is the sum of the absolute projections of the edge vectors, by following the two boundary chains. Integrate this identity, using projection length $h(\theta)+h(-\theta)$ and $\int_0^{2\pi}|\cos u|\,du=4$.

For the lower bound take a polygon with interior and choose an interior point as origin. For each fixed finite configuration $A$ in the plane, $uA$ lies in the region for small $u>0$. The ratio $W(uA)/u$ is nondecreasing in $u$ by convexity from collapse to the origin. Rescale the region by $1/u$ and take a pointed ultralimit as $u\downarrow0$. It contains a whole plane because a disk about the origin expands without bound. In this plane the new width is $W_0(A)=\lim_{u\downarrow0}W(uA)/u$. Replacing $u$ by $cu$ for $c>0$ gives $W_0(cA)=cW_0(A)$, and for the original polygon monotonicity gives $W_0(A)\le W(A)$. We write $W$ for the new width for the remainder of the argument. It is translation invariant since along translations it is convex and bounded above by a constant spanning tree length.

In this limiting plane, indexing copies by pairs of vertices, convexity and homogeneity give $W(A+B)\le W(A)+W(B)$ for Minkowski sums. For $Z=[0,z]$ put $b=W(A+Z)-W(A)$. We have $b\le\|z\|$. The hull of $A+(k-1)Z$ and $A+Z+(k-1)z$ is $A+kZ$. They share $A+(k-1)z$, whose vertices can be included in both lists without changing their widths. Submodularity thus gives
\[
 \begin{aligned}
 W(A+kZ)-W(A+(k-1)Z)
 &\le W(A+Z+(k-1)z)-W(A+(k-1)z)\\
 &=b
 \end{aligned}
\]
by translation invariance. Hence
\[
               k\|z\|\le W(A+kZ)\le W(A)+kb .
\]
Thus $b=\|z\|$. This proves the formula on sums of segments. A centrally symmetric polygon is a translate of a sum of segments, one for each opposite pair of edges.

Indeed merge adjacent collinear sides and take the segments whose directed vectors form the first half of the oriented boundary. For a direction not perpendicular to any of these vectors the maximizing point of the sum is the sum of the maximizing endpoints. As the direction turns, one endpoint switches at a time and the boundary therefore has the given edges and their opposites in angular order. These ordered edge vectors determine the polygon up to translation.

In particular $A+(-A)$ has width equal to its semiperimeter, twice that of $A$ by addition of supports. Subadditivity together with the two upper bounds on $A,-A$ forces equality for each. This proves the lower bound also before rescaling. The cases of dimension at most one follow from the distance formula.
\end{proof}

\begin{lem}[Fitting several prescribed comparisons]\label{lem:erffit}
Over $\F_q$, on a finite set of at least two points prescribe countably many upper and lower bounds for the values of nonzero tensors. Assume the following two conditions.
\begin{enumerate}
\item Some finite list with upper bounds has strictly positive sum of log values at every spectral point.
\item For products $U,L$ of upper and lower prescriptions, respectively, with arbitrary repetitions and allowing empty products, suppose there is an integer $C\ge1$ such that $L^{\otimes k}\le C U^{\otimes k}$ for all $k\ge1$. Here $\le$ is local restriction and $C$ denotes the full direct sum of\/ $C$ copies. Then the sum of the upper bounds in $U$ is at least the sum of the lower bounds in $L$.
\end{enumerate}
A finite nonnegative measure on the spectrum has integrated log values satisfying all the bounds. If on a subset $B$ the values are prescribed exactly by a spectral functional $J_B$ with positive multiplier $w=W(B)$, then over $\F_q$ almost every spectral point in this measure satisfies, simultaneously on $B$,
\[
                  \log F(X)=\lambda_F J_B(X),\qquad
                  \lambda_F\ge0,\qquad \int\lambda_F=1.
\]
\end{lem}
\begin{proof}
\proofidea{After bounding the total mass, compactness reduces the problem to a finite list of inequalities. If the list were inconsistent, a separating linear functional would give a strict spectral comparison forbidden by the hypotheses. After normalization, strict convexity identifies the prescribed values almost surely.}

\proofstep{1}{Compactness and a bound on the mass}
We use strict spectral comparison \cite[Lemma~2.2]{esGeom} in the form that $F(U)>F(L)$ at every spectral point for two nonzero tensors implies the restriction in condition 2 for a single integer $C$ independent of $k$.

The spectrum $\Omega$ is compact and metrizable. Indeed tensors in standard bases form a countable set here. For each nonzero tensor the coordinate $F(X)$ lies between $1$ and the number of simple tensors in a fixed decomposition of $X$. The spectral axioms are closed equalities and inequalities on the product of these compact intervals. One may use the product metric obtained by summing the individual distances capped at one with weights $2^{-i}$ in a fixed enumeration. Compactness follows by successive subsequence extraction in each interval and a diagonal subsequence. The spectrum is nonempty, since matrix rank across any fixed nonempty proper partition of the points gives an example. Each log evaluation is a bounded continuous function on $\Omega$.

We include the compactness argument for the measures. From a sequence of finite positive measures on $\Omega$ with bounded masses one can extract a subsequence converging against every continuous function. For each $j\ge1$ form a finite Borel partition into sets of diameter at most $2^{-j}$ by taking a finite cover by small balls in order and discarding points already covered. Refine these partitions successively by intersection and discard empty cells.

By another diagonal subsequence we may suppose that all cell masses and the total mass converge. Write $m$ for the limiting total mass. The limiting cell masses are nonnegative and add exactly under refinement. If $m=0$ the limit measure is zero. Otherwise subdivide $[0,m)$ into half-open intervals with lengths equal to the first limiting cell masses, subdividing each interval again according to its child masses at the next level, and continuing. Each parameter in this interval selects nested cells of diameters tending to zero. Their closures have just one common point by compactness.

Sending the parameter to that point is measurable, since the map is a pointwise limit of maps constant on the corresponding intervals and taking a representative of each cell. Push ordinary length forward by this map. For any continuous function its integral against each measure in the subsequence differs from the sum over a level of the cell masses times the representative values by at most the common mass bound times the modulus of continuity at $2^{-j}$. The same estimate holds for the pushforward and the limiting cell masses, since image points lie in the closures. Passing first along the subsequence and then in $j$ proves the claimed convergence.

The positive sum in condition 1 has a positive minimum by compactness. Consequently the fixed upper bounds on that list bound the mass of every measure satisfying them. It suffices to produce a measure for each finite set of prescriptions containing this first list. Indeed take the first $n$ prescriptions and this list, then pass to a subsequential limit as above. Every fixed bound is eventually imposed and is preserved under passage to the limit.

\proofstep{2}{Separation for a finite list}
A finite set of prescriptions can involve both bounds on the same tensor. Keep these as separate coordinates and replace each lower constraint by an upper constraint on a negative log value. For the resulting vector $v(F)$ of signed log values the cone
\[
              \left\{\int v(F)\,d\sigma(F)+u:\
                              \sigma\ge0,\quad u\ge0\right\}
\]
is closed. Indeed for a converging sequence of vectors in the cone, summing the coordinates of condition 1 bounds the masses, since the corresponding entries of $u$ are nonnegative. Pass to a subsequence converging against continuous functions. The vectors $u$ then converge to a nonnegative vector, proving closedness.

If the prescribed vector $b$ lies outside this closed convex cone, let $c$ be a nearest point of the cone, which exists by minimizing in a sufficiently large closed ball. The derivative at $c$ along the segment to any point $z$ of the cone gives $(c-b)\cdot(z-c)\ge0$. Taking $z=0,2c$ gives $(c-b)\cdot c=0$. Thus the linear form with vector $c-b$ is nonnegative on the cone and takes value $-\|c-b\|^2<0$ on $b$. Its coefficients are nonnegative by the orthant in the cone. Add a sufficiently small positive multiple of the functional summing the first list.

The form remains negative on the prescription and becomes strictly positive on every $v(F)$. Compactness allows approximation by nonnegative rational coefficients, preserving both strict inequalities. Clearing denominators gives $F(U)>F(L)$ at every spectral point. Strict spectral comparison gives precisely the restriction in condition 2, contradicting negativity on the prescription. This proves existence.

\proofstep{3}{Normalization of the widths}
Let $w_F$ be the width of $B$ for $\log F$. Put $\lambda_F=w_F/w$. Evaluation on a binary diagonal gives $\int\lambda_F=1$. At $w_F=0$ the restricted functional vanishes by the diagonal bound in \S\ref{sec:erfreads}. Otherwise $J_B(X)/w$ is the average of $\log F(X)/w_F$ for the probability measure with density $\lambda_F$. Apply the same relation to $X\oplus1$, with full direct sum on $B$. By the restricted direct sum formula in \S\ref{sec:erfreads}, on both sides the normalized individual log values undergo the strictly convex transformation $z\mapsto\log(1+e^z)$. The normalized arguments are bounded by the log of a decomposition length.

The function $\psi(z)=\log(1+e^z)$ has $\psi''(z)=e^z/(1+e^z)^2>0$. Its tangent line at $J_B(X)/w$ lies strictly below it everywhere else. The two averaging identities show that the integral of this nonnegative difference is zero. Thus the normalized argument is constant almost surely for the weighted probability, hence also off $\{w_F=0\}$ for the original measure. All tensors in standard bases over $\F_q$ are countable, so one set of full measure suffices.
\end{proof}

\subsection{Comparison of the two copies of the plane}

\begin{lem}[A vector selected by a shared index]\label{lem:erfcontrol}
Assume for now only that $O\in S$, that $S$ has positive diameter and is in the closed lower half-plane. Put $a=(0,1)$. Place vectors $v_c\in\F_q^d$ at $a$ and form the polynomial
\[
        X=\sum_{c=1}^m\left(\prod_{z\in S} Z_{z,c}\right)
                           \sum_{j=1}^d(v_c)_j U_{a,j}.
\]
Then
\[
 M=\sup_{m\ge1,\ d\ge2,\ (v_c),\ X\ne0}
               \frac{J(X)-W(S)\log m}{\log d}=1 .
\]
\end{lem}
\begin{proof}
\proofidea{The upper bound follows by introducing a shared index between the origin and $a$. For the reverse inequality we realize the supremum as a bound on a distance to an additional point $o$. A decrease of this distance along an upward vertical would give incompatible width inequalities in two flat sectors.}

\proofstep{1}{The upper bound and a spectral extension}
An independent shared index of dimension $d$ from $O$ to $a$ suffices. At $O$ contract its first index with the row $v_c^{\rm t}$ selected by $c$. Thus $M\le1$, and constant nonzero vectors show $M\ge0$.

We first produce a spectral extension with a point $o$ such that $W(o\mid S)=0$ and $d(o,a)\le M$. On a finite part $B$ of the plane containing $S,a$ prescribe all old values exactly. At the added point $o$ prescribe upper bounds $W(S)\log2$ on the diagonal on $S\cup\{o\}$ and $M\log2$ on the shared index $oa$. The old shared indices and $oa$ connect every point and the sum of their widths bounds the full width $1$ of any $\log F$. This verifies the first condition of \cref{lem:erffit}.

For the product condition the lower product $L$ is supported on $B$. An upper product consists of an old tensor, a diagonal of size $m$ and a shared index of size $d$, either size possibly one. In a restriction of $C$ copies of the $k$-th power to $L^{\otimes k}$, the map at $o$ is a linear functional on each summand. Contract there first. In the bases of the new diagonal and shared index this functional has coefficients $\alpha_{c,j}$ with $1\le c\le m^k$ and $1\le j\le d^k$. Thus each summand has gained exactly a family of the displayed type with $v_c=(\alpha_{c,j})_{j=1}^{d^k}$ before the remaining local maps.

If $d=1$, the extra scalar depending on the diagonal index can be supplied at $O$. Thus for the sum $u$ of the prescribed upper bounds we have
\[
                         kJ(L)\le ku+W(B)\log C .
\]
More explicitly, each nonzero contraction contributes at most $kW(S)\log m+kM\log d$ in addition to $k$ times the old value, by the definition of the supremum $M$. Subsequent local maps cannot increase this value, and the sum of at most $C$ terms accounts for the last term in the display. This verifies condition 2 by taking $k\to\infty$.

For the fitted measure monotonicity makes $W(o\mid S)=0$ almost surely since its integral is at most zero. The old functionals have factors $\lambda_F$ of integral one. The distance $oa$ integrates to at most $M$. Consequently some $\lambda_F>0$ has distance at most $M\lambda_F$ on the preceding set of equality, since otherwise the integral would exceed $M$. Divide all values by $\lambda_F$. Take a pointed ultralimit based at $a$ over the directed set of finite subsets $B$ containing $S\cup\{a\}$, ordered by inclusion. Use an ultrafilter containing each tail, which is possible because every finite collection of tails has nonempty intersection. Each old point eventually appears with its prescribed distances and values, and $o$ stays within bounded distance of $a$. Pass to the geodesic $\mathrm{CAT}(0)$ extension.

\proofstep{2}{A hypothetical decrease on a vertical}
We claim that $A\mapsto d(A,o)$ is nondecreasing upward on every vertical in the closed upper half-plane. The distance to $o$ is convex on this plane by simultaneous geodesic convexity for a shared index with one fixed endpoint. It is also $1$-Lipschitz. If the claim fails, continuity gives a point $A$ strictly above the axis with $d(A,o)>0$ and
$d(A+ha,o)<d(A,o)$ for some $h>0$, where $a=(0,1)$.

For every vector $v$ let
\[
 D(v)=\lim_{\tau\downarrow0}
      \frac{d(A+\tau v,o)-d(A,o)}{\tau}.
\]
The secant slopes are nondecreasing in $\tau$ and bounded by $\|v\|$ in absolute value. Thus $D$ exists, $D(a)<0$, and $D$ is positively homogeneous. It is subadditive by applying convexity at the midpoint of $A+2\tau v$ and $A+2\tau w$, subtracting $d(A,o)$ and dividing by $\tau$. Put $\gamma(u)=-D(u)$ for unit vectors. For $b=(1,0)$ and $c=(1/2,\epsilon)$ we have
\[
 \gamma(c/\|c\|)\ \ge\
 \frac{\gamma(b)-2\epsilon D(a)}{\sqrt{1+4\epsilon^2}}
 \ >\ \gamma(b)
\]
for all sufficiently small $\epsilon>0$. The gain in the numerator is positive of first order and the change in the denominator is of second order. This uses only directional derivatives.

\proofstep{3}{Angles at the point of decrease}
We explain the metric interpretation of $\gamma$. Take the unit-speed rays or segments $\alpha(r)=A+ru$ and $\beta(s)$ from $A$ toward $o$, with $\beta(d(A,o))=o$. For $r,s>0$ put
\[
 G(r,s)=\frac{r^2+s^2-d(\alpha(r),\beta(s))^2}{2rs}.
\]
The triangle inequality puts $G$ in $[-1,1]$. The squared distance inequality with $\alpha(\tau r)$ on $[A,\alpha(r)]$ gives
\[
 d(\alpha(\tau r),\beta(s))^2
 \le (1-\tau)s^2+\tau d(\alpha(r),\beta(s))^2-\tau(1-\tau)r^2,
\]
so $G(\tau r,s)\ge G(r,s)$ for $0<\tau<1$, and likewise in the other variable. For fixed $s$ the limit as $r\downarrow0$ is
\[
     G_0(s)=-\lim_{r\downarrow0}
       \frac{d(\alpha(r),\beta(s))-s}{r},
\]
by factoring the difference of squares. For $0<s<s'$ the triangle inequality gives
$d(\alpha(r),\beta(s'))-s'\le d(\alpha(r),\beta(s))-s$.
This yields $G_0(s')\ge G_0(s)$, whereas monotonicity of $G$ gives the reverse. The constant is $\gamma(u)$ by taking $s=d(A,o)$. Consequently $G(r,s)$ tends to $\gamma(u)$ jointly as $r,s\downarrow0$, since it lies between $G(r,d(A,o))$ and $\gamma(u)$.

\proofstep{4}{Comparison of the two increments of width}
Set $B=A+\delta b$, $C=A+\delta c$ and let $Z$ lie at distance $\delta t$ from $A$ toward $o$, for fixed $t>0$ and small $\delta>0$. The directions where $C$ adds support to $\{A,B\}$ are precisely $r>0$, $|s|<2\epsilon r$. For $z\in S$ one has
\[
 (A-z)\cdot(s,r)\ge
 r\big(A_y-z_y-2\epsilon |A_x-z_x|\big).
\]
Since $S$ is finite and strictly below $A$, take $\epsilon$ small enough that $A$ dominates $S$ throughout this cone while preserving the strict inequality for $\gamma$.

By \cref{lem:erfflat} the width increment of $C$ is unchanged by adjoining $S$, since on the directions of positive support increase the old support is unchanged and in all other directions the increase is already zero. In the presence of $S,A$ we can add $o$ and then $Z$ on the segment without increasing the width. This works with and without $C$. Using commas for unions, we obtain
\[
 \begin{aligned}
 W(C\mid A,B)&=W(C\mid A,B,S)=W(C\mid A,B,S,Z)\\
             &\le W(C\mid A,B,Z)\le W(C\mid A,B).
 \end{aligned}
\]
Indeed the middle equality uses $W(o\mid S)=0$ on the two bases $A,B,S$ and $A,B,S,C$ and then $Z\in[A,o]$. Both inequalities follow from the decreasing increment property. Computing the joint increment of $Z,C$ in opposite orders yields
\[
                  W(Z\mid A,B)=W(Z\mid A,B,C)\le W(Z\mid A,C).
\]

\proofstep{5}{The two sectors in the limit}
Rescale about $A$ by $1/\delta$ and take a pointed ultralimit as $\delta\downarrow0$, using the rescaled widths as well as distances. The segment toward $o$ becomes a ray since $d(A,o)>0$. In this limit the two unit-speed rays from $A$ toward $A+u$ and $o$ have squared cross distances
\[
                 r^2+s^2-2rs\gamma(u)
\]
at all fixed radii $r,s$ by the preceding joint limit. We use this with $u=b$ and $u=c/\|c\|$. Segment interpolation and the squared distance inequality pass to the limit by taking representatives, or we may again take a complete geodesic spectral extension.

We check that each such pair of rays spans a Euclidean sector. If $\gamma=1$ the rays coincide, and if $\gamma=-1$ they form a line, by the distance formula. Otherwise choose unit vectors $e_1,e_2$ in a Euclidean plane with inner product $\gamma$. Send $r e_i$ to radius $r$ on ray $i$. For each $r>0$ extend to the segment $[r e_1,r e_2]$ by constant speed geodesic interpolation. These segments partition the sector apart from the common origin. Denote the resulting map by $\Phi$.

The map is $1$-Lipschitz. Indeed distances between points on the bounding rays are exact. Apply the squared distance inequality first with a fixed endpoint on one bounding ray and a moving point on a segment $[r e_1,r e_2]$. In the Euclidean plane that inequality is an equality, and the length of the segment is preserved. This proves the upper bound for distances from the boundary. Applying it once more to a second such segment with an arbitrary first point proves the general upper bound. In particular the map preserves all distances along any straight segment joining the two bounding rays, since its endpoints already have the prescribed distance and the triangle inequality then forces equality along the segment.

For completeness fix $p=a e_1+b e_2$ with $a,b>0$ and $p$ on the segment of parameter $r=a+b$. Let $s\ge r$ and $q_v=s((1-v)e_1+v e_2)$, $0\le v\le1$. The difference
\[
        d(\Phi(p),\Phi(q_v))^2-\|p-q_v\|^2
\]
is convex in $v$ by the squared distance inequality and the equality of speeds. It is nonpositive by the Lipschitz bound. For small $v>0$, $s(1-v)>a$ and $sv<b$, so the line through $p,q_v$ meets both bounding rays with the points between those intersections. Thus the difference vanishes at an interior parameter. A convex nonpositive function on an interval vanishing at an interior point is identically zero, by comparing that point with any two points on opposite sides. Interchanging the two parameters if needed and passing to the boundary by continuity proves that $\Phi$ is an isometry.

\proofstep{6}{The derivative inequality and the distance bound}
We may now apply \cref{lem:erfflat} to both sides of the rescaled inequality $W(Z\mid A,B)\le W(Z\mid A,C)$ in the limit. Twice the increments are the respective new edge lengths plus $t$ minus the original edge lengths. Canceling $t$ gives
\[
 \sqrt{1+t^2-2t\gamma(b)}-1
 \le \sqrt{\|c\|^2+t^2-2\|c\|t\gamma(c/\|c\|)}-\|c\|.
\]
Both sides vanish at $t=0$. Their right derivatives give
$-\gamma(b)\le-\gamma(c/\|c\|)$, a contradiction.

This excludes the original decrease on every upward vertical in the closed upper half-plane. For $0<t<1$, squared distance convexity gives
\[
    d(O,o)^2\le d(ta,o)^2\le (1-t)d(O,o)^2+td(a,o)^2-t(1-t).
\]
Thus $M^2\ge d(a,o)^2\ge d(O,o)^2+1-t$. Let $t\downarrow0$.
\end{proof}

\begin{para}[Two sets of positions for the same coefficient blocks]
Continue to assume that $S$ is finite of positive diameter, contains $O$ and lies in the closed lower half-plane. Take two copies of the plane, \phantomsection\label{guide:page}called pages, identifying the points of $S$. For a tensor $U$ with positions on these pages consider $U^{\otimes n}$ and permute the $n$ factors at every unshared point of the second page by the same $\pi$. Sum the results over $\pi$, recording $\pi$ on $S$, and return both sets of positions to the original plane by their coordinates.

We keep the blocks as separate factors at coincident positions. Denote this tensor by $T_n(U)$, and set
\[
                        t_n(U)=J(T_n(U))-W(S)\log(n!).
\]
For the $q$-diagonal on first-page $K_1$ and second-page $V$ the polynomial is exactly that preceding \cref{thm:erfmirror}. Thus the subtraction in $t_n$ removes precisely the value of the independent permutation index.
\end{para}

\begin{lem}[The limiting comparison]\label{lem:erftwist}
For $U\ne0$ the number
\[
                        t(U)=\lim_{n\to\infty}t_n(U)/n
                              =\sup_{n\ge1}t_n(U)/n
\]
exists and is finite. It is monotone under local restriction and subadditive for products, with equality for a factor supported on either page separately. On each single page it agrees with $J$.
\end{lem}
\begin{proof}
A tensor power of a local map commutes with permutation of its copies. At coincident coordinates one uses the separate factors.

At a shared point the same local map may act on every block present there, since no permutation acts on those blocks. The sum over permutations is nonzero for a nonzero input since a projection onto any prescribed permutation at $S$ recovers a permuted tensor power. Thus restriction gives monotonicity. A factor supported on page one separates immediately. For one on page two, also permute its factors at the shared points using the local index $\pi$. The simultaneous permutation everywhere leaves a tensor power unchanged. This gives the exact contribution $nJ$ from either type of factor.

For the remaining assertions we use an elementary consequence of \cref{lem:erfreveal}. Suppose $m$ tensors of common value $p$ are summed with the summand index copied on $S$. Appending that index to all points of the configuration $R\supseteq S$ gives a full direct sum of value $p+W(R)\log m$. The increase is at most $(W(R)-W(S))\log m$, so the sum with index on $S$ has value at least $p+W(S)\log m$.

Replace the full symmetric group in the construction by any nonempty list of length $l$, allowing repetitions, and subtract $W(S)\log l$ for its list index. The resulting value is at most $t_n(U)$. In fact each left translate of the list has the same value by fixed changes at the permuted points. If $J_l$ is the value before subtraction, then concatenating all $n!$ translates gives value at least $J_l+W(S)\log(n!)$ by the sum estimate. For a list $(\pi_j)$ the bijection $(\sigma,j)\mapsto(\sigma\pi_j,j)$ of the indices at $S$ shows that the result also has value $J(T_n(U))+W(S)\log l$. Thus $J_l-W(S)\log l\le t_n(U)$, as required. For the list preserving blocks of lengths $k,l$ we obtain the product of two independent constructions, since the list index is now a pair in $\mathfrak S_k\times\mathfrak S_l$. Thus $t_{k+l}(U)\ge t_k(U)+t_l(U)$.

In $T_n(U_1)\otimes T_n(U_2)$ group the pairs of permutations according to $\sigma=\pi_2\pi_1^{-1}$. For fixed $\sigma$ an inverse permutation on the permuted factors of the second factor gives the common permutation of the product. The reindexing $(\pi_1,\pi_2)\mapsto(\sigma,\pi_1)$ at $S$ is invertible, and in a fixed group $\pi_1$ ranges once over the symmetric group. Each group therefore has value $J(T_n(U_1\otimes U_2))$. The comparison within each group may use a fixed map depending on the group, since at this stage we are only computing the value of each group separately. The sum estimate applied to $\sigma$ gives
\[
                   t_n(U_1\otimes U_2)\le t_n(U_1)+t_n(U_2).
\]
Every $U$ is a local restriction of a product of shared indices from $O$ to its positions, by contracting at $O$ against the coefficient array.

Each shared index is supported on a single page. For a shared index of dimension $d_x$ to a point $x$ the exact contribution is $n\,d(O,x)\log d_x$, since $T_n(1)$ is just the diagonal of size $n!$ on $S$ and hence $t_n(1)=0$. The sum of these contributions is a linear upper bound for $t_n(U)$. If $n=hk+r$ with $0\le r<k$, superadditivity gives $t_n(U)\ge h t_k(U)+t_r(U)$, using $t_0(U)=0$. The finitely many remainder values are bounded for fixed $k$. Dividing by $n$ and taking the lower limit thus gives at least $t_k(U)/k$ for each $k$, proving the limit and supremum assertions. The remaining inequalities pass to the limit.
\end{proof}

\begin{lem}[The distance detected by a shared index]\label{lem:erfwire}
For a shared index $E_D$ of dimension $D$ joining the copies of\/ $a=(0,1)$ one has $t(E_D)=2\log D$.
\end{lem}
\begin{proof}
The two shared indices through $O$ give the upper bound by contraction at $O$ and subadditivity. For the lower bound we choose a list of permutations so that local matrix maps at the two ends of the shared index give independent copies of the vector construction in \cref{lem:erfcontrol}. The list comparison in \cref{lem:erftwist} then gives the estimate for the full symmetric group.

At $D=1$ the tensor is the unit, so take $D>1$. For $\epsilon>0$ choose the tensor $X$ of \cref{lem:erfcontrol} with
\[
                     J(X)\ge W(S)\log m+(1-\epsilon)\log d.
\]
Products of this example allow arbitrarily large $d$, since $X^{\otimes j}$ has $m^j$ index values and dimension $d^j$, and both sides of the inequality are multiplied by $j$. Group $b=\lceil\log_D(2d)\rceil$ output indices into a block, giving one shared index of dimension $L=D^b\ge2d$.

Let $\mathcal A$ consist of the full row rank $d$ by $L$ matrices over $\F_q$. For each $c$ there is a bijection $\sigma_c$ of $\mathcal A$ with
\[
                A\sigma_c(A)^{\rm t}=v_cv_c^{\rm t}\qquad(A\in\mathcal A).
\]
Indeed the graph of pairs with $AB^{\rm t}=v_cv_c^{\rm t}$ contains the edge
$([1_d,0,0],[v_cv_c^{\rm t},1_d,0])$, where $1_d$ is the identity matrix. The action $(A,B)\mapsto(Ag,Bg^{-{\rm t}})$ of $\GL_L(\F_q)$ preserves the equation and is transitive on each side separately. Both sides have the same finite size, so the graph is regular of positive degree. A subset on the left has at least as many neighbors by counting incident edges.

This condition gives a perfect matching by induction. If a proper nonempty subset has exactly as many neighbors, first match it to them. For any subset of the remaining left side, apply the original condition to its union with the removed subset to see that there are still enough remaining neighbors. Match the remainder by induction. If all proper nonempty subsets have strict excess, choose any edge and remove its endpoints. Every remaining nonempty subset has lost at most one neighbor, so induction again applies. The single vertex case follows from existence of an edge. This proves the bijection.

For fixed $d,m$ group the terms of $X^{\otimes l}$ by the multiplicities of the $m$ possible values of $c$. There are at most $(l+1)^m$ count vectors, since each count lies between $0$ and $l$. At each point of $S$ we still have the entire sequence of indices in every nonzero part. Expressing the sum as a local image of a direct sum bounds its value by the largest summand value plus $W(S\cup\{a\})m\log(l+1)$. Taking the part $X_*$ of largest value gives
\[
           J(X_*)\ge l\big(W(S)\log m+(1-\epsilon)\log d\big)-O(\log l).
\]
At each end of the shared index allocate $l$ blocks to each $A\in\mathcal A$.

Independently for each matrix and each end choose an ordered sequence of indices with the selected counts. For each $A,c$ match the blocks with index $c$ at the first matrix $A$ with those with index $c$ at the second matrix $\sigma_c(A)$. If the common count of $c$ is $n_c$, each such match pairs $n_c$ blocks and $\sum_c n_c=l$. The counts agree and $\sigma_c$ is bijective, so matching in increasing order within each such class gives a block permutation. Preserve the order inside each block. This gives a list of permutations of $n=bl|\mathcal A|$ output indices indexed by the entire Cartesian product of the sequence choices.

Apply to each block endpoint its assigned matrix, fixed independently of the list index. On a paired shared index the coefficient matrix becomes $A\,1_L\,\sigma_c(A)^{\rm t}=v_cv_c^{\rm t}$, giving two separate copies of $v_c$. This equality holds also for zero vectors, in which case the whole term vanishes. The list index on $S$ specifies both sequences for every matrix, including choices inducing identical permutations. Thus after reindexing the basis vectors there we obtain exactly $X_*^{\otimes 2|\mathcal A|}$ at the original positions. The list length is
\[
  L_*=\left(\frac{l!}{\prod_c n_c!}\right)^{2|\mathcal A|}
        \le m^{2l|\mathcal A|}.
\]
There is no division by this integer in the coefficient field.

It counts index values and enters only through its logarithm. By the full-list estimate of \cref{lem:erftwist} and restriction monotonicity,
\[
       t_n(E_D)\ge 2|\mathcal A|J(X_*)-W(S)\log L_*.
\]
Inserting the two estimates gives
\[
             t_n(E_D)\ge 2|\mathcal A|\big(l(1-\epsilon)\log d-O(\log l)\big).
\]
Divide by $n$ and let $l\to\infty$ first. Then take the arbitrarily large $d$ above, for which $(\log d)/b\to\log D$, and finally let $\epsilon\downarrow0$.
\end{proof}

\begin{lem}[Simultaneous realization for one given tensor]\label{lem:erfpages}
For each nonzero $U$ on the two pages there is a geodesic $\mathrm{CAT}(0)$ spectral space containing the pages isometrically, with $S$ shared and all one-page values preserved, in which $U$ has value at most $t(U)$ and the two copies of\/ $a$ have distance two. If\/ $O$ is interior to the axis interval $I$ of positive length, the two copies of\/ $I\times[0,\infty)$ together are isometric to $I\times\R$ by reflection of the second copy.
\end{lem}
\begin{proof}
On finite subsets of the two pages containing $S$, the two copies of $a$ and all positions of $U$, prescribe all one-page values exactly.

Prescribe the upper bound $t(U)$ for $U$ and the lower bound $2\log 2$ on the binary shared index between the copies of $a$. The page shared indices connect all points since $S$ is shared. Taking the upper bounds on the shared indices of a spanning tree therefore gives condition 1 of \cref{lem:erffit}, since their log values have sum at least $\log 2$ for every spectral point.

By \cref{lem:erftwist,lem:erfwire} every product of lower prescriptions has $t$ equal to their sum, since a power of the binary shared index is a shared index of the corresponding dimension. Every product of upper prescriptions has $t$ at most their sum. In the product comparison of \cref{lem:erffit} the fixed full diagonal of size $C$ contributes at most $t(\Delta(C))=O(1)$ by subadditivity. Indeed, writing $U_0$ for the product of upper prescriptions, the restriction implies
\[
 t(L^{\otimes k})\le t(\Delta(C))+t(U_0^{\otimes k}).
\]
The left side equals $k$ times the sum of lower prescriptions and the second term on the right is at most $k$ times the sum of upper prescriptions. Dividing by $k$ and passing to the limit verifies the second condition.

For the fitted measure the multipliers on the two pages agree almost everywhere, by evaluating the same diagonal on $S$, of positive width. Call the factor $\lambda_F$. The path through $O$ bounds the distance of the copies of $a$ by $2\lambda_F$. This upper bound integrates to two, which is also the imposed lower bound on the integrated distance. Thus equality holds almost surely. On this set choose $\lambda_F>0$ with $\log F(U)\le\lambda_F t(U)$. Otherwise the integrated value would exceed $t(U)$, since log values are nonnegative also where $\lambda_F=0$. Divide by $\lambda_F$, take the pointed ultralimit over the finite subsets as in \cref{lem:erfcontrol}, and extend geodesically. The construction allows the chosen extension to depend on $U$.

Write $p_i(x,y)$ for the points on the two pages. Their axis interval $I$ is shared by uniqueness of geodesics, since the two endpoints belong to $S$. Here $I$ denotes the convex hull on the axis of its intersection with $S$. For $x\in I$, $y\ge0$, the function
\[
                     d(p_1(x,y),p_2(x,y))-2y
\]
is convex by simultaneous geodesic convexity and nonpositive by the path through $(x,0)$. It vanishes at the interior point $(0,1)$, so is identically zero.

In fact the segment from any point to $(0,1)$ can be continued a little past $(0,1)$ within the domain. Convexity forces equality at both ends of that longer segment. Each pair of equal-height points is therefore joined geodesically via the axis. Taking arbitrarily large heights shows that the vertical rays at each $x$ together form a line. Parametrize this line by $z(u)$ with page one for $u\ge0$.

Fix $p=p_1(x_0,y_0)$ in the upper strip. The function
\[
                   d(p,z(u))^2-(x-x_0)^2-(u-y_0)^2
\]
is convex and zero for $u\ge0$, hence nonnegative for negative $u$. Conversely the straight Euclidean segment in the reflected strip crosses the common axis in $I$, and its two pieces give a path of that length in the two pages. This gives equality and proves the isometry.
\end{proof}

\begin{prop}[Exact reflection within the strip]\label{prop:erfexact}
For nonempty finite $A,B\subset I\times[0,\infty)$ under the interval hypothesis of \cref{lem:erfpages}, let $B'$ be the reflection of\/ $B$ in the axis. A diagonal of size $D$ with the same index on first-page $A$ and second-page $B$ satisfies
\[
                   t(\Delta_{A_1\cup B_2}(D))=W(A\cup B')\log D .
\]
\end{prop}
\begin{proof}
The lower bound follows by applying \cref{lem:erfpages} to this diagonal and using \cref{lem:erfflat}.

For the upper bound let $E$ consist of the endpoints, possibly coincident, of the intersection of the axis with the hull of $A\cup B'$. Generate the original tuple of $n$ indices on $A\cup E$ and the independent permutation on $S$. Make the permutation available on $E$ without changing the value since $E\subset I\subset\operatorname{conv}(S)$. At $E$ form the permuted tuple and copy it to $B$, increasing $J$ by at most
$(W(B\cup E)-W(E))n\log D$ by \cref{lem:erfreveal}.

On shared points the two tuples are locally interchangeable, since the permutation itself is present. Thus when a point of $B$ is shared the desired unpermuted tuple can be recovered there. If both $A$ and $B$ contain the same shared point, a duplicate there is immaterial. Keeping the original tuple on $A$ and the permutation on $S$ distinguishes every summand, so forgetting auxiliary copies causes no multiplicities. Subtracting the contribution of the permutation index and dividing by $n$ gives the upper bound
\[
                  \big(W(A\cup E)+W(B\cup E)-W(E)\big)\log D .
\]
Cutting the hull on the axis gives the hulls of $A\cup E$ and $B'\cup E$.

Their semiperimeters sum to that of the original hull plus $W(E)$, since the common cut is counted on both boundaries. If a piece degenerates to the cut, its semiperimeter is the length of the cut. If the entire hull is a segment the identity follows by adding the lengths of its parts with the overlap counted twice. Reflection preserves semiperimeter, proving the formula.
\end{proof}

\begin{proof}[Proof of \cref{thm:erfmirror}]
\proofidea{The comparison of the two copies of the plane gives a lower bound in terms of the increment of width at $V$. Only a strip has been identified isometrically. We insert one point of the common interval so that the two increments we need can each be computed in a flat region.}

\proofstep{1}{Comparison through a point of the common interval}
For $U$ the $q$-diagonal on first-page $K_1$ and second-page $V$, the required limit is $t(U)/\log q-W(K_1)$ by \cref{lem:erftwist}. In the extension of \cref{lem:erfpages} for this $U$ it is at least $W(V\mid K_1)$, where $V$ is on the second page. The extra points of $K_1$ need not lie in the reflected strip. To avoid moving them, take $D_*=(T-1,0)$ on the common interval. Compute the joint increment of $V,D_*$ in both orders and drop the nonnegative increment of $V$ after $D_*$. Then decrease the base in the subtracted term. This gives
\[
 \begin{aligned}
 W(V\mid K_1)&\ge W(D_*\mid K_1)-W(D_*\mid K_1,V)\\
             &\ge W(D_*\mid K_1)-W(D_*\mid K_0,V).
 \end{aligned}
\]

\proofstep{2}{The angular integral}
The first increment on the last line is in the original plane. The second is in the unfolded strip and $V$ appears there as $(-1,-1)$. By \cref{lem:erfflat} their difference integrates
\[
   ((T-1)s-h_{K_1}(P))_+
      -((T-1)s-\max\{h_{K_0}(P),-s-r\})_+
\]
against $\tfrac{d\theta}{2}$. For $s\le0$ both terms are zero since $O\in K_0$ and $T\ge1$. For $s>0$ and $r\ge-s$ the supports agree and $-s-r\le0$. For $-Ts\le r<-s$ both supports vanish and $0<-s-r\le(T-1)s$, leaving $-s-r$.

For $r<-Ts$ we have $-s-r>(T-1)s$, so the subtracted term vanishes. In this last arc put $u=-r/s$. Since $s=(1+u^2)^{-1/2}$ and $|d\theta|=du/(1+u^2)$ with increasing parameter, the first term integrates to precisely \eqref{eq:geomremainder}. At $u=T$ both supports vanish by the two hypotheses. For $T>1$ continuity therefore gives an interval of positive length on which the numerator is strictly positive. This proves the strict improvement. The preceding arc, upon reflecting $r$ to $-r$ and using $u=r/s$ in the reflected coordinates, gives
\[
 \frac12\int_1^T\frac{u-1}{(1+u^2)^{3/2}}\,du
       =\frac12\left(\sqrt2-\frac{T+1}{\sqrt{T^2+1}}\right).
\]

\proofstep{3}{The contribution beyond the interval of slopes}
The antiderivative before the factor $1/2$ is $-(1+u)/\sqrt{1+u^2}$. The tail of this arc integral is bounded by $\tfrac12\int_T^\infty u^{-2}\,du$ since $u-1\le u$ and $(1+u^2)^{3/2}\ge u^3$. For instance, when $h_{K_1}(1,-u)=W(u-T)$ on $u\ge T$, $W>0$, the additional term is at least
\[
    \frac{(T-1)^2}{4W\big(1+(T+(T-1)/W)^2\big)^{3/2}} .
\]
Indeed its numerator before the factor $1/2$ is the linear function $T-1-W(u-T)$ until its first zero. Use the largest denominator on that interval and the area of the resulting triangle. This is the configuration used in \S\ref{sec:edgstart}. The smaller bound suffices there. All positions and $J$ were fixed before taking $n$ to infinity. Thus any strictly smaller lower bound can be achieved with finitely many outputs.
\end{proof}

\begin{para}
Thus we record the same tuple of indices on two sets of points, in the original order on one and in permuted order on the other. For instance, take $A=\{O,V\}$, $B=\{V\}$, $S=\{(-T,0),O,(T,0)\}$, $T\ge1$. The old segment has length $\sqrt2$, and adjoining the reflected point gives a triangle of semiperimeter $\sqrt2+1$. By \cref{prop:erfexact} the additional observation increases $J$ by exactly $\log q$ per output in the limit for $D=q$, although the unpermuted block was already there. In the comparison with a curve, the reflection just proved concerns the positions of coefficient spaces in a metric extension. The permutation is an auxiliary index, and the isometry alone gives no Frobenius action on the determinant. The field identity that recovers a finite value enters separately, in the annulus argument of \cref{thm:erfprobe}.
\end{para}

\begin{para}[The quadratic form on the flat strip]
On the curve the classes $Z_i$ perpendicular to the two fibers give a positive semidefinite scalar product by taking the negative of their intersection pairing as in \S\ref{sec:two}. The distances defined by
\[
           d_{ij}^2=-(Z_i-Z_j)\cdot(Z_i-Z_j)
\]
therefore satisfy, for any real $a_i$ with $\sum_i a_i=0$,
\[
          \sum_{i,j}a_i a_j d_{ij}^2
                  =2\Big(\sum_i a_iZ_i\Big)\cdot
                       \Big(\sum_j a_j Z_j\Big)\le0.
\]
The identity follows by expanding the square and canceling its two pure terms. The Euclidean strip in \cref{lem:erfpages} also has this property. In the reflected coordinates $x_i$ the left side equals $-2\|\sum_i a_i x_i\|^2$.

The restriction to a flat region is significant for this conclusion. Consider three segments of unit length joined at a single endpoint $o$, with other endpoints $z_1,z_2,z_3$, and the path metric. This tree satisfies the $\mathrm{CAT}(0)$ inequality for distance to a point along a geodesic, but its squared distances fail the preceding inequality for coefficients of sum zero. On a unit-speed geodesic the squared distance to a fixed point is of the form $(b+|u-u_0|)^2$ for some $b\ge0$, with $u_0$ the location of the nearest point. Subtracting $u^2$ leaves an affine function plus $2b|u-u_0|$, which is convex.

Yet the matrix obtained by polarizing its squared distances at $o$ has entries
\[
   \frac{d(o,z_i)^2+d(o,z_j)^2-d(z_i,z_j)^2}{2}
          =\begin{cases}1&i=j,\\-1&i\ne j.\end{cases}
\]
It takes the value $-3$ on $(1,1,1)$. Equivalently the sum $\sum_{i,j}a_i a_j d_{ij}^2$ for the four points $(o,z_1,z_2,z_3)$ with coefficients $(-3,1,1,1)$ is $24-18=6$. This example tests the metric curvature condition alone. We make no assertion about a spectral realization of the tree. In our proof the flatness provides an exact support integral. A direct polarization of the arithmetic determinant would further require matching the entries of its matrix $K_N$ with scalar products. Flatness for positions of the auxiliary indices supplies no such identity by itself.
\end{para}

\section{An independent digit at each position}\label{sec:qzdigit}

We construct the output one digit at a time, following
\cite[\S\S13, 15 and 17--18]{ERH}. The estimate for one digit
is given in \cref{thm:edgdigit}. We prove it here for the lower
positions. At the higher positions we shall need a correction
which we construct in \cref{sec:edgwindow}. For the sum over
all positions in \cref{sec:esassembly} the weaker estimate of
\cref{lem:profiletransfer} suffices.

\begin{examplex}[Two successive residues]\label{ex:digitseven}
For $\alpha=3+\sqrt2$ put $y=a_0+\alpha a_1$, with
$0\le a_0,a_1<7$ integers. From $y\bmod\alpha$ we recover
$a_0$, and from $(y-a_0)/\alpha\bmod\alpha$ we recover $a_1$.
Indeed the integers $0,\ldots,6$ represent the distinct elements
of $\mathcal O_K/(\alpha)$. If two pairs give the same residue
modulo $\alpha^2$, first reducing and then dividing the
difference by $\alpha$ proves that both digits coincide.
On a curve the analogous operations recover the constant and
linear coefficients of a function in a local parameter.
The problem below is to preserve this freedom of choice in
the presence of the conditions at the other primes.
\end{examplex}

\subsection{The conditions at one position}
\begin{para}[The two uses of a coefficient]
The estimate of \cref{prop:esupper} concerns exact output values and includes the bound $B_{\rm in}$ for copying input residues. We now construct the functions to which we will apply that estimate. The two embeddings of $K$ will enter through the simultaneous size bound on the representatives of a residue. Each position will contribute a coefficient whose image under $h$ passes the required test at the primes over $p$. At the prime $(\alpha)$ we want the same coefficient to provide an independent digit. We shall compare it with a simpler coefficient by showing that the difference is known on a specified function in the sense of \cref{prop:erfknow}. Thus observing the difference has normalized increment zero.

Keep the two functionals of \S\ref{sec:esdata} fixed. In this section only regularity of the bands is needed. Take $q\ge1000$ sufficiently large and fixed, $m$ a power of $q$, and set
\[
 \ell=\log q,\qquad c_*=\ell/2,\qquad
 A=\lfloor\sqrt{\log m}\rfloor,\qquad N=\lfloor m^{1+2\delta_1}\rfloor .
\]
We shall carry out the construction for $m\le j<N$ with a single rule for the precision,
\[
     R=R(j)=(N-j+\log m)^{20},\qquad \tau=\tau_j=R(j)^{-1/2}.
\]
We call the positions $j<N/2$ \emph{low} and the others \emph{high}. This distinction concerns the permitted size of a coefficient. Input functions in the sense of \S\ref{sec:esdata} will be used at \emph{both} kinds of positions.

At a low position $R$ dominates $m$ and $\log R\ll\log m$. At a high position we still have $R\ge(\log m)^{20}$, but the error allowed in the logarithmic width can be much smaller. The lower threshold for $m$ can depend on $q$ and the constants in the band regularity conditions. Constants in \eqref{eq:qzdigit} and \eqref{eq:sectorread} may depend on the fixed data, including $K,q$ and the band regularity constants. The estimates are uniform in the position, the bands satisfying these bounds and the output index. The number of outputs can depend on the position and will be equalized only in \S\ref{sec:esassembly}. Write $\operatorname{polylog}u$ for a bound $C(1+\log u)^C$ with $C$ fixed.
\end{para}

\par\smallskip
\noindent\begin{minipage}{\linewidth}
\small\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.15}
\raggedright The choice of the parameters at one position is as follows. The exponent $C_0$ is fixed and sufficiently large.\par\smallskip
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.118\linewidth}%
>{\raggedright\arraybackslash}p{.284\linewidth}%
>{\raggedright\arraybackslash}p{.294\linewidth}%
>{\raggedright\arraybackslash}p{.226\linewidth}@{}}
\toprule
Symbol & Value & Role & Where used\\
\midrule
$R$ & $(N-j+\log m)^{20}$ & precision at $j$ & size estimates\\
$\tau_j$ & $R^{-1/2}$ & dilation factor & digit estimate\\
$k$ & $m$ if $j<N/2$, $q$ otherwise & final degree & local power\\
$B$ & $R^{C_0}$ & common bound for $R,k$ & subdivision\\
$\chi_{\rm cut}$ & $B^{-12}$ & tolerance for the ratio of slopes & selection of products\\
$T_0$ & $B^{120}$ & upper limit on the slope & reflection\\
$U$ & $B^{130}$ & bound on regular slopes & subdivision\\
$g$ & $B^{-200}$ & half the width of the gap & splitting\\
$w_f$ & $B^{-250}$ & bound on the interval width & regular slopes\\
$W_0$ & $B^{5000}$ & size of the holding sets & splitting\\
$\eta$ & $B^{-2}$ & quadratic coefficient & interpolation for $\psi$\\
$c$ & $B^{-60}$ & dilation factor & auxiliary observation\\
$\sigma$ & $B^{-45}$ & relative gain & comparison with a power\\
$\zeta$ & $B^{-40}$ & extra depth & graded quotient\\
\bottomrule
\end{tabular}
\end{minipage}\par\smallskip

\begin{para}[The successive kernels]
Put $G_j=\mathcal O/(\alpha^j)$ for $j\ge0$. The natural map
$\Z/q^j\Z\longrightarrow G_j$ is a ring isomorphism. In fact $q$ is split and unramified, so for a nonzero rational integer its order at $(\alpha)$ is its $q$-adic order. This proves injectivity, and both rings have $q^j$ elements by the norm formula.

Choose $\beta_0=1$ and, for every $j\ge1$, a generator $\beta_j$ of $(\alpha^j)$ satisfying
\[
                    \log|\sigma(\beta_j)|=jc_*+O(1)
\]
at each embedding $\sigma$. In the imaginary quadratic case the two absolute values coincide and their product is $q^j$. In the real case choose a unit $\epsilon$ with $|\sigma_1(\epsilon)|>1$, whose existence is proved in \S\ref{app:principal}. Multiplying $\alpha^j$ by $\epsilon^n$ adds $n\log|\sigma_1(\epsilon)|$ to the first logarithm and subtracts the same number from the second. Take $n$ nearest to $(jc_*-\log|\sigma_1(\alpha^j)|)/\log|\sigma_1(\epsilon)|$. The sum of the two logarithms is $2jc_*$, giving the assertion with a bound independent of $j$.

Fix a bounded half-open fundamental parallelogram for $\mathcal O$ in its real vector space, containing $0$. Use the integral representatives of $G_j$ in $\beta_j$ times this parallelogram. Their logarithmic widths are at most $jc_*+O(1)$. Indeed multiplication by $\beta_j$ carries a fundamental domain for $\mathcal O$ to one for $\beta_j\mathcal O$, and translating a given integral element by $\beta_j\mathcal O$ preserves integrality. The embedding bounds follow by taking the suprema on the fixed bounded parallelogram. This choice also yields $0$ as the representative of $G_0$.

For $a,b\ge0$ the sequence
\[
  0\longrightarrow G_b\xrightarrow{\ \beta_a\ }G_{a+b}
      \longrightarrow G_a\longrightarrow0
\]
is exact. Indeed $\beta_a\mathcal O=(\alpha^a)$ and $\beta_a(\alpha^b)=(\alpha^{a+b})$. In particular, once a representative modulo $\alpha^a$ has been chosen, any lift modulo $\alpha^{a+1}$ is uniquely obtained by adding $\beta_a$ times a residue in $G_1$. We call this last residue the \emph{digit at position $a$} relative to the chosen lift and generator. There is no requirement that the successive generators be powers of the same element.
\end{para}

\begin{para}[The infinitesimal neighborhood of a rational point]
Here is the corresponding calculation on a smooth projective geometrically connected curve $C$ over $\F_q$ at a rational point $P_0$. Write $t$ for a uniformizer and $\mathfrak m$ for the maximal ideal of the local ring. In $\mathcal O_{C,P_0}/\mathfrak m^j$ successive subtraction of a constant residue and division by $t$ give a unique expression $\sum_{\nu<j}a_\nu t^\nu$ with $a_\nu\in\F_q$. Multiplication by $t^a$ identifies the kernel of the projection from order $a+b$ to order $a$ with the ring of jets of order $b$, as a module. The same assertion about modules holds for $G_{a+b}\to G_a$ by multiplication by $\beta_a$.

Each step has $q$ points in a nonempty fiber. For $j>1$ the additive group on the curve is killed by $q$ whereas $G_j$ has exponent $q^j$. This is why a coefficient in the curve calculation turns into a coefficient \emph{and a carry} below.

One can also ask when the jets come from global sections. For a divisor $D'$ away from $P_0$, put $\mathcal L(D')=H^0(C,\mathcal O_C(D'))$. The kernel of evaluation on the order-$j$ neighborhood is $\mathcal L(D'-jP_0)$. If $K_C$ is a canonical divisor, Riemann--Roch applied twice gives the rank
\cite[Tags 0BS6 and 0E3B]{Stacks}
\[
 j-\dim\mathcal L(K_C-D'+jP_0)+\dim\mathcal L(K_C-D').
\]
For $\deg D'>2g(C)-2+j$ the two last spaces vanish, so every jet lifts. This geometric comparison serves only to interpret the lifting problem.

In the proof over $\operatorname{Spec}\mathcal O$ a residue has an integral lift by definition. The additional question concerns its size at both embeddings. The preceding choice of parallelogram gives a simultaneous bound for all residues. Conversely, a box of logarithmic width $H_1$ has at most $O_K(e^{2H_1})$ lattice points, by the fixed integral basis. If the box supplies every residue then $q^j\ll_K e^{2H_1}$. Hence $jc_*+O_K(1)$ is the optimal logarithmic bound for these lifts. The rank computation on $C$ and the box estimate play the same role here.
\end{para}

\begin{para}[The directions of the observation]
We choose the finite observation that will be used for all the digits. Write $D=(1,0)$ as in \S\ref{sec:esdata}. For $P=(s,r)$ let
\[
 a=m^{10}(2,-1),\qquad b'=m^{10}(-3,1),\qquad
 K_y=\operatorname{conv}\{O,a,b'\}.
\]
Take the three segments joining $O$ to $D,2D-a,2D-b'$, respectively. By \cref{prop:erfreads}, observing a value as the sum of three shares on these segments gives the following function $F_0$ and angular integral $I_0$
\[
 F_0(P)=\min\{s_+,(2s-a\cdot P)_+,(2s-b'\cdot P)_+\},
 \qquad I_0=\int F_0\,\tfrac{d\theta}{2} .
\]
In $s>0$ let $\Omega$ and $\Omega^+$ be the sectors with slopes in $[2,3]$ and $[1.9,3.1]$ respectively. Writing $t=r/s$ gives
\[
 h_{K_y}/s=m^{10}\max(0,2-t,t-3),\qquad
 F_0/s=\min\{1,(2-h_{K_y}/s)_+\}.
\]
Consequently $F_0=s$ on $\Omega$, it vanishes off $\Omega^+$ for large $m$, and if $s=1$ and $h_{K_y}\le3/4$ then $F_0=1$ and $P\in\Omega^+$.

The closed slope interval $[2,3]$ has a simple geometric description. A direction $(s,r)$ with $s>0$ is an outer normal at the vertex $O$ of $K_y$ precisely when $a\cdot P\le0$ and $b'\cdot P\le0$, or $2s\le r\le3s$. Thus $\Omega$ is the part of the normal cone at $O$ in the right half-plane. It is exactly there that a displacement from $O$ toward $D$ increases the support to first order. The two additional intervals of possible support of $F_0$ have length $2/m^{10}$ each. On the right semicircle $s=(1+t^2)^{-1/2}$ and $d\theta=dt/(1+t^2)$. Thus
\[
 \Delta=\int_\Omega s\,\tfrac{d\theta}{2}
 =\frac12\left(\frac3{\sqrt{10}}-\frac2{\sqrt5}\right)>0,
 \qquad 0\le I_0-\Delta\le 2m^{-10}.
\]

\begin{center}
\begin{tikzpicture}[x=.92cm,y=.92cm,font=\small,>=stealth]
\begin{scope}
 \draw[->,thin] (-3.42,0)--(2.55,0);
 \draw[->,thin] (0,-1.38)--(0,1.56);
 \filldraw[fill=black!12,draw=black,thick] (0,0)--(2,-1)--(-3,1)--cycle;
 \fill (0,0) circle(1.4pt) node[above right] {$O$}
       (2,-1) circle(1.4pt) node[below] {$(2,-1)$}
       (-3,1) circle(1.4pt) node[above] {$(-3,1)$};
 \node at (-.36,-1.88) {Output positions divided by $m^{10}$};
\end{scope}
\begin{scope}[shift={(4.6,-1.16)}]
 \fill[black!14] (0,0)--(1.25,2.5)--(.83333,2.5)--cycle;
 \draw[->] (-.32,0)--(2.58,0) node[right] {$s$};
 \draw[->] (0,-.22)--(0,2.87) node[left] {$r$};
 \draw (0,0)--(.83333,2.5) node[above left] {$r=3s$};
 \draw (0,0)--(1.25,2.5) node[above right] {$r=2s$};
 \draw[thin] (1.76,0) arc (0:90:1.76);
 \draw[line width=1.6pt] (63.43495:1.76) arc (63.43495:71.56505:1.76);
 \draw[<-] (67.5:1.85)--(1.72,1.91) node[right] {$\Omega$};
 \node at (1,-.72) {Directions with $s>0$};
\end{scope}
\end{tikzpicture}
\end{center}
\shortcap{The two sides through $O$ determine the two extreme
normal directions. On the indicated arc of the unit circle both
scalar products with the nonzero vertices are nonpositive.
Moving a new point from $O$ to $vD$ therefore increases the
support function by $vs$ on this arc.}

\end{para}

\begin{para}[The observations at position $j$]
Write $\mathscr D_j$ for the coefficient array of one construction on $l$ output indices and $\mathscr D_j^*$ for its reduction at $(\alpha)$ with the input residues appended. Let $B_j$ be the bound $B_{\rm in}$ of \S\ref{sec:esdata} summed over the input residues at this position. The outputs $z_j$ and $o_j$ are functions of the full assignment with values in $\mathcal O^l$. Denote by $R_j(t)$ the joint increment in $J$ for reading the coordinates of $o_j\bmod\alpha$ on $tF_0$ over $\mathscr D_j^*$, after subtracting the baselines of \cref{prop:erfreads}. This increment is for the whole vector, before division by $l$.

The vector $z_j$ must pass the tests at the other primes. We use $o_j$ to estimate the contribution of the digit at $(\alpha)$. To compare them, we shall show that $z_j-\beta_j o_j$ is known on $F_0$ modulo $\alpha^N$. The two vectors can then be interchanged, with the indicated factor $\beta_j$, in the calculation of normalized increments in \S\ref{sec:esassembly}.
\end{para}

\begin{thm}[Independent digits in the normalized determinant]\label{thm:edgdigit}
Fix the functionals $H,J$ of\/ \S\ref{sec:esdata}, a sufficiently large split prime $q\ge1000$ and a prime $(\alpha)$ over $q$. Let $\delta_1$ be as in \cref{lem:esbands}. Assume the regularity conditions on the bands in that lemma. For all sufficiently large powers $m$ of\/ $q$ and each $m\le j<N=\lfloor m^{1+2\delta_1}\rfloor$ there exist $l\ge1$, a tensor $\mathscr D_j$ and two $\mathcal O^l$-valued functions $z_j,o_j$ on its assignments satisfying
\begin{equation}\label{eq:qzdigit}
\begin{aligned}
 &h(z_j)\ \text{passes level }m\text{ at }s=1\text{ in }\Omega^+
                        \text{ in every test},\\
 &J(\mathscr D_j^*)\ge H(\mathscr D_j)+B_j-lb_j,\\
 &z_j-\beta_j o_j\bmod\alpha^N\ \text{is known on }F_0
                         \text{ also in extensions},\\
 &R_j(\tau_j)\ge l(\tau_j I_0\ell-\varepsilon_j),
\end{aligned}
\end{equation}
where $0\le b_j,\varepsilon_j\ll_q R(j)^{-1}$ uniformly in $j$.

The third assertion means a finite derivation by \cref{prop:erfknow}, valid in every extension preserving the indicated copies and identities. The data for the input functions meet the size conditions of\/ \S\ref{sec:esdata} and their contribution to the left side of\/ \eqref{eq:escost} is at most $lm^{1+10\delta_1}$. Each coordinate of\/ $z_j$ has logarithmic width at most
\[
 jc_*+
 \begin{cases}
       m\operatorname{polylog}m,&j<N/2,\\
       \operatorname{polylog}R(j),&j\ge N/2 .
 \end{cases}
\]
\end{thm}
\begin{lem}[The sector estimate suffices]\label{lem:profiletransfer}
All the conclusions needed from \cref{thm:edgdigit} hold with the
last line of\/ \eqref{eq:qzdigit} and its bound on $\varepsilon_j$ replaced by
\begin{equation}\label{eq:sectorread}
 R_j(\tau_j)\ \ge\ l\left(\tau_j I_0\ell-\varepsilon_j\right),
 \qquad 0\le\varepsilon_j\le C_q R(j)^{-1}
                           +\tau_j\ell(I_0-\Delta).
\end{equation}
\end{lem}
\begin{proof}
Take the very same tensors as in \cref{thm:edgdigit}, proved at
the end of \S\ref{sec:edgwindow}.

Since $F_0=s$ on $\Omega$
and $F_0\ge0$ elsewhere,
\[
             I_0-\Delta=\int_{\mathbb S^1\setminus\Omega}
                                     F_0\,\tfrac{d\theta}{2}\ge0.
\]
Thus the error bound in \eqref{eq:qzdigit} implies
\eqref{eq:sectorread} without changing the tensors or the dilation factors in the observations. Only the numerical lower bound for the joint residue
increment has been weakened. The third line of \eqref{eq:qzdigit}
still requires knowledge on all of $F_0$ in every extension
preserving the specified copies and identities term by term.
\end{proof}
The sector estimate explains the comparison with
\cite[Definition~13.1 and Theorem~13.2]{ERH}.

We will keep
its larger error in the summation to show how much precision
is needed. The distinction matters already for $m\le j<N/2$.
There $R(j)^{1/2}\asymp m^{10+20\delta_1}$ and, by \eqref{higap2},
$I_0-\Delta\asymp m^{-10}$. Thus at fixed $q$
\[
 \frac{\tau_j\ell(I_0-\Delta)}{R(j)^{-1}}
       =\ell R(j)^{1/2}(I_0-\Delta)\asymp_q m^{20\delta_1}.
\]
This compares the two error bounds. It gives no lower bound
on the actual deficit. The construction below proves the stronger
estimate for the whole function directly.

\subsection{Integral decompositions for an independent digit}\label{sec:edgstart}

The integral decomposition, angular division and initial data below
correspond to \cite[Lemma~15.1, Corollary~15.2 and Definition~15.3]{ERH}.
For the induction and residue estimate compare
\cite[Theorem~17.1, Definition~17.2, Lemmas~18.1--18.2 and
Proposition~18.3]{ERH}. To compare the strengths of the assertions, take all coordinate
forms, $f_a=\tau F$ and $\lambda=\tau$ in the notation of
\cite[Proposition~18.3]{ERH}. The function is supported in the upper
cone there and $0\le F\le s$ on that cone. Thus
$\min(f_a,\lambda s)=\tau F$ there. The lower bound in that
proposition uses the full integral. For the passage from the initial observation to the final one we
compare the two orders of adjoining the observations at the end
of \S\ref{sec:edgwindow}. The increments from independent auxiliary indices, defined in \S\ref{sec:edgwindow}, cancel
and the total error from the splits is $O(l/R)$ for $l$ output indices.

\begin{para}
The proof of \cref{thm:edgdigit} occupies the rest of this section and the next. We shall need three distinct operations. We decompose the functions indexing the basis vectors into sums over the integers. At a prime of the multiplicity test we first apply its automorphism $h$ to the values and then reduce. At the digit place we work with the original values modulo a power of $\alpha$. We must be able to make both reductions of the \emph{same} assignment. Every new independent choice therefore becomes part of the full coefficient index at $O$ in the enlarged determinant. Appending a local observation never erases this index.

Fix $m\le j<N$, where $m$ is a power of the fixed split prime $q\ge1000$ and $N=\lfloor m^{1+2\delta_1}\rfloor$. We write $l$ for the number of outputs, $\ell=\log q$ and $c_*=\ell/2$. Write $F=F_0$, $z=z_j$, $o=o_j$ and $d=\lambda_0$ for the common test parameter. We use only that $F$ is a homogeneous associated function as in \cref{prop:erfreads}, $0\le F\le s_+$, $F=s$ in $\Omega$ and $F=0$ outside $\Omega^+$. Denote the regular band and its inner band by $\mathcal L,\mathcal L^\circ$, so $d\in\mathcal L^\circ$. We distinguish the support function $h_U$ of a holding set $U$ from the automorphism $h$. When the holding set of an input $x$ is specified we also abbreviate its support function to $h_x$. All estimates will be uniform in the digit position for $q$ sufficiently large and fixed.

For brevity we sometimes speak of the support of a summand. This always means the support function of the polytope on which that summand is held. In particular when taking a residue or an indicator of an exact index, we may append it in a second block by the local linear map $e_x\mapsto e_x\otimes e_{\varphi(x)}$. A map on the enlarged basis which forgets this block reverses the operation on its image. This applies separately to every deterministic computation below. We include the origin in holding sets. By the copy bound of \cref{lem:erfreveal}, we may insert copies at any finite set of points of the polytope without increasing the value. For a function of several inputs we may therefore use the intersection of their holding sets. We include in the original tensor all copies used this way, in particular the copies of the permutation at the points where it is applied. We retain the old indices. The holding premise of \S\ref{sec:esdata} then applies to actual indices at these points. Each insertion preserves both values by \cref{lem:erfreveal}, including in the presence of the preliminary observations below.

We shall also use the following elementary observation to change the order of two constructions. If each of a list of operations increases both $H$ and $J$ by amounts in $[a_i,a_i+e_i]$, the error in their difference is at most $\sum_i e_i$. If these intervals hold with and without a preliminary observation, the same bound applies to the change in the increment of that observation on moving it across the list. Indeed the final observations in the two orders agree, and the baseline subtracted for the observation is the same. More explicitly, if $a_i'$ and $a_i''$ are the actual increments of operation $i$ without and with the preliminary observation, the increment of the observation at the end minus its increment at the beginning is $\sum_i(a_i''-a_i')$. In using this identity we always choose the new indices independently of the preliminary shares. The two orders therefore use the same assignment set after permuting its coordinates.

\end{para}

\begin{lem}[An integral decomposition]\label{lem:edgsplit}
Write $U\vee V=\operatorname{conv}(U\cup V)$. The sets $U,A_1,A_2$ below are holding polytopes containing $O$. Let an integer or algebraic integer $x$ of nonnegative logarithmic width bound $H_1$ be held on $U$. Given $A_1,A_2$ and $G\ge1$ we can write $x=x_1+x_2$ exactly, holding $x_i$ on $U\vee A_i$ with logarithmic widths at most $H_1+G+O(1)$. Both increments, for $H$ and for $J$, lie in one interval independent of the preceding observations, of length at most
\[
 C(H_1+G)\int(\min(h_{A_1},h_{A_2})-h_U)_+\,\tfrac{d\theta}{2}
       +Ce^{-G}\operatorname{rad}(A_2).
\]
Here $\operatorname{rad}$ is the maximum distance from $O$.
\end{lem}

\begin{proof}
We refer to this construction as an \emph{integral split}. Unlike a symbolic split in \S\ref{sec:erfprobe}, it enlarges the finite set of assignments. In this proof $a$ denotes the rank of the fixed lattice, one or two, and we use coordinates in a fixed integral basis. Let $x_1$ be a new independent index in the box $\{0,\ldots,L-1\}^a$, $L=\lceil e^{H_1+G}\rceil$. Take $x_2=x-x_1$. The old coordinates are $O(e^{H_1})$, giving the width bound. Write $H_L=a\log L$. Reducing the two new summands coordinatewise modulo $L$, we obtain exactly the two shares of $x\bmod L$ with one free share.

Indeed over every old assignment the first share ranges bijectively over the residue box. By \cref{prop:erfreads} the observation has baseline $H_LW(U\vee A_1\vee A_2)$ and nonnegative normalized increment. The residues are obtained by a local map on each index. At the center we keep the complete old assignment and replace the new independent index by its residue in the box. The map on that independent index is bijective, so no multiplicities appear. This gives the same lower bound for both functionals on the original integral split. Indeed the reductions modulo $L$ act on basis indices and do not use the characteristic of the coefficient field.

For an upper bound the independent first share increases the value by $H_LW(U\vee A_1)$. We already know the second on $U$. Its values lie in a box with side lengths at most $L+O(e^{H_1})$. By the copy inequality extending its holding set increases the value by at most
\[
 (H_L+O(e^{-G}))(W(U\vee A_2)-W(U)).
\]
The width difference here is at most $\pi\operatorname{rad}(A_2)$, since $h_U\ge0$, the increase on the unit circle is at most $\operatorname{rad}(A_2)$ and $\tfrac12\int_0^{2\pi}d\theta=\pi$. On subtracting the lower bound, the coefficient of $H_L$ is the asserted integral, by the identity
$\max(u,a_1)+\max(u,a_2)-u-\max(u,a_1,a_2)=(\min(a_1,a_2)-u)_+$.
The lower and upper bounds used the same observations before the split. In particular the interval does not depend on how those observations had been obtained.
\end{proof}

\begin{para}[Division by direction]
We iterate the integral split along a subdivision of the circle. A \emph{sector} here means the cone of rays through an arc of the subdivision, and its open sector omits both bounding rays and $O$. We use \emph{fan} for the resulting family of cones. Given $b_f\ge2$ sectors partitioning the circle, with an antipodal pair of boundary points, $D_0\ge1$ and $0<\epsilon\le1$, set $Q=(2+H_1)b_fD_0/\epsilon$.

We obtain one summand per sector, with the sum of the interval lengths in \cref{lem:edgsplit} at most $\epsilon$, by first cutting at the antipodal pair and thereafter bisecting the number of sectors in each arc. At a cut of unit normal $n$ and unit tangent $t$, adjoin the points $-Ln\pm2D_0t$ on the side intended for $n\cdot P>0$, and $Ln\pm2D_0t$ on the other. Include $O$ in each added triangle.

For $L\ge2D_0$ each triangle supplies support at least $D_0\|P\|$ on the opposite closed half-plane. The lesser support on the circle is
\[
             (2D_0|t\cdot P|-L|n\cdot P|)_+.
\]
It vanishes except on arcs of total length $O(D_0/L)$ and is bounded by $2D_0$. Its integral is $O(D_0^2/L)$, even for sectors of arbitrarily small angle. Put $L=Q^a$, $G=2a\log Q$ with $a$ a sufficiently large fixed exponent. A path has length $O(\log(b_f+1))$, so the increase of logarithmic width is $O(a\log(b_f+1)\log Q)$.

By \cref{lem:edgsplit} the sum of the errors is at most
\[
 C b_f Q^{-a}\big((H_1+Ca\log(b_f+1)\log Q)D_0^2+1\big)\le\epsilon.
\]
The summand at each leaf of the successive binary divisions inherits the original holding set and $O(\log(b_f+1))$ new points of norm $O(Q^a)$. Its support is at least $D_0\|P\|$ off its \emph{open} sector, including the bounding rays, since at least one of the defining strict inequalities then fails. Common width bounds permit the same points for every output.
\end{para}

\begin{para}[What angular division accomplishes]
For a valuation at a point $P_0$ of a curve there is a filtration by the spaces $\mathcal L(D'-iP_0)$, and the next quotient records a leading coefficient. In the present calculation we require many directions at once. For a given direction $P$ the support function takes the largest pairing among the available holding points. Its increase under adjoining new points is therefore computed separately on each normal cone. What matters in \cref{lem:edgsplit} is the region where \emph{both} additions increase the support. The triangles place this region on a thin neighborhood of the cutting line.

In the later subtraction a summand will have to be recovered from the original input only on its own open sector. The construction gives exact identities in $\mathcal O$ even though these different recoveries are used in different directions.
\end{para}

\begin{para}[Parameters and input]
Put $k=m$ for a low position and $k=q$ for a high one. Both are powers of $q$. In this proof $B=R^{C_0}$, with $C_0$ sufficiently large and fixed. We have $k\le R\le B$, and for low positions we require
$\max\mathcal L\le B$, $\operatorname{dist}(\mathcal L^\circ,\R\setminus\mathcal L)\ge B^{-1}$, possible by regularity. Choose the following parameters, writing $\chi_{\rm cut}$ for the tolerance and reserving $c$ locally for the dilation factor for the auxiliary observation,
\[
\begin{aligned}
 \chi_{\rm cut}&=B^{-12},& T_0&=B^{120},& U&=B^{130},\\
 g&=B^{-200},& w_f&=B^{-250},& W_0&=B^{5000},\\
 \eta&=B^{-2},& c&=B^{-60},& \sigma&=B^{-45},\qquad \zeta=B^{-40}.
\end{aligned}
\]
For low positions $R\gg m^{20}$, so any fixed polynomial loss in the band regularity can be absorbed by the choice of $C_0$.

For high positions the estimates in this first construction use $k=q$ and require only that $B$ exceed a fixed threshold depending on $q$. In particular the number of powers used here at a high position is independent of $m$.

The holding sets are
\[
\begin{aligned}
 K_{\rm com}&=\operatorname{conv}\{O,W_0(-1,0),W_0(-T_0,-1)\},\\
 K_0&=\operatorname{conv}\{O,W_0(-1,0),W_0(1,1)\},\qquad
 K_{\rm in}=K_0\vee K_{\rm com},\\
 S&=[-B^{6000},B^{6000}]\times[-B^{6000},0].
\end{aligned}
\]
For $s>0$ we have $h_{K_{\rm in}}(s,r)=W_0\max(0,s+r,-T_0s-r)$, with zero interval $[-T_0,-1]$ in slope. On $K_{\rm in}$ put a vector $Y$ of $l$ independent digits in $\{0,\ldots,q-1\}$, and on $S$ an independent index $\pi$ ranging over all permutations of $l$ letters. All sums and products of vectors below are coordinatewise, while $\pi$ permutes their coordinates as in \S\ref{sec:erfmirror}.

At low positions add another independent vector $A_0$ like $Y$ on the same set and use input $A_0+\lambda Y$ over $\Z[\lambda]$. Assign degree one to the input, adding degrees under multiplication and otherwise keeping the degree unchanged, summing only in equal degrees. Split all coefficients through the assigned degree separately, including coefficients equal to zero. Use the rank one lattice $\Z$ for these coefficients, with new independent indices for every scalar split and the same geometry for each output index. Thus the leading coefficients remain rational integers.

At a multiplication with input degrees $i_1,i_2$, the coefficient in degree $i_1+i_2$ is the product of the coefficients in degrees $i_1,i_2$. In a split it is the sum of the two corresponding outgoing coefficients, regardless of the vanishing of either. Thus at the assigned degree the input $Y$ alone follows the computation below. At high positions use this latter computation alone. Every input in this part of the construction has copies on $K_{\rm com}$.

For example the permutation index $\pi$ has copies there, since all points of $K_{\rm com}$ lie in the lower half-plane and have both coordinates bounded by $B^{5120}$. At each such point the permuted entries can be formed by the matrix of indicators $\one_{\pi(a')=b''}$ acting on the locally available vector. The inverse permutation uses its transpose.
\end{para}

\begin{para}[Selection of the coefficients]
The next two divisions of a sum are specific to the digit construction. First cut at both vertical directions, then divide $[-U,U]$ in the slope coordinate $r/s$ on $s>0$ into $\lceil2U/w_f\rceil$ equal closed intervals. We call these the \emph{regular slope intervals}. They determine the regular sectors of the fan. The remaining three arcs comprise the two parts of the right semicircle with slopes beyond this range and the left semicircle. Use $D_0=W_0$ for this division. A second division, called the \emph{gap split}, is the integral split of \cref{lem:edgsplit} using the two segments from $O$ to $B^{210}(3g,-1)$ and $B^{210}(3g,1)$.

Call the corresponding summands the \emph{upper} and \emph{lower} parts, respectively. These names refer to the slope ranges where the added support can be small. At $s>0$ the first has support at least $B^{10}s$ for $r/s\le2g$, the second for $r/s\ge-2g$.

On the leading coefficients write $b=\pi Y=u+a_0$ by this last split, with $u$ the upper part and $a_0$ the lower part, and put $v_1=u$. At degree $2\le i\le k$ take the two pairs
\[
             (Y,\pi^{-1}v_{i-1}),\qquad (a_0,v_{i-1}).
\]
Applying $\pi$ to the first product and subtracting the second would give $(\pi Y-a_0)v_{i-1}=uv_{i-1}$. We shall keep only certain summands in those products. Divide each factor by the fan.

In each of the two products take all pairs consisting of a summand $x$ of the first factor with regular slope interval $I_x\subset[-U,-g]$ and a summand $y$ of the second with regular slope interval $I_y\subset[g,U]$. Divide each product $xy$ by the same fan. Keep a summand $w$ of $xy$ precisely when its sector has a regular slope interval $I_w$ for which
\[
 \left|\frac{a_y-a_w}{a_y-a_x}-\frac1i\right|\le\chi_{\rm cut}
              \quad\text{for some }a_\nu\in I_\nu\quad(\nu=x,y,w).
\]
The fraction on the left is the coefficient of $a_x$ in the expression of $a_w$ as an affine combination of $a_x$ and $a_y$.

We select it near $1/i$ because the degrees of the two factors are $1$ and $i-1$. Set $R_i=\pi\sum_{\rm first}w-\sum_{\rm second}w$, summing over the selected summands from the two products respectively, with empty sums zero. For $i<k$ let $v_i$ be the upper part of $R_i$, and set $o=v_k=R_k$. \phantomsection\label{guide:seed}This is the initial output at degree $k$, the \emph{seed} in the notation $R_j^{\rm seed}$ below. At a high position we shall still need an additive correction to the scaled value $\beta_j o$.

Use $K_{\rm com}$ as the original holding set in each gap split and each division of a product. To be precise, the factors of each of the two displayed pairs are divided once per stage, and the same summands of the factors are used in all multiplications at that stage. At $K_{\rm com}$ the products and the signed sums are computed from the copies there. Every independent summand introduced by a split also receives copies at the old holding points, as required in \cref{lem:edgsplit}.

For the division of $Y$ we use $K_{\rm in}$, and for the other factors we use $K_{\rm com}$ extended by their respective gap segments. The lower part $a_0$ is still held at the endpoint of the second segment. On the branch with $\pi^{-1}v_{i-1}$ only the endpoint of the first segment is needed. Indeed $S$ contains $K_{\rm com}$ and the endpoint $(3B^{10},-B^{210})$, so that the inverse permutation preserves these copies. The forward permutation needs only $K_{\rm com}$.
\end{para}

\begin{lem}[Size, initial comparison and reflection]\label{lem:edgmirror}
For a low digit write the result as $\sum_{e=0}^k C_e\lambda^e$ with $C_k=o$ and set
\[
  z=(\beta_j/\alpha^k)\sum_{e=0}^k C_e\alpha^e .
\]
This is integral since $j\ge m=k$. Append the values $A_0+\alpha Y$ explicitly on $K_{\rm in}$ by local computation. Take these as the input functions with band $\mathcal L/k$, lower bound $m^{-\delta_1}/k$ and residue point $10kD$. At a high position we introduce the input functions later.

In both cases one can choose $l$ so that
\[
\begin{aligned}
 J(\mathscr D_j^*)-H(\mathscr D_j)&=B_j+O(l B^{-120}),\\
 J(\mathscr D_j^*\text{ with }b\text{ at }(-1,1))-J(\mathscr D_j^*)
 &\ge l\left(\ell\int_{\Gamma_+}(r-s)\,\tfrac{d\theta}{2}-O_q(B^{-120})\right),
 \qquad \Gamma_+=\{s>0,\ r>s\}.
\end{aligned}
\]
Until the additional splits of\/ \S\ref{sec:edgwindow}, we use $\mathscr D_j,\mathscr D_j^*,B_j$ for the tensors and the bound for copying input residues at this stage. Thus in the high case the tensors in these formulas are the initial ones. The construction at a low position meets the size bounds and \eqref{eq:escost}, and that at a high position has the geometric properties of the summands described below.
\end{lem}

\begin{proof}
The fan has $b_f=O(B^{380})$ sectors. Each stage requires four divisions of factors and at most $2b_f^2$ divisions of products. Including coefficients gives $O(k^2b_f^2)=O(B^{762})$ divisions of scalars per output. Choose $\epsilon=B^{-900}$ in each. Temporarily bound all entering logarithmic widths by $B^4$. In each application of \cref{lem:edgsplit} use the bound for the value entering this split, common to the corresponding output indices. The ceiling $B^4$ serves to estimate the errors and the size of $\log Q$. Then $Q=O(B^{6284})$ and a fan adds $O(\log^2 B)$ to logarithmic width. Take $G=500\log B$ in a gap split. The two supports overlap positively only for $s>0$, $|r|<3gs$ and the lesser is at most $3B^{10}$ on the unit circle. The error is $O(B^{14}g+B^{-500}B^{210})=O(B^{-186})$ per split, with $O(k^2)$ splits per output. Together the errors are $O(B^{-120})$ per output.

Each coefficient of the product with a degree one factor is a sum of at most two terms. Each stage sums at most $2b_f^3$ terms and has bounded depth along any path. Since the degree one widths are $O(\log^2 B)$, induction bounds the logarithmic widths at degree $i$ by $O(i\log^2 B)$, verifying the temporary bound. The radii and numbers of vertices are polynomial in $B$. Here and below a step of the input calculation counts a whole division by the fan as one operation. The internal binary tree of that division specifies the holding points and the interval bounding the increment.

The identities used later are the equalities between the original value and the sum over all the leaves. At a low position $z$ has logarithmic width at most $jc_*+O(k\log^2 B+k+\log(k+1))$ by balance and fixed $\alpha$. These input functions have bounded logarithmic width and scaling the fundamental domain preserves its logarithmic measure. In particular the band endpoints, interval counts, reciprocal lower bound $km^{\delta_1}$, and the residue distances and their reciprocals meet the size conditions in \S\ref{sec:esdata}. Their contribution to the left side of \eqref{eq:escost} is $O(lm^{1+\delta_1})$ since the angular integral for each is bounded by $\int s_+\,\tfrac{d\theta}{2}$.

Before the splits, $H$ and $J$ agree on the independent diagonals. The input residues identify $A_0$ exactly since the digits are distinct modulo $\alpha$, so their copies can be inserted before any split. The residue determines the chosen digit and conversely, so this copies an independent index of size $q$ to a new point. The diagonal width formula gives the total increase over the output indices as $l\ell\int(10ks-h_{K_{\rm in}})_+\,\tfrac{d\theta}{2}=B_j$. For a high position the bound at this stage is zero. Applying the common intervals for all subsequent increments proves the first estimate.

For the second, move the copy of $b$ to the beginning with an error of $O(lB^{-120})$. The $A_0$ factor, if present, cancels. Apply \cref{thm:erfmirror} with $K_0\subset K_{\rm in}$, $S$ and cutoff $T_0$, taking nested finite generating sets containing $O$. On $s>0$ the support of $K_0$ is $W_0(s+r)_+$ and the extra point has nonpositive pairing for $r\ge-T_0s$. The top edge of $S$ extends past the horizontal extremes of $K_0$ and past $\pm T_0 D$. These are the required holding conditions. The reflection estimate gives the displayed integral with error $O_q(1/T_0)$ in the limit per output, since the omitted tail contributes at most $\ell/(2T_0)$.

Take $l$ large enough at this fixed instance to lose at most a further $B^{-120}$ per output. Keep this finite $l$ fixed throughout the asymptotic value limits in \cref{prop:edginc}. No rate uniform in the geometry is needed.
\end{proof}

\begin{para}[Structure at the last product]
If one triple of slopes satisfies the selection inequality, every triple in the same closed intervals satisfies it with $2\chi_{\rm cut}$. Indeed the ratio for the first triple is in $[0,1]$, so subtracting the two fractions bounds their difference by $4w_f/\operatorname{dist}(I_x,I_y)=O(B^{-50})$. In the high case $i=k=q$. Set $M_0=B^{210}\ge1000q$. For all triples
\[
 a_x<a_w<a_y,\qquad
 \frac1{2q}\le\frac{a_y-a_w}{a_y-a_x}\le\frac2q .
\]
The endpoint magnitudes and inverse separation are bounded by $M_0$, and the lengths by $\operatorname{dist}(I_x,I_y)/q^2$. Off their open sectors the factors have support at least $M_0^{10}\|P\|$.

For $1/2\le s\le2$ the output has support at least $100$ off its open sector. In its closed sector the other outputs in the same product fan all have support at least $100$ and sum to $xy-w$. This includes the common boundaries. The final signed sum uses at most $2b_f^3$ terms of logarithmic width $O_q(\log^2 R)$ and the permutation is held at $\pm1000D$. There are only two divisions of first factors at this stage. Thus for one coordinate before the final permutation, counting each $x$ once gives
\[
        \sum_x\int_{\operatorname{sector}(I_x)}s\,\tfrac{d\theta}{2}
                 \le 2\int s_+\,\tfrac{d\theta}{2} .
\]
This use of each first summand only once is needed for the bound in \eqref{eq:escost} at high positions.
\end{para}

\subsection{The three reductions and the local power}\label{sec:edgdepth}

\begin{lem}[The common induction]\label{lem:edgpropagate}
Represent the preceding calculation by a directed graph. A sum, a permutation, a split of a factor, a gap split, or the multiplication of a selected pair including the division of its product counts as one step. The \emph{main nodes} are the input and the results of these steps, including every summand in a division of a factor. In a division of a product only the selected summands are main nodes.

For an interval $I\subset[B^{-2},q]$, a node of degree $i$ and height $d'$ uses the band $s/i\in I$ with $d'B^{-8}$ removed at each end in the coordinate $s/i$. In other words, for $I=[a_1,a_2]$ we require $a_1+d'B^{-8}\le s/i\le a_2-d'B^{-8}$. The height of a node is the length of a longest path to it from the input, which has height zero. Each of the following assertions propagates from the input to all main nodes on their respective bands.
\begin{enumerate}
\item At a low position, the polynomial evaluated at $\alpha$, mapped by $h$ and reduced at the test prime, passes level $i$.
\item At a low position each coefficient of order $<i$ modulo $\alpha^N$ is known on a function at least one on the band in $\mathscr D_j^*$.
\item At either a low or a high position, fix a convex
$2$-Lipschitz function $\psi:I\to[0,q]$ and a list of auxiliary
observations. For each coordinate of the leading coefficient
modulo $q$ there is, after these observations, a continuous
piecewise affine depth bound which is at least $ci\psi(s/i)$
throughout the band of the node.
\end{enumerate}
Each assertion is understood separately and assumes the
corresponding assertion for the input. In the third assertion,
for example, we start with a depth bound for each input coordinate
which is at least $c\psi(s)$ for $s\in I$. We use the same list
of observations throughout the induction. The bound derived by
the rules of \S\ref{sec:erfprobe} may depend on the node and the
coordinate, but a single derivation must give the inequality at
every point $P=(s,r)$ of the indicated band. Only the derived
bound is required to be piecewise affine. The function $\psi$
serves to estimate it from below. Likewise in the second assertion
one derived function for each coefficient must suffice on the
whole band.

The degree zero matrices of the permutation and its inverse are
treated by the support functions of their holding sets throughout.
\end{lem}

\begin{proof}
\proofidea{The same subdivision of each product has to work at both kinds of primes. We follow a summand only in those directions where its holding set does not already supply the bound. For a selected product of degree $i$, the fraction of the horizontal coordinate belonging to the first factor differs from $1/i$ by at most $3\chi_{\rm cut}$ under the support bounds below.}

\proofstep{1}{The horizontal coordinates of the two factors}
We use the rule for levels of \S\ref{sec:esdata} and the two observation rules of \cref{prop:erfknow,thm:erfprobe}. The second assertion uses homogeneous functions for finite additive observations of residues in $G_N$. The third uses generally nonhomogeneous depth bounds from auxiliary observations for elements of $\F_q$.

A point at which the support function of a holding set exceeds $3/4$ is excluded from the last spectrum by the first premise of the multiplicity test. For $s\ge B^{-2}$ at most one output of a split can have support below $B^4$, by the bound $B^{10}s$ for the gap and the bound $W_0\|P\|$ outside open fan sectors. Suppose $P$ is in the closed sector of a selected summand $w$ of $xy$ at such $s$, $P=P_x+P_y$, and $h_x(P_x),h_y(P_y)\le B^4$. Each summand lies in its sector or has norm $\le B^4/W_0$. Use the actual slope in the first case and any slope of the corresponding interval in the second.

Thus
\[
 r=s(P_x)a_x+s(P_y)a_y+O((1+U)B^4/W_0),\qquad
 \left|\frac{s(P_x)}s-\frac1i\right|\le3\chi_{\rm cut}.
\]
Indeed, subtract the first identity from $sa_y$ and divide by $s(a_y-a_x)$, using $a_y-a_x\ge2g$. The stability for all triples leaves an error $O((1+U)B^4/(W_0gs))=o(\chi_{\rm cut})$. In the compactification of the multiplicity test these estimates apply whenever the support function for $w$ is small and $s$ is finite in the band. The bounded slope interval then forces $P$ finite. Approximate the addition relation by a net of finite triples with operand supports at most $2B^4$. Their horizontal coordinates are bounded below by $-2B^4/W_0$ and have bounded sum. The bounded slopes or the alternative norm bound now force both operands finite.

The separation of the two gap supports and the fan exclusion also persist at infinite vertical coordinates by the strict margins. To see the latter point directly, each vertical direction is a boundary of the fan. For every leaf its support on that unit direction is at least $W_0$. By continuity and homogeneity its support tends to infinity if $s$ stays bounded while $|r|$ tends to infinity. For the gap the segment with the matching sign of the vertical coordinate has this same divergence.

\proofstep{2}{Sums and splits}
Proceed by height. The claims for sums use linearity, taking minima for the functions. The zero input has all levels and arbitrary depth, and for knowledge one can give it any multiple of $s_+$. In an ordinary split subtract the other outputs from the input to recover the only possible exception. If $f$ is the input bound, use
\[
       \max\{h_w,\min(f,\min_{w'\ne w}h_{w'})\}
\]
for each output. This is one derivation, independent of the point where it is evaluated.

In fact the minimum recovers the requested bound when $h_w<B^4$ and the maximum uses the actual holding at all other points. All requested lower bounds are at most $B^3$, since $i\le B$, $\psi\le q$ and $c\le1$. For the level conclusion use the identity on evaluated polynomials before reducing. When $w$ could fail its level, the other evaluated summands pass the last level by their holdings and the input passes the required level by induction.

\proofstep{3}{Permutations}
Expand a permutation in its matrix entries. The holding set of the permutation has support function $h_S=B^{6000}(|s|+(-r)_+)$. In a decomposition $P=P_0+P_1$ with $h_S(P_0)$ at most $B^4$, $|s(P_1)-s|\le B^{-5996}$, also for the compactified relation. The operand belongs to its own band. In the multiplicity test its level suffices. In infimal convolution it supplies one for a lower coefficient, and any loss in depth is at most $2c|s(P_0)|$, covered by $h_S(P_0)$. A larger value of $h_S(P_0)$ by itself suffices for either function and excludes the pair from the test. Indeed for a permutation matrix entry $p_{ab}$ and an input coordinate $u_b$ one uses $p_{ab}u_b$ with $p_{ab}$ the function taking the values $0,1$.

If $s_0$ is the horizontal coordinate of $P_0$, the numerical estimate for the depth is
\[
 h_S(P_0)+ci\psi((s-s_0)/i)\ge ci\psi(s/i)+h_S(P_0)-2c|s_0|
                                      \ge ci\psi(s/i).
\]
The shortening ensures that both arguments in this display belong to $I$ in the small-support case. Summing the products over $b$ does not change the lower bound.

\proofstep{4}{Selected products}
For a selected summand $w$ of a product we need the unsplit product only where $h_w(P)\le B^3$. Elsewhere $w$ has the bounds already. In that region all the other summands of this product have support at least $B^4$, so the subtraction rule applies. For both operand supports $\le B^4$, the two quantities $s(P_x)$ and $s(P_y)/(i-1)$ differ from $s/i$ by at most $3\chi_{\rm cut}s\le3qB^{-11}<B^{-8}$. Both are in the previous bands and strictly positive.

To see the margin precisely, if the output height is $d'$, either input height is at most $d'-1$. The interval shortened by $d'B^{-8}$ can be enlarged by $B^{-8}$ at both ends while remaining within either input interval. The horizontal errors just obtained are smaller than this enlargement. The bound is uniform since $i\le B$ and $s\le iq$. Thus the two levels add, up to the cap $m$, since neither point is the origin.

In particular no large horizontal contribution on one side can be canceled by a point with negative horizontal coordinate on the other. In a coefficient of order $<i$ at least one factor is below its assigned degree and supplies one, the other supplying at least zero. Explicitly the coefficient of order $e<i$ is $x_0y_e+x_1y_{e-1}$, with missing coefficients interpreted as zero and $x_\nu,y_\nu$ denoting coefficients of the two factors.

In the first term $x_0$ is below degree one, and in the second $e-1<i-1$. Finally
\[
     c\psi(s(P_x))+c(i-1)\psi(s(P_y)/(i-1))\ge ci\psi(s/i).
\]
A larger operand support alone gives all required bounds. To make the bound simultaneous in all directions, before taking this convolution replace each already obtained operand bound by its maximum with the support function of the corresponding holding set. This is permitted even for a lower coefficient because it is held on the same set.

Take the minimum over the products in the coefficient expansion. Recover each selected summand by the same subtraction rule as for a split, taking the maximum with its own support. The resulting expression is independent of the vector, as required.
\end{proof}

\begin{para}[The two reductions at a low position]
The total shortening is $O(k B^{-8})=O(B^{-7})$. At a low position take $I=[1/k-B^{-4},1/k+B^{-4}]$. For $s\in I$ we have
$|ksd-d|\le kd B^{-4}\le B^{-2}<B^{-1}$, so $sd\in\operatorname{int}(\mathcal L/k)$ and $10ks>3/4$. This gives the initial level for $A_0+\alpha Y$ by the second premise of the test with $V_i=10kD$ and hence level $m$ at $s=1$ for the final value, also after multiplication by $h(\beta_j/\alpha^k)$.

At $(\alpha)$ the input residue supplies $A_0$ on $10ks_+$, at least one on $I$. At $10kD$ invert the bijection of the chosen digits with their residues. The resulting digit determines the basis index for $A_0\bmod\alpha^N$. No additive section $G_1\to G_N$ is needed. Each $C_e$ for $e<k$ is therefore known on a function with value at least one at $s=1$ for every vertical coordinate. Homogeneity gives $s_+$ everywhere. The scalars in
\[
             z-\beta_j o=\sum_{e<k}\beta_j\alpha^{e-k}C_e
\]
are integral by $j\ge k$, proving the third line of \eqref{eq:qzdigit}. This finite derivation works in every extension preserving the observations.
\end{para}

\begin{para}[Why the leading coefficient is read differently]
For $P(\lambda)=\sum_{e=0}^k C_e\lambda^e$ the scaled evaluation $z=(\beta_j/\alpha^k)P(\alpha)$ has two interpretations. In the $j$-th graded quotient of the $\alpha$-adic filtration, \emph{after the lower terms have been subtracted}, it gives the class of $\beta_j C_k$, hence just $C_k\bmod\alpha$ under the chosen isomorphism. At a test prime, $\alpha$ is a unit since $p\ge X/m^{5\delta_1}>q$ for large $X$, and the evaluation at $\alpha$ uses every coefficient. On a curve the corresponding calculation with local parameter $t$ and without unit changes is
\[
        t^{j-k}P(t)-\sum_{e<k}C_et^{j-k+e}=t^jC_k.
\]
Modulo $t^{j+1}$ the right-hand side is one new coefficient. It is the ability to subtract the lower terms in the prescribed directions with normalized increment zero that makes this local identity useful for the determinant.
\end{para}

\begin{para}[The auxiliary observations]
On $[1,q]$ let $\psi$ be the linear interpolation on a regular mesh of width at most $B^{-50}$ of
\[
            Q(t)=(1-3q\eta)t+\eta t^2.
\]
It is convex and $2$-Lipschitz, with $(1-3q\eta)t\le\psi(t)\le t$. For each coordinate of $Y$ use the auxiliary observation with function $X_0(P)=c\psi(s)$ for $1\le s\le q$. Extend the function by linear interpolation to zero at $s=1-c$ and $s=q+c$, and by zero beyond those endpoints. Denote this list by $\mathcal X$.

By \cref{lem:edgpropagate} every main node has depth $ci\psi(s/i)$ for
$1+\eta/2\le s/i\le q-\eta/2$.
A bound $\ge0$ is automatic in all the unused directions, by the central index. The permuted vector $b=\pi Y$ has the same depth bound $X_0$ in every coordinate, since $X_0$ is globally $O_q(1)$-Lipschitz in $s$ and $h_S\mathbin{\square}X_0=X_0$, where $\mathbin{\square}$ denotes infimal convolution. Indeed the absolute slope on each of the added intervals is at most $q$, and $h_S(P_0)\ge B^{6000}|s(P_0)|$. Thus each decomposition gives a value at least $X_0(P)$ and taking $P_0=O$ gives equality.

Since the coordinates of $b$ are $\F_q$-valued functions on the assignments, $b^k=b$ coordinatewise. Hence its depth is at least $ck\psi(s/k)$ for $1\le s/k\le q$ by the power rule. We need a strict gain on the difference with $o$.
\end{para}

\begin{lem}[Comparison of the selected products with a power]\label{lem:edgtangent}
After $\mathcal X$ the depth of\/ $o-b$ is at least
\[
 c(1+\sigma)k\psi(s/k)
 \quad\text{if}\quad 1+2\eta\le s/k\le q-2\eta,\qquad
                   1+2c\le r/s\le T_0 .
\]
\end{lem}

\begin{proof}
\proofidea{Fix a supporting line of $\psi$ near the horizontal coordinate under consideration. At each degree we divide out the vectors with sufficient extra depth above this line. In the quotient the selected summands reproduce the full product. The identity $u^k=u$ for $u$ as an $\F_q$-valued function and the depth estimates for the remainders then give the bound on $o-b$.}

\proofstep{1}{A supporting line with a strict margin}
We will compare the selected products with the full power in a graded quotient. We first divide all depth bounds by $c$. Thus in this proof a proposed lower bound $f$ means a derived depth bound $cf$. This convention commutes with minimum, maximum, infimal convolution, the power rule and a symbolic split. As $0<c\le1$, a copy on $U$ supplies at least $h_U$ in these units.

Fix $t_0$ in the indicated horizontal interval and a mesh cell $[a_1,b_1]$ containing it. Extend the affine piece of $\psi$ to $L(t)=A_1t+C_1$. Then $|A_1|\le2$, $C_1=O_q(\eta)$ and $L\le\psi$ on $[1,q]$. For $w_0=B^{-15}$,
\[
 |t-t_0|\ge w_0,\quad t\in[1,q]\quad\Longrightarrow\quad
 \psi(t)-L(t)\ge \eta(t-a_1)(t-b_1)
      \ge\eta(w_0-B^{-50})^2>\zeta .
\]
The affine function $L$ selects the contributions whose horizontal coordinate per degree is close to $t_0$. We subtract a small linear term to control the vertical coordinate as well. Set
\[
       \kappa=\sigma/T_0,\qquad L_i(P)=A_1s+iC_1-\kappa(2T_0s+r).
\]
These bounds add when both degree and vector add. At degree zero
\[
       h_S-L_0\ge(B^{6000}-3)|s|+(B^{6000}-\kappa)(-r)_+ .
\]
This follows by writing
\[
 h_S-L_0=B^{6000}|s|-(A_1-2\sigma)s+B^{6000}(-r)_++\kappa r
\]
and using $|A_1-2\sigma|\le3$.

\proofstep{2}{A graded kernel}
Work in the polynomial algebra over the algebra of $\F_q$-valued functions on the assignments. Each symbolic split introduces one indeterminate, the other part being the old element minus this indeterminate. For each new indeterminate fix the two functions allowed by the split rule of \S\ref{sec:erfprobe}. All later derivations involving this split use those same initial bounds. A different choice with associated functions requires a new indeterminate. Only genuine functions satisfy the pointwise identity $x^q=x$ automatically.

For $i\ge0$ let $D_i$ and $N_i$ consist of the elements with a derived nonnegative piecewise affine depth bound dominating respectively $L_i$ and $L_i+\zeta$ everywhere. These are vector spaces by the minimum rule. Infimal convolution gives $D_iD_j\subset D_{i+j}$ and $N_iD_j\subset N_{i+j}$. The unit is in $D_0$ by summing a row of $\pi$. All these assertions are in a single polynomial algebra with the finite list of auxiliary splits introduced below in the stated order. A bound already derived survives an extension by the new indeterminates. Indeed, given functions $f\ge L_i$ and $g\ge L_j$, every decomposition $P=P_1+P_2$ gives
\[
 f(P_1)+g(P_2)-L_{i+j}(P)
     =(f(P_1)-L_i(P_1))+(g(P_2)-L_j(P_2)).
\]
Taking the infimum preserves a uniform lower bound of zero, or of $\zeta$ if the first factor belongs to $N_i$. Thus $\bigoplus_i N_i Z^i$ is an ideal in $\bigoplus_i D_i Z^i$ for a degree variable $Z$. Write $\equiv$ for equality modulo this ideal in a specified degree.

\phantomsection\label{guide:shallow}For the rest of this proof call a function $f\ge L_i$ \emph{shallow} at $P$ if $f(P)<L_i(P)+\zeta$. This is a property of a chosen bound. When classifying the terms in a sum we use the minimum of the displayed bounds, so strict inequality for the sum requires strict inequality in at least one of them. If a convolution is shallow, some decomposition makes every factor shallow, since their nonnegative excesses add to less than $\zeta$ for a sufficiently close approximation to the infimum.

To prove that a difference belongs to $N_i$, it suffices to obtain a second expression supplying the required bound wherever the first function is shallow. Taking the maximum makes one global derivation. This procedure keeps the same $\zeta$ through all substitutions. One may compare the quotient with the associated graded ring of a local ring of a smooth curve. There $t^i\mathcal O_{C,P_0}/t^{i+1}\mathcal O_{C,P_0}$ keeps the leading class of order $i$ and discards everything of strictly higher order. Here the class in the quotient is measured against the indicated affine functions with a fixed margin. The proof only uses the ideal property just established. It gives no one-dimensionality assertion for these new quotients.

\proofstep{3}{Localization}
For each main node $z'$ in degree $i$, choose a derived lower bound $f$ dominating the support function of its holding set everywhere and $i\psi(s/i)$ on the shortened auxiliary observation band above. Use a new symbolic split $z'=z'^*+z'_{\rm rem}$ with associated functions
\[
 f^*=f+B^{20}(|s/i-t_0|-B^{-3})_+,\qquad
 f^{\rm rem}=f+B^{20}(B^{-3}-|s/i-t_0|)_+ .
\]
Their minimum is $f$ as required by the split rule. The remainder supplies $B^4$ for $|s/i-t_0|\le B^{-3}/2$.

We claim that $f^*\ge L_i$ everywhere and that shallowness implies
\[
 |s/i-t_0|<w_0,\qquad s\ge1,\qquad |r/s|<U,\qquad
 h_{z'}(P)<L_i(P)+\zeta\le B^2 .
\]
Indeed $L_i+\zeta\le O_q(|s|+i)+\kappa(-T_0s-r)_+$. Outside $|s/i-t_0|\le2B^{-3}$ the added penalty covers the first term, since $i\le B$, and the lower bound from $K_{\rm com}$ covers the second. In detail, writing $d_*=|s/i-t_0|$ here, one has $|s|+i\le i(d_*+q+1)$. For $d_*>2B^{-3}$ the penalty is at least $B^{20}d_*/2$, which exceeds any fixed multiple depending on $q$ of $B(d_*+q+1)$ for $B$ large. The bound $f\ge W_0(-T_0s-r)_+$ supplies the rest. Inside, $s\ge i$ and the propagated bound applies. This follows from $2B^{-3}<\eta/2$ and the $2\eta$ margin for $t_0$.

If $r/s<-2T_0$ the bound from $K_{\rm com}$ covers both terms. Otherwise $L_i\le iL(s/i)\le i\psi(s/i)$. Shallowness now forces the narrow window by the quadratic estimate, and also $\kappa(2T_0s+r)<\zeta$. Hence $-2T_0\le r/s<B^{125}<U$. Here $\zeta/\kappa=B^{125}$ and $s\ge1$. The bound on $h_{z'}$ follows from $iq+\zeta<B^2$. In particular shallow upper and lower parts of a gap split have slopes respectively $>2g$ and $<-2g$, and a shallow summand of a division by the fan lies in its open sector.

\proofstep{4}{Sums, permutations and divisions of the factors}
Every genuine linear relation in one degree survives on the starred representatives. Where any starred term is shallow, all remainders have depth at least $B^4$, and the starred sum is the negative remainder sum. Elsewhere the original bound suffices. If $y'=C_\pi x'$ with $C_\pi=\pi$ or $\pi^{-1}$, use the genuine degree zero entries. A point where the function $h_S$ of a matrix entry is shallow has $|s|\le B^{-5000}$ and $L_0\le1$ by the inequality for $h_S-L_0$. Thus wherever the functions for $y'^*$ or $C_\pi x'^*$ are shallow we have $|s/i-t_0|<2w_0$ and $L_i+\zeta\le2B^2$.

Rewrite the difference as $C_\pi x'_{\rm rem}-y'_{\rm rem}$. In every convolution a contribution $h_S(P_0)\le B^4$ changes $s$ by at most $B^{-5996}$, leaving the remainder within $B^{-3}/2$ of $t_0$ per degree. Otherwise $h_S(P_0)$ alone supplies $B^4$. This proves $y'^*\equiv C_\pi x'^*$.

The sums of all parts of each factor agree with the factor in the quotient by linearity. Every omitted summand has zero class. Indeed a shallow summand would have a regular slope interval. By the supports inherited from the gap split the slope would be $<-2g$ for $a_0$ and $>2g$ for $v_{i-1}$ or $\pi^{-1}v_{i-1}$. For $Y$ the lower bound $W_0(s+r)$ for the support function forces a slope $<-2g$ as well. Since $w_f<g$, the interval would have been selected.

\proofstep{5}{A product of two selected summands}
For one accepted pair we prove
\[
                \sum_{w\ {\rm kept}}w^*\equiv x^*y^* .
\]
Whenever a left term is shallow we have $|s/i-t_0|<w_0$, $L_i+\zeta\le2B^2$ and $r/s$ in a selected closed interval. These conclusions also hold if the product convolution is shallow. In that case take a decomposition with both factors shallow. Put $t_x=s(P_x)$, $t_y=s(P_y)/(i-1)$, $\bar t=s/i$. All three are within $w_0$ of $t_0$ and $\bar t\ge1$. Since the affine bounds add,
$L_i+\zeta\le2B^2$, and
\[
   \left|\frac{s(P_x)}s-\frac1i\right|
        =\frac{(i-1)|t_x-t_y|}{i^2\bar t}
        \le w_0/2<\chi_{\rm cut}.
\]
The output slope is the weighted average of the two factor slopes. Every closed regular interval containing it satisfies the selection condition, including both intervals at an interior boundary.

On this region use the exact second expression
\[
 \sum_{w\ {\rm kept}}w^*-x^*y^*
   =-\sum_{w\ {\rm kept}}w_{\rm rem}
    -\sum_{w\ {\rm discarded}}w+x_{\rm rem}y+x^*y_{\rm rem}.
\]
The bound on the remainders for $|s/i-t_0|\le B^{-3}/2$ gives depth at least $B^4$ for the first sum. The open sectors of all discarded summands miss the closed sector of the chosen summand, giving the same bound for the second sum. In the final products the functions dominate the support functions for the corresponding factors. When both supports are at most $B^4$, the horizontal estimate in \cref{lem:edgpropagate} places each vector per degree within
$w_0+3\chi_{\rm cut}s\le B^{-15}+3qB^{-11}<B^{-3}/2$
of $t_0$. Thus one remainder provides $B^4$. If a support is larger the bound is immediate. Taking the maximum proves the congruence throughout the plane.

\proofstep{6}{Recovery of the power}
Inductively $v_i^*\equiv(u^*)^i$. This starts with $v_1=u$. Summing over all pairs in both branches gives
\[
 R_i^*\equiv\pi\big(Y^*(\pi^{-1}v_{i-1}^*)\big)-a_0^*v_{i-1}^*
       =(\pi Y^*-a_0^*)v_{i-1}^*
       \equiv u^*v_{i-1}^*.
\]
The genuine permutation entries in a row are orthogonal idempotents summing to one, so the equality holds even for polynomial entries. For $i<k$ write $R_i=v_i+d_i$ with $d_i$ the lower part. Wherever $d_i^*$ is shallow its slope is $<-2g$. Neither $v_i^*$ nor the $i$-fold convolution for $(u^*)^i$ is shallow there, since the latter would require a sum of vectors with positive horizontal coordinate and slope $>2g$. Indeed the slope of such a sum is a weighted average with strictly positive weights equal to the horizontal coordinates divided by their sum. The congruence for $R_i^*$ therefore gives depth $L_i+\zeta$ for $d_i^*$ at those points. Its own bound elsewhere proves $d_i^*\equiv0$. At $i=k$ there is no further split.

Here a distinction between the two rings is decisive. At a rational point of a curve over $\F_q$, an element of the residue field satisfies $a^q=a$, while a local parameter is sent to $t^q$. On a local function $\sum a_\nu t^\nu$ the $q$-power map therefore multiplies each order by $q$. Likewise in the current polynomial algebra a genuine function on the assignment set takes values in $\F_q$ and is fixed, but the indeterminate supplied by a symbolic split is raised to its $q$-th power.

Since $k$ is a power of $q$, the $k$-th power is additive and fixes $u$. Consequently
\[
 (u^*)^k=u-(u_{\rm rem})^k,\qquad
 o-b=\big(o^*-(u^*)^k\big)+o_{\rm rem}-(u_{\rm rem})^k-a_0 .
\]
For $s/k$ in the chosen mesh cell the remainder bound gives $B^4$ for $o_{\rm rem}$ at $P$ and $u_{\rm rem}$ at $P/k$. For the latter use the bound $kf_u^{\rm rem}(P/k)$ from the power rule. The segment of the lower part $a_0$ gives at least $B^{10}s$. The parenthesis has depth
\[
 L_k(P)+\zeta=k\psi(s/k)-\kappa(2T_0s+r)+\zeta
                    \ge(1+\sigma)k\psi(s/k),
\]
since $s\le qk$, $2T_0s+r\le3T_0s$ and $\psi(s/k)\le q$. Indeed the absolute value of the added linear term and the required gain sum to at most $4qk\sigma=o(\zeta)$.

Take one such $t_0$ per cell meeting the desired interval, with disjoint auxiliary variables. Each $t_0$ is chosen in the intersection. The identity $\psi(t)=L(t)$ is then exact on the entire chosen cell, and the distance from $t_0$ is at most $B^{-50}$ there. All conclusions concern the same genuine $o-b$. The maximum of these finitely many functions and restoration of the unit $c$ finish the proof.
\end{proof}

\begin{prop}[The joint residue increment]\label{prop:edginc}
Write $R_j^{\rm seed}$ for the joint normalized increment of the observation on the initial tensor, before any of the additional variables for a high position have been introduced. At low positions this is already $R_j$. For the joint increment of the $l$ coordinates of\/ $o\bmod\alpha$ we have
\begin{equation}\label{eq:edgfull}
 \frac{R_j^{\rm seed}(\tau)}l\ge
       \tau\ell\int F\,\tfrac{d\theta}{2}-O_q(\tau B^{-2}+c).
\end{equation}
In particular for this initial tensor the last line of\/ \eqref{eq:qzdigit} holds with $\varepsilon_j=O_q(R^{-1})$.

\end{prop}

\begin{proof}
\proofidea{We compare two nearby choices of the multiplier of the output observation. Their increments contain a common term from the input observation. After this term cancels, reflection gives a lower bound for a secant slope. Convexity extends the estimate to the required parameter, and we then return to the finite observation.}

\proofstep{1}{An auxiliary function on the annulus}
Define
\[
 D_0=\int_{\Gamma_+}s\,\tfrac{d\theta}{2}\int_1^q\psi(t)\frac{dt}{t^2},\qquad
 D_+=\ell\int_{\Gamma_+}s\,\tfrac{d\theta}{2} .
\]
The symbol $D_0$ here is local to this calculation and is independent of the support threshold used in the angular divisions. Although $D_0=D_++O_q(\eta)$, the two occurrences of $cD_0$ below must cancel before division by $c\sigma$. Let $\Phi$ vanish outside
$1+\eta\le s/k\le q-\eta$, $1+2c\le r/s\le T_0$, and be bounded by $k\psi(s/k)$ there, attaining this value on
\[
 \mathcal A=\{1+2\eta\le s/k\le q-2\eta,\quad
                          1+2c+\eta\le r/s\le T_0-\eta\}.
\]
For instance extend $\psi$ constantly at the ends and take the minimum of $k\psi(s/k)$ and $q/\eta$ times the four positive parts of
$s-k(1+\eta)$, $k(q-\eta)-s$, $r-(1+2c)s$, $T_0s-r$.

This yields a bounded nonnegative continuous piecewise affine function vanishing near $O$. On $\mathcal A$ the first two distances are at least $k\eta$ and the other two at least $s\eta\ge k\eta$. Hence none of these four terms cuts $k\psi(s/k)$ there.
Write $\mathcal P(\lambda)$ for the auxiliary observations of every output coordinate at $\lambda\Phi$, and $E(\lambda)=C(\mathcal X,\mathcal P(\lambda))/l$ for the joint increment per output for the auxiliary observations in $\mathscr D_j^*$.

\proofstep{2}{The upper bound at the first multiplier}
Whatever auxiliary observations are already present, the increment from the input auxiliary observations is at most
\[
 \int (X_0-h_{K_{\rm in}})_+\,d\Lambda\le cD_0+O_q(B^{-120})
\]
per output. By \cref{thm:erfprobe} it suffices to bound the indicated integral. On $s>0,r<-s$ use $X_0$ itself. On the ray $P=t(\cos\theta,\sin\theta)/\cos\theta$ the radial measure is $\cos\theta\,dt/t^2$, so reflection gives $cD_0$ and the two intervals of linear interpolation contribute $O_q(c^2)$. The bound $h_{K_{\rm in}}\ge W_0(s+r)$ confines any further positive contribution to a slope interval of length $O_q(c/W_0)$ and bounds its integral by $O_q(c^2/W_0)$. More explicitly, on the support of $X_0$ we have $1-c\le s\le q+c$ and $X_0\le cq$.

A positive contribution with $r\ge-s$ requires $0\le 1+r/s<cq/(W_0(1-c))$. The angular measure is bounded by one half the length in slope, and the radial integral of $cq$ over that range of $s$ is $O_q(c)$ uniformly in the direction. Both intervals of interpolation have length $c$, so their combined contribution is $O_q(c^2)$ as well. After the input auxiliary observations the output auxiliary observations at $c$ have zero increment by \cref{lem:edgpropagate,thm:erfprobe}. Indeed on the support of $\Phi$ one has $s/k\in[1+\eta,q-\eta]$, a subinterval of the final shortened band, and elsewhere the requested function is zero. Thus $E(c)\le cD_0+O_q(B^{-120})$.

\proofstep{3}{The lower bound at the second multiplier}
At $c(1+\sigma)$ the identity $b=o-(o-b)$ and \cref{lem:edgtangent} give $b$ the increased depth on $\mathcal A$. Apply the inequality for recovery on an annulus in \cref{thm:erfprobe} to $b$ at $(-1,1)$, with annulus $1\le r_0(P)\le q$,
\[
              r_0(P)=k^{-1}\max\{s,T_0^{-1}\|P\|_\infty\}.
\]
The digit-valued $b$ and its residue identify one another. In this inequality take a single derived depth for each coordinate by maximizing its common holding bound, the power bound for $b$, and the minimum of the bounds for $o$ and $o-b$.

At $c(1+\sigma)$ the latter bounds come respectively from the output auxiliary observations and \cref{lem:edgtangent}. At $s\le0$ a positive deficit requires $r>(W_0-1)|s|$ by the support bound $h_{K_{\rm com}}\ge W_0(-s)$. This range contributes $O_q(W_0^{-1})$ since the radial endpoints on each ray have ratio $q$. For $s>0$ the integral obtained with depth bound zero is exactly $\ell\int_{\Gamma_+}(r-s)\,\tfrac{d\theta}{2}$. On slopes $[1+2c,T_0]$ the annulus is $1\le t=s/k\le q$, and $r-s\ge2cs$ covers the entire improved depth. Radial measure is $\cos\theta\,dt/(kt^2)$. The factor $k$ in the available depth exactly compensates the denominator $k$ in the radial measure.

On the whole indicated range of slopes its integral along one ray is
\[
        c\,\cos\theta\int_1^q\psi(t)\frac{dt}{t^2}.
\]
The base depth $ck\psi(s/k)$ of $b$ thus saves at least $cD_0-O_q(c^2+c/T_0)$, losing angles of measure $O(c+T_0^{-1})$. On $\mathcal A$ the additional saving is at least $c\sigma(D_+-O_q(\eta))$ after excluding the two boundary intervals and using the lower bound for $\psi$. Indeed deleting two radial intervals each of length $2\eta$ changes $\int_1^q\psi(t)t^{-2}\,dt$ by at most $4\eta$ since $\psi(t)\le t$. Before deletion this integral lies between $(1-3q\eta)\ell$ and $\ell$. The omitted angles in $\Gamma_+$ have mass $O(c+\eta+T_0^{-1})=O(\eta)$ by $|d\theta|=du/(1+u^2)$ with $u=r/s$.

The integrand $\cos\theta$ is at most one. Finally $r-s\ge2cs$ and $(1+\sigma)k\psi(s/k)\le 2s$ guarantee that the positive part in the integral for recovery allows the entire additional saving. Subtract the resulting upper bound for the integral from the reflection lower bound of \cref{lem:edgmirror}. The zero-depth term cancels and
\[
 E(c(1+\sigma))\ge cD_0+c\sigma(D_+-O_q(\eta))-O_q(B^{-120}).
\]

\proofstep{4}{The secant slope}
Now $c\sigma=B^{-105}$ and $B^{-120}/(c\sigma)=B^{-15}$, so the secant slope is at least $D_+-O_q(B^{-2})$. Convexity and $E(c)\ge0$ give $E(\lambda)\ge(\lambda-c)(D_+-O_q(B^{-2}))$ for $\lambda\ge c(1+\sigma)$. Put $\mathcal X$ last and subtract the uniform upper bound on its increment. For $0\le\lambda<c(1+\sigma)$ use nonnegativity, since $\lambda D_+=O_q(c)$ on this range. Thus
\[
                C(\mathcal P(\lambda))/l\ge
                    \lambda D_+-O_q(\lambda B^{-2}+c).
\]

\proofstep{5}{The finite observation on the prescribed segments}
The common homogeneous function
\[
 G(P)=\min\{s_+,(r-s)_+/(2c),((T_0+1)s-r)_+\}
\]
dominates $\Phi$ and vanishes outside $\Gamma_+$. Indeed on the support of $\Phi$ each of the last two terms is at least $s$. Since $o$ has integer coordinates, reduction modulo $\alpha$ agrees with reduction modulo $q$. By \cref{thm:erfprobe} the joint increment for finite observations on $\tau G$ is at least $C(\mathcal P(\tau))$.

Change the $l$ functions from $\tau F$ to $\tau G$ one at a time. Whatever the other observations, the increase in each step is at most
\[
   \tau\ell\int(G-F)_+\,\tfrac{d\theta}{2}
       \le \tau\ell\int_{\Gamma_+}(s-F)\,\tfrac{d\theta}{2}
\]
by \cref{prop:erfreads}. Since $F$ vanishes off $\Omega^+\subset\Gamma_+$, subtraction from the bound at $\lambda=\tau$ proves \eqref{eq:edgfull}. Finally $\int F\,\tfrac{d\theta}{2}\ge\Delta$ and $\tau B^{-2}+c\ll R^{-1}$.
\end{proof}

\begin{para}
This finishes the low positions. At every high position we now have the signed sum $o$ of selected summands, with the initial and residue estimates and the geometric properties needed at the last product. The exponent there was only $q$. The next section constructs a correction to $\beta_j o$ that gives level $m$ at the test primes while preserving the required bound on the logarithmic width.
\end{para}

\section{The correction at a high position}\label{sec:edgwindow}

At a high position the tensor already gives the required lower
bound for the observation of $o$. We must still construct $z$
so that $h(z)$ passes level $m$ in every test. We do this by
subtracting a sum from $\beta_j o$. We call this sum the
\emph{correction}. Its terms must be small at both embeddings,
cancel the part of $\beta_j o$ that could fail the test, and be
known on $F_0$ modulo $\alpha^N$.

\subsection{An integral calculation with two variables}

We construct the correction one summand of $o$ at a time.
An integral interpolation identity will allow us to group
the terms before either reduction. For a test prime we shall
use the levels of \S\ref{sec:esdata}. At $(\alpha)$ we shall
use only the rules of \cref{prop:erfknow} for the correction.

For the inversion and the cancellations in individual slots compare
\cite[\S\S19.2--19.4, Lemmas~19.1--19.4]{ERH}. For the correction at a high
position see \cite[Theorem~20.1 and \S\S20.1--20.7]{ERH}.
We specify the interpolation order and the grouping here. The
two checks at different primes in the last subsection should be
compared with \cite[Lemmas~20.2--20.4]{ERH}.

\par\smallskip
\noindent\begin{minipage}{\linewidth}
\small\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.15}
\raggedright For $N/2\le j<N$ the degree of the initial construction is $q$. Here $k$ denotes the order of interpolation. The bound $M_0$ on the endpoints of the slope intervals and the reciprocal of their separation comes from \S\ref{sec:edgstart}.\par\smallskip
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.118\linewidth}%
>{\raggedright\arraybackslash}p{.284\linewidth}%
>{\raggedright\arraybackslash}p{.294\linewidth}%
>{\raggedright\arraybackslash}p{.226\linewidth}@{}}
\toprule
Symbol & Value & Role & Where used\\
\midrule
$\kappa$ & $q/128$ & ratio of successive endpoints & dilations\\
$D_c$ & $\lceil 2\delta_1\log m/\log\kappa\rceil$ & number of intervals & choice of $k$\\
$b_*$ & $\lceil m/\log m\rceil$ & threshold for auxiliary letters & displacement\\
$k$ & $(m+b_*)D_c$ & order at $0$ and $1$ & interpolation\\
$v_0$ & $(100qk)^{-1}$ & first left endpoint & dyadic windows\\
$\mathfrak u$ & $mM_0$ & combines size and separation & subdivision\\
$V$ & $\mathfrak u^{40}$ & multiplier for the distance to a residue point & observation of residues\\
$Z$ & $\mathfrak u^{60}$ & size of the support off a sector & separation of cells\\
$r_0$ & $\lceil(\log m)^9\rceil$ & order of divisibility & auxiliary inputs\\
$\gamma$ & $\beta_{r_0}$ & factor multiplying a bit & auxiliary inputs\\
$s_i$ & $d_0v/8$ & left endpoint of $S_i$ & input tests\\
\bottomrule
\end{tabular}
\end{minipage}\par\smallskip

\begin{prop}[Two integral jets]\label{prop:edgbit}
Let $k$ be a positive integer. In the monomial basis and the two local monomial bases the restriction
\[
 \Z[X]_{<2k}\longrightarrow \Z[X]/(X^k)\oplus\Z[X]/((X-1)^k)
\]
has determinant one. The unique polynomial of degree $<2k$ with restrictions $(0,1)$ is
\begin{equation}\label{eq:edgjet}
 P_k(X)=\sum_{a=k}^{2k-1}\binom{2k-1}a X^a(1-X)^{2k-1-a}
                         =\sum_n a_n X^n .
\end{equation}
For any idempotent endomorphism $M$ of an abelian group and a central indeterminate $Y$ one has $P_k(M+Y)\equiv M\bmod Y^k$.
\end{prop}

\begin{proof}
After the first $i$ coefficients at zero the kernel is $X^i\Z[X]_{<2k-i}$. At $i=k$ change the remaining basis to $X^k(X-1)^j$, $0\le j<k$. This is a triangular change with diagonal entries one. At $X=1+Y$ the columns are $(1+Y)^kY^j\bmod Y^k$, again triangular with diagonal entries one. After the next $i$ restrictions the kernel is $X^k(X-1)^i\Z[X]_{<k-i}$. The displayed polynomial is a multiple of $X^k$ and its complement in $(X+(1-X))^{2k-1}$ is a multiple of $(1-X)^k$. Finally the underlying group splits as $\ker M\oplus\operatorname{im}M$ even when it has torsion. On the two summands use $P_k(Y)$ and $P_k(1+Y)$ respectively.
\end{proof}

\begin{para}[A restriction on the projective line]
Homogenizing to degree $2k-1$ identifies \eqref{eq:edgjet} with a section of $\mathcal O_{\mathbb P^1}(2k-1)$ restricted to $k[0]+k[1]$. Over any field the kernel sheaf is $\mathcal O(-1)$, which has no sections and no first cohomology. For example, in the coordinate $X$ the sections from the two standard charts of $\mathcal O(-1)$ are polynomials in $X$ and $X^{-1}$ times polynomials in $X^{-1}$, respectively. These are the nonnegative and strictly negative Laurent powers. They have zero intersection and span all Laurent polynomials on the overlap, which gives the two vanishings.

The computation above proves the integral statement, so every reduction preserves the two jets. On a smooth curve over a finite field the same elementary polynomial supplies a useful multiplicity calculation. If $f$ is regular at a rational point $P_0$ and $f(P_0)\in\{0,1\}$, then
\[
 \operatorname{ord}_{P_0}\!\big(P_k(f)-f(P_0)\big)
       \ge k\,\operatorname{ord}_{P_0}\!\big(f-f(P_0)\big).
\]
Use divisibility by $X^k$ at zero or by $(X-1)^k$ at one. This calculation uses jets even in characteristic less than $k$, where a test by ordinary derivatives would lose information. Our two evaluations at an idempotent use exactly this divisibility on its two summands. Both the interpolation divisor and the polynomial space are fixed independently of any $L$-function.
\end{para}

\begin{para}[Ordered factorization]\label{guide:ordered}
We now give an algebraic factorization used at both primes. Index a finite direct sum of abelian groups $\bigoplus_C A_C$ by a finite set of \emph{cells} $C$, each with a real coordinate $t(C)$. For now the cells are simply indices. Later they will be sectors in the plane. The block of an endomorphism from $A_C$ to $A_{C'}$ is its restriction to $A_C$ followed by projection to $A_{C'}$. Its \emph{displacement} is $t(C')-t(C)$.

In the endomorphism ring adjoin commuting central indeterminates $\lambda_i$ with $\lambda_i^2=0$, one for each of a finite list of endomorphisms $M_i$. For this factorization we call the $M_i$ \emph{letters}. Repeated occurrences of the same endomorphism receive distinct variables. Put
\[
       \mathcal E=\prod_i(1+\lambda_i M_i)
\]
in a specified order. Call the position $i$ of an occurrence its \emph{slot}. The coefficient on a nonempty set $D'$ of slots means the coefficient of $\prod_{i\in D'}\lambda_i$. The \emph{slope} of a block of this coefficient is its displacement divided by $|D'|$, the degree of the monomial. This slope measures change of coordinate per slot.

The planar slope $r/s$ of \S\ref{sec:qzdigit} will be used separately. Given a finite partition of the line into intervals, factor
\[
        \mathcal E=\prod_{I\ {\rm decreasing}}\mathcal F_I
\]
with each constant term equal to the identity and all other blocks of $\mathcal F_I$ of slope in $I$. There is exactly one such factorization.

In positive degree $n$, subtract all products involving at least two smaller positive degrees, which have already been determined. Each remaining block belongs to exactly one interval, giving the next coefficients. Concretely, let $\mathcal E_D$ denote the coefficient on a set $D$ of $n$ slots. For each ordered list $I_1>\cdots>I_j$, $j\ge2$, subtract
\[
 \sum_{\substack{D=D_1\sqcup\cdots\sqcup D_j\\D_a\ne\varnothing}}
        (\mathcal F_{I_1})_{D_1}\cdots(\mathcal F_{I_j})_{D_j}.
\]
Because the slot variables are central and square to zero, these are all products in that coefficient with more than one nonconstant factor. Project the residual coefficient onto the blocks with displacement in $nI$ to obtain $(\mathcal F_I)_D$.

This recursion uses no division. Displacements telescope on a path and degrees add, so slopes combine by weighted averages. Thus factors supported on one interval are closed under multiplication and under inversion by the finite geometric series. Refining the partition factors precisely the intervals being refined.

Write $\mathcal W_I=\mathcal F_I^{-1}$. A coefficient of either series is unchanged on setting all unused variables to zero, by uniqueness. The recursion shows that each coefficient on specified slots is an integral linear combination of products of blocks along paths using each such slot exactly once. Here a path means a sequence of cells with one block mapping each cell summand to the next, composed in order of application. Indeed the nonzero products use disjoint subsets of slots, and the projections prescribed by the recursion keep or delete a block according only to its endpoints.

This proves multilinearity without commutation of the letters. When the letters commute, simultaneous permutation of variables and letters leaves the product unchanged, so identical letters may be interchanged freely. More generally a permutation of a commuting family, together with the same permutation of its slots, simply reindexes the coefficients of every factor. The projections in the recursion depend only on the degree and the two endpoint cells. Coefficients on a full set of slots are therefore symmetric functions of the commuting letters.
\end{para}

\geomstep{ex:order}{An example of the factorization} Take two copies of $\Z$, with coordinates zero
and one, and let $M_1=M_2$ interchange them. Partition the
line into $(0,\infty)$ and $(-\infty,0]$. The two factors,
in decreasing order, are
\[
 \begin{pmatrix}1&0\\ \lambda_1+\lambda_2&1\end{pmatrix}
 \begin{pmatrix}
   1+\lambda_1\lambda_2&\lambda_1+\lambda_2\\
   0&1-\lambda_1\lambda_2
 \end{pmatrix}.
\]
Indeed the lower left entry in the first factor has slope
one. In the second factor the upper right entry has slope
$-1$ and both terms of degree two have slope zero.
Multiplication gives $\mathcal E$, since
$(\lambda_1+\lambda_2)^2=2\lambda_1\lambda_2$ and every term
of degree three is zero. Although the two original
endomorphisms commute, their upper and lower triangular
parts do not. The diagonal terms of degree two account
for the order in which we multiply these parts.

\begin{lem}[Cancellation in one slot]\label{lem:edgslot}
Suppose the letters commute. Fix one of the slots in the monomial whose coefficient in $\mathcal W_I$ is under consideration, and choose one of the two sides of\/ $I$. The coefficient has a path expansion omitting all blocks of that slot on the chosen side. For $I=[a,b)$ the lower side means displacement $<a$ and the upper side means displacement $\ge b$.

In particular it vanishes if all blocks of that slot lie there.
\end{lem}
\begin{proof}
Group the intervals above $I$ together and do the same below $I$. For the upper side, move the slot to the far left in $\mathcal E$. Split $M_i=M_i^++M_i'$ into the upper blocks and the rest. Since $\lambda_i^2=0$, its factor is
\[
     (1+\lambda_i M_i^+)(1+\lambda_i M_i').
\]
Factor the product beginning at the second parenthesis by the recursion. Its first factor, supported above $I$, absorbs the outside parenthesis on the left.

By uniqueness there is no change in the middle factor or its inverse. Expanding the shorter product therefore avoids the upper blocks in that slot. Its path expansion still uses that slot exactly once, because the prescribed monomial contains $\lambda_i$. If $M_i'=0$ its coefficient in the shorter product and in the corresponding middle inverse factor must vanish. For the lower side move the slot to the right and reverse the order of the two parentheses. Commutativity was used only before splitting. We use this argument for one slot and one side at a time.
\end{proof}

The qualification about one slot is necessary. Give the two
summands of $\Z\oplus\Z$ coordinates $0,2$, respectively, and take
$I=[1,2)$. With $E_{ij}$ the matrix units acting on column vectors, put $A=E_{21}$, $B=E_{22}$ and
use $M=A+B$ in each of two slots. The blocks of $A$ and $B$ have
displacements $2$ and $0$, respectively. In degree one the middle
factor therefore has zero coefficient. In degree two the coefficient
of $\lambda_1\lambda_2$ in $\mathcal E$ is $M^2=M$, and the two
products from the outer factors are both $AB=0$. The block $A$
has slope $2/2=1$ in this degree. Hence the middle factor has
coefficient $A$ and its inverse has coefficient $-A$. Deleting the
lower block from the rightmost slot is legitimate since $MA=A$.
Deleting it from both slots would give $A^2=0$ and lose the
coefficient.

\begin{para}[Which coefficients have to be computed]
Split the line at $v_0>0$, writing $\mathcal E=\mathcal F\mathcal S$ for the factors with slopes $\ge v_0$ and $<v_0$, respectively. Call these the upper and lower factors. We will call the sum involving only coefficients of $\mathcal S$ the lower sum. Set $\mathcal W=\mathcal F^{-1}$. Take $2k-1$ slots with the same idempotent letter $M$. A coefficient $W_i$ of $\mathcal W$ on $i$ slots now depends only on $i$, and likewise for $S_n$ of $\mathcal S$.

By $\mathcal S=\mathcal W\mathcal E$,
\[
 S_n=\sum_{i=0}^n\binom ni W_i M^{n-i},\qquad
 \sum_n a_n S_n=\sum_{i=0}^{2k-1} W_i[Y^i]P_k(M+Y).
\]
Here the binomial counts choices of slots, and $W_0$ denotes the identity in this calculation. By \cref{prop:edgbit} the term for $i=0$ on the right is $M$, and those with $0<i<k$ vanish. Thus
\begin{equation}\label{eq:edgwindow}
        M=\sum_n a_n S_n-\sum_{i=k}^{2k-1}W_i[Y^i]P_k(M+Y).
\end{equation}
For clarity the coefficient on the right is the Hasse coefficient
\[
       [Y^i]P_k(M+Y)=\sum_{n\ge i}a_n\binom ni M^{n-i}.
\]
Multiplying it on the left by $W_i$ reproduces the ordered summands of $\mathcal W\mathcal E$. The order is essential since $W_i$ need not commute with $M$.

There is no division by $i!$. For $k=2$ the polynomial is $3X^2-2X^3$ and the coefficient on the right of $W_1$ vanishes by $6M-6M^2=0$. At displacement $\ge2kv_0$ the entire first sum vanishes by the condition on its slope. Each remaining term involves a coefficient $W_i$ of the inverse of the upper factor on $i\ge k$ slots. It is the total displacement of a block of that coefficient which is at least $iv_0$. No such lower bound per slot is inferred.

For $i>0$ the polynomial coefficient $[Y^i]P_k(M+Y)$ is a combination of the identity $I$ and $M$. Indeed $P_k(1+Y)=1-P_k(-Y)$ by interchanging the complementary binomial tails. Restriction to $\ker M$ and $\operatorname{im}M$ gives
\[
 -[Y^i]P_k(M+Y)=-a_i I+(1+(-1)^i)a_iM,\qquad
 \sum_i|a_i|\le\sum_{u=0}^{2k-1}\binom{2k-1}u2^{2k-1-u}=3^{2k-1}.
\]
Since $2k-1$ is odd, the coefficient of $M$ vanishes when $i=2k-1$. Every term after the lower sum uses $i\ge k$ slots in the inverse of the upper factor and at most one further copy of $M$, hence at most $2k-1$ slots in all. We shall apply this with $M$ given by a binary digit. We refer to the optional rightmost copy of $M$ as the \emph{trailing bit}.

\phantomsection\label{guide:window}We subdivide $[v_0,\infty)$ into intervals $I$, called \emph{windows} for brevity in this construction. Refinement of the upper factor gives
\[
 W_i(M)=
 \sum_{\sum_I n_I=i}\binom{i}{(n_I)_I}
              \prod_{I\ {\rm increasing}} W_{I,n_I}(M),
\]
where $W_{I,n}$ takes the coefficient on $n$ prescribed slots of $\mathcal W_I$. The multinomial counts the choices of their disjoint sets. The order here is increasing because the order of factors reverses upon taking the inverse. A coefficient of degree zero on any of the windows acts by the identity and can be dropped. This identity holds with integral coefficients even on groups with torsion.
\end{para}

\begin{lem}[An evaluation with bounded size]\label{lem:edgfast}
Suppose the $r\ge1$ slots of a coefficient of\/ $\mathcal W_{[a,b)}$ carry commuting letters of\/ $B_0$ types, where the type specifies the endomorphism, and there are $J_0$ cells. We can compute the action of the coefficient on a vector by applications of the letters and integral linear combinations taken separately in each cell. The number of operations is polynomial in $J_0(r+1)^{B_0}$. Each intermediate vector has specified counts of the types used. A combination preserves the counts and an application adds one to the count of its type.

We view this computation as a directed graph with edges from operands to results. An edge into a linear combination carries its integer coefficient. All other edges have coefficient one. Define the logarithmic weight of an edge with coefficient $a$ to be $\log\max(1,|a|)$. Every path has $O(r)$ edges and total logarithmic weight $O(r\log(2r))$.
\end{lem}

\begin{proof}
Use a vector $\nu=(\nu_c)$ of counts by type, with $0\le\nu_c\le\nu_c^*$ for each target count $\nu_c^*$. There are at most $D'=\prod_c(1+\nu_c^*)\le(r+1)^{B_0}$ possibilities. For a threshold $u$ write $\mathcal F(u)$ for the factor of slopes $\ge u$. Let $\Pi_{u,n}$ select blocks of displacement at least $nu$. Since $\mathcal E^{-1}\mathcal F(u)$ is the inverse of the lower factor, in each positive degree $n$ its projection by $\Pi_{u,n}$ vanishes.

In the inverse of the original product, $(1+\lambda_i M_i)^{-1}=1-\lambda_i M_i$. The order reverses, but the letters commute. Thus starting with $F_0=1$ in this recursion we have
\[
 F_\nu=-\Pi_{u,|\nu|}\left(
       \sum_{\rho+\omega=\nu,\ |\rho|>0}
        \binom{\nu}{\rho}(-1)^{|\rho|}E_\rho F_\omega\right).
\]
Here $|\nu|=\sum_c\nu_c$, $F_\nu$ denotes the coefficient of $\mathcal F(u)$ on a set of slots with counts $\nu$, and $E_\rho$ applies the specified letters. The factor $\binom{\nu}{\rho}=\prod_c\binom{\nu_c}{\rho_c}$ counts the choices of slots used in $E_\rho$.

First restrict the input to one cell $C$. Then $\Pi_{u,n}$ simply selects output cells of coordinate at least $t(C)+nu$. Compute in increasing degree, reusing each previous vector. Sum finally over $C$. Per starting cell at most $(D')^2$ pairs are needed, with at most $r$ letter applications per pair and coefficient tables of length $J_0$. A degree jump $j=|\rho|$ uses $j+O(1)$ edges and adds at most $j\log(2r)$ in logarithmic weight.

For $G=\mathcal F(u)^{-1}$ start with $G_0=1$ and use
\[
 G_\nu=-\sum_{\rho+\omega=\nu,\ |\rho|>0}
               \binom{\nu}{\rho} F_\rho G_\omega.
\]
For each already computed $G_\omega$ on the vector apply the first procedure as needed. There are at most $(D')^2$ calls of polynomial size. The jumps $j$ along the outer recursion sum to at most $r$, and each invocation of the first procedure on such a jump has path length $O(j)$ and logarithmic weight $O(j\log(2r))$. The new binomials obey the same weight bound. A node with several summands is a single integral linear combination of earlier cell vectors, with a separate coefficient for each incoming edge.

Thus the depth estimate on paths counts one step for the combination even when many vectors enter it. Its effect on sizes will include the logarithm of this number of vectors. Finally $\mathcal W_{[a,b)}=\mathcal F(a)^{-1}\mathcal F(b)$ by refinement. Indeed $\mathcal F(a)=\mathcal F(b)\mathcal F_{[a,b)}$ by grouping the intervals $[b,\infty)$ and $[a,b)$ in that order. Its coefficient needs at most $D'$ pairs of evaluations with degrees summing to $r$ and one further binomial. All recursions preserve the stated counts, including at cell projections. This proves the bounds.
\end{proof}

\begin{para}[An auxiliary coordinate on the circle]
Fix a high position and one summand $w$ of the signed sum at degree
$q$, before applying its sign and permutation. We will distribute
the required letters among the factors of slopes $\ge v_0$. The parameter
in \cref{prop:edgbit} can then be taken of order $m\log m$.
From now on $k$ denotes this interpolation parameter. The power
of $q$ used in \S\ref{sec:qzdigit} has already served its purpose.
Set
\[
 \kappa=\frac q{128},\quad
 D_c=\left\lceil\frac{2\delta_1\log m}{\log\kappa}\right\rceil,\quad
 b_*=\left\lceil\frac{m}{\log m}\right\rceil,\quad
 k=(m+b_*)D_c,\qquad v_0=(100qk)^{-1}.
\]
Here $\kappa>1$. Use the dyadic windows $[v,2v)$ with
$v=2^iv_0\le32$, $i\ge0$.

Their number $D_f$ is $O_q(\log m)$.
The coordinates $t(C)$ defined below lie in $[-10,10]$, so every displacement is at most $20$ and no block of positive degree can occur beyond these windows. Set
\[
 a=\max I_x,\quad g=\min I_y-a,\quad L(P)=(r-as)/g,\quad
 \mathfrak u=mM_0,\quad V=\mathfrak u^{40},\quad Z=\mathfrak u^{60}.
\]
Here $g$ is the actual separation in this product. Recall that $w$ is a selected summand of $xy$ and that $I_x,I_y,I_w$ are the three corresponding intervals of planar slopes.

By the estimates at the last product in \S\ref{sec:edgstart}, the ranges of $L/s$ on those intervals lie respectively in
\[
       [-q^{-2},0],\qquad [1,1+q^{-2}],\qquad
                      [1-2/q,1-1/(2q)].
\]
In the last assertion choose $a_x=a$ and $a_y=\min I_y$ in the all-triples estimate. For $P\ne0$ truncate $s/\max(L(P),\|P\|/(100M_0))$ to $[-10,10]$ and denote the result by $t(P)$. This equals $s/L(P)$ on the second and third sectors, since $L/s\ge 1-2/q$, $\|P\|/s\le\sqrt{1+M_0^2}$ and $q\ge1000$. On the unit circle the denominator is at least $1/(100M_0)$ and has Lipschitz constant $\le2M_0^2$ since $\|L\|\le2M_0^2$. The coordinate $t$ has Lipschitz constant at most $100M_0+20000M_0^4\le M_0^7$.

The purpose of $t$ is to separate the sectors for $y$ and $w$ by a positive difference of coordinates. The linear form $L$ vanishes at the right edge of the sector for $x$. Where $L>0$, the point $P/L(P)$ lies on the affine line $L=1$. Its horizontal coordinate is $s/L(P)$. On this line the sector for $y$ has horizontal coordinate at most one, while the output sector has coordinate at least $(1-1/(2q))^{-1}$. Thus the angular separation becomes a positive displacement in an affine coordinate. The truncation makes this calculation stable on a finite subdivision. The slopes in the ordered factorization measure change of this coordinate per slot, independently of the degrees of the original polynomial rows.

Take $2\lceil\pi\mathfrak u^{30}\rceil$ equal arcs, refining at both ends of $I_w$. Their closed cones are the cells, including $O$. Let $t(C)$ be the value of $t$ at any one unit vector in $C$. Thus $|t(C)-t(P)|\le\mathfrak u^{-20}$ in $C\setminus\{O\}$. Call the cones of the arcs contained in the output sector the end cells. There are polynomially many cells in $m$, since $M_0$ is polynomial in $R$ and $R\le(N+\log m)^{20}$. Use $D_0=Z$ in all the following divisions. The equal arcs supply antipodal boundary points even after refinement.

We keep every boundary between cells, including any boundary of an end cell. Closed cells will be used for the linear projections at a test prime, whereas the actual splits give large support off the corresponding open cells. This difference handles the boundary directions without any convention assigning a shared ray to only one of its two closed cones.
\end{para}

\begin{para}[The input functions at a high position]
For each summand $x$ of the first factors in the list of \S\ref{sec:edgstart} split at its two bounding rays and their antipodes. Do this once, even when the subdivisions into cells for the products using $x$ differ. Denote its part in $I_x$ by $x_+$ and its holding polytope $U_x$. Every discarded part has support at least $M_0^{10}\|P\|$ everywhere, by the inherited support in its own open sector and the added points elsewhere. Here the subscript $+$ designates the part for $I_x$, irrespective of sign. The polynomial number of such initial splits per output allows inverse polynomial errors with total at most $lm^{-200}$.

If this number is at most $m^{C_4}$, use the error $m^{-201-C_4}$ for each division. The input width, the number of sectors, $Z$ and the reciprocal error are then all polynomially bounded in $m$, so the increase in logarithmic width for this division is $O(\log^2 m)$. Thus $x_+$ has logarithmic width $\operatorname{polylog}m$. In a fixed integral basis take binary expansions of the positive and negative parts of each coordinate, giving $x_+=\sum_b c_b b$ with $\operatorname{polylog}m$ bit positions and coefficients of logarithmic width $\operatorname{polylog}m$. The bits are held on $U_x$.

In detail, for an integral basis $e_1,e_2$ the bit at place $a'$ of the positive or negative part of coordinate $i$ has coefficient $c_b=2^{a'}e_i$ or $-2^{a'}e_i$, respectively. Zero bits may be used to give the same lengths throughout a given box. Each bit is a function of the value of $x_+$ recorded on $U_x$.

\phantomsection\label{guide:auxiliary}Cover $[m^{-\delta_1},m^{\delta_1}]$ by the $D_c$ intervals $[d_0,\kappa d_0]$ with $d_0=m^{-\delta_1}\kappa^\rho$, $0\le\rho<D_c$. For each scalar bit $b$ and each pair consisting of a window $[v,2v)$ and an interval $[d_0,\kappa d_0]$, introduce an independent index $A'$ on $U_x$ ranging over a fixed set of bounded representatives modulo $\alpha$, one per residue. Thus $A'$ is an auxiliary residue representative. We add
it to a multiple of $b$ divisible by $\alpha$. Reduction modulo
$\alpha$ then determines $A'$ and gives no information about $b$. There is one such index for each choice of output index, summand $x$, bit position including sign and basis index, window and interval of dilation factors.

All products using this same index use the same value of $A'$, even when they have different cell decompositions. Set
\[
r_0=\lceil(\log m)^9\rceil,\qquad \gamma=\beta_{r_0},\qquad
 L_{A'}=\gamma b+A',\qquad s_i=d_0v/8,\qquad S_i=[s_i,qs_i].
\]
We take $L_{A'}$ as an input function held on $U_x$, with residue
point $VD$. It has logarithmic width $O_q((\log m)^9)$ and the residue
identifies $A'$ exactly since $\alpha\mid\gamma$. For
$d\in[d_0,\kappa d_0]$ we have $64\kappa=q/2$, giving
\[
d[v/4,8v]\subset[2s_i,(q/2)s_i]\subset(s_i,qs_i).
\]
At a test place where $h(\gamma)$ is a unit we recover the bit
from $(L_{A'}-A')/\gamma$, applying $h$ to all entries before
reduction. We treat the case where $h(\gamma)$ vanishes in the
residue field directly in \S\ref{sec:edgfinish}.

At $(\alpha)$ the observation gives $A'$ alone modulo $\alpha$ and this identifies the chosen representative. On a curve the same distinction is visible in $t^{r_0}b+A'$ for a local parameter $t$ viewed as a rational function. At its chosen zero only $A'$ survives in the residue field. Where $t$ is regular and invertible one recovers $b$ from the difference after dividing by $t^{r_0}$. The point of the scaling is precisely to arrange this asymmetry at different places.

Since $Z>2V$, only the sector for $I_x$ contributes to the integral in \eqref{eq:escost}. Indeed $h_{U_x}\ge Z\|P\|>2Vs$ elsewhere for $s>0$. The lower band limit is $s_i$ and
\[
     \sum_{v,d_0}s_i^{-1}
       =8\sum_{v,d_0}\frac{1}{d_0v}
       \ll m^{\delta_1}/v_0\ll_q km^{\delta_1}
\]
by two geometric sums. Multiplying by $1+O_q((\log m)^9)$ and by the number of bits per summand $x$, and using the integral bound for the divisions of the first factors with each $x$ counted just once, bounds the contribution to the left side of \eqref{eq:escost} by $O_q(lkm^{\delta_1}\operatorname{polylog}m)\le lm^{1+10\delta_1}$. The bands $[s_i,qs_i]$ are fundamental domains. The number of input functions per output, their widths, holding radii, vertex counts, band endpoints, residue distances and the required reciprocal parameters all have polynomial bounds in $m$. The number of other auxiliary indices below is unrestricted.
\end{para}

\begin{para}[Grouping the terms before reduction]
Write $T_u$ for the endomorphism associated with a function $u$ on the assignment set. At a test prime the definition will be $T_u=\mathbf D M_u\Sigma$ in \cref{lem:edgcuts}. For a given bit and commuting letters suppose for now that
$T_b^2=T_b$ and $T_b=T_{L_{A'}/\gamma}-T_{A'/\gamma}$.
These identities will be used at the test places where $h(\gamma)$
is a unit. Consider one
summand after the lower sum in \eqref{eq:edgwindow}, refined by
the dyadic windows. List the $i=\sum_I n_I\ge k$ inverse-factor slots
in the displayed order of the factors, with any fixed order in
each factor. Leave the trailing bit, if present, out of this list.

Divide the first $k$ places in the list into $D_c$ consecutive
groups of $m+b_*$ slots, one group for each interval of dilation factors.
Each slot in these groups has both a window and an interval of dilation factors. Substitute the difference above with the auxiliary index determined by
this pair. Expand by multilinearity. No factor has been moved
through any other factor.

We call $T_{A'/\gamma}$ the \emph{auxiliary letter} and $T_{L_{A'}/\gamma}$ the \emph{input letter}. Both are \emph{scaled letters}, since their arguments include the common factor $1/\gamma$. We count occurrences of auxiliary letters with their repetitions.
Let $\mathcal K$ consist of the terms with fewer than $b_*$ auxiliary letters
in total and $\mathcal R$ of those with at least $b_*$ auxiliary letters.
The remaining $i-k$ slots still have the original bit.

We obtain
\[
     T_b=\sum_{n=1}^{2k-1}a_n S_n+
             \sum_{e\in\mathcal K} C_e\Phi_e+
             \sum_{e\in\mathcal R} C_e\Phi_e .
\]
Write $\mathcal P$ for the nonempty intersections of the groups
with the individual windows in this list. The two subdivisions
of the first $k$ places have at most $D_c-1$ and $D_f-1$ interior
breaks, respectively. Thus $|\mathcal P|\le D_c+D_f-1$.
Let $e$ index a group of terms with fixed degrees $n_I$, the same choice of trailing bit and the same number of auxiliary letters on each $B\in\mathcal P$.

Let $u_e\in\{0,1\}$ be the exponent of the trailing bit and $p_B$ the number of auxiliary letters on $B\in\mathcal P$. The coefficient for the prescribed
degrees, counts and exponent is
\[
 C_e=\binom{i}{(n_I)_I}
\left(\prod_{B\in\mathcal P}(-1)^{p_B}\binom{|B|}{p_B}\right)
 \begin{cases}
 -a_i,&u_e=0,\\
 (1+(-1)^i)a_i,&u_e=1 .
 \end{cases}
\]
Zero coefficients are omitted. The sign comes from subtracting
each auxiliary letter. Within $B$ the choice of $p_B$ slots gives the same
coefficient operator by the symmetry in the slots of one window.
The choices in different $B$ are independent. Here $\Phi_e$ is
the ordered product of the inverse window coefficients, with the
possible trailing bit acting first.

There are at most
\[
 2(2k+1)^{D_f}(m+b_*+1)^{D_f+D_c}=\exp(O_q((\log m)^2))
\]
groups, and $|C_e|\le\exp(O_q(k\log k))$ by the jet bound, the
multinomial $\le(2k)!$ and at most $2^k$ choices of auxiliary terms. The selection
is made before the test parameter $d$ is specified. Every term
uses $d_e=k$ scaled letters. In $\mathcal K$ each interval of dilation factors
has at least $m+b_*-(b_*-1)>m$ input letters among its slots.
In $\mathcal R$ at most $k-b_*$ of the scaled letters are input letters.
Thus the first count is available for any test parameter and the
second holds simultaneously in both archimedean embeddings.

Fix one arrangement of each group, since actual integral splits need not be symmetric. In \cref{lem:edgfast} give the bit one type and each distinct auxiliary index and input function its own type. In a single inverse factor there are at most $1+2D_c=O_q(\log m)$ types. Apply the evaluation lemma separately to that factor, using the preceding output as its input. The sizes add over the $D_f$ factors and the degrees in their path bounds sum to $i$. Concatenating the evaluations in order of action gives size $\exp(O((\log m)^2))$, length $O(k)$ along any path and total logarithmic weight $O(k\log k)$.

This evaluation works for any commuting letters once the group has been chosen. More precisely, after fixing $e$ the expression to be evaluated is an ordered product of inverse-factor coefficients, followed on the right by the trailing bit if $u_e=1$. It is defined for any commuting family by the recursions in \cref{lem:edgfast}. Only the identity expressing $T_b$ as the sum over all groups requires idempotence and the difference identity. In particular at the digit place we shall use the expressions for individual groups and their one-slot cancellation alone.
\end{para}

\begin{para}[Computing the correction and bounding its logarithmic width]
Only the terms in $\mathcal R$ enter the correction. In the computation over $\mathcal O$ replace every scaled letter by its numerator, $A'$ or $L_{A'}$, and leave the unscaled bit unchanged. These three kinds of elements are called \emph{integral letters} below. The corresponding operations are multiplications followed by decompositions into cells. We take all splits in the lattice $\mathcal O$.

In this calculation a \emph{cell split} means the division by
direction from \S\ref{sec:edgstart} with one summand for each
cell. For each $e\in\mathcal R$ follow the recurrences of
\cref{lem:edgfast} for the arrangement already chosen. Start
with the cell split of $y$. To apply a letter, sum the input
components, multiply by the integral letter and split the product
into cells, using new independent indices. For these splits the
old holding set $\{O\}$ suffices. A projection keeps the components
in the prescribed cells and sets the others equal to zero. Take
the prescribed integer combinations separately in each cell.
Thus each component is a sum of inputs held at support
$\ge Z\|P\|$ outside its open cell.

At every node we keep the number of occurrences of each type
of letter prescribed by the recurrence. A projection leaves
these numbers unchanged. Applying a letter increases its count
by one, and all the inputs to an integer linear combination
have the same counts. On passing to the next window we add the
counts already obtained to those in the new recurrence. This
convention applies also to a split of zero, whose individual
components may be nonzero.

Let $R_e$ be the sum over end cells for this group and this particular bit, suppressing the dependence on $b$. For this summand $w$ the correction is the double sum subtracted in the definition
\[
      \widetilde w=\beta_j w-
          \sum_b c_b\sum_{e\in\mathcal R} C_e(\beta_j/\gamma^{d_e})R_e .
\]
The multiplier $\beta_j/\gamma^{d_e}$ generates $(\alpha^{j-r_0d_e})$ and is integral since $r_0d_e=kr_0=O_q(m(\log m)^{10})=o(N)$ and $j\ge N/2$. In particular no division by a nonunit in $G_N$ occurs. Restore the signs and permutations of the original sum for $o$, using $\widetilde w$ in place of $w$, to obtain $z$. Thus $\beta_j o-z$ is the sum of the corresponding corrections with the same signs and permutations.

In \S\ref{sec:edgfinish} we shall use the same integral splits
at the two primes. The splits themselves need not be linear.
At a test place $v$ we first apply $h$ and reduce modulo $v$.
If $h(\gamma)$ is a unit at $v$, we divide all the components
at a node by the image of $h(\gamma)^{d'}$, where $d'$ is the
number of scaled letters used up to that node. The equality
of the counts makes this division compatible with the linear
combinations. For the sum over the end cells, \cref{lem:edgcuts}
shows that the difference from the corresponding linear
calculation passes level $m$ throughout the set $E_w$ defined
in \S\ref{sec:edgfinish}. If $h(\gamma)$ vanishes upon reduction, both
$h(\beta_j)$ and $h(\beta_j/\gamma^{d_e})$ vanish there since
$j-r_0d_e>0$.

At $(\alpha)$ we reduce the integral letters directly modulo
$\alpha^N$. In \cref{lem:edgkernel} we compare the components
modulo the submodule of functions on the assignments known on
$10L(P)_+$. Cancellation in one slot gives the zero class for
each final component. Together with the holding sets of the end
cells this gives knowledge of $R_e$ on $s_+$. We can then
multiply by the residue of the integral scalar
$\beta_j/\gamma^{d_e}$.

Choose error $\exp(-(\log m)^4)$ for each scalar split in these evaluations. Writing $\eta'=r_0c_*$, an input letter adds at most $\eta'+O(1)$ to logarithmic width and an auxiliary letter or bit adds $O(1)$. At each node take $H_1$ in the division by direction to be the logarithmic width bound arriving at that node, common across the corresponding output indices. Temporarily suppose that all such bounds are at most $m^4$.

Since $b_f,D_0$ are polynomially bounded in $m$ and $\epsilon=\exp(-(\log m)^4)$, this ceiling gives $\log Q=O((\log m)^4)$. The fan therefore raises the incoming bound $H_1$ by $O((\log m)^5)$. The boxes in the binary division use the respective incoming bounds at each cut. Summing the cells adds $O(\log m)$. For a linear combination take the maximum of the incoming width plus the edge weight and add the logarithm of the number of inputs, at most $O((\log m)^2)$. Use nonnegative bounds even for zero values, as a split of zero may have nonzero pieces. The path estimates give
\[
          O(k\eta'+k(\log m)^5)+\operatorname{polylog}m=o(m^4).
\]
Applying this estimate at a first putative violation verifies
the entering bound.

By the count at the final node for $e\in\mathcal R$, a path to
that node uses at most $k-b_*$ input letters, even if it begins
at a split of zero. Its output has logarithmic width bounded by
\[
 (k-b_*)\eta'+O_q(k(\log m)^5)+\operatorname{polylog}m .
\]
Here the exponent five comes from the split at each step on a
path of length $O(k)$.

Every sum on that path adds at
most $O_q((\log m)^2)$ in addition to its coefficient weights.
The initial width and the increase from summing the final cells
contribute only the last term. In either embedding we have
\[
 \log|\sigma(\beta_j/\gamma^k)|=jc_*-k\eta'+O_q(1+k).
\]
The coefficients $C_e$, bit weights, number of groups and sums over the selected terms are absorbed by the preceding errors. A permutation selects
just one entry per output on any assignment. Hence the absolute
value of the correction in either embedding is at most
\[
 \exp\!\left(jc_*-b_*\eta'+O_q(k(\log m)^5)
                         +\operatorname{polylog}m\right)=o(q^{j/2}).
\]
Indeed $b_*\eta'\asymp_q m(\log m)^8$ whereas
$k(\log m)^5=O_q(m(\log m)^6)$. A fixed power of $\log m$ is
$o(m)$, regardless of that power. Adding the initial term $\beta_j o$ gives
logarithmic width $\le jc_*+\operatorname{polylog}R$ even for $j=N-1$.
\end{para}

\subsection{Verification of the correction at the two primes}\label{sec:edgfinish}

\begin{para}[Localization at the test prime]
We first show that the correction gives level $m$ in every
multiplicity test of \S\ref{sec:esdata}. Fix a test place $v$
and the corresponding automorphism $h$. We first consider the
case $h(\gamma)\equiv0\pmod v$. Since
$(h(\gamma))=(h(\alpha))^{r_0}$ and $v$ is prime, we also have
$h(\alpha)\equiv0\pmod v$.

Recall that every term $e\in\mathcal R$ has $d_e=k$ scaled letters. At a high position $j\ge N/2$,
whereas
\[
 r_0d_e=kr_0=O_q\big(m(\log m)^{10}\big)=o(N),
 \qquad N=\lfloor m^{1+2\delta_1}\rfloor .
\]
Thus $j-r_0d_e\ge1$ for all sufficiently large $m$, uniformly
in $j$ and $e$. From the ideal identities
\[
 (\beta_j)=(\alpha)^j,\qquad
 \left(\frac{\beta_j}{\gamma^{d_e}}\right)
                  =(\alpha)^{j-r_0d_e}
\]
we see that both $h(\beta_j)$ and
$h(\beta_j/\gamma^{d_e})$ vanish modulo $v$. In the integral
formula for $\widetilde w$ each of these scalars multiplies an
integral function of the assignment. Consequently $h(\widetilde w)$
vanishes modulo $v$ on every assignment. The same holds after
restoring the signs and permutations and summing over $w$.
Thus the image of $h(z)$ in the test algebra is zero. Since
$\operatorname{spec}_m(0)=\varnothing$ by \cref{def:levels}, it
passes level $m$ everywhere.

For the rest of the argument at the test place we may therefore
suppose that $h(\gamma)$ is a unit at $v$. This is automatic for
$v\mid p$ with $p\ne q$, since the ideal of $h(\gamma)$ is
supported over $q$. In particular it holds in every test as soon
as $X/m^{5\delta_1}>q$. In the following calculation
we apply $h$, reduce at $v$ and take the images in the virtual
spectral algebra $\mathcal A$. We suppress $h$ and the reduction
signs also on scalars. In particular $\gamma^{-1}$ denotes the
inverse of the residue of $h(\gamma)$ in the residue field.
Write $\operatorname{spec}$ for $\operatorname{spec}_m$, the
last of the nested spectra in \S\ref{sec:esdata}. We say that
two elements agree at $P$ if the last spectrum of their difference
does not contain $P$. This is preserved by linear combinations.
Products require the separate verification below.

For a linear coordinate bounded below on both summands in the compactified addition relation, the two lower bounds add, and if the total coordinate is finite both coordinates are finite and add ordinarily. This follows by approximating the triple by plane triples, and likewise for upper bounds. Along a net converging to a point outside the plane, the norm tends to infinity since every closed ball has compact image in $M$. The unit directions have a cluster point by compactness. Two distinct cluster points would give opposite strict signs for some linear form, so the corresponding coordinate could not converge. The directions therefore converge to a unique limit.

If the support function of a holding set is positive in this direction, it is bounded below by a positive constant on nearby unit vectors, so its value at the infinite point is infinite. This applies also on the boundary rays when the holding bound is asserted off an open sector. Thus support $\ge Z\|P\|$ off an open sector confines the last spectrum to its open directions together with the ball of radius $Z^{-1}$.

Fix $w$ and put $E_w=\{0.9\le s\le1.1,\ r/s\in I_w\}$ in the finite plane. Throughout this horizontal band the possible spectrum of $w$ lies in $E_w$ with slope interior to $I_w$. Indeed at infinity with finite $s$ in that band an approximating net eventually has $1/2\le s\le2$ and $|r/s|>M_0$, giving the exclusion as well. On $E_w$ we have agreement of
\[
                  w,\qquad xy,\qquad x_+y=\sum_b c_b by.
\]
For the first agreement, all other summands in the division of $xy$ pass level $m$ on $E_w$ by the bounds on their holding sets.

For the second, the discarded parts of $x$ have spectrum in the ball of radius $M_0^{-10}$. For $P\in E_w$ and $Q'$ in this ball the slope of $P-Q'$ differs from that of $P$ by at most
\[
              \frac{(1+M_0)M_0^{-10}}{0.9-M_0^{-10}}<g/(2q).
\]
But the sectors $I_w$ and $I_y$ are separated in slope by at least $g/(2q)$, and $s(P-Q')\ge0.9-M_0^{-10}$. Thus $P-Q'$ misses both possible parts of the spectrum of $y$.

Since $P,Q'$ are finite, a decomposition involving them is an ordinary addition in the plane. Indeed the third point is then the difference of two convergent nets in the plane. The product rule proves the second agreement.
\end{para}

\begin{lem}[Linear cuts and integral splits]\label{lem:edgcuts}
Use the linear cut operators of the multiplicity test in \S\ref{sec:esdata} along the successive binary divisions into cells. Denote their leaf maps by $D_C$, their column by $\mathbf D$, and addition of components by $\Sigma$. Then for multiplication $M_u$ in $\mathcal A$ the operators
\[
                 T_u=\mathbf D M_u\Sigma
\]
satisfy the identities used in the grouped expansion. For $e\in\mathcal R$ the two elements
\[
              \gamma^{-d_e}R_e,\qquad
                \sum_{C\ {\rm end}}(\Phi_e\mathbf D y)_C
\]
agree throughout $E_w$ in the convention of this subsection.
\end{lem}

\begin{proof}
Fix once for each internal vertex a pair of linear cut operators for the line separating its two children. The operator for a leaf is the composition along its path, starting with the first cut at the root. For each cut the two linear maps add to the identity. Applying this successively gives $\Sigma\mathbf D=1$ and every level spectrum of $D_Cu$ lies in the corresponding spectrum of $u$ intersected with the closed cell. Thus $T_uT_v=\mathbf D M_u(\Sigma\mathbf D) M_v\Sigma=T_{uv}$, proving commutation and bit idempotence. The path to a cell is an intersection of closed half-planes through $O$, so the spectral containment just used follows by successive application of the cut axiom.

In particular a block of $T_u$ from $C$ to $C'$ acts on its single input $z$ by $D_{C'}(uz)$. This is the formula we shall follow backward through a path. Linearity gives the difference identity. The constant term of a factorization is the identity of the whole direct sum, which need not be $T_1$.

At a node divide the integral vector by $\gamma^{d'}$ for the number $d'$ of scaled letters so far. All inputs to a linear combination have the same counts. For the resulting vector $v$ at a split,
\[
             v_C-D_C\Sigma v=\sum_{B'\ne C}(D_{B'}v_C-D_Cv_{B'}).
\]
Every term has spectrum in the ball of radius $Z^{-1}$, because away from it the open cell of a component misses all other closed cells. This is the entire error at a new split.

At a linear combination the componentwise errors simply add with their prescribed scalars. If $\widetilde v$ denotes the linear calculation, at a letter step from $v$ to $v'$ we have $\Sigma v'=u\Sigma v$, whence
\[
 v'-\widetilde v'=(v'-\mathbf D\Sigma v')+T_u(v-\widetilde v).
\]
Each normalized letter is held on $U_x$. The bit and both numerators use only the value of $x_+$ and the independent auxiliary index at these points.

At the test prime multiplication by the fixed scalar $\gamma^{-1}$ preserves each spectrum. On the last spectrum of each letter we have $L\le\|L\|/Z$. Indeed the holding bound outside the open sector for $x$ confines any such point there to the ball of radius $Z^{-1}$, while inside the sector $r/s<a$ gives $L<0$. At infinity a direction strictly inside gives $L=-\infty$ and the boundary directions have already been excluded. Starting with the split of $y$, induction now bounds $L$ on every component of the discrepancy after $n$ letters by $(n+1)\|L\|/Z$. Products add the upper bounds, cuts shrink spectra, and sums preserve the bound.

For $n\le2k$ this is $o(1)$ uniformly since $\|L\|\le2M_0^2$. On $E_w$, $L(P)\ge0.9(1-2/q)>0.7$. Thus end-cell summation gives the asserted agreement. The comparison includes an initial split as a possible source of discrepancy, accounting for the $1$ in $n+1$. A projection onto any subcollection of cells, as occurs in the recursions for an upper factor, can only replace some of these component discrepancies by zero. In particular no linearity of the actual integral decompositions has been assumed.
\end{proof}

\begin{lem}[Displacement and levels]\label{lem:edgpaths}
Every component of the lower sum and of each $\Phi_e$ for $e\in\mathcal K$, applied to $\mathbf D y$, has last spectrum disjoint from $E_w$.
\end{lem}

\begin{proof}
\proofidea{Follow a product of the operators from its first cell to an end cell. A surviving term would require a definite displacement. The lower sum has too little displacement. In each term of $\mathcal K$ a count of slots gives at least $m$ input letters for the chosen interval of dilation factors. Cancellation outside the prescribed windows lets us use their levels.}

\proofstep{1}{Paths of cells}
Consider a path of $n\le2k$ letter blocks from $C_0$ through $C_n$.
Write $u_i$ for the letter at the $i$-th step, allowing also
letters obtained by further cuts. By \cref{lem:edgcuts} the
successive components along this path are
\[
 y_0=D_{C_0}y,\qquad y_i=D_{C_i}(u_i y_{i-1})\quad(1\le i\le n).
\]
We first show by induction that at every step
\[
 P'\in\operatorname{spec}(y_i)\quad\Longrightarrow\quad
 P'\in C_i,\qquad s(P')\ge -M_0^{-10}-i/Z .
\]
Here the closed cell in $M$ is given by the closed sides of the
successive cuts leading to it. The inclusion in $C_i$ follows
from the cut axiom. For $i=0$ the last spectrum of $y_0$ is
contained in that of $y$, hence in the open sector for $y$
together with the ball of radius $M_0^{-10}$. This gives the
initial lower bound. Similarly, each $u_i$ has last spectrum in
the open sector for $x$ together with the ball of radius $Z^{-1}$,
since further cuts can only shrink the spectrum. Thus
$s(Q)\ge -1/Z$ for every $Q\in\operatorname{spec}(u_i)$.

Suppose $i\ge1$ and $P'\in\operatorname{spec}(y_i)$. Then
$P'\in\operatorname{spec}(u_i y_{i-1})$. By the product axiom
there must be a decomposition in the closed addition relation
\[
 P'=P''+Q,\qquad P''\in\operatorname{spec}(y_{i-1}),\qquad
 Q\in\operatorname{spec}(u_i).
\]
Indeed, in the absence of such a pair the product would pass
level $m$ at $P'$. By induction the horizontal coordinates of
the two summands are bounded below by $-M_0^{-10}-(i-1)/Z$
and $-1/Z$, respectively. These lower bounds add in the closed
relation, proving the assertion for $i$.

Now suppose $P\in E_w$ belongs to $\operatorname{spec}(y_n)$.
Starting with $P_n=P$, choose such decompositions successively
for $i=n,n-1,\ldots,1$, so that
\[
 P_i=P_{i-1}+Q_i,\qquad
 P_{i-1}\in\operatorname{spec}(y_{i-1}),\qquad
 Q_i\in\operatorname{spec}(u_i).
\]
At each step, if $s(P_i)$ is finite, so are $s(P_{i-1})$ and
$s(Q_i)$. Indeed, the lower bounds just proved exclude $-\infty$
for both summands. If either were $+\infty$, their sum would
therefore be $+\infty$. Starting with $0.9\le s(P_n)\le1.1$,
we obtain finite horizontal coordinates throughout the path.

The sectors for $y$ and $x$ have bounded slopes. A point at
infinity with finite horizontal coordinate has vertical limiting
direction and so lies in neither sector. It follows from the
spectral inclusions above that $P_0$ and all the $Q_i$ are points
of the plane. Starting now with $P_0$ and adding the $Q_i$ in
order, we see that each $P_i$ is a point of the plane and each
addition is ordinary addition. Indeed, when both summands are
finite, any net of plane triples defining the closed relation
has third member converging to their ordinary sum.

Only a point $Q_i$ in the ball of radius $Z^{-1}$ can decrease $s$ or increase $L$. The total possible decrease of the first and increase of the second are each bounded by $\epsilon=2k(1+\|L\|)/Z$. Therefore $L(P_i)\ge L(P)-\epsilon$, excluding the ball of radius $M_0^{-10}$ for $P_0$ since $\|L\|M_0^{-10}\le2M_0^{-8}$. Using $1\le L(P_0)/s(P_0)\le1+q^{-2}$ and
\[
 s(P_0)-\epsilon\le s(P_i)\le s(P)+\epsilon,\qquad
                 L(P_i)\le L(P_0)+\epsilon,
\]
we obtain $0.8\le s(P_i),L(P_i)\le1.2$ and $\|P_i\|\le6M_0$ by $r=as+gL$. Thus $t(P_i)=s(P_i)/L(P_i)$. The initial coordinate $t(P_0)$ is at most one and the final coordinate $t(P_n)$ at least $(1-1/(2q))^{-1}$. Including the sampling errors,
\[
                     t(C_n)-t(C_0)\ge1/(3q).
\]

\proofstep{2}{Displacement in a single step}
At one step
\[
 t(P_i)-t(P_{i-1})=
 \frac{s(Q_i)}{L(P_i)}
 -\frac{s(P_{i-1})L(Q_i)}{L(P_i)L(P_{i-1})}.
\]
For $Q_i$ in the sector for $x$ this lies between $s(Q_i)/2$ and $2s(Q_i)$ by $-s(Q_i)/q^2\le L(Q_i)\le0$. For $Q_i$ in the ball of radius $Z^{-1}$ it is $O((1+\|L\|)/Z)$ in absolute value. This error and twice the sampling error are $o(v_0)$.

\proofstep{3}{Exclusion of the lower sum}
Every nonzero block of positive degree in the lower factor has displacement $<2kv_0=1/(50q)$. Indeed in degree $n$ its displacement is strictly below $nv_0$ and $n\le2k-1$. The recursion gives a finite sum of paths. If their sum had last spectrum containing $P$, the union bound for addition would give at least one such path. Every path expanding this block has the same endpoints. The lower bound $1/(3q)$ therefore excludes the lower sum.

\proofstep{4}{The input letters and the level of their product}
For $e\in\mathcal K$ choose an interval $[d_0,\kappa d_0]$ containing $d$ and choose $m$ slots occupied by input letters assigned to it. These may belong to different inverse factors. In each chosen slot write $[v,2v)$ for its own window and $A'$ for the corresponding auxiliary index. On that slot make the cuts
\[
             s\le v/4,\qquad v/4\le s\le8v,\qquad s\ge8v .
\]
To implement these three closed ranges, first cut at $s=v/4$ and then cut the upper component at $s=8v$. The identity is the sum of the three resulting linear operators.

The two boundary values may occur in both adjacent ranges, which is harmless since the estimates use the closed inequalities. The middle letter passes level one everywhere. To verify this, write $u=L_{A'}/\gamma$ in the test algebra. The first spectrum of the middle restriction is contained in $\operatorname{spec}_1(u)$ and in the interval $v/4\le s\le8v$. Scaling by a nonzero scalar preserves the first spectrum. On this entire interval $ds\in\operatorname{int}S_i$ and $Vs\ge Vv_0/4>3/4$, so by the input premise no point of $\operatorname{spec}_1(u)$ occurs there. The last spectrum of the middle restriction also excludes the origin, by its horizontal range.

All cut letters still give commuting operators. This follows by cutting the elements of $\mathcal A$ and forming the $T_u$ of \cref{lem:edgcuts} from the resulting elements. A projection on the blocks of $T_u$ by displacement need not preserve commutation. Such projections will occur only after using commutation once in the proof of \cref{lem:edgslot}.

Expand the chosen slots by multilinearity. If any side piece occurs, fix a single such slot and apply \cref{lem:edgslot} in its own inverse factor, below its window for the first piece and above it for the third. Keep all other inverse factors in their original order. We only need to exclude contributions in $E_w$. For the first piece the remaining paths would need displacement $\ge v$ at this slot, but those reaching $E_w$ give at most $v/2+o(v_0)$.

For the third they would need displacement $<2v$ whereas it is at least $4v-o(v_0)$, since $s(Q_i)\ge8v$ excludes the ball of radius $Z^{-1}$. Here it is essential that the displacement under consideration is the displacement of that single letter block, even when the condition on the slope on the original inverse coefficient involved several letters. If all $m$ slots use middle pieces, each adds a level globally up to the cap $m$, with no pair of origins possible at these steps. The other letters preserve any previously global level bound, even under the maximum rule at the origin.

Cuts preserve all bounds. More explicitly, after encountering $a$ middle slots in the path, every point passes level $\min(a,m)$ for the current element. The level axiom increments this lower bound at the next middle slot because its last spectrum excludes the origin. At the end the last spectrum is empty, forcing the element to be zero. If a partial product is already zero, all subsequent operations along the path are linear on that component and keep it zero. Taking the sums proves the lemma.
\end{proof}

\begin{para}[Returning to the signed sum]
In the interior of $I_w$ only end cells can contribute to $\mathbf D(by)=T_b\mathbf D y$. Sum them and apply the grouped expansion and \cref{lem:edgcuts,lem:edgpaths}. We obtain agreement of $by$ with $\sum_{e\in\mathcal R} C_e\gamma^{-d_e}R_e$. Multiplication by $\beta_j c_b$ uses only scalars at the test prime. On summing over $b$, the left side becomes $\beta_j x_+y$, which agrees with $\beta_j w$ there. The right side is the image of the integral correction, since the image of $\beta_j/\gamma^{d_e}$ equals $\beta_j\gamma^{-d_e}$ in the test field. This proves level $m$ for $\widetilde w$.

Elsewhere in $0.9\le s\le1.1$, including boundary rays and infinite points, $w$ and the integral end components separately pass level $m$ by their supports. Each permutation entry has spectrum in $|s|\le(3/4)/1000$. Consequently a product contributing at $s=1$ would require a summand in the band just excluded. This proves the first line of \eqref{eq:qzdigit}.
\end{para}

\begin{para}[Finite auxiliary decompositions at the digit prime]
We now work in $G_N$ without conjugation. We shall use the same window polynomials but on different operators. In particular the idempotence identity that selected the groups will not be imposed a second time. For each selected summand $w$, output index and bit, split $y$ into its cells once more. Here \emph{level} counts successive multiplications in the auxiliary calculation. Starting at level zero with the split of $y$, at each of the levels $0$ through $2k-1$ multiply every piece separately by every integral letter for that bit and split the products into cells at the next level.

We lift the products in $G_N$ to fixed representatives before splitting. The resulting identities for these products are congruences modulo $\alpha^N$. The auxiliary calculations take place on the same assignments, enlarged by the independent indices needed for these new splits. The full assignment at $O$ determines all inputs even before we append their residues. There are at most $l\exp(O(k\log m))$ such splits, since cells, letters and initial choices are polynomial in $m$ per output.

Take error $\exp(-m^3)$ per split, total at most $lm^{-200}$. The auxiliary copies add no input functions and change no designated output. A test on the extension gives a test on the previous coefficients by pulling back their functions along the projection of assignments. The spectrum bounds used before are therefore valid also after adjoining these auxiliary decompositions. Although their number can be much larger than the permitted number of input functions, none of these auxiliary copies is designated as an input function. The required quasi-polynomial bounds concern only the list specified in \S\ref{sec:esdata}.
\end{para}

\begin{lem}[Knowledge of the correction modulo $\alpha^N$]\label{lem:edgkernel}
In the presence of the copies of the input residues each $R_e$ for $e\in\mathcal R$ is known on $s_+$ modulo $\alpha^N$. This is a finite derivation valid also in extensions preserving the specified data.
\end{lem}

\begin{proof}
\proofidea{At the digit prime we use integral numerators throughout. First we take a quotient in which the components in different cells are independent. On a finite direct sum of these components the integral letters act by commuting operators. Each term of the correction contains an auxiliary letter whose displacement is too small for its window. Cancellation in that slot gives the assertion.}

\proofstep{1}{The quotient and the separate cell components}
For a fixed summand $w$, output index and bit put $H_0(P)=10L(P)_+$. Quotient the $G_N$-module of functions on all assignments by its submodule of inputs known on $H_0$. This uses the additive rules in the cyclic ring $G_N$. Write $\mathcal U$ for the submodule. It is closed under differences by the minimum rule. Multiplication by any fixed scalar in $G_N$ is an additive endomorphism and hence preserves $\mathcal U$.

We use knowledge in the finite derivation sense of \cref{prop:erfknow} throughout this argument. Each integral letter is known on $H_0$ since $L\le0$ in the sector for $x$ and $h_{U_x}\ge Z\|P\|$ outside it. Since $H_0\mathbin{\square}H_0=H_0$ by subadditivity and $P=P+0$, multiplication by any such letter preserves the submodule. Thus multiplication by each integral letter induces a well-defined endomorphism of the quotient, even though the letter itself has zero class. Indeed the submodule need only be stable under these specified multipliers, and we never multiply two arbitrary quotient classes.

If the input $z$ is in $\mathcal U$ and $u$ is an integral letter, the biadditive rule yields the function $H_0\mathbin{\square}H_0$ for $uz$. Its value at $P$ is at least $H_0(P)$ because $L(P_1+P_2)_+\le L(P_1)_++L(P_2)_+$, and at most $H_0(P)$ on taking $P_2=O$.

Call a representative \emph{confined to $C$} if it is known on some $f_C\ge Z\|P\|$ off the open cell. Their classes for fixed $C$ form a submodule by taking minima. The sum of these submodules is direct. Indeed if $\sum_C u_C$ is known on $H_0$, subtraction gives $u_C$ on $\min(H_0,\min_{C'\ne C}f_{C'})$, equal to $H_0$ in open $C$. Here $Z\ge10\|L\|$, so the other functions all dominate $H_0$ there. The maximum with $f_C$ covers the remaining points. More generally the conclusion for this component needs the sum known to at least $H_0$ only in open $C$.

In fact, if $f$ is a function of the sum, the resulting global function of this component is
\[
   \max\!\left(f_C,\min\!\left(f,\min_{C'\ne C} f_{C'}\right)\right).
\]
Inside open $C$ the second term is at least $H_0$ as soon as $f$ is. Outside open $C$ the first term supplies $H_0$. The same conclusion holds if the given sum differs from an input with associated function $f$ by an element of $\mathcal U$, by replacing $f$ with $\min(f,H_0)$.

One can compare this argument with principal parts on a curve. If $D'=\sum_x n_x[x]$ is effective with distinct points $x$, then $\mathcal O_C(D')/\mathcal O_C$ is the direct sum of its parts supported at the separate $x$. This follows by taking stalks, since in a neighborhood of each $x$ the other terms have zero stalk. Here a cell component is tested in its own open directions and the maximum operation then extends the conclusion to the boundary. We have proved directness for the sum of the confined submodules. We need no assertion that every class in the quotient has a decomposition into these submodules.

\proofstep{2}{Commuting endomorphisms on a finite direct sum}
Let $E_{i,C}$ be the span of the auxiliary classes at level $i$ in $C$, and $E_i=\bigoplus_C E_{i,C}$ inside the quotient. Form the external sum $E=\bigoplus_{i=0}^{2k}E_i$ and group by cells. Multiplication by each integral letter maps $E_i$ to $E_{i+1}$ by the auxiliary identities. This is well defined on the spans because a linear combination representing zero is known on $H_0$ and so is its product with the letter. Define it to be zero at the last level. These operators commute since the two products agree before taking classes, and both composites vanish on the last two levels.

For clarity, regard the map from level $i$ to level $i+1$ as follows. Sum all the components in the ambient quotient, multiply using the induced action of the letter there, and decompose the resulting class in $E_{i+1}$. For a generator this last decomposition exists by the auxiliary split of the product. For a sum of generators it exists by linearity. Its uniqueness follows from directness and so there is no dependence on a choice of expression as a sum of generators.

For two letters $u_1,u_2$ and $i\le 2k-2$, either composition has total class represented by $u_1u_2z$ at level $i+2$ when the input has total representative $z$. Directness at level $i+2$ gives equality of all the components. A bit may cease to act idempotently since the two powers land in different levels. We use only the previously chosen window evaluations and their cancellation in \cref{lem:edgslot} here.

\proofstep{3}{Agreement with the integral splits}
For a fixed summand $w$ we use the same cells for the auxiliary and the actual splits. A finite linear combination of representatives confined to one cell is again confined to it, by taking the minimum of their functions. The class of $y$ at level zero has the same cell components from every actual split by directness. Induct on the evaluation of \cref{lem:edgfast}. A combination preserves level and acts componentwise.

At a letter step the sum of the new components is the letter times the previous sum, and each new component is confined to its cell. Uniqueness therefore identifies the actual components with the matrix computation. Indeed the auxiliary and the actual decompositions are both sums of confined representatives in the ambient quotient. Their difference has total class zero, so each of its cell classes is zero. This proves, in particular, that the actual components belong to the indicated spans even if the integral algorithm has split a sum directly, using new independent choices. Restricting to a subset of cells in \cref{lem:edgfast} then agrees with the projection onto the same summands of $E_i$. All degrees lie within the truncation.

\proofstep{4}{Displacement of an auxiliary letter}
We show that every nonzero block of an auxiliary letter $A'$ has
absolute displacement $<v_0$. We first explain how to recover
$A'\bmod\alpha^N$ at $VD$. The index appended there is the
residue of the input $L_{A'}$ modulo $\alpha$. Since
$\gamma=\beta_{r_0}$ with $r_0\ge1$, we have
\[
                  L_{A'}=\gamma b+A'\equiv A'\pmod\alpha .
\]
We chose exactly one representative $A'$ of each residue when
we introduced this index. Thus, as $A'$ runs through the chosen
representatives, the rule
\[
 e_{A'\bmod\alpha}\longmapsto
 e_{A'\bmod\alpha}\otimes e_{A'\bmod\alpha^N}
\]
specifies the image of every basis vector at this index and extends
to an $\F_q$-linear map. The map which forgets the second index
on basis vectors reverses this operation on its image. Thus we
obtain the copy directly from the index at $VD$, without assuming
that the choice of representatives gives an additive section
of $G_N\to G_1$.

The full assignment at $O$ also determines $A'$. Hence the copies
at $O$ and $VD$ give the support function $(Vs)_+$ of the segment
joining them. At each vertex of $U_x$ we have the original index
$A'$ and may take its residue modulo $\alpha^N$. These are copies
of the same element of $G_N$ on every assignment. By the maximum
rule of \cref{prop:erfknow} this element is therefore known on
\[
 f_{A'}(P)=\max\{h_{U_x}(P),(Vs)_+\}
          =\max\{h_{U_x}(P),Vs\},
\]
where the last equality follows from $O\in U_x$. The maps on
basis vectors are fixed once the representatives are chosen, so
the argument holds in every extension preserving these copies.

Outside the open sector for $x$ we have
$h_{U_x}(P)\ge Z\|P\|$. Inside it, $s>0$ and $|r/s|\le M_0$,
so
\[
 Vs\ge\frac{\mathfrak u^{40}}{\sqrt{1+M_0^2}}\|P\|
      \ge\mathfrak u^{35}\|P\|,
\]
since $\mathfrak u=mM_0$ and $M_0\ge1$. As $Z=\mathfrak u^{60}$,
we obtain $f_{A'}(P)\ge\mathfrak u^{35}\|P\|$ throughout the plane.

For a confined input in $C$ the product is known on $f_C\mathbin{\square}f_{A'}$. If this is less than $H_0$ somewhere in open $C'$, take $P=P'+Q'$ there with
\[
 f_C(P')+f_{A'}(Q')<10L(P)_+,\qquad
          \|Q'\|/\|P\|<20M_0^2\mathfrak u^{-35}=:\epsilon .
\]
Here $P\ne0$, and $Z(1-\epsilon)>10\|L\|$ forces $P'$ into open $C$. Indeed $\|P'\|\ge(1-\epsilon)\|P\|$ by the triangle inequality. If $P'$ lay outside open $C$, we would have $f_C(P')\ge Z(1-\epsilon)\|P\|>H_0(P)$. The unit directions differ by at most $2\epsilon$ in chord length, hence $\pi\epsilon$ in arc length. It follows that
\[
 |t(C')-t(C)|\le2\mathfrak u^{-20}
                       +20\pi M_0^9\mathfrak u^{-35}<v_0.
\]
For larger displacements the convolution thus dominates $H_0$ in open $C'$. The product differs from the sum of its confined representatives by an input known on $H_0$. By the local directness just proved its component in $C'$ vanishes.

\proofstep{5}{Cancellation and recovery on the end cells}
Every term in $\mathcal R$ has at least $b_*\ge1$ auxiliary letters. Choose any one and write $[v,2v)$ for its own window. All blocks of that slot are below $v_0\le v$, so the window coefficient vanishes by \cref{lem:edgslot}. This use of cancellation concerns the entire coefficient on the chosen slots of the inverse window factor. It holds on the external direct sum, so precomposition and postcomposition by the other window factors preserve its vanishing. The actual evaluation uses exactly this coefficient with numerator letters. There is no inversion of $\gamma$ at the digit prime.

Consequently every final component has zero class, giving knowledge on $H_0$. In open end cells $L/s\ge1-2/q$ gives $H_0\ge s_+$, and elsewhere confinement supplies $s_+$. Taking maxima and summing proves the assertion. All submodule assertions used here involve finite sums and finitely many levels. In particular each zero class asserts a derivation by the knowledge rules with the indicated copies. Every decomposition, combination and maximum just used is finite on the fixed tensor. In any extension pull back these same functions and repeat the derivations. All identities persist term by term, even if some assignments are repeated by the projection. This proves the extension assertion.
\end{proof}

\begin{proof}[Proof of \cref{thm:edgdigit}]
\proofidea{We combine the two reductions of the same integral correction. We then estimate the increase at the digit prime before and after appending the input residues. Moving the observation of the original output past these operations gives the last inequality.}

\proofstep{1}{The two reductions}
The low positions and the initial tensors for the high positions were treated in \S\S\ref{sec:edgstart}--\ref{sec:edgdepth}. In particular, the low positions satisfy all four conclusions by \cref{lem:edgmirror,lem:edgpropagate,prop:edginc}. For a high position consider a single selected summand $w$ before
restoring the signs and permutations. We have the equality in $\mathcal O$
\[
 \widetilde w-\beta_j w
   =-\sum_b\sum_{e\in\mathcal R}
       \left(c_b C_e\frac{\beta_j}{\gamma^{d_e}}\right)R_e .
\]
Here $R_e$ is the expression for this summand and bit. The scalar
in parentheses is integral since $j\ge r_0d_e$. Reduce this entire
scalar in $G_N$. Multiplication by its residue is an additive
endomorphism of $G_N$, so it preserves knowledge on $s_+$ by
\cref{prop:erfknow}.

Applying \cref{lem:edgkernel} to each $R_e$
and adding proves the assertion for this summand. This operation
requires no inverse of $\gamma$ in $G_N$. The permutation entries are known on $s_+$ by their copies at $\pm1000D$. Since $s_+\mathbin{\square}s_+=s_+$, restoring the permutations and taking the signed sums gives knowledge of $z-\beta_j o$ on $s_+$, hence on $F$. The other reduction already gave the levels.

\proofstep{2}{The size of the new data}
Uniformly for $m\le j<N$ we have $(\log m)^{20}\le R\le (N+\log m)^{20}\ll m^{20+40\delta_1}\ll m^{21}$. The total additional error of all high splits is at most
\[
     2lm^{-200}+l\exp(O((\log m)^2)-(\log m)^4)=O(l/R).
\]

\proofstep{3}{The contribution of the new residues}
Insert the input residues at the introduction of the independent auxiliary indices. Compared with $H$ without the new residue copies, each auxiliary index contributes to $J$ an excess
\[
         \ell\big(W(U_x\vee\{VD\})-W(U_x)\big)
             =\ell\int(Vs-h_{U_x})_+\,\tfrac{d\theta}{2} .
\]
Their sum is exactly $B_j$. The old value of the bit can be arbitrary here. At the new point $VD$ the residue is that of the independent auxiliary index alone, and at $U_x$ the additional value $\gamma b+A'$ is already a function of the two available indices. Hence the increment before splitting the groups is exactly the width difference of the independent diagonal, also in the presence of an earlier observation of $o$. Every integral split changes $H$ and $J$ by amounts in the same interval of \cref{lem:edgsplit}. Their difference is therefore bounded by the sum of the interval lengths just estimated.

\proofstep{4}{The joint increment after the correction}
Finally insert the observation of $o\bmod\alpha$ at $\tau F$ before all these extensions and compare with omitting it. The increments for the auxiliary indices and their residue copies coincide, the split increments differ by at most the total error, and the baseline is unchanged. Thus $R_j(\tau)\ge R_j^{\rm seed}(\tau)-O(l/R)$, so \cref{prop:edginc} persists with the asserted error. This proves all four assertions on the same assignments.
\end{proof}

\section{The shares of the output and the two carries}\label{sec:esassembly}

We now impose the last restrictions on the same tensor for both
functionals. Why do we need two carries? At the test primes we
need an identity in $\mathcal O$ to which we can apply the
automorphism $h$. At the digit prime we need only a congruence
modulo $\alpha^N$, but we must be able to read the shares in
order.

For the identity we record the \emph{integral carry} $C$ of
\eqref{eq:asintcarry}, formed after all the shares have been
chosen. At the digit prime we can forget its copy. The
\emph{residue carry} $C_j$ of \eqref{eq:ascarry} is computed
from $y$ and the data at positions preceding $j$. In particular
it is independent of the new tensor at position $j$, which
will allow us to apply \cref{thm:edgdigit} successively.

The triangle, the test and the temporary carry follow
\cite[\S\S14.1--14.2, Lemmas~14.1--14.2]{ERH}.
For the final subtraction compare \cite[Proposition~14.3,
(14.6)--(14.7) and \S14.4]{ERH}. We keep both components of
the output at $vD$ and use the precision of \S\ref{sec:qzdigit}
separately at each position. Estimating the resulting sum
directly gives the two-sided estimate \eqref{eq:assharp}.
The calculations of the intersection form and of the main
term by jets are given separately here.

\subsection{The index form for changes in the support function}\label{hiangle}
We first calculate the increase in width on copying a single index. If the index is held on $K$ and copied to $vD$, write $f_v$ for the resulting increase in the support function.
This is a difference of two support functions. In \cref{prop:erfreads}
the function associated to a finite additive observation was the
minimum of several support functions. Put $D=(1,0)$,
$P=(s,r)=(\cos\theta,\sin\theta)$ on the unit circle.
For a compact convex set $K$ write $h_K(P)=\max_{x\in K}x\cdot P$.
Extend $W$ by linearity to continuous functions on the unit circle, so $W(f)=\int f\,\tfrac{d\theta}{2}$
and $W(K)=W(h_K)$. For real periodic functions in $H^1$ put
\begin{equation}\label{hiangular}
 B(f,g)=\tfrac12\int_0^{2\pi}(fg-f'g')\dd\theta .
\end{equation}
In this subsection $B$ with two function arguments denotes the bilinear form \eqref{hiangular}. We have $B(1,1)=\pi$,
$B(1,f)=W(f)$. If
$f=c+\sum_{k\ge1}(a_k\cos k\theta+b_k\sin k\theta)$, Parseval gives
\begin{equation}\label{hifourier}
 B(f,f)=\pi c^2-\frac{\pi}{2}\sum_{k\ge2}(k^2-1)(a_k^2+b_k^2).
\end{equation}
There is exactly one positive direction. The radical consists of the two
first harmonics, precisely the changes of support function under translation.
In particular the form
$W(f)W(g)/\pi-B(f,g)$ is positive semidefinite.
The form $B$ is the planar mixed area form. For a polygon,
$h_K+h_K''$ is a measure placing the length of each edge at its outer
normal. Between successive normals the support is a linear function of
$(\cos\theta,\sin\theta)$, and the derivative jump is the edge length.
Integration by parts therefore gives $B(h_K,h_K)$ equal to the area by
the signed triangle formula. Polarization using $h_{K+L}=h_K+h_L$
gives the mixed area. For a general compact convex set take inscribed
polytopes increasing to a dense subset. Their supports converge
uniformly, with a common Lipschitz bound. At a direction of
differentiability of all these supports and of the limit, the
maximizing points converge by compactness and uniqueness of the
limiting maximizer. Their tangential components are the angular
derivatives. These derivatives therefore converge almost everywhere
and in $L^2$ by domination. Areas converge as well, since the union
contains the interior and the boundary has area zero. This proves
the formula by passage to the limit and polarization, also for
segments and points.

\geomstep{geom:fan}{A surface over a finite field for the angular pairing}
For any finite list of continuous homogeneous piecewise linear
functions with rational rays separating their cones of linearity, called \emph{break rays} here, both $B$ and $W$ can be calculated
by real Cartier divisors supported on the boundary curves of a
smooth projective surface. We extend the intersection pairing by
real bilinearity. Rational break rays permit a common fan but
do not impose integrality on the values of the functions at its
primitive generators. In particular this applies at the values
$0,1/100,1,2$ in the calculation below, since $m^{10}$ is
integral. We give the construction over $\F_q$. For the usual
description by a fan compare \cite[Proposition~3.3.15 and
Theorem~10.4.4]{CLS}. The following calculation only uses point
blowups and works over the given ground field.

Start with $\mathbb P^1\times\mathbb P^1$ and the four boundary
curves at zero and infinity, marked in cyclic order by
$e_1,e_2,-e_1,-e_2$, the signed coordinate vectors. Opposite
curves are fibers of the same projection. When two neighboring
curves marked by $u,v$ meet, blow up their intersection, mark the
exceptional curve by $u+v$ and keep the old markings on the strict
transforms. Each center is rational, since at a transverse rational
intersection the two tangent directions are rational. Consecutive
vectors continue to have determinant one. Every desired primitive
integral ray between $u,v$ is of the form $au+bv$ for positive
coprime integers $a,b$. If $a>b$ its coordinates in the first new
cone are $(a-b,b)$, and if $a<b$ its coordinates in the second are
$(a,b-a)$. The sum decreases until $a=b=1$. Repeating for all
break rays gives a single smooth projective surface $X_\Sigma$.

Denote the boundary curves by $C_i$ and the primitive markings
by $n_i$, with cyclic indices. Since consecutive determinants are one,
$n_{i-1}+n_{i+1}=a_i n_i$ for some integer $a_i$. The intersection
matrix is
\[
          C_i^2=-a_i,\qquad C_i\cdot C_{i+1}=1,
       \qquad C_i\cdot C_j=0\quad(j\ne i,i\pm1).
\]
Initially $a_i=0$. A blowup separates the two curves, lowers each
square by one and introduces a curve of square $-1$ meeting each
strict transform once. Their two coefficients $a_i$ increase by
one and the new coefficient is one. This proves the matrix by
induction. At each step the pullback space is orthogonal to the new
exceptional line, so the intersection form starts with the two
rulings and acquires one negative direction at a time.

For a function linear on each of these cones set
\[
       \mathscr D_\Sigma(f)=\sum_i f(n_i)C_i,\qquad
       A_\Sigma=\sum_i\|n_i\|C_i .
\]
A further subdivision replaces $\mathscr D_\Sigma(f)$ by its
pullback, since $f(u+v)=f(u)+f(v)$ on the subdivided cone.
The class $A_\Sigma$ is defined anew on each surface. We claim
\[
 \mathscr D_\Sigma(f)\cdot\mathscr D_\Sigma(g)=2B(f,g),\qquad
       A_\Sigma\cdot\mathscr D_\Sigma(g)=2W(g).
\]
To check the constants put
$c_i=g(n_{i-1})+g(n_{i+1})-a_i g(n_i)$.
This is $\mathscr D_\Sigma(g)\cdot C_i$. The linear piece of $g$
after $n_i$ minus the one before it vanishes on $n_i$. Evaluated
at $n_{i+1}$ it is $c_i$, by the relation between the three rays.
The difference is therefore $c_i\det(n_i,\,\cdot\,)$. On the
oriented unit circle its angular derivative at $n_i/\|n_i\|$
equals $c_i\|n_i\|$. Between the rays $g+g''=0$, as a linear form
on the circle is a first harmonic. Thus $g+g''$ is the sum of atoms
of these masses. Pair it first with $f$, then with $1$. Integration
by parts gives $2B(f,g)=\sum_i f(n_i)c_i$ and
$2W(g)=\sum_i\|n_i\|c_i$, as asserted. For irrational breaks the
integral formulas remain valid. No finite realization of those
breaks is needed.

\subsection*{The increase in width and its derivative}
Suppose $K$ is a polytope containing the origin. For $v\ge0$ put
\[
 K_v=\operatorname{conv}(K\cup\{vD\}),\qquad
 f_v=h_{K_v}-h_K=(vs-h_K)_+,\qquad L_v=W(f_v).
\]
Here $v$ denotes a distance. In particular $L_0=W(f_0)=0$, and the dilation factor of the triangle is $m^{10}$. Each summand of
$B_{\rm in}$ in \S\ref{sec:esdata} is $(\log q)L_{v_i}$ with $K=K_i$.
The angular integral in \eqref{eq:escost} is precisely
\begin{equation}\label{hiangleder}
             L'_+(2v_i)=\int_{\{s>0,\ 2v_i s\ge h_{K_i}\}}s\,\tfrac{d\theta}{2} .
\end{equation}
Indeed the right derivative includes a tie at $s>0$. Difference
quotients are bounded by $|s|$ and $f_v$ vanishes for $s\le0$.
Thus the left side of \eqref{eq:escost} is the sum of these one-sided derivatives weighted
by $(1+h_i)/s_i$ there.

\begin{prop}\label{hiflag}
For a fixed $K$ as above, let $F_v^{\rm area}=\operatorname{area}(K_v)
-\operatorname{area}(K)$. Then
\begin{equation}\label{hiorth}
 B(f_u,h_{K_v})=0\quad(0\le u\le v),\qquad
                  -B(f_u,f_v)= F_{\min(u,v)}^{\rm area}.
\end{equation}
For functions from different $K$ the negative pairing still acts on
one common space. In the coordinate $x=r/s$ on $s>0$ put
$u_f(x)=f(1,x)$ using positive homogeneous extension. Then
\begin{align}
 -2B(f,g)&=\int_\R u_f'(x)u_g'(x)\dd x,\label{hichange}\\
 W(f)&=\int_\R u_f(x)\frac{dx}{2(1+x^2)^{3/2}}.\label{hiwidth}
\end{align}
Here $f$ and $g$ belong to the real linear span of the increments
$(vs-h_K)_+$, where $v\ge0$ and $K$ ranges over the polytopes
containing $O$.
\end{prop}
\begin{proof}
Every edge of $K_v$ has an old point of $K$ on it, since only one
new point was adjoined. At its normal $h_{K_v}=h_K$ and hence $f_u=0$.
The same reasoning works at the two normals of a segment, and a point
has zero curvature measure. This proves the first equality by integration
by parts. Thus $B(f_u,f_v)=-B(f_u,h_K)$ for $u\le v$. Taking $v=u$
and expanding the area of $K_u$ shows
$F_u^{\rm area}=2B(h_K,f_u)+B(f_u,f_u)=-B(f_u,f_u)$.

For the change of coordinates each $u_f$ is bounded and piecewise affine,
with constant tails, since the generators have the form
$(v-h_K(1,x))_+$. On the right semicircle $f=\cos\theta\,u_f(\tan\theta)$.
With $u=u_f$, $w=u_g$ and $x=\tan\theta$, differentiation gives
\[
 (fg-f'g')\dd\theta=
 \left(\frac{d}{dx}\left(\frac{xuw}{1+x^2}\right)-u'w'\right)\dd x .
\]
The boundary term is zero at both ends. The functions vanish on the
other semicircle. This proves \eqref{hichange}, and
$\cos\theta\dd\theta=(1+x^2)^{-3/2}\dd x$ gives \eqref{hiwidth}.
\end{proof}

Taking $K=\{O\}$ and $v=1$ gives $s_+$, which corresponds to
the constant function one in this chart. It has square zero and is perpendicular to every increment in this span.
It plays the role of a fiber. We also have $W(s_+)=1$. The width therefore
distinguishes functions whose difference lies in the null direction.
To compare \eqref{hichange} with \eqref{hichain}, take $a_0$ strictly
to the left of all the breaks of the finitely many functions $u_f$.
For $t\ge0$ put
\[
          U_f(t)=\frac{u_f(a_0+t)-u_f(a_0)}{\sqrt{2}} .
\]
Then $U_f(0)=0$ even when the constant left tail of $u_f$ is nonzero.
Since all the derivatives vanish to the left of $a_0$, the limit of
the normalized chain pairing in \eqref{hichain} is
\[
 \int_0^\infty U_f'(t)U_g'(t)\dd t
   =\frac12\int_\R u_f'(x)u_g'(x)\dd x=-B(f,g).
\]
In particular $s_+$ maps to zero.

\subsection{The two orthogonal classes of the output}\label{hidigit}
Use the triangle of \S\ref{sec:qzdigit}, writing $L=m^{10}$,
$b=b^\prime$ in the following calculation only, and $F=F_0$.
\[
 F(P)=\min\{s_+,(2s-a\cdot P)_+,(2s-b\cdot P)_+\},\qquad I_F=W(F).
\]
In this section $f_v$ and $L_v$ refer to $K_y$. Put
$h=h_{K_y}$. On $s>0$ we have
\[
 h(1,x)=L\,\operatorname{dist}(x,[2,3]),\qquad
 u_v(x):=f_v(1,x)=\big(v-L\,\operatorname{dist}(x,[2,3])\big)_+ .
\]
The slope interval $2\le x\le3$ is exactly the interval on which $h(1,x)=0$.

\begin{thm}[Orthogonality of the successive increments]\label{hishare}
For the observation of the three shares, the function $F$ and
its excess over the support function of\/ $K_y$ are
\[
            F=f_2-f_1,\qquad F-\min(F,h)=(F-h)_+=f_1 .
\]
They are orthogonal for the index pairing and
\begin{equation}\label{hiequal}
             B(F,f_1)=0,\qquad -B(F,F)=-B(f_1,f_1)=L.
\end{equation}
Moreover $B(F,f_v)=0$ for every $0\le v\le1$, including $v=1/100$.
Their widths satisfy
\begin{align}
 0\le I_F-L_1&=L_2-2L_1\le L^{-1},\label{higap}\\
 I_F-\Delta&=\frac{3}{4L}\left(5^{-3/2}+10^{-3/2}\right)+O(L^{-2}),
 \qquad
 \Delta=\frac12\left(\frac3{\sqrt{10}}-\frac2{\sqrt5}\right).
 \label{higap2}
\end{align}
\end{thm}
\begin{proof}
Both functions vanish for $s\le0$. At $s>0$, divide by $s$ and write
$z=h(P)/s\ge0$. The minimum in $F/s$ is one for $z\le1$, $2-z$
for $1\le z\le2$, and zero thereafter. This is $(2-z)_+-(1-z)_+$.
Subtracting $z$ and taking the positive part gives $(1-z)_+$.

The derivative of $u_v$ is $L$ on $(2-v/L,2)$, $-L$ on $(3,3+v/L)$,
and zero elsewhere. By \eqref{hichange},
\begin{equation}\label{hibrown}
                         -B(f_u,f_v)=L\min(u,v).
\end{equation}
Thus $f_2-f_1$ uses the two outer intervals and $f_1$ the two inner
intervals, up to endpoints of measure zero. This proves \eqref{hiequal}.
For the widths, \eqref{hiwidth} gives
\begin{align}
 \delta(v):=L'_v&=\frac12\int_{2-v/L}^{3+v/L}\frac{dx}{(1+x^2)^{3/2}},
      \qquad W(f_0)=0,\quad \delta(0)=\Delta,\notag\\
 L''_v&=\frac1{2L}\left((1+(2-v/L)^2)^{-3/2}
                   +(1+(3+v/L)^2)^{-3/2}\right).
 \label{hidelta}
\end{align}
At zero the derivatives are right derivatives. In particular
$0<L''_v\le1/L$, whence
\[
 0\le L_v-v\Delta\le \frac{v^2}{2L},\qquad
 L_2-2L_1=\int_0^1\int_0^1 L''_{x+y}\dd x\dd y .
\]
This gives \eqref{higap}. Uniformly on $[0,2]$ the second derivative
is $(5^{-3/2}+10^{-3/2})/(2L)+O(L^{-2})$. Integrate twice and take
the difference at two and one to get \eqref{higap2}.
\end{proof}

The reason for the near cancellation can now be stated
precisely. Under the isometry $f_v\mapsto\one_{[0,v]}$ for the measure
$L\dd r$ the two vectors occupy adjacent intervals of length one.
Their width functional on $[0,2]$ is integration against $\delta(r)\dd r$.
The density changes by at most $1/L$ on shifting by one. Orthogonality
comes from disjointness. Near equality of the widths comes from the
slow variation of this density. Indeed $-B(F-f_1,F-f_1)=2L$, which
increases without bound.

From here on $h$ again denotes the field automorphism. We write
$h_{K_y}$ in full for the support function of the triangle.

\geomstep{geom:negative}{Where the two increments lie on the surface}
On the common surface of p.~\pageref{geom:fan} put
$E_v=\mathscr D_\Sigma(f_v)$ for $v=0,1/100,1,2$.
These functions vanish on the four original rays. Indeed $s\le0$
on three of them and $h_{K_y}(e_1)=2m^{10}$ on the fourth. Thus each
$E_v$ pushes forward to zero on $\mathbb P^1\times\mathbb P^1$ and
is perpendicular to both pullback rulings by the projection formula.
In contrast, $\mathscr D_\Sigma(s_+)$ is the pullback of the original
boundary marked $e_1$, since $s_+$ was linear in each original cone.
This is the fiber of square zero seen in \eqref{hichange}.

In particular $E_1$ and $E_2-E_1$ lie in the same negative definite
exceptional subspace. By \cref{hishare} their squares are both
$-2m^{10}$ and their mutual intersection vanishes. Yet
\[
 \tfrac12 A_\Sigma\cdot E_1=L_1,\qquad
 \tfrac12 A_\Sigma\cdot(E_2-E_1)=I_F,\qquad
 0\le \tfrac12 A_\Sigma\cdot(E_2-2E_1)\le m^{-10}.
\]
Here $\left(E_2-2E_1\right)^2=-4m^{10}$. The near cancellation is
a statement about the two degrees against $A_\Sigma$. The index
theorem gives the sign of their intersection form, whereas the
estimate for the difference of their degrees needed \eqref{hidelta}.
The surface was constructed from the support functions alone.

\subsection{The lower bound after the two carries}

\begin{prop}[The geometric estimate for the same family]\label{prop:esassembly}
Fix a sufficiently large digit prime $q$ and the functionals $H,J$ of\/ \S\ref{sec:esdata}. Assume the regularity conditions on the bands of \cref{lem:esbands}, without imposing \eqref{eq:esbands}. There is an admissible family $T$ with the following property. Write $T_v^+$ for $T_{\rm in}$ with all the exact outputs copied at $vD$. For each fixed $v>0$ we have
\begin{equation}\label{eq:esgain}
 \frac{J(T_v^+)-H(T)-B_{\rm in}}{l}
 \ \ge\ vA\Delta\ell-O\big((1+\log\log m)^{C_0}\big)
\end{equation}
for a fixed $C_0$. In particular $T_{1/100}^+=T^+$ and
\[
 e(T)\ge \frac{\Delta\ell}{100}\lfloor\sqrt{\log m}\rfloor-o(A).
\]
In fact put $T_0^+=T_{\rm in}$ and, for $v\ge0$,
\[
 L_v=\int(vs-h_{K_y})_+\,\tfrac{d\theta}{2},\qquad
 M_v=\ell\big(A L_v+m(L_v-L_1)_+\big).
\]
The same tensors satisfy the two-sided estimate
\begin{equation}\label{eq:assharp}
 0\le M_v-\frac{J(T_v^+)-H(T)-B_{\rm in}}{l}
       \ll (1+\log\log m)^{C_0}.
\end{equation}
In particular the separate losses $H(T)-J(T)$ and $B_{\rm in}-J(T_{\rm in})+J(T)$ are both $o(lA)$.
\end{prop}

\begin{proof}
\proofidea{We first compute the contribution of a single digit. We then combine the digits with a common number of outputs. The order in which we recover the residues separates the two carries and allows us to subtract the contribution of the inputs. The reverse inequality comes from copying the outputs directly.}
\proofstep{1}{The precision at each position}
For the remainder of the proof put $g=F_0$, $I_0=\int g\,\tfrac{d\theta}{2}$, and write $\Delta=\int_\Omega s\,\tfrac{d\theta}{2}$. We have $g=s$ on $\Omega$, $0\le g\le s_+$ everywhere and $0\le I_0-\Delta\ll m^{-10}$. At position $j$, $m\le j<N$, take the independent tensor $\mathscr D_j$ of \cref{thm:edgdigit} for this function, with
\begin{equation}\label{eq:asprecision}
 R=(N-j+\log m)^{20},\qquad \tau_j=R^{-1/2}.
\end{equation}
Write $R=R(j)$ at position $j$. The error bounds $b_j,\varepsilon_j\ll_q R^{-1}$ from
\cref{thm:edgdigit} suffice. To display the effect of using
only the sector, we use the weaker bounds of
\cref{lem:profiletransfer}
\[
 0\le b_j\ll_q R^{-1},\qquad
 0\le\varepsilon_j\le C_q R^{-1}+\tau_j\ell(I_0-\Delta)
\]
so that
\begin{equation}\label{eq:asinput}
 \begin{aligned}
 J(\mathscr D_j^*)&\ge H(\mathscr D_j)+B_j-lb_j,\\
 R_j(\tau_j)&\ge l(\tau_j I_0\ell-\varepsilon_j).
 \end{aligned}
\end{equation}
Here $\mathscr D_j^*$ includes the copies of the input residues, and $R_j(t)$ is the joint normalized increment of reading the $l$ entries of $o_j\bmod\alpha$ at $tg$ over $\mathscr D_j^*$. To use one $l$ throughout, take a common multiple of the respective numbers of outputs and repeat each construction independently to reach that multiple. Products of independent tensors add the values of the functionals. A joint observation on independent factors likewise adds their increments since the choices of shares and their baselines separate. This proves \eqref{eq:asinput} with the same errors per output. The bound for the combined list is $B_{\rm in}=\sum_j B_j$.

\smallskip
\proofstep{2}{The integral equality}
For each output put two new independent indices $Y_0,Y_1$ on $K_y$. They run through the fixed representatives of $G_m$ and $G_A$, respectively. The pairs $(Y_0,Y_1)$ for the different outputs vary independently of one another and of the digit tensors. Define, entry by entry,
\begin{equation}\label{eq:asyw}
          y=Y_0+\beta_mY_1,\qquad
          w=y-\sum_{j=m}^{N-1} z_j .
\end{equation}
Reducing $y$ modulo $\alpha^m$ selects the representative $Y_0$. Exact division of $y-Y_0$ by $\beta_m$ gives $Y_1$. These are functions of the exact value of $y$, available by local maps even after reduction of the coefficients of the tensor. The bounds on representatives and generators give
\[
 \max_\sigma|\sigma y|\ll e^{c_*m}+e^{c_*(m+A)}
                     \ll e^{c_*(m+A)}
\]
over the two embeddings $\sigma$. Thus the logarithmic width is at most $mc_*+o(\log m)$.

Take the three segments
\[
       K^{(1)}=[O,D],\qquad K^{(2)}=[O,2D-a],\qquad
       K^{(3)}=[O,2D-b'] .
\]
For each output index read $w\bmod\alpha^N$ on these segments as in \cref{prop:erfreads}. Thus for each old assignment we sum over all triples of shares with sum $w$ in $G_N$. The first two shares are arbitrary and the last is uniquely determined. Index the basis vectors on $K^{(i)}$ by the chosen representatives $U_i$, and keep the complete assignment at $O$. In particular each choice occurs exactly once. The function is $\min_i h_{K^{(i)}}=g$. Finally copy at $D$ the integral carry
\begin{equation}\label{eq:asintcarry}
                C=\frac{w-U_1-U_2-U_3}{\beta_N}\in\mathcal O .
\end{equation}
The numerator belongs to $(\alpha^N)=(\beta_N)$. Denote the resulting tensor by $T$ and a common finite set of possible values for one entry of $C$ by $\mathcal C$. By \cref{prop:esfunctor}, forming these tensors and adjoining their later observations uses the same normalized coefficient construction.

\smallskip
\proofstep{3}{The tests on the resulting assignments}
Let $E$ be the full set of central assignments. For every constituent with assignment set $E_j$, projection $E\to E_j$ followed on functions by pullback gives a unital map $k^{E_j}\to k^E$. Composing with the map of a test into its algebra gives a test on the constituent. All original holdings persist, and the conditions on its inputs occur among those of the combined test, with the same prime, place, automorphism and $\lambda_0$. This restriction of a test requires no decomposition of the test algebra. For any function on $E_j$, each basis index that determined it on the constituent still determines its pullback, by ignoring the other coordinates. Consequently both the holding premise and the input premise are inherited directly. The level assertion for each $h(z_j)$ is therefore valid in that one algebra.

Fix $s=1$. When $h_{K_y}>3/4$, the copies of $Y_0,Y_1$ give level $m$ for $h(y)$ directly. This includes either infinite value of the vertical coordinate, since $a$ and $b'$ have vertical components of opposite signs. Otherwise $m^{10}\max(0,2-r,r-3)\le3/4$ for the vertical coordinate $r$. In particular the direction lies in $\Omega^+$ for large $m$, and $g=1$. The pairings of $D,2D-a,2D-b'$ are all at least one. The functions $h(U_i)$ and $h(\beta_N C)$, reduced at the test place, thus pass level $m$ by their holdings. Applying $h$ first to the identity
\[
                  y=\sum_j z_j+U_1+U_2+U_3+\beta_N C
\]
in $\mathcal O$ and then reducing gives level $m$ for $h(y)$ by the addition rule. In particular the argument works if $h$ interchanges the primes over $q$.

The left side of \eqref{eq:escost} is at most
$lNm^{1+10\delta_1}\le lm^{2+12\delta_1}$. The number of input functions per output grows by at most a factor $N$ over its largest constituent value. This preserves the quasi-polynomial bounds, and the other bounds on the data for the input functions are uniform in $j$. There is no size restriction on the common multiple $l$. Together with the output width this proves admissibility.

\smallskip
\proofstep{4}{The upper bound in characteristic zero}
Put
\[
 \begin{aligned}
 P_0&=l(m+A)\ell W(K_y),\\
 B&=lN\ell\int\left(\sum_{i=1}^3 h_{K^{(i)}}-g\right)\tfrac{d\theta}{2} .
 \end{aligned}
\]
The independent indices $Y_0,Y_1$ contribute $P_0$, and $B$ is the full baseline of the shares by \cref{prop:erfreads}. The two quantities are the same for $H$ and $J$. Since $|G_N|=q^N$, comparison with the zero function bounds the increment above $B$ for the three shares by $lN\ell I_0$, applying the comparison successively for each output. The index at $O$ already specifies $C$. By \cref{lem:erfreveal} adding its copies at $D$ increases $H$ by at most $l\log|\mathcal C|$, since $W(\{O,D\})=1$. Hence
\begin{equation}\label{eq:asH}
 H(T)\le \sum_{j=m}^{N-1}H(\mathscr D_j)
                 +P_0+B+lN\ell I_0+l\log|\mathcal C|.
\end{equation}

\smallskip
\proofstep{5}{The order of the observations at the digit prime}
Keeping both $Y_0$ and $Y_1$ in the calculation will determine the full dependence on $v$. For a lower bound on $J(T_v^+)$ forget the copy of $C$ at $D$ and replace the index $y$ at $vD$ by the pair $(Y_0,Y_1)$ using \eqref{eq:asyw}. The first operation is a local linear map and the second a bijection on the basis vectors that occur. No coefficient is multiplied by the number of possible carries, since $C$ is determined by the assignment still recorded at $O$. We can supply the copies of the input residues and the copies of both indices before introducing the shares. The resulting value is
\begin{equation}\label{eq:asbefore}
 \sum_{j=m}^{N-1}J(\mathscr D_j^*)+P_0+l(m+A)\ell L_v .
\end{equation}
Indeed $Y_0,Y_1$ are independent diagonals of dimensions $q^m,q^A$ for each output. Adjoining $vD$ changes their common width by $L_v$. The same calculation with $v=0$ applies to $T_{\rm in}$ since both indices are already available at $O$.

In this context replace the right side of the share equation by
\begin{equation}\label{eq:asreplace}
            w'=y-\sum_{j=m}^{N-1}\beta_j o_j\pmod{\alpha^N}.
\end{equation}
We justify the replacement at the level of increments. The difference
$w'-w=\sum_j(z_j-\beta_j o_j)$ in $G_N$ is known on $g$ by \cref{thm:edgdigit,prop:erfknow}, in every extension preserving the copies and identities used there. After an observation of $w$ the shares themselves give knowledge of $w$ on $g$ by addition, so the observation of $w'$ has normalized increment zero. This is the common function $\min_i h_{K^{(i)}}$, obtained by adding all three shares. The derivation of the difference uses the digit tensors at the center and the copies of their input residues and is still valid in the presence of the shares of $w$. The reverse order has the same property. Adjoining both lists gives the same tensor in the two orders, up to a bijection of the central indices and a reordering of blocks. Subtracting the same two baselines proves equality of the normalized increments of the two individual observations. Their baselines also agree. In detail, for the two lists of observations let $I(w)$ and $I(w')$ be their normalized increments in the common starting tensor, and let $I(w'\mid w)$ and $I(w\mid w')$ denote the increments for the second list in each order. The equality of the final tensor and the baseline sum gives
\[
 I(w)+I(w'\mid w)=I(w')+I(w\mid w').
\]
Both conditional increments are zero by the finite knowledge certificates. This argument applies directly to the full list of output indices, even if observations attached to different output indices are dependent. For this step we have used the freedom to drop the copy in \eqref{eq:asintcarry}, which could depend on every future position.

\smallskip
\proofstep{6}{The successive kernels}
Use $U_i$ now for the shares of $w'$. For each share use the coordinates
\begin{equation}\label{eq:asexpansion}
 U_i\equiv U_i^{(0)}+\sum_{j=m}^{N-1}\beta_j u_{i,j}
                  \pmod{\alpha^N},
\end{equation}
where $U_i^{(0)}$ is the chosen representative modulo $\alpha^m$ and $u_{i,j}$ is a chosen representative modulo $\alpha$. These coordinates are bijective. Indeed, once a truncation agrees modulo $\alpha^j$, subtracting it and dividing by $\beta_j$ determines a unique residue modulo $\alpha$, because multiplication by $\beta_j$ identifies $G_1$ with $(\alpha^j)/(\alpha^{j+1})$. After inclusion of that digit the agreement is modulo $\alpha^{j+1}$. The converse follows by summing the indicated representatives. Apply this basis change at each share endpoint and at $O$. No multiplicative compatibility of the generators is required.

The first restriction is $\sum_i U_i^{(0)}\equiv Y_0\bmod\alpha^m$. On a curve, with the polynomial representatives of $\mathcal O_{C,P_0}/(t^N)$ described earlier, the sum of the three representatives in degree $j$ is simply the $j$-th coefficient of the prescribed sum. No term of smaller degree contributes. For $G_N$ a chosen representative of a sum may differ from the sum of the chosen representatives by a multiple of $\beta_j$. That multiple, divided by $\beta_j$ and reduced at the next step, is what the following computation keeps. Let $U_i^{(<j)}$ be the truncation in \eqref{eq:asexpansion} with terms up to, but excluding, $j$. The constraint already imposed is
\[
       y-\sum_{m\le a<j}\beta_a o_a-\sum_{i=1}^3 U_i^{(<j)}
                    \in(\alpha^j).
\]
The next restriction is consequently
\begin{equation}\label{eq:ascarry}
 \begin{aligned}
 C_j&=\frac{y-\sum_{m\le a<j}\beta_a o_a-\sum_i U_i^{(<j)}}
                   {\beta_j}\pmod\alpha,\\
 u_{1,j}+u_{2,j}+u_{3,j}&\equiv C_j-o_j\pmod\alpha .
 \end{aligned}
\end{equation}
For example,
\[
 C_m=Y_1+\frac{Y_0-U_1^{(0)}-U_2^{(0)}-U_3^{(0)}}{\beta_m}
                         \pmod\alpha .
\]
Conversely the new congruence, multiplied by $\beta_j$, gives precisely the constraint at $j+1$. Thus the process ends with exactly \eqref{eq:asreplace}. For each prefix and each output index the possible extensions are a translate of
\[
 \ker\left(G_1^3\xrightarrow{\ \sum\ }G_1\right)
             =\{(u,v,-u-v):u,v\in G_1\}.
\]
There are $q^2$ choices, distinguished at $O$ by the two independent digits. At each such single-digit step the fiber is a translate of $\F_q^2$, independently of the entering carry. The initial block has a fiber which is a translate of the kernel of summation on $G_m^3$, isomorphic as a torsor to $G_m^2$ after choosing an origin. It has $q^{2m}$ elements. The total per output is $q^{2m}(q^2)^{N-m}=q^{2N}$, and the coordinate bijection shows that each triple occurs once. Every step is a finite observation on the same three segments. The baseline formula is linear in the logarithm of the order of the group. Its contributions thus add to $B$. In fact each initial group $G_m$ contributes a factor $m\ell$ multiplying the common support integral for the three shares, and each of the $N-m$ subsequent groups $G_1$ contributes $\ell$. Including the $l$ output indices gives $l(m+N-m)\ell=lN\ell$ as the coefficient of that integral.

We now compute the normalized increment at the first step together with the part of \eqref{eq:asbefore} due to copying $Y_0$. The index $Y_0$ is still an independent diagonal, now on $K_y\cup\{vD\}$. By \cref{prop:erfreads} the normalized increment for its observation is
\[
 lm\ell\int\big(g-\max(h_{K_y},vs)\big)_+\,\tfrac{d\theta}{2} .
\]
The particular choice of the segments gives the pointwise identity
\begin{equation}\label{eq:asmax}
           \max(h_{K_y},g)=\max(h_{K_y},s).
\end{equation}
Indeed when $h_{K_y}\le s$ we have $g=s$, and otherwise $g\le s_+\le h_{K_y}$. Consequently
\[
 \begin{aligned}
 L_v+\int\big(g-\max(h_{K_y},vs)\big)_+\,\tfrac{d\theta}{2}
 &=\int\big(\max(h_{K_y},vs,g)-h_{K_y}\big)\,\tfrac{d\theta}{2}\\
 &=L_{\max(1,v)}=L_1+(L_v-L_1)_+ .
 \end{aligned}
\]
In the second equality the two sides of the integrand comparison vanish for $s\le0$. For $s>0$ use \eqref{eq:asmax}. In particular $L_1=\int(g-h_{K_y})_+\,\tfrac{d\theta}{2}$ and
\[
 0\le\delta_y:=I_0-L_1
     =\int\min(g,h_{K_y})\,\tfrac{d\theta}{2}\le I_0-\Delta,
\]
since $h_{K_y}=0$ on $\Omega$.

\smallskip
\proofstep{7}{A residue carry and a new digit}
Immediately before the step indexed by $j$, the tensor factors as the product of the tensor containing $Y_0,Y_1$, the earlier digit tensors and their successive observations, with all $\mathscr D_a^*$ for $a\ge j$. This follows by induction from \eqref{eq:ascarry}. At the first step the equation modulo $\alpha^m$ uses $Y_0$ only. If the factorization holds just before $j$, the right side of the new congruence is a function of the earlier factor and the $j$-th digit tensor. The two freely chosen digits per output are independent of all later tensors, and the third digit is then uniquely determined on this enlarged first factor. Thus the product decomposition holds with $j+1$ in place of $j$. At points occupied by more than one factor, the indices are tuples and their basis vectors are tensor products, so coincidences of positions do not affect the assertion. All choices and right sides used before $j$ are functions of the first factor alone. In particular the entire vector of carries $C_j$ belongs to a factor independent of $\mathscr D_j^*$. This conclusion holds with the copies of $Y_0,Y_1$ at $vD$. No separation between different output indices of a digit is being assumed.

Temporarily read $C_j$ on $\tau_j g$ for all outputs. In the resulting context write $D_j(t)$ for the joint normalized increment of reading $C_j-o_j$ on $tg$. At $t=\tau_j$, observing either $o_j$ or $C_j-o_j$ gives knowledge of the other on $\tau_j g$ in the presence of the temporary observation, by the addition and negation rules of \cref{prop:erfknow}. Comparing the two orders as in \eqref{eq:asreplace} identifies their increments. The temporary observation belongs entirely to the independent factor just described. Hence the observation of $o_j$ has normalized increment exactly $R_j(\tau_j)$ in this enlarged context. It follows from convexity in \cref{prop:erfreads}, $D_j(0)=0$ and \eqref{eq:asinput} that $D_j(\tau_j)\le(1-\tau_j)D_j(0)+\tau_j D_j(1)=\tau_j D_j(1)$. In particular
\[
 D_j(1)\ge\frac{D_j(\tau_j)}{\tau_j}
          =\frac{R_j(\tau_j)}{\tau_j}
          \ge l\left(I_0\ell-\frac{\varepsilon_j}{\tau_j}\right).
\]
Let $a_0$ and $a_1$ be the normalized increments for the temporary observation before and after the full observation of $C_j-o_j$, respectively. If the full observation alone has normalized increment $d_j$, the two orders give
\[
 d_j+a_1=a_0+D_j(1),\qquad
 a_0\ge0,\qquad a_1\le l\tau_j I_0\ell
\]
by the comparison with the zero function. Thus
\begin{equation}\label{eq:asstep}
           d_j\ge l\left(I_0\ell-\frac{\varepsilon_j}{\tau_j}
                                      -\tau_j I_0\ell\right).
\end{equation}
The auxiliary observation has now been removed. The equality of the two joint increments is valid because $C_j$ depends only on the prefix. Neither $C_j$ nor the function $C_j-o_j$ uses any share chosen in the two observations being interchanged. Hence their central choices are the product of their two fibers over each fixed earlier assignment. The two error terms came from distinct operations. Convex extrapolation divides the digit error by $\tau_j$, whereas the normalized increment for observing the entering carry at that dilation factor is at most a constant times $\tau_j$ per output. The choice $\tau_j=R^{-1/2}$ balances the terms $R^{-1}/\tau_j$ and $\tau_j$. With \eqref{eq:sectorread} the additional angular error after division is at most $\ell(I_0-\Delta)$ per output. Only the actual restriction \eqref{eq:ascarry} enters the next step.

\smallskip
\proofstep{8}{The subtraction}
Combining \eqref{eq:asbefore}, the baselines, the initial $m$ digits and \eqref{eq:asstep} gives
\[
 \begin{aligned}
 J(T_v^+)\ge{}&
       \sum_{j=m}^{N-1}J(\mathscr D_j^*)+P_0+B+lM_v\\
     &+lN\ell I_0-lm\ell\delta_y
          -l\sum_{j=m}^{N-1}\left(\frac{\varepsilon_j}{\tau_j}
                                       +\tau_j I_0\ell\right).
 \end{aligned}
\]
To check the main term explicitly, the copies of $Y_0,Y_1$ give $(m+A)L_v$ per output after dividing by $\ell$. The first observation and the later observations, before errors, add $m(L_{\max(1,v)}-L_v)$ and $(N-m)I_0$, respectively. Their sum with the copies is
\[
 \begin{aligned}
 (m+A)L_v+m(L_{\max(1,v)}-L_v)+(N-m)I_0
   &=A L_v+m(L_v-L_1)_++mL_1+(N-m)I_0\\
   &=M_v/\ell+NI_0-m\delta_y .
 \end{aligned}
\]
Subtract \eqref{eq:asH} and $B_{\rm in}$ and apply the first inequality in \eqref{eq:asinput}. We obtain
\begin{equation}\label{eq:assub}
 \begin{aligned}
 &\frac{J(T_v^+)-H(T)-B_{\rm in}}{l}\\
 &\quad\ge M_v-m\ell\delta_y-\log|\mathcal C|
       -\sum_{j=m}^{N-1}\left(b_j+\frac{\varepsilon_j}{\tau_j}
                                     +\tau_j I_0\ell\right).
 \end{aligned}
\end{equation}
The terms $lN\ell I_0$ cancel. Dividing by $l$ leaves $M_v$
as the main term per output. The first $m$ positions contribute
at most $m\ell(I_0-\Delta)$ to the angular error. By
\eqref{eq:sectorread} each of the other $N-m$ positions adds at
most $\ell(I_0-\Delta)$, since we divide $\varepsilon_j$ by $\tau_j$.

\smallskip
\proofstep{9}{One choice of precision}
Write $r=N-j$, so $1\le r\le N-m$. Since
$\tau_j=(r+\log m)^{-10}$, the initial and successive errors
in \eqref{eq:assub}, apart from $\log|\mathcal C|$, are bounded by
\[
 \begin{aligned}
 m\ell\delta_y+\sum_{j=m}^{N-1}
  \left(b_j+\frac{\varepsilon_j}{\tau_j}+\tau_j I_0\ell\right)
 &\le N\ell(I_0-\Delta)+C'_q\sum_{r\ge1}(r+\log m)^{-10}\\
 &\le 2\ell m^{-9+2\delta_1}+\frac{C'_q}{9(\log m)^9}=o(1).
 \end{aligned}
\]
For the last inequality integrate the decreasing function
$(u+\log m)^{-10}$ from zero to infinity. Thus the use of the
sector in place of the entire function introduces a total error tending to zero.

It remains to bound the number of possible values of the integral carry in \eqref{eq:asintcarry}. Fix either embedding $\sigma$. After division by $|\sigma\beta_N|$, the term $y$ is $O(e^{-c_*(N-m-A)})=o(1)$ and each chosen representative $U_i$ is $O(1)$. For the low positions $j<N/2$, the bound in \cref{thm:edgdigit} gives, with fixed $C_1,d_1$,
\[
 \sum_{m\le j<N/2}\frac{|\sigma z_j|}{|\sigma\beta_N|}
 \ll N\exp\big(-c_*N/2+C_1m(1+\log m)^{d_1}\big)=o(1),
\]
since $N/m$ grows as a fixed positive power of $m$. For the high positions, the excess over $c_*j$ in the logarithmic width is bounded by a fixed power of $1+\log R$ times a constant. Thus their contribution is at most a constant times
\[
 \sum_{r\ge1}
 \exp\left(-c_*r+C_2(1+\log(r+\log m))^{d_2}\right)
\]
for fixed $C_2$ and $d_2\ge1$. For $\log m\ge1$ we have
$r+\log m\le(1+r)\log m$. The inequality
$(a+b)^{d_2}\le 2^{d_2-1}(a^{d_2}+b^{d_2})$ for $a,b\ge0$ therefore gives an upper bound
\[
 \exp\big(C_3(1+\log\log m)^{d_2}\big)
 \sum_{r\ge1}\exp\big(-c_*r+C_3(\log(1+r))^{d_2}\big).
\]
The series is independent of $m$ and converges, since eventually its summands are at most $e^{-c_*r/2}$. This proves the required uniform bound at both embeddings with one formula for $R$.

The inverse of the fixed embedding matrix of an integral basis bounds both integer coordinates of $C$ by a constant times $\max_\sigma|\sigma C|$. Counting integer pairs in this box gives
\[
                 \log|\mathcal C|\ll(1+\log\log m)^{C_0}=o(A)
\]
for a fixed $C_0$. The box works for every assignment for every output. This proves the upper bound on the difference in \eqref{eq:assharp} by \eqref{eq:assub}. We have $L_v\ge v\Delta$ because $h_{K_y}=0$ on $\Omega$. This gives \eqref{eq:esgain}.

\smallskip
\proofstep{10}{The reverse bound}
At $v=0$ the estimate just proved gives $H(T)+B_{\rm in}-J(T_{\rm in})\ll l(1+\log\log m)^{C_0}$. To see its sign, write it as
\[
 \big(H(T)-J(T)\big)
     +\big(B_{\rm in}-(J(T_{\rm in})-J(T))\big).
\]
The first term is nonnegative by the residue comparison for the fixed $H,J$. For the second term, each input residue was already available on $K_i$. By \cref{lem:erfreveal} adding it at $V_i$ increases $J$ by at most
\[
 \ell\big(W(K_i\cup\{V_i\})-W(K_i)\big)
          =\ell\int(V_i\cdot P-h_{K_i})_+\,\tfrac{d\theta}{2}.
\]
Here widths of polytopes are evaluated on their vertices. Summing gives the nonnegativity of the second term. In particular each of the two losses separately is $o(lA)$.

Return to $T_{\rm in}$ with all the original shares and the integral carry. We claim that adding a copy of $Y_0$ at $D$ leaves $J$ unchanged. There is an identity in $G_m$,
\[
 Y_0\equiv U_1+U_2+U_3+
     \sum_{j=m}^{N-1}(z_j-\beta_j o_j)\pmod{\alpha^m},
\]
since $\beta_N,\beta_j$ for $j\ge m$ and $\beta_m$ all belong to $(\alpha^m)$. Here the $U_i$ are the original shares of $w$. Their sum is known on $g$ by the addition rule. The differences in the sum are known on $g$ in $G_N$ by \cref{thm:edgdigit}, and reduction $G_N\to G_m$ is additive. Hence $Y_0$ is known on $g$ in $G_m$. Its copies also give $h_{K_y}$. By the maximum rule of \cref{prop:erfknow} and \eqref{eq:asmax} we have knowledge on $s_+$. The one-share observation on $[O,D]$ has zero baseline. Its sole share is $Y_0$ itself, and the chosen representatives are in bijection with their residues. This proves the claim for all outputs together.

With this copy present, extending $Y_0$ to $vD$ increases $J$ by at most
\[
 lm\ell\int\big(vs-\max(h_{K_y},s)\big)_+\,\tfrac{d\theta}{2}
                =lm\ell(L_v-L_1)_+ .
\]
For $v\le1$ the integrand vanishes, and for $v>1$ it is the difference of the integrands of $L_v$ and $L_1$. Extending $Y_1$ from $K_y$ increases $J$ by at most $lA\ell L_v$, again by \cref{lem:erfreveal}. Form $y$ at $vD$ and forget the extra copies. This gives
\[
           J(T_v^+)\le J(T_{\rm in})+lM_v
                    \le H(T)+B_{\rm in}+lM_v,
\]
as required for the reverse inequality. Combining this with
\eqref{eq:assub} and the sum over $r$ gives the more precise
form of \eqref{eq:assharp}. For the same tensors and every $v\ge0$,
\[
 \begin{aligned}
 0&\le M_v-\frac{J(T_v^+)-H(T)-B_{\rm in}}{l}\\
  &\le\log|\mathcal C|+N\ell(I_0-\Delta)
                        +\frac{C'_q}{9(\log m)^9}.
 \end{aligned}
\]
The constant is independent of $v$ and of the number of output indices.
Thus the angular and digit errors together are $o(1)$ per output,
and the remaining contribution of the integral carry is $o(A)$.
\end{proof}

\begin{para}
The change at $v=1$ records the part of the exact output already recoverable from the earlier restrictions. For $0\le v\le1$ only the $A$ additional digits contribute to $M_v$. For fixed $v>0$ the excess $(vs-h_{K_y})_+$ outside $\Omega$ is supported on two intervals of slopes of length $v/m^{10}$ each and is at most $vs_+$. Thus $L_v=v\Delta+O_v(m^{-10})$ and \eqref{eq:assharp} gives
\[
 \frac{J(T_v^+)-H(T)-B_{\rm in}}{l}
  =\ell\Delta\big(vA+(v-1)_+m\big)
       +O_v\big((1+\log\log m)^{C_0}\big).
\]
\end{para}

\geomstep{geom:jetgain}{The full main term over the local ring of a curve}
We can now compute exactly what survives the same subtraction
in equal characteristic. This gives a local model of $M_v$ including
the change at $v=1$. Keep one output index, the triangle and the three
segments of \cref{prop:esassembly}. At a rational point on a smooth
curve over $\F_q$ write $R_d=\F_q[t]/(t^d)$ and use representatives
of degree $<d$. Take $N\ge m+A$. Hold independent $Y_0\in R_m$,
$Y_1\in R_A$ on $K_y$, and an independent $o\in R_{N-m}$ at $O$.
Make the three shares $U_i\in R_N$ satisfy
\[
        \sum_{i=1}^3 U_i=y-t^m o,\qquad y=Y_0+t^mY_1 .
\]
Keep the full assignment at $O$, the shares on their segments
and a copy of $y$ at $vD$. Call this tensor $\mathscr T_v$.
The notation $R_A\subset R_{N-m}$ here means padding representatives
by zero coefficients as vector spaces.

Write $U_i=V_i+t^m W_i$ with $V_i\in R_m$, $W_i\in R_{N-m}$.
Taking the two blocks of coefficients gives exactly
\[
                  \sum_i V_i=Y_0,\qquad \sum_i W_i=Y_1-o .
\]
For each $Y_1$ all three $W_i$ are free, since the second equation
determines $o$. Conversely the displayed equations reconstruct every
old assignment once. At each segment the separation of $U_i$ into
its two blocks is a bijection, as is $y\leftrightarrow(Y_0,Y_1)$
at $vD$. At the center eliminate $o$ using the second equation.
These are local changes of basis indices. The resulting tensor is the product of
the three unrestricted upper shares, the diagonal for $Y_1$ and a
three-share observation of $Y_0$. The first three factors do not change
with $v$.

Use $J$ over $\F_q$ and $g=F_0$. Copying $Y_1$ increases $J$ by $A\ell L_v$.
The change for $Y_0$ consists of the increase from copying it and the
difference of the two independent observations in \cref{prop:erfreads}.
Their baselines agree. Dividing this change by $m\ell$ gives
\[
\begin{aligned}
 &L_v+\int\big(g-\max(h_{K_y},vs)\big)_+\,\tfrac{d\theta}{2}
                    -\int(g-h_{K_y})_+\,\tfrac{d\theta}{2}\\
 &\hspace{35mm}=L_{\max(1,v)}-L_1=(L_v-L_1)_+ ,
\end{aligned}
\]
where we used \eqref{eq:asmax}. As a result
\[
           J(\mathscr T_v)-J(\mathscr T_0)
             =A\ell L_v+m\ell(L_v-L_1)_+=M_v .
\]
The kernel of $(Y_0,Y_1,o)\mapsto y-t^m o$ consists of
$(0,Y_1,Y_1)$ with $Y_1$ padded as above. Under the output map
it identifies with the $A$ coefficients in $t^m R_A$ inside
$R_N$. Thus for $0<v\le1$ the entire gain comes from these
coefficients. At $v=1/100$ its value on the surface is
$(A\ell/2)A_\Sigma\cdot E_{1/100}$.

This model had an unrestricted $o$ and no arithmetic tests at
other primes. Over $\mathcal O$ the splitting by representatives
is only a bijection of sets. Addition creates the entering carry
of \eqref{eq:ascarry}. Moreover the $z_j$ have to satisfy the
tests at the other primes. At the digit prime, \eqref{eq:assub} uses the comparison of the initial values in \eqref{eq:asinput} and two facts from \cref{thm:edgdigit}. The correction has normalized increment zero, and the next digit gives the required lower bound for the increment. The identity for $\mathscr T_v$ describes the main
term, without assuming any of those requirements for the model.

\begin{cor}[Recovering a full set of residue representatives]\label{cor:blockrecovery}
Fix $0<v\le1$ and any integer $k_0\asymp_q\log m$. Let
$\mathcal X$ be any complete set of representatives of\/ $G_{k_0}$
and put $t=\lceil k_0/A\rceil$. One may take the admissible
family above so that, before the shares are formed, its indices include blocks ranging independently over $\mathcal X^{m^8}$. Let $T_X$ be
$T_{\rm in}$ with all these blocks copied to $vD$. Then
\begin{equation}\label{eq:residuegain}
 \begin{aligned}
 \frac{J(T_v^+)-H(T)-B_{\rm in}}{l}
 &\ge \frac{J(T_X)-H(T)-B_{\rm in}}{l}\\
 &\ge \frac{k_0}{t}\ell L_v-O_q((1+\log\log m)^{C_0}).
 \end{aligned}
\end{equation}
In particular $k_0/t=A(1+o(1))$. The implied constants may depend
on the fixed field and the regularity constants.
\end{cor}
\begin{proof}
Take the common multiple $l$ in \cref{prop:esassembly} divisible
also by $tm^8$. Put $b=tA-k_0$, so $0\le b<A$. In each group
of $t$ output indices apply the bijection
\[
     G_A^t\simeq \mathcal X\times G_b
\]
to the $Y_1$ indices on $K_y$. For instance, concatenate the blocks
of $A$ ordinary base-$q$ digits using $G_a\simeq\Z/q^a\Z$.
Take the first $k_0$ digits as the representative in $\mathcal X$ and the
remaining $b$ as the residue in $G_b$. If $b=0$ the last set is a
singleton. This is a bijection of sets, which suffices since we
only reindex the basis vectors. We may append the new indices
at every vertex of $K_y$ and at the center with inverse given by
forgetting them. Every choice of the new indices occurs freely before
the shares are adjoined. Grouping $m^8$ such representatives at a time gives
the desired copies. These operations leave the values, the
assignments up to a bijection, the exact outputs and the admissibility
test unchanged.

At $vD$ each exact $y$ gives its own $Y_1$ by \eqref{eq:asyw}.
Thus $T_X$ is a local image of $T_v^+$. For the reverse estimate
start with $T_X$. The proof of the reverse bound in
\cref{prop:esassembly} allows us to add $Y_0$ at $D$ without increasing $J$ even with
these copies present. Indeed the knowledge of the shares and
of the corrections persists. Since $0<v\le1$, we may copy $Y_0$
anywhere on $[O,D]$ without changing the value. By \cref{lem:erfreveal} copying each remaining $G_b$ index from $K_y$ to $vD$ increases $J$ by at most $b\ell L_v$. Inverting the bijection there supplies all $Y_1$,
and together with $Y_0$ gives every $y$. Consequently
\[
 J(T_X)\le J(T_v^+)\le J(T_X)+(l/t)b\ell L_v .
\]
Apply \eqref{eq:assharp} with $M_v=A\ell L_v$ and use
$A-b/t=k_0/t$. Finally $A/(1+A/k_0)\le k_0/t\le A$ and
$A/k_0\to0$.
\end{proof}

For $\chi_8$ the field is $\Q(\sqrt2)$. For example, take a
sufficiently large admissible split prime $q$, put
\[
 r=\min\{j\ge0:q^{j+1}>40m^{2+32\delta_1}\},
 \qquad k_0=r+1+A.
\]
Then $q^{k_0}=m^{2+32\delta_1+o(1)}$. We may use the balanced
representatives for $\mathcal X$, choosing opposite lifts for
opposite residues since $q$ is odd. The preceding calculation
recovers this entire set at the last point. Its initial copies
belong to the triangle $K_y$. No estimate for transporting a
single indicator from two collinear sites is being used.

\section{Weil's pairing and the last comparison}\label{sec:conclusion}

We return to the question with which we began. At what point
in each of the two arguments do we obtain the sign of Weil's
pairing? Having proved the two estimates used in
\cref{thm:finalsign}, we compare their role with that of the
index theorem for a curve. We then determine the kernel of
the pairing on smooth functions of compact support in both
cases.

\subsection{The two bounds on the same tensor}
\geomstep{geom:compare}{The two places where the sign is decided}
For the curve let $A,B$ be any two complex combinations of normalized
graphs. They are perpendicular to both fibers. Applying the index
theorem to $A-zB$ gives
\[
       |A\cdot\overline B|^2\le
                 (-A\cdot\overline A)(-B\cdot\overline B).
\]
Indeed for $B$ nonzero numerically take
$z=(A,B)_C/(B,B)_C$ and expand. If $B$ is numerically zero the
mixed entry vanishes. This proves the bound on the mixed prime
sum on p.~\pageref{geom:tilt} directly from intersection theory.

Over $\Q$ we have the twisted intersections
\eqref{eq:twistedvertical} and \eqref{eq:cellpolar}. The latter
gives the two lengths in \eqref{eq:actualdefect} before any
comparison. Over $\Q$ we have now proved positivity in
\cref{thm:finalsign}. For curves we give the intersection
argument in the last subsection. The following comparison
locates the extra step required by inversion. Here $A$ is a
combination of normalized graphs and $Z=Z(f)$ is the class of
\cref{thm:branch}.

\begin{center}\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.44\linewidth}@{\hspace{.04\linewidth}}>{\raggedright\arraybackslash}p{.51\linewidth}@{}}
\toprule
On the square of the curve & On the two exceptional chains\\
\midrule
The index theorem gives $-A\cdot\overline A\ge0$. &
The index theorem gives $-Z\cdot\overline Z\ge0$.\\
This is the required square. &
The required square is $-Z\cdot\iota^*\overline Z$.\\
The mixed bound follows by varying the combination of graphs. &
The mixed bound follows once the arithmetic estimates exclude a negative direction.\\
\bottomrule
\end{tabular}
\end{center}

Suppose, then, that the sign fails.
By \cref{cor:twotest} this would be visible on two tests even if
the original witness involved many rows. The same leading term gives a violation for one fixed form
in \eqref{eq:fixedratio} and, after rounding, the common prime
surplus in \eqref{eq:esbands}. We use the latter to exhaust
the available height. The surviving restriction is measured
in units of $A$ additional digits, exactly the kernel counted on
p.~\pageref{geom:jetgain} in equal characteristic. We must prove
its size for the arithmetic array itself. The two estimates doing so
are \cref{prop:esupper,prop:esassembly}. Neither the index form for
local losses nor the angular index form by itself supplies this step.

The deduction from these bounds is given in the proof of
\cref{thm:finalsign} on p.~\pageref{thm:finalsign}, followed by
the proof of \cref{thm:main}.

\begin{cor}[The two geometric projections]
On the two chains of\/ \S\ref{sec:surface}
one has $\|(I-L_N)a\|<\|(I+L_N)a\|$ for each $a\ne0$.
\end{cor}
\begin{proof}
Apply \cref{thm:cellindex} to the zero conclusion of
\cref{thm:main}, then use \eqref{eq:actualdefect}. In particular
$\det H_{N+1}/\det H_N>0$. The involution still exchanges every
pair of corresponding exceptional curves.
\end{proof}

\begin{cor}[The successive restrictions]\label{guide:vandermonde}
For every $b>1/2$ and every $n=N+1$ the two lines of\/ \S\ref{sec:two} are distinct. The kernel bundle is $\mathcal O(-1)^{\oplus2}$. With an arbitrary fixed ordering of the distinct zeros,
\[
 \det K_N=
 \sum_{\rho_0<\cdots<\rho_N}
    \left(\prod_{j=0}^N w_{\rho_j}\right)
    \prod_{i<j}|\lambda_{\rho_i}-\lambda_{\rho_j}|^2>0 .
\]
\end{cor}
\begin{proof}
By \cref{thm:main}, $w_\rho>0$ and $|\lambda_\rho|=1$. Truncate the Gram matrix in \eqref{eq:moment} to finitely many atoms, apply Cauchy--Binet to the weighted evaluation matrix of the monomials, and use the Vandermonde formula. The entries converge absolutely. The finite sums on the right increase to the indicated sum and every choice of $n$ distinct atoms contributes strictly positively. Now apply \cref{prop:two}.
\end{proof}

\subsection{Strict positivity and the kernel of the pairing}
\begin{thm}[Strict positivity on compactly supported tests]\label{thm:strict}
For either completion in \cref{thm:finalsign} one has
\[
              \mathcal W_\xi(f,f)>0
              \qquad(0\ne f\in C_c^\infty(\R)).
\]
In fact the gaps between consecutive \emph{distinct} positive zero
ordinates tend to zero.
\end{thm}
\begin{proof}
By \cref{thm:main} all zeros of $\xi$ are $1/2+i\gamma$ with $\gamma$
real. For $T>2$ and $\Re(z)>0$ define
\[
 P_T(z)=\frac12\left(\frac{\xi'}\xi(1/2+z+iT)+\frac{\xi'}\xi(1/2+z-iT)\right)
       =\sum_\gamma m_{1/2+i\gamma}\frac{z}{z^2+(T-\gamma)^2}.
\]
To obtain the second equality use \eqref{eq:appproduct} with a
symmetric truncation, replace $\gamma$ by $-\gamma$ in the second
sum and then combine the two fractions. The resulting series is
normally convergent on compact subsets of the half-plane for each
$T$ by the zero count. For real $x>1/2$, $P_T(x)$ is the real part
of $(\xi'/\xi)(1/2+x+iT)$. Since $1/2+x>1$, the logarithmic derivative of the
Euler product is bounded by the absolutely convergent series of
$(\log p)p^{-k(1/2+x)}$ over $p,k\ge1$. The logarithmic derivative
of the gamma factor contributes $\frac12\log T+O_x(1)$ by Stirling's
formula. Constant factors contribute $O_\xi(1)$ and the pole removals
for $\zeta$ contribute $O_x(1/T)$. Thus
\[
       P_T(x)/\log T\longrightarrow\tfrac12\qquad(x>1/2).
\]

We need the same limit for each fixed $x>0$. On any compact subset
$B$ of the right half-plane there is $C_B$ such that
\[
       \left|\frac{z}{z^2+y^2}\right|
           \le\frac{C_B}{1+y^2}\quad(z\in B,\ y\in\R).
\]
For $|y|>2\max_{z\in B}|z|$ use the triangle inequality, and on
the remaining compact set the denominator never vanishes.
Consequently $|P_T(z)|\le C_B P_T(1)$ by positivity of the
multiplicities. The normalized holomorphic functions are locally
bounded as $T\to\infty$. From every sequence tending to infinity
one can extract a locally uniformly convergent subsequence by the
Cauchy derivative bounds, equicontinuity on compact subsets and
diagonal extraction. Its limit is holomorphic and equals $1/2$
on $x>1/2$. The identity theorem makes it $1/2$ throughout the
half-plane. A sequence contradicting convergence at any one point
would have such a subsequence, which proves the claimed limit.

Suppose that for some $\epsilon>0$ there are arbitrarily large
$T$ with $|T-\gamma|\ge\epsilon$ for every ordinate. For any $x>0$
and $|y|\ge\epsilon$ we have
\[
 \frac{x}{x^2+y^2}\le
       x(1+\epsilon^{-2})\frac1{1+y^2}.
\]
Choose $x$ with $x(1+\epsilon^{-2})<1/2$. Termwise comparison gives
$P_T(x)\le P_T(1)/2$, contradicting the two limits. Hence every
sufficiently large interval of fixed positive length contains an
ordinate. In particular the gaps tend to zero, and the number of
distinct ordinates in $[0,R]$ divided by $R$ tends to infinity.
Indeed for any fixed $A>0$ all sufficiently late disjoint open
intervals of length $1/A$ in a consecutive partition contain
distinct ordinates, giving lower limit at least $A$.

Now if the asserted strict inequality fails, \cref{thm:finalsign}
gives equality and the sum of squares in \eqref{eq:weilform} forces
$\widehat f(\gamma)=0$ at every distinct ordinate. If $f$ is
supported in $[-B,B]$ then $|\widehat f(z)|\le\|f\|_1e^{B|z|}$.
A nonzero such entire function has only $O_f(R)$ zeros in $|z|\le R$
by Jensen's estimate on the disk of radius $2R$, after removing a
possible zero at the origin. This contradicts what was just proved.
Thus $\widehat f$ vanishes identically, and Fourier inversion gives
$f=0$.
\end{proof}

\begin{cor}[The untwisted intersection formula]\label{cor:weilspace}
Let $\xi$ be either completion of \cref{thm:finalsign}. In the space
constructed in \cref{thm:verticalmodel} one has
\begin{equation}\label{eq:actualintersection}
 \mathcal W_\xi(f,g)=-D_f\cdot\overline{D_g}
      =-\lim_{n\to\infty}D_f^{(n)}\cdot\overline{D_g^{(n)}} .
\end{equation}
Here $D_f^{(n)}$ is the truncation after $n$ orbits. For real
test functions there is also a realization by real classes with
$\mathcal W_\xi(f,g)=-D_f^{\R}\cdot D_g^{\R}$.
\end{cor}
\begin{proof}
By \cref{thm:finalsign,thm:verticalmodel}, the involution fixes
the entire exceptional space. This gives the first equality.
Cauchy--Schwarz gives the second. By \cref{thm:strict} and density
the map $f\mapsto D_f$ identifies the completion for Weil's norm
isometrically with this Hilbert space. Translation $f(x)\mapsto
f(x-a)$ acts by the diagonal unitary $e^{ia\gamma}$ on coordinates.

For the real statement, the completions under consideration
are real on the real axis. Hence the real ordinates occur in pairs
$\pm\gamma$ of equal multiplicity, apart from zero. For $f$ real,
$\widehat f(-\gamma)=\overline{\widehat f(\gamma)}$. For each
$\gamma>0$ replace its two coefficients at $\gamma,-\gamma$ by
\[
 \sqrt{2m_{1/2+i\gamma}}\,\Re(\widehat f(\gamma)),\qquad
 \sqrt{2m_{1/2+i\gamma}}\,\Im(\widehat f(\gamma)),
\]
in that order, keeping the real coefficient at zero if present.
The ordinary real scalar product of the new pairs for $f,g$ is
$2m_{1/2+i\gamma}\Re(\widehat f(\gamma)\overline{\widehat g(\gamma)})$,
the contribution of the two ordinates. Summation proves the
assertion. In the real coordinates translation rotates this plane
through $a\gamma$.
\end{proof}

\geomstep{geom:fixed}{Can translation act by normalized pullback alone?}
The classes in \cref{cor:weilspace} give the untwisted pairing.
On the other hand \cref{thm:branch} gives the power maps on a
specified surface, with two extra factors in \eqref{eq:rvcov}.
We ask whether we can have both the untwisted pairing and
normalized pullback alone on this surface.

\begin{prop}[The obstruction on a fixed branch]\label{prop:fixedbranch}
Fix an integer $n>1$. In the completed exceptional space of
\cref{prop:rvmodel}, even allowing both branches, there is no
assignment $f\mapsto E_f$ on $C_c^\infty(\R)$ satisfying
\[
 -E_f\cdot\overline{E_g}=\mathcal W_\xi(f,g),\qquad
 E_{T_{\log n}f}=n^{-1/2}\pi_n^*E_f
\]
for all $f,g$. This assertion requires no hypothesis on tensors.
\end{prop}
\begin{proof}
If the assignment existed, the first equality would imply
positivity. By \cref{thm:verticalmodel} all the ordinates would
be real. Choose one of them, $\gamma_0$, and take
$f(x)=e^{-i\gamma_0x}h(x)$ with $h$ smooth of compact support
and integral one. There is at least one zero, since otherwise
\eqref{eq:appproduct} would make $\xi$ constant, contrary to
its growth on the positive real axis by Stirling's formula.
For $k\ge0$ we would have
\[
 -\big(n^{-1/2}\pi_n^*\big)^k E_f\cdot\overline{E_f}
 =\sum_{\rho=1/2+i\gamma}m_\rho
                |\widehat f(\gamma)|^2 e^{ik\gamma\log n}.
\]
The left side tends to zero. Indeed on each branch $\mathcal J$
identifies the operator on derivatives with translation by
$\log n$. For functions of compact support their translates are
eventually disjoint from the original support, and approximation
in $L^2$ gives the assertion by unitarity.

Multiply by $e^{-ik\gamma_0\log n}$ and average for $0\le k<M$.
The left side still tends to zero. On the right absolute
summability permits passage to the limit, and the geometric
sum leaves precisely the terms with
$(\gamma-\gamma_0)\log n\in2\pi\Z$. Their sum is at least
$m_{1/2+i\gamma_0}>0$, a contradiction.
\end{proof}

On the curve the shift acts on the finite-dimensional span of
the graphs. Its matrix coefficients are finite sums of powers
of numbers of absolute value one. The preceding proof identifies
a difference between that shift and pullback on the vertical
space over $\Q$. It also applies to the two spaces of matrix
classes in \cref{prop:splitclasses} with the indicated dilation.
The following limit explains how much of the analogy survives.

\begin{prop}[A limit of intersections on one branch]\label{prop:movingbranch}
Let $\xi$ be as in \cref{intro:weilform} and take
$f,g\in C_c^\infty(\R)$. For $0<a\le1/4$ there are classes $E_a(f)$ on the first
completed branch such that, for every integer $n\ge1$,
\[
 \begin{aligned}
 E_a(T_{\log n}f)&=n^{-1/2}\pi_n^*E_a(f),\\
 -E_a(f)\cdot\overline{E_a(g)}
                  &=\mathcal W_\xi(f,g)+O_{\xi,f,g}(a).
 \end{aligned}
\]
For fixed $f$ the classes tend weakly to zero as $a\downarrow0$,
that is, their intersections with every fixed class tend to zero.
If\/ $\mathcal W_\xi(f,f)>0$ they do not converge in norm.
\end{prop}

\begin{proof}
By \cref{thm:main} the zeros of $\xi$ have the form
$1/2+i\gamma$ with $\gamma$ real. Use the quotient
\[
 \Theta_a(z)=\frac{\xi(1/2-a-iz)}{\xi(1/2+a-iz)},\qquad
 \widehat{S_a f}(y)=\Theta_a(y)\widehat f(y)\quad(y\in\R).
\]
For $\zeta$ this is Suzuki's function
\cite[\S1.4, (1.7)]{SuzukiRatio}. For the general quotient see
\cite[(2.5)]{SuzukiSelberg}, with exponent one and up to the
constant sign of the functional equation. By \eqref{eq:appproduct}
the quotient is a product, pairing opposite ordinates, of factors
\[
       \frac{-iz-a-i\gamma}{-iz+a-i\gamma}.
\]
Each has modulus at most one in the closed upper half-plane and
modulus one on the boundary. The paired products converge there
locally uniformly, since the denominator has no zero there.
This includes the factor at $\gamma=0$ with its multiplicity.
Hence $S_a$ is unitary on $L^2(\R)$ and commutes with translations.
With $\mathcal L^0=\mathscr E^0\mathcal J$ as in
\cref{sec:mixsurface}, put
\[
          E_a(f)=\mathcal L^0\frac{(1-S_a)f}{\sqrt{2a}} .
\]
This gives the first equality. Expanding the inner product and
using unitarity gives
\[
 -E_a(f)\cdot\overline{E_a(g)}
  =\frac{\langle(1-S_a)f,g\rangle+
                     \langle f,(1-S_a)g\rangle}{2a}.
\]

We compare the first term with $B_f$ of \cref{sec:mixsurface}.
In the inverse Fourier integral for $(1-S_a)f$ move the line
from $y$ to $y+i$. The horizontal strip is free of poles,
$|\Theta_a|\le1$ there and $\widehat f$ decreases faster than
every inverse power uniformly on the strip, by integration by
parts. The vertical integrals therefore tend to zero for each
fixed $x$. Since $e^{-i(y+i)x}=e^xe^{-iyx}$, we obtain
\[
 e^{-x}(1-S_a)f(x)=\frac1{2\pi}\int_\R
       (1-\Theta_a(y+i))\widehat{h_f}(y)e^{-iyx}\,dy,
              \qquad h_f(x)=e^{-x}f(x).
\]
Both arguments of $\xi$ on the shifted line have real part
at least $5/4$. The absolutely convergent logarithmic derivative
of the Euler product and Stirling's formula give bounds
$O_\xi(\log(2+|y|))$ for $\xi'/\xi$ and $O_\xi(1)$ for its
derivative on this strip. The derivative in $a$ of the quotient
is the negative of the quotient times the sum of the two
logarithmic derivatives. Its second derivative is therefore
$O_\xi(\log^2(2+|y|))$. Taylor's formula at $a=0$ gives
\[
 \frac{1-\Theta_a(y+i)}{2a}
     =\frac{\xi'}{\xi}(3/2-iy)+O_\xi(a\log^2(2+|y|)).
\]
By Plancherel and \eqref{eq:rvsymbol},
$e^{-x}(1-S_a)f/(2a)=B_f+O_{\xi,f}(a)$ in $L^2$.
Pair with $A_g=e^xg$ and interchange $f,g$ in the conjugate
term. The sum is $\langle B_f,A_g\rangle+\langle A_f,B_g\rangle$
up to the stated error. Now apply \eqref{eq:rvmixed}.

On every bounded interval the same estimate gives
$\|(1-S_a)f/\sqrt{2a}\|_{L^2}=O(\sqrt a)$, with the constant
depending on the interval and on $\xi,f$. The norms on the
whole line remain bounded by the intersection formula just
proved. Testing first against functions of bounded support and
then using density proves weak convergence to zero. The squared
norms tend to $\mathcal W_\xi(f,f)$, proving the last assertion.
\end{proof}

The use of the zero condition occurs in the upper half-plane
bound for the quotient. The limiting formula thus describes
the geometry after the sign has been established.

\subsection{The full pairing over a finite field}

\begin{prop}[The full kernel in the function-field variable]\label{prop:curvefull}
Let $g>0$ and $\ell=\log q$ in \cref{prop:curvejets}. Choose
$\theta_\omega\in[0,2\pi)$ with $e^{i\theta_\omega}=\omega$.
The ordinates for $\xi_C$ are
$\gamma_{\omega,k}=(\theta_\omega+2\pi k)/\ell$ for $k\in\Z$,
with multiplicities $m_\omega$. For $f\in C_c^\infty(\R)$ put
\[
 R_\omega f(x)=\sum_{j\in\Z}\omega^j f(x+j\ell).
\]
Then the pairing defined by \eqref{eq:weilform} for $\xi_C$ is
\begin{equation}\label{eq:curveperiodW}
 \mathcal W_{\xi_C}(f,h)=
       \ell\sum_\omega m_\omega\int_0^\ell
                   R_\omega f(x)\overline{R_\omega h(x)}\,dx ,
 \qquad
 \operatorname{rad}\mathcal W_{\xi_C}
        =P_{\min}(T_\ell)C_c^\infty(\R).
\end{equation}
Here $T_\ell f(x)=f(x-\ell)$ and
$P_{\min}(X)=\prod_\omega(X-\omega)$ as before.
\end{prop}
\begin{proof}
The ordinates follow by setting $s=1/2+i\gamma$ in $\xi_C(s)$ and solving $1-\omega q^{-i\gamma}=0$. The exponential
change of variable has nonzero derivative there and preserves orders.
Breaking the transform into intervals of length $\ell$ gives
\[
 \widehat f(\gamma_{\omega,k})=
 \int_0^\ell e^{2\pi ikx/\ell}
       e^{i\theta_\omega x/\ell} R_\omega f(x)\,dx.
\]
The last two factors together are smooth and periodic because
$R_\omega f(x+\ell)=\omega^{-1}R_\omega f(x)$.
Parseval on this interval gives \eqref{eq:curveperiodW} for the
pairing, with a factor $\ell$ because the displayed coefficients
use ordinary length. In particular its radical consists precisely
of those $f$ for which every $R_\omega f$ vanishes identically.
Since $R_\omega T_\ell f=\omega R_\omega f$, every element in
the proposed image belongs to the radical.

Conversely let $f$ belong to the radical and fix one frequency
$\omega$. Then $R_\omega f=0$. Define
\[
             u(x)=\sum_{j\ge1}\omega^{j-1}f(x+j\ell).
\]
The sum is locally finite, smooth and zero to the right of the
support. To the left of that support the terms with $j\le0$ in
$R_\omega f$ vanish, so $\omega u(x)=R_\omega f(x)=0$ there as
well. Reindexing gives $u(x-\ell)=f(x)+\omega u(x)$. Thus
$f=(T_\ell-\omega)u$ with $u$ compactly supported. For every other
frequency $\omega'$ the equation
$0=R_{\omega'}f=(\omega'-\omega)R_{\omega'}u$ preserves the
vanishing condition. Successive division gives the reverse inclusion.
The image is nonzero since a nonzero smooth function supported in
an interval of length less than $\ell$ has disjoint translates
at distinct integral multiples of $\ell$.
\end{proof}
\begin{prop}[The intersection formula on the whole test space]\label{prop:wholeintersection}
For $f,h\in C_c^\infty(\R)$ and $0\le x\le\ell$ choose one integer
$M$ large enough that $j+M\ge0$ whenever $f(x+j\ell)$ or
$h(x+j\ell)$ is nonzero, uniformly in $x$. Put
\[
 D_{f,M}(x)=\sum_{j+M\ge0}f(x+j\ell)Z_{j+M}
 \quad\text{in}\quad
 \operatorname{Num}(C\times C)\otimes_\Z\C ,
\]
where $\operatorname{Num}$ denotes divisor classes modulo numerical
equivalence. Then
\begin{equation}\label{eq:curveintersection}
 \mathcal W_{\xi_C}(f,h)=
  -\ell\int_0^\ell
      D_{f,M}(x)\cdot\overline{D_{h,M}(x)}\,dx .
\end{equation}
The integrand is independent of the common shift $M$. The radical
consists exactly of the $f$ for which $D_{f,M}(x)=0$ numerically
for all $x$ and every sufficiently large $M$.
\end{prop}
\begin{proof}
Compact support gives a finite common interval of indices. Apply
\eqref{eq:graphsesqui} at each $x$. The polynomial in $\omega$ for
the first divisor has value $\omega^M R_\omega f(x)$ and the
second has value $\omega^M R_\omega h(x)$. The two extra factors
cancel in the Hermitian product. Integration gives
\eqref{eq:curveperiodW}, including its factor $\ell$. Each class
is perpendicular to both fibers. By the Hodge index theorem the
negative intersection of a class with its conjugate is a sum of
the nonnegative squared norms of its real and imaginary parts.
It is zero precisely for the zero numerical class. Continuity
shows that a vanishing integral for $h=f$ forces this at every
$x$. Conversely vanishing of the classes annihilates every
pairing. This also identifies the radical with the image in
\cref{prop:curvefull}.
\end{proof}

\geomstep{geom:translation}{Translation, Frobenius and the two successive rows}
The graph operator defined on p.~\pageref{geom:shift} lets us remove
the choice of $M$ in \eqref{eq:curveintersection}. Set
\[
  \mathscr Z_f(x)=\sum_{j\in\Z} f(x+j\ell)U_C^jZ_0,\qquad
                         \ell=\log q .
\]
Negative powers are defined since $U_C$ is unitary. At each $x$
there are only finitely many terms. On the fundamental interval this
is $U_C^{-M}D_{f,M}(x)$, so the pairing is the integral of
$(\mathscr Z_f(x),\mathscr Z_h(x))_C$ for the measure $\ell\,dx$.
Reindexing the sum gives
\[
 \mathscr Z_f(x+\ell)=U_C^{-1}\mathscr Z_f(x),\qquad
 \mathscr Z_{T_a f}(x)=\mathscr Z_f(x-a),\qquad
 \mathscr Z_{T_\ell f}(x)=U_C\mathscr Z_f(x).
\]
The completion of the test space modulo the radical is exactly
$L^2([0,\ell],\mathscr Z,\ell\,dx)$. Indeed, for $\psi$ smooth
and supported in $(0,\ell)$ take $f(t)=\psi(t-j\ell)$.
On this interval the resulting section is $\psi(x)Z_j$ for
$j\ge0$. These functions span a dense subspace since the $Z_j$
span $\mathscr Z$ and the scalar test functions are dense in $L^2$.
Thus a displacement by $\log q$ really acts on the classes by
normalized Frobenius.

There is a second operation, common to both logarithmic variables,
which advances the Cayley rows. In either completed space translations
form a strongly continuous unitary group. On the curve this follows
from the displayed formulas, first for test functions by continuity
and compact support on bounded intervals of translation, then by
density. Over $\Q$ use \cref{cor:weilspace} and dominated convergence
for the square-summable coordinates. For $b>1/2$ define bounded
operators by
\[
   B_b v=\int_0^\infty e^{-bt}T_t v\,dt,\qquad
                           V_b=1-2b B_b .
\]
The integral converges in norm and $\|B_b\|\le1/b$. Replacing
$T_t$ by $T_{-t}$ gives the adjoint. In $B_b^*B_b$ integrate
$e^{-b(s+t)}T_{t-s}$ over $s,t\ge0$. On $t\ge s$ put $a=t-s$.
The integral in $s$ gives $1/(2b)$ and the contribution is
$B_b/(2b)$. The other half gives $B_b^*/(2b)$. The norm bound
justifies Fubini and the translations commute, whence
\[
 B_b^*B_b=B_bB_b^*=(B_b+B_b^*)/(2b),\qquad
                          V_b^*V_b=V_bV_b^*=1 .
\]
In the zero coordinates $T_t$ has multiplier $e^{it\gamma}$.
On the curve this also follows directly from the transform in
\eqref{eq:weilform}. Thus $V_b$ has multiplier
\[
        1-\frac{2b}{b-i\gamma}
                       =\frac{i\gamma+b}{i\gamma-b}
                       =\lambda_{1/2+i\gamma}.
\]
The transform of $u_j$ in \cref{prop:return} now gives
$V_bu_j=u_{j+1}$. Indeed the $j$-th coordinate function of the
sequence of tests has transform $\lambda_{1/2+i\gamma}^j/(b-i\gamma)$.
Multiplication by $\lambda_{1/2+i\gamma}$ gives the next transform
at every ordinate. These evaluations separate the classes in the
completion, since the square of the norm is the weighted sum
of their squared absolute values. The cutoff argument there applies on the curve
as well, since the ordinates are finitely many arithmetic progressions
and $\sum_\gamma m_{1/2+i\gamma}/(1+|\gamma|^2)<\infty$.
Over $\Q$ this is precisely $L_b$ of p.~\pageref{geom:twist} in
the exceptional coordinates. Its unitarity for the ordinary norm
uses the sign established in \cref{thm:finalsign}. On the curve
$T_\ell$ advances the graph index and $V_b$ advances the Cayley
index. These two operations explain why the degree matrix can
have a kernel while, for $g>0$, every finite Cayley matrix is
nonsingular.

\begin{para}[What the intersection formulas assert]
On the curve, the Frobenius graphs determine the classes of
\eqref{eq:curveintersection} before the zeros have been computed.
In \eqref{eq:twistedvertical} the zeros index the blowups and
determine the involution on their span. After the arithmetic proof,
\eqref{eq:actualintersection} realizes the Weil pairing by a limit
of intersection numbers extended by complex bilinearity. The limiting vectors need not
be divisors on any one finite model. In contrast, the classes $Z_N(a)$ of
\eqref{eq:cellpolar} use the prime powers below $N$ and the
archimedean and pole data. They determine the index and growth
exponents directly. Their intersection still contains inversion,
which becomes the interchange of the two primes in
\cref{prop:splitclasses,cor:splitfinite}. On a single branch
\cref{prop:movingbranch} gives a limit of intersections, although
the classes themselves tend weakly to zero. In the construction
from zeros the truncations converge in norm.
\end{para}

\begin{para}[The two prime formulas]
For $k=f*h^*$ expand the two finite sums at each $x$ on the right
of \eqref{eq:curveperiodW}. Group the terms with $j-l=r$ and put
$y=x+l\ell$. As $l$ runs through the integers the intervals in $y$
tile the line, so their integral is
$\int_\R f(y+r\ell)\overline{h(y)}\,dy=k(r\ell)$. We obtain
\[
 \mathcal W_{\xi_C}(f,h)
 =\ell\left(2g k(0)+
       \sum_{r\ge1}p_r\big(k(r\ell)+k(-r\ell)\big)\right),
 \qquad p_r=\sum_\omega m_\omega\omega^r .
\]
We used conjugation symmetry to combine opposite indices.
In the odd degree quadratic example of \eqref{eq:quadgraph} this is
\[
 2g\ell k(0)-
 \sum_{\mathfrak p,\nu\ge1}
 \frac{\chi_d(\mathfrak p)^\nu \log \mathrm N\mathfrak p}
      {(\mathrm N\mathfrak p)^{\nu/2}}
 \big(k(\nu\log\mathrm N\mathfrak p)+k(-\nu\log\mathrm N\mathfrak p)\big)
\]
with $\mathrm N\mathfrak p=q^{\deg\mathfrak p}$. Compare term by
term with \eqref{eq:primeweil}. The single diagonal term $2g\ell k(0)$
has as its counterpart the conductor and gamma terms for the primitive
nonprincipal character. The two pole terms occur for $\zeta$.
\end{para}

Thus the same square-free polynomial gives the kernel on the
degree side and the radical on the full logarithmic test space
of the curve. There is no contradiction with strict positivity of
every finite Cayley matrix for $g>0$ in \cref{prop:curvejets}.
A nonzero
polynomial in the Cayley coordinate cannot vanish at infinitely
many distinct points of the circle. A Fourier transform of a
compactly supported function can vanish on finitely many arithmetic
progressions. It is the density argument of \cref{thm:strict} that
rules out the analogous radical over $\Q$.

\begin{rem}[The two involutions]\label{rem:directindex}
For a curve the sign follows from the Hodge index theorem
applied to combinations of the normalized graphs of Frobenius.
Over $\Q$, the sign follows from the arithmetic argument of
\cref{thm:finalsign}. In the construction indexed
by zeros it follows that $\iota^*$ fixes every class, by
\cref{thm:verticalmodel}. In particular the pairing there
is ordinary negative intersection.

In the construction from prime powers the class
$E_1^0-E_1^\infty$ on $S_2$ is nonzero and changes sign
under $\iota^*$. Here the arithmetic conclusion concerns
the classes of test functions. For every nonzero smooth
compactly supported $f$ it gives
$\|E^-\|<\|E^+\|$ by \cref{thm:strict} and the
identity of \cref{sec:splitclasses}. The distinction can
be seen already on an arbitrarily short interval. By
\cref{prop:splitprojection}, projection onto the span of
a finite collection of conjugate pairs of matrix classes
can reverse the inequality. In \eqref{eq:cellpolar} the
first component lies in the space of projection, and this
is precisely what preserves the mixed intersection.
\end{rem}

\section*{Further comparisons}

We compare our interpretation of the prime terms by intersections
with related work. We then discuss what the singular values
in \cref{thm:twokernels} tell us about the distances of the zeros
from the critical line. The table at the end collects the
comparisons with curves made throughout the paper.

\subsection*{Intersections and the distribution of zeros}
For the use of intersection matrices of Frobenius graphs to bound
the number of points of a curve see Hallouin and Perret \cite{HP}.

An interpretation of prime weights by vertical intersections
also occurs in Le Blanc \cite[Theorem~1.3]{LeBlanc}. For $\zeta$
he obtains $\Lambda(n)$ for $n>1$ as the degree of the vertical part
of the intersection of a marked graph with its pullback on
a formal plane. Here a single fiber serves for all $n$. The
incidence matrix $B_N(n)$ records where the pullback meets
the exceptional curves. The coefficient of this matrix comes
from the Euler product. Together with the archimedean terms
these matrices give the polarized form for two arbitrary
linear combinations of the interval tests.

Several results concern the greatest distance of a zero
from the critical line. For $\zeta$, McGreevy
\cite[Theorem~2.1(iii), (vi)]{McGreevy} states the index
formula on the full test space and obtains the greatest
displacement, interpreted as a supremum, from exponential
growth under translation. For Dedekind zeta functions, B.~Liu
\cite[Theorem~12.2 and Corollary~12.4]{LiuIntervals}
recovers the supremal displacement from a bound on
Frobenius correlations, already for two intervals of fixed
width. See also \cite[Theorem~2.1 and \S3]{LiuFrob}.

Chen \cite[Theorem~15.1(3)]{Chen} recovers the supremal
displacement among the zeros and poles in the open strip of
all irreducible Artin factors of a fixed Galois extension of $\Q$.
When this displacement is positive, it is the exponential growth
rate of the positive part of the largest eigenvalue of a matrix
formed from unramified primes.

The distinction in \cref{thm:twokernels} concerns both
the spaces and the individual singular values. We prescribe
the subdivisions, remove the weighted mean on each, and
obtain a limit for \emph{every} $k$. No supremum over
separations of the intervals is taken. For instance, two
distinct zeros to the right of the line with the same
real part give two independent conditions in the proof.
A multiple zero at a single point gives just one.

\subsection*{Where the arguments over the two fields meet}
\phantomsection\label{guide:curves}

The following table indicates where we compare the constructions
over number fields with the corresponding operations on a curve.
The page references lead to the formulas or arguments on which
each comparison rests.

\begin{center}\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}p{.402\linewidth}@{\hspace{.035\linewidth}}p{.417\linewidth}@{\hspace{.018\linewidth}}r@{}}
\toprule
Over a finite field & Over the rationals & Pages\\
\midrule
Power maps and normalized graphs & Projected pullbacks on a single fiber &
\pageref{eq:incidence}, \pageref{eq:cellmap}\\
Relations persist under Frobenius & Recovery from two later columns &
\pageref{eq:jump}\\
Iteration of Frobenius & Subdivisions by one power map &
\pageref{thm:oneblock}, \pageref{thm:twokernels}\\
Frobenius advances the graph & The Cayley multiplier advances a row &
\pageref{geom:shift}, \pageref{geom:twist}\\
Degree of a restriction determinant & Quotient of successive determinants &
\pageref{prop:graphdet}, \pageref{geom:residual}\\
Character sum over extensions & Mixed entry of the explicit formula &
\pageref{geom:exactprime}, \pageref{geom:tilt}\\
Removing the two fiber degrees & Polarization of the local height losses &
\pageref{geom:polar}\\
The equation of the graph & Valuation of the exponential series &
\pageref{geom:lift}\\
Degree of a nonzero minor & One tensor at every place &
\pageref{geom:degree}\\
First nonzero normal coefficient & Multiplicities and the height bound &
\pageref{geom:survival}\\
Dimension of the space of jets & Increase after subtracting the initial value &
\pageref{geom:jetread}\\
Boundary divisors on a blown-up square & Angular pairing and width of the output &
\pageref{geom:fan}, \pageref{geom:negative}\\
Free higher coefficients at a point & Independent digits after the carries &
\pageref{geom:jetgain}\\
Hodge index on the graph span & Sign obtained by the tensor comparison &
\pageref{geom:compare}\\
Translation by $\log q$ & Translation and normalized pullback &
\pageref{geom:translation}, \pageref{geom:fixed}\\
\bottomrule
\end{tabular}
\end{center}

\appendix
\section{Quadratic fields and the analytic facts used in the proof}\label{app:analytic}
We collect the facts about a fixed quadratic field used in
\cref{sec:esprime}. After identifying its character, we prove
the functional equations and give the estimates needed to
count and pair the zeros. Finally we show that infinitely
many rational primes split into principal prime ideals.
Here $s$ denotes the variable of the Dirichlet series.

\subsection{The field and the character}
An odd prime power contributes at most the Legendre symbol to a
quadratic character. Indeed the kernel of reduction to the prime has
odd order and the multiplicative group of the residue field is cyclic.
At $2$ every odd square is $1$ modulo $8$, and conversely such an integer
is a square modulo every $2^j$. To pass from $j\ge3$ to $j+1$ add
$2^{j-1}$ to an odd root if necessary, changing its square by $2^j$
modulo $2^{j+1}$. Thus the nontrivial primitive possibilities at $2$
are the signs
\[
 (-1)^{(n-1)/2},\qquad (-1)^{(n^2-1)/8},\qquad
 (-1)^{(n-1)/2+(n^2-1)/8}
\]
on odd $n$, of conductors $4,8,8$.
For each odd prime $p$ in the conductor take $p^*=(-1)^{(p-1)/2}p$
and for the above three signs take respectively $-4,8,-8$. The product
of the indicated factors is $d_\chi$.

To check the signs, the absolute values of the least absolute residues of
$a,2a,\ldots,((p-1)/2)a$ modulo $p$, for $p\nmid a$, permute
$1,\ldots,(p-1)/2$. Multiplication and Euler's criterion show that
$(a/p)$ is $(-1)^e$ where $e$ counts negative least absolute residues.
For $a=2$ this is $e=(p-1)/2-\lfloor p/4\rfloor$. For odd positive $a$
sum the ordinary reductions modulo two. Replacing a negative least absolute
residue by its ordinary residue changes the parity once, so
$e\equiv\sum_{1\le j\le(p-1)/2}\lfloor ja/p\rfloor\bmod2$.
For distinct odd primes $a,p$ the two floor sums with roles
interchanged count the two sides of $ja=kp$ in the rectangle
$1\le j\le(p-1)/2$, $1\le k\le(a-1)/2$. No point is on the diagonal.
This proves reciprocity, and $(-1/p)=(-1)^{(p-1)/2}$ follows from
Euler's criterion. Consequently at an odd unramified prime $r$ the
value of $\chi(r)$ is $(d_\chi/r)$, while at an unramified $2$ it is
positive precisely for $d_\chi\equiv1\bmod8$.

Let $n$ be the square-free radicand of $\Q(\sqrt{d_\chi})$.
The trace and norm tests give the
basis $1,(1+\sqrt n)/2$ for $n\equiv1\bmod4$ and $1,\sqrt n$ otherwise.
In fact twice the rational part is integral, and the discriminant of
the element shows that twice the coefficient of $\sqrt n$ is integral
by square-freeness. The norm imposes the stated parities. The basis
discriminant is $n$ or $4n$, respectively. To see that this
is $d_\chi$, the product of the odd factors $p^*$ is $1$ modulo
$4$. Without an even factor it equals $n$. With the factor $-4$
its negative is $n\equiv3\bmod4$, and with $\pm8$ the radicand
is even. In both latter cases $d_\chi=4n$.
Reduction of the minimal polynomial of the second basis element gives
two distinct roots, an irreducible quadratic, or a repeated root
according as the unramified sign is positive, negative, or the prime is
ramified. At $2$ in the odd discriminant case the constant coefficient
$(1-n)/4$ is even precisely for $n\equiv1\bmod8$. This gives
\eqref{eq:factor}.

Here are details about ideals used below. The ring of integers is
finite free over $\Z$, integrally closed by transitivity of integrality,
and every nonzero prime is maximal since it contains the norm of a
nonzero element and its quotient is a finite domain. At such a prime
its localization $R$ has principal maximal ideal $\mathfrak m$. Indeed
for nonzero $a\in\mathfrak m$ the quotient by $(a)$ is Artinian,
being a localization of a finite ring. Take $b\notin(a)$ with
$\mathfrak m b\subset(a)$ by using the last nonzero power of the
maximal ideal in this quotient. Then $z=b/a$ lies outside $R$, and
$z\mathfrak m\subset R$. If $z\mathfrak m\subset\mathfrak m$, writing
multiplication on generators and taking the characteristic determinant
makes $z$ integral, a contradiction. Thus $z\mathfrak m=R$. Every
nonzero ideal contains a power of $\mathfrak m$ by the same Artinian
argument and is therefore a power of this principal ideal. The
nilpotence used here follows by stabilization of powers and the
determinant argument applied to $M=\mathfrak m M$ for a finite module
over a local ring. Globally only finitely many primes contain a given
nonzero ideal. Equality can be checked locally, since a nonzero element
of a quotient survives at a maximal ideal containing its annihilator.
This proves factorization. Invertibility follows by factoring a
principal ideal contained in the given ideal. The successive local
quotients have dimension one over the residue field, so norms multiply.
This also gives the product formula with our weights by computing the
determinant of multiplication on the integral lattice and then clearing
denominators.

\subsection{The Gaussian, the functional equations and the strip}\label{app:continuation}

In this subsection $\chi$ is primitive, quadratic and nonprincipal,
$D_\chi$ is its positive conductor, and $\chi(-1)=(-1)^\kappa$
with $\kappa=0$ or $1$. We shall treat
the two functions
\[
 \Lambda_0(s)=\pi^{-s/2}\Gamma(s/2)\zeta(s),\qquad
 \xi(s,\chi)=
 (D_\chi/\pi)^{(s+\kappa)/2}\Gamma((s+\kappa)/2)L(s,\chi).
\]
The two entire completions are $\xi(s)=\tfrac12 s(s-1)\Lambda_0(s)$
and $\xi(s,\chi)$, respectively.

\begin{para}[The gamma factor]
For $\Re(z)>0$ put $\Gamma(z)=\int_0^\infty e^{-x}x^{z-1}\,dx$.
Successive integrations by parts give
\[
 \int_0^N(1-x/N)^N x^{z-1}\,dx
    =\frac{N^z N!}{z(z+1)\cdots(z+N)}.
\]
Indeed after $x=Ny$ integrate $y^{z-1}$ first, then $y^z$,
and continue until the remaining power of $1-y$ is zero.
On extending by zero beyond $N$, the integrand is bounded
in absolute value by $e^{-x}x^{\Re(z)-1}$ and converges to the
integrand defining $\Gamma$. Thus the right side tends to
$\Gamma(z)$. Its reciprocal tends to
\[
  z e^{\gamma_{\rm E} z}\prod_{n\ge1}(1+z/n)e^{-z/n},
  \qquad \gamma_{\rm E}=\lim_{N\to\infty}
         \left(\sum_{n=1}^N\frac1n-\log N\right).
\]
The limit defining Euler's constant $\gamma_{\rm E}$ exists by comparison of $1/n$ with
$\log(1+1/n)$, whose difference is $O(n^{-2})$.
On each fixed disk the logarithms of the tail factors are
$O(|z|^2/n^2)$, by the Taylor expansion for $n>2|z|$.
Thus the reciprocal product is entire, with simple zeros at
$0,-1,-2,\ldots$ and no others. On $\Re(z)>0$ the product of
the two limits is one. This continues $\Gamma$ meromorphically
and proves it has no zeros. Logarithmic differentiation gives
\begin{equation}\label{eq:appdigamma}
 \frac{\Gamma'}{\Gamma}(z)
   =-\gamma_{\rm E}-\frac1z+
             \sum_{n\ge1}\left(\frac1n-\frac1{n+z}\right).
\end{equation}
For $\Re(z)$ in a fixed bounded interval and $|\Im(z)|\ge1$ this is
$O(\log(2+|z|))$. In fact the sum of $1/n$ for $n\le2|z|$
has that bound, and the corresponding $1/(n+z)$ have total
absolute value at most $2|z|/|\Im(z)|$. The remaining terms
are bounded by $2|z|/n^2$.
\end{para}

\begin{para}[Periodization in each residue class]
For period $D$ the Fourier coefficient of index $k$ uses the
exponential $e^{-2\pi ikx/D}$. Thus our convention gives the
frequency $-2\pi k/D$. In general
$\widehat f(-2\pi y)=\int_{\R}f(x)e^{-2\pi i xy}\,dx$.
For $a>0$ and $\kappa\in\{0,1\}$ put $f(x)=x^\kappa e^{-\pi a x^2}$. Then
\[
 \widehat f(-2\pi y)
       =a^{-1/2}(-iy/a)^\kappa e^{-\pi y^2/a}.
\]
For $\kappa=0$ the value at zero is $a^{-1/2}$ by squaring
the Gaussian integral and using polar coordinates. Differentiation
in $y$ and integration by parts in $x$ give
$\frac{d}{dy}\widehat f(-2\pi y)=-(2\pi y/a)\widehat f(-2\pi y)$.
Multiplying the Gaussian by $x$ amounts to differentiating this
transform with respect to $y$ and dividing by $-2\pi i$, giving the
other case. The same Gaussian integral, with $x^2$ as variable,
gives $\Gamma(1/2)=\sqrt\pi$.

For either choice of $f$ and any integer $D\ge1$, the function
$\sum_{j\in\Z}f(y+jD)$ is continuous and periodic of period $D$
by uniform convergence on compact intervals. Its Fourier
coefficient of index $k$ is $D^{-1}\widehat f(-2\pi k/D)$, by
integrating over one period and adjoining the translated periods.
These coefficients are absolutely summable. Consequently
\[
 \sum_{j\in\Z} f(y+jD)
       =\frac1D\sum_{k\in\Z}e^{2\pi i k y/D}\widehat f(-2\pi k/D).
\]
For completeness, the continuous difference has every Fourier
coefficient zero. Averaging its translates against
$N^{-1}|\sum_{j=0}^{N-1}e^{2\pi i j y/D}|^2$ with measure $dy/D$
over one period gives zero by expansion. This nonnegative kernel
has integral one and is $O_\epsilon(1/N)$ at distance at least
$\epsilon$ from $D\Z$, by the geometric sum. Uniform continuity
shows that the averages tend uniformly to the difference, proving
the formula.

Take $D=D_\chi$ for the next calculation. Write
\[
 C(k)=\sum_{r\bmod D}\chi(r)e^{2\pi i kr/D},\qquad
 \tau(\chi)=C(1).
\]
If $(k,D)=1$, changing variables by $r\mapsto kr$ gives
$C(k)=\chi(k)\tau(\chi)$ since $\chi$ is real. If $d=(k,D)>1$,
there is a unit $a\bmod D$ with $a\equiv1\bmod D/d$
and $\chi(a)\ne1$. Otherwise $\chi$ on the units would factor
through the units modulo $D/d$, contrary to primitivity.
Here the reduction map is onto, since any unit modulo the
divisor can be lifted while avoiding the further primes by the
Chinese remainder theorem. Multiplication of $r$ by $a$ leaves
the exponential unchanged and multiplies the sum by $\chi(a)$.
Thus $C(k)=0$, again giving $C(k)=\chi(k)\tau(\chi)$.

Set
\[
 \Theta_\chi(t)=\sum_{n\in\Z}\chi(n)n^\kappa e^{-\pi n^2t/D},
 \qquad
 \Theta_0(t)=\sum_{n\in\Z}e^{-\pi n^2t}\qquad(t>0).
\]
The zero term in $\Theta_\chi$ is zero. Use the periodization
formula at $y=r$ with $a=t/D$ and sum with weights $\chi(r)$.
The scalar from the transform and period is
$D^{-1}(D/t)^{1/2}(-i/t)^\kappa$, the remaining factor at $k$
being $k^\kappa e^{-\pi k^2/(Dt)}C(k)$. Taking also $D=1$,
$y=0$, $\kappa=0$ in the unweighted formula gives
\[
 \Theta_\chi(t)=\eta_\chi t^{-\kappa-1/2}\Theta_\chi(1/t),
 \qquad \eta_\chi=\frac{\tau(\chi)}{i^\kappa\sqrt D},\qquad
 \Theta_0(t)=t^{-1/2}\Theta_0(1/t).
\]
Applying the first identity twice shows that $\eta_\chi^2=1$,
since the two terms with $|n|=1$ give
$\Theta_\chi(t)\sim 2e^{-\pi t/D}$ as $t\to\infty$.
Indeed the remaining terms are $O_D(e^{-4\pi t/D})$ for
$t\ge1$, by factoring out this exponential and summing at $t=1$.
No evaluation of the sign is needed.
\end{para}

\begin{para}[Mellin integrals]
For $\Re(s)>1$ integrating $\Theta_\chi(t)t^{(s+\kappa)/2}$
against $dt/(2t)$ on $(0,\infty)$ gives $\xi(s,\chi)$.
The terms at $n$ and $-n$ agree, and the substitution
$x=\pi n^2 t/D$ gives the factor $n^{-s}$ for $n>0$ after
multiplication by $n^\kappa$. Absolute convergence follows by
the same integration with $\Re(s)$ and $|\chi(n)|$. For $\Lambda_0$
one uses $(\Theta_0(t)-1)t^{s/2}$ in the same way. Splitting
at one, putting $t=1/v$ in the lower part, and applying the
transformation formulas gives
\begin{align*}
 \xi(s,\chi)
  &=\frac12\int_1^\infty\Theta_\chi(t)
    \left(t^{(s+\kappa)/2}
      +\eta_\chi t^{(1-s+\kappa)/2}\right)\frac{dt}{t},\\
 \Lambda_0(s)
  &=\frac1{s-1}-\frac1s+
     \frac12\int_1^\infty(\Theta_0(t)-1)
          \left(t^{s/2}+t^{(1-s)/2}\right)\frac{dt}{t}.
\end{align*}
The two rational terms come from integrating
$(t^{-1/2}-1)t^{s/2}$ over $(0,1)$ with measure $dt/(2t)$.
Both integrals over $[1,\infty)$ are entire, since the theta
factors occurring there are $O(e^{-ct})$ for some fixed $c>0$,
and differentiation in $s$ merely adds powers of $\log t$.
It follows that $\xi$ is entire, is real on the real axis and
satisfies
\[
             \xi(1-s)=\eta \xi(s),\qquad
       \eta=1\ \text{for }\zeta,\qquad
       \eta=\eta_\chi\ \text{for }L(s,\chi).
\]
In particular the zeta completion $\xi(s)$ has value $1/2$
at both $s=0,1$. Division by the gamma factors shows that $L$
is entire and $\zeta$ meromorphic with its sole pole at one,
simple with residue one. The pole of $\Lambda_0$ at zero
is canceled by the simple zero of $1/\Gamma(s/2)$.

For later use, with constants allowed to depend on the function,
\begin{equation}\label{eq:appgrowth}
  \log \max_{|s|\le R}|\xi(s)|\ll R\log(2+R)\qquad(R\ge2).
\end{equation}
Indeed the indicated integrals are bounded by a constant times
$\int_1^\infty e^{-ct}t^{R+2}\,dt$ on the disk, and the extra
polynomial factor is $O((1+R)^2)$. Keep $e^{-ct/2}$ for
integration and use
$\sup_{t>0}t^{R+2}e^{-ct/2}=(2(R+2)/(ce))^{R+2}$.
Conversely on the positive real axis both Dirichlet series tend
to one by dominated convergence. For real $v\ge1$,
$\Gamma(v)\ge v^{v-1}e^{-v-1}$ by integrating on $[v,v+1]$.
With $v=s/2$ or $(s+\kappa)/2$ this gives
$\log|\xi(R)|\ge \tfrac12 R\log R-O(R)$ as $R\to\infty$.
Thus the order is exactly one and $\xi$ is not a polynomial.
\end{para}

\begin{para}[Nonvanishing on the boundary]\label{guide:boundary}
For $\Re(s)>1$ unique factorization gives absolutely convergent
Euler products with factors $(1-p^{-s})^{-1}$ and
$(1-\chi(p)p^{-s})^{-1}$. Indeed expansion over a finite prime
set gives the terms supported on those primes, and absolute
convergence permits passage to all primes. The logarithmic
series converge absolutely by comparison with
$\sum_{p}p^{-\Re(s)}/(1-2^{-\Re(s)})$, proving nonvanishing.

Let $Z(s)=\zeta(s)L(s,\chi)$. Its coefficients
$a_n=\sum_{d\mid n}\chi(d)$ are multiplicative. At a prime
power $p^j$ these are $j+1$ for $\chi(p)=1$, one for
$\chi(p)=0$, and $\one_{2\mid j}$ for $\chi(p)=-1$.
Hence $a_n\ge0$ and $a_{r^2}\ge1$. If $L(1,\chi)=0$ then
$Z$ is entire. Its Taylor series at $2$ converges at $1/2$,
where it would give
\[
 Z(1/2)=\sum_{k\ge0}\frac{(3/2)^k}{k!}
                 \sum_{n\ge1}\frac{a_n(\log n)^k}{n^2}
       =\sum_{n\ge1}\frac{a_n}{\sqrt n}.
\]
For each fixed $k$ differentiation at $2$ is justified by
absolute convergence locally, since $(\log n)^k\ll_k n^{1/4}$
and the series converges absolutely for every real exponent
greater than one. Both signs from differentiation and displacement
cancel. All terms are nonnegative, so the interchange is valid
even with an infinite sum. The squares alone give at least
$\sum_{r\ge1}1/r$, a contradiction. Since $L(\sigma,\chi)>0$
by its Euler product for real $\sigma>1$, this proves
$L(1,\chi)>0$. In particular $Z$ has a simple pole there.

Fix $v\in\R\setminus\{0\}$. For $\sigma>1$ one has
\[
        Z(\sigma)^3|Z(\sigma+iv)|^4|Z(\sigma+2iv)|\ge1.
\]
In fact the logarithm of the left side is
\[
 \sum_p\sum_{j\ge1}\frac{1+\chi(p)^j}{j p^{j\sigma}}
       \big(3+4\cos(jv\log p)+\cos(2jv\log p)\big),
\]
where $p$ ranges over primes. Each bracket is
$2(1+\cos(jv\log p))^2$. A zero at $1+iv$ would make the
left side $O((\sigma-1)^{4-3})$ as $\sigma\downarrow1$,
since $Z$ is regular at $1+2iv$. Thus neither factor vanishes
at $1+iv$. The identical
argument with $\zeta$ alone uses numerator one.

The completed functions are therefore nonzero on $\Re(s)\ge1$.
Reflection gives nonvanishing on $\Re(s)\le0$, so every zero
of $\xi$ is in $0<\Re(s)<1$. For the uncompleted functions on
$-1/2\le\Re(s)\le0$ only $s=0$ requires further attention.
There $\zeta$ is nonzero since the poles of $\Lambda_0$ and
$\Gamma(s/2)$ are both simple. The order of $L(s,\chi)$ there
is one for $\kappa=0$ and zero for $\kappa=1$.

One further sign will be useful. The pairing of consecutive
terms in the alternating series gives
\[
  (1-2^{1-s})\zeta(s)
       =\sum_{j\ge1}\big((2j-1)^{-s}-(2j)^{-s}\big).
\]
This follows first on $\Re(s)>1$ by subtracting twice the
even terms. Each difference equals
$s\int_{2j-1}^{2j}x^{-s-1}\,dx$, so the series converges
normally on $\Re(s)>0$. The singularity on the left at one
is removable. By continuation and positivity of each
difference on the positive real axis, $\zeta(s)<0$ for
$0<s<1$.
\end{para}

\subsection{Counting and pairing the zeros}\label{app:pairing}

\begin{para}[The count and the tail]
Let $m_{1/2}$ be the order of vanishing at $1/2$, possibly zero.
Put $G(u)=\xi(1/2+u)/u^{m_{1/2}}$, extended across $u=0$.
The first nonzero Taylor coefficient gives $\eta=(-1)^{m_{1/2}}$,
so $G$ is even. For each distinct zero $\rho=1/2+i\gamma$ we
measure distance from $1/2$ by $|\gamma|=|\rho-1/2|$.
Write $N(R)=\sum_{|\gamma|\le R}m_\rho$.
Then
\begin{equation}\label{eq:appcount}
       N(R)\ll R\log(2+R),\qquad
       \sum_{|\gamma|>R}\frac{m_\rho}{|\gamma|^2}
                    \ll \frac{\log(2+R)}{R}\qquad(R\ge2).
\end{equation}
Choose $2R<r<3R$ different from every $|\gamma|$, possible since the
zeros are isolated. On removing the factors
$(u-i\gamma)^{m_\rho}$ for $0<|\gamma|<r$ from $G$, the logarithm
of the absolute value of the quotient is harmonic on a neighborhood
of the closed disk. Its circle average equals its value at zero.
The average of $\log|re^{i\theta}-i\gamma|$ is $\log r$ for
$|\gamma|<r$ by expansion of $\log(1-i\gamma e^{-i\theta}/r)$.
Restoring the factors gives Jensen's equality
\[
 \sum_{0<|\gamma|<r}m_\rho\log\frac r{|\gamma|}
       =\frac1{2\pi}\int_0^{2\pi}\log|G(re^{i\theta})|\,d\theta
                      -\log|G(0)|.
\]
The zeros with $0<|\gamma|\le R$ contribute at least $\log2$ each,
with multiplicity. The right side is $O(R\log(2+R))$ by
\eqref{eq:appgrowth}. For the tail divide into annuli
$2^jR<|\gamma|\le2^{j+1}R$ and sum the bounds
$N(2^{j+1}R)/(2^jR)^2$. The resulting series is
$O(R^{-1}\sum_{j\ge0}2^{-j}(\log(2+R)+j))$, as claimed.
\end{para}

\begin{para}[Removal of the entire factor]
Choose one member of each pair $\{\rho,1-\rho\}$ with $\rho\ne1/2$ and
denote the resulting set by $\mathcal P$. The two orders
agree by reflection. Define
\[
     P(u)=\prod_{\rho\in\mathcal P}
                   (1+u^2/\gamma^2)^{m_\rho}.
\]
On a compact disk the logarithms of the tail factors are
bounded by $2m_\rho |u|^2/|\gamma|^2$ as soon as $|\gamma|>2|u|$.
By \eqref{eq:appcount} they converge absolutely and uniformly
there. Thus $P$ is entire and has exactly the zeros of $G$ with
the same orders. The nonvanishing entire quotient $G/P$ has
an entire logarithm $g$. Indeed integrate its logarithmic
derivative on the simply connected plane and choose the
constant by a logarithm of $G(0)$, since $P(0)=1$.

For each sufficiently large $R$ choose $r\in[R,R+1]$ whose
distance from all moduli $|\gamma|\le4R$ is at least $R^{-2}$.
The excluded intervals have total length
$\le2R^{-2}N(4R)=O(\log R/R)<1$. On $|u|=r$ and for
$0<|\gamma|\le4R$ we then have
\[
    |1+u^2/\gamma^2|
     =\frac{|u-i\gamma||u+i\gamma|}{|\gamma|^2}
        \ge\frac{R^{-4}}{16R^2}.
\]
Summing logarithms of the absolute values of these factors
with their multiplicities gives a lower bound $-C R\log^2 R$
by the count. For the tail $|\gamma|>4R$, the bound on the
logarithms above gives a total loss at most
$2(R+1)^2\sum_{|\gamma|>4R}m_\rho/|\gamma|^2=O(R\log R)$.
Consequently on this circle
\[
      \Re(g)=\log|G|-\log|P|\le C R\log^2 R=:M_R .
\]
Only this upper bound is needed. Write $g(u)=\sum_{j\ge0}b_j u^j$.
For $j\ge1$, averaging on the circle and subtracting the constant
$M_R$ gives
\[
 \begin{aligned}
 \frac{|b_j|r^j}{2}
   &=\left|\frac1{2\pi}\int_0^{2\pi}
       (\Re(g(re^{i\theta}))-M_R)e^{-ij\theta}\,d\theta\right|\\
   &\le \frac1{2\pi}\int_0^{2\pi}
                 (M_R-\Re(g(re^{i\theta})))\,d\theta
    =M_R-\Re(g(0)).
 \end{aligned}
\]
The factor $1/2$ comes from writing $\Re(g)=(g+\overline g)/2$,
since the conjugate contributes no positive Fourier mode.
Sending $R$ to infinity shows $b_j=0$ for every $j\ge2$.
Since $G/P$ is even and nonzero at zero, its derivative there
is zero, so $b_1=0$ also. We have proved the product and the
logarithmic derivative formulas
\begin{equation}\label{eq:appproduct}
 \begin{aligned}
  \xi(1/2+u)&=G(0)u^{m_{1/2}}\prod_{\rho\in\mathcal P}
                    (1+u^2/\gamma^2)^{m_\rho},\\
  \frac{\xi'}\xi(1/2+u)&=\frac{m_{1/2}}{u}
              +\sum_{\rho\in\mathcal P}\frac{2u m_\rho}{u^2+\gamma^2}.
 \end{aligned}
\end{equation}
The term $m_{1/2}/u$ is omitted for $m_{1/2}=0$. Differentiation away
from the zeros is justified by local uniform convergence of the
logarithmic tails, or by bounding the derivative terms there
by $4|u|m_\rho/|\gamma|^2$ when $|\gamma|>2|u|$. There are infinitely
many distinct zeros, since otherwise the product would give
a polynomial, contrary to the real-axis growth above.
\end{para}

\noindent\emph{A local zero count.}
At $u=1+it$, take real parts in \eqref{eq:appproduct}. Pairing
$\rho$ and $1-\rho$ there gives
\[
 \Re\left(\frac{\xi'}\xi(3/2+it)\right)=
 \sum_{\rho}m_\rho
 \frac{3/2-\Re(\rho)}{(3/2-\Re(\rho))^2+(t-\Im(\rho))^2},
\]
where the sum now runs over all distinct zeros, including
$1/2$ if present. The terms are nonnegative and the sum converges
by \eqref{eq:appcount}. Each fraction with $|t-\Im(\rho)|\le1$
is at least $(1/2)/((3/2)^2+1)=2/13$. On the other hand the
Euler logarithmic derivative at $3/2+it$ is bounded absolutely,
the gamma term is $O_\xi(\log(2+|t|))$ by \eqref{eq:appdigamma},
and the logarithmic derivative of the pole-removing polynomial
in the zeta case is bounded there. This proves the unit interval
estimate used in the geometric argument without assuming any
sign for the Weil pairing.

\begin{para}[Bounds on the contours used for primes]
The two Euler logarithmic derivatives are bounded on $\Re(s)=3/2$
by $\sum_{n\ge2}(\log n)n^{-3/2}$ on differentiating the
Euler logarithms, since each prime power is counted once and
$\log p\le\log(p^j)$. The logarithmic derivative of each of
$\Lambda_0(s)$ and $\xi(s,\chi)$ changes sign under $s\mapsto1-s$. On $\Re(s)=-1/2$
it follows that the uncompleted logarithmic derivatives are
$O(\log(2+|\Im(s)|))$ by \eqref{eq:appdigamma}, with bounded
heights handled by continuity. Indeed the additional terms for
the completion are
$\tfrac12\log(D/\pi)+\tfrac12(\Gamma'/\Gamma)((s+\kappa)/2)$,
where $D=1,\kappa=0$ for $\zeta$ and $D=D_\chi$ otherwise.

For any sufficiently large $T$ there is $Y\in[T,T+1]$
at distance at least $T^{-2}$ from the height $\Im(\rho)$ of
every zero $\rho$ of either completion. The zeros with
$|\Im(\rho)|\le2T$ satisfy $|\gamma|\le3T$, so the total excluded
length is $O(\log T/T)$ by \eqref{eq:appcount}. Zeros with
$|\Im(\rho)|>2T$ require no exclusions. The same holds for $-Y$
by conjugation. On either horizontal segment $-1/2\le\Re(s)\le2$
at these heights, write each paired term with $|\gamma|\le4T$
in \eqref{eq:appproduct} as
$m_\rho((s-\rho)^{-1}+(s-1+\rho)^{-1})$.
The sum of their absolute values is $O(T^3\log T)$ by separation.
The remaining terms contribute $O(\log T)$ by the tail estimate.
The gamma contributions are $O(\log T)$, and the logarithmic
derivative of $s(s-1)$ is $1/s+1/(s-1)$ there. This proves
the required polynomial bounds uniformly across both horizontal
segments.
\end{para}

\begin{lem}\label{lem:blocksparse}
For each fixed $0<b<1/2$, the zeros of the completion satisfy
\[
       \sum_{\Re(\rho)>1/2+b}\frac{m_\rho}{1+|\Im(\rho)|}<\infty .
\]
\end{lem}
\begin{proof}
We give the estimate needed for the short interval in
\cref{thm:oneblock}. Write $L(s,\chi)=\zeta(s)$ and $\chi(n)=1$
in the principal case, with $e$ as in \cref{prop:primeweil}.
Let $Y\ge10$, $N=\lfloor Y\rfloor$ and
$M=\lfloor Y^{b/2}\rfloor$. Throughout the proof
$1/2+b/2\le\sigma\le 2$ and $s=\sigma+it$.
For $x\ge N$ the function
\[
 A_N(x)=\sum_{N<n\le x}\chi(n)-e(x-N)
\]
is bounded in terms of the conductor, by summing over complete
periods. Partial summation first for $\sigma>1$, and continuation
to $\sigma>0$, give
\[
 L(s,\chi)-\sum_{n\le N}\chi(n)n^{-s}
   =\frac{eN^{1-s}}{s-1}
       +s\int_N^\infty A_N(x)x^{-s-1}\,dx .
\]
Integrate the squared modulus over $Y-2\le |t|\le 2Y+2$.
The first term contributes $O(Y^{1-2\sigma})$. For the second
use $|s|\ll Y$ and apply Plancherel in $\log x$ on the whole
line to the integral. Its contribution is
$\ll_\chi Y^2\int_N^\infty x^{-2\sigma}\,dx/x\ll_\chi Y^{2-2\sigma}$.

Multiply by $P(s)=\sum_{d\le M}\mu(d)\chi(d)d^{-s}$, with
$\mu$ the M\"obius function. Since $|P(s)|\ll\sqrt M$ the
last mean square bound becomes $O_\chi(Y^{1-b/2})$.
In the product of the two finite sums the constant term is
one, and the coefficients of $n^{-s}$ vanish for $1<n\le M$
by $\sum_{d\mid n}\mu(d)=0$. The remaining coefficients
are bounded in modulus by the divisor function $d(n)$.
For $U<n\le 2U$, put $a_n$ equal to such a coefficient
times $n^{-\sigma}$, taking it to be zero outside $(M,NM]$.
Direct integration gives
\[
 \int_{Y-2\le |t|\le 2Y+2}
       \left|\sum_{U<n\le2U}a_n n^{-it}\right|^2\,dt
 \ll (Y+U\log(2U))\sum_n |a_n|^2
 \ll (Y+U\log(2U))U^{-b}\log^3(2U).
\]
Indeed the terms with $m\ne n$ have integral factor at most
$4/|\log(m/n)|\le 8U/|m-n|$. Use
$2|a_m a_n|\le |a_m|^2+|a_n|^2$ and sum the harmonic series.
Also $d(n)^2$ is at most the number of ordered quadruples
of positive integers with product $n$. This follows at prime
powers from $(j+1)^2\le\binom{j+3}{3}$ and then by
multiplicativity. Up to $2U$ the number of quadruples is
at most $2U(1+\log(2U))^3$ by summing over three factors.

Use $U=M,2M,4M,\ldots$ up to $NM$ and Cauchy--Schwarz
over these $O(\log Y)$ sums. Since $YM^{-b}\ll Y^{1-b^2/2}$
and $(NM)^{1-b}\le Y^{1-b/2}$, we obtain
\[
 \int_{Y-2\le |t|\le 2Y+2}|1-L(s,\chi)P(s)|^2\,dt
                  \ll_{\chi,b}Y^{1-b^2/2}\log^6 Y .
\]
At each zero with $\Re(\rho)>1/2+b$ and $Y\le|\Im(\rho)|\le2Y$
the integrand is one. Apply the disk mean inequality to the
holomorphic function $1-LP$ in squared modulus with radius
$b/4$ at each such point. All disks lie in the rectangle
ranges just estimated. Count each disk with multiplicity.
Their overlap is $O_\chi(\log Y)$ by the unit interval bound
above. Integration in $\sigma$ therefore bounds the number
of these zeros by $O_{\chi,b}(Y^{1-b^2/2}\log^7Y)$.
Divide by $Y$ and sum over $Y=2^j\ge 10$. The finitely many
remaining zeros cause no difficulty.
\end{proof}

\subsection{Principal prime ideals by the lattices of ideals}\label{app:principal}
We show directly that arbitrarily large rational primes split with a
principal factor. In particular the construction does not require a
prime theorem in a varying extension. Embed $K$ in the plane by its two
real embeddings or by the real and imaginary parts of one complex
embedding. Write $c$ for the covolume of $\mathcal O$. An integral ideal
$I$ has covolume $c\,\mathrm N I$. A square of area twice this covolume
contains two distinct points congruent modulo $I$, since the integral
of its multiplicity over a lattice cell is the area. Their difference
$x$ satisfies $0<|N_{K/\Q}x|\ll_K\mathrm N I$. Thus $(x)I^{-1}$ has
bounded integral norm. There are only finitely many sublattices of
bounded index since a sublattice of index $j$ contains $j\mathcal O$.
The class group $G$ is therefore finite.

In the imaginary case the units have modulus one and form a finite
group. In the real case replace the square for $\mathcal O$ by rectangles
of the same area with second side tending to zero. The differences have
bounded nonzero absolute norm and include infinitely many distinct
elements. Two generating the same ideal have quotient a unit, and the
absolute first embeddings in one such ideal are unbounded. The logarithms
of the absolute first embeddings of units form a discrete subgroup of
$\R$ since bounded logarithms put both coordinates in a bounded box.
It is therefore $a\Z$ for some $a>0$. The kernel is finite. Write $w$
for its size or, in the imaginary case, the number of units.

The partial zeta series for the class $[I]^{-1}$ is
\[
 Z_{[I]^{-1}}(s)=(\mathrm N I)^s
       \sum_{0\ne x\in I\,/\,\mathcal O^\times}|N_{K/\Q}x|^{-s}.
\]
The summation is over orbits of nonzero elements, since
$x\mapsto (x)I^{-1}$ gives exactly the integral ideals in the class.
In the real case put
$B_t(x)=e^{2t}x_1^2+e^{-2t}x_2^2$ and integrate $t$ over $[0,a]$
with ordinary length. In the imaginary case take $B_t(x)=|x|^2$
and use a single point of mass one. Denote this measure by $d\nu$.
Set $\theta_I(y,t)=\sum_{x\in I}e^{-\pi y B_t(x)}$. We claim that
\[
 \int\!\int_0^\infty(\theta_I(y,t)-1)y^s\,\frac{dy}{y}\,d\nu(t)
 =w\,b(s)(\mathrm N I)^{-s}Z_{[I]^{-1}}(s)
 \qquad(\Re(s)>1),
\]
where $b(s)=\pi^{-s}\Gamma(s)$ in the imaginary case and
$b(s)=\pi^{-s}\Gamma(s/2)^2/4$ in the real case.
Indeed integration in $y$ gives $\pi^{-s}\Gamma(s)B_t(x)^{-s}$.
In the real case the unit translates unfold the $t$ integral to
$\R$. Translation by $\frac12\log|x_1/x_2|$ reduces the remaining
factor to $|x_1x_2|^{-s}$ times
\[
 \int_{\R}(e^{2t}+e^{-2t})^{-s}\,dt
   =\frac14\int_0^\infty \frac{u^{s/2-1}}{(1+u)^s}\,du
   =\frac{\Gamma(s/2)^2}{4\Gamma(s)} .
\]
Absolute convergence follows first for the real part by the ideal
Euler product bounded by $\zeta(\Re(s))^2$, and then for complex $s$.

Periodizing the two-dimensional Gaussian on a lattice cell gives
\[
 \theta_I(y,t)=\frac1{yc\,\mathrm N I}
       \sum_{\lambda\in I^\vee}
          e^{-\pi B_t^\vee(\lambda)/y},
\]
where $I^\vee$ is the Euclidean dual lattice and the quadratic form
has inverse matrix. Indeed integration over the cell unfolds each
Fourier coefficient, giving the product of the one-dimensional
Gaussian transforms divided by the covolume. The forms are uniformly
positive definite in our compact parameter set. The nonzero terms are
$O_I(e^{-c_I/y})$ in the dual sum for $y\le1$, and
$\theta_I(y,t)-1=O_I(e^{-c_I y})$ for $y\ge1$, by keeping half the
exponent to sum over the lattice. Thus the only possible pole for
$\Re(s)>0$ is at $1$, with residue on the left equal to
$\int d\nu/(c\,\mathrm N I)$. Since $b(s)$ has no zeros or poles
there, all the partial zeta functions have the same positive residue
at one and no other poles in this half-plane.

For a character $\psi$ of $G$ put $L_\psi=\sum_C\psi(C)Z_C$.
All the nontrivial characters give holomorphic functions there.
To see simultaneously that none vanishes at one, take
$Z=\prod_\psi L_\psi$ and put $h_G=|G|$. A prime ideal of class order
$f$ contributes
$(1-(\mathrm N\mathfrak p)^{-fs})^{-h_G/f}$, since all $f$-th roots
occur equally often by finite character orthogonality. Thus $Z$ has
nonnegative coefficients and contains at least the contributions of
all $h_G$-th powers of ideals. If its unique possible pole at one were canceled, $Z$ would
be holomorphic in $\Re(s)>0$. Its Taylor series about $2$ would
have radius at least $2$, hence would converge at $1/h_G$.
Expanding each term of the Dirichlet series about $2$ and summing
the resulting nonnegative terms as above gives convergence of
the Dirichlet series there. For real $s>1/h_G$ its sum would
then be bounded by its value at $1/h_G$, while the $h_G$-th powers
alone contribute at least $\zeta_K(h_Gs)\to\infty$ as
$s\downarrow1/h_G$. Hence $Z$
has a simple pole. Taking the real Euler logarithm for $\sigma>1$ gives
\[
 \log Z(\sigma)=h_G
     \sum_{[\mathfrak p]=1}(\mathrm N\mathfrak p)^{-\sigma}+O_K(1)
           \quad(\sigma\downarrow1).
\]
Terms of exponent at least two are bounded by a constant times
$\sum_{\mathfrak p}(\mathrm N\mathfrak p)^{-2}$. Inert primes give
a bounded contribution as well, and there are finitely many ramified
primes. The divergence therefore supplies the required split primes.

\section{From one height estimate to the finite-place functionals}\label{app:height}

\begin{para}[From degree to height]\label{intro:heights}
How much of the adelic comparison does this argument need?
Fix the field and the geometric tensor functional. In \cref{dsen:equiv}
we show that the comparison at the finite places, with its exact
rule for direct sums, is equivalent to one obstruction to
simultaneous approximation. This gives a second derivation of the
finite-place step of \cref{lem:qwadelic}. The height estimate
can be taken from \cite[Lemmas~A.5--A.6]{AdelicHodge} or from
the height inequality in \cite{LeanPF}. We adapt the construction
of \cite[\S\S A7--A8]{AdelicHodge}. The maximizing local functional
may depend on the tensor. This argument uses no local functionals
at infinity.

On a curve the obstruction has a simple geometric proof. The
entries of a nonzero tensor $T$, viewed as rational functions,
generate a line bundle $\mathcal O(D)$. At a point, a jet of
order less than $j$ records a section modulo the $j$-th power
of the maximal ideal in a local trivialization.
Prescribing jets along a divisor $J_m$ for its $m$-th tensor power
leaves the kernel $H^0(C,\mathcal O(mD-J_m))$. If
$\deg J_m>m\deg D$, this kernel vanishes, since a nonzero
section would have an effective divisor of negative degree.
Restriction is therefore injective, and one linear inverse on
its image recovers every entry from its jets. This is the essential step in
\cref{ds:curveheight}. The proof of \cref{thm:main} takes the
direct route through \cref{lem:qwadelic}. The alternative in
Appendix~\ref{app:height} explains the role of height. For the
comparison on a curve in Appendix~\ref{ds:curve} we use
\cite[Theorem~1.1]{esGeom} over the algebraic closure of the
constant field.
\end{para}

\subsection{The obstruction to simultaneous approximation}
We derive the finite-place comparison used in the text from the
height condition in \cref{ds:def}. We also prove the converse.
The height condition over a number field is an input to this
derivation.
In this appendix $E$ denotes a fixed number field. Let $T$
be a nonzero tensor over $E$ with index positions in the plane.
Use the place weights $n_v$ of \cref{bg:places}, the local
degrees divided by $[E:\Q]$. Define
\[
 F_v(T)=
 \begin{cases}
   \max_{\mathbf i}|T_{\mathbf i}|_v,& v\nmid\infty,\\
   \big(\sum_{\mathbf i}|T_{\mathbf i}|_v^2\big)^{1/2},& v\mid\infty,
 \end{cases}
 \qquad
 h(T)=\sum_v n_v\log F_v(T).
\]
At a complex place use one embedding. The sum over the infinite
places alone is $h_\infty(T)$. A finite set $S$ of finite places
contains the denominators of $T$ if it contains every $v$ with
$F_v(T)>1$ among the finite places. Fix one geometric tensor functional
$H$ as in \S\ref{sec:qwlocal} on all tensors over $E$.

\begin{defn}[The height condition]\label{ds:def}
For every such $T,S$, every $\delta>0$ and every list $a_v\in\R$
with $h_\infty(T)+\sum_{v\in S}n_va_v<0$, require that for all
sufficiently large $m$ there be no simultaneous decompositions
over $E$ satisfying
\begin{equation}\label{ds:height}
 T^{\otimes m}=E_v+Z_v,\qquad
 H(Z_v)\le m(H(T)-\delta),\qquad
 \log F_v(E_v)\le ma_v\quad(v\in S).
\end{equation}
Here $E_v$ denotes the error array in approximating
$T^{\otimes m}$ by $Z_v$. Both tensors have the format and
positions of $T^{\otimes m}$, and may depend on $m$ and $v$.
Thus the same exponent $m$ must work at every place in $S$,
although the approximating tensors may differ. Put
$\log F_v(0)=-\infty$.
\end{defn}

\geomstep{geom:orders}{The same bound on local orders in both settings}
To make the comparison of \cref{intro:heights} precise, put
$b_v=(\log F_v(T)-a_v)_+$. When $b_v>0$, the error relative to
the norm of the tensor power is bounded by
\[
 \frac{F_v(E_v)}{F_v(T^{\otimes m})}
       \le \exp\big(m(a_v-\log F_v(T))\big)=e^{-mb_v}.
\]
Thus $b_v$ measures the required improvement in the logarithmic
error per tensor factor. The height condition is equivalent
to the following assertion for every finite set $S$ of finite
places. If the decompositions in \eqref{ds:height} exist for
unbounded $m$ with fixed $\delta>0$ and $a_v$, then
\begin{equation}\label{ds:budget}
                 \sum_{v\in S}n_v b_v\le h(T).
\end{equation}
Indeed enlarge $S$ to contain all finite places where $F_v(T)\ne1$.
At an added place put $a_v=\log F_v(T)$. At each original place
replace $a_v$ by $\min(a_v,\log F_v(T))$. Wherever $b_v=0$ we
may take $E_v=T^{\otimes m}$ and $Z_v=0$, since
$F_v(T^{\otimes m})=F_v(T)^m$. For these new bounds the expression
$h_\infty(T)+\sum_{v\in S}n_va_v$ is exactly
$h(T)-\sum_{v\in S}n_v b_v$. It must be nonnegative by the height
condition. Conversely, if $S$ contains the denominators, then
\[
 h_\infty(T)+\sum_{v\in S}n_va_v
 \ge h(T)-\sum_{v\in S}n_v b_v
          -\sum_{\substack{v\notin S\\v\nmid\infty}}n_v\log F_v(T)
 \ge 0
\]
by \eqref{ds:budget} and integrality outside $S$. With $n_v=1$
and no infinite places, \eqref{ds:budget} is precisely the bound
\eqref{ds:curveineq} proved by restricting sections to jets.

\begin{para}[Two sources for the height estimate]
For totally imaginary $E$ take the geometric tensor functional in Part A
of \cite[\S\S A2--A3, Lemmas~A.5 and~A.6]{AdelicHodge}, using
the minimal modular spectral functional on the plane and the height
estimate there. In its normalization
$W(U)=\sqrt{2\pi}\,\mathbb E h_U(g)$, with $g$ a standard Gaussian
in the plane. Polar integration gives mean radius $\sqrt{\pi/2}$
and direction measure $d\theta/(2\pi)$, exactly our $d\theta/2$
after multiplication. The geometric rules are those of
\S\ref{sec:qwlocal}. In the height estimate take
$\Sigma=S\cup\{v\mid2\}\cup\{v\mid\infty\}$. At every added
place put $E_v=T^{\otimes m}$, $Z_v=0$ and $a_v=\log F_v(T)$.
The norm is multiplicative on tensor powers. The infinite
terms sum to $h_\infty(T)$, and the added finite terms are
nonpositive by integrality outside $S$. Thus the required strict
inequality persists, and the cited height estimate excludes
simultaneous decompositions as in \eqref{ds:height} for all
sufficiently large $m$.

For $E\subset\C$ containing $i$, we may instead take $H$ from
\texttt{Price.Height.exists\_price} of \cite{LeanPF}. For this
choice of $H$ we use \texttt{ColdPrice.height}.
For a tensor with algebraic integer
entries it says that if the decompositions in \eqref{ds:height}
exist for arbitrarily large common exponents $m$, then
\[
                 0\le h_\infty(T)+\sum_{v\in S} n_v a_v.
\]
This is precisely the contrapositive of the required assertion
for integral tensors. The componentwise bound on the error in
the source is equivalent to the bound for its maximum norm.

To remove the integrality condition, choose a positive integer
$b$ with $bT$ integral and put $S'=S\cup\{v:v\mid b\}$. For
$v\in S$ multiply the decomposition by $b^m$ and replace $a_v$
by $a_v+\log|b|_v$. The geometric value is unchanged by nonzero
scalar multiplication, so the same $\delta$ works. At an added
place take $Z_v=0$ and use the bound $\log|b|_v$ per factor,
since $T$ is integral there. These choices work for the same
exponents $m$. The change in the right side of the last display is
$\log b+\sum_{v\in S'}n_v\log|b|_v=0$. This proves
the height condition of \cref{ds:def} in the required generality.
We now work solely from the height condition. The proof recovers
the local rules needed here without constructing the archimedean
functionals or assuming any probability laws.
\end{para}

\subsection{Preserving the width of a shared index}\label{dsen:paritysec}

We give the geometric calculation needed to remove one contribution
to the height at infinity. Write $\Delta_D$ for the tensor
$\sum_{i=0}^1\bigotimes_{x\in D} e_i$ on a finite nonempty set $D$
in the plane. This is the shared index $\Delta_D(2)$ of \cref{bg:examples}(2).
The same bit, an index taking the values $0,1$, occurs at every
point of $D$. For
$g=(\cos\theta,\sin\theta)$ we use
\[
 W(D)=\int h_D(g)\,\tfrac{d\theta}{2}
     =\tfrac14\int_0^{2\pi}
        \big(h_D(g)+h_D(-g)\big)\,d\theta .
\]
The two quantities to keep separate are $H(\Delta_D)=W(D)\log2$
and $\log\|\Delta_D\|_2=\tfrac12\log2$. A direct sum on distant
points may have substantial width even when the total number of
independent indices is small. We will preserve the first
quantity per copy and make the second tend to zero per copy. We use the parity construction discussed in
\cite[\S A8]{AdelicHodge}. Here we compute the value from the
coordinates that determine a word.

\begin{lem}\label{ds:parity}
Let $E$ be a number field, $H$ a geometric tensor functional as in
\S\ref{sec:qwlocal}, $T\ne0$ a tensor over $E$, and
\[
             L=\prod_{a=1}^k\Delta_{D_a},\qquad A=T L .
\]
For a sequence $M=M(R)\to\infty$ there are tensors $U_R$ obtained
from $M$ translated copies of\/ $A$ by local maps with entries zero
or one, satisfying
\begin{equation}\label{dsen:parity}
        H(U_R)=M H(A),\qquad
        h_\infty(U_R)=M h_\infty(T)+o(M).
\end{equation}
In particular $U_R$ is integral wherever $T$ is integral. The
little $o$ is for a fixed list of sets $D_a$.
\end{lem}

\begin{proof}
\emph{An upper bound for the increase from copying.}
We recall the part of \cref{lem:erfreveal} used here. Suppose a
nonzero tensor $B$ is expressed in the product basis. Let $x$
be a function of the basis indices in each nonzero term, taking
$d$ possible values, and suppose that the tuple of indices at
each point of $P$ separately determines $x$. If $\varnothing\ne P\subseteq Q$, its extension
$B'$ with copies of $x$ on $Q$ satisfies
\begin{equation}\label{dsen:copy}
                 H(B')-H(B)\le (W(Q)-W(P))\log d .
\end{equation}
Thus each basis term of $B$ gets an additional factor
$\bigotimes_{z\in Q}e_x$, with all its old indices kept. For completeness
there is a direct interpolation proof in our infinite field.
For $n$ copies put $d_0=d^n$ and $b=(1+|Q|)d_0$. Identify the
sequences of $n$ values of $x$ with distinct elements of $E$ in
a set $I$ of size $d_0$. Write $x\in I$ for the element
corresponding to the sequence. Supply
a shared independent index $y$ on $Q$ from a grid $J$ of $b$
distinct elements. Write
\[
        v(z)=(1,z,\ldots,z^{d_0-1}),\qquad
        l_y(z)=\prod_{y'\in J\setminus\{y\}}
                    \frac{z-y'}{y-y'} .
\]
At $o\in P$ replace the new basis vector at $y$ by
$\sum_{u\in I}l_y(u+\lambda x)e_u$ for $\lambda\in E^\times$.
At the other points of $P$ replace it by $v(y-\lambda x)$,
and on $Q\setminus P$ use $v(y/\lambda)$. Dependence on $x$ is
local at each point where it occurs. For instance the map
at $o$ acts on the pair of indices $(i,y)$, leaving $i$ fixed
and using the value $x$ determined by $i$ in the displayed
coefficients. It therefore defines one linear map on the block. For an output component with
exponents $j_z<d_0$ at $z\in Q\setminus\{o\}$ the product to
interpolate has degree at most $(|Q|-1)(d_0-1)<b$ in $y$.
Summation over $y$ therefore evaluates it at $u+\lambda x$.
With $s=1/\lambda$ the result is
\[
       \prod_{z\in P\setminus\{o\}}u^{j_z}
       \prod_{z\in Q\setminus P}(x+su)^{j_z}.
\]
Thus the entire resulting tensor $Y(s)$ is polynomial in $s$, of
some bounded degree $c$ for fixed $n$. At $s=0$ the vector at every point of
$P\setminus\{o\}$ is $v(u)$, and at every point of
$Q\setminus P$ it is $v(x)$. The matrix with columns $v(a)$
for $a\in I$ is invertible, since its Vandermonde determinant
is a product of nonzero differences of distinct elements of $I$.
Applying its inverse at these points gives respectively $e_u$
and $e_x$. At $o$ the vector $e_u$ already occurs. The sum over
$u\in I$ therefore gives an independent shared index on $P$.
The original indices still determine $x$ on $P$, so the missing
copies of $x$ there can be added and removed locally. Consequently
$H(Y(0))=nH(B')+W(P)\log d_0$.

To justify the comparison at $s=0$, interpolate the tensor power
$Y(s)^l$ at $cl+1$ distinct nonzero values of $s$ in $E$. Each
entry has degree at most $cl$, so $Y(0)^l$ is a linear combination
of these tensors with the same coefficients in every entry.
Nonzero scalar multiples do not change $H$. Folding the direct
sum of these terms on a fixed finite support $U$ increases the
maximum by at most $W(U)\log(cl+1)$. At each nonzero value
the original maps give an upper bound
of $l(nH(B)+W(Q)\log b)$. Divide by $l$
and let $l\to\infty$ to obtain
\[
            nH(B')+W(P)\log d_0\le nH(B)+W(Q)\log b .
\]
Since $\log d_0=n\log d$ and $\log b=\log d_0+\log(1+|Q|)$,
division by $n$ and passage to the limit give \eqref{dsen:copy}.

\medskip
\emph{A lower bound from determining coordinates.}
Consider a nonempty binary code $C\subseteq\{0,1\}^{J}$ of size
$2^r$, with coordinate $j$ placed at $z_j$ in the plane. The
corresponding tensor is
$\sum_{c\in C}\bigotimes_{j\in J} e_{c_j}$, the sum of the
basis words in $C$ with coefficient one. Denote its geometric
value by $H_C(z)$. Suppose that for almost every
$g$ there is a set $I(g)$ of $r$ coordinates such that the projection
of $C$ to these coordinates is bijective onto $\{0,1\}^{I(g)}$.
Suppose this choice is constant on the open arcs of a finite
subdivision of the circle. We claim
\begin{equation}\label{dsen:input}
             H_C(z)\ge(\log2)\int
                    \sum_{j\in I(g)} g\cdot z_j\,\tfrac{d\theta}{2}.
\end{equation}
The claim for $r=0$ follows from nonnegativity. Otherwise choose a
centrally symmetric polygon $Z$ about the origin with vertices $V$,
so that $h_Z(g)>\max_j|g\cdot z_j|$ and on every open arc
$\Gamma_v$ where $v\in V$ is the unique maximizing vertex the set
$I(g)=I_v$ is fixed. For example, to a sufficiently large square
add by Minkowski sum a segment with midpoint at the origin perpendicular to
each boundary direction of the subdivision. The support functions
add, and the endpoints maximizing on a segment switch precisely
at its perpendicular directions.

For $t>0$ duplicate coordinate $j$ at all $z_j+tv$, $v\in V$.
At $t=0$ the copies at the same point can be added and removed by
local maps, giving $H_C(z)$. With the $z_j$ replaced by zero, each
vertex has a complete copy of the word. The block at a vertex
can thus be indexed by $c\in C$, deleting unused basis vectors
by projection and restoring them by inclusion. This gives
$tW(Z)\log |C|$ by the diagonal rule. By joint convexity in \cref{lem:eprconvex} and homogeneity,
the value at the sum of these two configurations is at most the
sum of their values. Indeed apply convexity at the midpoint and
dilate by two. This gives the upper bound
$H_C(z)+tW(Z)\log |C|$ before the following additions.

For each $v$ copy the bits $j\in I_v$ to $(t+1)v$. The original
copies of bit $j$ are available on $z_j+tV$. By \eqref{dsen:copy}
the resulting increase in $H$ divided by $\log2$ is at most
\[
     \int \big((t+1)g\cdot v-g\cdot z_j-t h_Z(g)\big)_+\,\tfrac{d\theta}{2}.
\]
This bound remains valid after any preceding additions, since we
may still use the original copies. The integrand is bounded by
$|v|+|z_j|$ and tends almost everywhere to
$\one_{\Gamma_v}(g)(h_Z(g)-g\cdot z_j)$. The strict inequality in
the choice of $Z$ removes the positive part on $\Gamma_v$. Every
vertex $(t+1)v$ now determines the entire word, by bijectivity
of the projection onto $I_v$. At that vertex replace the tuple
of bits by the index $c\in C$ of this word. Forget the other
indices by sending each of their basis vectors to one. These
local maps produce the diagonal of size $|C|$ on $(t+1)V$.
In particular,
\[
 \begin{aligned}
 (t+1)W(Z)\log |C|
 &\le H_C(z)+tW(Z)\log |C|\\
 &\quad+(\log2)\sum_{v\in V}\sum_{j\in I_v}
    \int\big((t+1)g\cdot v-g\cdot z_j-t h_Z(g)\big)_+\,\tfrac{d\theta}{2}.
 \end{aligned}
\]
Subtract
$tW(Z)\log |C|$, pass to the limit by dominated convergence, and
use $\sum_v\int_{\Gamma_v} r h_Z\,\tfrac{d\theta}{2}=rW(Z)$. The terms with
$W(Z)$ cancel since $\log|C|=r\log2$. This proves \eqref{dsen:input}.

\medskip
\emph{The parity checks.}
If $k=0$, take ordinary powers. Otherwise give each distinct point
$x$ in the union of the $D_a$ a formal lattice vector $e_x$, the
vectors forming a basis of $\Z^d$. Write $\pi(e_x)=x$ for the
linear projection. At each $o$ in the box
$\mathcal B=\{0,\ldots,R-1\}^d$ take a copy of $A$ translated
by $\pi(o)$. Thus $M=R^d$. Keep all copies of $T$ unchanged and
perform the following operation separately for each shared index.
Write $D$ for its point set, use $q=|D|$ locally in this proof,
and put
\[
                \mathcal P=\bigcup_{x\in D}(\mathcal B+e_x).
\]
For $p\in\mathcal P$ make one parity check at $\pi(p)$ with
one bit for every $x\in D$. If $p-e_x\in\mathcal B$ use the bit
of that copy from its point $x$. Otherwise give the check a new
external bit at $\pi(p)$. Require that the sum of the $q$ bits
be zero modulo two. As a linear map the entry for each incoming
tuple of old bits and each tuple of external indices is one
precisely when their combined parity is even, and zero otherwise.
The lattice merely specifies which indices participate. Coincident
projected points present no difficulty, since their maps may be
tensored at that point.

Fix $g$ with a unique maximizer $x_*$ of $g\cdot x$ on $D$.
At each check call the bit of type $x_*$ the output and all
other bits the inputs. Process checks in decreasing order of
$g\cdot\pi(p)$. Every old bit of copy $o$ is determined as output
at $o+e_{x_*}$ before it is needed at any $o+e_x$, $x\ne x_*$.
Ties between unrelated checks may be broken arbitrarily.
At a check all internal inputs have already been computed.
The parity equation determines the output as the sum of
the input bits modulo two. Thus arbitrary external inputs
determine all old bits and all external outputs uniquely. Conversely every solution arises in this
way. The resulting tensor on the external coordinates is the
indicator of a binary code $C$ with no multiplicities, since a
given external word allows at most one internal solution.
Here the parity equation is a condition on indices. The tensor
coefficients are still computed in $E$, where the coefficient
of a word counts the internal solutions. The determining set
$I(g)$ for $C$ consists of the external inputs and has size
\[
       r=(q-1)|\mathcal P|-(q-1)M=O_d(qR^{d-1}).
\]
Indeed each check has $q-1$ inputs and each old copy supplies
$q-1$ of them in total. Also $M\le|\mathcal P|\le(R+1)^d$.
In the singleton case this construction gives the scalar one.

To evaluate \eqref{dsen:input} sum first over all inputs and
subtract the old ones. For the external coordinate $j=(p,x)$ put
$z_j=\pi(p)$. Then
\[
 \begin{aligned}
  \sum_{j\in I(g)} g\cdot z_j
   &=(q-1)\sum_{p\in\mathcal P}g\cdot\pi(p)
     -\sum_{o\in\mathcal B}\sum_{x\in D\setminus\{x_*\}}
                     g\cdot(\pi(o)+x)\\
   &=g\cdot b_D+M h_D(g),\\
  b_D&=(q-1)\Big(\sum_{p\in\mathcal P}\pi(p)
                    -\sum_{o\in\mathcal B}\pi(o)\Big)
                    -M\sum_{x\in D}x .
 \end{aligned}
\]
The vector $b_D$ is independent of $g$. The maximizing point is
constant between finitely many boundary directions, so
\eqref{dsen:input} applies. Since $\int g\,\tfrac{d\theta}{2}=0$, integration
gives $H_C(z)\ge M W(D)\log2$. The reverse inequality holds
because the tensor is a local image of the $M$ translated shared
bits. Indeed each translated shared index has value $W(D)\log2$,
and the parity check matrices cannot increase the geometric value.
This proves equality for each shared index.

Finally $U_R$ is the product of the translated copies of $T$
and these code arrays. By translation invariance and additivity
its geometric value is $M H(A)$. At every infinite place the code
array has squared norm $2^r$ since its nonzero entries are ones.
Since each word of the code occurs exactly once, the total
additional log norm for the fixed list is
$\tfrac12(\log2)\sum_{a=1}^k r_a=O_{D_1,\ldots,D_k}(R^{d-1})$.
Regrouping coordinates preserves the Euclidean norm, and the
weights of the infinite places sum to one. This proves
\eqref{dsen:parity}.
\end{proof}

\begin{para}[What the geometry measures]
The determining inputs change with the direction of projection.
For a given copy exactly one of its occurrences is exempted
from the input count, namely the one furthest in this direction.
Its contribution after integration is the width of the original
set. Meanwhile the number of free inputs is bounded by the size
of a layer at the boundary of the box. The two computations concern
the same tensor. In the function field normalization every local
maximum norm of the original shared bit is already one, and no
such reduction of the number of free inputs is needed.
\end{para}

\subsection{From a bound on heights to the precise finite-place comparison}\label{dsen:sec}

We now derive the finite-place comparison from the height condition of \cref{ds:def}.
Work over the fixed field $E$. Keep a translation-invariant geometric
functional $H$ with the width and local restriction rules of \S\ref{sec:qwlocal}.
In this section $S$ denotes a finite set of finite places, $U$ a
finite nonempty set of points of the plane, and $F_v$ the maximum of
the absolute values of the coefficients at a finite place. In particular
$F_v(X\otimes Y)=F_v(X)F_v(Y)$. We use ordinary Euclidean norms only
in $h_\infty$. A product or power of tensors means a tensor product
or tensor power, with regrouping at the same point.

\begin{thm}[Height and the finite-place comparison]\label{dsen:equiv}
Suppose $H$ has the property of Lemma~\ref{ds:parity}.
For this $H$ the height condition of \cref{ds:def}, imposed for
every nonzero $T$ and every $S$ containing its denominators, is
equivalent to the following assertion. At every finite place there
are local functionals of parameter one with the exact direct sum
rule of\/ \S\ref{sec:qwlocal} and
\[
             P_v(X)\le H(X)+\log F_v(X)\qquad (X\ne0).
\]
Writing $B_{v,1}(X)$ for the maximum over this class, we have
for all the indicated $T,S$
\begin{equation}\label{dsen:concl}
          \sum_{v\in S} n_v\big(H(T)-B_{v,1}(T)\big)
             \le h_\infty(T).
\end{equation}
The maximum at a place may be taken by a different functional
for each $T$. Every functional so chosen must obey all its rules
on all tensors over $E$.
\end{thm}

Thus \cref{dsen:equiv} passes from the bound \eqref{ds:budget} on
orders of approximation to a bound on losses of local functionals.
Indeed, adding $\sum_{v\in S}n_v\log F_v(T)$ to both sides of
\eqref{dsen:concl}, with $S$ containing the support of the finite
norms, gives \eqref{hiadelic}. More explicitly, at $v$ the term
in the resulting sum before multiplication by $n_v$ is
\[
 H(T)+\log F_v(T)-B_{v,1}(T)
   =\min_{P_v}\big(H(T)+\log F_v(T)-P_v(T)\big)
   =\min_{P_v} A_{v,P_v,T}(1),
\]
using the definition of the normalized local difference from
\S\ref{hicommon} over $E$. Each bound has right-hand side $h(T)$.
Their equivalence concerns all tensors together and does not
identify each individual minimum with an order $b_v$.

The local construction below adapts the envelope argument of
\cite[\S\S A7--A8, Lemmas~A.10 and~A.11]{AdelicHodge}. The reduction is useful here because
we need no local functional at an infinite place and no probability
law selecting functionals simultaneously for all tensors. We explain
in detail why the exact rule on direct sums survives this reduction.

\begin{proof}
\emph{Necessity of the height bound.}
For $\lambda>0$ use the bijection
$P_{v,\lambda}(X)=\lambda P_v(X[1/\lambda])$.
The width of the rescaled set is $W(U)/\lambda$, so the factor
$\lambda$ restores the prescribed width. The scalar rule now has
coefficient $\lambda$, and applying \eqref{dsen:concl} to $T[1/\lambda]$
gives the same inequality for $B_{v,\lambda}$ with right-hand side
$\lambda h_\infty(T)$. These maxima exist by compactness, as will
also follow below.

Suppose that the forbidden decompositions
$T^m=E_v+Z_v$ of \eqref{ds:height} exist for arbitrarily large $m$.
Take $U$ containing the positions of $T$ and put $w=W(U)$.
Choose $\lambda>0$ so small that
$\lambda(\log F_v(T)-a_v)_+<\delta$ for all $v\in S$.
Folding the two summands of a direct sum is an integral map at
each point. Apply it first to the ordinary sum
$E_v=T^m+(-Z_v)$. As $H(-Z_v)=H(Z_v)\le m(H(T)-\delta)$, we
get $H(E_v)\le mH(T)+w\log 2$. Also
$\log F_v(Z_v)\le m\max(\log F_v(T),a_v)$ by the ultrametric
inequality. Thus for every allowed local functional
\[
 \begin{aligned}
 P_{v,\lambda}(E_v)&\le mH(T)+w\log 2+m\lambda a_v,\\
 P_{v,\lambda}(Z_v)&\le m(H(T)-\delta)
                  +m\lambda\max(\log F_v(T),a_v)
                    \le mH(T)+m\lambda a_v .
 \end{aligned}
\]
A zero summand has value $-\infty$. Folding once more gives
\[
 mP_{v,\lambda}(T)
 \le\max\big(P_{v,\lambda}(E_v),P_{v,\lambda}(Z_v)\big)+w\log2 .
\]
Dividing by $m$ and taking the maximum gives
$B_{v,\lambda}(T)\le H(T)+\lambda a_v+2w(\log2)/m$.
Insert this into the comparison, divide by $\lambda$ and let $m$
increase along the sequence. The result is
$h_\infty(T)+\sum_{v\in S}n_v a_v\ge0$, a contradiction.
This implication does not use the shared indices of
Lemma~\ref{ds:parity}.

\medskip
\emph{An envelope at one finite place.}
For the converse assume the height condition of \cref{ds:def}. Fix $v$ and for the
moment work with tensors supported on $U$. Put $b=\max(1,W(U))$,
and use the notation
\[
       \sigma_b(t_1,\ldots,t_k)=b\log\sum_i e^{t_i/b}.
\]
At width zero we use $\sigma_0=\max$. For $b>0$ we will use
\[
 \max_i t_i\le\sigma_b(t_1,\ldots,t_k)
                   \le \max_i t_i+b\log k ,
\]
obtained by bounding the sum of the exponentials below by its
largest term and above by $k$ times that term. The auxiliary
width $b$ is positive even for a single point. We first seek
an inequality for ordinary sums at this width. The exact rule
for direct sums on any subset of $U$ will follow separately.
For $X\ne0$ define
\begin{align*}
 c_v(X)&=H(X)+\log F_v(X),\\
 r(X)&=\inf_{X=\sum_i X_i}\sigma_b\big((c_v(X_i))_i\big),&
 p_v(X)&=\lim_{n\to\infty}n^{-1}r(X^n).
\end{align*}
The decompositions are ordinary sums of tensors of the same format
over $E$, with zero terms discarded. By $H\ge0$ and the ultrametric
inequality,
$\log F_v(X)\le r(X)\le c_v(X)$. Indeed some summand has
norm at least $F_v(X)$ and the one-term decomposition gives
the upper bound. The function $c_v$ is additive on tensor
products, so multiplying decompositions gives
\[
 \sum_{i,j}e^{c_v(X_iY_j)/b}
     =\left(\sum_i e^{c_v(X_i)/b}\right)
      \left(\sum_j e^{c_v(Y_j)/b}\right).
\]
Taking logarithms and infima proves $r(XY)\le r(X)+r(Y)$.
Thus $r(X^n)$ is subadditive in $n$ and bounded below by
$n\log F_v(X)$. Its quotient by $n$ has a finite limit equal
to its infimum. To see this, for fixed $d\ge1$ write $n=ld+j$
with $0\le j<d$. The bound $r(X^n)\le l r(X^d)+r(X^j)$ gives
$\limsup_n r(X^n)/n\le r(X^d)/d$, and then take the infimum
over $d$. Here the zeroth power is the unit.

Consequently $\log F_v(X)\le p_v(X)\le c_v(X)$. Applying
subadditivity to $(XY)^n=X^nY^n$ gives
$p_v(XY)\le p_v(X)+p_v(Y)$, and passing to the subsequence of
powers divisible by $l$ gives $p_v(X^l)=l p_v(X)$.
Joining decompositions bounds $r$ of an ordinary sum by
$\sigma_b$ of the separate $r$-values. An integral local map
does not increase $H$ or $F_v$, so applying it to each term
and then taking the infimum proves monotonicity for $r$.
Applying its tensor powers gives monotonicity for $p_v$.
Multiplying a decomposition by a scalar $a\ne0$ adds
$\log|a|_v$ to each $c_v$ and therefore to its $\sigma_b$.
Division by $a$ gives the reverse comparison, proving the exact
scalar rule for $r$ and, on tensor powers, for $p_v$. Put $c_v$, $r$ and $p_v$ equal to $-\infty$ on zero tensors.

For each $X\ne0$ there are decompositions of $X^n$ into
$\exp(o(n))$ terms, each of $c_v$-value at most $np_v(X)+o(n)$.
Indeed for a given $\epsilon>0$ fix $d$ and a decomposition of
$X^d$ into $k$ terms $Y_i$ with
$\sigma_b((c_v(Y_i))_i)\le d(p_v(X)+\epsilon)$.
Raise the decomposition to power $l$ and group the words
$Y_{i_1}\cdots Y_{i_l}$ by the multiplicities of their $k$
indices. In a group of $M$ words all the terms have the same
geometric value and norm, and hence the same $c_v$-value $c$.
Folding bounds $H$ of their sum by the common geometric value
plus $W(U)\log M$. The ultrametric inequality bounds the norm
by the common norm. Thus $c_v$ of the sum is at most
$c+W(U)\log M\le c+b\log M$. Moreover,
\[
 M e^{c/b}\le\left(\sum_{i=1}^k e^{c_v(Y_i)/b}\right)^l
        \le e^{ld(p_v(X)+\epsilon)/b}.
\]
So each group contributes one term with $c_v$-value at most
$ld(p_v(X)+\epsilon)$. There are at most $(l+1)^k$ groups.
For $n=ld+j$, $0\le j<d$, multiply by $X^j$ to obtain terms
with $c_v$-value at most
\[
 n(p_v(X)+\epsilon)+
 \max_{0\le j<d}\big(c_v(X^j)-j(p_v(X)+\epsilon)\big).
\]
For $\epsilon=1,1/2,\ldots$, choose increasing thresholds after
which the logarithm of the number of terms and the last maximum
are each at most $\epsilon n$.
Using these decompositions on the successive ranges proves the claim.

Conversely, if along a subsequence $X^n$ has a decomposition
into $\exp(o(n))$ terms of $c_v$-value at most $na+o(n)$, then
$r(X^n)\le na+o(n)$ by the upper bound for $\sigma_b$. Thus
$p_v(X)\le a$. This characterization is independent of $b$.
Adding a block of dimension one changes neither the decompositions
nor the $c_v$-values. It follows that $p_v$ is independent of the
ambient $U$. Translation invariance follows from that of $H$.
The function $r$ is used only for a fixed $U$.

\medskip
\emph{The first comparison.}
For each $T$ and $S$ as in the theorem we claim
\begin{equation}\label{dsen:first}
          \sum_{v\in S}n_v\big(H(T)-p_v(T)\big)\le h_\infty(T).
\end{equation}
If this fails for nonempty $S$, choose $\delta>0$ so small that
$a_v=p_v(T)-H(T)+3\delta$ still gives
$h_\infty(T)+\sum_{v\in S}n_v a_v<0$. For each $v$ use the preceding decompositions
of $T^m$ and put all terms with geometric value below
$m(H(T)-2\delta)$ into $Z_v$, the rest into $E_v$. Folding
$\exp(o(m))$ terms adds only $o(m)$ to the maximum geometric
value. Each term remaining in $E_v$ has log norm at most
$m(p_v(T)-H(T)+2\delta)+o(m)$ by the definition of $c_v$.
Taking the maximum gives the same bound on $\log F_v(E_v)$.
All these estimates hold for the same sufficiently large $m$
because $S$ is finite. This contradicts the height condition of \cref{ds:def}.
For empty $S$, $h_\infty(T)\ge0$ follows from the product formula
on a nonzero integral entry.

The deterministic construction of Lemma~\ref{ds:parity} gives more.
Let $L$ be any product of binary shared indices and $A=TL$.
For its tensor $U_R$ made from $M$ copies we have
\[
 H(U_R)=M H(A),\qquad p_v(U_R)\le M p_v(A),\qquad
           h_\infty(U_R)\le M h_\infty(T)+o(M).
\]
The middle inequality uses integral maps, translation invariance
and product subadditivity. The tensor $U_R$ remains integral outside
$S$. Apply \eqref{dsen:first}, divide by $M$ and let $R$ increase,
with the list of shared indices fixed. We obtain
\begin{equation}\label{dsen:loaded}
         \sum_{v\in S}n_v\big(H(TL)-p_v(TL)\big)\le h_\infty(T).
\end{equation}
There is no contribution from the binary indices on the right.
Indeed the left side of \eqref{dsen:first} for $U_R$ is at
least $M$ times the left side of \eqref{dsen:loaded}, whereas
the additional term in $h_\infty(U_R)$ is $o(M)$.

\medskip
\emph{Attaining the envelope by an additive functional.}
Return to one place and the fixed finite $U$. We first seek
functions $P$ on tensors with positions in $U$ satisfying
\begin{equation}\label{dsen:weak}
 \log F_v(X)\le P(X)\le p_v(X),\qquad
                 P(X+Y)\le\sigma_b(P(X),P(Y)),
\end{equation}
together with additivity on products, the scalar rule, and
monotonicity under integral maps. For any prescribed $A\ne0$ we
can require $P(A)=p_v(A)$. We give the argument since attaining
a maximum just on the separate powers of $A$ would not suffice
for the direct sum rule.

Take a finite list $X_1,\ldots,X_d$ of nonzero tensors including $A$
and all tensors in finitely many prescribed instances of the rules.
Use $[X_i]$ for the $i$-th standard basis vector of $\R^d$,
so in this proof brackets index the finite list.
For an exponent vector $x\in\Z_{\ge0}^d$ put
\[
     X^x=\prod_i X_i^{x_i},\qquad p(x)=p_v(X^x).
\]
Regrouping factors is an invertible local permutation, so the
value depends only on the exponents. For nonnegative rational
$x$ put $p(x)=p(Dx)/D$ for any positive integer $D$ with $Dx$
integral. Exactness on powers gives the same answer for any
multiple of $D$ and hence for any choice of denominator. For integral $x$ we have
\[
 \log F_v(X_i)\le p(x+[X_i])-p(x)\le p_v(X_i).
\]
For the lower bound project the extra factor onto one entry of
maximal absolute value and use the scalar rule. The upper bound
is product subadditivity. The bounds for the increments of $r(X^x)$ are likewise
$\log F_v(X_i)$ and $r(X_i)$, since
the projection may be applied to each term of a decomposition.
These uniform bounds give a Lipschitz, convex, positively homogeneous
extension $p$ to the nonnegative real orthant by rational approximation
and subadditivity. They also give
\[
           \frac1n r(X^{x_n})\ \longrightarrow\ p(x)
        \quad\text{if}\quad x_n\in\Z_{\ge0}^d,\quad x_n/n\to x.
\]
Indeed for rational $y$ with $Dy$ integral one can replace $x_n$
by $\lfloor n/D\rfloor Dy$. Each unit coordinate change alters
$r$ by at most $C=\max_i\max(|\log F_v(X_i)|,|r(X_i)|)$.
The change after division by $n$ is thus at most
$C\|x-y\|_1+o(1)$. The desired limit for these latter
vectors follows from the definition of $p_v$, and $y$ may approach $x$.

Substituting $[X]+[Y]$ for $[XY]$ in any product makes no change
in $p$, by regrouping. A substitution effected by integral maps
cannot increase $p$, and scalar multiplication by $a\ne0$ increases
it by the corresponding exponent times $\log|a|_v$. To verify
these assertions take integral powers first, keeping the other
factors, and then use homogeneity and continuity. If $X,Y,X+Y$
are all listed, put $\eta(t)=-t\log t-(1-t)\log(1-t)$, with
$0\log0=0$. For $u\ge0$ we have
\begin{equation}\label{dsen:entropy}
 \begin{split}
 p(x+u[X+Y])\le\max_{0\le t\le1}\big\{&
 p(x+ut[X]+u(1-t)[Y])\\
 &+bu\eta(t)\big\}.
 \end{split}
\end{equation}
Indeed take rational $x,u$ with $u>0$, clear denominators
by $n$ and expand $(X+Y)^{nu}$ in the presence of $X^{nx}$.
All words having $j$ occurrences of $X$ give the same $r$ by
local permutations. Grouping the $\binom{nu}j$ words with
that multiplicity and applying the ordinary sum bound gives
\[
 \begin{aligned}
 r\big(X^{nx}(X+Y)^{nu}\big)
 &\le \max_{0\le j\le nu}\left\{
 r\big(X^{nx}X^jY^{nu-j}\big)+b\log\binom{nu}j\right\}\\
 &\quad+b\log(nu+1).
 \end{aligned}
\]
Here $X^{nx}$ denotes the product indexed by the vector $nx$,
whereas $X^j$ denotes the power of the listed summand $X$.
Use $\binom{nu}j\le\exp(nu\eta(j/(nu)))$, divide by $n$ and
take a subsequence on which the maximizing frequency $j/(nu)$
has a limit. The varying-exponent limit just proved gives
\eqref{dsen:entropy}, and continuity removes the rationality condition.

At an interior point of differentiability set
$P(X_i)=\partial_i p(x)$. Such points are dense by differentiability
almost everywhere of Lipschitz functions. Taking directional
derivatives of the substitution rules gives all the listed product,
integral map and scalar rules. For example,
$p(x+u[XY])=p(x+u[X]+u[Y])$ for $u\ge0$, so differentiation
at $u=0$ gives $P(XY)=P(X)+P(Y)$. An integral map from $X$ to
$Y$ gives $p(x+u[Y])\le p(x+u[X])$, with equality at zero,
hence $P(Y)\le P(X)$. The increment bounds give the
two bounds on $P(X_i)$ in \eqref{dsen:weak}. For the remaining
inequality differentiate \eqref{dsen:entropy} at $u=0$ from the
right. The error divided by $u$ is uniform in $t$ since the set
of directions is bounded. The maximum of
$tP(X)+(1-t)P(Y)+b\eta(t)$ is $\sigma_b(P(X),P(Y))$, by
differentiation in $t$. Indeed the derivative vanishes at
$t=e^{P(X)/b}/(e^{P(X)/b}+e^{P(Y)/b})$, and strict concavity
on $(0,1)$ gives the maximum there. Substitution proves the
ordinary sum bound.
Zero tensors have value $-\infty$ throughout, so a zero summand
or a vanishing sum presents no extra condition.

Homogeneity gives $p(x)=x\cdot\nabla p(x)$. Take differentiability
points tending to $[A]$. The other coordinates of the gradient
are uniformly bounded, hence the coordinate at $A$ tends to $p_v(A)$.
A limit point gives the finite list of requirements with equality
at $A$. Over all tensors the coordinate intervals in \eqref{dsen:weak}
are compact. All the specified conditions are closed and involve only
finitely many coordinates at a time. Compactness of the product
therefore gives a single $P$ on $U$ with all these properties.
Denote the compact space of functions satisfying the requirements
without the equality at $A$ by $\mathscr P_v(U)$.

\medskip
\emph{Obtaining equality on every shared index.}
Fix a nonzero tensor $T$ supported on $U$ and a finite set $S$
of finite places containing the denominators of $T$. Write
$\Delta_D$ for a binary index shared on a nonempty subset
$D\subseteq U$, including $U$ itself. Set
\[
         L_N=\prod_{\varnothing\ne D\subseteq U}\Delta_D^N .
\]
Apply \eqref{dsen:loaded} separately for each fixed $N$.
Thus the limit in the parity construction is taken before $N$
is allowed to grow. For each $v\in S$ choose
$P_{v,N}\in\mathscr P_v(U)$ attaining
$p_v(TL_N)$. Equation \eqref{dsen:loaded} and additivity give
\[
 \begin{aligned}
 &\sum_{v\in S} n_v \big(H(T)-P_{v,N}(T)\big)\\
 &\quad+N\sum_{v\in S}\ \sum_{\varnothing\ne D\subseteq U}
       n_v\big(H(\Delta_D)-P_{v,N}(\Delta_D)\big)\le h_\infty(T).
 \end{aligned}
\]
Every term of the second sum is nonnegative by $P_{v,N}\le c_v$
and $F_v(\Delta_D)=1$. The first sum is bounded below by
$-\sum_{v\in S}n_v\log F_v(T)$, independently of $N$.
For each $v,D$ we therefore have
\[
 0\le H(\Delta_D)-P_{v,N}(\Delta_D)
 \le\frac{h_\infty(T)+\sum_{w\in S}n_w\log F_w(T)}{N n_v}.
\]
The right side tends to zero for fixed $T,S$. A cluster point in the compact product over $v\in S$
therefore gives functionals $P_v$ with
\begin{equation}\label{dsen:labels}
 \sum_{v\in S}n_v\big(H(T)-P_v(T)\big)\le h_\infty(T),\qquad
 P_v(\Delta_D)=W(D)\log2 .
\end{equation}
No convergence of a sequence in an uncountable product is needed.
One may intersect the nested closed sets obtained by taking the
closures of the tails. The weights $n_v$ are fixed and positive.

For a shared index of size $l$, its $n$-th tensor power has
size $l^n$. Put $a_n=\lfloor n\log_2 l\rfloor$ and
$b_n=\lceil n\log_2 l\rceil$. Since $2^{a_n}\le l^n\le2^{b_n}$,
projecting onto the same initial coordinates at every point of
$D$ gives integral restrictions from the larger to the smaller
shared index in each comparison. By additivity and
\eqref{dsen:labels},
\[
 a_n W(D)\log2\le nP_v(\Delta_D(l))\le b_n W(D)\log2 .
\]
Division by $n$ and passage to the limit give $W(D)\log l$,
including the case $W(D)=0$.

\medskip
\emph{Recovering the exact direct sum.}
For a tensor $Y=\bigoplus_{D,i} Y_i$ with $k$ nonzero summands
supported on $D$, group the words of $Y^n$ by the multiplicities
$\alpha_i$ of their indices. The grouping is visible at every
point of $D$ because every index carries the direct sum index.
Consequently the block of type $\alpha$ is, up to integral changes
of coordinates, $\prod_i Y_i^{\alpha_i}$ times a shared index on
$D$ of size $n!/\prod_i\alpha_i!$. Indeed at every point the
word can be kept as an index while the tensor factors in
that word are put in the same prescribed order. Projection to
a block is integral, and insertion by zero padding preserves its
value by the reverse projection. Thus $nP_v(Y)$ lies between
\[
     \max_{\sum_i\alpha_i=n}
       \left(\sum_i\alpha_i P_v(Y_i)
                      +W(D)\log\frac{n!}{\prod_i\alpha_i!}\right)
\]
and this quantity plus $bk\log(n+1)$. For the upper bound
write $Y^n$ as the ordinary sum of the blocks extended by zero.
There are at most $(n+1)^k$ multiplicity vectors, so iterating the ordinary
sum bound in \eqref{dsen:weak} gives the stated error.

Divide by $n$ and put $t_i=\alpha_i/n$. Stirling's formula gives
\[
 \frac1n\log\frac{n!}{\prod_i\alpha_i!}
       =-\sum_i t_i\log t_i+O_k\left(\frac{\log(n+1)}n\right)
\]
uniformly, with $0\log0=0$. Every point of the probability
simplex is a limit of such vectors, by rounding down $nt_i$ and
distributing the remaining units. By continuity on the simplex,
\[
 P_v(Y)=\max_{\substack{t_i\ge0\\\sum_i t_i=1}}
         \left(\sum_i t_iP_v(Y_i)-W(D)\sum_i t_i\log t_i\right).
\]
At width zero the maximum is $\max_i P_v(Y_i)$. For $W(D)>0$
put $t_i^*=e^{P_v(Y_i)/W(D)}/\sum_j e^{P_v(Y_j)/W(D)}$.
The expression at $t^*$ exceeds that at $t$ by
$W(D)\sum_{t_i>0}t_i\log(t_i/t_i^*)\ge0$, using
$-\log x\ge1-x$ with $x=t_i^*/t_i$. Substitution gives
$\sigma_{W(D)}((P_v(Y_i))_i)$ as required.
Zero summands can be removed by integral maps in
both directions. The provisional width $b$ has disappeared.

Finally enlarge $U$ by compactness. Use the coordinate intervals
$[\log F_v(X),c_v(X)]$ for every nonzero tensor and each $v\in S$.
Impose the exact local rules and the first inequality of
\eqref{dsen:labels}. Every finite group of conditions fits on a
finite $U$ also containing $T$. The construction just given
satisfies that group. Hence there are functionals on the entire
plane meeting the comparison for this $T$. Taking $T=1$ and
including an arbitrary finite place in $S$ shows nonemptiness
there. For fixed $H$ the entire local class is compact by the
same coordinate bounds and closed rules. Maximizing at $T$
can only improve the comparison. This proves \eqref{dsen:concl}.
\end{proof}
\section{Why the comparison works over a curve}\label{ds:curve}

We prove the analog over a curve of the height inequality
in Appendix~\ref{app:height}. A nonzero section of a line
bundle cannot vanish to orders whose sum, counted with the
degrees of the points, exceeds the degree of the bundle.
We shall see how the resulting injectivity of restriction
to jets gives \cref{ds:curveheight}.

\subsection{Restriction to jets at closed points}

Let $C/\F_q$ be a smooth projective geometrically connected curve.
Write $K=\F_q(C)$ and $k=\overline{\F}_q$. Put $\widetilde C=C\times_{\F_q} k$
and $\widetilde K=k(\widetilde C)$. We first choose $H_0$ on tensors
over $k$ with the geometric rules. We use the existence theorem of \cite[Theorem~1.1]{esGeom}
over $k$, multiplying the base-two values there by $\log 2$.
Its width in the plane has the normalization of
\S\ref{sec:qwlocal}, since a standard Gaussian vector in two
dimensions has uniform direction and mean radius $\sqrt{\pi/2}$.
The cited theorem supplies homogeneity as well as the product,
direct sum and restriction rules. This is the existence input in
the argument over a curve. Throughout this appendix $U$ denotes
a finite nonempty set containing the positions of the tensor
under consideration.

\begin{lem}\label{ds:closed}
For a fixed format and placement the sets
$\mathcal Z_c=\{Y:H_0(Y)\le c\}$ are Zariski closed. If\/ $Y$ has
entries in $\widetilde K$, the value
\begin{equation}\label{ds:specialization}
 H_K(Y)=\sup_{P\in\widetilde C(k),\ Y\ {\rm regular\ at}\ P} H_0(Y(P))
\end{equation}
is a geometric tensor functional, and agrees with $H_0$ for constant
tensors. We use the same notation for its restriction to $K$.
\end{lem}
\begin{proof}
For closedness, let $Y$ be in the closure of $\mathcal Z_c$.
Every linear form vanishing on all $Z^{\otimes n}$ with
$Z\in\mathcal Z_c$ gives a polynomial vanishing on this set and
hence on $Y$. Thus $Y^{\otimes n}$ is in the span of these powers.
If the format has $d$ coordinates, the span has dimension at most
$\binom{n+d-1}{d-1}$, since the coordinates of a power depend only
on multiplicities. Choosing a basis among the powers and folding
the sum gives, for $Y\ne0$,
\[
 nH_0(Y)\le nc+W(U)\log\binom{n+d-1}{d-1}.
\]
Division by $n$ proves the assertion. The zero tensor already belongs
to every $\mathcal Z_c$. This argument also explains the closedness
used in \cite[Lemma~2.1]{esGeom}.

The zero tensor has value $-\infty$ and zero summands can be
omitted by local maps in both directions. The supremum in
\eqref{ds:specialization} is finite for nonzero
$Y$, by the uniform bound for changes of position, and is nonnegative because
a nonzero coordinate stays nonzero on a nonempty open set.
For any $c<H_K(Y)$ the locus $H_0(Y(P))>c$ is nonempty and
open on the regular locus, by the first assertion. A finite
intersection of such open sets is nonempty, since $\widetilde C$
is irreducible. In particular the supremum is unchanged by removing
any finite set of points. We can therefore specialize finitely many
tensors simultaneously within any positive tolerance of their
suprema. For a product and for a direct sum the upper inequalities
follow from the rules at every common regular point and monotonicity
of the expressions in the input values. Simultaneous specialization
gives the reverse inequalities by continuity. A local map over
$\widetilde K$ specializes off finitely many poles. This proves
monotonicity. A nonzero scalar is invertible away from its zeros
and poles. Dilation commutes with specialization, proving the
remaining rules. The argument uses neither a choice of a single
point for all tensors nor invariance of $H_0$ under automorphisms
of the constants.
\end{proof}

\begin{lem}[Bound for an individual jet]\label{ds:jet}
Suppose a rational tensor $Z$ over $\widetilde K$ is regular at
a geometric point with uniformizer $t$. Write
$Z(t)=\sum_{i\ge0} Z_i t^i$ in the completed local ring $k[[t]]$.
For every $l\ge0$ one has
\[
             H_0(Z_l)\le H_K(Z)+W(U)\log(l+1).
\]
\end{lem}
\begin{proof}
The zero tensor is immediate. Put $c=H_K(Z)$.
Every polynomial over $k$ vanishing on $\mathcal Z_c$ vanishes
on $Z$ as a rational function, by specialization at the regular
points. It therefore vanishes on $Z(t)$ and on $Z(ut)$ for
$u\in k^\times$. Choose $l+1$ distinct nonzero $u_i\in k$ and
solve
\[
              \sum_{i=0}^l d_i u_i^a=\one_{\{a=l\}}
                       \qquad(0\le a\le l)
\]
by the Vandermonde determinant. The series
\[
                  t^{-l}\sum_{i=0}^l d_i Z(u_i t)
\]
is regular and has constant term $Z_l$. It belongs over $k((t))$
to the closed set defined by $\mathcal Z_{c+W(U)\log(l+1)}$.
For clarity, the polynomial map taking $l+1$ elements of
$\mathcal Z_c$ and $l+1$ scalars to their linear combination
takes values in this latter closed set over $k$ by folding the direct sum.
Each defining polynomial pulled back by this map vanishes on all
the $k$-points of its domain. To extend the identity, substitute the indicated series
one tensor at a time. With all other arguments fixed over $k$,
the substitution property just proved applies to the first tensor.
Once some arguments are series, expand the finitely many coefficients
in a $k$-basis of their span in $k((t))$. Each component over $k$
vanishes as a polynomial function on the allowed remaining inputs.
The same substitution property therefore applies to the next tensor.
The scalars may then be arbitrary Laurent series by the polynomial
identity principle over the infinite field $k$. This justifies the assertion for the indicated
Laurent series and scalars $t^{-l}d_i$. Reduction of the regular
series modulo $t$ proves the claim. The calculation extracts
coefficients and works in every characteristic, including when $l$
is at least the characteristic.
\end{proof}
\subsection{The degree bound and the tensor comparison}

\begin{thm}[The height comparison over a function field]\label{ds:curveheight}
Take $H=H_K$ and $n_v=1$ at every place. Normalize the absolute
values by $\log|a|_v=-(\deg v)\operatorname{ord}_v(a)$ for $a\ne0$. For an arbitrary nonzero tensor $T$ over $K$ and a
finite set $S$ of closed points, suppose the decompositions in
\eqref{ds:height} exist over $K=\F_q(C)$ for unbounded $m$, for fixed $\delta>0$
and $a_v$. Then
\begin{equation}\label{ds:curveineq}
          \sum_{v\in S}(\log F_v(T)-a_v)_+
                            \le h(T)=\sum_v\log F_v(T).
\end{equation}
This holds in all formats and for every finite configuration of
positions in the plane.
\end{thm}

\begin{proof}
As in \eqref{ds:budget}, set $b_v=(\log F_v(T)-a_v)_+$.
Write $D=\sum_v d_v[v]$, where $d_v=-\min_i\operatorname{ord}_v T_i$
and a zero entry has order $+\infty$. Thus
$\log F_v(T)=(\deg v)d_v$ and $\deg D=h(T)$.
The required order of approximation at $v$ is measured in units
of $b_v/\deg v$ per tensor factor.
The entries of $T$ are sections of $\mathcal O(D)$ generating it
everywhere, since in a local frame $t^{d_v}T$ has a unit entry.
The divisor $D$ may have negative coefficients. Suppose
$\sum_{v\in S} b_v>h(T)$. For $v\in S$ choose
\[
                 l_v=\left\lfloor\frac{m b_v}{\deg v}\right\rfloor .
\]
Each $v$ splits into $\deg v$ geometric points over $k$, since
its finite residue field is separable over $\F_q$. At any such
point $P$ the uniformizer at $v$ still has order one. Indeed the
fiber cut out by the uniformizer is reduced after extension of the
constants. Thus $\operatorname{ord}_P(f)=\operatorname{ord}_v(f)$
for $f\in K^\times$. The same prescribed accuracy at every lift
therefore follows from the decomposition over $K$.
On $\widetilde C$ let $J_m$ be the divisor giving multiplicity $l_v$
to every geometric point over $v$. Its degree exceeds $m\deg D$
for large $m$, since the total rounding loss is at most
$\sum_{v\in S}\deg v$. The simultaneous restriction
\begin{equation}\label{ds:inject}
 H^0(\widetilde C,\mathcal O(mD))\ \longrightarrow\
 \bigoplus_{v\in S}\ \bigoplus_{P\mid v}
       \mathcal O(mD)_P/\mathfrak m_P^{l_v}\mathcal O(mD)_P
\end{equation}
is injective. Its kernel is $H^0(\widetilde C,\mathcal O(mD-J_m))$,
which is zero by the negative degree. Ordering the individual
restrictions gives a chain of kernels. A single additional
coefficient at a geometric point lowers their dimension by at most
one. Injectivity is obtained from the total degree without any
independence assumption on these successive conditions.

\Needspace{24\baselineskip}
For $l_v>0$ the error $t^{md_v}E_v$ has all entries of order at
least $m b_v/\deg v$, hence vanishes in the local quotient.
Thus $t^{md_v}Z_v$ is regular and supplies the same jets as
$t^{md_v}T^{\otimes m}$. We can take a rational uniformizer at
each point, so scalar invariance and Lemma~\ref{ds:jet} show that
at each lift of $v$ with $l_v>0$ the coefficient arrays of orders
$0,\ldots,l_v-1$ in \eqref{ds:inject} all have values at most
\[
          m(H_K(T)-\delta)+W(U)\log(1+\max_{v\in S} l_v).
\]
An inverse on the image of \eqref{ds:inject} extends linearly to
the whole target over $k$, by completing a basis. Apply this same
inverse to every entry of the tensor and then evaluate at the
generic point. We have written $T^{\otimes m}$ as a sum of at most
$\deg J_m=O(m)$ constant jet arrays multiplied by rational scalar
functions. There is one scalar function per jet coordinate, common
to every entry. Folding gives
\[
             mH_K(T)\le m(H_K(T)-\delta)+O(\log(m+1)),
\]
an impossibility for unbounded $m$. This proves the estimate.
If $S$ contains every pole, it follows that
\[
 \sum_{v\in S}a_v\ge\sum_{v\in S}\log F_v(T)-h(T)
      =-\sum_{v\notin S}\log F_v(T)\ge0.
\]
Thus the precise hypothesis required in the height argument holds.
\end{proof}
\begin{para}[A comparison with Frobenius]
The degree calculation also applies after pullback by the $q$-power
Frobenius of $C$. In a local parameter the order of $f^q$ is
$q\,\operatorname{ord}_v(f)$. Thus both the available degree
and the imposed orders multiply by $q$, and their strict comparison
is unchanged. No invariance of a spectral value under a field
automorphism is needed for this statement about divisors.
The individual jets supply the global bound precisely because
a section of a line bundle of negative degree is zero. This fact on a
curve gives no archimedean norm estimate over a number field.
\end{para}

\begin{para}[The comparison over a function field]
With the normalization of \cref{ds:curveheight} all weights are
one and $h_\infty=0$. For $T\ne0$ and $S$ containing all its poles,
the height condition gives \eqref{dsen:first} as in
Appendix~\ref{app:height}. A shared index has maximum norm one at
every place. Applying \eqref{dsen:first} directly to $TL$ therefore
gives \eqref{dsen:loaded}. This is precisely where the number field
requires \cref{ds:parity} to remove the contribution of the repeated
indices to the Euclidean norms. The choice by large multiplicities
and the direct sum calculation then agree in the two settings.
\end{para}

\clearpage

\section*{Glossary by section}\label{guide:glossary}
\begingroup
\small
\newcommand{\guidepart}[1]{\par\Needspace{7\baselineskip}\medskip
  \noindent\textbf{#1}\par\nobreak\smallskip}
\newcommand{\guideitem}[3]{\par\addvspace{.16\baselineskip}\Needspace{2.45\baselineskip}
  \noindent\hangindent=1em\hangafter=1
  \hyperref[#1]{\ensuremath{#2}}\enspace #3\unskip
  \nobreak\hspace{.35em}\mbox{(p.~\pageref{#1})}\par}
\noindent Each entry links to the definition or its application.
For the geometric constructions it helps to distinguish three
operations. We take the intersection of divisor classes, compare the
values of tensors when we add an index, and form inner products of
derivatives. The symbols below specify which operation is meant.

\guidepart{Sections 1 and 2. Zeros, test functions and the two index theorems}
\guideitem{intro:weilform}{\xi(s),\ \xi(s,\chi),\ D_\chi,\ \kappa}{The entire completions of $\zeta$ and a primitive nonprincipal quadratic $L$-function. The conductor is $D_\chi$ and $\chi(-1)=(-1)^\kappa$, where $\kappa$ is zero or one.}
\guideitem{intro:weilform}{\rho,\ \gamma,\ m_\rho}{The zero is $\rho=1/2+i\gamma$ and has order $m_\rho$. Its height is $\Im(\rho)=\Re(\gamma)$. It lies on the critical line exactly when $\gamma$ is real.}
\guideitem{bg:weil}{\widehat f,\ g^*,\ T_t}{We use $\widehat f(z)=\int_\R f(x)e^{izx}\,dx$, $g^*(x)=\overline{g(-x)}$ and $T_tf(x)=f(x-t)$. Hence $\widehat{T_tf}(z)=e^{itz}\widehat f(z)$ and $\widehat{g^*}(z)=\overline{\widehat g(\bar z)}$.}
\guideitem{intro:weilform}{\mathcal W_\xi(f,g)}{Weil's Hermitian pairing. A distinct zero contributes $m_\rho\widehat f(\gamma)\overline{\widehat g(\bar\gamma)}$. The associated quadratic form is $f\mapsto\mathcal W_\xi(f,f)$.}
\guideitem{intro:index}{n_-,\ \operatorname{ind}_-}{The negative index counts negative eigenvalues of a Hermitian matrix with multiplicities. For a form it is the supremum of the dimensions of subspaces where the form is negative definite.}
\guideitem{bg:hodgeindex}{A\cdot B,\ A^2}{Intersection of two divisor classes and self-intersection. On the square of a curve the intersection form is negative definite, modulo numerical equivalence, on the orthogonal complement of the two fiber classes.}
\guideitem{bg:places}{F,\ v,\ F_v,\ n_v}{For a number field $F$, $F_v$ denotes the completion at a place $v$ and $n_v$ the local degree divided by $[F:\Q]$. The product formula uses these weights.}
\guideitem{bg:tensor}{T,\ T\otimes R,\ T\oplus R}{A tensor with an assigned position for each index, its tensor product with another tensor and their direct sum. Linear maps may act jointly on all indices at one point.}
\guideitem{bg:width}{h_U,\ W(U)}{The support function $h_U(P)=\max_{x\in U}x\cdot P$ and half the perimeter of the convex hull of $U$. Thus $W(U)=\frac12\int_0^{2\pi}h_U(\cos\theta,\sin\theta)\,d\theta$.}
\guideitem{bg:functional}{H}{A geometric tensor functional assigns a real number to a nonzero tensor with given positions. Its value on a common index of size $d$ placed on $U$ is $W(U)\log d$.}
\guideitem{bg:A1}{H_E,\ P_v}{The geometric functional over $E$ is chosen once. The local functional $P_v$ at parameter one may depend on the tensor and the set of places. Its upper bound holds on every tensor integral at $v$.}

\guidepart{Section 3. Frobenius, the two restrictions and the finite surfaces}
\guideitem{sec:two}{C,\ \F_q,\ g,\ \Gamma_j,\ Z_j}{A curve of genus $g$ over the field of $q$ elements. The graph of the $q^j$-power Frobenius is $\Gamma_j$. Its class, made orthogonal to the fibers and divided by $q^{j/2}$, is $Z_j$.}
\guideitem{prop:graphdet}{D^\circ,\ e_D}{For a sum of graphs $D$, remove the two fiber components to obtain $D^\circ$. Restriction of sections to the divisors $D_x$ gives $e_D$.}
\guideitem{prop:curvejets}{U_C,\ P_C,\ P_{\min}}{The shift $Z_j\mapsto Z_{j+1}$, the normalized zeta numerator $\prod_\nu(1-\omega_\nu z)$ and the minimal polynomial $\prod_{\omega}(X-\omega)$ of the shift. The last product counts distinct normalized reciprocal roots.}
\guideitem{eq:twomap}{b,\ \beta_b,\ A,\ B,\ H_b}{For $b>1/2$, put $\beta_b(z)=b(1+z)/(1-z)$. The germs $A,B$ are the values of $\xi,\xi'$ at $1/2+\beta_b(z)$. The ratio $H_b=B/A$ generates the matrix coefficients.}
\guideitem{prop:two}{n,\ N,\ K_N,\ \mathcal E_n}{Here $n=N+1$ is the order of truncation at each end, $K_N$ is the sum of the multiplication matrix of $H_b$ and its adjoint, and $\mathcal E_n$ is the kernel bundle of the two restrictions.}
\guideitem{eq:moment}{\lambda_\rho,\ w_\rho,\ c_j}{The multiplier $(i\gamma+b)/(i\gamma-b)$ and weight $2bm_\rho/(b^2+\gamma^2)$ give $c_j=\sum_\rho w_\rho\lambda_\rho^j$. In particular $|\lambda_\rho|>1$ precisely for $\Re(\rho)>1/2$.}

\guidepart{Section 3 continued. The two intersection constructions}
\guideitem{thm:verticalmodel}{D_f,\ \iota^*}{In the construction from zeros the coefficient at $\gamma$ is $\sqrt{m_{1/2+i\gamma}}\,\widehat f(\gamma)$. The involution exchanges the classes at $\gamma$ and $\bar\gamma$.}
\guideitem{intro:classes}{\mathcal J,\ A_f,\ B_f,\ Z(f)}{In the construction from primes, $\mathcal Jy(u)=u^{-1/2}y(-\log u)$. The two parts of $Z(f)$ are obtained from $A_f=e^xf$ and $B_f=C(e^{-x}f)$ by this change of variable. Here $C$ is the operator in \eqref{eq:rvsymbol}.}
\guideitem{thm:branch}{\iota^*,\ \pi_n^*}{Inversion exchanges the two branches. Normalized pullback by $X\mapsto X^n$, with the factors in \eqref{eq:rvcov}, gives translation by $\log n$.}
\guideitem{intro:finite}{\phi_j,\ S_N,\ H_N,\ \Delta_N}{The functions $\phi_j=e^{-3x/2}\one_{[j,j+1)}(e^{-x})$, $1\le j<N$, give, by projection, the classes of \eqref{eq:cellpolar} on $S_N$. Their Weil matrix is $H_N$ and their diagonal $L^2$ Gram matrix is $\Delta_N$.}
\guideitem{thm:edge}{\beta_k,\ \lambda_{k,N}}{The $k$-th distance to the right of the critical line, defined by a supremum with distinct zeros, and the positive part of the $k$-th largest eigenvalue of $-\Delta_N^{-1/2}H_N\Delta_N^{-1/2}$ for $k<N$. For $k\ge N$ put $\lambda_{k,N}=0$.}
\guideitem{geom:block}{\mathcal K_{r,N},\ C_r(N)}{The tests of weighted mean zero on $N$ subdivisions, and the largest absolute mixed entry against $\C\phi_r$, using unit vectors for the restricted Weil forms.}

\guideitem{thm:twokernels}{s_k(a,N)}{The $k$-th singular value of the pairing between $\mathcal K_{r,a}$ and $\mathcal K_{r,aN}$ in orthonormal bases for the restricted Weil forms.}

\guidepart{Section 4. From the pairing to the primes}
\guideitem{eq:factor}{K,\ \chi,\ \zeta_K}{The quadratic field, its primitive character and the Dedekind zeta function $\zeta_K(s)=\zeta(s)L(s,\chi)$.}
\guideitem{sec:esprime}{h,\ \sigma,\ \omega_p(h),\ d_p}{An automorphism of $K$ and its sign. The indicator $\omega_p(h)$ selects unramified primes with Frobenius $h^{-1}$ and $d_p=(p-1)/p^2$.}
\guideitem{prop:mixed}{\mathcal W_0,\ \mathcal W_\chi,\ W,\ \mathcal M_\sigma}{The forms for $\zeta$ and $L(s,\chi)$, the convolution $W=v*v$, and the combination of mixed entries in \eqref{eq:mixedprime}.}
\guideitem{lem:esbands}{X,\ q,\ m,\ \delta_1}{The variable $X$ tends to infinity. The split prime $q$ is fixed, $m$ is a power of $q$ comparable to $X^{1/2-\delta}$ and $\delta_1=\delta/1000$.}
\guideitem{lem:esbands}{\mathcal L,\ \mathcal L^\circ,\ H_{\rm band}}{A fundamental domain for multiplication by powers of $q$, its trimmed subset and the set of allowed dilation factors. For $s\in H_{\rm band}$ the condition on $p$ is $sp/X\in \mathcal L^\circ$.}

\guidepart{Sections 5 and 6. The two tensor values}
\guideitem{eq:localclass}{\mathfrak p,\ B_{v,\lambda},\ h_\infty}{A local functional at a finite place, the maximum over the admissible class, and the weighted sum of log Euclidean norms at the infinite places.}
\guideitem{eq:qwslope}{T[r],\ \overline T,\ J_{\mathfrak p},\ J}{Positions are multiplied by $r$. For $T$ integral at $v$ with $\overline T\ne0$, the right derivative of $\mathfrak p(T[r])$ at $r=0$ is $J_{\mathfrak p}(\overline T)$. We write $J$ for the residue functional chosen at $(\alpha)$.}
\guideitem{hilaw}{P,\ \rho_v,\ A_{v,P,T},\ \mathbf d(T)}{We integrate over the functionals $P$ with a common measure $\rho_v$. Differentiating the normalized local differences $A_{v,P,T}$ gives $\mathbf d(T)$.}
\guideitem{hilaw}{E_T,\ \mathscr V}{The class of $[T]$ in the real vector space with relations $[T\otimes R]=[T]+[R]$ and $[cT]=[T]$ for $c\ne0$. The product of two classes is $-\langle\mathbf d(T),\mathbf d(R)\rangle$.}
\guideitem{prop:splitclasses}{T[r],\ (\sigma T)[r],\ E(f)}{Here $\sigma$ is the nontrivial automorphism of $K$. For $T=\operatorname{diag}(1,\alpha)$ and its conjugate, vary the distance $r$. In the completed span $E(f)$ corresponds to $Z(f)$.}
\guideitem{sec:esdata}{O,\ D,\ P=(s,r)}{The points $O=(0,0)$ and $D=(1,0)$, and a dual vector with $s=D\cdot P$. In the explicit formula $D$ denotes the conductor.}
\guideitem{guide:inout}{E,\ e,\ x_i,\ y_j,\ l}{Each assignment $e\in E$ gives the input values $x_i(e)$ and the $l$ output values $y_j(e)$. At each vertex of $K_i$ the indices of the term for $e$ determine $x_i(e)$.}
\guideitem{sec:esdata}{K_i,\ V_i,\ T_{\rm in},\ T^+}{The values $x_i$ occur at the vertices of $K_i$. The tensor $T_{\rm in}$ adds their residues at $V_i$, and $T^+$ adds exact outputs at $D/100$.}
\guideitem{sec:esdata}{B_{\rm in},\ e(T)}{The width bound for adding the residue indices and the resulting difference per output, $e(T)=(J(T^+)-H(T)-B_{\rm in})/l$.}
\guideitem{guide:held}{\text{Held at }z}{The indices at $z$ determine the value. Recording it explicitly appends a basis index. A function held on a polytope is held at every vertex.}
\guideitem{def:levels}{\mathcal A,\ \operatorname{lev}(x,P)}{A virtual spectral algebra receives the functions of the assignment and specifies nested closed sets of failure. The level is the highest test passed at $P$, or zero if none is passed.}
\guideitem{eq:escost}{S_i,\ s_i,\ h_i,\ v_i}{The dilations for input $i$, their positive lower bound, the logarithmic width of $x_i$ and the coefficient in $V_i=v_iD$.}

\guidepart{Sections 7 to 10. Coefficients and local multiplicity}
\guideitem{eq:qzsector}{B,\ Y_a,\ S,\ [S^k]}{There are $B$ copies, with row variables $Y_a$ in copy $a$. All copies use the same auxiliary variable $S$. We take its coefficient of degree $k$ after multiplying the series.}
\guideitem{eq:qzsector}{A_{B,\mathbf D,k},\ \mathbf b,\ c}{The sector is the coefficient array for the specified total degrees $\mathbf D$ and $k$. Its degree weight is $\mathbf b\cdot\mathbf D+ck$.}
\guideitem{guide:rate}{\mathcal R_{\mathfrak p}}{The asymptotic value is the supremum of the upper limits of the weighted values per copy over the sequences specified in Section~7. The weights enter only the estimate.}
\guideitem{guide:affine}{A=(a,b),\ A(P)}{A position and an intercept specify the affine function $a\cdot P+b$. For several evaluations of one input we take the pointwise maximum of their affine functions.}
\guideitem{lem:eprmeasure}{\nu,\ \nu_t,\ \Lambda}{The measure in the formula for linear restrictions, its dilate and the limiting measure. In polar coordinates $P=r(\cos\theta,\sin\theta)$ one has $d\Lambda=d\theta\,dr/(2r^2)$. The von Mangoldt function $\Lambda(n)$ occurs separately in Section~3.}
\guideitem{sec:eprmask}{g,\ g_{ij}}{A decomposition writes an input as a sum of auxiliary inputs. For a fixed sum one takes the minimum of the functions of its summands. Alternative decompositions permit a maximum over these minima.}
\guideitem{par:qwcert}{L,\ m,\ v_p}{A certificate is a finite derivation, by the rules of Section~8, of a lower bound for multiplicity. The function $L$ describes where the bound holds. The valuation is normalized by $v_p(p)=1$.}
\guideitem{lem:qwsharp}{\theta_p(Z),\ d_p}{The splitting series of Section~8 and the lower bound $(p-1)/p^2$ for the valuation per degree of its coefficients. The same number weights primes in Section~4.}
\guideitem{thm:qwsector}{n_i(v)}{The multiplicity chosen for the $i$-th new affine piece at $v$. The estimate compares a single coefficient array at the prescribed finite places.}
\guideitem{prop:esupper}{e(T)}{Section~10 gives the arithmetic upper bound. The denominator $l$ counts output indices, even if some output functions coincide.}

\guideitem{guide:core}{S,\ r_1}{The core of a measurement centered at $S$ is given by $|\log(s/S)|\le r_1$. A group of measurements with one per output is called a \hyperref[guide:batch]{batch}.}
\guideitem{guide:interpolation}{p_*,\ B,\ N_c}{The auxiliary split prime for interpolation, the number of systems in a block and the number of interpolation nodes. If $w$ takes $M_0$ distinct values, then $N_c=BM_0+1$. Here $B$ is a count, whereas in the digit argument it is a power of $R(j)$.}
\guidepart{Sections 11 and 12. Finite observations and reflection}
\guideitem{sec:erfreads}{p,\ \Delta_E(d),\ W(E)}{Here $p$ denotes a functional, for instance $H$ or $J$. The diagonal tensor $\Delta_E(d)$ repeats one index of size $d$ at every point of $E$. Its value is $W(E)\log d$.}
\guideitem{prop:erfreads}{I_p(x;f)}{The change in the functional on observing the input $x$ with associated function $f$, after subtracting the contribution for zero. The observation writes $x$ as a sum in a finite group and records the summands separately.}
\guideitem{sec:erfprobe}{(x,f),\ \mathcal L}{A request to observe an input $x$ on the specified piecewise affine function $f$, and a finite list of such requests.}
\guideitem{guide:shares}{x=\sum_i u_i}{The $u_i$ are shares. In the sum representing the observation one takes all decompositions of $x$ in the finite group.}
\guideitem{prop:erfknow}{(x,f)}{Knowledge means there is a finite derivation by the stated rules. A certificate gives such a derivation.}
\guideitem{guide:depth}{g}{A depth bound after a list of auxiliary observations is a lower bound on the associated function, obtained by the rules of \cref{sec:erfprobe}.}
\guideitem{guide:annulus}{\mathcal D}{The closed annulus $1\le r_0(P)\le q$ for a positive homogeneous radial function off the origin. Its translates under dilation by powers of $q$ cover the punctured plane.}
\guideitem{guide:infimal}{f\mathbin{\square}g}{For these functions the product rule uses the infimum of $f(P_1)+g(P_2)$ over $P_1+P_2=P$. We reserve $f*g$ for ordinary convolution.}
\guideitem{thm:erfmirror}{S,\ K_0,\ K_1}{The common set $S$ lies in the closed lower half-plane, $K_0$ in the closed upper half-plane. The larger set $K_1$ contains $K_0$ and may extend below the axis. Its support function agrees with that of $K_0$ in the directions specified in the theorem.}

\guideitem{guide:page}{\text{Page}}{One of the two copies of the plane identified along $S$ in the reflection argument.}

\guidepart{Sections 13 to 15. Digits, observations and carries}
\guideitem{sec:qzdigit}{\ell,\ c_*,\ A,\ N}{Here $\ell=\log q$ and $c_*=\ell/2$. The additional block has $A=\lfloor\sqrt{\log m}\rfloor$ digits. The modulus is $(\alpha^N)$ with $N=\lfloor m^{1+2\delta_1}\rfloor$.}
\guideitem{sec:qzdigit}{G_j,\ \beta_j}{The ring $\mathcal O/(\alpha^j)\simeq\Z/q^j\Z$ and a generator of $(\alpha^j)$ whose log absolute values at both embeddings are $jc_*+O(1)$. Here $\beta_j$ has no connection with distances of zeros.}
\guideitem{sec:qzdigit}{R(j),\ \tau_j}{The precision parameter $(N-j+\log m)^{20}$ and its inverse square root. The range is $m\le j<N$. The high positions are those with $j\ge N/2$.}
\guideitem{thm:edgdigit}{\mathscr D_j,\ \mathscr D_j^*,\ z_j,\ o_j}{The tensor for one position and its reduction with copies of the input residues. Its two output vectors enter the congruence for $z_j-\beta_j o_j$ modulo $(\alpha^N)$.}
\guideitem{thm:edgdigit}{F_0,\ I_0,\ \Omega,\ \Delta}{The observation function, its integral against $d\theta/2$, the sector of slopes $2\le r/s\le3$ with $s>0$, and the integral of $s$ on that sector with the same factor $1/2$.}
\guideitem{thm:edgdigit}{R_j(t),\ b_j,\ \varepsilon_j}{The joint increase for all $l$ observations of $o_j\bmod\alpha$ on $tF_0$ after the prescribed subtractions. Both errors per output are bounded by $C R(j)^{-1}$, where $C$ may depend on the fixed data of Section~13, including $K$, $q$ and the constants in the regularity conditions on the bands. The bound is uniform in $j$.}
\guideitem{guide:seed}{o=R_k}{The initial output at degree $k$, before any correction at a high position. The superscript $\mathrm{seed}$ refers to this stage.}
\guideitem{guide:shallow}{f,\ L_i,\ \zeta}{The bound $f\ge L_i$ is called shallow at $P$ when $f(P)-L_i(P)<\zeta$.}
\guideitem{guide:window}{I}{One of the intervals, called windows, into which $[v_0,\infty)$ is subdivided in the ordered product.}
\guideitem{prop:edgbit}{P_k(X)}{The unique polynomial of degree less than $2k$ congruent to zero modulo $X^k$ and to one modulo $(X-1)^k$. The construction is integral.}
\guideitem{guide:ordered}{\mathcal E,\ M_i,\ \lambda_i}{In the ordered product $\mathcal E=\prod_i(1+\lambda_i M_i)$, the operator $M_i$ is called a letter. Its position $i$ distinguishes occurrences even when two operators agree.}
\guideitem{guide:auxiliary}{A',\ \gamma,\ L_{A'}}{At high positions $A'$ ranges over representatives modulo $\alpha$, $\gamma=\beta_{r_0}$ generates $(\alpha^{r_0})$, and $L_{A'}=\gamma b+A'$ for a bit $b$. Thus $L_{A'}\equiv A'\pmod\alpha$.}
\guideitem{hiangle}{B(f,g),\ W(f)}{On the circle the bilinear form is $\tfrac12\int_0^{2\pi}(fg-f'g')\,d\theta$. Its pairing with the constant function one is $W(f)$.}
\guideitem{prop:esassembly}{L_v,\ M_v}{The increase in width from adjoining $vD$ to the output triangle $K_y$, and the term $\ell(A L_v+m(L_v-L_1)_+)$ in the comparison. Here $v$ is a positive real number.}

\guidepart{The deduction of positivity, Section 16 and the appendices}
\guideitem{thm:finalsign}{e(T),\ \Delta}{Both bounds apply to the same tensor with outputs at $D/100$. The positive constant $\Delta=\tfrac12(3/\sqrt{10}-2/\sqrt5)$ comes from the sector in Section~13.}
\guideitem{thm:strict}{P_T(z)}{The average of $\xi'/\xi$ at $1/2+z+iT$ and $1/2+z-iT$. Here $T$ denotes a real height.}
\guideitem{prop:movingbranch}{\Theta_a,\ S_a,\ E_a(f)}{The quotient of the two shifts of $\xi$ is the Fourier multiplier of $S_a$. The vector $(1-S_a)f/\sqrt{2a}$ gives the class $E_a(f)$ on one branch.}
\guideitem{prop:curvefull}{\ell,\ R_\omega f}{For $\ell=\log q$ the sum $\sum_{j\in\Z}\omega^j f(x+j\ell)$ groups the contributions at all the ordinates coming from a single normalized reciprocal root $\omega$.}
\guideitem{app:continuation}{\Lambda_0(s)}{The meromorphic function $\pi^{-s/2}\Gamma(s/2)\zeta(s)$. Multiplication by $\tfrac12 s(s-1)$ gives the entire function $\xi(s)$.}
\guideitem{app:pairing}{N(R),\ \mathcal P}{The number of zeros satisfying $|\rho-1/2|\le R$, counted with multiplicities, and a set of representatives for the pairs $\{\rho,1-\rho\}$ away from $1/2$.}
\guideitem{app:principal}{(\alpha)}{A principal prime ideal, generated by one element $\alpha$. The prime used for digits satisfies $q\mathcal O=(\alpha)(\bar\alpha)$ with distinct factors.}
\guideitem{ds:def}{E_v,\ Z_v}{In $T^{\otimes m}=E_v+Z_v$ the term $Z_v$ approximates the power at $v$ and $E_v$ is the error. The exponent $m$ is common to all places in the chosen finite set.}
\guideitem{ds:inject}{D,\ J_m}{On a curve the entries of the tensor define the divisor $D$ used for the height. The divisor $J_m$ specifies the required orders of the jets. After extending constants the kernel is $H^0(\widetilde C,\mathcal O(mD-J_m))$.}
\endgroup

\clearpage
\renewcommand{\bibliofont}{\small}

\clearpage
\section*{Subject index}\label{guide:index}
\begingroup
\fontsize{8.8}{10.3}\selectfont
\noindent Page numbers link to definitions, statements and proofs.
For symbols used in several sections see the \hyperref[guide:glossary]{glossary}.
\par
\setlength{\columnsep}{1.85em}
\newcommand{\indexletter}[1]{\par\Needspace{4\baselineskip}
  \addvspace{.45\baselineskip}\noindent\textbf{#1}\par\nobreak}
\newcommand{\indexterm}[2]{\par\noindent\hangindent=1em\hangafter=1
  #1\nobreak\hskip.2em\leaders\hbox to .5em{\hss.\hss}\hfill
  \nobreak\hskip.2em\mbox{#2}\par}
\begin{multicols}{2}\raggedright
\indexletter{A}
\indexterm{Absolute values}{\pageref{bg:places}}
\indexterm{Additive observations}{\pageref{prop:erfreads}}
\indexterm{Adelic comparison}{\pageref{bg:A1}, \pageref{bg:fromACH}, \pageref{lem:qwadelic}, \pageref{dsen:equiv}}
\indexterm{Admissible functional}{\pageref{eq:localclass}}
\indexterm{Affine functions, maxima and minima}{\pageref{guide:affine}, \pageref{sec:eprmask}}
\indexterm{Angular integral}{\pageref{bg:width}, \pageref{hiangle}}
\indexterm{Annulus of powers}{\pageref{guide:annulus}}
\indexterm{Arithmetic surface}{\pageref{bg:vertical}, \pageref{sec:surface}}
\indexterm{Arithmetic tensor}{\pageref{intro:secondindex}, \pageref{bg:tensor}, \pageref{guide:arithmetic}}
\indexterm{Arithmetic upper bound}{\pageref{prop:esupper}}
\indexterm{Assignment}{\pageref{guide:assignment}}
\indexterm{Asymptotic spectrum}{\pageref{bg:spectralpoint}}
\indexterm{Asymptotic value per copy}{\pageref{guide:rate}}
\indexterm{Auxiliary observation}{\pageref{sec:erfprobe}}
\indexletter{B}
\indexterm{Balanced generators}{\pageref{sec:qzdigit}}
\indexterm{Band of dilations}{\pageref{lem:esbands}, \pageref{eq:escost}}
\indexterm{Basis indices}{\pageref{prop:esfunctor}, \pageref{guide:assignment}}
\indexterm{Batch of measurements}{\pageref{guide:batch}}
\indexterm{Bilinear form on the circle}{\pageref{hiangular}}
\indexterm{Blowup at a closed point}{\pageref{intro:surface}, \pageref{bg:blowup}}
\indexterm{Bombieri, index of the pairing}{\pageref{intro:related}}
\indexterm{Bounded variation, tests of}{\pageref{lem:steps}}
\indexletter{C}
\indexterm{Carries}{\pageref{eq:asintcarry}, \pageref{eq:ascarry}}
\indexterm{Cauchy--Binet formula}{\pageref{guide:vandermonde}}
\indexterm{Cayley transformation}{\pageref{guide:germs}, \pageref{eq:moment}}
\indexterm{Certificate of knowledge}{\pageref{prop:erfknow}}
\indexterm{Certificate of multiplicity}{\pageref{par:qwcert}}
\indexterm{Character of conductor eight}{\pageref{ex:splitseven}, \pageref{ex:inputseven}, \pageref{ex:digitseven}}
\indexterm{Character, primitive quadratic}{\pageref{bg:characters}, \pageref{app:analytic}}
\indexterm{Classes of tensors}{\pageref{hilaw}}
\indexterm{Coefficient array}{\pageref{prop:esfunctor}, \pageref{eq:qzsector}}
\indexterm{Coefficient extraction}{\pageref{sec:qzsector}}
\indexterm{Common kernel, linear forms}{\pageref{thm:eprbose}}
\indexterm{Comparison of the two bounds}{\pageref{early:proof}}
\indexterm{Comparison on a curve}{\pageref{ds:curveheight}}
\indexterm{Completed functions}{\pageref{intro:weilform}, \pageref{app:continuation}}
\indexterm{Conductor}{\pageref{bg:characters}}
\indexterm{Convexity in the positions}{\pageref{lem:eprconvex}}
\indexterm{Convolution of test functions}{\pageref{bg:weil}}
\indexterm{Convolution, infimal}{\pageref{guide:infimal}}
\indexterm{Copies of an index}{\pageref{sec:esdata}, \pageref{lem:erfreveal}}
\indexterm{Core of a measurement}{\pageref{guide:core}}
\indexterm{Correction at high positions}{\pageref{sec:edgwindow}, \pageref{lem:edgkernel}}
\indexterm{Critical line}{\pageref{intro:weilform}, \pageref{cor:fullindex}}
\indexterm{Curvature of the spectral space}{\pageref{bg:esgeom}, \pageref{lem:erfpages}}
\indexterm{Cuts by lines}{\pageref{ex:cut}}
\indexletter{D}
\indexterm{Dedekind zeta function}{\pageref{eq:factor}}
\indexterm{Degree of a coefficient}{\pageref{eq:qzsector}, \pageref{lem:esdegree}}
\indexterm{Degree weights}{\pageref{guide:rate}}
\indexterm{Depth after observations}{\pageref{guide:depth}}
\indexterm{Derivative at the origin}{\pageref{eq:qwslope}}
\indexterm{Determinant of restriction to graphs}{\pageref{prop:graphdet}, \pageref{geom:residual}}
\indexterm{Determinant of two restrictions}{\pageref{prop:two}}
\indexterm{Determinant quotient}{\pageref{geom:residual}}
\indexterm{Diagonal matrices at a split prime}{\pageref{prop:splitclasses}, \pageref{cor:splitfinite}}
\indexterm{Diagonal tensor}{\pageref{bg:examples}, \pageref{sec:erfreads}}
\indexterm{Digits, independent choices}{\pageref{thm:edgdigit}}
\indexterm{Dilation factors}{\pageref{lem:esbands}, \pageref{lem:eprmeasure}}
\indexterm{Direct sum}{\pageref{bg:operations}}
\indexterm{Divisor of minors}{\pageref{prop:geomatrix}}
\indexterm{Double cover}{\pageref{eq:quadgraph}, \pageref{geom:tilt}}
\indexterm{Dwork's splitting function}{\pageref{lem:qwsharp}}
\indexletter{E}
\indexterm{Eigenvalues, negative}{\pageref{thm:inertia}, \pageref{thm:edge}}
\indexterm{Euler factors}{\pageref{eq:factor}, \pageref{sec:esprime}}
\indexterm{Evaluation of powers}{\pageref{guide:affine}}
\indexterm{Exceptional curves}{\pageref{bg:blowup}, \pageref{prop:rvmodel}}
\indexterm{Explicit formula}{\pageref{prop:primeweil}, \pageref{eq:exactmixed}}
\indexletter{F}
\indexterm{Finite observations}{\pageref{prop:erfreads}}
\indexterm{Finite surfaces}{\pageref{intro:cells}, \pageref{thm:cellmap}}
\indexterm{Finite-place comparison}{\pageref{bg:A1}, \pageref{lem:qwadelic}, \pageref{thm:qwsector}, \pageref{dsen:equiv}}
\indexterm{Fourier transform}{\pageref{intro:weilform}, \pageref{bg:weil}}
\indexterm{Frobenius at a prime}{\pageref{bg:places}, \pageref{sec:esprime}}
\indexterm{Frobenius graphs}{\pageref{geom:shift}}
\indexterm{Frobenius, local congruence}{\pageref{sec:qwphase}, \pageref{prop:qwlift}}
\indexterm{Function fields, height inequality}{\pageref{ds:curveheight}}
\indexterm{Functional equation}{\pageref{app:continuation}}
\indexletter{G}
\indexterm{Gaussian integral}{\pageref{app:continuation}}
\indexterm{Geometric estimate}{\pageref{prop:esassembly}}
\indexterm{Geometric tensor functional}{\pageref{bg:functional}}
\indexterm{Gram matrix}{\pageref{intro:finite}, \pageref{bg:gram}}
\indexterm{Graph of a function}{\pageref{guide:assignment}}
\indexterm{Growth exponents}{\pageref{thm:edge}, \pageref{thm:twokernels}}
\indexletter{H}
\indexterm{Hadamard product}{\pageref{eq:appproduct}}
\indexterm{Height condition}{\pageref{ds:def}, \pageref{dsen:equiv}}
\indexterm{Height, archimedean part}{\pageref{eq:localclass}}
\indexterm{High positions}{\pageref{sec:edgwindow}}
\indexterm{Hilbert space of derivatives}{\pageref{hivec}}
\indexterm{Hodge index, curves}{\pageref{bg:hodgeindex}, \pageref{sec:two}}
\indexterm{Hodge index, tensors}{\pageref{hilaw}, \pageref{hisurface}}
\indexterm{Holding a function at a point}{\pageref{guide:held}}
\indexletter{I}
\indexterm{Independent digits}{\pageref{sec:qzdigit}, \pageref{thm:edgdigit}}
\indexterm{Index of Weil's pairing}{\pageref{intro:index}, \pageref{cor:fullindex}}
\indexterm{Infimal convolution}{\pageref{guide:infimal}}
\indexterm{Input functions}{\pageref{guide:inout}}
\indexterm{Integral interpolation}{\pageref{prop:edgbit}}
\indexterm{Intersection from primes}{\pageref{thm:branch}}
\indexterm{Intersection from zeros}{\pageref{thm:verticalmodel}}
\indexterm{Intersection on a curve}{\pageref{prop:wholeintersection}}
\indexterm{Involution on classes}{\pageref{thm:verticalmodel}, \pageref{cor:weilspace}}
\indexletter{J}
\indexterm{Jets on a curve}{\pageref{ds:jet}, \pageref{ds:inject}}
\indexletter{K}
\indexterm{Kernel bundle}{\pageref{prop:two}}
\indexterm{Kernel of a subdivision}{\pageref{geom:block}, \pageref{thm:oneblock}}
\indexterm{Kernel of the pairing on a curve}{\pageref{prop:curvefull}}
\indexterm{Kernels of successive restrictions}{\pageref{eq:twomap}, \pageref{thm:eprbose}}
\indexterm{Knowledge of a residue}{\pageref{prop:erfknow}}
\indexletter{L}
\indexterm{Letters in the ordered product}{\pageref{guide:ordered}}
\indexterm{Levels of a test}{\pageref{def:levels}}
\indexterm{Linear restrictions}{\pageref{thm:eprbose}}
\indexterm{Local functional}{\pageref{bg:local}, \pageref{eq:localclass}}
\indexterm{Logarithmic derivative}{\pageref{guide:germs}, \pageref{eq:rvsymbol}}
\indexterm{Logarithmic width}{\pageref{guide:logwidth}}
\indexletter{M}
\indexterm{Maxima of minima}{\pageref{sec:eprmask}}
\indexterm{Minimal polynomial of Frobenius}{\pageref{prop:curvejets}}
\indexterm{Mixed entry of the pairing}{\pageref{prop:mixed}, \pageref{cor:twotest}}
\indexterm{Mixed intersection on a kernel}{\pageref{thm:oneblock}, \pageref{thm:twokernels}}
\indexterm{Multiplicity of a zero}{\pageref{intro:weilform}}
\indexterm{Multiplicity test}{\pageref{guide:test}, \pageref{thm:eprtransfer}}
\indexletter{N}
\indexterm{Negative directions}{\pageref{cor:fullindex}, \pageref{thm:cellindex}}
\indexterm{Nonvanishing on the boundary}{\pageref{guide:boundary}}
\indexterm{Normalized reciprocal roots}{\pageref{sec:curvejets}}
\indexletter{O}
\indexterm{Observation by evaluations}{\pageref{guide:affine}}
\indexterm{Order of choices and limits}{\pageref{order:limits}}
\indexterm{Ordered factorization}{\pageref{guide:ordered}, \pageref{ex:order}}
\indexterm{Orthogonality of increments}{\pageref{hishare}}
\indexterm{Output functions}{\pageref{guide:inout}}
\indexletter{P}
\indexterm{Pages in the reflection argument}{\pageref{guide:page}}
\indexterm{Periodization}{\pageref{prop:curvefull}, \pageref{app:continuation}}
\indexterm{Piecewise affine functions}{\pageref{sec:eprmask}}
\indexterm{Placement of indices}{\pageref{bg:tensor}}
\indexterm{Positions of tensor indices}{\pageref{bg:examples}}
\indexterm{Positivity of Weil's pairing}{\pageref{thm:finalsign}, \pageref{thm:strict}}
\indexterm{Prime powers}{\pageref{prop:primeweil}, \pageref{thm:jumprecovery}}
\indexterm{Prime surplus}{\pageref{lem:esbands}}
\indexterm{Principal prime ideals}{\pageref{app:principal}}
\indexterm{Product formula}{\pageref{bg:places}, \pageref{bg:productformula}}
\indexterm{Projection onto matrix classes}{\pageref{prop:splitprojection}}
\indexterm{Pullback of divisors}{\pageref{prop:rvmodel}, \pageref{prop:fixedbranch}}
\indexletter{Q}
\indexterm{Quadratic form of Weil}{\pageref{intro:weilform}}
\indexletter{R}
\indexterm{Radical on a curve}{\pageref{prop:curvefull}}
\indexterm{Rank of a matrix}{\pageref{bg:first}}
\indexterm{Reduction of coefficients}{\pageref{guide:coeff}, \pageref{sec:esdata}}
\indexterm{Reflection across the real axis in the plane of indices}{\pageref{thm:erfmirror}}
\indexterm{Residue field functional}{\pageref{eq:qwslope}}
\indexterm{Restriction of tensors}{\pageref{bg:operations}}
\indexterm{Riemann hypothesis}{\pageref{thm:main}, \pageref{cor:criterion}}
\indexletter{S}
\indexterm{Sector of fixed total degrees}{\pageref{eq:qzsector}}
\indexterm{Seed of a digit construction}{\pageref{guide:seed}}
\indexterm{Semiperimeter}{\pageref{bg:widthlemma}, \pageref{lem:erfflat}}
\indexterm{Shallow bound}{\pageref{guide:shallow}}
\indexterm{Shares of a sum}{\pageref{prop:erfreads}}
\indexterm{Singular values of the mixed pairing}{\pageref{thm:twokernels}}
\indexterm{Slots in the ordered product}{\pageref{guide:ordered}}
\indexterm{Spectral comparison and geometry}{\pageref{bg:esgeom}}
\indexterm{Spectral points}{\pageref{bg:spectralpoint}}
\indexterm{Split and inert primes}{\pageref{sec:esprime}}
\indexterm{Stepanov and Bombieri}{\pageref{intro:outline}}
\indexterm{Subdivision of an interval}{\pageref{geom:block}, \pageref{thm:twokernels}}
\indexterm{Support function}{\pageref{bg:width}}
\indexterm{Support of a tensor}{\pageref{guide:support}}
\indexterm{Suzuki's quotient}{\pageref{prop:movingbranch}}
\indexletter{T}
\indexterm{Tensor class}{\pageref{hilaw}}
\indexterm{Tensor results used in the proof}{\pageref{intro:hypotheses}, \pageref{bg:A1}, \pageref{bg:esgeom}}
\indexterm{Tensor product}{\pageref{bg:operations}}
\indexterm{Toeplitz matrix}{\pageref{prop:two}}
\indexterm{Translation}{\pageref{bg:weil}, \pageref{eq:rvcov}, \pageref{prop:fixedbranch}}
\indexletter{V}
\indexterm{Valuation of coefficients}{\pageref{lem:qwsharp}}
\indexterm{Vandermonde determinant}{\pageref{guide:vandermonde}}
\indexterm{Vertical intersection}{\pageref{bg:vertical}, \pageref{prop:rvmodel}}
\indexterm{Virtual spectral algebra}{\pageref{def:levels}}
\indexletter{W}
\indexterm{Weil's pairing, definition}{\pageref{intro:weilform}}
\indexterm{Weil's pairing, strict positivity}{\pageref{thm:strict}}
\indexterm{Width of a polygon}{\pageref{bg:width}}
\indexterm{Windows in the ordered product}{\pageref{guide:window}}
\indexletter{Z}
\indexterm{Zeros off the critical line}{\pageref{intro:index}, \pageref{thm:edge}}
\indexterm{Zeros, counting function}{\pageref{app:pairing}}
\end{multicols}
\endgroup
\end{document}